\documentclass[10pt,twoside,openany]{book}

\usepackage{fix-cm}
\usepackage[paperwidth=182mm,paperheight=266mm,textwidth=140mm,textheight=213mm,centering,headheight=14pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage{xcolor,fancyhdr,refcount,needspace}
\usepackage{tikz}
\usepackage{multicol}
\definecolor{inkblue}{RGB}{0,0,0}
\definecolor{river}{RGB}{0,0,0}
\definecolor{paper}{RGB}{0,0,0}
\definecolor{linkblue}{RGB}{0,0,0}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,bookmarksdepth=3,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Response Calculus: From SLE Weldings to Stochastic Calculus on Path Space},
 pdfauthor={Chunhao Cai},
 pdfkeywords={Random conformal weldings, Schramm-Loewner evolution, response calculus, Malliavin calculus, multiple stochastic integrals, Dirichlet forms, martingale representation, stochastic analysis on path space}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[2]
\ifdefined\AddToHook
\newcommand{\KeepStatement}[1]{%
  \AddToHook{env/#1/before}{\par\Needspace{4.5\baselineskip}}}
\KeepStatement{theorem}\KeepStatement{proposition}
\KeepStatement{corollary}\KeepStatement{lemma}
\KeepStatement{example}\KeepStatement{definition}
\fi
\makeatletter
\newtheoremstyle{linked}{}{}{\itshape}{}{\bfseries}{}{.6em}{%
  \xdef\ResultKey{#1.#2}%
  \Hy@raisedlink{\hypertarget{result.\ResultKey}{}}%
  \thmname{#1}\thmnumber{ \hyperlink{proof.\ResultKey}{#2}}}
\renewcommand{\proofname}{%
  \Hy@raisedlink{\hypertarget{proof.\ResultKey}{}}%
  \hyperlink{result.\ResultKey}{Proof:}}
\renewenvironment{proof}{\par
  \pushQED{\qed}\normalfont\topsep6\p@\@plus2\p@\relax
  \trivlist\item[\hskip\labelsep\itshape\proofname\enspace]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\theoremstyle{linked}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheoremstyle{upright}{}{}{}{}{\bfseries}{}{.6em}{}
\theoremstyle{upright}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cP}{\mathcal P}
\newcommand{\cK}{\mathcal K}
\newcommand{\cW}{W}
\newcommand{\HH}{\widehat H}

\newcommand{\wt}[1]{\langle #1\rangle}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Slot}{\operatorname{Contr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\Prob}{\mathbb P}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\parskip}{0.6pt}}
\makeatletter
\newcommand{\passage}[1]{\par\phantomsection
  \protected@edef\@currentlabel{\thesubsection}\label{#1}\ignorespaces}
\newcommand{\EndHeading}[1]{\par\Needspace{6\baselineskip}\addvspace{12pt}%
  \noindent\textbf{#1}\par\nobreak\@afterindentfalse\@afterheading}
\renewcommand\@makechapterhead[1]{%
  \vspace*{4pt}{\parindent\z@\raggedright\normalfont
    \interlinepenalty\@M\LARGE\bfseries
    \ifnum\c@secnumdepth>\m@ne\if@mainmatter
    \thechapter\par\nobreak\vskip 3\p@\fi\fi
    #1\par\nobreak\vskip 41\p@}}
\renewcommand\@makeschapterhead[1]{%
  \vspace*{4pt}{\parindent\z@\raggedright\normalfont\LARGE\bfseries
    #1\par\nobreak\vskip 41\p@}}
\renewcommand\section{\@startsection{section}{1}{\z@}%
   {-3.5ex \@plus -1ex \@minus -.2ex}{1.7ex \@plus.2ex}%
   {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
   {-3ex \@plus -.8ex \@minus -.2ex}{1.3ex \@plus .15ex}%
   {\normalfont\normalsize\bfseries}}
\renewcommand{\@pnumwidth}{2.45em}
\renewcommand{\@tocrmarg}{3.2em}
\renewcommand\l@chapter[2]{\addpenalty{-\@highpenalty}\addvspace{8pt}\begingroup\bfseries\@dottedtocline{0}{0em}{1.55em}{#1}{#2}\endgroup\nopagebreak}
\renewcommand\l@section[2]{\@dottedtocline{1}{1.55em}{2.55em}{#1}{#2}\nopagebreak}
\renewcommand*\l@subsection{\@dottedtocline{2}{4.1em}{3.55em}}
\makeatother
\hypersetup{pdfsubject={Response derivatives, multiple integrals and stochastic calculus},
 bookmarksopen=true,bookmarksopenlevel=0,pdfdisplaydoctitle=true}
\begin{document}
\frontmatter
\thispagestyle{empty}
\pdfbookmark[0]{Response Calculus: From SLE Weldings to Stochastic Calculus on Path Space}{book-title}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0pt}
\centering
\vspace*{2mm}
{\bfseries\fontsize{36}{41}\selectfont Response Calculus\par}
\vspace{5mm}
{\fontsize{18.5}{23}\selectfont
From SLE Weldings\par
to Stochastic Calculus on Path Space\par}
\vfill
\noindent\makebox[\linewidth][c]{%
%
}\par
\vfill
{\fontsize{17}{21}\selectfont Chunhao Cai\par}
\vspace{3.5mm}
{\fontsize{11.5}{15}\selectfont
School of Mathematics (Zhuhai)\par
Sun Yat-Sen University, China\par
\href{mailto:caichh9@mail.sysu.edu.cn}{caichh9@mail.sysu.edu.cn}\par}
\vspace*{2mm}
\endgroup
\clearpage
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0pt}
\raggedright
\null\vfill
\begin{minipage}{.94\linewidth}
\raggedright
\fontsize{10.5}{14}\selectfont
\textbf{Title page illustration}\par
The conformal map
\[
              f(z)=z+0.21z^3+0.075\,\mathrm i z^4,\qquad |z|\le 1,
\]
sends concentric circles centered at the origin to the curves on the title
page. The outer curve is the image of the unit circle.
\par\vspace{10mm}
\textbf{Keywords}\par
Random conformal weldings, Schramm--Loewner evolution, response calculus,\\
Malliavin calculus, multiple stochastic integrals, Dirichlet forms,\\
martingale representation, stochastic analysis on path space.
\par\vspace{10mm}
\textbf{Mathematics Subject Classification 2020}\par
\begin{tabular}{@{}l@{\quad}l@{}}
Primary & 60H07\\
Secondary & 60H05, 60J67, 60G44, 31C25, 60-02
\end{tabular}
\end{minipage}\par
\vspace*{5mm}
\endgroup
\clearpage
\chapter*{Preface}
\markboth{Preface}{Preface}
\pdfbookmark[0]{Preface}{preface}
A random Jordan curve can be observed by recording which points on its
two conformal boundaries correspond to one another. This gives a
random homeomorphism of the circle, called a welding. Even the
observation of a single point leads to an interesting question.
How can one differentiate its position when the map determining
that position has very little regularity?

Our purpose is to develop a stochastic calculus for functions of
a welding. We take as our starting point the change in the law of
the welding under a smooth change of parametrization. We shall
also study functions of an entire path of weldings. In this case
there are two ways in which differentiation enters the construction
of an integral. One uses duality on the probability space of paths.
The other uses the martingales of the process. Their relation is
one of the main subjects of this book.

The law considered here is that of a rotationally marked welding
associated with Schramm--Loewner evolution. The integration by parts
formula and the construction of a reversible diffusion are taken
from \cite{BJ,C,D}. The reader will find an account of the Gaussian
calculus in \cite{N}. No previous knowledge of Malliavin calculus
is required. We develop the differential operators directly on
the space carrying the welding law.

We assume familiarity with measure theory, Hilbert space operators
and continuous martingales. The results from the theory of conformal
maps and of symmetric Markov processes used in the proofs are
indicated where they enter.
\begingroup
\fontsize{9.5}{11.8}\selectfont
\tableofcontents
\endgroup
\clearpage
\begingroup
\pagestyle{empty}
\cleardoublepage
\endgroup
\mainmatter
\chapter*{Introduction}
\markboth{Introduction}{Introduction}
\phantomsection\addcontentsline{toc}{chapter}{Introduction}
Let a simple closed curve separate the origin from infinity.
Map the unit disc and its exterior conformally onto the two
components of the complement. Each point of the curve then has
two angular coordinates. The map which assigns to the first
coordinate the second one is an orientation preserving
homeomorphism $h$ of the circle. We shall be interested in
random variables which can be expressed in terms of $h$.

Consider, for instance, the angular coordinate $h^{-1}(z)$ of a
point whose second coordinate $z$ is fixed. Denote this random
angle by $q_z$. If the first circle is independently rotated by
a uniform angle, $q_z$ is uniformly distributed. The distribution
of the length of the arc between $q_z$ and $q_w$, for two different
points $z$ and $w$, depends on the law of the curve. We shall see
that the behavior of this length near zero plays an important
role in the study of joint densities.

One way to approach the problem of densities is to differentiate
a smooth function of the observations and then to integrate by
parts. To carry this out we must decide what is meant by a
variation of a welding. Let $v$ be a smooth vector field on the
circle and let $\psi_t$ be its flow. Under the change of variables
$h\mapsto h\circ\psi_t$ we have
\[
             q_z(h\circ\psi_t)=\psi_{-t}(q_z(h)).
\]
Consequently, if $\varphi$ is a smooth periodic function,
\[
 \left.\frac{\dd}{\dd t}\varphi(q_z(h\circ\psi_t))\right|_{t=0}
                  =-v(q_z(h))\varphi'(q_z(h)).
\]
This calculation makes sense for every homeomorphism $h$.
It involves no differentiation of either boundary parametrization
of the curve.

Suppose for a moment that we observe only $q_z$. Write $\lambda$
for normalized angular length and $\E$ for expectation. Since
$q_z$ has law $\lambda$, ordinary integration by parts gives
\[
 -\E[\varphi'(q_z)v(q_z)]
   =-\int\varphi'(x)v(x)\,\lambda(\dd x)
   =\E[\varphi(q_z)v'(q_z)].
\]
If we observe a second point, there is no reason to expect the
same formula with $v'(q_z)$ on the right. Is there a single
random variable, depending on $v$ and the entire welding, which
will serve for all the observations?

For the welding law studied in this book such a random variable
can be obtained from the coefficients of the normalized interior
conformal map when $v$ is a trigonometric polynomial. Its
conditional expectation given $q_z$ is just $v'(q_z)$. The
covariances of these random variables determine a norm on
the space of directions once the three lowest modes are
removed. Completing this space gives the Hilbert space in which
the gradient takes its values.

The integration by parts formula now permits us to define the
gradient by closure. It also gives an integral of random vector
fields by duality. For a fixed horizontal direction this integral is the
random variable occurring in the formula. When the direction
depends on the welding an additional term appears, involving
the derivative of its coefficient.

We shall see, for example, that a square integrable function
$\varphi(q_z)$ belongs to the domain of the closed gradient
precisely when $\varphi$ has a square integrable weak derivative
on the circle. With the normalization of Chapter~\ref{pt:I},
the gradient $D$ takes values in a real Hilbert space $H$ and
\[
          \E|D\varphi(q_z)|_H^2
                  =\frac12\int|\varphi'(x)|^2\,\lambda(\dd x).
\]
What process corresponds to this energy? The mean square norm
of the derivative defines a Dirichlet form. The corresponding
Markov process gives a way of moving a welding while preserving
its distribution. Along such a path one can integrate in time
with respect to the martingales of the process. It is natural
to ask whether this integral, too, can be obtained as the adjoint
of a derivative. In order to answer the question one has to
compare differentials evaluated at different points of a path.

The first chapter deals with the derivative, its adjoint and
the associated Markov process. We begin with integrals of smooth
functions over the graph of a welding. The change of measure under a flow and the weak characterization
of the derivative lead to the assertion about $q_z$ in
Proposition~\ref{fd:point}.

In Chapter 2 we consider successive derivatives. Two variations
of the parametrization need not commute. Even the choice of the
order in which one forms and sums the derivatives matters for
their domains. We introduce a connection, study the resulting
Sobolev spaces and define multiple integrals by duality. In
Chapter 3 we apply integration by parts to the regularity of
distributions. For a vector of inverse points the main difficulty
is to control the inverse of its covariance matrix when two points
approach one another.

In Chapter 4 we study the semigroup and construct a cylindrical
Brownian motion from the martingale parts of the observations.
This construction gives the stochastic integral and the
It\^o formula. Chapter 5 treats the representation of martingales
and the change in this representation when only part of the
process is observed.

Chapter 6 is devoted to differentiation on the space of paths.
We first transport a differential back from a later time.
Applied to a function of finitely many observations, this
operation gives a derivative with an initial component and a time
component. The adjoint acts on the initial component by the
divergence of Chapter 1 and on predictable time components by
stochastic integration. Projection of the time derivative onto
predictable processes supplies the integrand in the martingale
representation.

In Chapter 7 we study fluctuations and large deviations. One
example is the winding of a marked point. Although its quadratic
variation is fixed by our choice of time, its variance per unit
time over a long interval is determined by a projection in the
space of vector fields. Finally, in Chapter 8 we return to the
arc between two marked points. We consider what can be learned
about the time scale and the welding parameter from observations
of the arc and give numerical methods for a reference diffusion.
\chapter{Analysis on the space of weldings}\label{pt:I}

Let $h$ denote a random welding. We wish to differentiate functions
of $h$ by varying the parametrization of the source circle. We
begin with averages over the graph of $h$. A change of variable
transfers the derivative to a smooth weight, even when $h$ has
no ordinary derivative. To extend the operation to limits of
averages we shall use an integration by parts formula for the
welding law. Its two consequences, the construction of an integral
by duality and the construction of a Markov semigroup, will be
used throughout the book.

\section{Weldings and their variations}\label{ch:01}

Fix a point on the target circle. Its preimage is uniformly
distributed under the marked welding law. We shall use this
observation twice, first to identify a subspace of square
integrable functions of the welding and later to compute the
energy of these functions.

\subsection{The law of a marked welding}\label{sec:1-1}
\passage{sub:1-1-1}
\label{bk:01}

Write $\T=\R/(2\pi\Z)$, identify $x$ with $e^{\ii x}$ and put
$\lambda(\dd x)=\dd x/(2\pi)$. We use angular distance on $\T$
and denote the corresponding uniform distance by $d_\infty$. Our state space consists of the
orientation-preserving homeomorphisms of $\T$ with the uniform
topology. Its sigma-field is generated by evaluations at a
countable dense family of arguments. Indeed the distance from
a fixed continuous map is the supremum of the pointwise
distances over this family, and the space is separable.
Inversion is continuous since, for a modulus of continuity
$\omega_{h^{-1}}$ of $h^{-1}$,
\[
 d_\infty(k^{-1},h^{-1})\le
          \omega_{h^{-1}}\big(d_\infty(k,h)\big).
\]

Let $\mathbb D$ denote the open unit disc and $\mathbb D^*$ the
component containing infinity of the complement of its closure
in the sphere. Let $f$ and $g$ map $\mathbb D$ and $\mathbb D^*$ conformally
onto the two complementary components of a Jordan curve. Their
continuous boundary extensions determine the \emph{welding} $h$ by
\[
             f(x)=g(h(x)),\qquad x\in\T .
\]
If every homeomorphism of the sphere conformal off the curve is
M\"obius, the curve is called conformally removable. For such a
welding two pairs of maps differ by a common M\"obius
postcomposition. Indeed the two transition maps on the components
have matching boundary values and glue to a sphere homeomorphism.
There is a unique normalization
\begin{equation}\label{fd:normal}
 f_h(0)=0,\qquad f_h'(0)=1,\qquad g_h(\infty)=\infty .
\end{equation}
It fixes two points and the remaining complex dilation.

Fix $0<\kappa\le4$. We use the $\mathrm{SLE}_\kappa$ shape law
of loops separating $0$ from $\infty$, with interior conformal
radius one at the origin \cite{BJ,C}. In the disintegration of
the loop measure by log conformal radius, this is the probability
factor on shapes \cite[(B.46)--(B.49)]{C}. For a loop sampled
from this law choose the map $f$ as in \eqref{fd:normal} and
the exterior map $g_0$ with $g_0(\infty)=\infty$ and positive
coefficient of $z$ at infinity. Put $R_\theta(x)=x+\theta$.
Independently of the loop, take an angle $\alpha$ with law
$\lambda$ and set
\[
          g=g_0\circ R_\alpha,\qquad
          h=R_{-\alpha}\circ g_0^{-1}\circ f\quad\text{on }\T .
\]
We denote by $\nu$ the law of $h$, by $\E_\nu$ expectation under
$\nu$, and complete the evaluation sigma-field under this law.
The loop is almost surely conformally removable and the
normalized pair can be chosen measurably \cite[Appendix B]{C}.

The uniform mark gives left rotation invariance. Rotating the
loop by $-\theta$ replaces the two unmarked maps by
$R_{-\theta}\circ f\circ R_\theta$ and
$R_{-\theta}\circ g_0\circ R_\theta$, where rotations act also
on the plane. Thus the unmarked welding is conjugated by a
rotation. Rotation invariance of the shape law and uniformity
of the independent mark give right rotation invariance as well.
For $z\in\T$ write $q_z(h)=h^{-1}(z)$. Then
\begin{equation}\label{fd:marks}
 q_z(h\circ R_\theta)=q_z(h)-\theta,\qquad
 q_z(R_\theta\circ h)=q_{z-\theta}(h),\qquad
 (q_z)_*\nu=\lambda .
\end{equation}
In fact, for bounded measurable $\phi$, right invariance gives
\[
 \E_\nu\phi(q_z)=\int_\T\E_\nu\phi(q_z-\theta)\,\lambda(\dd\theta)
               =\int_\T\phi(x)\,\lambda(\dd x).
\]
Hence for $z\in\T$
and $\phi\in L^2(\lambda)$,
\[
 \|\phi(q_z)\|_{L^2(\nu)}^2=\int_\T|\phi(x)|^2\,\lambda(\dd x).
\]
To calculate how such an observation varies, we shall first
define differentiation on pointwise functions. The passage to
equivalence classes requires a separate argument.

\passage{sub:1-1-2}

For a smooth real vector field $v$ on $\T$ let $\psi_t^v$ solve
$\dot\psi_t^v=v\circ\psi_t^v$ with $\psi_0^v=\id$. 
\begin{definition}\label{new:response}
The response of a real function $F$ in the direction $v$ is the
derivative, whenever it exists,
\[
 D_vF(h)=\left.\frac{\dd}{\dd t}F(h\circ\psi_t^v)\right|_{t=0}.
\]
\end{definition}
For example, if $\phi$ is smooth and periodic, then
\[
 \phi(q_z(h\circ\psi_t^v))=\phi(\psi_{-t}^v(q_z(h))),\qquad
 D_v\phi(q_z)=-\phi'(q_z)v(q_z).
\]
By contrast the expression $h(\psi_t^v(x))$ need not be
differentiable. This suggests integrating with respect to $x$
before taking the derivative.

For $m\ge1$ let $\Phi\in C_b^\infty(\R^m)$, with all its
derivatives bounded. We denote by $\cC$ the algebra of
\emph{cylinders} $F=\Phi(J_{a_1,b_1},\ldots,J_{a_m,b_m})$, where
\[
 J_{a,b}(h)=\int_\T a(x)b(h(x))\,\lambda(\dd x),
 \qquad a,b\in C^\infty(\T;\R).
\]
These coordinates have bounded ranges. Products and polynomial
combinations can therefore be written with smooth outer cutoffs.

It is enough to use a countable family of these averages to
generate the evaluation sigma-field.

\begin{lemma}\label{fd:dense}
The algebra $\cC$ is dense in $L^p(\nu)$ for $1\le p<\infty$.
\end{lemma}
\begin{proof}
Choose smooth approximate identities centred at a
countable dense set and take $b=\cos,\sin$. The resulting
averages $J_1,J_2,\ldots$ recover the evaluations there by
continuity. Thus, for $U\in L^p(\nu)$,
\[
       \E_\nu[U\mid J_1,\ldots,J_m]\longrightarrow U
                     \quad\text{in }L^p(\nu).
\]
For fixed $m$, regularity of the law of $(J_1,\ldots,J_m)$
and mollification give approximation in its $L^p$ space by
$C_c^\infty(\R^m)$. This proves density.
\end{proof}

For a single observation $J_{a,b}$ the derivative in the direction
$v$ involves the smooth weight $a$ and the variation of $b\circ h$.
To collect these derivatives into a gradient we must first specify
a Hilbert space of directions.

Use $l_n(x)=e^{\ii nx}$, $v_n=\int_\T v\,l_{-n}\,\dd\lambda$ and
$d_n=n^3-n$ for $n\ge2$. The real Hilbert space $H$ consists of
fields for which
\[
 v_0=v_1=v_{-1}=0,\qquad
 |v|_H^2=\sum_{|n|\ge2}d_{|n|}|v_n|^2<\infty .
\]
We call these fields horizontal. By Cauchy--Schwarz,
\[
 \sum_{|n|\ge2}|v_n|
 \le \left(2\sum_{n\ge2}d_n^{-1}\right)^{1/2}|v|_H .
\]
We take the continuous Fourier representative of each field.
A finite field is a trigonometric polynomial. We use the orthonormal basis
\begin{equation}\label{fd:real}
 e_{n,c}(x)=\sqrt{2/d_n}\cos(nx),\qquad
 e_{n,s}(x)=\sqrt{2/d_n}\sin(nx),\qquad n\ge2 .
\end{equation}
For $j=(n,\tau)$, $\tau\in\{c,s\}$, put $e_j=e_{n,\tau}$ and $D_j=D_{e_j}$
and write $D_{n,\tau}=D_j$. On $\cC$ consider the formal series
\[
                  DF=\sum_j(D_jF)e_j .
\]
The sign of the bracket $[u,v]=u'v-uv'$ corresponds to the right
action. We use $[D_u,D_v]=D_uD_v-D_vD_u$.

\begin{theorem}\label{fd:core}
If $u,v$ are smooth and $F\in\cC$, then $D_vF\in\cC$ and
\begin{align}
 D_vJ_{a,b}&=-J_{(av)',b},&
 [D_u,D_v]F&=D_{[u,v]}F,\label{fd:cov}\\
 \sup_h |DF(h)|_H&<\infty,&
 \sup_h|D_{n,\tau}F(h)|&\le C_F d_n^{-1/2}.\label{fd:mode}
\end{align}
For smooth $v\in H$, $D_vF(h)=\langle DF(h),v\rangle_H$.
\end{theorem}
\begin{proof}
The change of variable $y=\psi_t^v(x)$ gives
\[
 J_{a,b}(h\circ\psi_t^v)=
 \int a(\psi_{-t}^v(y))(\psi_{-t}^v)'(y)b(h(y))\,\lambda(\dd y).
\]
Differentiation of the weight, uniformly in $h$, gives the first
formula in \eqref{fd:cov}. Applying it twice gives
\[
 [D_u,D_v]J_{a,b}
 =J_{((av)'u-(au)'v)',b}=-J_{(a[u,v])',b}.
\]
For $J=(J_{a_i,b_i})_{1\le i\le m}$ we have
\[
 D_v\Phi(J)=-\sum_i\partial_i\Phi(J)\,J_{(a_i v)',b_i}\in\cC .
\]
In the commutator the terms involving $\partial_{ij}\Phi$
cancel in pairs. This proves \eqref{fd:cov}.

Bounding $(ae_{n,\tau})'$ directly would cost a factor $n$.
Instead, for any increasing lift of $h$, the variation of $b\circ h$ on
one period is bounded by $\int_0^{2\pi}|b'|\,\dd x$.
Integration by parts for a continuous function of bounded variation gives
\begin{equation}\label{fd:stieltjes}
 D_vJ_{a,b}(h)=\frac1{2\pi}\int_\T a(x)v(x)\,\dd(b\circ h)(x),
 \qquad |D_vJ_{a,b}(h)|\le
       \|a\|_\infty\|v\|_\infty\int_\T |b'|\,\dd\lambda .
\end{equation}
Consequently, with $P_N$ the projection onto modes of frequency
at most $N$,
\[
 \sup_h |D_{n,\tau}F(h)|\le C_F d_n^{-1/2},\qquad
 \sup_h\sum_{n>N,\,\tau}|D_{n,\tau}F(h)|^2
        \le 2C_F^2\sum_{n>N}d_n^{-1}.
\]
The series for $DF$ converges uniformly in $H$. For smooth
$v\in H$, \eqref{fd:stieltjes} gives
$|D_vF-D_{P_Nv}F|\le C_F\|v-P_Nv\|_\infty\to0$, whereas
$D_{P_Nv}F=\langle DF,P_Nv\rangle_H$. For arbitrary $v\in H$ we write $D_vF(h)$ for this
pairing. Its definition requires no choice of a flow for $v$.
\end{proof}

\subsection{The space of directions}\label{sec:1-2}
To differentiate an inverse point we must evaluate a vector
field at a random argument. This leads to the reproducing
kernel of $H$. The same Fourier weights occur in the action of
a change of variable on positive and negative frequencies.

\passage{sub:1-2-1}

The factor $v(q_z)$ in the pointwise derivative of $\phi(q_z)$
can be written as a scalar product. Put
\begin{equation}\label{fd:kernel}
 K(x)=2\sum_{n\ge2}\frac{\cos(nx)}{d_n},\qquad k_x(y)=K(y-x).
\end{equation}
Summing over the real basis and using
$2/d_n=1/(n-1)-2/n+1/(n+1)$ yields
\[
 \langle v,k_x\rangle_H=v(x),\qquad
 \langle k_x,k_y\rangle_H=K(x-y),\qquad |k_x|_H^2=\tfrac12 .
\]
In particular $x\mapsto k_x$ is continuous in $H$.

\begin{proposition}\label{fd:kerneldiff}
For $0<|x|\le1/2$,
\[
 |k_x-k_0|_H^2=2x^2\log(1/|x|)+O(x^2).
\]
If $x_1,\ldots,x_m$ are distinct and $c\in\R^m\setminus\{0\}$, then
\[
 \left|\sum_{i=1}^m c_i k_{x_i}\right|_H^2
   =\sum_{i,j=1}^m c_i c_j K(x_i-x_j)>0 .
\]
\end{proposition}
\begin{proof}
Put $N=\lfloor1/|x|\rfloor$. The part of
$4\sum_{n\ge2}(1-\cos(nx))/d_n$ with $n>N$ is $O(N^{-2})$.
In the other part the Taylor error is
$O(x^4\sum_{n\le N}n)=O(x^2)$, and the leading term is
$2x^2\sum_{2\le n\le N}n^2/d_n$. Since
$n^2/d_n=n^{-1}+O(n^{-3})$, the sum is $\log N+O(1)$.
For positivity, a null vector
would give $\sum_i c_i e^{\ii n x_i}=0$ for every $n\ge2$.
Taking $2\le n\le m+1$ gives a Vandermonde system with nonzero
column factors and distinct nodes.
\end{proof}

\begin{example}\label{new:twopoints}
For evaluations at $0$ and $x\ne0$ the sum and difference
directions have Gram eigenvalues
\[
 K(0)+K(x)\longrightarrow1,\qquad
 K(0)-K(x)\sim x^2\log(1/|x|)\qquad(x\to0).
\]
How much energy is needed to move the points in opposite
directions? The vector $v_*=(k_0-k_x)/(K(0)-K(x))$ satisfies
$v_*(0)=1$ and $v_*(x)=-1$. Every other solution differs from
$v_*$ by a vector orthogonal to $k_0,k_x$. Hence
\[
 \inf_{v(0)=1,\,v(x)=-1}|v|_H^2=|v_*|_H^2=\frac{2}{K(0)-K(x)}.
\]
\end{example}

\passage{sub:1-2-2}

On mean-zero trigonometric polynomials use the squared norm
$\sum_{k\ne0}|k||u_k|^2$ and let $P_+,P_-$ retain the strictly
positive and strictly negative frequencies, respectively. For a
smooth real $v$ the operator from negative to positive frequencies
in the differential of composition is
$C_v u=P_+(v(P_-u)')$. The entry from $l_{-m}/\sqrt m$ to
$l_n/\sqrt n$, for $m,n\ge1$, is $-\ii\sqrt{mn}\,v_{m+n}$.
Let $P_H$ remove the frequencies $0,\pm1$ and write $\rm HS$ for
the Hilbert--Schmidt norm. Then
\begin{align*}
 \|C_v\|_{\rm HS}^2
 &=\sum_{k\ge2}|v_k|^2\sum_{m=1}^{k-1}m(k-m)
   =\frac16\sum_{k\ge2}d_k|v_k|^2
   =\frac1{12}|P_Hv|_H^2 .
\end{align*}
This computation recovers the
Weil--Petersson weights at the circle. The three omitted fields
generate the infinitesimal M\"obius transformations. They reappear
in brackets, since for $\partial_n=D_{l_n}$, by complex linearity,
\[
 [\partial_m,\partial_n]=\ii(m-n)\partial_{m+n}.
\]
The pairs $(2,-2),(3,-2),(2,-3)$ give the missing modes
$0,1,-1$, respectively. We shall use these identities to extend
integration by parts to all three modes.
\section{The derivative operator}\label{unit:1.2}

Suppose that $F_n$ are cylinders, $F_n\to0$ and $DF_n\to Y$
in the respective $L^p$ spaces. To prove that $Y=0$ it suffices
to test each component against bounded cylinders. We shall
transfer the derivative to the test function. The extra term
in this transfer is determined by the law of the welding.

\subsection{Integration by parts}\label{sec:1-3}
\label{bk:02}

Changing $h$ to $h\circ\psi_t^v$ changes the expectation of a
cylinder at rate $\E_\nu D_vF$. We seek a single random variable
$\rho_v$ representing this functional by $\E_\nu[F\rho_v]$.
Its covariance determines which deterministic directions can
have a square integrable score.

\passage{sub:1-3-1}

Use the normalization \eqref{fd:normal}, and write
\[
 f=f_h,\qquad f(z)=z\left(1+\sum_{m\ge1}a_m z^m\right),
 \qquad c_{\rm L}=1+6(\sqrt\kappa/2+2/\sqrt\kappa)^2 .
\]
Define the Schwarzian derivative $Sf$ and the stress coefficients
$t_n$ by
\begin{equation}\label{fd:stress}
 Sf=\frac{f'''}{f'}-\frac32\left(\frac{f''}{f'}\right)^2,\qquad
 \frac{c_{\rm L}}{12} Sf(z)+\left(\frac{f'(z)}{f(z)}\right)^2
       =z^{-2}+\sum_{n\ge1}t_n z^{n-2}.
\end{equation}
For a finite real horizontal field $v$ define $\rho_v$ by the
following formulas, extending $v\mapsto\rho_v$ by complex linearity.
\begin{align}
 v&=\sum_{n\ge2}(x_n\cos(n\cdot)+y_n\sin(n\cdot)),\notag\\
 \rho_v&=\sum_{n\ge2}(x_n\operatorname{Im}t_n+
                                y_n\operatorname{Re}t_n),&
 \rho_{l_n}&=\ii\overline{t_n},\quad
 \rho_{l_{-n}}=-\ii t_n\quad(n\ge2).\label{fd:rho}
\end{align}

We need two identities for the welding law. The first is the
integration by parts formula of
\cite[Proposition 4.4 and Appendix C]{C},
\begin{equation}\label{fd:ibp}
 \E_\nu D_v F=\E_\nu[F\rho_v].
\end{equation}
It holds on $\cC$, on polynomials in $a_m,\overline{a_m}$ and
their products with cylinders, and on the algebra obtained by
composing these functions with finite products of horizontal
Fourier flows. The directional derivative is the actual right
response, with bounded difference quotients near zero for a
fixed test and direction \cite[Lemma 4.3]{C}.

The second identity describes the action of the positive modes
on a holomorphic polynomial $P$ in the $a_m$. By
\cite[Lemma 4.2]{C},
\begin{equation}\label{fd:positive}
 D_{l_n}P=\ii L_nP,\qquad
 L_n=\frac{\partial}{\partial a_n}
      +\sum_{m\ge1}(m+1)a_m\frac{\partial}{\partial a_{m+n}},
          \qquad n\ge1 .
\end{equation}
The sum is finite on each polynomial.

Put $\alpha_\kappa=c_{\rm L}/12$, $g_n=\alpha_\kappa+2/(n^2-1)$ for $n\ge2$ and let
$L^2_0(\nu)$ denote the mean-zero subspace of $L^2(\nu)$.

\passage{sub:1-3-2}

Rotation invariance will separate the frequencies. To compute
the variance at frequency $n$ it suffices to identify the
coefficient of $a_n$ in $t_n$. Give $a_j$ weight $j$ and a
product the sum of the weights of its factors.

\begin{lemma}\label{fd:ward}
For each $n\ge1$ there is a homogeneous polynomial $p_n$ of weight $n$ such that
\[
 t_n=(\alpha_\kappa(n^3-n)+2n)a_n+
           p_n(a_1,\ldots,a_{n-1}),\qquad
 L_nt_n=\alpha_\kappa(n^3-n)+2n ,
\]
with $p_1=0$.
\end{lemma}
\begin{proof}
Write $f=zA(z)$ with $A(0)=1$. Each coefficient of $A^{-1}$
is a polynomial of its own weight by the geometric series.
The same holds for $1/f'$. Since
$f'/f=z^{-1}+A'/A$, the linear term of weight $n$ in the
coefficient of $z^{n-2}$ of $(f'/f)^2$ is $2na_n$. In $Sf$
it comes from $f'''$ and equals $(n+1)n(n-1)a_n$. All remaining
monomials of this weight have at least two factors and use
indices below $n$. Apply \eqref{fd:positive}.
\end{proof}

For example $t_1=2a_1$ and
$t_2=6\alpha_\kappa(a_2-a_1^2)+4a_2-a_1^2$.
For fixed $n$ all these polynomials are bounded on the normalized
univalent class, since $|a_m|\le m+1$ \cite[Lemma 4.1]{C}.
Right rotation gives
\[
 f_{h\circ R_\theta}(z)=e^{-\ii\theta}f_h(e^{\ii\theta}z),\qquad
 t_n(h\circ R_\theta)=e^{\ii n\theta}t_n(h).
\]

We can now identify the covariance of the scores.

\begin{theorem}\label{fd:response}
The map $v\mapsto\rho_v$ extends to a bounded operator from $H$
into $L^2_0(\nu)$. For $v,w\in H$ and $F\in\cC$,
\[
          \E_\nu\langle DF,v\rangle_H=\E_\nu[F\rho_v],
\]
and
\begin{align}
 \E_\nu[\rho_v\rho_w]
 &=\alpha_\kappa\langle v,w\rangle_H+
             4\operatorname{Re}\sum_{n\ge2}n v_n\overline{w_n},
                        \label{fd:covariance}\\
 \alpha_\kappa |v|_H^2&\le\|\rho_v\|_2^2
               \le (\alpha_\kappa+2/3)|v|_H^2 .\label{fd:scorebound}
\end{align}
In the real frame \eqref{fd:real},
$\E_\nu[\rho_{e_{n,\tau}}\rho_{e_{m,\sigma}}]
       =g_n\mathbf1_{\{n=m,\ \tau=\sigma\}}$.
\end{theorem}
\begin{proof}
For a holomorphic coefficient polynomial $P$, equations
\eqref{fd:rho}--\eqref{fd:positive} give
\[
 \E_\nu L_nP=\E_\nu[P\overline{t_n}],\qquad n\ge2 .
\]
Apply this to $P=t_n$ and use Lemma~\ref{fd:ward}. Rotation
invariance then gives, for $n,m\ge2$,
\[
 \E_\nu t_n=\E_\nu[t_nt_m]=0,\qquad
 \E_\nu[t_n\overline{t_m}]=\mathbf1_{\{n=m\}}
                                  (\alpha_\kappa d_n+2n).
\]
Indeed each expectation of nonzero weight equals itself
multiplied by $e^{\ii k\theta}$ for every $\theta$, $k\ne0$.
Thus $\operatorname{Re}t_n$ and $\operatorname{Im}t_n$ are
orthogonal, each of variance $(\alpha_\kappa d_n+2n)/2$.
By \eqref{fd:real} the variance of either real score is
\[
       \frac{\alpha_\kappa d_n+2n}{d_n}=g_n .
\]
Summing over the real modes gives \eqref{fd:covariance} for
finite fields. Since $0<g_n-\alpha_\kappa\le2/3$, we obtain
\eqref{fd:scorebound} and the extension by density. Both sides
of \eqref{fd:ibp} are continuous in $v\in H$ by
\eqref{fd:mode} and \eqref{fd:scorebound}.
\end{proof}

\passage{sub:1-3-3}

Let $G_\kappa(v,w)=\E_\nu[\rho_v\rho_w]$ and let
$J_0$ be the real operator with Fourier multiplier
$\ii\operatorname{sgn}(n)$ on $H$. Then
\[
 J_0^2=-I,\qquad G_\kappa(J_0v,J_0w)=G_\kappa(v,w).
\]
The form $\omega_\kappa(v,w)=G_\kappa(J_0v,w)$ is skew,
nondegenerate and constant, hence closed on the real Hilbert
space. The equivalence in \eqref{fd:scorebound} gives a
strong K\"ahler metric there. Its leading part is precisely
$\alpha_\kappa$ times the metric in Section~\ref{sec:1-1}.

Let $G$ be the bounded operator with
$\langle Gv,w\rangle_H=G_\kappa(v,w)$. The lower order
correction is positive and trace class. Indeed
\[
 \operatorname{tr}(G-\alpha_\kappa I)=
       4\sum_{n\ge2}(n^2-1)^{-1}=3 .
\]
Write $\rho:H\to L^2_0(\nu)$ for $v\mapsto\rho_v$ and
$\rho^*$ for its Hilbert space adjoint. Then $G=\rho^*\rho$.
By \eqref{fd:scorebound}, $G$ is invertible. For $Y\in L^2_0(\nu)$
put $w=G^{-1}\rho^*Y$. Then
\[
 \rho^*(Y-\rho_w)=0,\qquad
 \|Y-\rho_v\|_2^2=\|Y-\rho_w\|_2^2+G_\kappa(v-w,v-w).
\]
Thus $w$ is the unique deterministic direction whose score best
approximates $Y$. To integrate a direction depending on the
welding we first close the gradient.

\subsection{Closability and the chain rule}\label{sec:1-4}
Until now the derivative has acted on functions defined pointwise.
We pass to $L^p(\nu)$ by testing each derivative against a
cylinder.

\passage{sub:1-4-1}

\label{bk:03}
Fix a finite real horizontal field $v$ and set
$T_vG=\rho_v G-D_vG$ for $G\in\cC$. We shall use the following
form of integration by parts.
\begin{lemma}\label{new:trans}
If $F,G\in\cC$, then
\begin{equation}\label{fd:transpose}
 \E_\nu[G D_vF]=\E_\nu[F T_vG].
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{fd:ibp} to $FG$ and subtract $\E_\nu[F D_vG]$.
\end{proof}

For $v\in H$ Fourier truncation gives the same identity in the
$L^2$ pairing. When $v$ is a finite horizontal field we have
$T_vG\in L^\infty(\nu)$ by \eqref{fd:mode} and the coefficient
bounds. In particular we may test convergence in $L^1$.

Throughout the next proposition $1\le p<\infty$ and $p'$ denotes
the conjugate exponent, with $1'=\infty$.

\begin{proposition}\label{fd:closure}
The operator $D$ on $\cC$ is well defined on equivalence classes
and is closable from $L^p(\nu)$ to $L^p(\nu;H)$. Its closures
agree on the intersections of their domains.
\end{proposition}
\begin{proof}
Let $F_n\in\cC$ satisfy $F_n\to0$ in $L^p(\nu)$ and
$DF_n\to Y$ in $L^p(\nu;H)$. For $G\in\cC$ and a finite horizontal field $v$
we have
\[
 \left|\E_\nu\langle Y,Gv\rangle_H\right|
 \le \|Y-DF_n\|_p\|Gv\|_{p'}+\|F_n\|_p\|T_vG\|_{p'} .
\]
Both terms tend to zero. For each $j$ the finite signed
measure $\langle Y,e_j\rangle_H\,\nu$ therefore vanishes on the
generating algebra of cylinders. The bounded monotone class
theorem gives $\langle Y,e_j\rangle_H=0$ almost surely.
The frame is countable, so $Y=0$ almost surely. Applying this
argument to a constant sequence of copies of a null cylinder
also proves that $D$ is well defined on equivalence classes.
If $q>p$, graph convergence for $q$ implies
graph convergence for $p$, since $\nu$ is a probability measure.
\end{proof}

\begin{definition}\label{new:closed}
The response derivative in $L^p$ is the closure of $D$ on $\cC$.
We continue to write $D$ for this operator. The domain is the
completion of $\cC$ in the norm
\[
 \big(\E_\nu|F|^p+\E_\nu|DF|_H^p\big)^{1/p}.
\]
An unqualified domain or adjoint will refer to $p=2$.
\end{definition}

\passage{sub:1-4-2}

Fix $1\le p<\infty$. Let $F=(F_1,\ldots,F_m)$ have components in
the domain of $D$ in $L^p$ and let $\phi\in C^1(\R^m)$ have
bounded first derivatives.
\begin{proposition}\label{fd:chain}
The random variable $\phi(F)$ belongs to the same domain and
\[
 D\phi(F)=\sum_{i=1}^m(\partial_i\phi)(F)DF_i .
\]
Moreover, if $U,V$ belong to this domain, then
$\mathbf1_{\{U=V\}}(DU-DV)=0$ $\nu$-almost surely.
\end{proposition}
\begin{proof}
For cylinders choose a box containing their ranges in its interior.
Mollification and cutoff give smooth functions converging to $\phi$
in $C^1$ on the box. The ordinary chain rule and closedness give
the formula for cylinders. For graph approximants $F_{i,n}$ select a subsequence
converging almost surely in every component. Writing $F_n$ and $F$
for the tuples, we have
\begin{align*}
 \|(\partial_i\phi)(F_n)DF_{i,n}-(\partial_i\phi)(F)DF_i\|_p
 &\le\|\partial_i\phi\|_\infty\|DF_{i,n}-DF_i\|_p\\
 &\quad+\|((\partial_i\phi)(F_n)-(\partial_i\phi)(F))DF_i\|_p
     \longrightarrow0
\end{align*}
by dominated convergence. Lipschitz continuity gives convergence
of the functions. Closedness proves the chain rule.
For locality take $\chi\in C_c^\infty(\R)$ equal to the identity
near zero. As $\epsilon\downarrow0$,
\[
 \epsilon\chi((U-V)/\epsilon)\longrightarrow0,\qquad
 \chi'((U-V)/\epsilon)D(U-V)
       \longrightarrow\mathbf1_{\{U=V\}}D(U-V)
\]
in the respective $L^p$ spaces. Apply closedness once more.
\end{proof}

For bounded functions in the domain the product rule follows
by applying the chain rule to a cutoff of the product. If $G$
is a cylinder, no bound on $F$ is needed. In fact, on cylinders
\[
 \|D(FG)\|_p\le\|G\|_\infty\|DF\|_p+
                       \|\,|DG|_H\,\|_\infty\|F\|_p .
\]
Thus multiplication by $G$ is continuous for the graph norm
and $D(FG)=GDF+FDG$ by approximation.

\begin{corollary}\label{new:plus}
Let $F$ belong to the $L^p$ domain of $D$, $1\le p<\infty$.
For $a\in\R$, $(F-a)^+$ belongs to this domain and
\[
 D(F-a)^+=\mathbf1_{\{F>a\}}DF .
\]
\end{corollary}
\begin{proof}
Set $\phi_\epsilon(x)=(x+\sqrt{x^2+\epsilon^2})/2$.
The error in replacing $x^+$ by $\phi_\epsilon(x)$ is at
most $\epsilon/2$. Also $0\le\phi_\epsilon'\le1$ and
$\phi_\epsilon'(x)\to\mathbf1_{\{x>0\}}$ off the origin. By
Proposition~\ref{fd:chain}, $DF=0$ on $\{F=a\}$. Consequently
\[
 \int|\phi_\epsilon'(F-a)-\mathbf1_{\{F>a\}}|^p
             |DF|_H^p\,\dd\nu\longrightarrow0 .
\]
Apply the chain rule and closedness.
\end{proof}

The value assigned to the derivative of $x^+$ at zero is
immaterial here. In the second order change of variables
formula the same singularity gives rise to local time
(Section~\ref{sub:12-4-3}).
\section{The divergence operator}\label{unit:1.3}\label{sec:1-5}

For $F\in\Dom D$ and $v\in H$ we have
\[
 \E_\nu\langle DF,v\rangle_H=\E_\nu[F\rho_v].
\]
Can we replace $v$ by a random field? For a field of the form
$Gv$, with $G$ a cylinder, we can apply this identity to $FG$.
The product rule gives
\[
 \E_\nu\langle DF,Gv\rangle_H=\E_\nu[F(G\rho_v-D_vG)].
\]
We take the existence of such a representation as the definition
of the domain of the divergence.

\subsection{Duality, constant directions and the product rule}\label{sub:1-5-1}

\begin{definition}\label{new:div}
A field $u\in L^2(\nu;H)$ belongs to $\Dom\delta$ if there is a
constant $c$ such that
\[
 |\E_\nu\langle DF,u\rangle_H|\le c\|F\|_2,\qquad F\in\cC.
\]
Its divergence $\delta u$ is the unique element of $L^2(\nu)$
satisfying
\[
 \E_\nu[F\delta u]=\E_\nu\langle DF,u\rangle_H,\qquad F\in\Dom D .
\]
\end{definition}
The bounded functional on $\cC$ extends uniquely to $L^2(\nu)$
by Lemma~\ref{fd:dense}. The Riesz representation theorem gives
$\delta u$ and graph approximation gives the identity on $\Dom D$.
Thus $\delta=D^*$ is closed. Taking $F=1$ yields
$\E_\nu[\delta u]=0$.

\begin{proposition}\label{new:product}
If $v\in H$, $G\in\cC$ and $u\in\Dom\delta$, then
$v,Gu\in\Dom\delta$ and
\begin{align}
 \delta v&=\rho_v,\label{fd:const}\\
 \delta(Gu)&=G\delta u-\langle DG,u\rangle_H.\label{fd:prod}
\end{align}
\end{proposition}
\begin{proof}
The first equality follows from Theorem~\ref{fd:response}.
For the second, take $F\in\cC$ and use duality with $FG$ to obtain
\[
 \E_\nu\langle DF,Gu\rangle_H
 =\E_\nu\langle D(FG),u\rangle_H-\E_\nu[F\langle DG,u\rangle_H]
 =\E_\nu[F(G\delta u-\langle DG,u\rangle_H)].
\]
$G\delta u-\langle DG,u\rangle_H$ belongs to $L^2(\nu)$ by \eqref{fd:mode}.
\end{proof}

\begin{example}\label{new:firstint}
For a smooth horizontal $v$,
\[
 \delta(J_{a,b}v)=J_{a,b}\rho_v+J_{(av)',b}.
\]
The two terms on the right have opposite expectations. For a sum
of elementary fields the same calculation gives
\[
 \delta\left(\sum_{j=1}^n G_j e_j\right)
       =\sum_{j=1}^n(\rho_{e_j}G_j-D_jG_j),\qquad G_j\in\cC ,
\]
where the real modes have been enumerated in any order.
\end{example}

Suppose now that $G\in\Dom D\cap L^\infty(\nu)$,
$u\in\Dom\delta$ and $\langle DG,u\rangle_H\in L^2(\nu)$.
For every $F\in\cC$ the product $FG$ belongs to $\Dom D$
by Proposition~\ref{fd:chain}. The preceding proof applies
without change and yields \eqref{fd:prod}.

\subsection{Weak gradients and the three missing modes}\label{sub:1-5-2}

Let $\delta_0$ be the restriction of $\delta$ to finite sums
of $G e_j$ with $G\in\cC$. The maximal gradient is $\delta_0^*$.
It contains $D$ by \eqref{fd:transpose}. The converse, which
requires simultaneous approximation in all directions, is
\cite[Proposition 3.7]{U}. Thus for $F\in L^2(\nu)$ and
$Y\in L^2(\nu;H)$ we can use
\begin{equation}\label{fd:weak}
 F\in\Dom D,\quad DF=Y\quad\Longleftrightarrow\quad
 \E_\nu[G\langle Y,e_j\rangle_H]=\E_\nu[F T_{e_j}G]
       \quad(\text{all }j,\ G\in\cC),
\end{equation}
where $j$ runs over the real basis. Taking adjoints gives
$\overline{\delta_0}=\delta$. Hence for each $u\in\Dom\delta$
there are finite cylinder fields $u_n$ with
$\|u_n-u\|_2+\|\delta u_n-\delta u\|_2\to0$.

The weak characterization uses only horizontal directions.
To differentiate in the directions produced by their brackets,
we adjoin $1,\cos x,\sin x$ as orthonormal vectors perpendicular
to $H$ and denote the enlarged real Hilbert space by $\HH$.
The squared norms of $l_n$ in the complexification are
\[
 \omega_0=1,\qquad\omega_{\pm1}=2,\qquad
 \omega_n=d_{|n|}\quad(|n|\ge2).
\]
Right rotation has score zero. The other two scores are
$\rho_{\cos}=\operatorname{Im}t_1$ and
$\rho_{\sin}=\operatorname{Re}t_1$ by \cite[Lemma 3.1]{U}.
To see how these scores arise, write $\partial_m=D_{l_m}$.
From \eqref{fd:positive} we have $L_3t_2=0$ and $L_2t_3=5t_1$.
Indeed the coefficient of $z$ in \eqref{fd:stress} is
\[
 t_3=24\alpha_\kappa(a_3-2a_1a_2+a_1^3)+6a_3-2a_1a_2 .
\]
Twice applying \eqref{fd:ibp} and using the bracket gives
\begin{align*}
 5\ii\,\E_\nu\partial_1 F
 &=\E_\nu\big[[\partial_3,\partial_{-2}]F\big]\\
 &=\E_\nu[F(\partial_3\rho_{l_{-2}}-\partial_{-2}\rho_{l_3})]
 =-5\E_\nu[F\overline{t_1}],\qquad F\in\cC .
\end{align*}
Conjugation gives the other complex mode. Taking real combinations
yields the stated scores, both bounded since $t_1=2a_1$.
Equation \eqref{fd:transpose} on the enlarged frame therefore gives a closed full gradient $\widehat D$
by the same proof as Proposition~\ref{fd:closure}. Let
$\widehat\delta=\widehat D^*$ in $L^2$. On the scalar graph,
\begin{equation}\label{fd:full}
 \Dom\widehat D\subset\Dom D,\qquad
 D|_{\Dom\widehat D}=P_H\widehat D .
\end{equation}
If $u\in L^2(\nu;H)$, then on $\cC$ we have
$\langle\widehat DF,u\rangle_{\HH}=\langle DF,u\rangle_H$.
As $\cC$ is a core for both gradients, the same boundedness
test defines both divergences on horizontal fields. Thus
\[
 \Dom\widehat\delta\cap L^2(\nu;H)=\Dom\delta,\qquad
 \widehat\delta u=\delta u\quad(u\in\Dom\delta).
\]

To apply \eqref{fd:weak} to an inverse point we need to
differentiate the expectation of a function outside $\cC$.
The likelihood of a finite deformation will permit this step.
\section{Transformations of the welding law}\label{ch:02}

We now integrate the infinitesimal change of law along a flow.
The resulting density allows us to follow an equivalence class
of functions along almost every orbit. We shall use this fact to
characterize the domain of a directional derivative and to allow
the time of the deformation to depend on the welding.

\subsection{Deterministic changes of coordinates}\label{sec:2-1}
\label{bk:04}

To compute the likelihood at a prescribed welding we follow
the flow backwards from that welding. This accounts for the
minus sign in the time argument below.

\passage{sub:2-1-1}

Fix a real finite horizontal Fourier field $v$. Write
$R_t^v h=h\circ\psi_t^v$ and $\nu_t=(R_t^v)_*\nu$ on the
uncompleted evaluation sigma-field. In this subsection $t$ is a
deformation parameter. Let $M$ be the supremum of $|\rho_v|$
in \eqref{fd:rho} over removable weldings. The coefficient
bounds of Section~\ref{sub:1-3-2} give $M<\infty$. Choose a
measurable representative bounded everywhere by $M$ and put
\[
 b_t(h)=\rho_v(R_{-t}^v h),\qquad
 \ell_t(h)=\int_0^t b_s(h)\,\dd s,\qquad r_t(h)=e^{\ell_t(h)} .
\]

\begin{theorem}\label{fd:likelihood}
For $s,t\in\R$, $\nu_t\sim\nu$ and
\begin{align}
 \frac{\dd\nu_t}{\dd\nu}&=r_t,\qquad
 e^{-M|t|}\le r_t\le e^{M|t|},&
 r_{s+t}&=r_s(r_t\circ R_{-s}^v).\label{fd:flowlaw}
\end{align}
As $t\to0$,
\begin{align}
 \|\sqrt{r_t}-1-\tfrac12 t\rho_v\|_2&=O_v(t^2),&
 \|r_t-1-t\rho_v\|_\infty&=O_v(t^2).\label{fd:qm}
\end{align}
\end{theorem}
\begin{proof}
For $F\in\cC$ the flow commutes with its own derivative.
Applying \eqref{fd:ibp} to $F\circ R_t^v$ gives
\[
 \frac{\dd}{\dd t}\nu_t(F)=
 \E_\nu[D_v(F\circ R_t^v)]=
 \E_\nu[\rho_v\, (F\circ R_t^v)]=\nu_t(b_t F).
\]
Differentiation is justified by the bounded derivative of $F$ along the flow.
Integrate in $t$. The algebra generates the
uncompleted evaluation sigma-field, so the bounded monotone
class theorem gives
\begin{equation}\label{fd:measeq}
 \nu_t(F)=\nu(F)+\int_0^t\nu_s(b_sF)\,\dd s
\end{equation}
for every bounded measurable $F$ there. Since $b$ is bounded
and jointly measurable, $r_t(h)$ is absolutely continuous in $t$
with derivative $r_t(h)b_t(h)$ almost everywhere. Thus $r_t\nu$
satisfies the same equation by Fubini.
Put $\Delta_t=\nu_t-r_t\nu$. For $|t|\le T$,
\[
 \Delta_t(F)=\int_0^t\Delta_s(b_sF)\,\dd s,\qquad
 |\Delta_t(F)|\le (1+e^{MT})\sup_h|F(h)|.
\]
Iterating the integral identity $k$ times yields
\[
 |\Delta_t(F)|\le (1+e^{MT})\sup_h|F(h)|\,
             \frac{(M|t|)^k}{k!}\longrightarrow0 .
\]
This proves the density formula, which then extends to the
completion by equivalence. Split the integral for $\ell_{s+t}$
at $s$ to get the cocycle.

The coefficient formula on removable weldings has bounded
difference quotients near zero by \cite[Lemma 4.3]{C}.
These weldings are preserved by the flow. By equivalence, at
each fixed $s$ the same estimate holds for the chosen versions,
$\|b_s-\rho_v\|_\infty\le C_v|s|$ near zero. Integration gives
$\|\ell_t-t\rho_v\|_\infty=O_v(t^2)$.
Taylor expansion of the two exponentials proves \eqref{fd:qm}.
\end{proof}

\begin{corollary}\label{new:hellinger}
For any finite real horizontal field $v$,
\[
 \lim_{t\to0}\frac{4}{t^2}\int(\sqrt{r_t}-1)^2\,\dd\nu
       =\|\rho_v\|_2^2.
\]
\end{corollary}
\begin{proof}
By \eqref{fd:qm}, $2(\sqrt{r_t}-1)/t\to\rho_v$ in $L^2(\nu)$.
\end{proof}
In view of \eqref{fd:scorebound} this limit defines a squared
norm equivalent to $|v|_H^2$.

\passage{sub:2-1-2}

For a circle diffeomorphism $\Phi$ write $R_\Phi h=h\circ\Phi$.
Given finite horizontal Fourier fields $v_1,\ldots,v_m$ and
real times $t_1,\ldots,t_m$, put
$\Phi_0=\id$, $\Phi_j=\Phi_{j-1}\circ\psi_{t_j}^{v_j}$,
$\Phi=\Phi_m$ and $t=(t_1,\ldots,t_m)$. Write $r_\Phi$ for
the density of $(R_\Phi)_*\nu$ with respect to $\nu$.

For the increment along the forward orbit we use the pointwise
coefficient formula for $\rho_{v_j}$ on removable weldings.
It gives the same integrated score almost surely. Indeed, by
equivalence the formula agrees with the chosen version at every
rational flow time on a common set of full measure. Along each
such orbit the coefficient formula is continuous, so dyadic
approximation gives a jointly measurable version agreeing at
each fixed time almost surely. Fubini then gives equality of the
integrals. Define
\[
 B_\Phi(h)=\sum_{j=1}^m
    \int_0^{t_j}\rho_{v_j}
          (h\circ\Phi_{j-1}\circ\psi_s^{v_j})\,\dd s .
\]

Let $\Psi$ be a second composition of this kind.

\begin{proposition}\label{fd:prodflow}
For $\nu$-almost every $h$,
\begin{align*}
 \log r_\Phi(h)&=B_\Phi(h\circ\Phi^{-1}),\\
 B_{\Phi\circ\Psi}(h)&=B_\Phi(h)+B_\Psi(h\circ\Phi).
\end{align*}
For a fixed list of fields, as $|t|\to0$ in $\R^m$,
\[
 \left\|\log r_\Phi
       -\sum_{i=1}^m t_i\rho_{v_i}\right\|_\infty=O(|t|^2).
\]
\end{proposition}
\begin{proof}
For one factor,
\[
 \ell_t(R_t^v h)=\int_0^t\rho_v(R_{t-s}^v h)\,\dd s
               =\int_0^t\rho_v(R_s^v h)\,\dd s .
\]
Since $R_{\Phi\circ\Psi}=R_\Psi R_\Phi$, a change of variables
gives $r_{\Phi\circ\Psi}=r_\Psi(r_\Phi\circ R_{\Psi^{-1}})$.
Induction proves both identities. Equivalence of the measures
makes $B_\Phi$ independent, up to null sets, of the factorization.

Each coefficient score changes by at most $C|s|$ along any of
the finitely many flows at small time $s$ \cite[Lemma 4.3]{C}.
In $B_\Phi(h\circ\Phi^{-1})$ the $i$th integrand is obtained
by undoing the factors $m,\ldots,i+1$ and flowing for time
$s-t_i$ in direction $v_i$. Hence the error is bounded by
\[
 C\sum_{i=1}^m |t_i|\left(|t_i|+\sum_{j>i}|t_j|\right)
       \le C m |t|^2 .
\]
\end{proof}

We can interpret the increment $B_\Phi$ even when the action
itself is infinite. For a smooth welding $h$ use the normalization
\eqref{fd:normal} and put
\[
 g_h'(\infty)=\lim_{z\to\infty}g_h(z)/z,\qquad
 k(h)=\log|g_h'(\infty)|.
\]
With $\dd A$ denoting planar area, define
\[
 S_1(h)=\int_{\mathbb D}|f_h''/f_h'|^2\,\dd A+
        \int_{\mathbb D^*}|g_h''/g_h'|^2\,\dd A-4\pi k(h),
 \qquad H_\kappa(h)=\frac{c_{\rm L}}{24\pi}S_1(h)+2k(h).
\]
The extension theorem \cite[Theorem 1.3]{C} states that for
every removable welding $h$ and analytic weldings $h_N$ with
$a_j(h_N)\to a_j(h)$ for each $j$,
\[
 B_\Phi(h)=\lim_{N\to\infty}
       \big(H_\kappa(h_N\circ\Phi)-H_\kappa(h_N)\big).
\]
One such approximation uses $f_h(rz)/r$ as $r\uparrow1$.
Thus the likelihood uses the limit of the difference itself.
This formula also makes the independence of the factorization pointwise.

\passage{sub:2-1-3}

On real or complex $L^2(\nu)$ put
\[
 U_t F=\sqrt{r_t}\,(F\circ R_{-t}^v).
\]
Write $K_v F$ for the strong limit of $(U_tF-F)/t$ at zero
whenever it exists.

\begin{proposition}\label{fd:unitary}
$(U_t)_{t\in\R}$ is a strongly continuous unitary group with
\[
 K_vF=-D_vF+\tfrac12\rho_v F,\qquad F\in\cC .
\]
For real cylinders $F,G$,
$\langle K_vF,G\rangle_2=-\langle F,K_vG\rangle_2$.
\end{proposition}
\begin{proof}
The cocycle gives the group law and the change of variables yields
\[
 \|U_tF\|_2^2=\int |F\circ R_{-t}^v|^2\,\dd\nu_t=\|F\|_2^2 .
\]
For cylinders the bounded flow derivative and \eqref{fd:qm}
give the asserted difference quotient in $L^2$. Density and
isometry give strong continuity on all of $L^2$. Differentiate
the invariant pairing at zero.
\end{proof}

Removing the square root of the density leaves the composition
operator. Its generator will give a description of the domain
of a single directional derivative.

\subsection{Differentiation along orbits}\label{sec:2-2}
Equivalence of the transformed laws allows us to evaluate an
$L^p$ function along a flow. We first do this for a point
observation and then characterize the closed directional
derivative by absolute continuity on almost every orbit.

\passage{sub:2-2-1}

For fixed $z\in\T$ recall that $q_z(h)=h^{-1}(z)$ and that
$k_x$ represents evaluation at $x$ in $H$. We now justify the
calculation following Definition~\ref{new:response} and determine
its exact domain. Write $W^{1,2}(\T)$ for the space of periodic
$L^2(\lambda)$ functions with distributional derivative in
$L^2(\lambda)$.

\begin{proposition}\label{fd:point}
If $\phi\in L^2(\lambda)$, then
\[
 \phi(q_z)\in\Dom D\quad\Longleftrightarrow\quad
                  \phi\in W^{1,2}(\T).
\]
In this case
\[
 D\phi(q_z)=-\phi'(q_z)k_{q_z},\qquad
 \E_\nu|D\phi(q_z)|_H^2=\tfrac12\int_\T|\phi'|^2\,\dd\lambda .
\]
\end{proposition}
\begin{proof}
First let $\phi$ be smooth. Fix $G\in\cC$ and a horizontal
basis field $v$.
For $U=\phi(q_z)G$ the change of law of
Theorem~\ref{fd:likelihood} gives
\[
 \E_\nu\!\left[\frac{U\circ R_t^v-U}{t}\right]
        =\E_\nu\!\left[U\frac{r_t-1}{t}\right].
\]
The left quotient is uniformly bounded and converges pointwise
by the inverse flow formula. On the right \eqref{fd:qm} gives
convergence of $(r_t-1)/t$ in $L^\infty(\nu)$. Thus
\[
 -\E_\nu[G\phi'(q_z)v(q_z)]
     =\E_\nu[\phi(q_z)(G\rho_v-D_vG)].
\]
By \eqref{fd:weak}, $D\phi(q_z)=-\phi'(q_z)k_{q_z}$. Since
$|k_x|_H^2=1/2$ and $q_z$ has law $\lambda$, this gives the energy
identity. Periodic mollification and closedness prove sufficiency.

For necessity, first take $G=1$ in the preceding computation.
Integration by parts on the circle gives
\[
 \E_\nu[\rho_v\mid q_z]=v'(q_z).
\]
Now suppose $F=\phi(q_z)\in\Dom D$. Put
$y_v(q_z)=\E_\nu[\langle DF,v\rangle_H\mid q_z]$.
For any smooth periodic $a$, $\delta(a(q_z)v)=
a(q_z)\rho_v+a'(q_z)v(q_z)$ by \eqref{fd:prod}. Hence
\[
 \int_\T a\,y_v\,\dd\lambda
 =\E_\nu[F\delta(a(q_z)v)]=\int_\T\phi(av)'\,\dd\lambda .
\]
For $\tau=c,s$ let $v_\tau=e_{2,\tau}$ and take $a=bv_\tau$
with $b$ smooth. Adding the identities and using
$\sum_\tau v_\tau^2=2/d_2$ yields
\[
 \int_\T\phi b'\,\dd\lambda
 =\frac{d_2}{2}\int_\T b\sum_\tau v_\tau y_{v_\tau}\,\dd\lambda .
\]
The multiplier of $b$ is in $L^2(\lambda)$, proving necessity.
\end{proof}

The formula for the energy is one-dimensional. For several
points it becomes a matrix of the kernel in \eqref{fd:kernel}.
Chapter~\ref{pt:III} will relate its smallest eigenvalue to
regularity of the joint law.

\begin{example}\label{new:inverse-div}
For $v\in H$ and $\phi\in W^{1,2}(\T)$ we have
\[
 \delta(\phi(q_z)v)=\phi(q_z)\rho_v+\phi'(q_z)v(q_z).
\]
In fact $\phi$ has a bounded representative and
$|v(q_z)|\le |v|_H/\sqrt2$, so \eqref{fd:prod} applies.
Taking expectations and integrating by parts gives
$\E_\nu[\rho_v\mid q_z]=v'(q_z)$ for every $v\in H$.
Here $v'\in L^2(\lambda)$ since $n^2/d_n$ is bounded for $n\ge2$.
\end{example}

\passage{sub:2-2-2}
\label{rx:ch}

For the inverse point, a pointwise derivative gave a weak
derivative. We now prove a converse along any one finite
horizontal direction.

Use measurable representatives on the state space before completion.
Fix a real finite horizontal field $v$. Abbreviate $R_t^v$ to $R_t$
through the end of Section~\ref{sec:2-3}. Here $R_t$ acts on
weldings. Put $C_tF=F\circ R_t$ and $M=\|\rho_v\|_\infty$.
Use a version of $\rho_v$ bounded everywhere by $M$.
By equivalence of the translated laws and Fubini, this change
preserves $\ell_t$ on a common set of full measure for every $t$.
Let $1\le p<\infty$. Transposition against cylinders proves
closability of $D_v$ by the scalar argument of
Proposition~\ref{fd:closure}. Write $D_{v,p}$ for its closure.

Fix $F,Y\in L^p(\nu)$.
\begin{theorem}\label{rx:acl}
The following conditions are equivalent.
\begin{align*}
 \text{\rm (i)}\quad &F\in\Dom D_{v,p},\quad D_{v,p}F=Y,\\
 \text{\rm (ii)}\quad &\E_\nu[G Y]=\E_\nu[F T_v G]\qquad(G\in\cC),\\
 \text{\rm (iii)}\quad &C_t F-F=\int_0^t C_sY\,\dd s\quad\text{in }L^p(\nu)
                    \qquad(t\in\R).
\end{align*}
When these conditions hold, there is a representative $\widetilde F$ for which, on an
invariant set of full measure, simultaneously for $s,t\in\R$,
\[
 \widetilde F(R_t h)-\widetilde F(R_s h)=\int_s^tY(R_r h)\,\dd r .
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{fd:likelihood}, $\|C_t\|_{p\to p}\le e^{M|t|/p}$.
Continuity on cylinders gives strong continuity by density. Moreover
\[
 C_tJ_{a,b}=J_{(a\circ\psi_{-t}^v)(\psi_{-t}^v)',b}.
\]
Thus $C_t\cC\subset\cC$ and $D_v C_tG=C_tD_vG$ there.
Transposition gives (i) $\Rightarrow$ (ii).

Suppose (ii) holds. Put $B_tF=r_t C_{-t}F$. A change of variables
followed by (ii) with test $C_tG$ gives
\begin{align*}
 \frac{\dd}{\dd t}\E_\nu[G B_t F]
   &=\frac{\dd}{\dd t}\E_\nu[F C_tG]=\E_\nu[F D_v C_tG]\\
   &=\E_\nu[(\rho_v F-Y) C_tG]=\E_\nu[G B_t(\rho_v F-Y)] .
\end{align*}
Both $B_t$ and $C_t$ are strongly continuous on $L^p$,
since $\|r_t-1\|_\infty\le e^{M|t|}-1$. Integrate the scalar identity. Cylinders separate $L^1(\nu)$
by the monotone class theorem, so the first equality below holds
as an identity of $L^p$ functions. Consequently
\begin{align*}
 B_tF-F&=\int_0^t B_s(\rho_v F-Y)\,\dd s,\\
 \frac{C_{-t}F-F}{t}&=
 r_t^{-1}\frac{B_tF-F}{t}+\frac{r_t^{-1}-1}{t}F
 \longrightarrow -Y
\end{align*}
in $L^p$ by \eqref{fd:qm}. The group identity gives
$(C_tF)'=C_tY$ in $L^p$ and hence (iii).

Assume (iii). For a smooth compactly supported approximate
identity $\eta_\epsilon$ put $S_\epsilon F=\int\eta_\epsilon(t) C_tF\,\dd t$.
By (iii), integration by parts in $t$ gives
$S_\epsilon Y=-\int\eta_\epsilon'(t)C_tF\,\dd t$.
If $F_n\in\cC$ tends to $F$ in $L^p$, then
\[
 (S_\epsilon F_n,D_{v,p} S_\epsilon F_n)
 \longrightarrow
 \left(S_\epsilon F,-\int\eta_\epsilon'(t) C_t F\,\dd t\right)
 =(S_\epsilon F,S_\epsilon Y).
\]
The pairs on the left are graph limits of Riemann sums by invariance
of the core. Since $(S_\epsilon F,S_\epsilon Y)\to(F,Y)$ in
$L^p\times L^p$, closedness gives (i).

It remains to choose one representative for every time on
the orbit. By Fubini, $F(R_\cdot h),Y(R_\cdot h)\in L^1_{\rm loc}(\R)$
and $F(R_t h)=F(h)+\int_0^t Y(R_r h)\,\dd r$ for almost every
$t$, for almost every $h$. Retain the set on which both functions
are locally integrable and
\[
 \int_\R (F(R_t h)\varphi'(t)+Y(R_t h)\varphi(t))\,\dd t=0
 \qquad(\varphi\in C_c^\infty(\R)).
\]
This set has full measure, is invariant by translation and is
measurable by a countable choice of tests dense in the $C^1$
norm on each compact interval. On it put
\[
 \widetilde F(h)=\lim_{n\to\infty}n\int_0^{1/n}F(R_r h)\,\dd r .
\]
At every translated origin the limit equals the value of the
absolutely continuous representative there. Strong continuity
gives convergence of the averages to $F$ in $L^p$, proving the
claim.
\end{proof}

For $F\in L^p(\nu)$ and $Y\in L^p(\nu;H)$, write $Y_j=\langle Y,e_j\rangle_H$. The weak gradient identities
\[
 \E_\nu[G Y_j]=\E_\nu[F T_{e_j}G]\qquad(\text{every }j,\ G\in\cC)
\]
are equivalent to absolute continuity on almost every orbit of
each basis flow with derivatives $Y_j$ along that flow. One
may choose a representative separately for each flow.
At $p=2$ the simultaneous graph assertion follows from
\eqref{fd:weak}.

For a random multiple of one fixed field the domain of the
divergence can now be determined exactly. Compare the formula
for a deterministic direction in \cite[Proposition 1.3.4]{N}.

\begin{corollary}\label{new:rankone}
Let $v$ be a finite real horizontal field and $G\in L^2(\nu)$. Then
\[
 Gv\in\Dom\delta\quad\Longleftrightarrow\quad G\in\Dom D_{v,2}.
\]
On this domain $\delta(Gv)=G\rho_v-D_{v,2}G$.
\end{corollary}
\begin{proof}
Since $\rho_v$ is bounded, $G\rho_v\in L^2(\nu)$. For $Z\in L^2(\nu)$
and $F\in\cC$,
\[
 \E_\nu[FZ]-\E_\nu\langle DF,Gv\rangle_H
    =\E_\nu[G T_vF]-\E_\nu[F(G\rho_v-Z)] .
\]
The left side vanishes for every $F$ precisely when
$Gv\in\Dom\delta$ and $\delta(Gv)=Z$. Apply
Theorem~\ref{rx:acl} to the right side.
\end{proof}

\subsection{Random changes of coordinates}\label{sec:2-3}
Replacing $t$ by a function of the welding changes the speed
along an orbit. We first keep the direction fixed. Products of
the resulting transformations will allow us to vary the direction.

\passage{sub:2-3-1}

Fix $1\le p<\infty$. Let $a\in\Dom D_{v,p}$ be real and suppose that
\[
 |a|\le b,\qquad 0<c\le 1+D_{v,p}a\le C<\infty .
\]
Use the orbit representative from Theorem~\ref{rx:acl}.
By quasi-invariance and Fubini, on almost every orbit both bounds
hold for almost every time on all intervals $[-n,n]$, $n\ge1$.
This condition is invariant under translation of the time origin.
Continuity extends the bound on $a$ to every time. On an
invariant set of full measure define
\[
 T h=R_{a(h)}h,\qquad p_y(t)=t-a(R_{-t}y),\qquad J=1+D_{v,p}a .
\]
For $s<t$,
\[
 c(t-s)\le p_y(t)-p_y(s)=\int_s^t J(R_{-r}y)\,\dd r\le C(t-s).
\]
Consequently $p_y$ has a unique zero $\tau(y)\in[-b,b]$,
measurable by rational approximation. Put $S y=R_{-\tau(y)}y$
and use the continuous version of $t\mapsto r_t(y)$ in
\eqref{fd:flowlaw}.

\begin{theorem}\label{rx:change}
The maps $T$ and $S$ are inverses modulo $\nu$-null sets and
\begin{equation}\label{rx:jac}
 \frac{\dd T_*\nu}{\dd\nu}(y)
 =\frac{r_{\tau(y)}(y)}{1+(D_{v,p}a)(S y)}
 \in [e^{-Mb}/C,e^{Mb}/c]\quad\text{almost everywhere}.
\end{equation}
\end{theorem}
\begin{proof}
Since $p_{Th}(a(h))=0$ and $a(Sy)=\tau(y)$, we have $STh=h$
and $TSy=y$. For bounded continuous $G$, choose nonnegative
$\eta_\epsilon$ supported in $[-\epsilon,\epsilon]$ with integral
one. Changing variables at deterministic $t$ gives
\begin{align*}
 &\int_\R\E_\nu[G(R_t h)J(h)\eta_\epsilon(t-a(h))]\,\dd t\\
 &\qquad=\E_\nu\left[G(y)\int_\R r_t(y)J(R_{-t}y)
               \eta_\epsilon(t-a(R_{-t}y))\,\dd t\right].
\end{align*}
The substitution $s=p_y(t)$ changes the inner integral into
\[
 \int_\R r_{p_y^{-1}(s)}(y)\eta_\epsilon(s)\,\dd s
            \longrightarrow r_{\tau(y)}(y).
\]
It is bounded by $e^{M(b+1)}$ for $\epsilon<1$, since
$|p_y^{-1}(s)|\le b+|s|$. The left side tends to
$\E_\nu[(G\circ T)J]$ by continuity and bounded convergence.
Consequently $T_*(J\nu)=r_\tau\nu$. In particular $T_*\nu$ and
$\nu$ are equivalent since $c\le J\le C$ and $r_\tau>0$.
Pushing this equivalence through $S$ gives $S_*\nu\sim\nu$.
Multiplication by
$1/(J\circ S)$ gives \eqref{rx:jac}, independently of the
representative of the weak derivative.
\end{proof}

For instance, $a=\epsilon\phi(q_z)$ with $\phi$ smooth and periodic
has $J=1-\epsilon v(q_z)\phi'(q_z)$, by following the inverse point.
More generally, for $a,D_{v,p}a$ bounded let $T_\epsilon h=R_{\epsilon a(h)}h$.
Then for every $1\le r<\infty$,
\begin{equation}\label{rx:inf}
 \frac1\epsilon\left(\frac{\dd(T_\epsilon)_*\nu}{\dd\nu}-1\right)
     \longrightarrow a\rho_v-D_{v,p}a\quad\text{in }L^r(\nu).
\end{equation}
Indeed $T_\epsilon^{-1}$ tends pointwise to the identity.
Both composition norms on $L^r$ are uniformly bounded for small
$\epsilon$ by \eqref{rx:jac} and its inverse. Approximation by
continuous bounded functions gives $g\circ T_\epsilon^{-1}\to g$ in $L^r$.
Use $\tau_\epsilon=\epsilon a\circ T_\epsilon^{-1}$ and
\[
 \left\|\sup_{|t|\le b|\epsilon|}|\log r_t-t\rho_v|\right\|_r
 \le\int_{-b|\epsilon|}^{b|\epsilon|}
         \|C_{-s}\rho_v-\rho_v\|_r\,\dd s=o(|\epsilon|).
\]
Put $S_\epsilon=T_\epsilon^{-1}$. Since the logarithm and
$\epsilon(D_{v,p}a)\circ S_\epsilon$ are uniformly $O(|\epsilon|)$,
expansion of \eqref{rx:jac} gives
\[
 \frac{r_{\tau_\epsilon}}{1+\epsilon(D_{v,p}a)\circ S_\epsilon}
 =1+\epsilon\big[(a\circ S_\epsilon)\rho_v-
                 (D_{v,p}a)\circ S_\epsilon\big]+o_{L^r}(|\epsilon|).
\]
The bounded pair $(a,D_{v,p}a)$ satisfies the weak identity in
Theorem~\ref{rx:acl} also at $p=2$. Hence the limit in
\eqref{rx:inf} is $\delta(av)$.

\passage{sub:2-3-2}

Different factors can act along different orbits. For the distance
$d_-(h,g)=d_\infty(h^{-1},g^{-1})$, let
$T_i h=h\circ\psi^{v_i}_{a_i(h)}$, with $v_i$ finite horizontal,
$a_i$ bounded and Lipschitz in $d_-$. Denote the two bounds by
$b_i,L_i$, respectively. Suppose $\eta_i=\|v_i\|_\infty L_i<1$.
Then
\[
 |a_i(R_t^{v_i}h)-a_i(h)|\le \eta_i|t|.
\]
For $G\in\cC$, changing variables and using \eqref{fd:qm} gives
\[
 |\E_\nu[a_i T_{v_i}G]|
 =\left|\lim_{t\to0}\E_\nu\left[
        G\,\frac{a_i\circ R_t^{v_i}-a_i}{t}\right]\right|
 \le \eta_i\|G\|_1 .
\]
The functional extends to $L^1(\nu)$ and thus has a representative
in $L^\infty(\nu)$. By Theorem~\ref{rx:acl}, $a_i\in\Dom D_{v_i,p}$
and $|D_{v_i,p}a_i|\le \eta_i$. Thus Theorem~\ref{rx:change} applies
with $c_i=1-\eta_i$ and $C_i=1+\eta_i$. Put
\[
 m_i=b_i\|v_i'\|_\infty,\quad M_i=\|\rho_{v_i}\|_\infty,\quad
 \gamma_i=M_i b_i-\log(1-\eta_i).
\]
The continuous $a_i$ agree with their orbit versions at all
times on almost every orbit by continuity and Fubini. Write $T^{[n]}=T_n\circ\cdots\circ T_1$ and let $r^{(i)}$
be the density in \eqref{rx:jac}.

Use the identity map for the empty composition and put
$r_n^*=\dd(T^{[n]})_*\nu/\dd\nu$.

\begin{proposition}\label{rx:word}
For $n\ge1$,
\[
 r_n^*
 =\prod_{i=1}^n r^{(i)}\circ (T_n\circ\cdots\circ T_{i+1})^{-1}.
\]
If $\sum_i(\gamma_i+\eta_i+m_i+b_i\|v_i\|_\infty)<\infty$, the $T^{[n]}$
converge pointwise to a homeomorphism $T^{[\infty]}$, with
\[
 e^{-\sum_i \gamma_i}\le\frac{\dd T^{[\infty]}_*\nu}{\dd\nu}\le e^{\sum_i \gamma_i}.
\]
Moreover, $\int G r_n^*\,\dd\nu\to\int G\circ T^{[\infty]}\,\dd\nu$
for all $G\in L^1(\nu)$.
\end{proposition}
\begin{proof}
The product follows by successive changes of variables. For each $y$ the map $t\mapsto a_i(R_{-t}^{v_i}y)$
has Lipschitz constant at most $\eta_i<1$. Its unique fixed
point gives the inverse at every $y$. Following
the inverse maps on the circle gives
\[
 \operatorname{Lip}_-(T_i)\le e^{m_i}+\eta_i,\qquad
 \operatorname{Lip}_-(T_i^{-1})\le e^{m_i}/(1-\eta_i).
\]
For the latter bound compare
$h^{-1}=\psi^{v_i}_{a_i(h)}\circ( T_i h)^{-1}$ at two inputs.
The products of these constants are bounded. The $d_-$ displacements
of $T_i$ and $T_i^{-1}$ are at most $b_i\|v_i\|_\infty$. Thus with $B=\sup_n\operatorname{Lip}_-((T^{[n]})^{-1})<\infty$,
\[
 \sup_h\{d_-(T^{[i]} h,T^{[i-1]}h)+
 d_-((T^{[i]})^{-1}h,(T^{[i-1]})^{-1}h)\}
 \le (1+B)b_i\|v_i\|_\infty .
\]
The two sequences are uniformly Cauchy in $d_-$. To see that
their limits are still weldings in the state space, let $U_n$
denote either sequence. For fixed $h$, write
$(U_nh)^{-1}=\xi_{n,h}\circ h^{-1}$ and put $K=\exp(\sum_i m_i)$.
The flow estimates imply
\[
 K^{-1}d(x,y)\le d(\xi_{n,h}(x),\xi_{n,h}(y))\le Kd(x,y)
\]
for angular distance $d$. The uniform limit is injective and
surjective, the latter by compactness and surjectivity of every
$\xi_{n,h}$. It has degree one by uniform convergence. Uniform
Lipschitz bounds on the compositions now pass both inverse identities
to the limit. The density bounds pass to nonnegative bounded
continuous tests by dominated convergence, hence to open sets
by monotone approximation and to all measurable sets by regularity.
The last assertion follows by $L^1(\nu)$ approximation with bounded
continuous functions and the common upper bound.
\end{proof}

\begin{example}
The random times can depend on all previous changes. For instance,
$a_i(h)=\epsilon_i\sin q_{z_i}(h)$ has $L_i\le|\epsilon_i|$ and
$|D_{v_i}a_i|\le|\epsilon_i|\|v_i\|_\infty$.
This gives changes in infinitely many directions by taking the
amplitudes summable with the weights in Proposition~\ref{rx:word}.
\end{example}
\section{The Dirichlet form and its semigroup}\label{unit:1.5}

So far the time parameter has described a prescribed deformation.
We shall introduce a different time parameter by constructing a
stationary process with marginal law $\nu$. How can one recover
the norm of the response derivative of a function from two
observations of this process at nearby times?

\subsection{The response energy}\label{sec:2-4}
The divergence gives the generator on cylinders. Its extension
is determined by the closed quadratic form of $D$.

\passage{sub:2-4-1}

For $F,G\in\Dom D$ put
\[
 \mathcal E(F,G)=\E_\nu\langle DF,DG\rangle_H,\qquad
 \mathcal E(F)=\mathcal E(F,F).
\]
A normal contraction is a map $\eta:\R\to\R$ with
$\eta(0)=0$ and $|\eta(x)-\eta(y)|\le|x-y|$.
\begin{proposition}\label{new:dir}
$(\mathcal E,\Dom D)$ is a conservative symmetric Dirichlet
form. For each normal contraction $\eta$ and $F\in\Dom D$,
\[
 \eta(F)\in\Dom D,\qquad \mathcal E(\eta(F))\le\mathcal E(F).
\]
\end{proposition}
\begin{proof}
The form is closed in the graph norm by construction. For
a nonnegative smooth mollifier $\chi_\epsilon$ of integral one
put $\eta_\epsilon=\chi_\epsilon*\eta-(\chi_\epsilon*\eta)(0)$.
Then $|\eta_\epsilon'|\le1$ and
$\|\eta_\epsilon-\eta\|_\infty\le C\epsilon$.
By Proposition~\ref{fd:chain},
\[
 \eta_\epsilon(F)\to\eta(F)\quad\text{in }L^2,\qquad
 \|D\eta_\epsilon(F)\|_2=\|\eta_\epsilon'(F)DF\|_2\le\|DF\|_2 .
\]
Take a weakly convergent subsequence of the gradients. The graph
of $D$ is weakly closed, so its limit is $D\eta(F)$. Lower
semicontinuity gives the inequality. Finally $1\in\cC$ and $D1=0$.
\end{proof}

\passage{sub:2-4-2}

\label{bk:05}
The gradient of a single average generally has infinitely many
nonzero components. To take its divergence we must sum the terms
in Example~\ref{new:firstint}. The estimate \eqref{fd:mode} will
control the terms containing the score.

Let
\[
 A=\delta D,\qquad
 \Dom A=\{F\in\Dom D:DF\in\Dom\delta\},\qquad
 L=-A,\qquad P_t=e^{-tA}\quad(t\ge0).
\]
The representation theorem for closed forms, or polar
decomposition of $D$, gives a nonnegative self-adjoint $A$ with
$\Dom A^{1/2}=\Dom D$ and $\|A^{1/2}F\|_2^2=\mathcal E(F)$.
For $F,G\in\Dom D$ set
$\Gamma(F,G)=\langle DF,DG\rangle_H$ and
$\Gamma(F)=\Gamma(F,F)$. Write $\rho_j=\rho_{e_j}$.

\begin{theorem}\label{fd:gen}
The algebra $\cC$ is contained in $\Dom A$. For $F,G\in\cC$,
\begin{align}
 LF&=\sum_j (D_j^2F-\rho_jD_jF),\label{fd:series}\\
 \sum_j\|D_j^2 F\|_\infty&<\infty,\qquad
 \sum_j\|\rho_jD_jF\|_2<\infty,\label{fd:sum}\\
 L(FG)&=F LG+G LF+2\Gamma(F,G).\label{fd:carre}
\end{align}
\end{theorem}
\begin{proof}
For $j=(n,\tau)$ put $e=e_j$. Apply \eqref{fd:stieltjes}
to the weight $(ae)'$ to obtain
\[
 \|D_j^2 J_{a,b}\|_\infty\le
 \|(ae)'e\|_\infty\int_\T|b'|\,\dd\lambda
 \le C_{a,b}\frac{1+n}{d_n}.
\]
The chain rule adds products of first derivatives, each bounded
by $C_F/d_n$ by \eqref{fd:mode}. Thus
\[
 \|D_j^2F\|_\infty\le C_F(1+n)/d_n,\qquad
 \|\rho_jD_jF\|_2\le C_F\sqrt{g_n/d_n}.
\]
Both series converge. Denote the right hand side of
\eqref{fd:series} by $Z$. For every cylinder $G$, integration
by parts and absolute convergence give
\[
 \E_\nu[G Z]=-\sum_j\E_\nu[D_jG\,D_jF]=-\mathcal E(F,G).
\]
Graph density extends the equality to $\Dom D$, which gives
$F\in\Dom A$ and $LF=Z$. Expanding each term for $FG$ proves
\eqref{fd:carre}.
\end{proof}

The stronger bound $LF\in L^\infty(\nu)$ on this core follows
from \cite[Theorem 1.2]{D}. The proof above uses only the
second moments of the scores. 

\begin{example}
For an averaged coordinate the principal term can be summed
explicitly. Since
$\sum_j e_j^2=1/2$ and $\sum_{\tau} e_{n,\tau}e_{n,\tau}'=0$,
\[
 \sum_jD_j^2J_{a,b}
   =\sum_j J_{((ae_j)'e_j)',b}=\tfrac12J_{a'',b}.
\]
Thus for $a(x)=\cos(mx)$ the full generator is
\[
 LJ_{a,b}=-\tfrac12m^2 J_{a,b}+\sum_j\rho_jJ_{(ae_j)',b}.
\]
\end{example}

\subsection{The stationary diffusion}\label{sec:2-5}
Let us realize the semigroup by a stationary process.
The normalizing constant in the stochastic integral can be
read from the variance of a single short increment.

\passage{sub:2-5-1}

For $\alpha>0$ and $F\in L^2(\nu)$, the resolvent $u=(\alpha+A)^{-1}F$ is the
unique minimizer over $\Dom D$ of
\[
 \alpha\|w\|_2^2+\mathcal E(w)-2\langle F,w\rangle_2 .
\]
Subtract the value at $u$ and use the variational identity to
obtain $\alpha\|w-u\|_2^2+\mathcal E(w-u)$. For $0\le F\le1$
truncation of $w$ to $[0,1/\alpha]$ decreases the energy and
does not increase the pointwise quadratic expression. Thus
$0\le\alpha(\alpha+A)^{-1}F\le1$. Taking strong limits in
$(I+tA/n)^{-n}$ proves the Markov property of $P_t$. Since
$A1=0$ and $P_t$ is symmetric,
\[
 P_t1=1,\qquad \E_\nu P_tF=\E_\nu F,\qquad
 \langle F,P_tG\rangle_2=\langle P_tF,G\rangle_2 .
\]

By the chain rule and locality, the energy is strongly local.
Indeed $DF=0$ where $F$ is constant, and $DG=0$ on $\{G=0\}$,
so $\mathcal E(F,G)=0$ whenever $F$ is constant on a neighborhood
of the support of $G$. The compact nest construction in
\cite[Theorem 1.1 and Section 2]{D} gives quasi-regularity
and a properly associated diffusion. We use its stationary
realization $X=(X_t)_{t\ge0}$ with marginal
$\nu$, continuous in the topology of Section~\ref{sec:1-1}.
Write $\Prob$ for its path law, $\E$ for path expectation
and $\mathcal R_t$ for $\sigma(X_u:0\le u\le t)$ augmented by
the subsets of null events of the entire path.
For $s,t\ge0$,
\begin{equation}\label{fd:markov}
 \E[F(X_{s+t})\mid\mathcal R_s]=(P_tF)(X_s)
                         \quad(F\in L^2(\nu)).
\end{equation}
The path law is reversible. In fact the expectation of
$\prod_{i=0}^m f_i(X_{t_i})$ for bounded real $f_i$ and
$t_0<\cdots<t_m$ is
\[
 \langle 1,M_{f_0}P_{t_1-t_0}M_{f_1}\cdots
             P_{t_m-t_{m-1}}M_{f_m}1\rangle_2 ,
\]
where $M_f$ denotes multiplication. Taking adjoints reverses
the observations and the time gaps.

The irreducibility theorem \cite[Theorem 1.6]{D} gives
$\ker D=\ker A=\R1$. If $E_A$ denotes spectral resolution and
$\mu_F(S)=\|E_A(S)F\|_2^2$, then
\[
 \|P_t F-\E_\nu F\|_2^2
   =\int_{(0,\infty)}e^{-2tx}\,\mu_F(\dd x)\longrightarrow0 .
\]
A uniform rate concerns the spectrum close to zero and will
be studied in Chapter~\ref{pt:IV}.

\passage{sub:2-5-2}

Put $\mathcal F_t=\bigcap_{s>t}\mathcal R_s$. We verify that
the deterministic time Markov property is unchanged under this
augmentation.

\begin{lemma}\label{mr:raw}
For $t\ge0$, $\mathcal F_t=\mathcal R_t$ and
\[
 L^2(\mathcal F_t)=
 \overline{\operatorname{span}}\left\{
   \prod_{i=0}^m f_i(X_{t_i}):
   0\le t_0<\cdots<t_m\le t,\ f_i\text{ bounded measurable}
 \right\}.
\]
\end{lemma}
\begin{proof}
Consider a product $F$ observed at finitely many times extending
beyond $t$. Let $u$ be the first observation time after $t$.
For $t\le s<u$ the Markov property gives
$\E[F\mid\mathcal R_s]=C(P_{u-s}g)(X_s)$, where $C$ is the
product through $t$ and $g(X_u)$ is the conditional expectation
given $X_u$ of the remaining product. For $v\in L^2(\nu)$,
\[
 \E|v(X_s)-v(X_t)|^2=2\langle v,(I-P_{s-t})v\rangle_{L^2(\nu)}
 \longrightarrow0\qquad(s\downarrow t).
\]
With $v=P_{u-t}g$, stationarity and strong continuity give
\begin{align*}
 &\|\E[F\mid\mathcal R_s]-\E[F\mid\mathcal R_t]\|_2\\
 &\qquad\le\|C\|_\infty
 \big(\|P_{u-s}g-v\|_2+\|v(X_s)-v(X_t)\|_2\big)\longrightarrow0 .
\end{align*}
If all observation times are at most $t$, both conditional
expectations equal $F$. Reverse martingale
convergence gives equality of conditioning on $\mathcal F_t$
and on $\mathcal R_t$ for every such product. On each finite horizon these products span a dense
subspace by the monotone class theorem. As conditional
expectations are contractions, the two projections coincide
on $L^2(\mathcal R_{t+1})$. For $B\in\mathcal F_t$, apply this
to $\mathbf1_B$ to see that $B$ agrees almost surely with an
event in $\mathcal R_t$. Both sigma-fields contain all path
null sets. This proves equality, and the density argument at $t$
gives the second assertion.
\end{proof}

In particular $\mathcal F_0$ is generated by $X_0$ and the
null sets of the full path space. Thus
$L^2(\mathcal F_0)=\{f(X_0):f\in L^2(\nu)\}$.

\passage{sub:2-5-3}

The static derivative can be measured from two successive
observations of an equilibrium path. For $F\in L^2(\nu)$ we
use the value $+\infty$ for $\mathcal E(F)$ off $\Dom D$.

\Needspace{6\baselineskip}
\begin{theorem}\label{fd:short}
If $F\in L^2(\nu)$ and $T>0$, then
\begin{align}
 \lim_{t\downarrow0}\frac{\E|F(X_t)-F(X_0)|^2}{2t}
     &=\mathcal E(F),\label{fd:slope}\\
 2\int_0^T\|DP_sF\|_2^2\,\dd s
     &=\|F\|_2^2-\|P_TF\|_2^2 .\label{fd:diss}
\end{align}
For real $F,G\in\cC$, in $L^2(\nu)$ as $t\downarrow0$,
\begin{equation}\label{fd:localslope}
 \frac1{2t}\big(P_t(FG)-F P_tG-GP_tF+FG\big)
        \longrightarrow\Gamma(F,G).
\end{equation}
\end{theorem}
\begin{proof}
By stationarity and \eqref{fd:markov} the quotient in
\eqref{fd:slope} equals
$\int_{[0,\infty)}(1-e^{-tx})t^{-1}\,\mu_F(\dd x)$.
The integrand increases to $x$ as $t\downarrow0$.
On the other hand, by the spectral theorem and Tonelli's theorem,
\begin{align*}
 2\int_0^T\|DP_sF\|_2^2\,\dd s
 &=\int_{[0,\infty)}\int_0^T 2x e^{-2sx}\,\dd s\,\mu_F(\dd x)\\
 &=\int_{[0,\infty)}(1-e^{-2Tx})\,\mu_F(\dd x).
\end{align*}
This proves \eqref{fd:diss}. For the last identity write the numerator as
\[
 (P_t-I)(FG)-F(P_t-I)G-G(P_t-I)F .
\]
All three difference quotients converge in $L^2$ after division
by $t$ by Theorem~\ref{fd:gen}. Apply \eqref{fd:carre}.
\end{proof}

For a smooth periodic $\phi$, Proposition~\ref{fd:point}
and \eqref{fd:slope} now give
\[
 \lim_{t\downarrow0}\frac1t\E\left|
          \phi(q_z(X_t))-\phi(q_z(X_0))\right|^2
     =\int_\T|\phi'|^2\,\dd\lambda .
\]
The time normalization in this identity fixes the factor
$\sqrt2$ in the later stochastic integrals.

\passage{sub:2-5-4}

Choose measurable state representatives before completion.
Stationarity makes each evaluation at a fixed deterministic
time independent of this choice up to null sets. Fubini gives
the same conclusion for the time integral, simultaneously at all
times by its continuity. For a cylinder we always use its
continuous pointwise version. For $F\in\Dom A$ put
\[
 M_t^F=F(X_t)-F(X_0)-\int_0^t LF(X_s)\,\dd s.
\]

\begin{proposition}\label{new:mbr}
The process $M^F$ is a square integrable martingale with
\[
             \E |M_t^F|^2=2t\mathcal E(F),\qquad t\ge0 .
\]
For real $F,G\in\cC$ the martingales are continuous and
\[
 \langle M^F,M^G\rangle_t=
                2\int_0^t\Gamma(F,G)(X_s)\,\dd s .
\]
\end{proposition}
\begin{proof}
Stationarity gives $\|\int_0^t LF(X_s)\,\dd s\|_2\le t\|LF\|_2$.
For $s<t$, \eqref{fd:markov} and Lemma~\ref{mr:raw} give
\[
 \E[M_t^F-M_s^F\mid\mathcal F_s]
 =\left(P_{t-s}F-F-\int_0^{t-s}P_r LF\,\dd r\right)(X_s)=0 .
\]
For $t>0$ and $h=t/n$, orthogonality of the increments and
stationarity imply $\E|M_t^F|^2=n\E|M_h^F|^2$. On the other hand,
\[
 \left|\frac{\|M_h^F\|_2}{\sqrt h}
       -\frac{\|F(X_h)-F(X_0)\|_2}{\sqrt h}\right|
       \le\sqrt h\,\|LF\|_2 .
\]
Now let $n\to\infty$ and use \eqref{fd:slope}.

For cylinders use continuity of the paths and apply the product
formula to $F(X_t)G(X_t)$. Its finite variation term is
\[
 \int_0^t(F LG+G LF)(X_s)\,\dd s+\langle M^F,M^G\rangle_t .
\]
The corresponding term for $(FG)(X_t)$ is $\int_0^t L(FG)(X_s)\,\dd s$.
Uniqueness of the decomposition and \eqref{fd:carre} give the result.
\end{proof}

There are now two ways to repeat the differentiation. At a
fixed welding the difference $D_uD_v-D_vD_u=D_{[u,v]}$ makes
the order of the directions significant. Along a path one can
separate the derivatives by positive times and iterate $DP_t$.
Section~\ref{ch:03} starts with the first construction. We
compare the two in Sections~\ref{sec:16-3}--\ref{sec:16-5}.

\EndHeading{Notes and comments}
For the welding law and the choice of rotation mark see
\cite{BJ,C}. The integration by parts formula
\eqref{fd:ibp} and the action of the positive Fourier modes on
coefficient polynomials are given in \cite[Section 4]{C}.
For quasi-invariance of welding measures under changes of
parametrization see \cite{FS,Fan}. The representation of the
logarithm of the density by differences of the action uses
\cite[Theorem 1.3]{C}.

For the derivative and the divergence on a Gaussian space see
\cite[Sections 1.2 and 1.3]{N}. For the identification of the weak horizontal gradient with the
closure on cylinders see \cite[Proposition 3.7]{U}. The construction
of the stationary diffusion and the proof of its irreducibility
are given in \cite{D}. Our convention $L=-D^*D$ accounts for the
factor $2$ in the bracket of Proposition~\ref{new:mbr}.
\chapter{Sobolev spaces and multiple integrals}\label{pt:II}

In Chapter~\ref{pt:I} we integrated a vector field by transferring
one derivative to the function against which the integral was
tested. If the field takes values in a tensor product, one can try
to transfer one derivative for each factor. We shall see that even
on deterministic tensors this procedure depends on how we take the
successive derivatives.

For example, in the horizontal Weil--Petersson frame a function
whose third ordered derivatives are square summable in $L^2(\nu)$
is constant. Nevertheless the integral of order three on finite
deterministic tensors is closable. To obtain a calculus for random
tensors at every order we shall differentiate the frame as well as
the function. The resulting covariant derivatives define the Sobolev
spaces used in this chapter. Estimates for the integrals will then
lead us to compare the Sobolev norms with the norms of fractional
powers of the generator.

\section{Higher derivatives and multiple integrals}\label{ch:03}

Let $F$ be a cylinder function and let $u,v$ be finite Fourier
fields. By Section~\ref{sec:1-1},
\[
 D_uD_vF-D_vD_uF=D_{[u,v]}F .
\]
Consequently the two slots in an ordered derivative cannot in
general be interchanged. There is another distinction which will
be important when we form the adjoint. For any real orthonormal
Fourier frame $(e_i)$ and any $G\in L^2(\nu)$,
\[
 \sum_{i,j}\big|\E_\nu[G D_{e_i}D_{e_j}F]\big|^2
 \le \|G\|_2^2\sum_{i,j}\|D_{e_i}D_{e_j}F\|_2^2 .
\]
For a deterministic tensor only the left side with $G=1$ enters
the adjoint test. We first compare these two summability conditions
at arbitrary order.

\subsection{Ordered differentiation}\label{sec:3-1}
\label{bk:06}
On a Gaussian space the adjoint of the $k$th derivative is the
multiple Skorohod integral. On deterministic kernels it gives the
Wiener--It\^o integral of the symmetrized kernel \cite[Chapter 1]{N}.
Here the commutator makes the frequency of the new direction
equal to the sum of the original frequencies. We shall exploit
this fact with the sum held fixed.

\passage{sub:3-1-1}

For $R_\theta(x)=x+\theta$, a function $F\in L^p(\nu)$ has right
rotation weight $d$ if $F(h\circ R_\theta)=e^{\ii d\theta}F(h)$
in $L^p$ for every $\theta$. Left weights use $R_\theta\circ h$.
\label{sec:weakintro}

Recall the cylinder coordinates and the Fourier directions of
Section~\ref{sec:1-1},
\begin{equation}\label{eq:cylinder}
 J_{a,b}(h)=\int_\T a(x)b(h(x))\,\lambda(\dd x),\qquad
 l_n(x)=e^{\ii nx},\qquad \partial_n=D_{l_n},
\end{equation}
where we extend the derivative by complex linearity. With the bracket
$[u,v]=u'v-uv'$ and the operator commutator $[A,B]=AB-BA$, we have
\begin{equation}\label{eq:witt}
 [\partial_m,\partial_n]=\ii(m-n)\partial_{m+n}.
\end{equation}
Set $\wt n=1+|n|$, $d_n=n^3-n$ for $n\ge2$, and
\[
 \omega_0=1,\qquad \omega_{\pm1}=2,\qquad
 \omega_n=d_{|n|}\quad (|n|\ge2).
\]
For $v=\sum_n v_n l_n$ write
$\|v\|_{\HH}^2=\sum_n\omega_n|v_n|^2$ and
$\|v\|_{H^s}^2=\sum_n\wt n^{2s}|v_n|^2$. The corresponding real
Hilbert spaces are $\HH$ and $H^s=H^s(\T)$. The horizontal subspaces
$H\subset\HH$ and $H^s_{\hor}\subset H^s$ omit $0,\pm1$.
The norm of $H$ is the Weil--Petersson norm.

Write $u_n=l_n/\sqrt{\omega_n}$ and $A_n=\partial_n/\sqrt{\omega_n}$. Section~\ref{sec:1-5} gives the horizontal and
full gradients $D,\widehat D$. For a finite Fourier field $v$ write
$\rho_v=\widehat D^*v$, $T_vG=\rho_vG-D_vG$ and $T_n=T_{l_n}$.
For transposition we use the bilinear pairing $\E_\nu[FG]$.
In Hilbert space inner products the second argument is conjugated.

For the normalized maps in \eqref{fd:normal} let
$a_\infty=\lim_{z\to\infty}g_h(z)/z$. Our test functions
must remain admissible after multiplication by a score.
For the weak derivatives we use the algebra
\[
 \cA=\operatorname{alg}_{\C}\{\cC,a_n,\overline{a_n}\ (n\ge1),
                a_\infty^{-1},\overline{a_\infty^{-1}}\}.
\]
The first-order identities below use the coefficient representation
of \cite{C,D} and the extension to the low modes in \cite{U}.
For related conformal variations and Virasoro representations
see \cite{GQW,BJL,BJ}, and for quasi-invariance see \cite{FS,Fan}.

By \eqref{fd:cov},
\begin{equation}\label{eq:weak-J}
 \partial_nJ_{a,b}=-J_{(al_n)',b},\qquad
 D_v J_{a,b}=-J_{(av)',b} .
\end{equation}
Thus \eqref{eq:witt} holds on $\cC$. In the notation of
\eqref{fd:stress}, Theorem~\ref{fd:response} and
Lemma~\ref{new:trans} give for $F,G\in\cC$
\begin{align}
 \rho_{l_n}&=\ii\overline{t_n},&
 \rho_{l_{-n}}&=-\ii t_n,&
 \E_\nu|t_n|^2&=2n+\alpha_\kappa d_n \quad(n\ge2),\label{eq:weak-score}\\
 \E_\nu[G\,\partial_nF]&=\E_\nu[F T_nG],&
 T_n G&=\rho_{l_n}G-\partial_nG
 \quad (|n|\ge2).\label{eq:weak-ibp}
\end{align}
Every element of $\cA$ is bounded. The estimates for coefficient
polynomials follow from the normalized univalent class, and
$|a_\infty^{-1}|\le1$ by \cite[(8.1)--(8.2)]{D}.

\begin{lemma}\label{lem:test}
For $m,n\in\Z$,
\[
 \partial_n\cA\subset\cA,\quad T_n\cA\subset\cA,\quad
 [T_m,T_n]G=-\ii(m-n)T_{m+n}G,\qquad G\in\cA .
\]
Equations \eqref{eq:witt} and \eqref{eq:weak-ibp} hold on
$\cA$ for all modes, with $\rho_{l_0}=0$ and
$\rho_{l_1}=\ii\overline{t_1}$, $\rho_{l_{-1}}=-\ii t_1$.
\end{lemma}
\begin{proof}
For horizontal modes use \eqref{eq:weak-J},
\cite[Lemma 4.2]{C} and \cite[Lemma 8.1]{D}. The first variations are
finite coefficient polynomials, or such polynomials multiplied by
the exterior factors. A product in $\cA$ and its first response are
bounded along each fixed finite horizontal flow. Differentiation of
the bounded finite-flow likelihood as in \cite[(8.9)--(8.10)]{D}
therefore gives \eqref{eq:weak-ibp} on products.

For a real field in the span of $1,\cos,\sin$ the flow $\psi_t$
extends to disc automorphisms. The integration by parts formula
on cylinders was proved in Section~\ref{sub:1-5-2}. Its score is
bounded, and composition with the flow preserves the cylinder
algebra. Applying \eqref{fd:measeq} and its uniqueness argument to these
fields gives, with $\Phi_t^v h=h\circ\psi_t$,
\[
 \frac{\dd(\Phi_t^v)_*\nu}{\dd\nu}(h)
   =\exp\left(\int_0^t \rho_v(\Phi_{-s}^v h)\,\dd s\right),
 \qquad v=\left.\frac{\dd}{\dd t}\psi_t\right|_{t=0}.
\]
Writing $c_t=f_h'(\psi_t(0))\psi_t'(0)$,
normalization gives
\[
 f_{h\circ\psi_t}=\frac{f_h\circ\psi_t-f_h(\psi_t(0))}{c_t},
 \qquad
 a_\infty^{-1}(h\circ\psi_t)=c_t a_\infty^{-1}(h).
\]
On a fixed compact subdisc these formulas have uniformly bounded
first time derivatives near zero by distortion and Cauchy's
formula, since $c_0=1$. In mode $r=-1,0,1$ the complexified
velocity is $\ii z^{r+1}$. Put
$\gamma_{-1}=2\ii a_1$, $\gamma_0=\ii$, $\gamma_1=0$.
Differentiation gives
\[
 \partial_r f_h(z)=\ii z^{r+1} f_h'(z)
        -\ii\mathbf1_{\{r=-1\}}-\gamma_r f_h(z),\qquad
 \partial_r a_\infty^{-1}=\gamma_r a_\infty^{-1}.
\]
Consequently the low derivatives preserve $\cA$.
Since $t_1=2a_1$, their scores have bounded difference quotients
along the low flows. The proof of \eqref{fd:qm} applies.
Differentiating the density identity on products gives
\eqref{eq:weak-ibp} also in these modes.

For all $m,n$ and $G\in\cA$, transposition against $F\in\cC$
now yields
\[
 \E_\nu[F[T_m,T_n]G]
 =-\E_\nu[G[\partial_m,\partial_n]F]
 =-\ii(m-n)\E_\nu[F T_{m+n}G].
\]
Density gives $[T_m,T_n]G=-\ii(m-n)T_{m+n}G$.
Transposing once more on $\cA$ proves \eqref{eq:witt} there.
\end{proof}

The lemma permits us to transfer any finite number of derivatives
to a single test function. The transposes act in reverse order.

\begin{definition}\label{new:word}
The weak ordered derivative of $F\in L^2(\nu)$ in the modes
$n_1,\ldots,n_k$ is the linear functional on $\cA$ given by
\begin{equation}\label{eq:weak-word}
 (\partial_{n_1}\cdots\partial_{n_k} F)[G]
       =\E_\nu[F T_{n_k}\cdots T_{n_1}G].
\end{equation}
\end{definition}

We sum over ordered lists, with repetitions. For $s\in\R$,
let $R_{k,s}$ consist of $F$ whose horizontal weak words have $L^2$ representatives with
\begin{equation}\label{eq:Rks}
 \sum_{|n_1|,\ldots,|n_k|\ge2}
 \frac{\|\partial_{n_1}\cdots\partial_{n_k}F\|_2^2}
      {\prod_{j=1}^k\wt{n_j}^{2s}}<\infty.
\end{equation}
Representatives are unique by density of $\cA$.
Denote by $L_{k,s}(F;M)$ the sum in \eqref{eq:Rks} restricted to
$\max_j|n_j|\le M$, with value $+\infty$ if a required representative
is missing.

The corresponding transposition on deterministic tensors
uses only the test $G=1$. More generally, for $K=l_{n_1}\otimes\cdots\otimes l_{n_k}$
and $G\in\cA$ define the ordered integral by
\begin{equation}\label{eq:intro-J}
 \cJ_k(GK)=T_{n_k}\cdots T_{n_1}G .
\end{equation}
Extend by linearity and put $\cJ_0(G)=G$. We use Hilbert tensor
products, with complexification for Fourier formulas. Fix $k\ge2$.
Consider the restriction of $\cJ_k$ to finite deterministic
horizontal Fourier tensors. We shall compare its domain of
closability with the range of $s$ for which \eqref{eq:Rks} forces
$F$ to be constant.
\label{sec:weak}

By Lemma~\ref{lem:test}, for every $G\in\cA$,
\[
 ([\partial_m,\partial_n]F)[G]
  =\E_\nu[F(T_nT_m-T_mT_n)G]
  =\ii(m-n)(\partial_{m+n}F)[G].
\]
Thus \eqref{eq:witt} holds on the algebraic dual of $\cA$. A weak
derivative has an $L^2$ representative precisely when its pairing is
continuous in $\|G\|_2$. In particular all positive-order derivatives
of $1$ vanish, since $\E_\nu[T_nG]=\E_\nu[G\partial_n1]=0$ on $\cA$.

\passage{sub:3-1-2}

With $k\ge2$ fixed, impose on $F\in L^2(\nu)$ the condition
that for each $G\in\cA$,
\begin{equation}\label{eq:scalar-sum}
 \sum_{|n_1|,\ldots,|n_k|\ge2}
 \frac{|(\partial_{n_1}\cdots\partial_{n_k}F)[G]|^2}
      {\prod_{j=1}^k |n_j|^{2s}}<\infty .
\end{equation}
\begin{proposition}\label{prop:raw-collapse}
If $s\le k/2-1/4$, every $F$ satisfying \eqref{eq:scalar-sum}
is constant and the deterministic map
$\cJ_k:(H^s_{\hor})^{\otimes k}\to L^2(\nu)$ is not closable.
\end{proposition}
\begin{proof}
We choose two varying frequencies so that the bracket always
ends at the same mode. Write $(\ad A)B=[A,B]$. For fixed $|q|\ge2$ and large $n>0$ put
$p_n=q-n-2(k-2)$ and $V_j=|j|^{-s}\partial_j$.
By \eqref{eq:witt},
\begin{align*}
 [V_{p_n},(\ad V_2)^{k-2}V_n]&=\beta_n\partial_q,\\
 \beta_n&=
 \frac{\ii^{k-1}(q-2n-4(k-2))
       \prod_{j=0}^{k-3}(2-n-2j)}
 {|p_n|^s n^s 2^{s(k-2)}} .
\end{align*}
All intermediate frequencies are horizontal. The empty product
equals one. Thus $|\beta_n|\asymp n^{k-1-2s}$ and
$\sum_n|\beta_n|^2=\infty$, including the endpoint.
In each term of the expanded bracket the ordered list of indices is
injective in $n$ for large $n$. By \eqref{eq:scalar-sum} the left side
applied to $F$ and paired with $G$ is an $\ell^2$ sequence. Consequently
$(\partial_qF)[G]=0$. In particular the pairing vanishes on cylinders
for all horizontal $q$. By \eqref{fd:weak} we have $F\in\Dom D$ and $DF=0$.
Irreducibility \cite[Theorem 1.6]{D} makes $F$ constant.

For the second assertion expand the bracket into a tensor $K_n$
by replacing each word $V_{i_1}\cdots V_{i_k}$ by
$\bigotimes_{b=1}^k |i_b|^{-s}l_{i_b}$. These tensors have bounded
norm and mutually disjoint Fourier supports for large $n$.
Equation \eqref{eq:weak-word} gives
$\cJ_k(K_n)=\beta_n\rho_{l_q}$ by testing on $\cC$. For $n_0$ large put
\[
 V^{(N)}=
 \frac{\sum_{n=n_0}^N\overline{\beta_n}K_n}
      {\sum_{n=n_0}^N|\beta_n|^2}.
\]
Orthogonality and \eqref{eq:weak-score} give
\[
 \|V^{(N)}\|^2\le \frac{C_{k,s}}{\sum_{n=n_0}^N|\beta_n|^2}
 \longrightarrow0,\qquad
 \cJ_k(V^{(N)})=\rho_{l_q}\ne0 .
\]
Taking a real or imaginary part with nonzero image gives the same
obstruction on real tensors.
\end{proof}

\begin{example}
For $k=4$ the exact normalization gives
\[
 [A_{q-n-4},[A_2,[A_2,A_n]]]
 =\frac{\ii^3(2-n)(-n)(q-2n-8)}
 {d_2\sqrt{d_{|q-n-4|}d_n}}\,\partial_q .
\]
The coefficient has limiting modulus $2/d_2=1/3$. Thus a single
sequence of brackets suffices at order four.
\end{example}

Above the threshold the relevant cancellation comes from rotation.
The inverse angles of Section~\ref{sec:1-1} supply a dense set of
functions on which it can be estimated explicitly.
\begin{proposition}\label{prop:scalar-dense}
If $s>k/2-1/4$, the class of $F$ satisfying
\eqref{eq:scalar-sum} for every $G\in\cA$ is dense in $L^2(\nu)$.
The deterministic ordered integral $\cJ_k$, initially on finite
Fourier tensors in $(H^s_{\hor})^{\otimes k}$, is closable.
\end{proposition}
\begin{proof}
For fixed $z_1,\ldots,z_b\in\T$ and $u_1,\ldots,u_b\in\Z$ set
\[
 q_j=h^{-1}(z_j),\qquad F(h)=\exp\left(\ii\sum_{j=1}^b u_j q_j\right).
\]
The span of these characters is dense since evaluations of the inverse at a countable
dense set determine $h$ and trigonometric polynomials are uniformly
dense on finite tori. On smooth functions of these angles, the actual
horizontal response has the expression
\[
 \partial_n=-\sum_{j=1}^b l_n(q_j)\frac{\partial}{\partial q_j}.
\]
Indeed the inverse points move by the inverse circle flow. These
responses agree with the weak ones to every finite order. To verify
this, multiply a smooth angle function by any $G\in\cA$ and
differentiate the finite-flow likelihood \cite[(8.9)--(8.10)]{D}.
All derivatives along each fixed field used here are bounded, and
the displayed differential operator preserves smooth angle functions.

Write $N=\sum_{a=1}^k n_a$ and let $M_1\ge M_2$ be the two largest
of $|n_1|,\ldots,|n_k|$, counting multiplicities. A derivative acting
on an angle character adds its frequency to one component and
multiplies the character by the previous component times $-\ii$.
The first factor is bounded in terms of $F$. Hence
\[
 \|\partial_{n_1}\cdots\partial_{n_k}F\|_\infty
       \le C_{F,k}M_1^{k-1}.
\]
All resulting characters have right rotation weight
$-N-\sum_j u_j$. For $G\in\cA$ the map
$\theta\mapsto G(h\circ R_\theta)$ has uniformly bounded derivatives
of every fixed order. Indeed rotation translates the source weight
of each average and multiplies $a_m,a_\infty^{-1}$ by
$e^{\ii m\theta},e^{\ii\theta}$, respectively.
Averaging over rotations and integrating by parts gives, for every
integer $L\ge0$,
\begin{equation}\label{eq:scalar-decay}
 |(\partial_{n_1}\cdots\partial_{n_k}F)[G]|
 \le C_{F,G,k,L}(1+|N|)^{-L}M_1^{k-1}.
\end{equation}

Fix $N$ and the positions of the two largest frequencies.
Since $M_1\le |N|+(k-1)M_2$, we have
\[
 M_1^{2(k-1)}
 \le C_k(1+|N|)^{k-1}(M_1M_2)^{k-1}.
\]
Extend the sequences $a(m)=|m|^{k-1-2s}$ and $b(m)=|m|^{-2s}$
by zero on $|m|<2$. Then $a\in\ell^2(\Z)$ and $b\in\ell^1(\Z)$.
Summing first over the two selected positions with fixed sum,
Cauchy--Schwarz gives
\[
 \sum_{\substack{|n_j|\ge2\\\sum_j n_j=N}}
       \frac{M_1^{2(k-1)}}{\prod_{j=1}^k |n_j|^{2s}}
 \le C_k(1+|N|)^{k-1}\|a\|_{\ell^2}^2\|b\|_{\ell^1}^{k-2}.
\]
Combine this with \eqref{eq:scalar-decay} and take $2L>k$.
This proves \eqref{eq:scalar-sum}. For $G=1$ the same condition
means that $K\mapsto\E_\nu[F\cJ_k(K)]$ is bounded in the tensor norm.
Thus the Hilbert adjoint of $\cJ_k$ contains the dense span of the
conjugate characters in its domain, proving closability.
\end{proof}

\passage{sub:3-1-3}

For $q_z=h^{-1}(z)$ in angular coordinates set $F_z=e^{\ii q_z}$.
The finite flow acts on $q_z$ by its inverse, and
\[
 D_uD_vF_z=F_z\,u(q_z)(\ii v'(q_z)-v(q_z)).
\]
These are also the weak components by finite-flow differentiation.
For the real orthonormal basis of $H$ given by $\sqrt{2/d_n}\cos(nx),\sqrt{2/d_n}\sin(nx)$,
let both sums below run over all modes of frequencies $2$ to $N$.
Then
\[
 \sum_{i,j}|D_{e_i}D_{e_j}F_z|^2
 =\left(\sum_{n=2}^N\frac2{d_n}\right)
  \left(\sum_{n=2}^N\frac{2(n^2+1)}{d_n}\right)=\log N+O(1).
\]
In particular $F_z\in\Dom(D^*D)$ by \cite[Proposition 4.2]{D}
but fails the ordered second-derivative test.

There is also a nontrivial ordered calculus with different weights
in different slots. For $F\in\cC$ and $s_j>j-1/2$,
\begin{equation}\label{eq:slots-raw}
 \sup_h\sum_{|n_j|\ge2}
 \frac{|(\partial_{n_1}\cdots\partial_{n_k}F)(h)|^2}
      {\prod_j |n_j|^{2s_j}}
 \le C_{F,k}\prod_j\sum_{n\ge2}n^{2(j-1)-2s_j}<\infty .
\end{equation}
Indeed, for $F=J_{a,b}$ put $w_k=a$ and
$w_{j-1}=(w_j l_{n_j})'$ for $j=k,\ldots,2$. By \eqref{eq:weak-J},
\[
 \partial_{n_1}\cdots\partial_{n_k}J_{a,b}
 =\frac{(-1)^{k-1}}{2\pi}\int_\T w_1 l_{n_1}\,\dd(b\circ h),\qquad
 \|w_1\|_\infty\le C_{a,k}\prod_{j=2}^k|n_j|^{j-1}.
\]
Here the variation of $b\circ h$ is bounded by that of $b$, and
$l_{n_j}$ is differentiated at most $j-1$ times. In the chain
rule for a cylinder each ordered sublist has at most the same
number of differentiations in every slot. For $F_z$ the
same thresholds are necessary. Take $n_j=N$ and every other
frequency equal to $2$. Indeed,
\[
 \partial_{n_1}\cdots\partial_{n_k} F_z
   =(-\ii)^k e^{\ii(1+\sum_a n_a) q_z}
            \prod_{a=1}^k\left(1+\sum_{b>a}n_b\right).
\]
Exactly $j-1$ factors in this product are of order $N$.
The growth thus increases from the first slot to the last.
Transposition will reverse this order in
Theorem~\ref{thm:ordered-sharp}.

We next obtain a lower bound for the sum of the squared norms.
It is enough to start with first derivatives at two large frequencies
whose sum is fixed.

Suppose $F\in L^2(\nu)$ is nonconstant and $\partial_nF$ has an
$L^2$ representative for all sufficiently large $|n|$.
\begin{lemma}\label{lem:ordered-first-tail}
For some $|q|\ge2$ and $c_F>0$, and all sufficiently large $n>0$,
\begin{equation}\label{eq:ordered-first-tail}
 \|\partial_nF\|_2^2+\|\partial_{q-n}F\|_2^2\ge c_F/n .
\end{equation}
\end{lemma}
\begin{proof}
There exist $|q|\ge2$ and $G\in\cC$ with $(\partial_qF)[G]\ne0$.
Otherwise \eqref{fd:weak} and \cite[Theorem 1.6]{D} would give
$F\in\Dom D$, $DF=0$ and $F$ constant. For this fixed $G$, \eqref{eq:weak-J} and integration
against the finite measure $\dd(b\circ h)$ give
$\sup_{|m|\ge2}\|\partial_mG\|_\infty<\infty$. Thus
\[
 \|T_mG\|_2
 \le \|G\|_\infty\|\rho_{l_m}\|_2+\|\partial_mG\|_\infty
 \le C_G|m|^{3/2}
\]
by \eqref{eq:weak-score}. Apply the weak bracket to $F$ and test
against $G$. For large $n$ this gives
\begin{align*}
 \ii(2n-q)(\partial_qF)[G]
   &=(\partial_{q-n}F)[T_nG]-(\partial_nF)[T_{q-n}G],\\
 |2n-q|\,|(\partial_qF)[G]|
   &\le C_{G,q}\,n^{3/2}
       \big(\|\partial_{q-n}F\|_2+\|\partial_nF\|_2\big).
\end{align*}
Here $T_nG,T_{q-n}G\in\cA$ by Lemma~\ref{lem:test}. Since
$|2n-q|\ge n$ eventually, squaring proves \eqref{eq:ordered-first-tail}.
\end{proof}

\passage{sub:3-1-4}

We can now compare the two summability conditions.

\begin{theorem}\label{thm:main1}
For every real $s$,
\[
 s\le k-1\quad\Longrightarrow\quad R_{k,s}=\C1 .
\]
In particular, for $F\in L^2(\nu)\setminus\C1$,
\begin{equation}\label{eq:raw-linear}
 \liminf_{M\to\infty} M^{-1}L_{3,3/2}(F;M)>0 .
\end{equation}
On finite deterministic horizontal Fourier tensors,
\[
 \cJ_k:(H^s_{\hor})^{\otimes k}\to L^2
     \ \text{is closable}\quad\Longleftrightarrow\quad
 s>\tfrac{k}{2}-\tfrac14 .
\]
\end{theorem}
\begin{proof}
Fix a nonconstant $F\in L^2$. If any word in \eqref{eq:Rks}
lacks an $L^2$ representative, then $L_{k,s}(F;M)=\infty$ for all
large $M$. Otherwise, for large $|m|$ we have on the dual of $\cA$
\[
 (\ad\partial_2)^{k-1}\partial_m F
   =\ii^{k-1}\left(\prod_{j=0}^{k-2}(2-m-2j)\right)
             \partial_{m+2(k-1)}F .
\]
Each word on the left has one entry $m$ and $k-1$ entries equal
to $2$. Write $\mathcal W_m$ for these words. Since the coefficient
on the right has modulus comparable to $|m|^{k-1}$, the high first
derivatives have $L^2$ representatives and
\[
 |m|^{2(k-1-s)}\|\partial_{m+2(k-1)}F\|_2^2
 \le C_{k,s}\sum_{W\in\mathcal W_m}
       \frac{\|WF\|_2^2}{\wt m^{2s}\wt 2^{2s(k-1)}} .
\]
Choose $q$ by Lemma~\ref{lem:ordered-first-tail}. For
$n_1$ large and $n_1\le n\le M/2$ the two moving frequencies
$n-2(k-1)$ and $q-n-2(k-1)$ lie in the cutoff. Each word occurs
a bounded number of times, whence
\begin{align*}
 L_{k,s}(F;M)
 &\ge c_{k,s}\sum_{n=n_1}^{\lfloor M/2\rfloor}
 n^{2(k-1-s)}\big(\|\partial_nF\|_2^2+\|\partial_{q-n}F\|_2^2\big)\\
 &\ge c_{F,k,s}\sum_{n=n_1}^{\lfloor M/2\rfloor} n^{2(k-1-s)-1}.
\end{align*}
For $s\le k-1$ the last sum diverges, logarithmically at equality.
Since constants have zero derivatives, $R_{k,s}=\C1$.
For $(k,s)=(3,3/2)$ the exponent is zero, proving
\eqref{eq:raw-linear}. Since $d_n\asymp n^3$, the same lower bound
up to a constant holds for the exact Weil--Petersson weights.

For deterministic integrals the two directions of the closability
criterion follow from Propositions~\ref{prop:raw-collapse}
and~\ref{prop:scalar-dense}, since $|n|$ and $\wt n$ are equivalent
on the horizontal frequencies.
\end{proof}

At $k=3$, the Weil--Petersson exponent $s=3/2$ lies strictly
between the two thresholds. Indeed, writing $(K_i)$ for the
orthonormal Fourier tensor basis, we have $R_{3,3/2}=\C1$, whereas
\[
 \sum_i |\E_\nu[F\,\cJ_3(K_i)]|^2<\infty
\]
on a dense subspace of $L^2(\nu)$. At $k=4$ the adjoint domain on deterministic tensors is no longer
dense, by Proposition~\ref{prop:raw-collapse}.

\subsection{The covariant derivative}\label{sec:3-2}
\label{bk:07}

For $F_z=e^{\ii q_z}$ the term involving $v'$ in $D_uD_vF_z$
caused a logarithmic divergence. The derivative of the frame
contains a term of the same order. We shall see that the difference
has square summable components on cylinders, and that the same
cancellation persists at every order.

\passage{sub:3-2-1}
\label{sec:cov-all-orders}

To retain the original metric at every order, use the connection
of \cite[(3.4)]{U},
\begin{equation}\label{eq:intro-conn}
 \nabla_{l_p}l_q=\ii c(p,q)l_{p+q},\qquad
 c(p,q)=\frac12\left(p-q-
       \frac{(p+2q)\omega_p+(2p+q)\omega_q}{\omega_{p+q}}\right).
\end{equation}
The bilinear extension of the metric pairs $l_p$ with $l_{-p}$
with weight $\omega_p$. In particular, for $S=p+q$,
\[
 c(p,q)\omega_S+c(p,-S)\omega_q=0,\qquad
 c(p,q)-c(q,p)=p-q .
\]
These are metric compatibility and vanishing torsion, respectively.
Use the metric to identify covectors with vectors. Write
$E_0=\R$ and $E_k=\HH^{\otimes k}$ for $k\ge1$. We first define
the components on cylinders. Their summability will follow from
Theorem~\ref{thm:cov-all-orders}.

\begin{definition}\label{new:covariance-der}
For $F\in\cC$ put
\[
 \cD_0F=F,\qquad \cD_1F=\widehat D F,\qquad
 \cD_{k+1}F=\nabla\cD_kF\quad(k\ge1).
\]
The new slot comes first.
For finite fields $v_0,\ldots,v_k$ the recursion means
\begin{align*}
 (\cD_{k+1}F)(v_0,\ldots,v_k)
 &=D_{v_0}\big[(\cD_kF)(v_1,\ldots,v_k)\big]\\
 &\quad-\sum_{j=1}^k(\cD_kF)(v_1,\ldots,\nabla_{v_0}v_j,\ldots,v_k).
\end{align*}
\end{definition}
At order two this amounts to subtracting $D_{\nabla_u v}F$
from $D_uD_vF$. By vanishing torsion,
\[
 (\cD_2F)(u,v)-(\cD_2F)(v,u)
     =[D_u,D_v]F-D_{\nabla_u v-\nabla_v u}F=0 .
\]
There are two conventions for horizontal tensor arguments.
We can project every slot onto $H$ at the end, or repeat the
projection after each differentiation. We use $\cD_k$ for the
full tensor unless a projection is specified. When the projection is understood, the indices of the resulting
tensor range only over horizontal frequencies.

The order-two cancellation for inverse angles is used in
\cite[Section 3.6]{U}. To see the cancellation at higher orders, pass to the inverse
coordinate on a smooth orbit. In this coordinate a cylinder has
bounded ordinary derivatives on Fourier inputs. The only possible
growth comes from the Christoffel term and its derivatives. We
estimate them by conjugation of Fourier multipliers, following
\cite[Section 3 and Appendix A]{EK}.

Fix $h$ and write $h_\phi=h\circ\phi^{-1}$, where $\phi$ is a smooth
orientation-preserving circle diffeomorphism near the identity. We
differentiate lifts $\phi(x)=x+u(x)$ in smooth periodic directions.
All differentiations may be taken along finite-dimensional families of
smooth real lifts with $\inf\phi'>0$, followed by complexification.
Put $R_\phi v=v\circ\phi$. The response field $\partial_p=D_{l_p}$
has coordinate expression $X_p(\phi)=-R_\phi l_p$, since
$h_\phi\circ\psi_t^v=h_{\psi_{-t}^v\circ\phi}$ for real $v$.
With $S=p+q$ the ordinary derivative and the connection in
\cite[(3.4)]{U} give
\[
 \partial_{X_p}X_q=\ii q R_\phi l_S,\qquad
 \nabla_{X_p}X_q=-\ii c(p,q)R_\phi l_S .
\]
Consequently the Christoffel term on constant coordinate vectors is
$\Gamma_\phi(v,w)=-\ii B_\phi(v,w)$, where
\begin{align}
 B_\phi(v,w)&=R_\phi B(R_\phi^{-1}v,R_\phi^{-1}w),
 &B(l_p,l_q)&=b(p,q)l_{p+q},\label{eq:cov-chart}\\
 b(p,q)&=q+c(p,q)
 =\frac12\left(S-\frac{(p+2q)\omega_p+(2p+q)\omega_q}
                              {\omega_S}\right).
 \label{eq:cov-b}
\end{align}
Indeed the right side of \eqref{eq:cov-chart} gives the prescribed
connection on every pair of frame vectors. Its polynomially bounded
symbol defines a continuous bilinear map on smooth functions by
Fourier summation. This constructs the coordinate extension used
below. Only its values on the finite frame enter the original
recursion.

\passage{sub:3-2-2}

For a list $J=(j_1,\ldots,j_s)$, $s\ge1$, put
\[
 |J|_+=\max_a\langle j_a\rangle,\qquad
 W(J)=\frac{\prod_a\langle j_a\rangle}{|J|_+}.
\]
Thus $W(J)$ is the product of the weights after omitting one
largest weight. An $s$-linear Fourier multiplier takes $(l_{j_1},\ldots,l_{j_s})$ to
a scalar times $l_{\sum_a j_a}$. We shall use the bound $CW(J)$ on
this scalar. The bound is preserved under insertion of one multiplier
into a slot of another. In fact, if the inserted list has maximum
weight $A$ and frequency sum $K$, and the remaining list has maximum
weight $B$ (set $B=1$ for the empty list), the factor left after
removing all individual weights is
\[
 \frac{\langle K\rangle}{A\max(B,\langle K\rangle)}
 \le \frac{C_s}{\max(A,B)},\qquad \langle K\rangle\le s A .
\]
The same argument applies to a scalar-valued outer form satisfying
the bound on Fourier inputs. Pointwise multiplication satisfies it
since $W(J)\ge1$.

For a $d$-linear multiplier $U$ write
\[
 U_\phi(v_1,\ldots,v_d)
 =R_\phi U(R_\phi^{-1}v_1,\ldots,R_\phi^{-1}v_d).
\]
Denote by $\partial_\phi^n U_{\rm id}$ the ordinary $n$th derivative
of this family at the identity. We include the $n$ directions as
additional inputs. Conjugation respects insertion. By the Leibniz
rule the preceding bound therefore passes to all derivatives of a
finite composition provided it holds for every derivative of its
factors.

Let $d=1$ or $2$ and let $U$ have symbol
\[
 m(\xi)=\Big(\prod_{a=1}^d\xi_a\Big)a_0(\xi),\qquad
 |\partial^\alpha a_0(\xi)|
 \le C_\alpha(1+|\xi|)^{-1-|\alpha|}\quad (\xi\in\R^d).
\]
For $n\ge0$ let $J$ consist of the $d$ input frequencies
and the $n$ direction frequencies.
\begin{lemma}\label{lem:cov-multiplier}
The Fourier multiplier $\partial_\phi^n U_{\rm id}$ has
coefficient bounded in absolute value by $C_n W(J)$. The
same bound holds for a linear multiplier with symbol satisfying
$|m^{(j)}(\xi)|\le C_j(1+|\xi|)^{-j}$ on $\R$.
\end{lemma}
\begin{proof}
For the last assertion separate the zero mode. The conjugated mean
projection is $v\mapsto\int_\T v(y)\phi'(y)\,\dd y/(2\pi)$.
Its first derivative has coefficient $\ii r\,{\bf1}_{p+r=0}$
on input $l_p$ and direction $l_r$, and higher derivatives vanish.
For the other modes divide the symbol by $\xi$ and use a smooth
cutoff equal to one for $|\xi|\ge1$ and zero near the origin.

For the product symbol, taking one derivative of each input before
changing variables gives
\begin{equation}\label{eq:cov-kernel}
 U_\phi(v)(x)=
 \sum_{\xi\in\Z^d} a_0(\xi)
 \int_{\T^d} e^{\ii\sum_{a=1}^d\xi_a(\phi(x)-\phi(y_a))}
 \prod_{a=1}^d\frac{v_a'(y_a)}{\ii}\,
 \frac{\dd y}{(2\pi)^d}.
\end{equation}
Here $v=(v_1,\ldots,v_d)$. The derivatives of the inverse maps cancel
the Jacobians. For each fixed number of parameter derivatives the
summands are rapidly decreasing in $\xi$ after integration, locally
uniformly in the parameters. Indeed, for $\xi\ne0$ integrate by parts
in a variable $y_a$ with $|\xi_a|=\max_b|\xi_b|$, using the positive
lower bound on $\phi'$. This absorbs every polynomial factor from
differentiation. In particular the identity may be differentiated
term by term.

Write $p=(p_1,\ldots,p_d)$ for the input frequencies,
$r=(r_1,\ldots,r_n)$ for the direction frequencies and
$M=\max_a\langle p_a\rangle$. The claim at $n=0$ follows from the
symbol estimate. Assume it through order $n-1$. For a map
$\sigma:\{1,\ldots,n\}\to\{1,\ldots,d\}$ put
$I_a=\sigma^{-1}(a)$. With $\mathbf e_a$ the coordinate vector in
$\R^d$, let $\Delta_t^{(a)} f(\xi)=f(\xi+t\mathbf e_a)-f(\xi)$.
In \eqref{eq:cov-kernel} the direction $l_{r_j}$ contributes
$\ii\xi_{\sigma(j)}(l_{r_j}(x)-l_{r_j}(y_{\sigma(j)}))$ for the
choice $\sigma(j)$. Integration leaves the single frequency
$\sum_a p_a+\sum_j r_j$. Its coefficient is
\begin{equation}\label{eq:cov-difference}
 (-\ii)^n\Big(\prod_a p_a\Big)\sum_\sigma
 \left.
 \Big(\prod_{j=1}^n\Delta_{r_j}^{(\sigma(j))}\Big)
 \Big[a_0(\xi)\prod_a \xi_a^{|I_a|}\Big]\right|_{\xi=p}.
\end{equation}

We use \eqref{eq:cov-difference} when the direction frequencies
are small compared with $M$. If $\sum_j|r_j|<M/3$, then $1+|\xi|\asymp M$ on every rectangle
traversed by the differences. Each derivative of order $n$ of the
bracket in \eqref{eq:cov-difference} is bounded by $C_n/M$ there.
The fundamental theorem of calculus bounds each multiple difference
by $C_n M^{-1}\prod_j|r_j|$, as required.

For $\sum_j|r_j|\ge M/3$ the rectangle may meet the origin.
Instead, differentiate once in a largest direction $u=l_{r_b}$ with $|r_b|=\max_j|r_j|$. Then
$|J|_+\le 3n\langle r_b\rangle$. At a general $\phi$, the chain
rule for composition and inversion yields
\begin{equation}\label{eq:cov-large}
 \partial_\phi U_\phi[u](v)
 =\frac{u}{\phi'}(U_\phi(v))'
 -\sum_{a=1}^d U_\phi(v_1,\ldots,u v_a'/\phi',\ldots,v_d).
\end{equation}
Differentiate in the remaining $n-1$ directions and set $\phi={\rm id}$.
A set $I$ of derivatives on $1/\phi'$ contributes
$(-1)^{|I|}|I|!\prod_{j\in I}l_{r_j}'$.
In the first term of \eqref{eq:cov-large} the output derivative
costs at most $d+n$ times the maximum frequency weight of the list
entering the differentiated multiplier. This cancels its denominator
in the induction bound. In a summand of the second term the modified
input has frequency $K=p_a+r_b+\sum_{j\in I}r_j$. Its weight
$\langle K\rangle$ is at most the denominator for that multiplier.
The factor from $v_a'$ costs $|p_a|$. More precisely, with
$J'$ the list in the differentiated multiplier and $J''$ the list
of its other inputs, the relevant factor is
\[
 |p_a|\prod_{j\in I}|r_j|\,W(J')
   = |p_a|\prod_{j\in I}|r_j|\,
      \frac{\langle K\rangle}{|J'|_+}\prod_{q\in J''}\langle q\rangle .
\]
Thus both terms are bounded by
\[
 C_n\prod_a\langle p_a\rangle
       \prod_{j\ne b}\langle r_j\rangle\le C'_n W(J).
\]
This proves the induction.
\end{proof}

\begin{lemma}\label{lem:cov-symbol}
Every derivative $\partial_\phi^n B_{\rm id}$ satisfies the coefficient
bound of Lemma~\ref{lem:cov-multiplier}.
\end{lemma}
\begin{proof}
For $|p|,|q|\ge2$, substitution in \eqref{eq:cov-b} gives
\begin{equation}\label{eq:cov-pieces}
 b(p,q)=
 \begin{cases}
 pq(S^2+pq+1)/(S^3-S),&pq>0,\\
 q,&pq<0,\ |S|\ge2,\ |p|>|q|,\\
 p,&pq<0,\ |S|\ge2,\ |q|>|p|,\\
 S/2,& |S|\le1 .
 \end{cases}
\end{equation}
For instance, when $p>0>q$ the numerator paired with $\omega_S$
in \eqref{eq:cov-b} equals $(p-q)(S^3-S)$, which also explains the
three exceptional output modes.

The projections onto integer half-lines and individual modes are
linear multipliers with smooth order-zero extensions to $\R$.
Use such projections on both inputs and the output. For opposite
signs the sign of $S$ selects the input with larger absolute value
when $|S|\ge2$. Thus each line of \eqref{eq:cov-pieces} is obtained
by finitely many such projections. On the first region the quotient
$b/(pq)$ has a smooth extension of order $-1$ by cutting off
inside $|S|>(|p|+|q|)/2$ and away from $|S|\le1$. More precisely,
take a smooth angular cutoff equal to one on the two closed same-sign
quadrants of the unit circle and supported in that open cone, and
a smooth cutoff vanishing for $|S|\le 2$ and equal to one for
$|S|\ge4$. Differentiating the quotient on this support gives the
bounds of Lemma~\ref{lem:cov-multiplier}. On the next two regions
the quotient is $1/p$ or $1/q$. Use an angular cutoff equal to one
where the chosen coordinate dominates the other in modulus, supported
where it exceeds half the other in modulus, and cut off near zero.
The last line is a sum of three output projections of the product
with scalar factors $S/2$.

For a fixed $p\in\{0,\pm1\}$ the function $q\mapsto b(p,q)$ is
rational and bounded on each of its two tails, since the linear terms
in \eqref{eq:cov-b} cancel. It admits a smooth order-zero extension
by interpolation at the remaining finitely many integers. This part
of $B$ is the product of the $p$-mode projection of the first input
and a linear multiplier on the second. Treat low $q$ in the same
way after removing low $p$. Conjugation leaves the product unchanged.
The insertion bound and Lemma~\ref{lem:cov-multiplier} now apply to
every piece.
\end{proof}

\passage{sub:3-2-3}

To transpose one derivative at a time we must approximate a
covariant tensor and its derivative simultaneously. Sharp Fourier
truncation introduces a commutator with the connection. We use
a cutoff that varies slowly on the logarithmic scale.

Fix $1<p<\infty$. The minimal derivative on rank $k$ tensors is
the closure in $L^p$ of $\nabla$ on finite Fourier tensors with
coefficients in $\cC$. We verify closability in the proof.
Suppose $F\in\cC$ and $\cD_iF\in L^p(E_i)$ for $i=k,k+1$.

\begin{proposition}\label{prop:cov-minimal}
For the minimal derivative on rank $k$ tensors,
\[
 \cD_kF\in\Dom\nabla,\qquad \nabla\cD_kF=\cD_{k+1}F .
\]
\end{proposition}
\begin{proof}
Use a real orthonormal Fourier frame $(v_A)_A$ of $\HH$. In this frame
put $D_A=D_{v_A}$, $\rho_A=\rho_{v_A}$ and $\nabla_A=\nabla_{v_A}$.
Write $\Xi_A w=\nabla_{v_A}w$ on constant frame vectors $w$.
This matrix is skew, and $\nabla_A=D_A+\Xi_A^{(k)}$ on tensor
components, where $\Xi_A^{(k)}$ is the sum over the $k$ slots.

\emph{Connection coefficients.} In the complex orthonormal frame
use the coefficients of \cite[Section 3]{U} and put
\[
 \gamma_{p,q}=c(p,q)
 \sqrt{\frac{\omega_{p+q}}{\omega_p\omega_q}},\qquad
 L(q)=\log(1+\log\wt q).
\]
With $a=\wt q$, one has
\[
 |\gamma_{p,q}|^2\le C
 \begin{cases}
 a^2/\wt p^3,& |p|\le a/2,\\
 1/a,& a/2<|p|\le 2a,\\
 a^3/\wt p^4,& |p|>2a.
 \end{cases}
\]
In the first two ranges use $|c(p,q)|\le C a$ from
\eqref{eq:cov-b}--\eqref{eq:cov-pieces}. In the last range, for
$|q|\ge2$ and $pq<0$ the coefficient vanishes. For $|q|\ge2$ and
$pq>0$ it is $c(p,q)=-(2p+q)\omega_q/\omega_{p+q}$.
For $|q|\le1$ the same formula has an additional factor $1/2$,
by \eqref{eq:intro-conn}. Hence $\sum_p|\gamma_{p,q}|^2<\infty$
for each $q$. The finite tensor derivative therefore takes values in $L^p$.
For real cylinder tensors $V,W$ of finite support, skew symmetry
and \eqref{fd:transpose} give
\[
 \E_\nu\langle\nabla_A V,W\rangle
   =\E_\nu\langle V,\rho_AW-D_AW-\Xi_A^{(k)}W\rangle .
\]
The second argument on the right is bounded and has finite support.
If $V_m\to0$ and $\nabla V_m\to Y$ in the two $L^p$ spaces,
this identity gives $\E_\nu\langle Y_A,W\rangle=0$ for every
$A,W$. Density proves closability.

\emph{The commutator.} We claim that
\[
 \sup_q\sum_p|\gamma_{p,q}|^2|L(p+q)-L(q)|^2<\infty.
\]
For $|p|\le a/2$, the mean value theorem gives
\[
 |L(p+q)-L(q)|\le \frac{C|p|}{a(1+\log a)},\qquad
 \sum_{|p|\le a/2}|\gamma_{p,q}|^2 |L(p+q)-L(q)|^2
 \le \frac{C\sum_{|p|\le a/2}\wt p^{-1}}{(1+\log a)^2}.
\]
In the other two ranges use $|L(p+q)-L(q)|\le|\log(\wt{p+q}/a)|$.
The resulting sums are bounded by
\[
 \frac C a\sum_{1\le m\le 3a}(1+|\log(m/a)|^2)
  +C\sum_{j\ge1}2^{-3j}(1+j)^2\le C'.
\]
Here $m=\wt{p+q}$ in the middle range and $2^ja<|p|\le2^{j+1}a$
in the last. The first sum is bounded by comparison with
$\int_0^3(1+|\log x|^2)\,\dd x$.

Set $Q_Ru_q=\min\{1,(2-L(q)/R)_+\}u_q$ for $R>0$. These finite-rank
contractions converge strongly to the identity. For a fixed $p$
the outputs $u_{p+q}$ are orthogonal as $q$ varies. Thus, writing
$v=\sum_q z_qu_q$ in the normalized frame, we obtain
\[
 \sum_A\|[\Xi_A,Q_R]v\|^2
 \le R^{-2}\sum_q |z_q|^2
     \sum_p|\gamma_{p,q}|^2|L(p+q)-L(q)|^2
 \le C^2 R^{-2}\|v\|^2 .
\]
The sum over directions is unchanged by the unitary basis change.
In rank $k$ this gives
\[
 \sum_A\|[\Xi_A^{(k)},Q_R^{\otimes k}]v\|^2
 \le k^2 C^2 R^{-2}\|v\|^2 .
\]
Indeed,
\[
 [\Xi_A^{(k)},Q_R^{\otimes k}]
 =\sum_{j=1}^k Q_R^{\otimes(j-1)}\otimes[\Xi_A,Q_R]\otimes
             Q_R^{\otimes(k-j)} .
\]
The estimate on one slot bounds the norm of each summand in the
Hilbert sum over $A$ by $CR^{-1}\|v\|$.

\emph{Graph convergence.} Write $V=\cD_kF$ and
$G=\cD_{k+1}F$. Since the fixed components of $V$ are
cylinders, $V_R=Q_R^{\otimes k}V$ is in the initial domain, with
\[
 \nabla_A V_R=Q_R^{\otimes k}G_A+
                  [\Xi_A^{(k)},Q_R^{\otimes k}]V .
\]
This is first a componentwise identity, since each fixed row of
$\Xi_A^{(k)}$ has finite support. In particular it does not require
separate summability of $(D_A V)_A$ or $(\Xi_A^{(k)}V)_A$. The commutator bound extends it
to the tensor norm. Consequently
\[
 \|\nabla V_R-G\|_p\le
 \|(\operatorname{Id}\otimes(Q_R^{\otimes k}-\operatorname{Id}))G\|_p
      +Ck R^{-1}\|V\|_p\longrightarrow0 .
\]
Both the first term and $\|V_R-V\|_p$ tend to zero by dominated
convergence.
\end{proof}

For $K=v_1\otimes\cdots\otimes v_k$ of finite Fourier
fields set $P_K F=(\cD_kF)(K)$. With $K'=v_2\otimes\cdots\otimes v_k$
write $K'_b$ for $K'$ with $v_b$ replaced by $\nabla_{v_1}v_b$
for $2\le b\le k$. Define maps on $\cA$ by
\begin{align}
 P_K&=D_{v_1}P_{K'}-\sum_{b=2}^k P_{K'_b},\label{eq:dual-P}\\
 P_K^\top G&=P_{K'}^\top (T_{v_1}G)-\sum_{b=2}^kP_{K'_b}^\top G,
 \qquad T_v=\rho_v-D_v.\label{eq:dual-T}
\end{align}
Both empty words are the identity. These formulas are multilinear
in $K$ and the second is the transpose of the first by
Lemma~\ref{lem:test}. In particular $T_{l_n}=T_n$. The superscript
$\top$ here denotes the finite algebraic formula.

For a list of modes the preceding multiplier estimates cost the
product of the weights with one largest weight omitted. This saves
exactly the factor needed to sum over the largest mode.

\begin{theorem}\label{thm:cov-all-orders}
For $k\ge1$ and $F\in\cC$,
\begin{equation}\label{eq:cov-component}
 \sup_h|(\cD_kF)_h(l_{n_1},\ldots,l_{n_k})|
 \le C_{F,k}\frac{\prod_a\wt{n_a}}{\max_a\wt{n_a}},
 \qquad \sup_h\|\cD_kF(h)\|_{E_k}<\infty .
\end{equation}
For $N\ge1$,
\begin{equation}\label{eq:cov-tail}
 \sup_h\sum_{\max_a\langle j_a\rangle>N}
 \frac{|(\cD_kF)_h(l_{j_1},\ldots,l_{j_k})|^2}
      {\omega_{j_1}\cdots\omega_{j_k}}
 \le C_{F,k}\sum_{M>N}\frac{(1+\log M)^{k-1}}{M^3}.
\end{equation}
The estimates hold also for both horizontal conventions.
For $1<p<\infty$, $\cD_k:L^p\to L^p(E_k)$ and the joint operator
$(\cD_1,\ldots,\cD_k)$ are closable on $\cC$.
\end{theorem}
\begin{proof}
\emph{Ordinary derivatives.} Write $F_h(\phi)=F(h_\phi)$. For $F=J_{a,b_0}$ change of variables
gives
\[
 F_h(\phi)=\int_\T a(\phi(x))b_0(h(x))\phi'(x)\,\lambda(\dd x).
\]
The first variation of $a(\phi)\phi'$ in direction $v$ is
$(a(\phi)v)'$. Stieltjes integration by parts and further ordinary
differentiation therefore give, for $m\ge1$,
\[
 \partial_\phi^m F_h(\phi)[v_1,\ldots,v_m]
 =-\frac{1}{2\pi}\int_\T a^{(m-1)}(\phi(x))
       \prod_{a=1}^m v_a(x)\,\dd(b_0\circ h)(x).
\]
The variation of $b_0\circ h$ equals that of $b_0$. Thus the ordinary
derivatives at the identity on unnormalized Fourier inputs are
uniformly bounded, independently of the frequencies and $h$.
The chain rule gives the same assertion for $F\in\cC$.

\emph{Covariant components.} Let $C_k(\phi)$ be the coordinate components of the covariant
tensor, evaluated on constant coordinate vectors. Starting from
$C_1=\partial_\phi F_h$, one has
\begin{align*}
 C_{k+1}(\phi)(u,v_1,\ldots,v_k)
 &=\partial_\phi C_k(\phi)[u](v_1,\ldots,v_k)\\
 &\quad-\sum_{a=1}^k C_k(\phi)
 (v_1,\ldots,\Gamma_\phi(u,v_a),\ldots,v_k).
\end{align*}
By induction on $k$, every ordinary derivative at the identity
of $C_k$ has bound $C_{F,k,n}W(J)$, including its $n$ differentiation
directions in $J$. In the first term use the induction hypothesis at
order $n+1$. In the sum use the Leibniz rule,
Lemma~\ref{lem:cov-symbol} and the insertion bound. In the moving frame,
\[
 (\cD_k F)_{h_\phi}(l_{n_1},\ldots,l_{n_k})
   = C_k(\phi)(X_{n_1}(\phi),\ldots,X_{n_k}(\phi)).
\]
Indeed each derivative of a frame vector cancels the ordinary
derivative in $\nabla_{X_p}X_q=\partial_{X_p}X_q+
\Gamma_\phi(X_p,X_q)$. At the identity $X_p=-l_p$, proving
the component estimate in \eqref{eq:cov-component}.

If $P$ deletes $0,\pm1$, the coordinate projection is
$P_\phi=R_\phi P R_\phi^{-1}$. Its derivatives satisfy the same
multiplier bound by Lemma~\ref{lem:cov-multiplier}. To project at
each step, replace $C_1$ by $C_1\circ P_\phi$ and precompose each
output tensor of the recursion with $P_\phi$ in every slot. This is
the projected connection. The extended tensor vanishes on any
tuple with a vertical slot. Thus, in differentiating a horizontal
argument, only the horizontal part of its covariant derivative
contributes.
The same induction applies.

\emph{Summation and closure.} Since $\omega_j\asymp\langle j\rangle^3$,
the square of the component bound divided by the weights is at most
\[
 C_{F,k}|J|_+^{-2}\prod_{a=1}^k\wt{j_a}^{-1}.
\] Fix a slot attaining
the largest weight $M$. Its contribution after squaring and dividing
by the weights is bounded by $C M^{-3}$, and each remaining slot
contributes at most
$\sum_{\langle j\rangle\le M}\langle j\rangle^{-1}
 \le C(1+\log M)$ after summation. This gives \eqref{eq:cov-tail} and, summing over $M\ge1$, the
norm bound in \eqref{eq:cov-component}.
Each fixed component is in the complexification of $\cC$, by the
finite-frame recursion, the identity
$D_vJ_{a,b_0}=-J_{(av)',b_0}$ from \cite{C}, and the cylinder
chain rule. Measurability follows by finite truncation.

If $F_m\to0$ and $\cD_kF_m\to V$ in the indicated spaces, then
for $G\in\cA$ and any fixed finite tensor $K$,
\[
 \E_\nu[G\,V(K)]=\lim_m\E_\nu[F_mP_K^\top G]=0 .
\]
Use the boundedness of $P_K^\top G$ and test by cylinders in each
component. This gives $V=0$ and proves both closure statements.
For projection at every step the argument uses
$P_H\nabla_{v_1}v_b$ in \eqref{eq:dual-P}. The final projection
requires only horizontal test tensors.
\end{proof}

\subsection{Sobolev spaces and multiple divergences}\label{sec:3-3}
Closing the derivatives through order $k$ gives the Sobolev
norm used for products and composition. Integration of a tensor
of order $k$ involves the adjoint of the highest derivative alone.
We keep the two domains separate.

\passage{sub:3-3-1}
\label{sec:domains}

Fix $1<p<\infty$. Write $\cD_{k,p}$ for the closure of $\cD_k$ on $L^p$.
\begin{definition}\label{new:joint}
The domain of the joint closure of $(\cD_1,\ldots,\cD_k)$ is
denoted by $W^{k,p}=W^{k,p}(\R)$ with
\[
 \|F\|_{k,p}=\sum_{j=0}^k\|\cD_jF\|_{L^p(E_j)},\qquad
 W^{k,p}\subset\Dom\cD_{k,p}.
\]
\end{definition}
For $k=1$ the space so obtained uses the full gradient, with
$W^{1,2}=\Dom\widehat D$. Its horizontal restriction satisfies
\eqref{fd:full}. For higher $k$ the lower derivatives in the
norm retain information about the contractions that occur
under products. The converse will follow by interpolation in
Theorem~\ref{advm:all}.

If $I\subset\{1,\ldots,j\}$ and $B,C$ have respectively $|I|$
and $j-|I|$ slots, write $B\otimes_I C$ for the tensor obtained
by placing $B$ in the slots of $I$ and $C$ in the others, in
increasing order within each group. This placement preserves
the product of the two Hilbert norms. For a partition $\pi$
of $\{1,\ldots,j\}$ use $\bigotimes_{I\in\pi}^{\pi}B_I$ for
the corresponding placement of several factors. Write $\Pi_j$
for all such partitions. The slot order matters even for scalar
functions.

In the product formula take $1<p,q,r<\infty$ with
$1/r=1/p+1/q$. For the composition formula fix any $1<p<\infty$
and let $\phi\in C^k(\R)$ have
bounded derivatives of orders $1$ through $k$.
\Needspace{7\baselineskip}
\begin{proposition}\label{fd:sobproduct}
If $F\in W^{k,p}$ and $G\in W^{k,q}$, then $FG\in W^{k,r}$ and
\begin{align}
 \|FG\|_{k,r}&\le 2^k\|F\|_{k,p}\|G\|_{k,q},\label{fd:prodineq}\\
 \cD_j(FG)&=\sum_{I\subset\{1,\ldots,j\}}
          \cD_{|I|}F\otimes_I\cD_{j-|I|}G,\qquad 1\le j\le k .
 \label{fd:prodformula}
\end{align}
If $F\in W^{k,kp}$, then $\phi(F)\in W^{k,p}$ and
\begin{equation}\label{fd:chainhigh}
 \cD_j\phi(F)=
   \sum_{\pi\in\Pi_j}\phi^{(|\pi|)}(F)
      \bigotimes_{I\in\pi}^{\pi}\cD_{|I|}F,\qquad 1\le j\le k .
\end{equation}
\end{proposition}
\begin{proof}
For cylinders the covariant product rule differentiates each
factor once and acts on every existing argument by the connection.
For a fixed placement, the connection terms acting on slots in
$I$ are exactly those of the first factor, with the others
belonging to the second. Prepending the new slot to either factor
gives all subsets of $\{1,\ldots,j+1\}$ once. This proves
\eqref{fd:prodformula} inductively. By H\"older's inequality,
\[
 \|\cD_j(FG)\|_r\le\sum_{a=0}^j\binom ja
                    \|\cD_aF\|_p\|\cD_{j-a}G\|_q .
\]
Sum and use $\binom ja\le2^k$. Graph approximation of both factors
proves the assertion on the stated spaces.

For smooth $\phi$ and cylinders, differentiating
$\phi^{(|\pi|)}(F)$ gives a new singleton block. Differentiating
an existing tensor inserts the new index into its block. The block
containing that index uniquely determines the previous partition.
This proves \eqref{fd:chainhigh}. Approximation by convolution and
cutoff on the range of a cylinder gives the $C^k$ case.
Take cylinders $F_n\to F$ in $W^{k,kp}$ and almost surely along a
subsequence. For $m=|\pi|\le k$ the tensor products converge in
$L^{kp/m}$ by telescoping and H\"older's inequality. For the
fixed limiting product use dominated convergence on
$\phi^{(m)}(F_n)-\phi^{(m)}(F)$. The zeroth order term converges
in $L^p$ by the bound on $\phi'$. Closedness proves the formula.
\end{proof}

For example, $\cD_2(F^2)=2F\cD_2 F+2\widehat D F\otimes
\widehat D F$ for $F\in W^{2,2p}$ by the product rule.
In particular $\bigcap_{k\ge1,\,1<p<\infty}W^{k,p}$ is an
algebra. To integrate a kernel of order $k$ we next isolate
the top derivative.

\passage{sub:3-3-2}

Fix $1<p<\infty$ and write $q=p/(p-1)$. For $U\in L^p(E_k)$
the pairing with $\cD_kF$ is continuous in the graph norm of $F$.
To transfer the derivative to $U$ we need continuity in $\|F\|_q$
alone. For complex tensors we use the complexification of $\cC$
and the bilinear pairing.

\begin{definition}\label{def:int}
The multiple divergence of order $k\ge1$ in $L^p$ is the
transpose $I_{k,p}=(\cD_{k,q})^*$. We put $I_k=I_{k,2}$ and
$I_{0,p}(G)=G$. Its domain consists of the $U\in L^p(E_k)$
satisfying
\begin{equation}\label{eq:maximal}
 N_{k,p}(U):=
 \sup_{\substack{F\in\cC\\ \|F\|_q\le1}}
       |\E_\nu[(\cD_kF)(U)]|<\infty .
\end{equation}
On this domain $I_{k,p}(U)$ is the unique element of $L^p$ satisfying
\begin{equation}\label{eq:intro-I}
 \E_\nu[F I_{k,p}(U)]=\E_\nu[(\cD_k F)(U)],\qquad F\in\cC.
\end{equation}
\end{definition}

Indeed, a bounded functional in \eqref{eq:maximal} extends
uniquely to $L^q$ by density. The representing function gives
\eqref{eq:intro-I} and the equality extends to $\Dom\cD_{k,q}$
by graph approximation. Conversely, \eqref{eq:intro-I} implies
the bound in \eqref{eq:maximal} by H\"older's inequality.
Thus the operator is closed, $\|I_{k,p}(U)\|_p=N_{k,p}(U)$, and
$\E_\nu I_{k,p}(U)=0$ for $k\ge1$. Its domain is dense since
for every finite Fourier tensor $K$,
\begin{equation}\label{eq:dual-core}
 I_{k,p}(G K)=P_K^\top G,\qquad G\in\cA.
\end{equation}
The definitions agree on common domains. When $U$ is horizontal,
the full adjoint restricted to these inputs gives the adjoint of
the final horizontal derivative, directly by \eqref{eq:maximal}.
In particular,
\[
 \Dom I_1\cap L^2(H)=\Dom\delta,\qquad I_1(U)=D^*U=\delta U
 \quad(U\in\Dom\delta).
\]
Write $I_k^{\rm pr}$ for the
adjoint with projection after each step.

Choose a real orthonormal basis $(\varphi_i)_{i\ge0}$ of $L^2$
contained in $\cC$, with $\varphi_0=1$, whose finite span is graph
dense for $\cD_{k,2}$. Such a sequence is obtained by orthonormalizing
a countable graph-dense subset of $\cC$ containing $1$, since the
graph is separable. The union of countably many such subsets works
simultaneously for all $k$. Define
\[
 b_{k,i}(U)=\E_\nu[(\cD_k\varphi_i)(U)] .
\]

\begin{proposition}\label{thm:exact}
For $U\in L^2(E_k)$ one has
\[
 U\in\Dom I_k\quad\Longleftrightarrow\quad
            \sum_i|b_{k,i}(U)|^2<\infty .
\]
For $U,V$ in the respective adjoint domains,
\begin{align}
 I_k(U)&=\sum_i b_{k,i}(U)\varphi_i \quad\text{in } L^2,\label{eq:parseval}\\
 \E_\nu[I_k(U)\overline{I_l(V)}]
   &=\sum_i b_{k,i}(U)\overline{b_{l,i}(V)} .\label{eq:covar}
\end{align}
For finite Fourier tensors $K,L$ and $G,H_0\in\cA$,
\begin{equation}\label{eq:gram-finite}
 \E_\nu[I_k(GK)\overline{I_l(H_0L)}]
     =\E_\nu[G P_K(\overline{P_L^\top H_0})].
\end{equation}
\end{proposition}
\begin{proof}
Necessity and \eqref{eq:covar} follow by Parseval. Conversely, the
sum in \eqref{eq:parseval} represents the required functional on the
finite span. Graph density extends the equality to $\cC$, proving
\eqref{eq:maximal}. For \eqref{eq:gram-finite} use the finite
transpose on $\cA$.
\end{proof}

Formula \eqref{eq:covar} identifies the integral with an isometry on
the quotient by its kernel in the norm $\|(b_{k,i})_i\|_{\ell^2}$.
This norm uses the law and the derivative. The finite
Gram matrices for a single kernel will be constructed in
Section~\ref{sec:4-2}.

\passage{sub:3-3-3}

A rotation separates deterministic kernels according to the sum
of their frequencies. Put $\Phi_\theta h=h\circ R_\theta$. For
$K\in E_k$ deterministic, write $K[N]$ for the orthogonal projection
onto the modes satisfying $\sum_j n_j=N$. Then for $k\ge1$,
\begin{equation}\label{eq:block}
 K\in\Dom I_k \quad\Longleftrightarrow\quad
 K[N]\in\Dom I_k\ \text{for every }N,\quad
             \sum_{N\in\Z}\|I_k(K[N])\|_2^2<\infty.
\end{equation}
The sum is then $\|I_k(K)\|_2^2$.
Indeed right rotation $h\mapsto h\circ R_\theta$ preserves $\nu$.
Conjugating the flow and using the frequency rule in the connection
gives, for $N=\sum_j n_j$,
\[
 (\cD_k(F\circ\Phi_\theta))(h)[l_{n_1},\ldots,l_{n_k}]
 =e^{\ii N\theta}(\cD_k F)(\Phi_\theta h)[l_{n_1},\ldots,l_{n_k}].
\]
By continuity in the tensor slots and invariance of $\nu$, for
$K\in\Dom I_k$,
\begin{align*}
 \E_\nu[(\cD_k F)(K[N])]
 &=\int_\T e^{-\ii N\theta}\E_\nu[(F\circ\Phi_\theta)I_k(K)]
                          \,\lambda(\dd\theta)\\
 &=\E_\nu\left[F\int_\T e^{\ii N\theta}I_k(K)\circ\Phi_\theta
                          \,\lambda(\dd\theta)\right].
\end{align*}
Hence $I_k(K[N])$ is the projection onto right weight $-N$. Conversely, finite sums converge in the graph
by orthogonality and closedness. On a single strict sign cone every
block is finite. There \eqref{eq:block} and \eqref{eq:gram-finite}
are a necessary and sufficient condition solely in terms of finite
matrices. In mixed signs a fixed total frequency can have infinitely
many decompositions.

We can also transpose the ordered derivative if we strengthen the
norm in its later slots. Fix $b_j>j-1/2$ and put $B=\bigotimes_{j=1}^k H^{b_j}_{\hor}$.
On cylinders define $R_k F$ by
\[
 (R_k F)(l_{n_1},\ldots,l_{n_k})
     =\partial_{n_1}\cdots\partial_{n_k}F,\qquad |n_j|\ge2.
\]
By \eqref{eq:slots-raw}, $R_k F$ takes values in $B^*$ and is
bounded. The same component test as in Theorem~\ref{thm:cov-all-orders}
shows that $R_k:L^q\to L^q(B^*)$ is closable on $\cC$.
The transpose of this closure is the closed ordered divergence on
$L^p(B)$, with domain given by \eqref{eq:maximal} upon replacing
$\cD_k$ by $R_k$. For $G\in\cA$ its value on a single Fourier tensor is
\[
 \cJ_k(G l_{n_1}\otimes\cdots\otimes l_{n_k})
       =T_{n_k}\cdots T_{n_1}G .
\]
This proves density of the domain. The same reasoning includes the
three low modes by using $1+|n_j|$ in \eqref{eq:slots-raw}.

The restrictions on $b_j$ here ensure that the test derivatives
are in $B^*$. The next section determines the weights for a bounded
map on deterministic inputs. On the intersection of these two
deterministic tensor spaces the constructions agree, by simultaneous
Fourier truncation and closedness. Proposition~\ref{prop:raw-collapse}
precludes an analogous closed ordered extension at the fourth-order
Weil--Petersson weights.\par

\subsection{Iteration and products}\label{sec:3-4}
\label{bk:10}
The definition by duality leaves two questions. When can the $k$
integrations be carried out successively? How does multiplication
by a random variable pass through the integral? The first question
uses adjoints on tensors of positive rank. The second uses the
product rule of Proposition~\ref{fd:sobproduct}.

\passage{sub:3-4-1}
\label{sec:products}

A covariant derivative adds one tensor slot. Its adjoint removes
that slot and differentiates the remaining frame vectors. The
order of removal matters when an integral is evaluated in steps.

Fix $1<p<\infty$ and $q=p/(p-1)$. Let $\delta_{m,p}$ denote
the transpose of the minimal tensor derivative from $L^q(E_m)$
to $L^q(E_{m+1})$ of Proposition~\ref{prop:cov-minimal}.
In particular $\delta_{0,p}=I_{1,p}$.
For $G\in\cA$ and finite Fourier fields $v,w_1,\ldots,w_m$,
put $W=w_1\otimes\cdots\otimes w_m$. Metric compatibility gives
\begin{equation}\label{eq:tensor-div}
 \delta_{m,p}(G v\otimes W)=(T_vG)W
    -G\sum_{a=1}^m w_1\otimes\cdots\otimes\nabla_v w_a
                                   \otimes\cdots\otimes w_m.
\end{equation}
Indeed, test against a finite cylinder tensor and use skew symmetry
of the connection matrix in its tensor slots.

Starting with $V_0=U$, write $V_j=\delta_{k-j,p}V_{j-1}$ when
defined.

\begin{proposition}\label{prop:iteration}
If $V_1,\ldots,V_k$ exist, then $U\in\Dom I_{k,p}$ and
\[
 I_{k,p}(U)=\delta_{0,p}\delta_{1,p}\cdots\delta_{k-1,p}U .
\]
\end{proposition}
\begin{proof}
Fix $F\in\cC$. By Proposition~\ref{prop:cov-minimal} each
derivative belongs to the minimal tensor domain needed in the
next step. Hence, for $0\le j<k$,
\[
 \E_\nu\langle\cD_{k-j}F,V_j\rangle
   =\E_\nu\langle\cD_{k-j-1}F,V_{j+1}\rangle .
\]
Iteration gives $\E_\nu[(\cD_kF)(U)]=\E_\nu[F V_k]$.
The assertion follows from \eqref{eq:maximal}.
\end{proof}
The converse fails. In Section~\ref{sec:6-4} we construct a
kernel for which the single adjoint exists but the first
intermediate divergence does not.

\passage{sub:3-4-2}

Put $[k]=\{1,\ldots,k\}$. For $S\subset[k]$ and a covariant $|S|$-tensor $A$, define
$\Slot_S(A,U)$ by pairing $A$ with the slots of $U$ in $S$ in
increasing order, leaving the other slots in their original order.
For $S=\varnothing$ this is scalar multiplication. In particular,
for $U=G\,v_1\otimes\cdots\otimes v_k$ the result is
$G A(v_S)\bigotimes_{j\notin S} v_j$.

In the Hilbert tensor norms,
$\|\Slot_S(A,U)\|\le\|A\|\,\|U\|$ by Cauchy--Schwarz.
Let $1<p<\infty$, $F\in\cC$, $U\in\Dom I_{k,p}$. Assume that
$\Slot_S(\cD_{|S|}F,U)\in\Dom I_{k-|S|,p}$ for each nonempty $S$.
\begin{proposition}\label{thm:leibniz}
We have $FU\in\Dom I_{k,p}$ and
\begin{equation}\label{eq:product}
 F I_{k,p}(U)=\sum_{S\subset[k]}
 I_{k-|S|,p}\big(\Slot_S(\cD_{|S|}F,U)\big).
\end{equation}
The finite-component formula also holds for $F\in\cA$ and finite
Fourier tensors with coefficients in $\cA$.
\end{proposition}
\begin{proof}
For $G\in\cC$, set $U_S=\Slot_S(\cD_{|S|}F,U)$. Applying
\eqref{fd:prodformula} to $FG$ and transposing the terms with
$S\ne\varnothing$, we obtain
\[
 \E_\nu[(\cD_k G)(FU)]
 =\E_\nu\!\left[G\left(FI_{k,p}(U)-
          \sum_{\varnothing\ne S\subset[k]} I_{k-|S|,p}(U_S)\right)\right].
\]
The expression multiplying $G$ belongs to $L^p$. By
\eqref{eq:intro-I} it equals $I_{k,p}(FU)$.
On $\cA$ with finite tensors the same argument uses
Lemma~\ref{lem:test}, evaluating only finitely many components.
\end{proof}

For finite $U,V$ with coefficients in $\cA$, take $F=I_l(V)$
in \eqref{eq:product} to get
\begin{equation}\label{eq:two-integrals}
 I_l(V)I_k(U)
 =\sum_{S\subset[k]}
 I_{k-|S|}\big(\Slot_S(\cD_{|S|} I_l(V),U)\big).
\end{equation}
Here a derivative inside a finite contraction is evaluated
componentwise. For example, for finite fields $u,v$ the formula
at $k=l=1$ reads
\[
 \rho_u\rho_v=I_1(\rho_v u)+D_u\rho_v
             =I_1(\rho_u v)+D_v\rho_u .
\]
The difference of the derivative terms is
$D_u\rho_v-D_v\rho_u=\rho_{[u,v]}$ by Lemma~\ref{lem:test}.
In \eqref{eq:two-integrals} the coefficients may thus be random
even for deterministic $U,V$.
To determine the closed span of these products we shall express
the integrals as polynomials in the conformal coefficients.

\subsection{The rotation mark and orthogonal expansions}\label{sec:3-5}
\label{sec:complete}

An inverse angle $q_z$ detects the rotation of the exterior
parametrization. The scores of deterministic directions depend
only on the interior map $f_h$. Does integration of higher order
recover the missing rotation?

\passage{sub:3-5-1}

For the normalized pair of \eqref{fd:normal} put
\[
 \chi=\frac{a_\infty}{|a_\infty|},\qquad U_j=a_\infty^{-j},\quad
 U_{-j}=\overline{U_j}\quad(j\ge0).
\]
The mark $\chi$ is uniform and independent of $f_h$
\cite[Section 8]{D}. For $j\in\Z$ put $\mathcal V_{j,-1}=\{0\}$.
Letting $K$ range over finite horizontal Fourier tensors of the
indicated order, define for $r\ge0$
\[
 \mathcal V_{j,r}=
 \overline{\operatorname{span}}\{I_k(U_jK):0\le k\le r\}.
\]
The closure is in $L^2(\nu)$. Write
$\cK_{j,r}=\mathcal V_{j,r}\ominus\mathcal V_{j,r-1}$.
We shall determine the closed span for each $j$, starting with the
action of a single transpose on the conformal coefficients.
The case $j=0$ corresponds to deterministic kernels.

Let $\nu^\#$ be the law of $f_h$ and put
$b(f_h)=\log|a_\infty|$. This is a function of $f_h$ since the
modulus of the exterior derivative is fixed by the Jordan domain.
By \cite[(8.1)--(8.2)]{D}, modulo null sets,
\begin{equation}\label{eq:mark-product}
 a_\infty=e^{b(f_h)}\chi,\qquad 0\le b(f_h)<\infty,\qquad
 \chi=e^{\ii\alpha},\qquad
 \dd\nu=\dd\nu^\#(f_h)\,\frac{\dd\alpha}{2\pi}.
\end{equation}
Write $\cP=\C[a_1,a_2,\ldots]$, where $\deg a_n=n$. Write $\cP_N$ for the homogeneous
subspace of degree $N$, with $\cP_N=0$ for negative $N$. Set
$\mathcal B=\operatorname{span}\{p\overline q:p,q\in\cP\}$.
Thus $U_j=e^{-|j|b}\chi^{-j}$ for every $j\in\Z$.
Write $\mathcal H_j=\chi^{-j}L^2(\nu^\#)$.
We use $\langle F,G\rangle_2=\E_\nu[F\overline G]$ for orthogonality
and the bilinear pairing for transposition.

For a Fourier tensor $K=l_{n_1}\otimes\cdots\otimes l_{n_k}$ recall
\[
 \cJ_k(U_jK)=T_{n_k}\cdots T_{n_1}U_j,\qquad
 \cJ_0(U_j)=I_0(U_j)=U_j .
\]
The full frame allows all $n_i\in\Z$. A horizontal word has $|n_i|\ge2$
in every slot. For horizontal $K$, $I_k(U_jK)$ uses the full
connection and restricts the slots at the end. As before, $I_k^{\rm pr}$ projects at every step and
$I_0^{\rm pr}(U_j)=U_j$. All tensors in the algebraic span are finite Fourier tensors.

\passage{sub:3-5-2}

Let $b_n,s_n$ be the coefficients of $z^{n-2}$ in
$((f_h)'/f_h)^2-z^{-2}$ and $S f_h$, respectively, and set
$t_n=b_n+(c_{\rm L}/12)s_n$. Denote the coefficient derivations
of \cite[(8.4)--(8.5)]{D} by $\ell_n$ to distinguish them from the
circle fields $l_n$. For $j\ge0$ and $n>0$ let
\begin{align*}
 L_n^{(j)}&=\ell_n,\qquad
 L_0^{(j)}=\sum_{r\ge1}r a_r\partial_{a_r}+(j+1)\operatorname{Id},\\
 L_{-n}^{(j)}p&=\ell_{-n}p+(t_n+jb_n)p .
\end{align*}
For integers $m,n$ the relations of \cite[(8.13)--(8.16)]{D} read
\[
 [L_m^{(j)},L_n^{(j)}]=(m-n)L_{m+n}^{(j)}
 +\frac{c_{\rm L}}{12}(m^3-m)\mathbf1_{\{m+n=0\}}\operatorname{Id}.
\]
The constant polynomial is annihilated by the positive modes
and has $L_0^{(j)}$-eigenvalue $j+1$.
In particular,
\begin{equation}\label{eq:mark-cyclic}
 \cP=\operatorname{span}
 \{L_{-r_1}^{(j)}\cdots L_{-r_d}^{(j)}1:d\ge0,\ r_i\ge1\}.
\end{equation}
Indeed, the Verma module maps to $\cP$ by sending its highest
weight vector to $1$. With $\beta=\sqrt\kappa/2$, the exceptional highest weights are
\[
 \frac{(\beta+\beta^{-1})^2-(a\beta+b\beta^{-1})^2}{4}
      \le0,\qquad a,b\in\{1,2,\ldots\}.
\]
Since $j+1>0$, the Verma module is irreducible by the determinant
criterion used in \cite[(8.13)--(8.16)]{D}. The homomorphism is
nonzero, hence injective. At level $N$ its source has the basis of
ordered negative words and its target the monomials of degree $N$.
Both are indexed by partitions of $N$, proving \eqref{eq:mark-cyclic}.

\begin{lemma}\label{lem:mark-action}
For $j\ge0$, $p,q\in\cP$ and $n\ge1$,
\begin{align}
 T_{-n}(U_jp\overline q)
 &=-\ii U_j\big((L_{-n}^{(j)}p)\overline q
                   -p\overline{\ell_n q}\big),\label{eq:mark-minus}\\
 T_n(U_jp\overline q)
 &=\ii U_j\big(p\overline{L_{-n}^{(0)}q}
                   -(\ell_n p)\overline q\big).\label{eq:mark-plus}
\end{align}
Both transposes leave $U_j\mathcal B$ invariant.
\end{lemma}
\begin{proof}
For $n\ge2$, \cite[(8.6)--(8.8)]{D} gives
\[
 \partial_n(U_jp)=\ii U_j\ell_n p,\qquad
 \partial_{-n}(U_jp)=\ii U_j(\ell_{-n}p+jb_np),\qquad
 \rho_{l_n}=\ii\overline{t_n},\quad \rho_{l_{-n}}=-\ii t_n.
\]
Inserting $\partial_{\pm n}\overline q
=\overline{\partial_{\mp n}q}$ gives the assertions.
For the low modes use Lemma~\ref{lem:test},
\begin{equation}\label{eq:mark-bracket}
 [T_m,T_n]=-\ii(m-n)T_{m+n}.
\end{equation}
In particular $T_{-1},T_1,T_0$ are obtained from the pairs
$(2,-3),(3,-2),(2,-2)$, respectively. In the first two commutators
the two factors of $p\overline q$ act independently. The relations
$[L_2^{(j)},L_{-3}^{(j)}]=5L_{-1}^{(j)}$ and
$[L_3^{(j)},L_{-2}^{(j)}]=5L_1^{(j)}$ give
\eqref{eq:mark-minus}--\eqref{eq:mark-plus} at $n=1$.
For $p\in\cP_a$, $q\in\cP_b$, right rotation also gives
\[
 T_0(U_jp\overline q)=-\ii(j+a-b)U_jp\overline q .
\]
\end{proof}

The bracket recovers the low modes in ordered words. For the
covariant derivative the first two slots of a Hessian are
symmetric. To recover a low mode in another slot we commute two
derivatives acting on that slot.

\begin{lemma}\label{lem:mark-curvature}
Let $K=l_{n_1}\otimes\cdots\otimes l_{n_m}$ have $r$ modes in
$\{0,\pm1\}$.
Then $I_m(U_jK)$ is a finite linear combination of $I_k(U_jK')$
with horizontal $K'$ and $k\le m+2r$.
\end{lemma}
\begin{proof}
Use $R(u,v)=[\nabla_u,\nabla_v]-\nabla_{[u,v]}$.
On a smooth orbit, the Ricci identity for the covariant $m$-tensor
$\cD_mF$ gives, for $F\in\cC$ and $W=(w_1,\ldots,w_m)$,
\begin{equation}\label{eq:mark-ricci}
 \begin{aligned}
 &(\cD_{m+2}F)(u,v,W)-(\cD_{m+2}F)(v,u,W)\\
 &\qquad=-\sum_{a=1}^m(\cD_mF)
 (w_1,\ldots,R(u,v)w_a,\ldots,w_m).
 \end{aligned}
\end{equation}
Indeed the differentiated first slot subtracts
$\nabla_{\nabla_u v-\nabla_v u}=\nabla_{[u,v]}$.
All computations use finite Fourier fields.
Writing $R(l_x,l_y)l_z=R_{x,y,z}l_{x+y+z}$, the connection
$\nabla_{l_x}l_y=\ii c(x,y)l_{x+y}$ yields
\[
 R_{x,y,z}=-c(y,z)c(x,y+z)+c(x,z)c(y,x+z)
                 +(x-y)c(x+y,z).
\]

For $p\in\{-1,0,1\}$, take a large positive integer $t$ and set
$d=t-p$. Substitution from \eqref{eq:cov-b} gives
\begin{align*}
 R_{t+2,-2,p-t}
 &=(t+4)(t-p/2)
    -(t+2-p/2)\frac{(d+4)d(d-1)}{(d+2)(d+3)}\\
 &=(4+p)t+O(1).
\end{align*}
In the middle product of the curvature formula, $c(t+2,p-t)=0$
for $p=0,1$, while $c(-2,1)=0$ for $p=-1$.
The fraction in the display equals $d-2+12/((d+2)(d+3))$.
In particular the curvature coefficient is nonzero for large $t$.

Induct on the number of low slots, simultaneously for all lengths.
For $r=0$ take $K'=K$ and $k=m$. Choose a low slot $l_p$ of
$K$, replace it by $l_{p-t}$ to obtain $W$, and set
$u=l_{t+2}$, $v=l_{-2}$. The selected term on the right of
\eqref{eq:mark-ricci} is a nonzero multiple of $(\cD_mF)(K)$.
Every other replacement changes a fixed frequency $q$ to $q+t$,
which is horizontal for large $t$. Thus every remaining term on both
sides has at most $r-1$ low slots and length at most $m+2$.
Solve for the selected term, multiply by $U_j$ and integrate.
Each component is a finite linear combination of ordered derivatives,
so Lemma~\ref{lem:mark-action} represents its transpose by a bounded
function. Cylinder tests determine these functions in $L^2$. The induction gives the bound
$(m+2)+2(r-1)=m+2r$.
\end{proof}

\passage{sub:3-5-3}

We now identify the algebraic span of each family.

\begin{proposition}\label{thm:mark-completeness}
For $j\in\Z$ and any of the three families
$P_k=\cJ_k,I_k,I_k^{\rm pr}$,
\[
 \operatorname{span}\{P_k(U_jK): k\ge0,\ K\text{ horizontal}\}
   =U_j\mathcal B .
\]
For $\cJ_k$ and $I_k$ the same equality holds with the full
frame in place of the horizontal frame.
\end{proposition}
\begin{proof}
Fix $j\ge0$. By \eqref{eq:mark-bracket} every full word is a finite
linear combination of horizontal words on the same seed. Their span
is contained in $U_j\mathcal B$ by Lemma~\ref{lem:mark-action}.
Taking $q=1$ in \eqref{eq:mark-minus} and using \eqref{eq:mark-cyclic}
gives all $U_jp$. For a negative-mode descendant $q$ of $1$ in
the representation of weight one,
\[
 U_jp\overline{L_{-n}^{(0)}q}
   =-\ii T_n(U_jp\overline q)+U_j(\ell_n p)\overline q .
\]
Induction on the number of factors generating $q$ gives
$U_j\mathcal B$. Complex conjugation exchanges the signs of all the
modes and gives the result for $j<0$.

For the full connection, each $\nabla_{l_m}l_n$ is a constant multiple
of $l_{m+n}$ \cite[Section~3]{U}. The covariant derivative with the
new slot first therefore has the expansion
\[
 (\cD_k F)(K)=\partial_{n_1}\cdots\partial_{n_k}F
      +\sum_{r=1}^{k-1}\sum_{\boldsymbol m\in\Z^r}
       c_{K,\boldsymbol m}\partial_{m_1}\cdots\partial_{m_r}F,
\]
with only finitely many terms. Transpose against $U_j$ on the
defining core. Every term is represented by a bounded word, so
$U_jK$ belongs to the adjoint domain. This triangular relation has
diagonal coefficient one and can be inverted by induction on $k$.
It preserves the spans through each order in the full frame.
By Lemma~\ref{lem:mark-curvature} the full covariant span is
already generated by horizontal tensors when all orders are allowed.
For the connection projected at each differentiation, all shorter
words in the triangular relation are horizontal. In that case
triangular inversion alone gives equality with the horizontal
ordered span through each order.
\end{proof}

Different orders can have nonzero covariance.
For example,
\[
 [T_{-2},T_{-3}]1=-\ii T_{-5}1\ne0 .
\]
For the covariant integrals put
$C_n=2n+(c_{\rm L}/12)(n^3-n)$. The relations
$\ell_2t_4=6t_2$, $\ell_2t_2=C_2$ and $\ell_4t_4=C_4$
follow from the Virasoro commutators applied to $1$.
Using $\nabla_{l_2}l_2=-(3\ii/5)l_4$ and transposing on coefficient
polynomials gives
\[
 \E_\nu\!\left[t_4 I_2(l_2\otimes l_2)\right]
  =\E_\nu\!\left[(\partial_2^2+(3\ii/5)\partial_4)t_4\right]
  =-6C_2-\tfrac35 C_4 .
\]
Since $I_1(l_4)=\ii\overline{t_4}$, orders one and two also have
a nonzero Hermitian pairing in the covariant construction.

For $j\ge0$ define
\[
 \mathfrak b_j(p,q)=\E_\nu[|U_j|^2p\overline q],\qquad
 M_j=\mathfrak b_j(1,1)=\E_\nu[e^{-2jb}]>0 .
\]
Apply \eqref{eq:weak-ibp} to $U_jp$ and $\overline{U_jq}$,
using $T_{-n}(U_jp)=-\ii U_jL_{-n}^{(j)}p$ and
$\partial_{-n}\overline{U_jq}=-\ii\overline{U_j\ell_n q}$.
We obtain the pairing of \cite[Section~8.4]{D},
\begin{equation}\label{eq:mark-gram}
 \mathfrak b_j(L_{-n}^{(j)}p,q)=\mathfrak b_j(p,\ell_n q),\qquad n\ge1 .
\end{equation}
Homogeneous degrees are orthogonal by
right rotations. Thus \eqref{eq:mark-cyclic} and
\eqref{eq:mark-gram} reduce every pairing to $M_j$ and finite
polynomial operations. In particular,
\[
 \langle U_jp\overline q,U_jr\overline s\rangle_2=\mathfrak b_j(ps,rq).
\]
The conjugate identity covers the negative indices.

\passage{sub:3-5-4}

To obtain an orthogonal expansion we subtract from each integral
its projection onto the closed span of all lower orders with the
same mark.
Fix one of the families of Proposition~\ref{thm:mark-completeness} and
one of its allowed frames. Let $\mathcal V_{j,r}$ be the closed span
of the integrals with seed $U_j$ and orders at most $r$. Denote its
orthogonal projection by $P_{j,r}$ and set $\mathcal V_{j,-1}=0$,
$P_{j,-1}=0$. Put
\[
 \cK_{j,r}=\mathcal V_{j,r}\ominus\mathcal V_{j,r-1}.
\]

For a partition $\lambda$ of $N$ let $\ell(\lambda)$ denote
its length and $m_1(\lambda)$ the number of parts equal to one.
In the dimension formula below take $\epsilon=0$ in the full frame,
$\epsilon=1$ for horizontal ordered integrals and for the stepwise
projected connection.

\begin{proposition}\label{thm:increments}
For every $j\in\Z$,
\[
 \cK_{j,0}=\C U_j,\qquad
 \dim\cK_{j,r}=\infty\quad (r\ge1).
\]
For $j\ge0$ and the choices of frame specified by $\epsilon$,
\[
 \dim(\cK_{j,r}\cap U_j\cP_N)
  =\#\{\lambda\vdash N:\ell(\lambda)+\epsilon m_1(\lambda)=r\}.
\]
\end{proposition}
\begin{proof}
Fix $j\ge0$ and let $\mathcal L_{j,r}$ denote
the span of the polynomials
\[
 p_\lambda=L_{-\lambda_1}^{(j)}\cdots L_{-\lambda_b}^{(j)}1,
 \qquad \lambda_1\ge\cdots\ge\lambda_b\ge1,\quad b\le r.
\]
By \eqref{eq:mark-cyclic} and the negative commutation relations,
the $p_\lambda$ of weight $N$, allowing all lengths, form a basis of $\cP_N$.
They remain independent in the norm $\mathfrak b_j$. Indeed the
radical of this form on polynomials is a submodule by
\eqref{eq:mark-gram}, its adjoint identity and degree orthogonality.
Irreducibility and $M_j>0$ force this radical to vanish.

\emph{The full frame.} Write $P_j^+$ for the projection onto
$\overline{U_j\cP}$. For full-frame integrals we claim that
\begin{equation}\label{eq:hol-projection}
 P_j^+\mathcal V_{j,r}=\overline{U_j\mathcal L_{j,r}}
               \subset \mathcal V_{j,r}.
\end{equation}
By triangular inversion it suffices to work with ordered words.
Such a word through order $r$ is a sum of terms $U_jp\overline q$
with $p\in\mathcal L_{j,r}$ and $q\in\cP$.
In fact negative generators increase the length by at most one.
Commuting a positive generator through a product of negative
generators never increases its length, by the Virasoro relations.
The zero mode preserves length.

For $p=p_\lambda$, $b\le r$, and a polynomial $v$, the pairing with
$U_jv$ is
\[
 \mathfrak b_j(p_\lambda,qv)
  =\mathfrak b_j(1,\ell_{\lambda_b}\cdots\ell_{\lambda_1}(qv)).
\]
Apply the product rule to these $b$ derivations. Since
$\mathfrak b_j(1,xy)=M_j\overline{x(0)y(0)}$ for polynomials
$x,y$, with $0$ denoting zero coefficient coordinates, each term is
a constant times $\mathfrak b_j(1,\ell_{i_a}\cdots\ell_{i_1}v)$,
$a\le b$. Transposing back gives a pairing with a polynomial of
length at most $b$. This proves the inclusion of the projection in
the right side of \eqref{eq:hol-projection}. Every $U_jp_\lambda$
is obtained up to a scalar by purely negative ordered words, giving
the reverse inclusion and the claim.

In particular, for $r\ge1$ and $p\in\cP_N$,
\[
 U_jp\in\cK_{j,r}
 \iff p\in\mathcal L_{j,r}\cap\cP_N,\quad
 p\perp_{\mathfrak b_j}\mathcal L_{j,r-1}\cap\cP_N .
\]
Indeed \eqref{eq:hol-projection} tests both membership and
orthogonality within the holomorphic subspace, and the levels are
orthogonal. The dimension is therefore the difference between the
partition counts for lengths at most $r$ and $r-1$.

\emph{Horizontal words.} Give $L_{-1}^{(j)}$ weight two and
each other negative generator weight one, keeping the level $N$
as a separate grading. A horizontal negative generator adds one
to this weight. A positive generator commuted through a negative
word either passes a factor or replaces it by a commutator.
As long as this commutator is positive, one negative factor has
been removed. At termination at most one new negative factor has
appeared, of weight at most two, in place of at least one old
factor. A zero or central term does not raise the weight. Reordering
the remaining negative generators cannot increase it since the
bracket of two negative modes has index at most $-2$. Thus each
horizontal step raises the weight by at most one. The product-rule
projection above only retains subwords, so it respects the same
bound. Conversely, $T_{-1}$ is a scalar multiple of $[T_2,T_{-3}]$,
and every negative word of weight at most $r$ can be produced with
at most $r$ horizontal operators. This proves \eqref{eq:hol-projection}
with weighted length and hence the second count. The stepwise
projected spaces agree through every order by triangular inversion.

\emph{Projection at the last step.} For the full connection
restricted at the end, take partitions of
$N$ with exactly $r$ parts, all at least two. Each corresponding
$U_jp_\lambda$ belongs to the horizontal
span through order $r$, since all mergers of negative horizontal
modes remain horizontal. Their classes are independent modulo the
full span through order $r-1$ by \eqref{eq:hol-projection}. This
also implies independence modulo the horizontal span through order
$r-1$. Such partitions exist for every $N\ge2r$. The spaces
through each order are invariant under right rotations. Thus the
residuals after projection at distinct levels remain orthogonal. This proves infinite
dimension. Conjugation gives the assertion for $j<0$.
\end{proof}

For a finite word $Y$ of order $r$ on the seed $U_j$ the adjusted
integral is $Y-P_{j,r-1}Y$. These adjusted integrals span a dense
subspace of $\cK_{j,r}$. The projection is the strong limit
of the projections onto increasing finite lists of lower words.
After removing dependent columns, let $Z_1,\ldots,Z_d$ denote
the remaining words and put $G_{ab}=\langle Z_b,Z_a\rangle_2$.
The finite projection is
\[
 \sum_{a,b=1}^d Z_a(G^{-1})_{ab}\langle Y,Z_b\rangle_2 ,
\]
with pairings computed from \eqref{eq:mark-gram}. In the full frame triangular
inversion identifies the ordered and covariant spaces through
every order. On horizontal inputs it identifies the ordered and
stepwise projected spaces through every order.

The orthogonal differences now give the expansion on the whole welding space.

\begin{theorem}\label{thm:main3}
The subspaces $\cK_{j,r}$ are mutually orthogonal, and
\[
 \bigoplus_{r\ge0}\cK_{j,r}
   =\chi^{-j}L^2(\sigma(f_h),\nu),\qquad
 L^2(\nu)=\bigoplus_{j\in\Z,\ r\ge0}\cK_{j,r}.
\]
For every $j\in\Z$, $\dim\cK_{j,r}=\infty$ if $r\ge1$.
\end{theorem}
\begin{proof}
For each mark $j$, Proposition~\ref{thm:mark-completeness} gives
\[
 \overline{\bigcup_r\mathcal V_{j,r}}
      =\overline{U_j\mathcal B}.
\]
Here $\mathcal B$ is a conjugation-stable algebra separating
points on the compact class of normalized univalent functions.
By Stone--Weierstrass it is dense in
$L^2(e^{-2|j|b}\nu^\#)$. Multiplication by $U_j$ is an isometry from
this space onto $\mathcal H_j$, since $b$ is finite almost surely.
The direct sum follows from \eqref{eq:mark-product}.

The orthogonal differences of these nested projections therefore give
\begin{align*}
 F&=\sum_{j\in\Z}\sum_{r\ge0}(P_{j,r}-P_{j,r-1})F
       \quad\text{in }L^2(\nu),\\
 \|F\|_2^2&=\sum_{j\in\Z}\sum_{r\ge0}
                 \|(P_{j,r}-P_{j,r-1})F\|_2^2.
\end{align*}
The dimension assertion follows from Proposition~\ref{thm:increments}.
The proof applies to the three choices of integral in
Proposition~\ref{thm:mark-completeness}.
\end{proof}

In particular the closed span of deterministic integrals and
constants is exactly $L^2(\sigma(f_h),\nu)$. To see what is lost
when we omit the mark, consider a single inverse point.

\begin{example}
Take $n\ne0$. To project $\exp(\ii n q_z)$ onto $\mathcal H_0$,
observe that the interior map is fixed by left rotation and
\[
 \int_\T \exp(\ii n q_z(R_\theta\circ h))\,\lambda(\dd\theta)
 =\int_\T \exp(\ii n q_y(h))\,\lambda(\dd y).
\]
By \eqref{eq:mark-product} the right hand side is the conditional
mean given the interior map. Thus the part orthogonal to
$\mathcal H_0$ is obtained by subtracting this mean. Its conditional
variance is strictly positive, since $y\mapsto\exp(\ii n q_y(h))$
is continuous and nonconstant.
\end{example}

The finite projections involve Gram matrices of integrals.
To pass from finite sums to general kernels we need control of
these matrices as the frequencies increase. The next section
determines the sharp Sobolev weights for this purpose.
\section{Deterministic kernels}\label{ch:04}

For finite Fourier fields $u$ and $v$ we have
\[
 I_2(u\otimes v)=\cJ_2(u\otimes v)-\rho_{\nabla_u v}.
\]
In the ordered integral the transpose $T_v$ acts on the score of
$u$. In the correction the derivative falls on $v$. How much
regularity does each argument need if the integral is to be
bounded in $L^2(\nu)$? We first answer this question for products
of Sobolev spaces at an arbitrary order. To decide whether a given
kernel belongs to the domain we shall also have to take account of
cancellations among terms of the same total frequency.

\subsection{The integral on finite tensors}\label{sec:4-1}
Keep the conventions of Section~\ref{ch:03}. We use
$l_n(x)=e^{\ii nx}$, $\wt n=1+|n|$, and write $T_n$ for the
transpose of $\partial_n$ in the bilinear pairing. In a norm
or an orthogonality relation we use the Hermitian inner product.

\passage{sub:4-1-1}
\label{bk:08}

Fix $k\ge1$. For an ordered list $\boldsymbol n=(n_1,\ldots,n_k)$
put $l_{\boldsymbol n}=l_{n_1}\otimes\cdots\otimes l_{n_k}$.
For $\boldsymbol s=(s_1,\ldots,s_k)\in\R^k$ and a finite tensor
$K=\sum_{\boldsymbol n}u_{\boldsymbol n}l_{\boldsymbol n}$ write
\[
 B_{\boldsymbol s}=\bigotimes_{j=1}^k H^{s_j}(\T),\qquad
 \|K\|_{B_{\boldsymbol s}}^2
 =\sum_{\boldsymbol n}|u_{\boldsymbol n}|^2
                   \prod_{j=1}^k\wt{n_j}^{2s_j}.
\]
For $k=1$ the second moment of the score in
\eqref{eq:weak-score} shows that the least possible exponent
is $3/2$. Already for $k=2$ we shall obtain different conditions,
\[
  s_1\ge 5/2,\quad s_2\ge3/2\quad\hbox{for }\cJ_2,
  \qquad
  s_1,s_2\ge5/2\quad\hbox{for }I_2.
\]
To find the critical indices for arbitrary $k$ we first consider
the ordered integral on finite Fourier tensors.
\label{sec:ordered}

The distinction between the slots comes from
the transposition rule
\[
 \E_\nu\!\left[G\,T_{n_k}\cdots T_{n_1}1\right]
 =\E_\nu[\partial_{n_1}\cdots\partial_{n_k}G],
 \qquad G\in\cA .
\]
The first transpose creates a score of $L^2$ norm of order
$|n_1|^{3/2}$ at high frequencies. Each subsequent transpose can
raise the growth in $|n_1|$ by one power. To estimate a sum of
such products we first separate the holomorphic and antiholomorphic
factors.

Let $\mathcal U$ be the class of univalent functions
$f(z)=z+\sum_{m\ge1}a_mz^{m+1}$ on $\mathbb D$.
Write $\cP_d$ for the homogeneous coefficient polynomials of weight
$d$, with $\deg a_j=j$, as in Section~\ref{sub:3-5-1}. Evaluated on $f_h$, the spaces $\cP_d$ are
orthogonal in $L^2(\nu)$ by right rotation invariance.
Write $L_n=L_n^{(0)}$ for the operators of
Section~\ref{sub:3-5-2}. Thus for $m\ge1$,
\[
 L_m=\ell_m,\qquad L_{-m}=\ell_{-m}+t_m,\qquad
 L_0|_{\cP_d}=(1+d)\operatorname{Id}.
\]
Here $t_m$ acts by multiplication and $\ell_{\pm m}$ are the
coefficient derivations of \cite[(4.2)--(4.3)]{C}. Recall $\alpha_\kappa=c_{\rm L}/12$. For $n\in\Z$ and $m\ge1$,
\begin{align}
 L_n\cP_d&\subset\cP_{d-n},&
 \langle L_m p,q\rangle_2&=\langle p,L_{-m}q\rangle_2,
 \label{eq:ordered-adjoint}\\
 [L_m,L_{-m}]&=2mL_0+\alpha_\kappa(m^3-m)\operatorname{Id},&
 [L_{-2},L_{-m}]&=(m-2)L_{-m-2}.
 \label{eq:ordered-bracket}
\end{align}
The brackets follow from \cite[(8.14)]{D} at highest weight one.
The adjoint relation is \eqref{eq:mark-gram} at $j=0$.

On products of coefficient polynomials we have
\begin{equation}\label{eq:ordered-split}
 T_n(p\overline q)
   =-\ii(L_n p)\overline q+\ii p\,\overline{L_{-n}q},
       \qquad p,q\in\cP,\quad n\in\Z .
\end{equation}
Indeed, for $n\ne0$ this is Lemma~\ref{lem:mark-action} at
$j=0$. At $n=0$ the scalar terms in the two copies of $L_0$
cancel. On $\cP_d\overline{\cP_e}$ the resulting multiplier
is $-\ii(d-e)$, which is exactly that of $T_0=-\partial_0$.

In particular, since $L_m1=0$ for $m>0$,
\begin{equation}\label{eq:ordered-negative}
 T_{-m_k}\cdots T_{-m_1}1
     =(-\ii)^kL_{-m_k}\cdots L_{-m_1}1,\qquad m_j\ge1 .
\end{equation}

The next bound controls a sum over all possible last indices.
At each iteration we shall lose one power of the input degree.
For $r\ge0$, $L_0^r$ acts on $\cP_d$ by multiplication by $(1+d)^r$.
Let $(P_n)_{n\in\Z}$ be a finitely supported family in $\cP$
and, for an integer $b\ge1$, let $v$ be a finitely supported
array on $\Z^b$.

\begin{lemma}\label{lem:ordered-row}
For each $r\ge0$,
\begin{equation}\label{eq:ordered-row}
 \left\|L_0^r\sum_{n\in\Z} L_nP_n\right\|_2^2
 \le C_{r,\kappa}\sum_{n\in\Z}\wt n^{3+2r}\|L_0^{r+1}P_n\|_2^2.
\end{equation}
In particular,
\begin{equation}\label{eq:ordered-pure}
 \left\|\sum_{\boldsymbol n}v_{\boldsymbol n}
           L_{n_b}\cdots L_{n_1}1\right\|_2^2
 \le C_{b,\kappa}\sum_{\boldsymbol n}|v_{\boldsymbol n}|^2
             \prod_{j=1}^b \wt{n_j}^{2(b-j)+3}.
\end{equation}
\end{lemma}
\begin{proof}
For $m\ge1$ set $\sigma_m(d)=\|L_{-m}|_{\cP_d}\|_{2\to2}^2$, zero for
$d<0$. By \eqref{eq:ordered-adjoint} and \eqref{eq:ordered-bracket},
\begin{equation}\label{eq:ordered-energy}
 \|L_{-m}P\|_2^2=\|L_mP\|_2^2+
       \big(2m(d+1)+\alpha_\kappa(m^3-m)\big)\|P\|_2^2,
 \qquad P\in\cP_d .
\end{equation}
Since $\|L_m|_{\cP_d}\|_{2\to2}^2=\sigma_m(d-m)$, taking the
supremum over the unit sphere and iterating gives
\begin{align*}
 \sigma_m(d)&=\sum_{a=0}^{\lfloor d/m\rfloor}
    \big\{2m(d-am+1)+\alpha_\kappa(m^3-m)\big\}\\
 &\le C_\kappa(1+d/m)\{m(d+1)+m^3\}\\
 &\le C_\kappa\{m^3+(1+d)m^2+(1+d)^2\}.
\end{align*}
The same bound applies to $L_m$ by adjointness. For a fixed
output degree $N$, the possible input degrees satisfy $d=N+n$.
Consequently
\begin{align*}
 \sum_{\substack{d\ge0,\ n\in\Z\\d-n=N}}
 \frac{\|L_n|_{\cP_d}\|_{2\to2}^2}{\wt n^3(1+d)^2}
 &\le C_\kappa\sum_{\substack{d\ge0,\ n\in\Z\\d-n=N}}
 \left(\frac1{(1+d)^2}+\frac1{\wt n(1+d)}+\frac1{\wt n^3}\right)
 \le C'_\kappa .
\end{align*}
Indeed the term $n=0$ on the left equals one, each $n$ and $d$
occurs at most once, and Cauchy--Schwarz bounds the middle sum.
Writing $P_n=\sum_d P_{n,d}$ in homogeneous components, we have
\[
 \left\|\sum_{d-n=N} L_nP_{n,d}\right\|_2^2
 \le C_\kappa\sum_{d-n=N}\wt n^3(1+d)^2\|P_{n,d}\|_2^2 .
\]
Multiply by $(1+N)^{2r}$, use $1+N\le\wt n(1+d)$ and sum the
orthogonal output degrees. This gives \eqref{eq:ordered-row}.
Applying it successively to $L_{n_b},\ldots,L_{n_1}$ with
$r=0,\ldots,b-1$ proves \eqref{eq:ordered-pure}.
\end{proof}

\passage{sub:4-1-2}

For a finite vector $P=(P_\alpha)$ of coefficient polynomials set
\[
 \|P\|_{\mathcal U}
 =\sup_{f\in\mathcal U}\left(\sum_\alpha|P_\alpha(f)|^2\right)^{1/2}.
\]
Take $P_\alpha\in\cP_{d_\alpha}$ with $d_\alpha\le D$.
For products with conjugate factors we shall put one factor
in the uniform norm, retaining the preceding $L^2$ estimate
for the other. The number of components of $P$ may increase
with the Fourier cutoff.

\begin{lemma}\label{lem:ordered-univalent}
For $m\ge1$ and $\eta>0$,
\begin{equation}\label{eq:ordered-derivation}
 \|\ell_{\pm m}P\|_{\mathcal U}\le C(m+D)\|P\|_{\mathcal U},
\end{equation}
and
\begin{equation}\label{eq:ordered-stress}
 \sup_{f\in\mathcal U}\sum_{m\ge1}
                \frac{|t_m(f)|^2}{\wt m^{4+\eta}}\le C_{\eta,\kappa}.
\end{equation}
The constants are independent of the number of components.
\end{lemma}
\begin{proof}
\emph{Variations in the two signs.} Fix $f\in\mathcal U$.
Put $\delta=c/(m+D)$ and $R=1-C_0\delta$,
choosing $C_0$ sufficiently large and then $c>0$ sufficiently small.
For each sign we construct normalized univalent maps $H_\zeta$ on
$R\mathbb D$, $|\zeta|<\delta$, with $H_0=f$ there and Taylor
coefficients at zero holomorphic in $\zeta$. Since
$H_\zeta(Rz)/R\in\mathcal U$, homogeneity gives
\[
 \left(\sum_\alpha|P_\alpha(H_\zeta)|^2\right)^{1/2}
    \le R^{-D}\|P\|_{\mathcal U}\le C\|P\|_{\mathcal U}.
\]
The vector Cauchy estimate thus bounds the norm of the first variation
by $C\delta^{-1}\|P\|_{\mathcal U}$.

For $\ell_m$ take $H_\zeta(z)=f(z+\zeta z^{m+1})$. The inner map sends
$R\mathbb D$ into $\mathbb D$ and its derivative differs from one by
less than $1/2$. The variation is $z^{m+1}f'(z)$.

For $\ell_{-m}$ the field $w^{1-m}$ has to be modified near zero.
For $m\ge2$ let $\chi_m$ be a smooth radial cutoff equal to zero
on $|w|\le1-1/m$ and to one on $|w|\ge1-1/(2m)$, with
$|\nabla\chi_m|\le Cm$. For $m=1$ use the radii $1/4$ and $1/2$.
Set
\[
 V_m(w)=\chi_m(w)w^{1-m},\quad V_m(0)=0,\quad \Psi_\zeta(w)=w+\zeta V_m(w).
\]
The bounds $\|V_m\|_\infty\le C$ and $\|\nabla V_m\|_\infty\le Cm$
give
\[
 |\Psi_\zeta(w)-\Psi_\zeta(z)-(w-z)|\le Cm\delta|w-z|,
 \qquad |\Psi_\zeta(w)-w|\le C\delta .
\]
Choose $C_0>C$ and $Cm\delta<1/2$. For fixed $z$ the equation
$w=z-\zeta V_m(w)$ has a unique solution by contraction. If
$|z|<R$, then $|w|<1$. Thus $\Psi_\zeta$ is bi-Lipschitz on the
plane and $\Psi_\zeta(\mathbb D)\supset R\mathbb D$. Its Beltrami coefficient
\[
 \mu_\zeta=\frac{\zeta\,\bar\partial V_m}{1+\zeta\,\partial V_m}
\]
is supported in a compact annulus in $\mathbb D$, depends holomorphically
on $\zeta$ in $L^\infty$, and has norm at most $1/2$.
Set $\beta_\zeta(f(w))=\mu_\zeta(w)f'(w)/\overline{f'(w)}$ and extend
by zero off $f(\mathbb D)$. Let $W_\zeta$ solve the Beltrami equation
with coefficient $\beta_\zeta$, fixing zero and infinity and satisfying
$W_\zeta'(0)=1$. The coefficient vanishes on a fixed neighborhood
of zero for each $f,m$. The Ahlfors--Bers parameter theorem
\cite{AB} and affine normalization give holomorphic
dependence of the Taylor coefficients of $W_\zeta$ at zero.

By the chain rule, almost everywhere on $\mathbb D$,
\[
 \frac{\bar\partial(W_\zeta\circ f)}
      {\partial(W_\zeta\circ f)}
  =(\beta_\zeta\circ f)\frac{\overline{f'}}{f'}
  =\mu_\zeta .
\]
Hence
$H_\zeta=W_\zeta\circ f\circ\Psi_\zeta^{-1}$ is univalent and
holomorphic on $\Psi_\zeta(\mathbb D)$. Near zero it equals
$W_\zeta\circ f$. At $\zeta=0$ the variation of $W_\zeta$ has
$\bar\partial$-derivative $\dot\beta_0$, and its constant and linear
Taylor coefficients vanish. With $\dd A$ denoting planar area, it is
therefore
\[
 \dot W_0(\xi)
   =\frac1\pi\int_\C\dot\beta_0(y)
          \left(\frac1{\xi-y}+\frac1y+\frac{\xi}{y^2}\right)\dd A(y).
\]
Indeed, the difference is entire with at most linear growth at
infinity by the normalization there. Substituting $y=f(w)$ gives
\begin{align*}
 \left.\frac{\dd}{\dd\zeta}H_\zeta(z)\right|_{\zeta=0}
  &=\frac{f(z)^2}{\pi}\int_{\mathbb D}
    \frac{f'(w)^2\bar\partial V_m(w)}
         {f(w)^2(f(z)-f(w))}\,\dd A(w)\\
  &=-\frac{f(z)^2}{2\pi\ii}\oint_{|w|=r}
    \frac{f'(w)^2w^{1-m}}{f(w)^2(f(w)-f(z))}\,\dd w
   =-(\ell_{-m}f)(z).
\end{align*}
Here $1-1/(2m)<r<1$ and $z$ is sufficiently
small. The second line uses Stokes' formula, since $V_m$ vanishes
near $0$ and $z$, and then \cite[(4.3)]{C}. The sign disappears
in the norm. This proves \eqref{eq:ordered-derivation}.

\emph{The stress coefficients.} Let $r_z$ be the distance from
$f(z)$ to the boundary of $f(\mathbb D)$. The quarter theorem gives
$(1-|z|^2)|f'(z)|\le4r_z$. Also $r_z|z|\le|f(z)|$.
Indeed, if $|f(z)|<r_z$, apply Schwarz--Pick to
$\zeta\mapsto f^{-1}(f(z)+r_z\zeta)$ at $0$ and $-f(z)/r_z$.
Otherwise $r_z|z|\le r_z\le|f(z)|$. Together with the Schwarzian estimate
\cite{Du} this gives, for $1/2\le |z|<1$,
\[
 \left|\sum_{m\ge1}t_m(f)z^m\right|
 =\left|\alpha_\kappa z^2 S f(z)+z^2(f'(z)/f(z))^2-1\right|
 \le C_\kappa(1-|z|)^{-2}.
\]
Parseval on $|z|=1-1/M$ yields
$\sum_{M\le m<2M}|t_m(f)|^2\le C_\kappa M^4$ for $M\ge2$.
Sum over dyadic $M$ and use $t_1=2a_1$.
\end{proof}

An extra power $1+\eta$ of the frequency in the squared weight will
allow us to replace the $L^2$ estimate on polynomials by one
uniform on the entire class $\mathcal U$.

\begin{lemma}\label{lem:ordered-uniform-words}
For every integer $b\ge1$ and every $\eta>0$,
\begin{equation}\label{eq:ordered-uniform-words}
 \sup_{f\in\mathcal U}\sum_{\boldsymbol n\in\Z^b}
 \frac{|(L_{n_b}\cdots L_{n_1}1)(f)|^2}
      {\prod_{j=1}^b\wt{n_j}^{2(b-j)+4+\eta}}
 \le C_{b,\eta,\kappa}.
\end{equation}
\end{lemma}
\begin{proof}
For $b=1$, use $L_01=1$, $L_m1=0$, $L_{-m}1=t_m$ for $m\ge1$,
and \eqref{eq:ordered-stress}. Suppose the claim holds at order
$b-1$ for every $\eta>0$. Put $Q_{\boldsymbol n'}=
L_{n_{b-1}}\cdots L_{n_1}1$, where $\boldsymbol n'=(n_1,\ldots,n_{b-1})$.
For $n_b<0$, the multiplication term $t_{|n_b|}Q_{\boldsymbol n'}$
is controlled by \eqref{eq:ordered-stress} and induction.

To estimate the derivations and $L_0$, partition the first $b-1$
indices by $M\le\max_{j<b}\wt{n_j}<2M$, $M=1,2,4,\ldots$.
On each block take the vector
\[
 P_{\boldsymbol n'}=Q_{\boldsymbol n'}
        \prod_{j<b}\wt{n_j}^{-(b-1-j)-2-\eta/4}.
\]
The induction hypothesis with $\eta/2$ bounds its $\mathcal U$-norm
independently of $M$. Each nonzero component is homogeneous of
degree at most $D=2(b-1)M$. The remaining squared weight is
$\prod_{j<b}\wt{n_j}^{-2-\eta/2}\le M^{-2-\eta/2}$.
Apply \eqref{eq:ordered-derivation} to the whole vector, with
$\|L_0P\|_{\mathcal U}\le(1+D)\|P\|_{\mathcal U}$ at frequency zero.
The resulting contribution is bounded by
\[
 C_{b,\eta,\kappa}\sum_{M\ {\rm dyadic}}M^{-2-\eta/2}
       \sum_{n\in\Z}\frac{(\wt n+M)^2}{\wt n^{4+\eta}}
 \le C'_{b,\eta,\kappa}\sum_{M\ {\rm dyadic}}M^{-\eta/2}<\infty .
\]
\end{proof}

In the expansion by \eqref{eq:ordered-split} only one factor
receives the last index. We apply \eqref{eq:ordered-pure} to this
factor. For the other factor the unused derivative provides two
extra powers in the squared weight, exactly the cost of using
\eqref{eq:ordered-uniform-words} with $\eta=1$.

\begin{corollary}\label{cor:ordered-full}
For every finite array $(u_{\boldsymbol n})$,
\begin{equation}\label{eq:ordered-main}
 \left\|\sum_{\boldsymbol n}u_{\boldsymbol n}
                         T_{n_k}\cdots T_{n_1}1\right\|_2^2
 \le C_{k,\kappa}\sum_{\boldsymbol n}|u_{\boldsymbol n}|^2
                         \prod_{j=1}^k\wt{n_j}^{2(k-j)+3}.
\end{equation}
\end{corollary}
\begin{proof}
Expand \eqref{eq:ordered-split}. Each term chooses one of the two
factors at each step. After conjugating the whole term if necessary,
the last index acts on the holomorphic factor. Thus, up to a phase,
the term is
\[
 \sum_{\boldsymbol n_I,\boldsymbol n_J}
 v_{\boldsymbol n_I,\boldsymbol n_J}
                  P_{\boldsymbol n_I}\overline{Q_{\boldsymbol n_J}},
\]
where $I=\{i_1<\cdots<i_d=k\}$ and $J=\{j_1<\cdots<j_b\}$ partition
the slots. Both $P$ and $Q$ are products of $L_{\pm n}$ applied
to $1$ in the inherited order. Each index changes sign, if at all,
independently of its value, and $v$ is $u$ or its conjugate after
reindexing. Set
\[
 w_I=\prod_{\ell=1}^d\wt{n_{i_\ell}}^{2(d-\ell)+3},
 \qquad
 w_J=\prod_{\ell=1}^b\wt{n_{j_\ell}}^{2(b-\ell)+5}.
\]
For $J=\varnothing$ take $Q=w_J=1$. Cauchy--Schwarz over
$\boldsymbol n_J$ and \eqref{eq:ordered-uniform-words} with $\eta=1$,
followed by \eqref{eq:ordered-pure}, give
\begin{align*}
 \left\|\sum_{\boldsymbol n_I,\boldsymbol n_J}
 v_{\boldsymbol n_I,\boldsymbol n_J}
                  P_{\boldsymbol n_I}\overline{Q_{\boldsymbol n_J}}\right\|_2^2
 &\le C_{k,\kappa}\sum_{\boldsymbol n_J} w_J
 \left\|\sum_{\boldsymbol n_I}v_{\boldsymbol n_I,\boldsymbol n_J}
                                      P_{\boldsymbol n_I}\right\|_2^2\\
 &\le C'_{k,\kappa}\sum_{\boldsymbol n_I,\boldsymbol n_J}
           w_Iw_J |v_{\boldsymbol n_I,\boldsymbol n_J}|^2 .
\end{align*}
There are $d-\ell$ indices of $I$ after $i_\ell$.
After $j_\ell$ there are $b-\ell$ indices of $J$ and at least
one index of $I$, namely $k$. Hence
$d-\ell\le k-i_\ell$ and $b-\ell+1\le k-j_\ell$.
These inequalities bound $w_Iw_J$ by the weight in
\eqref{eq:ordered-main}. Sum over the $2^k$ choices.
\end{proof}

We can now determine the optimal exponents. The supremum is
over nonzero finite Fourier tensors, either in the full frame
or with all slots horizontal.

\begin{theorem}\label{thm:ordered-sharp}
For $k\ge1$ and $\boldsymbol s\in\R^k$,
\begin{equation}\label{eq:ordered-threshold}
 \sup_{K}\frac{\|\cJ_k(K)\|_2}{\|K\|_{B_{\boldsymbol s}}}<\infty
 \quad\Longleftrightarrow\quad
 s_j\ge k-j+\tfrac32\quad(1\le j\le k).
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:ordered-main} and density of finite Fourier tensors,
the ordered integral extends continuously to $B_{\boldsymbol s}$
when $s_j\ge k-j+3/2$ for all $j$. If $K^{(M)}$ is a simultaneous Fourier truncation of $K$, then
$\cJ_k(K^{(M)})$ converges in $L^2$. Its limit agrees with the
ordered adjoint of Section~\ref{sub:3-3-3} whenever $K$ also
lies in one of the stronger tensor spaces there. Indeed the same
truncations converge in both input norms, so closedness applies.

For necessity fix a slot $j$, put $n_j=-N$ and take $n_i=-2$ for
$i\ne j$. Set $r=k-j$ and $P=L_{-2}^{j-1}1$.
By \eqref{eq:ordered-energy}, $\|P\|_2>0$ and for each fixed
homogeneous $Q$ of positive norm,
\begin{equation}\label{eq:ordered-asymptotic}
 \|L_{-N}Q\|_2\sim\sqrt{\alpha_\kappa}\, N^{3/2}\|Q\|_2 ,
\end{equation}
since $L_NQ=0$ for $N>\deg Q$. By \eqref{eq:ordered-negative}
the output equals $(-\ii)^kL_{-2}^r L_{-N}P$. Repeated use of
\eqref{eq:ordered-bracket} yields
\[
 L_{-2}^r L_{-N}P
 =\sum_{\ell=0}^r\binom r\ell
       \left(\prod_{b=0}^{\ell-1}(N+2b-2)\right)
        L_{-N-2\ell}L_{-2}^{r-\ell}P .
\]
The term $\ell=r$ has norm asymptotic to
$\sqrt{\alpha_\kappa}\,N^{r+3/2}\|P\|_2$ and the sum of the other terms has
norm $O_{k,\kappa}(N^{r+1/2})$. The input norm is comparable to
$N^{s_j}$. Thus $s_j\ge k-j+3/2$ is necessary even when all
frequencies are negative and horizontal. Conjugation gives the same conclusion for positive frequencies.
\end{proof}

\passage{sub:4-1-3}
\label{sec:covint}

For finite Fourier fields $u,v$, \eqref{eq:dual-T} gives
\begin{align}
 I_2(u\otimes v)
 &=\cJ_2(u\otimes v)-\rho_{\nabla_u v}\notag\\
 &=\rho_u\rho_v-D_v\rho_u-\rho_{\nabla_u v}.
 \label{eq:second}
\end{align}
The expression on the right is symmetric since
$D_u\rho_v-D_v\rho_u=\rho_{\nabla_u v-\nabla_v u}$.
Projection after each step changes this conclusion. For horizontal
$u,v$,
\[
 I_2^{\rm pr}(u\otimes v)-I_2^{\rm pr}(v\otimes u)
    =\rho_{(\operatorname{Id}-P_H)[u,v]} .
\]
For $u=l_3$, $v=l_{-2}$ this is $5\ii\rho_{l_1}=-5\overline{t_1}$,
with $\E_\nu|t_1|^2=2$ by \eqref{eq:mark-gram}. Thus the two
connections can have identical sharp exponents and different values
on the same tensor.

In the recursion for $I_k$ each connection term replaces two
fields by a single field. We need the norm of this operation on
the Hilbert tensor product.

Let $C$ be the linear map on finite tensors determined by
$C(u\otimes v)=\nabla_u v$. In the Fourier frame
$C(l_p\otimes l_q)=\ii c(p,q)l_{p+q}$.

\begin{lemma}\label{lem:merger}
The map $C$ extends to a bounded operator
\[
 C:H^s(\T)\otimes H^s(\T)\longrightarrow H^{s-1}(\T),
 \qquad s\ge1 .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:cov-b} and Lemma~\ref{lem:cov-symbol} at order zero,
$|q+c(p,q)|\le C_0\min(\wt p,\wt q)$, so $|c(p,q)|\le C_1\wt q$.
For $p+q=N$ the summand below is at most
$C_s\wt p^{-2}\wt q^{2-2s}\le C_s\wt q^{-2s}$ if $\wt p\ge\wt q$,
and at most $C_s\wt p^{-2s}$ otherwise, since
$\wt N\le 2\max(\wt p,\wt q)$. Thus
\[
 \sup_N\sum_{p+q=N}
 \frac{\wt N^{2(s-1)}|c(p,q)|^2}{\wt p^{2s}\wt q^{2s}}
 \le C_s\sum_{m\in\Z}\wt m^{-2s}<\infty.
\]
For an input array $(u_{pq})$ the output coefficient is
$\ii\sum_{p+q=N}c(p,q)u_{pq}$. Apply Cauchy--Schwarz at each $N$
and sum over $N$.
\end{proof}

For $1\le r\le k$, denote by $M_{k,r}K$ the sum of the tensors
multiplying the ordered derivatives of length $r$ in the
expansion of $P_K$, including their signs. For $G\in\cA$
and a finite Fourier tensor $K$ the recursion
\eqref{eq:dual-P} gives
\begin{equation}\label{eq:covraw}
 I_k(GK)=\sum_{r=1}^k\cJ_r(GM_{k,r}K),\qquad M_{k,k}=\id .
\end{equation}
Indeed, expand $P_K$ until each term is an ordered derivative, then
transpose. The first term of \eqref{eq:dual-P} retains the first
slot. Each other term replaces a pair of slots by their image under
$C$, with a minus sign. Since the connection coefficients in the
Fourier frame are constant, $M_{k,r}$ is a finite signed sum of
compositions of permutations and $k-r$ such replacements.
For $I_k^{\rm pr}$ make the replacements with $P_HC$, where $P_H$
denotes projection onto $H$.

Each replacement costs one derivative by Lemma~\ref{lem:merger}.
On all remaining slots use $H^s\subset H^{s-1}$. Iterating $k-r$
times gives, for $s\ge k+1/2$,
\begin{equation}\label{eq:merge-norm}
 M_{k,r}:(H^s(\T))^{\otimes k}\longrightarrow
              (H^{s-k+r}(\T))^{\otimes r}
 \quad\text{is bounded}.
\end{equation}

\passage{sub:4-1-4}

Fix a slot $j$, take $m_j=N$ and fix integers $m_b\ge2$ for
$b\ne j$. Put $M=\sum_{b\ne j}m_b$ and
$K_N=l_{-m_1}\otimes\cdots\otimes l_{-m_k}$. In the next formula
the leading term depends on $j$ only through the total frequency.

\begin{lemma}\label{lem:high}
As $N\to\infty$,
\begin{equation}\label{eq:high}
 I_k(K_N)=(-\ii)^kN^{k-1} L_{-N-M}1+
                         O_{L^2}(N^{k-1/2}) .
\end{equation}
The same expansion holds for $I_k^{\rm pr}$.
\end{lemma}
\begin{proof}
Every nonempty subsum of the input frequencies is negative and
horizontal, so the two conventions coincide. For fixed $b\ge2$,
\begin{align*}
 [L_{-b},L_{-N}]&=(N-b)L_{-N-b},\\
 c(-N,-b)&=\frac{b(b^2-1)(2N+b)}{(N+b)^3-(N+b)}
           =O_b(N^{-2}),\\
 c(-b,-N)&=N-b+c(-N,-b).
\end{align*}
These identities follow from \cite[(8.14)]{D} and
\eqref{eq:intro-conn}.

\emph{A bound for the remainder.} Fix a holomorphic polynomial $P$.
For any list of $d$ negative
modes containing one frequency $-N+O(1)$ and otherwise fixed
frequencies, the ordered integral with coefficient $P$ has norm
$O(N^{d+1/2})$. In fact $T_{-m}P=-\ii L_{-m}P$ by
\eqref{eq:ordered-split}. Commute the large mode to the left using
the first identity above. Each commutator costs at most one power of
$N$. There are at most $d-1$ commutators, and
$\|L_{-N-b'}Q\|_2=O(N^{3/2})$ for fixed $b',Q$ by
\eqref{eq:ordered-energy} and the homogeneous decomposition.
In \eqref{eq:covraw} each replacement costs at most $O(N)$ and
leaves one large frequency. Thus the same $O(N^{d+1/2})$ estimate
holds for the covariant integral of order $d$ with coefficient $P$.

\emph{The leading coefficient.} We prove \eqref{eq:high} by
induction, the case $k=1$ being exact.
Suppose first that $j=1$. In the unmodified ordered product
$(-\ii)^kL_{-m_k}\cdots L_{-m_2}L_{-N}1$, selecting the commutator
at every step gives the coefficient
\[
 (-\ii)^k\prod_{a=2}^k\left(N+\sum_{i=2}^{a-1}m_i-m_a\right)
 =(-\ii)^k\big(N^{k-1}+O(N^{k-2})\big)
\]
of $L_{-N-M}1$. Every other term uses at most $k-2$ commutators
and has norm $O(N^{k-1/2})$. If the first slot is retained in
\eqref{eq:dual-P} and a later pair is replaced, all replacement
coefficients are fixed and the ordered product has length at most
$k-1$. If the first slot is used in a replacement, the factor
$-\ii c(-N,-m_b)$ is $O(N^{-2})$ and the remaining covariant
integral has order $k-1$. The norms in the two cases are therefore at most
\[
 C N^{(k-1)+1/2},\qquad
 C N^{-2}N^{(k-1)+1/2},
\]
respectively.

Now let $j>1$. In \eqref{eq:dual-T} the first term is a covariant
integral of order $k-1$ with fixed coefficient $T_{-m_1}1$.
It has norm $O(N^{k-1/2})$, as do the terms replacing two fixed
modes. The remaining term replaces the first and the $j$th modes
and has factor $-\ii c(-m_1,-N)=-\ii N+O(1)$. The induction
hypothesis applies with large parameter $N+m_1$ and unchanged
total frequency $-N-M$. The selected term is
\[
 \big(-\ii N+O(1)\big)
 \big[(-\ii)^{k-1}(N+m_1)^{k-2}L_{-N-M}1
                  +O_{L^2}(N^{k-3/2})\big].
\]
Since $\|L_{-N-M}1\|_2=O(N^{3/2})$, the errors are
$O_{L^2}(N^{k-1/2})$.
\end{proof}

In particular a large frequency can produce nearly the same
normalized integral at different orders. Write $\Sym$ for the
average over all permutations.
In the supremum below $K,L$ range over real finite symmetric
horizontal tensors of orders $k,l$ with nonzero integrals.

\begin{corollary}\label{cor:alignment}
For $k\ge2$, $\operatorname{Sym}(H^{\otimes k})\not\subset\Dom I_k$.
For any distinct $k,l\ge1$,
\[
 \sup_{K,L}
 \frac{|\E_\nu[I_k(K)I_l(L)]|}
      {\|I_k(K)\|_2\|I_l(L)\|_2}=1 .
\]
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:high} take $m_i=2$ for $i\ne j$ and $N\ge3$.
Every permutation has the same leading term in
\eqref{eq:high}, so it survives symmetrization. By
\eqref{eq:ordered-asymptotic},
$\|I_k(\Sym K_N)\|_2\sim\sqrt{\alpha_\kappa}\,N^{k+1/2}$.
The $k$ distinct placements of $N$ are orthogonal and have equal
norm, so $\|\Sym K_N\|_{H^{\otimes k}}^2\asymp N^3$.
For $K=\sum_{N\ge3}z_N\Sym K_N$ the distinct total frequencies
and \eqref{eq:block} give
\[
 K\in H^{\otimes k}\ \Longleftrightarrow\
       \sum_{N\ge3}|z_N|^2N^3<\infty,\qquad
 K\in\Dom I_k\ \Longleftrightarrow\
       \sum_{N\ge3}|z_N|^2N^{2k+1}<\infty .
\]
Take $z_N=N^{-5/2}$. Adding the conjugate series gives a real example.

For order $k$ choose $N=D-2(k-1)$ and let $D\to\infty$.
Symmetrize $K_N$ before integrating. After multiplication by
$\ii^k$ and normalization, the output is
$L_{-D}1/\|L_{-D}1\|_2+o_{L^2}(1)$ for every fixed $k$.
All these outputs have the same nonzero rotation weight $D$, so
each has mean zero and its real part has norm $1/\sqrt2$.
Taking real parts and renormalizing proves the real assertion.
\end{proof}

For the covariant integral the same exponent is required in
every slot. As in Theorem~\ref{thm:ordered-sharp}, take the
supremum over nonzero finite Fourier tensors.

\begin{theorem}\label{thm:covsharp}
For $k\ge1$ and $\boldsymbol s\in\R^k$,
\begin{equation}\label{eq:cov-strong}
 \sup_K\frac{\|I_k(K)\|_2}{\|K\|_{B_{\boldsymbol s}}}<\infty
 \quad\Longleftrightarrow\quad
 s_j\ge k+\tfrac12\quad(1\le j\le k).
\end{equation}
The same condition holds for $I_k^{\rm pr}$ on horizontal inputs.
For equal exponents it remains necessary on symmetric tensors.
\end{theorem}
\begin{proof}
Assume $s=\min_j s_j\ge k+1/2$. Since $s-k+r\ge r+1/2$,
Corollary~\ref{cor:ordered-full} bounds every term of
\eqref{eq:covraw} with $G=1$. By \eqref{eq:merge-norm},
\[
 \|I_k(K)\|_2
 \le C_{k,\kappa,s}\sum_{r=1}^k
            \|M_{k,r}K\|_{(H^{s-k+r}(\T))^{\otimes r}}
 \le C'_{k,\kappa,s}\|K\|_{\bigotimes_{j=1}^k H^{s_j}(\T)} .
\]
The same estimates apply with $P_H C$ at each replacement.
Fourier truncations converge in $E_k$ and the corresponding
integrals converge in $L^2$. Closedness identifies these limits
with the respective adjoints.

Conversely, for the input of Lemma~\ref{lem:high},
\[
 \|I_k(K_N)\|_2\sim\sqrt{\alpha_\kappa}\,N^{k+1/2},\qquad
 \|K_N\|_{\bigotimes_jH^{s_j}(\T)}\asymp N^{s_j}.
\]
Thus \eqref{eq:cov-strong} requires $s_j\ge k+1/2$ in every
slot, even for horizontal inputs. When the exponents are equal,
symmetrization preserves the leading output and does not increase
the input norm. This proves necessity on the symmetric subspace
as well.
\end{proof}

\subsection{Kernels with frequencies of both signs}\label{sec:4-2}
The estimates of Section~\ref{sec:4-1} are uniform in the kernel.
They can lose cancellations between terms of the same total
frequency. For a fixed kernel we can keep those cancellations by
using Gram matrices. The polynomial pairing of Section~\ref{ch:03}
already suffices to multiply two finite integrals.

\passage{sub:4-2-1}

Take finite deterministic tensors $K,L$ of orders $k,l$ and form
the polynomial
\[
 P=(P_K^\top1)(P_L^\top1)=I_k(K)I_l(L)\in\mathcal B .
\]
Give $a_n$ and $\overline{a_n}$ weight $n$, and let $d$ be the
largest total weight of a monomial of $P$, with $d=0$ for the zero
polynomial. Denote by $\mathcal B_{\le d}$ the polynomials of
weight at most $d$. For any linearly independent finite family
$\Psi_\alpha=I_{r_\alpha}(K_\alpha)$ define its Gram matrix by
$G_{\alpha\beta}=\E_\nu[\overline{\Psi_\alpha}\Psi_\beta]$.

\begin{corollary}\label{cor:detprod}
There are finite horizontal tensors $K_\alpha$ of orders
$0\le r_\alpha\le3d$ such that the $\Psi_\alpha$ are linearly
independent, include $1$, and
\[
 P=\sum_{\alpha,\beta}\Psi_\alpha(G^{-1})_{\alpha\beta}
                         \E_\nu[\overline{\Psi_\beta}P].
\]
All entries are determined by the polynomial commutation relations.
\end{corollary}
\begin{proof}
Let $p\in\cP_a$, $q\in\cP_b$. We claim that $p\overline q$
is a sum of full ordered words of length at most $a+b$. This is
\eqref{eq:mark-cyclic} for $b=0$. Otherwise it suffices to take
$q=L_{-m}q_0$ with $1\le m\le b$ and $q_0\in\cP_{b-m}$.
By \eqref{eq:ordered-split},
\[
 p\overline q=-\ii T_m(p\overline{q_0})+
                         (L_mp)\overline{q_0}.
\]
Induction on $b$ gives length at most $a+b-m+1$ in the first term
and $a+b-2m$ in the second when it is nonzero. The triangular change
\eqref{eq:covraw} does not increase the length. By
Lemma~\ref{lem:mark-curvature} at most $3d$ horizontal slots suffice.
Begin the list with $1$, add finitely many integrals spanning
a space containing $\mathcal B_{\le d}$
and discard linear dependences. The Gram system gives the formula.
The pairing recursion \eqref{eq:mark-gram} with $j=0$ completes
the computation.
\end{proof}

For an ordered product the same argument applies, using
\eqref{eq:ordered-split} to compute its polynomial $P$.
The contraction formula \eqref{eq:product} is intrinsic. For
deterministic products the coordinates depend on the polynomial
basis and the Gram matrix depends on the welding law.

\passage{sub:4-2-2}
\label{sec:mixed-domain}

For an infinite tensor the number of terms at a fixed total
frequency can be infinite. This occurs already at frequency zero
in two slots.

\begin{example}\label{ker:anti}
Put $u_n=l_n/\sqrt{\omega_n}$. The real tensor
\[
 K=\frac{1}{\ii\sqrt2}\sum_{n\ge2}
        \frac{u_n\otimes u_{-n}-u_{-n}\otimes u_n}{n}
\]
satisfies
\[
 \|K\|_{H^{\otimes2}}^2=\sum_{n\ge2}n^{-2}<\infty,\qquad
 \|K\|_{H^{5/2}\otimes H^{5/2}}^2
      =\sum_{n\ge2}\frac{\wt n^{10}}{n^2\omega_n^2}=\infty .
\]
Yet $K\in\Dom I_2$ and $I_2(K)=0$. Each finite partial sum has
zero integral by \eqref{eq:second}, and $I_2$ is closed.
\end{example}

For a general $K\in E_k$ the Fourier series need only converge in
the input norm. We therefore truncate the \emph{tests} in
\eqref{eq:maximal}. The data for the resulting criterion are
the Fourier coefficients of $K$ and the polynomial pairings
$\mathfrak b_0$ of \eqref{eq:mark-gram}.

For the stepwise projected connection take horizontal $K$, replace
$\nabla$ by $P_H\nabla$ in \eqref{eq:dual-P}, and use $I_{k,p}$ and
$N_{k,p}$ for the corresponding integral and norm in this subsection.

Let $\lambda(\dd x)=\dd x/(2\pi)$ and set
\[
 Z_{p,q}(h)=\int_\T e^{\ii px+\ii qh(x)}\,\lambda(\dd x),\qquad
 p,q\in\Z .
\]
For a monomial $F=\prod_a Z_{p_a,q_a}$ its weights under right and
left rotations are $-\sum_a p_a$ and $\sum_a q_a$, respectively.
Write $\mu(F)=\E_\nu F$ and extend $\mu$ linearly. It vanishes if either
weight is nonzero by rotation invariance and \eqref{eq:mark-product}.
We shall express these moments in terms of $\mathfrak b_0$.

For $N\in\Z$ and an integer $s\ge1$ list the monomials $F_1,\ldots,F_d$ of
weights $(N,0)$ with at most $s$ factors and $|p_a|,|q_a|\le s$.
Include the empty product for $N=0$ and choose lists nested in
$s$. They need not be linearly independent. Compute
$P_{l_{\boldsymbol n}}$ by \eqref{eq:dual-P}, using
\begin{equation}\label{eq:mixed-shift}
 \partial_n Z_{p,q}=-\ii(p+n)Z_{p+n,q},\qquad
 \overline{Z_{p,q}}=Z_{-p,-q}.
\end{equation}
The first identity is \eqref{eq:weak-J}. For
$K=\sum_{\boldsymbol n}u_{\boldsymbol n}l_{\boldsymbol n}\in E_k$
define the matrix and column
\begin{equation}\label{eq:mixed-matrix}
 (G_{N,s})_{ij}=\mu(\overline{F_i}F_j),\qquad
 (b_{N,s})_i=
 \overline{\sum_{n_1+\cdots+n_k=N}u_{\boldsymbol n}
                  \mu(P_{l_{\boldsymbol n}}F_i)}.
\end{equation}
For a fixed monomial $F$ write $\omega(\boldsymbol n)=\prod_a\omega_{n_a}$
and $|\boldsymbol n|_\infty=\max_a|n_a|$. By Cauchy--Schwarz and
\eqref{eq:cov-tail}, for $M\ge1$,
\[
 \sum_{|\boldsymbol n|_\infty>M}
  |u_{\boldsymbol n}\mu(P_{l_{\boldsymbol n}}F)|
 \le \left(\sum_{\boldsymbol n}|u_{\boldsymbol n}|^2
             \omega(\boldsymbol n)\right)^{1/2}
   \left(C_{F,k}\sum_{d>M}\frac{(1+\log d)^{k-1}}{d^3}\right)^{1/2}.
\]
The sum in \eqref{eq:mixed-matrix} is thus absolutely convergent.

For a deterministic $K\in E_k$ set
\[
 Q_s(K)=\sum_{|N|\le s} b_{N,s}^{*}
                 (G_{N,s}+s^{-1}\operatorname{Id})^{-1} b_{N,s},
\]
with empty systems contributing zero. The term $s^{-1}\operatorname{Id}$
makes each system invertible even if some monomials agree in
$L^2(\nu)$. Recall $N_{k,2}$ from \eqref{eq:maximal}.

For $n\ge2$, allow only $u_{\boldsymbol j}$ with
$\max_a|j_a|\le n$, operations on finite matrices, and finitely
many polynomial pairings \eqref{eq:mark-gram} at $j=0$. The
number of pairings may depend on $s,n$. The reduction uses two
limits. First the boundary values of the interior map determine
the welding up to a left rotation. Next polynomial approximation
will recover the moments of its rotation invariant observations.

\begin{proposition}\label{prop:mixed-moments}
For each integer $s\ge1$ there are finite expressions $Q_{s,n}(K)$
in these data such that
\[
 Q_s(K)=\lim_{n\to\infty} Q_{s,n}(K).
\]
\end{proposition}
\begin{proof}
\emph{Recovery of the boundary correspondence.} Write $f=f_h$, $g=g_h$ and identify angles with points of the
circle. On the full-measure Jordan locus the continuous functions
\[
 w(x)=\frac1{8f(e^{\ii x})},\qquad
 A(z)=\frac1{8g(1/z)},\quad A(0)=0
\]
satisfy $w(x)=A(e^{-\ii h(x)})$. The probability
$\lambda_h=(h^{-1})_*\lambda$ is the unique probability on $\T$ with
\begin{equation}\label{eq:mixed-harmonic}
                  \int_\T w(x)^j\,\lambda_h(\dd x)=0,\qquad j\ge1.
\end{equation}
Existence follows by the mean value property. For uniqueness, the
map $A$ takes the closed disk homeomorphically onto a closed Jordan
domain. By Mergelyan's theorem \cite{Mer} each $(A^{-1})^j$ on that compact
set is uniformly approximable by polynomials. Consequently any
solution of \eqref{eq:mixed-harmonic} integrates $(A^{-1}\circ w)^j$
to $(A^{-1}(0))^j=0$ for $j\ge1$. Conjugation gives the remaining
Fourier moments, so $h_*\lambda_h=\lambda$.

\emph{Approximation of the harmonic measure.} For $n\ge2$
let $x_i=2\pi i/n$ for $0\le i\le n$, $r_n=1-1/n$,
and form
\[
 f_n(z)=r_nz+\sum_{j=1}^{n^2}a_j(r_nz)^{j+1},\qquad
 w_i=\frac{\overline{f_n(e^{\ii x_i})}}
             {8\max\{|f_n(e^{\ii x_i})|^2,1/64\}}
       \quad (0\le i<n).
\]
The growth theorem and Cauchy's formula give
$|a_j|\le 4(j+2)^2$. Hence the truncated tail at $r_n$ tends
uniformly to zero. Continuity of $f$ on the closed disk gives
$f_n\to f$ uniformly there. Since $|f(e^{\ii x})|\ge1/4$ by the
quarter theorem, $\max_{i<n}|w_i-w(x_i)|\to0$. The cutoff ensures
$|w_i|\le1$ for arbitrary coefficient data.

On the probability simplex in $\R^n$ minimize
\begin{equation}\label{eq:mixed-program}
 y^\top C_n y=\sum_{j=1}^n2^{-j}\left|\sum_{i=0}^{n-1}y_i w_i^j\right|^2
                  +n^{-1}\sum_{i=0}^{n-1} y_i^2 ,
\end{equation}
where $C_n$ is the real symmetric matrix of the displayed form.
Its minimizer $y$ is unique. One finite procedure is to try each
nonempty support $S$, normalize $(C_n)_{SS}^{-1}{\bf1}$ to sum
one, and retain the feasible candidate with smallest objective.
For the true coefficient data, the minimum tends to zero.
Indeed, compare the minimizer with the trial vector
$z_i=\lambda_h([x_i,x_{i+1}))$. For fixed $j$ the $j$th moment
converges to zero by \eqref{eq:mixed-harmonic}. For any fixed
$J\le n$ the tail after $J$ is at most $2^{-J}$ and the penalty
is at most $1/n$.
Every weak limit of $\sum_i y_i\delta_{x_i}$ solves
\eqref{eq:mixed-harmonic}, hence these probabilities converge to
$\lambda_h$. As $\lambda_h$ has no atoms, the distribution functions at the
cut $0$ converge uniformly. In particular, writing $\widetilde h$
for an increasing lift, we have
\[
 \varepsilon_n:=\max_{0\le i\le n}
 \left|\sum_{a<i} y_a-\frac{\widetilde h(x_i)-\widetilde h(0)}{2\pi}\right|
 \longrightarrow 0 .
\]
Uniform continuity of $\widetilde h$ implies that the step functions
\[
 H_n(x)=2\pi\sum_{a<i}y_a\quad (x_i\le x<x_{i+1})
\]
converge uniformly to $\widetilde h(x)-\widetilde h(0)$ on $[0,2\pi)$.
Indeed, if $\omega_{\widetilde h}$ denotes the modulus of continuity on
$[0,2\pi]$, then
\[
 \|H_n-\widetilde h+\widetilde h(0)\|_\infty
 \le 2\pi\varepsilon_n+\omega_{\widetilde h}(2\pi/n).
\]
For a monomial $F=\prod_a Z_{p_a,q_a}$ of left weight zero,
\[
 |F(H_n)-F(h)|\le
 \left(\sum_a|q_a|\right)\|H_n-\widetilde h+\widetilde h(0)\|_\infty
 \longrightarrow0,
\]
since $\sum_aq_a=0$ and each factor has modulus at most one.

\emph{Reduction to polynomial pairings.} Scale the real
and imaginary parts of $a_j$ independently from
$[-4(j+2)^2,4(j+2)^2]$ to $[0,1]$, $1\le j\le n^2$.
Write $t$ for these $2n^2$ coordinates. Let $\mathcal B_n$ denote
tensor Bernstein approximation of degree $n^{20}$ in each coordinate.
Equivalently, $\mathcal B_n V(t)=\E_Y[V(Y/n^{20})]$ for independent
binomial coordinates $Y_i$ with parameters $(n^{20},t_i)$.
For the left-invariant monomials define
\begin{equation}\label{eq:mixed-poly}
 \mu_n(F)=\E_\nu\big[\mathcal B_n(t\mapsto F(H_n(t)))(t)\big].
\end{equation}
Each grid value uses \eqref{eq:mixed-program} and the elementary
integrals of $e^{\ii px}$ on grid intervals. The Bernstein polynomial
is a finite sum of $p\overline q$ in the interior coefficients.
Thus \eqref{eq:mark-cyclic}--\eqref{eq:mark-gram} evaluate
\eqref{eq:mixed-poly} by finite operations.

We verify that this choice of degree gives a uniform error
of order $n^{-1}$ on the coefficient box.
For two inputs at sup distance $\delta$, the values of $f_n$ differ
by at most $C n^6\delta$. The cutoff map is Lipschitz, and
$\sum_j j2^{-j}<\infty$, so the maximum entrywise change of $C_n$
is at most $C n^6\delta$. If $y,\widetilde y$ are the two minimizers,
the two variational inequalities yield
\[
 n^{-1}\|y-\widetilde y\|_2^2
 \le |(y-\widetilde y)^\top(C_n-\widetilde C_n)\widetilde y|
 \le C n^6\delta\,\|y-\widetilde y\|_1 .
\]
Since $\|y-\widetilde y\|_1^2\le n\|y-\widetilde y\|_2^2$, we
get $\|y-\widetilde y\|_1\le C n^8\delta$. Consequently
$F(H_n(t))$ has Lipschitz constant at most $C_F n^8$ for the
supremum norm. By the binomial variance formula,
\[
 \E_Y\|Y/n^{20}-t\|_\infty
 \le \left(\sum_{i=1}^{2n^2}
               \frac{t_i(1-t_i)}{n^{20}}\right)^{1/2}
 \le n^{-9}.
\]
The Bernstein error is therefore at most $C_F/n$.
Bounded convergence proves $\mu_n(F)\to\mu(F)$.

\emph{Convergence at fixed $s$.} Use \eqref{eq:mixed-matrix}
with the frequency list renamed $\boldsymbol j$ and restricted to
$|\boldsymbol j|_\infty\le n$,
and replace $\mu$ by $\mu_n$ to define $Q_{s,n}$.
The approximate Gram matrices are positive semidefinite since
\eqref{eq:mixed-poly} averages evaluations with positive weights.
For fixed $s$ the column sums also converge. Indeed the shifted
polynomials in \eqref{eq:mixed-shift} evaluate on each $H_n$,
and the bound \eqref{eq:cov-tail} is uniform there. To see this,
approximate any increasing step lift of degree one by smooth strictly
increasing lifts, using periodic smoothing of the displacement and
a convex combination with the identity. The Fourier averages
converge by dominated convergence, hence every fixed component in
\eqref{eq:dual-P} converges. Fatou's lemma transfers the same tail
bound. Thus for the monomials $F_i$ of left weight zero, Jensen's
inequality under the averaging in \eqref{eq:mixed-poly} gives
\[
 \sup_{n\ge2}\sum_{|\boldsymbol j|_\infty>M}
 \frac{|\mu_n(P_{l_{\boldsymbol j}}F_i)|^2}{\omega(\boldsymbol j)}
 \le C_{F_i,k}\sum_{d>M}\frac{(1+\log d)^{k-1}}{d^3}.
\]
Multiplying the square root by $\|K\|_{E_k}$ controls the column
tails uniformly in $n$. For every
fixed finite set of frequencies use the moment convergence just
proved. Inversion at the fixed penalty $s^{-1}$ is continuous, so
$Q_{s,n}\to Q_s$. This proves the iterated limit.
\end{proof}

\passage{sub:4-2-3}

It remains to prove that the finite tests detect the entire
adjoint domain. We first approximate a cylinder and its $k$th
derivative with the same polynomial. Fix $1<q<\infty$.

\begin{lemma}\label{lem:graphmono}
The linear span of the monomials in $Z_{u,v}$ is a core
for $\cD_{k,q}$. For every $F\in\cC$ there are polynomials $F_n$
in these averages satisfying
\[
 \|F_n-F\|_\infty+
        \|\cD_k(F_n-F)\|_{L^\infty(E_k)}\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Approximate the two tests in each average in $C^{k+1}$ by
trigonometric polynomials, and the outer smooth function in $C^k$
on a fixed box containing all coordinate ranges by polynomials.
For the latter approximation use a smooth periodic extension from
the box, Fourier truncation and Taylor approximation of each
exponential. Polynomials in the averages belong to $\cC$ by a cutoff
outside the ranges. Every finite component converges uniformly by
\eqref{eq:weak-J} and \eqref{eq:dual-P}. The uniform tail estimate
\eqref{eq:cov-tail} applies with a common constant because its proof
uses only the bounds on these finitely many derivatives and the
variations of the target tests. This gives graph convergence.
\end{proof}

Let $1<p<\infty$, $q=p/(p-1)$ and $U\in L^p(E_k)$.
For $s=1,2,\ldots$ form nested lists of all monomials $F_1,\ldots,F_d$ in $Z_{u,v}$ with at most
$s$ factors and $|u|,|v|\le s$, including $1$. For deterministic $U$
one may instead take the lists of weights $(N,0)$, $|N|\le s$,
together. Set
\[
 b_i=\overline{\E_\nu[(\cD_kF_i)(U)]},\qquad F[z]=\sum_{i=1}^d z_iF_i,
\]
\[
 Q_{s,p}(U)=\sup_{z\in\C^d}
 \big\{p\,\operatorname{Re}(b^* z)-(p-1)\E_\nu|F[z]|^q-s^{-1}|z|^2\big\}.
\]

\begin{proposition}\label{prop:all-dom}
For either choice of lists allowed above,
\[
 Q_{s,p}(U)\uparrow N_{k,p}(U)^p,\qquad
 U\in\Dom I_{k,p}\ \Longleftrightarrow\ 
               \sup_{s\ge1}Q_{s,p}(U)<\infty .
\]
For deterministic $K$, each $Q_{s,p}(K)$ is a limit of finite
expressions in the Fourier coefficients of $K$ and the pairings
$\mathfrak b_0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:graphmono} we may take the supremum in
\eqref{eq:maximal} over the span of all the monomials.
For deterministic inputs, averaging over left rotations fixes the
functional and contracts the $L^q$ norm. Every left-invariant
polynomial eventually appears in the restricted lists. Extending
vectors by zeros shows monotonicity. The penalty disappears on each
fixed vector. The identity
\[
 \sup_{t\ge0}\{p t a-(p-1)t^q\}=a^p,\qquad a\ge0,
\]
applied after a phase change proves the first claim, also when the
functional is unbounded. For $p\ne2$ the $L^q$ norm generally couples distinct
rotation weights. We therefore leave the optimization in this
form until we pass to $p=2$.

For the finite computation take $U=K$ deterministic.
Even for the full list we may delete all entries of nonzero left
weight. Indeed averaging $F[z]$ over left rotations produces precisely
this deletion, preserves $b^*z$, and can only decrease both costs.
For each remaining right weight $N$ use the column construction of
Proposition~\ref{prop:mixed-moments}, increasing the list bound to
$\max(s,|N|)$ if necessary. This gives $b^{(n)}\to b$. The maximizers of the
problems with the positive averaging in \eqref{eq:mixed-poly}
have $|z|\le ps|b^{(n)}|$ by comparison with zero. At fixed $s$
these radii are bounded. On each bounded ball the approximations
to $\E_\nu|F[z]|^q$ converge uniformly. Indeed $|F[z]|\le\sqrt d\,|z|$
for every evaluation. Approximate $x^{q/2}$ uniformly on the
resulting compact interval of squared moduli by polynomials and
apply moment convergence. For a finite procedure use the positive
averaging \eqref{eq:mixed-poly} on $|F[z]|^q$ and maximize on a
mesh of size $1/n$ in the ball of radius $1+ps|b^{(n)}|$.
The functions are uniformly Lipschitz there. The grid values use
the same binomial weights, whose expectations use only
$\mathfrak b_0$.
\end{proof}

For $U^{(n)}$ finite tensors with polynomial coefficients in the
averages tending to $U$ in $L^p(E_k)$,
\[
 \left|\E_\nu[(\cD_kF_i)(U-U^{(n)})]\right|
       \le\|\cD_k F_i\|_{L^q(E_k)}\|U-U^{(n)}\|_{L^p(E_k)}.
\]
Such approximations exist by scalar density and Hilbert space
truncation. The columns for $U^{(n)}$ use \eqref{eq:mixed-shift} and
moments of the averages. Terms of nonzero left weight have zero
expectation. This gives a domain criterion for individual critical
kernels without a uniform Sobolev bound.

In the Hilbert case distinct right weights are orthogonal.
This reduces the optimization in Proposition~\ref{prop:all-dom}
to the matrices \eqref{eq:mixed-matrix}.

\begin{theorem}\label{thm:mixed-domain}
In the full frame and in either horizontal convention,
\begin{equation}\label{eq:mixed-test}
 Q_s(K)\uparrow N_{k,2}(K)^2,\qquad
 K\in\Dom I_k\ \Longleftrightarrow\ \sup_{s\ge1} Q_s(K)<\infty .
\end{equation}
On this domain the limit is $\|I_k(K)\|_2^2$.
\end{theorem}
\begin{proof}
For the bilinear functional $\Lambda_K(F)=\E_\nu[(\cD_kF)(K)]$,
\eqref{eq:mixed-shift} and the connection rule show that only
$K[N]$ contributes on weight $(N,0)$. The functional vanishes on
nonzero left weights. The weight spaces are mutually orthogonal.
In the indicated list $\Lambda_K(\sum_i z_i F_i)=b_{N,s}^*z$.
Write $G=G_{N,s}$, $b=b_{N,s}$ and $A_s=G+s^{-1}\operatorname{Id}$.
Completing the square gives
\[
 2\operatorname{Re}(b^*z)-z^*A_s z
   =b^*A_s^{-1}b-\|A_s^{1/2}(z-A_s^{-1}b)\|^2.
\]
Each summand of $Q_s$ is therefore
\[
 \sup_{z\in\C^d}
 \{2\operatorname{Re}(b_{N,s}^*z)-z^*G_{N,s}z-s^{-1}|z|^2\}.
\]
By orthogonality the sum of these suprema is $Q_{s,2}(K)$
for the restricted lists of Proposition~\ref{prop:all-dom}.
It therefore increases to $N_{k,2}(K)^2$, including the case
of an infinite limit.

By Proposition~\ref{prop:mixed-moments} the resulting criterion
can be written entirely in terms of finite input arrays,
\[
 K\in\Dom I_k\quad\Longleftrightarrow\quad
 \lim_{s\to\infty}\lim_{n\to\infty} Q_{s,n}(K)<\infty .
\]
The inner limit is taken at fixed regularization $s^{-1}$. The
outer limit equals the squared norm of the integral.
\end{proof}

The order of the limits matters in the argument. For fixed $s$
we have $\|(G_{N,s}+s^{-1}\operatorname{Id})^{-1}\|\le s$.
The moment approximation only uses this fixed bound.
\section{Moment bounds and random kernels}\label{unit:2.3}

Let $u,v$ be finite Fourier fields and let $F$ be a cylinder.
For a kernel of order two the product formula \eqref{eq:product}
gives
\[
 \begin{aligned}
 I_2(Fu\otimes v)
   &=F I_2(u\otimes v)-I_1((D_uF)v+(D_vF)u)\\
   &\quad-(\cD_2 F)(u,v).
 \end{aligned}
\]
For fixed $u,v$ the first term requires a moment estimate for a
deterministic integral. If we sum this identity over a family of
fields, we must also estimate the contractions without introducing
a factor depending on the size of the family.

We first prove the deterministic estimates in $L^p(\nu)$,
$1<p<\infty$. For kernels of order $k\ge2$ with random coefficients
we shall retain the same critical spatial exponent by taking $k$
derivatives of the coefficients. The case of one derivative at
order one will be treated in Section~\ref{ch:06}.

\subsection{Moment estimates}\label{sec:4-3}
We return to uniform estimates. At fixed order $k$, the passage
from $L^2$ to $L^p$ for $p>2$ costs at most a factor of order
$\sqrt p$. To obtain this dependence on $p$ it is useful to
single out one score in a product and to estimate all the other
factors in a uniform norm.

\passage{sub:4-3-1}

\label{sec:det-lp}
For a common frequency exponent $s$ write $B_s^k=(H^s)^{\otimes k}$.

Differentiating an exponential moment of $\rho_u$ brings in
$D_u\rho_u$. We let $u$ vary with the parameter of the exponential
so that its derivative cancels the connection term in $D_u\rho_u$.
\label{sec:lp-scores}

For finite Fourier fields $u,v$ let
\[
 H^\rho(u,v)=D_u\rho_v-\rho_{\nabla_u v}.
\]
By \cite[Lemma 3.2]{U} this symmetric form has a deterministic
operator bound $C_\rho$ on $\HH$, almost surely. We extend
$v\mapsto\rho_v$ to $\HH$ in $L^2$ by \eqref{eq:weak-score}
and rotation orthogonality.

\begin{proposition}\label{prop:lp-score}
For real $v\in\HH$ and $t\in\R$,
\begin{equation}\label{eq:lp-score}
 \E_\nu e^{t\rho_v}\le
    \exp\!\big(\tfrac12 C_\rho t^2\|v\|_{\HH}^2\big).
\end{equation}
In particular, for $2\le p<\infty$,
$\|\rho_v\|_p\le C_\kappa\sqrt p\,\|v\|_{\HH}$.
\end{proposition}
\begin{proof}
\emph{Choice of the moving direction.} Let $\Lambda l_n=\omega_n l_n$, and write $P_N$ for the projection
onto $|n|\le N$. Symmetrizing \eqref{eq:intro-conn} gives, on finite
real fields,
\[
 -\Lambda\nabla_u u=u(\Lambda u)'+2u'\Lambda u .
\]
Fix $T>0$ and a nonzero finite real field $v$. For $P_Nv=v$, solve
the finite-dimensional terminal value problem
\[
 w=\Lambda u,\qquad \dot w=P_N(uw'+2u'w),\qquad u(T)=v .
\]
Here primes denote circle derivatives and dots denote time derivatives.
In the normalized circle pairing,
\[
 \tfrac12\frac{\dd}{\dd t}\|u(t)\|_{\HH}^2
 =\int_\T (u^2w'+2uu'w)\,\lambda(\dd x)=0 .
\]
Thus $\|u(t)\|_{\HH}=\|v\|_{\HH}=:b$. The conserved norm prevents finite-time blow-up in the
finite-dimensional system, so the solution exists on $[0,T]$.

\emph{Bounds independent of $N$.} Write $|\cdot|_2$ for the
normalized circle norm. We have
\[
 \frac{\dd}{\dd t}|w|_2^2=3\int_\T u'w^2\,\frac{\dd x}{2\pi},
 \qquad
 \|u'\|_\infty\le C b\sqrt{\log(e+|w|_2/b)} .
\]
Indeed, splitting $\sum_n|n\widehat u(n)|$ at frequency $M$ gives
$C b\sqrt{\log(e+M)}+C M^{-3/2}|w|_2$.
Take $M=\lceil1+|w|_2/b\rceil$. With $y=|w|_2/b>0$,
\[
 |\dot y|\le \tfrac32\|u'\|_\infty y,\qquad
 \left|\frac{\dd}{\dd t}\sqrt{\log(e+y)}\right|
 \le \frac{3\|u'\|_\infty y}{4(e+y)\sqrt{\log(e+y)}}\le Cb.
\]
Since $y(T)=|\Lambda v|_2/b$ is independent of $N$, so is the
bound on $|w|_2$ on $[0,T]$.
Differentiating the equation once gives
\[
 \left|\frac{\dd}{\dd t}|w'|_2^2\right|
 \le 5\|u'\|_\infty |w'|_2^2
      +4\|u''\|_\infty |w|_2|w'|_2 .
\]
By Cauchy--Schwarz,
$\|u''\|_\infty\le(\sum_n n^4/\omega_n^2)^{1/2}|w|_2$.
Gronwall's inequality applied backwards to $1+|w'|_2^2$ gives
$\sup_{t\le T}|w'(t)|_2\le C_{v,T}$.

Set $R_N=\dot u+\nabla_u u=-\Lambda^{-1}(1-P_N)(uw'+2u'w)$.
By \eqref{eq:weak-score} and the dyadic bound in the proof of
Lemma~\ref{lem:ordered-univalent}, $\|\rho_{l_n}\|_\infty
\le C_\kappa\wt n^2$. Hence
\[
 \sup_{0\le t\le T}\|\rho_{R_N(t)}\|_\infty
 \le C_\kappa\left(\sum_{|n|>N}|n|^{-2}\right)^{1/2}
             \sup_{0\le t\le T}|uw'+2u'w|_2
 \le C_{v,T,\kappa}N^{-1/2}.
\]
\emph{The exponential moment.} For $m(t)=\E_\nu\exp(t\rho_{u(t)})$,
finite-mode integration by parts gives
\[
 m'(t)=t\,\E_\nu\!\left[
    \big(H^\rho(u,u)+\rho_{R_N}\big)e^{t\rho_u}\right].
\]
Indeed $\E_\nu[\rho_u e^{t\rho_u}]=t\E_\nu[(D_u\rho_u)e^{t\rho_u}]$
by polynomial approximation on a bounded interval, and the
derivative of the moving direction contributes $t\rho_{\dot u}$.
Since $m(0)=1$ and $u(T)=v$, integration gives
\[
 \log\E_\nu e^{T\rho_v}
 \le \frac{T^2}{2}\left(C_\rho\|v\|_{\HH}^2+
                       C_{v,T,\kappa}N^{-1/2}\right).
\]
Let $N\to\infty$.
Replacing $v$ by $-v$ gives the other sign. For general $v\in\HH$,
take an almost surely convergent subsequence of the $L^2$-convergent
scores of $P_Nv$ and apply Fatou's lemma. Optimization in $t$ gives,
for $v\ne0$ and $x>0$,
\[
 \nu\{|\rho_v|>x\}\le2\exp\!\left(-\frac{x^2}{2C_\rho\|v\|_{\HH}^2}\right).
\]
Integrating against $px^{p-1}\,\dd x$ proves the moment bound.
\end{proof}

For $p<2$ the lower bounds used in Section~\ref{sec:4-1} require
an additional argument. We interpolate the $L^2$ norms from below
using the new fourth moment bound.

\begin{corollary}\label{cor:lp-necessary}
For $1<p<\infty$ the slot conditions in
\eqref{eq:ordered-threshold} and \eqref{eq:cov-strong} are necessary
for the corresponding $L^p$ bounds. For $1<p\le2$ both conditions
are sufficient.
\end{corollary}
\begin{proof}
Sufficiency for $p\le2$ and necessity for $p\ge2$ follow from the
probability normalization. Fix $1<p<2$. For a fixed homogeneous
coefficient polynomial $P$ with $\|P\|_2>0$,
\[
 \|L_{-N}P\|_4\le
 \|\ell_{-N}P\|_\infty+\|t_N\|_4\|P\|_\infty
 \le C_{P,\kappa} N^{3/2}
\]
by Lemma~\ref{lem:ordered-univalent} and Proposition~\ref{prop:lp-score}
applied to the real and imaginary parts of $l_{-N}$.
Choose $0<\theta<1$ with $1/2=\theta/p+(1-\theta)/4$.
By \eqref{eq:ordered-asymptotic},
\[
 N^{3/2}\lesssim\|L_{-N}P\|_2
 \le\|L_{-N}P\|_p^\theta\|L_{-N}P\|_4^{1-\theta}
 \lesssim\|L_{-N}P\|_p^\theta N^{3(1-\theta)/2}.
\]
Hence $\|L_{-N}P\|_p\asymp N^{3/2}$. The leading terms in the necessity
argument of Theorem~\ref{thm:ordered-sharp} and in \eqref{eq:high}
therefore retain their orders in $L^p$. The remainders are bounded
by their $L^2$ norms. This also applies to symmetrization in the
covariant case.
\end{proof}

\passage{sub:4-3-2}
\label{sec:lp-ordered}

For $p>2$ a direct application of
\eqref{eq:ordered-derivation} to a vector $P$ of bounded degree
would give a divergent harmonic sum at large frequencies.
We estimate all variations on a thin boundary annulus at once.
Fix $M\ge2$ and
$A\ge1$. Let $P=(P_\alpha)$ be a finite vector of homogeneous
coefficient polynomials of degrees at most $AM$.

\begin{lemma}\label{lem:lp-thin}
Uniformly in the number of components of $P$,
\begin{equation}\label{eq:lp-thin}
 \sup_{f\in\mathcal U}\sum_{n\ge M}
     \frac{|\ell_nP(f)|^2+|\ell_{-n}P(f)|^2}{n^3}
 \le C_A M^{1/2}\|P\|_{\mathcal U}^2 .
\end{equation}
\end{lemma}
\begin{proof}
The positive terms vanish for $n>AM$. For $M\le n\le AM$ use
\eqref{eq:ordered-derivation} and sum. For the negative terms fix
$f\in\mathcal U$ and a finite cutoff $L\ge M$. Set
\[
 \Omega=\{1-1/M\le |w|\le1-1/(2L)\},\qquad
 \mu_n=n^{-3/2}\bar\partial V_n,\quad M\le n\le L,
\]
where $V_n$ is the cutoff field from the proof of
Lemma~\ref{lem:ordered-univalent}. The $\mu_n$ are supported in
$\Omega$. At fixed $w$ the nonzero terms have
$n\asymp(1-|w|)^{-1}$ and $|\mu_n(w)|\le C n^{-1/2}$, so
\begin{equation}\label{eq:lp-thin-mu}
 \sup_w\sum_{n=M}^L|\mu_n(w)|^2\le C .
\end{equation}

\emph{Variation on the annulus.} Let $\mu$ be supported in
$\Omega$ with $\|\mu\|_\infty\le1$.
For $|\zeta|\le c M^{-1/4}$ take the principal solution
$\Psi$ with Beltrami coefficient $\zeta\mu$. Write
$\Psi(z)=z+\mathcal T g(z)$, where $\mathcal T$ is the planar
Cauchy transform with kernel $1/(\pi z)$. Then
\[
 g=\zeta\mu(1+\mathcal S g),\qquad
 \|g\|_{L^4(\C)}\le C|\zeta|M^{-1/4},
\]
where $\mathcal S=\partial\mathcal T$ is the Beurling transform.
Indeed $\mathcal S$ is bounded on $L^4$ by the Calder\'on--Zygmund
theorem. Choose $c$ small and sum the Neumann series, using
$|\Omega|\le C/M$. For every $z\in\C$,
\[
 \int_\Omega |z-w|^{-4/3}\,\dd A(w)\le C M^{-2/3}.
\]
Indeed the intersection of any circle about zero with $B(z,r)$
has length at most $Cr$. Hence $|\Omega\cap B(z,r)|\le
C\min(r^2,r/M)$. The integral over dyadic shells is at most
\[
 C\sum_{r\le1/M} r^{2/3}
    +\frac{C}{M}\sum_{r>1/M} r^{-1/3}
 \le C'M^{-2/3},\qquad r\in 2^\Z .
\]
H\"older's inequality therefore gives
\[
 \sup_z|\Psi(z)-z|\le C|\zeta|M^{-3/4}.
\]
The same bound holds for $|\Psi'(0)-1|$ by the Cauchy estimate
on the disk of radius $1/2$. For small $c$ we have
$|\Psi'(0)|\ge1/2$. The homeomorphism
$\Psi_\zeta=(\Psi-\Psi(0))/\Psi'(0)$ fixes zero and satisfies
\[
 \inf_{|z|=1}|\Psi_\zeta(z)|\ge 1-Cc/M=:R\ge1/2 .
\]
Thus $\Psi_\zeta(\mathbb D)\supset R\mathbb D$.

As in Lemma~\ref{lem:ordered-univalent}, take $W_\zeta$ with
coefficient $\zeta\mu(w) f'(w)/\overline{f'(w)}$ at $f(w)$,
zero outside $f(\Omega)$, fixing zero and infinity and with
derivative one at zero. The support is compact and disjoint
from zero for each fixed $f,L$. Then
$H_\zeta=W_\zeta\circ f\circ\Psi_\zeta^{-1}$ is normalized
and univalent on $R\mathbb D$. Its Taylor coefficients at zero
are holomorphic in $\zeta$ by the parameter theorem \cite{AB}
and inversion of normalized power series. Define
\[
 B\mu=\left.\frac{\dd}{\dd\zeta}P(H_\zeta)\right|_{\zeta=0}.
\]
This is a linear operator on $L^\infty(\Omega)$, represented
componentwise by integrable kernels. Indeed the two first
variations are normalized Cauchy transforms linear in $\mu$,
evaluated through finitely many Taylor coefficients at zero.
The two supports stay away from zero, so the kernels of these
coefficients are integrable for fixed $f,L$.
By homogeneity of the components,
$\|P(H_\zeta)\|_{\ell^2}\le R^{-AM}\|P\|_{\mathcal U}$
for $\|\mu\|_\infty\le1$. Since $R^{-AM}\le C_A$, the vector
Cauchy estimate on $|\zeta|=cM^{-1/4}$ gives
\[
 \|B\|_{L^\infty\to\ell^2}\le C_A M^{1/4}\|P\|_{\mathcal U}.
\]
For $\mu_n$ we have $\mathcal T\mu_n=n^{-3/2}V_n$.
Indeed their difference is entire and tends to zero at infinity
since $n\ge2$. This function vanishes near zero and hence is also
the first variation of the affinely normalized $\Psi_\zeta$. The variation of $W_\zeta$
computed in Lemma~\ref{lem:ordered-univalent} consequently gives
$B\mu_n=-n^{-3/2}\ell_{-n}P(f)$.

\emph{Summation over the variations.} For real functions
$g_1,\ldots,g_m$ with $\sum_i g_i^2\le1$, append
$g_{m+1}=(1-\sum_i g_i^2)^{1/2}$. For independent standard real
Gaussians $\xi_i$ put $Y(w)=\operatorname{sgn}\sum_i\xi_i g_i(w)$.
By Gaussian regression,
$\E_\xi[\xi_iY(w)]=\sqrt{2/\pi}\,g_i(w)$.
The kernel representation allows interchange with $B$. Bessel's
inequality gives
\[
 \frac{2}{\pi}\sum_{i=1}^m|Bg_i|^2
 \le \E_\xi|BY|^2\le\|B\|^2 .
\]
Apply this to the real and imaginary parts in \eqref{eq:lp-thin-mu},
after division by a fixed constant. The bound is independent of $L$,
which proves \eqref{eq:lp-thin}.
\end{proof}

Take $s_j=k-j+3/2$ and let $K$ be a finite Fourier tensor.
The estimate on the last frequency will use
Lemma~\ref{lem:lp-thin} for a vector of polynomials representing
the preceding slots.

\begin{proposition}\label{thm:lp-deterministic}
For $2\le p<\infty$,
\begin{equation}\label{eq:lp-deterministic}
 \begin{aligned}
 \|\cJ_k(K)\|_p&\le C_{k,\kappa}\sqrt p\,\|K\|_{B_{\boldsymbol s}},\\
 \|I_k(K)\|_p&\le C_{k,\kappa}\sqrt p\,\|K\|_{B^k_{k+1/2}}.
 \end{aligned}
\end{equation}
The second bound holds also for $I_k^{\rm pr}$ on horizontal inputs.
\end{proposition}
\begin{proof}
\emph{Moving the largest frequency to the last slot.}
Use induction for the ordered estimate, starting from
Proposition~\ref{prop:lp-score}. At order $k\ge2$ it suffices to
consider arrays supported on
$|n_k|\ge\max_{j<k}|n_j|$. Indeed, move a largest frequency to
the last position by adjacent interchanges. At positions $j,j+1$
with frequencies $m,n$ and $|m|\ge|n|$, the interchange does not
increase the weighted norm since $s_j=s_{j+1}+1$.
The commutator is a word of length $k-1$ with merged frequency
$m+n$ and factor of modulus $|m-n|$. Its new weight exponent is
$s_{j+1}$. The estimate
\[
 \sup_{a\in\Z}\sum_{\substack{m+n=a\\ |m|\ge|n|}}
 \frac{\wt a^{2s_{j+1}}|m-n|^2}
      {\wt m^{2s_j}\wt n^{2s_{j+1}}}
 \le C_k\sum_n\wt n^{-2s_{j+1}}<\infty
\]
bounds the merger by Cauchy--Schwarz. All other exponents either
decrease or stay fixed. Split the array by the position of its first
largest frequency before making these fixed permutations, and
use the induction hypothesis on each commutator.

\emph{The derivative of the preceding product.} Write
$\boldsymbol m=(n_1,\ldots,n_{k-1})$, $n=n_k$ and
\[
 w(\boldsymbol m)=\prod_{j<k}\wt{n_j}^{s_j},\qquad
 W_{\boldsymbol m}=T_{n_{k-1}}\cdots T_{n_1}1 .
\]
We claim that
\begin{equation}\label{eq:lp-last}
 \sup_h\sum_{\boldsymbol m}\frac1{w(\boldsymbol m)^2}
 \left(|W_{\boldsymbol m}|^2+
 \sum_{|n|\ge\max_{j<k}|n_j|}
         \frac{|\partial_n W_{\boldsymbol m}|^2}{\wt n^3}\right)
 \le C_{k,\kappa}.
\end{equation}
For the proof put $w_*(\boldsymbol m)=
\prod_{j<k}\wt{n_j}^{s_j-3/8}$. Expand
$W_{\boldsymbol m}/w_*(\boldsymbol m)$ by \eqref{eq:ordered-split}.
Each term is a constant of modulus one times
$P_{\boldsymbol m_I}\overline{Q_{\boldsymbol m_J}}$, with the
weights divided among the disjoint index sets $I,J$. By
Lemma~\ref{lem:ordered-uniform-words} with $\eta=1/4$ both vectors
of polynomials have uniformly bounded $\mathcal U$-norm.
Indeed the squared exponent in position $j$ is
$2(k-1-j)+4+1/4$, and passing to a subsequence can only decrease
the required exponent. This proves the bound for $W_{\boldsymbol m}$.

Group the remaining sum by dyadic
$M\le\max_{j<k}\wt{n_j}<2M$. On this block
$w_*^2/w^2\le M^{-3/4}$. For $M\ge4$ enlarge the index sets
to the whole box $\wt{n_j}<2M$ and sum over $|n|\ge M/2$.
Each nonzero component of $P,Q$ is homogeneous of degree at most
$2kM$. The two terms in the product rule for $\partial_n$ are
estimated separately. When the derivative falls on $P$, its
square sum in $\boldsymbol m_I,n$ with weight $\wt n^{-3}$ is
at most $C_{k,\kappa}M^{1/2}$ by \eqref{eq:lp-thin}, since
$\partial_{\pm n}P=\ii\ell_{\pm n}P$ for $n\ge2$.
The sum in $\boldsymbol m_J$ is bounded by $\|Q\|_{\mathcal U}^2$.
Conjugation gives the other estimate. The first two dyadic blocks
use \eqref{eq:lp-thin} with threshold two and the finitely many
low derivatives separately. Summing $C_{k,\kappa} M^{-1/4}$
over dyadic $M$ proves \eqref{eq:lp-last}.

\emph{The last score.} For the restricted coefficients $u_{\boldsymbol m,n}$
put $v_{\boldsymbol m}=\sum_n u_{\boldsymbol m,n}l_n$. Then
\[
 \cJ_k(K)=\sum_{\boldsymbol m}W_{\boldsymbol m}\rho_{v_{\boldsymbol m}}
       -\sum_{\boldsymbol m,n}u_{\boldsymbol m,n}\partial_n W_{\boldsymbol m}.
\]
By \eqref{eq:lp-last} the second sum is bounded in $L^\infty$
by a constant times the input norm. The $L^p$ norm of the first
is at most
\[
 C_{k,\kappa}
 \left(\sum_{\boldsymbol m}w(\boldsymbol m)^2
                   \|\rho_{v_{\boldsymbol m}}\|_p^2\right)^{1/2}
 \le C'_{k,\kappa}\sqrt p\,\|K\|_{\bigotimes_j H^{s_j}}
\]
by pointwise Cauchy--Schwarz, Minkowski's inequality in $L^{p/2}$
and Proposition~\ref{prop:lp-score} applied to real and imaginary
parts. This proves the ordered estimate.
For the covariant bounds use \eqref{eq:covraw}--\eqref{eq:merge-norm}
with $s=k+1/2$ and the ordered estimate at each shorter length.
\end{proof}

\begin{corollary}\label{ker:tails}
There is $c=c(k,\kappa)>0$ such that
\[
 \sup_{\|K\|_{B_{\boldsymbol s}}\le1}
       \E_\nu e^{c|\cJ_k(K)|^2}\le 2,\qquad
 \sup_{\|K\|_{B^k_{k+1/2}}\le1}
       \E_\nu e^{c|I_k(K)|^2}\le2 .
\]
\end{corollary}
\begin{proof}
For either output $Z$ in the respective unit ball, apply
\eqref{eq:lp-deterministic} first to finite tensors. As
$j!\ge(j/e)^j$,
\[
 \E_\nu e^{c|Z|^2}
 \le1+\sum_{j\ge1}\frac{(2C_{k,\kappa}^2 cj)^j}{j!}
 \le1+\sum_{j\ge1}(2eC_{k,\kappa}^2 c)^j\le2
\]
for $4eC_{k,\kappa}^2c\le1$. Fourier projections preserve each
unit ball. Their outputs converge in $L^2$, so a subsequence
and Fatou's lemma give the assertion.
\end{proof}

\subsection{Random kernels}\label{sec:4-4}
A kernel may now depend on the welding. We measure its spatial
regularity by weighting its Fourier coefficients, and its dependence
on the welding by differentiating these coefficients. The product
rule shows where the two estimates interact.

\passage{sub:4-4-1}
\label{bk:09}

Already for a cylinder $F$ and a finite field $v$,
\[
 I_1(Fv)=F\rho_v-D_vF .
\]
For a sum of such products the two terms can cancel. Estimating
them separately can cost spatial regularity at the endpoint.
\label{sec:random}

Fix $k\ge1$ and $1<p<\infty$. For a separable Hilbert space $B$
and a finite field $U=\sum_a F_a b_a$ with $F_a\in\cC$ and
$(b_a)$ orthonormal in $B$, put
\[
 \cD_j U=\sum_a(\cD_j F_a)\otimes b_a,\qquad
 \|U\|_{k,p;B}=\sum_{j=0}^k\|\cD_j U\|_{L^p(E_j\otimes B)}.
\]
Thus the coefficient factor carries no connection term. The
norm is independent of the orthonormal basis, since the squared
fibre norm at order $j$ is $\sum_a\|\cD_jF_a\|_{E_j}^2$.
By Theorem~\ref{thm:cov-all-orders}, testing against one basis
element at a time gives closability of the joint graph.

\begin{definition}\label{new:coeff}
Write $\cW^{k,p}(B)$ for the completion of the finite fields
above in $\|\cdot\|_{k,p;B}$. Let $s_{k,p}$ be the infimum of the
$s\in\R$ for which
\begin{equation}\label{eq:common}
 \|I_{k,p}(U)\|_p+\|\cJ_k(U)\|_p
       \le C\|U\|_{k,p;B_s^k}
\end{equation}
holds for all finite Fourier tensors with cylinder coefficients.
\end{definition}
Use $B_s^0=\R$ and $W^{0,p}(B)=L^p(\nu;B)$.
Taking constant coefficients shows that $s_{k,p}\ge k+1/2$.
We start with a bound for $s>k+1$ and then treat the endpoint
$s=k+1/2$ in $L^2$.

A product $FK$ admits an estimate at the critical weight already
at this stage. In the product estimate take $F\in\cC$ and
$K\in B_{k+1/2}^k$ deterministic.

\begin{proposition}\label{thm:random}
For $s>k+1$,
\begin{equation}\label{eq:random}
 \cW^{k,p}(B_s^k)\subset\Dom I_{k,p},\qquad
 \|I_{k,p}(U)\|_p\le C_{s,k,\kappa}\|U\|_{k,p;B_s^k}.
\end{equation}
The same bound holds with $\cJ_k$ in place of $I_{k,p}$.
For products we have
\begin{equation}\label{eq:random-projective}
 \|I_k(FK)\|_2\le C_{k,\kappa}\|K\|_{B_{k+1/2}^k}
          \sum_{j=0}^k\|\cD_j F\|_{L^\infty(E_j)} .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Distribution of derivatives.} For a list
$\boldsymbol n=(n_1,\ldots,n_r)$ put
$w_s(\boldsymbol n)=\prod_j\wt{n_j}^s$.
If $S=\{i_1<\cdots<i_b\}\subset[r]=\{1,\ldots,r\}$, set
$D_{\boldsymbol n,S}^{\leftarrow}=
\partial_{n_{i_b}}\cdots\partial_{n_{i_1}}$.
The empty word acts by the identity and the empty product equals one,
also when $r=0$. The Leibniz rule
$T_n(FG)=F T_nG-(\partial_nF)G$ gives
\begin{equation}\label{eq:unshuffle}
 \cJ_r(F l_{\boldsymbol n})
 =\sum_{S\subset[r]}(-1)^{|S|}
    (D_{\boldsymbol n,S}^{\leftarrow}F)\,
       \cJ_{r-|S|}(l_{\boldsymbol n_{S^c}}).
\end{equation}
The complementary list keeps its original order. Indeed,
applying $T_{n_{r+1}}$ to the term indexed by $S$ gives the
two terms indexed by $S$ and $S\cup\{r+1\}$. The new derivative,
when present, acts on the left of the preceding derivatives.

\emph{The two factors.} For the deterministic integral we have,
if $s>d+1$,
\begin{equation}\label{eq:vacuum-uniform}
 \sup_h\sum_{\boldsymbol n\in\Z^d}
       \frac{|\cJ_d(l_{\boldsymbol n})(h)|^2}{w_s(\boldsymbol n)^2}
       <\infty ,
\end{equation}
where the supremum is over the normalized welding locus.
Indeed the split \eqref{eq:ordered-split} is a finite sum of products
of two words on disjoint index sets. Use
Lemma~\ref{lem:ordered-uniform-words} on each set with $0<\eta<2s-2d-2$.

For the derivatives of $F$ invert the triangular identity
\eqref{eq:dual-P}. For $b=|S|$ this gives deterministic tensors
$V_t(\boldsymbol n_S)$ such that
\begin{equation}\label{eq:inverse-tri}
 D_{\boldsymbol n,S}^{\leftarrow}F
       =\sum_{t=0}^{b}(\cD_tF)(V_t(\boldsymbol n_S)),\qquad
 \|V_t(\boldsymbol n_S)\|_{E_t}
       \le C_b w_{b+1/2}(\boldsymbol n_S).
\end{equation}
For $b=0$ set $V_0=1$. For $b>0$ the $t=0$ term is zero.
In fact each map $l_{\boldsymbol n_S}\mapsto V_t(\boldsymbol n_S)$
is bounded from $B_{b+1/2}^b$ to $E_t$. Reversing the order is
isometric at equal weights and each term of the inverse contains
$b-t$ mergers. Apply Lemma~\ref{lem:merger} successively as in
\eqref{eq:merge-norm}. In particular
\[
 \sum_{\boldsymbol n_S}
       w_s(\boldsymbol n_S)^{-2}
       \|V_t(\boldsymbol n_S)\|_{E_t}^2<\infty
                   \quad(s>b+1).
\]

For $U=\sum_{\boldsymbol n}F_{\boldsymbol n}l_{\boldsymbol n}$ finite,
apply \eqref{eq:unshuffle} and \eqref{eq:inverse-tri}.
For each $S,t$ the sum is bounded pointwise by
\begin{align*}
 &\left(\sum_{\boldsymbol n}w_s(\boldsymbol n)^2
                 \|\cD_t F_{\boldsymbol n}\|_{E_t}^2\right)^{1/2}
 \left(\sum_{\boldsymbol n_S}
        \frac{\|V_t(\boldsymbol n_S)\|_{E_t}^2}{w_s(\boldsymbol n_S)^2}
            \right)^{1/2}\\
 &\hspace{35mm}\times
 \left(\sum_{\boldsymbol n_{S^c}}
        \frac{|\cJ_{r-b}(l_{\boldsymbol n_{S^c}})|^2}
            {w_s(\boldsymbol n_{S^c})^2}\right)^{1/2}.
\end{align*}
This proves the ordered bound for $s>r+1$. For the covariant integral
apply \eqref{eq:covraw} and \eqref{eq:merge-norm} to the kernel
coefficients, using $s-k+r>r+1$. The tensor maps commute with
coefficient differentiation. Approximation and closedness of $I_{k,p}$
prove \eqref{eq:random}. The same argument applies to the ordered adjoint of
Section~\ref{sub:3-3-3}, since $s>j-1/2$ in every slot.

\emph{A single product.} For $U=FK$ the derivatives of $F$ are
common to all frequencies. We can use the operator norms in
\eqref{eq:inverse-tri} directly. Apply the map into
$E_t$ on $S$ and the deterministic ordered integral on $S^c$ to
$K$. At the weight $r+1/2$ their Hilbert tensor product maps
$B_{r+1/2}^r$ into $E_t\otimes L^2(\nu)$ by
Corollary~\ref{cor:ordered-full}. Contract the resulting random tensor
with $\cD_tF$ in $L^\infty$. This gives the endpoint bound for
each ordered term. Now use \eqref{eq:merge-norm} and closedness.
\end{proof}

For a series $\sum_i F_i K_i$ with summable right hand sides in
\eqref{eq:random-projective}, the inputs converge absolutely
in $L^2(E_k)$ and the integrals converge absolutely in $L^2$.
Closedness therefore gives
\[
 I_k\Big(\sum_i F_i K_i\Big)=\sum_i I_k(F_i K_i).
\]

\passage{sub:4-4-2}

At $p=2$ the derivative in the direction of rotation supplies
the missing estimate. Throughout this argument $\cW^{k,2}(B)$
uses the full frame $\HH$ and the fixed trivialization of $B$.

We use $I_k$ as in Definition~\ref{def:int}. Since
$k+1/2>j-1/2$ for every slot $j$, we can also use the ordered
adjoint of Section~\ref{sub:3-3-3} at the critical exponent.

We isolate the first order estimate. The norm on the right is
$\|V\|_{L^2(\HH)}+\|\widehat D V\|_{L^2(\HH\otimes\HH)}$.

\begin{lemma}\label{lem:end-first}
For every finite Fourier field $V$ with cylinder coefficients,
\[
 \|I_1(V)\|_2\le C_\kappa\|V\|_{1,2;\HH}.
\]
\end{lemma}
\begin{proof}
\emph{Expansion of the square.} Write $u_n=l_n/\sqrt{\omega_n}$,
$A_n=D_{u_n}$
and $V=\sum_n G_n u_n$.
In the Hermitian pairing,
$\langle T_{u_m} F,G\rangle_2=\langle F,A_{-m}G\rangle_2$
for $F,G\in\cA$. Use the bounded form $H^\rho$ of Section~\ref{sec:4-3}. Torsion freeness gives
\begin{equation}\label{eq:end-comm}
 [A_{-m},T_{u_n}]=M_{H^\rho(u_{-m},u_n)}
       +T_{\nabla_{u_{-m}}u_n}+D_{\nabla_{u_n}u_{-m}},
\end{equation}
where $M$ denotes multiplication. Define
\[
 \gamma(m,n)=|\gamma_{-m,n}|=|c(-m,n)|\sqrt{\frac{\omega_{n-m}}{\omega_m\omega_n}},
 \qquad
 X^2=\sum_n\|G_n\|_2^2,\qquad
 Y^2=\sum_{n,p}\|A_pG_n\|_2^2.
\]
If the support of $V$ is contained in a finite set $J$, then
\begin{equation}\label{eq:end-first-bound}
 \|I_1(V)\|_2^2\le C X^2+Y^2+
 2Y\left(\sum_{n\in J}\|G_n\|_2^2
                  \sum_{m\in J}\gamma(m,n)^2\right)^{1/2}.
\end{equation}
Indeed, expand the square as the sum of
$\langle A_{-m}T_{u_n}G_n,G_m\rangle_2$ and commute using
\eqref{eq:end-comm}. The term with $T_{u_n} A_{-m}$ is bounded by $Y^2$
after transposition. The multiplication term is bounded by $CX^2$.
For the term containing $T_{\nabla_{u_{-m}}u_n}$, transposition
and Cauchy--Schwarz give the bound
\[
 \sum_{m,n\in J}\gamma(m,n)\|G_n\|_2\|A_{m-n}G_m\|_2
 \le \Big(\sum_{m,n\in J}\gamma(m,n)^2\|G_n\|_2^2\Big)^{1/2}Y
\]
since $(m,n)\mapsto(m,m-n)$ is injective.
The last term has the same bound after interchanging $m,n$.

\emph{A single band.} For fixed $0<a_1<a_2$, $N\ge1$, we need
\begin{equation}\label{eq:end-gamma}
 \begin{aligned}
 \sum_{m\in\Z}\gamma(m,n)^2&\le C\wt n^2,\\
 \sup_{n\in J}\sum_{m\in J}\gamma(m,n)^2
   &\le C_{a_1,a_2}\quad
    \text{if } J\subset\{n:a_1N\le |n|\le a_2N\}.
 \end{aligned}
\end{equation}
The three ranges in the proof of Proposition~\ref{prop:cov-minimal}
give
\[
 \gamma(m,n)^2\le C
 \begin{cases}
 \wt n^2/\wt m^3,& |m|\le 2\wt n,\\
 \wt n^3/\wt m^4,& |m|>2\wt n.
 \end{cases}
\]
Summing gives the first bound. For $m,n\in J$ each term is at
most $C_{a_1,a_2}/N$, proving the second.

\emph{Separation of rotation frequencies.} Let $\Pi_d$ project onto right rotation weight $d$. We have
\[
 A_p\Pi_d=\Pi_{d-p}A_p,\qquad T_{u_n}\Pi_d=\Pi_{d-n}T_{u_n}
\]
by the rotation rule of Section~\ref{sec:3-3} and the score
transformation. On the same coefficients
$A_0\Pi_d=\ii d\Pi_d$ by differentiation in the angle. These formulas and \eqref{eq:end-first-bound}
apply to projected coefficients by approximating the rotation
integral by Riemann sums of rotated cylinders. Indeed rotations are
strongly continuous on $L^2$ and on the first derivative graph,
by the unitary action on the Fourier slots. Each fixed score is
bounded. In particular all finite transpositions used in the
estimate pass to the limit.

Fix an output weight $Q$ and replace each $G_n$ by
$G_{n,Q}=\Pi_{Q+n}G_n$. Split the sum into two sets. On
$|Q+n|\ge |n|/2$ use the first bound in \eqref{eq:end-gamma} and
\[
 \wt n^2\|G_{n,Q}\|_2^2
 \le C\big(\|G_{n,Q}\|_2^2+\|A_0G_{n,Q}\|_2^2\big).
\]
On $|Q+n|<|n|/2$ we have $2|Q|/3<|n|<2|Q|$, so use the
second bound in \eqref{eq:end-gamma}. This set is empty for $Q=0$.
Applying \eqref{eq:end-first-bound} on each set gives
\[
 \|\Pi_Q I_1(V)\|_2^2\le C\sum_n
       \left(\|G_{n,Q}\|_2^2+\sum_p\|A_pG_{n,Q}\|_2^2\right).
\]
In the last sum $A_pG_{n,Q}=\Pi_{Q+n-p}A_pG_n$, whence
\[
 \sum_Q\|G_{n,Q}\|_2^2=\|G_n\|_2^2,\qquad
 \sum_Q\sum_p\|A_pG_{n,Q}\|_2^2=\sum_p\|A_pG_n\|_2^2 .
\]
Parseval on the left now proves the lemma.
\end{proof}

For $r\ge2$ set $s=r+1/2$ and
\[
 J_r=\{\boldsymbol n\in\Z^r: |n_1|\le |n_r|\}.
\]
The first and last slots play different roles in
\eqref{eq:unshuffle}. Restriction to $J_r$ lets the last slot
absorb the excess power in the first.

\begin{lemma}\label{lem:end-restricted}
For finite cylinder kernels $U$ supported on $J_r$, almost surely,
\[
 |\cJ_r(U)|\le C_{r,\kappa}
 \sum_{b=0}^r\|\cD_b U\|_{E_b\otimes B_s^r}.
\]
\end{lemma}
\begin{proof}
In \eqref{eq:unshuffle}, if $0<|S|<r$, then
$s>\max(|S|,r-|S|)+1$. The proof of Proposition~\ref{thm:random}
applies to these terms without a support restriction. For the other
two terms, the same Cauchy--Schwarz argument only requires
\begin{align}
 &\sup_h\sum_{\boldsymbol n\in J_r}
   \frac{|\cJ_r(l_{\boldsymbol n})(h)|^2}{w_s(\boldsymbol n)^2}
      <\infty,\label{eq:end-zeroth}\\
 &\sum_{\boldsymbol n\in J_r}
   \frac{\|V_t(\boldsymbol n)\|_{E_t}^2}{w_s(\boldsymbol n)^2}
      <\infty,\qquad 1\le t\le r.\label{eq:end-full}
\end{align}

For \eqref{eq:end-zeroth} split the word by \eqref{eq:ordered-split}.
If both factors are nonempty, each has length at most $r-1$ and
Lemma~\ref{lem:ordered-uniform-words} applies to each separately.
For a single word of length $r\ge3$, take $\eta=1/2$ in that lemma.
The ratio of its squared weights to $w_s^2$ is
\[
 \prod_{j=1}^r \wt{n_j}^{3-2j+\eta}\le1\quad\text{on }J_r.
\]
Only the first exponent is positive and the last one absorbs it.
For $r=2$ use
$\cJ_2(l_{n_1}\otimes l_{n_2})
=\rho_{l_{n_2}}\rho_{l_{n_1}}-\partial_{n_2}\rho_{l_{n_1}}$.
The product is controlled by \eqref{eq:ordered-stress} with $\eta=1$.
For fixed $n_2$, apply \eqref{eq:ordered-derivation} to the vector
$(t_m/\wt m^{5/2})_{1\le m\le |n_2|}$, of uniformly bounded
$\mathcal U$-norm by \eqref{eq:ordered-stress}. Using conjugation
and the low-mode formulas gives
\[
 \sup_h\sum_{|n_1|\le |n_2|}
   \frac{|\partial_{n_2}\rho_{l_{n_1}}(h)|^2}{\wt{n_1}^5}
      \le C\wt{n_2}^2 .
\]
This proves \eqref{eq:end-zeroth} after summation in $n_2$.

To prove \eqref{eq:end-full} apply the derivatives successively
in the order $n_1,n_2,\ldots,n_r$ and expand
$\partial_{n_r}\cdots\partial_{n_1}F$ in \eqref{eq:inverse-tri}.
At step $i$ either prepend $l_{n_i}$ to the covariant tensor or
insert $\nabla_{l_{n_i}}$ on one of its arguments. In the latter case
that argument has frequency $q=\sum_{j\in A}n_j$ for a subset
$A\subset\{1,\ldots,i-1\}$. Its scalar factor is bounded by
$C\wt q\le C_r\prod_{j\in A}\wt{n_j}$. Each $j$ can occur at most
$r-j$ times in these factors. The final arguments are indexed by
disjoint blocks, so the product of their $\HH$ norms is at most
$C_r\prod_j\wt{n_j}^{3/2}$. It follows that
\[
 \|V_t(\boldsymbol n)\|_{E_t}\le C_r\prod_{j=1}^r
                   \wt{n_j}^{r-j+3/2}.
\]
For $r\ge3$ the resulting squared summand is at most
$C\prod_j\wt{n_j}^{2-2j}$. Summation over $|n_1|\le |n_r|$
costs $O(\wt{n_r})$, leaving a summable product. When $r=2$,
$V_2$ is the reversed tensor and
$\|V_1\|_{\HH}\le C\wt{n_1}\wt{n_2}^{3/2}$ on $J_2$.
The two squared summands are bounded respectively by
$C\wt{n_1}^{-2}\wt{n_2}^{-2}$ and
$C\wt{n_1}^{-3}\wt{n_2}^{-2}$. This proves \eqref{eq:end-full}.
\end{proof}

A permutation will allow us to apply the last lemma without a
restriction on the support.

\begin{theorem}\label{thm:random-sharp}
For $s=k+1/2$,
\begin{equation}\label{eq:random-sharp}
 \|I_k(U)\|_2+\|\cJ_k(U)\|_2
       \le C_{k,\kappa}\|U\|_{k,2;B_s^k},
 \qquad U\in\cW^{k,2}(B_s^k).
\end{equation}
The estimate holds also on horizontal inputs, including for
$I_k^{\rm pr}$. The exponent is optimal for each integral.
\end{theorem}
\begin{proof}
We prove the ordered estimate by induction on $r$ starting with
Lemma~\ref{lem:end-first}. For $r\ge2$, the coordinate projection
onto $J_r$ is a contraction in the coefficient Sobolev norm.
On its complement interchange the first and last slots by a fixed
sequence of adjacent interchanges. At each interchange use
$[T_u,T_v]=-T_{[u,v]}$ and retain the commutator as a word of
length $r-1$. The final permuted word is supported on $J_r$.
Each shorter term is obtained by a permutation and one bracket
map. Since $[u,v]=\nabla_u v-\nabla_v u$, Lemma~\ref{lem:merger}
bounds this map from $B_s^r$ to $B_{s-1}^{r-1}$. It commutes with
coefficient differentiation. The induction hypothesis applies
since $s-1=(r-1)+1/2$. Lemma~\ref{lem:end-restricted} controls
the two terms supported on $J_r$.

Apply \eqref{eq:covraw} and \eqref{eq:merge-norm} to get the
covariant estimate. At length $r$ the new weight is $r+1/2$.
Each intermediate horizontal projection is contractive on every
spatial Sobolev space, giving the bound also for $I_k^{\rm pr}$.
Finite cylinder kernels are dense in the indicated norm, and the
closed adjoints agree with the limits. For the ordered adjoint note
that $k+1/2>j-1/2$ for every slot $j$. Necessity follows by testing
on the deterministic tensors of
Theorems~\ref{thm:ordered-sharp} and~\ref{thm:covsharp}.
\end{proof}

\subsection{Estimates on individual frequency bands}\label{sec:4-5}
In the induction for multiple integrals, interchanging two
adjacent slots leaves a shorter integral with the same number
of available coefficient derivatives. Thus at the last step
of an induction that starts with $k\ge2$ we still have at
least two derivatives. It suffices at that step to prove
\[
 \|I_{1,p}(V)\|_p\le C_{p,\kappa}\|V\|_{2,p;\HH}.
\]
We begin by obtaining a bound with a single derivative for
fields whose spatial Fourier support lies in one band.

\passage{sub:4-5-1}

\label{sec:lp}
Let $N\ge1$ be an integer. To treat a field supported on
$N\le |n|<2N$, we shall use translates of a smooth function
supported on an arc of length less than $2\pi/N$. For a fixed offset the translates by $2\pi j/N$ have disjoint
supports. Their flows commute, so an estimate on a weighted
Euclidean space applies on each orbit. The dimension of that
space increases with $N$.
\label{sec:abelian}

For a finite family of commuting smooth real circle fields
$v_1,\ldots,v_d$, write $X_i=D_{v_i}$, $\sigma_i=\rho_{v_i}$.
The series defining $\sigma_i$ converges in $L^\infty$ by the
polynomial growth of the scores. The derivatives $X_i\sigma_j$
in this argument can be interpreted weakly by transposition
against $\cC$.

Suppose that
\begin{equation}\label{eq:abelian-hyp}
 \Big\|\sum_i a_iv_i\Big\|_{\HH}\le B|a|,
 \qquad
 \mathop{\rm ess\,sup}_{h}
 \big\|(X_i\sigma_j(h))_{i,j=1}^d\big\|_{\rm op}\le M .
\end{equation}
For $1<p<\infty$ and a finite array $G_{i\alpha}\in\cC$ put
$Z_\alpha=\sum_i(\sigma_i-X_i)G_{i\alpha}$.
For $G$ we take the Euclidean norm over both indices, and for
$Z$ the norm over the column index $\alpha$. In particular we
may take smooth fields of disjoint supports whenever
\eqref{eq:abelian-hyp} holds.

\begin{proposition}\label{prop:abelian}
Under \eqref{eq:abelian-hyp},
\begin{equation}\label{eq:abelian-bound}
 \|Z\|_{L^p(\ell^2)}
 \le C_p\big(\sqrt{1+M}\,\|G\|_{L^p(\ell^2)}
            +B\|\widehat DG\|_{L^p(\HH\otimes\ell^2)}\big).
\end{equation}
The constant is independent of $d$ and the number of columns.
\end{proposition}
\begin{proof}
\emph{A dimension-free estimate.} Let $\phi$ be a real $C^{1,1}$ function on $\R^d$ with
bounded gradient and $\|\nabla^2\phi\|_{\rm op}\le M$ almost
everywhere. For the measure $e^{-\phi}\dd x$ write
$\delta_\phi W=\sum_i((\partial_i\phi)W_i-\partial_i W_i)$.
We claim that
\begin{equation}\label{eq:abelian-orbit}
 \|\delta_\phi W\|_p
 \le C_p\big(\sqrt{1+M}\,\|W\|_p+\|\nabla W\|_p\big),
 \qquad W\in C_c^\infty(\R^d;\R^d),
\end{equation}
with the Hilbert--Schmidt norm on the right.

It suffices to prove this on a flat torus for a smooth potential
with Hessian norm at most $M+1$. Indeed, subtract $\phi(0)$, multiply
by a smooth radial cutoff equal to one on the ball of radius $R$
and zero outside the ball of radius $2R$, and periodize on a cube
of side $6R$. The new Hessian norm is bounded by
$M+C\|\nabla\phi\|_\infty/R$. Take $R$ large enough and smooth
periodically by convolution. Passing to the limit on the support
of $W$ gives the claim.

On the torus let $\lambda=M+2$, $L=\delta_\phi\nabla$,
$A=\lambda+L$, $A_0=A\otimes{\rm Id}_{\R^d}$ and
$A_1=A_0+\nabla^2\phi$. The shifted Riesz transform estimate
of Carbonaro and Dragi\v{c}evi\'c \cite[Corollary 4]{CD} gives
\[
 \|\nabla A^{-1/2}f\|_q\le C_q\|f\|_q,\qquad 1<q<\infty ,
\]
since the Bakry--\'Emery tensor is bounded below by $-\lambda$.
The constant is independent of dimension. Rademacher randomization
and duality give the same bounds with a Hilbert coefficient factor.
In particular, for the matrix $\nabla W$,
\[
 \|A_0^{-1/2}\delta_\phi\nabla W\|_p
 =\|(\nabla A^{-1/2}\otimes{\rm Id}_{\R^d})^*\nabla W\|_p
 \le C_p\|\nabla W\|_p .
\]
Consequently
\[
 \|A_0^{1/2}W\|_p
 \le \lambda\|A_0^{-1/2}W\|_p+
       \|A_0^{-1/2}\delta_\phi\nabla W\|_p
 \le \sqrt{\lambda}\|W\|_p+C_p\|\nabla W\|_p ,
\]
where the divergence acts componentwise in the middle expression.
The contraction property of $e^{-tL}$ and the product formula give
$\|e^{-t A_1}\|_{p\to p}\le e^{-t}$ and
$\|e^{-t A_0}\|_{p\to p}\le e^{-\lambda t}$. Duhamel's formula
bounds the difference by $\min(2,(M+1)t)$. Hence
\[
 \|(A_1^{1/2}-A_0^{1/2})W\|_p
 \le\frac{\|W\|_p}{2\sqrt\pi}
     \int_0^\infty \min(2,(M+1)t)\,\frac{\dd t}{t^{3/2}}
 \le C\sqrt{1+M}\,\|W\|_p .
\]
Finally $\nabla A=A_1\nabla$ on smooth functions, so
$\delta_\phi W=(\nabla A^{-1/2})^* A_1^{1/2}W$.
This follows first by testing against scalar eigenfunctions.
The dual Riesz bound proves \eqref{eq:abelian-orbit}.
For an array with columns $W_\alpha$, apply this estimate to
$\sum_\alpha\varepsilon_\alpha W_\alpha$ with independent
symmetric random signs. Taking the $p$th moment in the signs,
Khintchine's inequalities in the scalar, vector and matrix
spaces give the estimate with the Euclidean column norm inside
$L^p$.

\emph{The density along an orbit.} Put
\[
 \Phi_x h=h\circ\psi^{v_1}_{x_1}\circ\cdots\circ\psi^{v_d}_{x_d},
 \qquad U_xF=F\circ\Phi_x,\qquad x\in\R^d .
\]
Along a line
$x=ta$ the generator on cylinders is $X_a=\sum_i a_iX_i$ with
score $\sigma_a=\sum_i a_i\sigma_i$, by Fourier approximation.
Since cylinders are invariant, differentiation gives
\[
 \frac{\dd}{\dd t}\E_\nu[U_{ta}F]=\E_\nu[\sigma_a U_{ta}F].
\]
For $F\ge0$ in $\cC$, Gronwall's inequality gives
\[
 e^{-|t|\|\sigma_a\|_\infty}\E_\nu F
 \le \E_\nu[U_{ta}F]\le e^{|t|\|\sigma_a\|_\infty}\E_\nu F .
\]
The bounds extend to indicators by approximating them in
$L^2(\nu+(\Phi_{ta})_*\nu)$ by cylinders and squaring the
approximants. This uses only that the algebra generates the
evaluation sigma-field. Consequently the density
$r_{ta}=\dd[(\Phi_{ta})_*\nu]/\dd\nu$ exists and satisfies the
same bounds almost surely.
Thus $U_x$ is a locally bounded strongly continuous group on $L^2$,
by continuity on the dense cylinder algebra, and $r_x=U_x^*1$.
For bounded $g$ with bounded weak derivative $X_ag$, testing
against cylinders gives
\[
 \frac{\dd}{\dd t}U_{ta}^*g=U_{ta}^*(\sigma_ag-X_ag),
 \qquad U_{ta}^*g=r_{ta}U_{-ta}g .
\]
These identities hold in $L^2$ by integration and strong continuity
of the adjoint group. Taking $g=1$ gives
$\dot r_{ta}=r_{ta}U_{-ta}\sigma_a$. On compact time intervals take absolutely continuous representatives
of the integrated identities.
The positive lower bound on $r_{ta}$ gives
\[
 \frac{\dd}{\dd t}\frac{U_{ta}^*g}{r_{ta}}
   =U_{-ta}(\sigma_ag-X_ag)-(U_{-ta}g)(U_{-ta}\sigma_a)
   =-U_{-ta}X_ag .
\]

Replacing $t$ by $-t$ yields
$\frac{\dd}{\dd t}U_{ta}g=U_{ta}X_ag$.

\emph{The potential.} Apply this last formula with $g=\sigma_j$.
For a coordinate vector $e_i$, differentiate
$U_{x+te_i}\sigma_j=U_xU_{te_i}\sigma_j$ at $t=0$ in $L^2(\nu)$.
For $\chi\in C_c^\infty(\R^d)$ this gives
\[
 \int_{\R^d}(\partial_i\chi)(x)\,\sigma_j(\Phi_xh)\,\dd x
 =-\int_{\R^d}\chi(x)(X_i\sigma_j)(\Phi_xh)\,\dd x
\]
for almost every $h$. Use a countable dense family of tests on
each ball and the local bounds to obtain one exceptional null set.
Thus $S_h(x)=(\sigma_j(\Phi_xh))_j$ has weak derivatives
$\partial_i S_{h,j}(x)=(X_i\sigma_j)(\Phi_xh)$. For $F\in\cC$,
transposition gives
\[
 \E_\nu[F(X_i\sigma_j-X_j\sigma_i)]
 =\E_\nu[\sigma_i X_j F-\sigma_j X_i F]
 =\E_\nu[[X_i,X_j]F]=0.
\]
Thus the weak derivative matrix is symmetric.
By \eqref{eq:abelian-hyp} and Fubini we may choose a Lipschitz
representative of $S_h$ with constant $M$. Put
$\phi_h(x)=\int_0^1 x\cdot S_h(tx)\,\dd t$. For a smooth
mollification $S_h^\epsilon$, symmetry gives
\[
 \partial_i\big(x\cdot S_h^\epsilon(tx)\big)
   =\frac{\dd}{\dd t}\big(t S_{h,i}^\epsilon(tx)\big).
\]
Integrating and passing to the locally uniform limit proves
$\nabla\phi_h=S_h$. In particular the Hessian norm is at most $M$.
The formula for $\dot r$ yields, for almost every $(h,x)$,
\[
 r_{-x}(h)=\exp\!\left(-\int_0^1 x\cdot S_h(tx)\,\dd t\right)
           =e^{-\phi_h(x)} .
\]
Replacing $S_h$ by its Lipschitz representative inside the integral
is valid by Fubini and the change of variables $x\mapsto tx$ for $t>0$.
Consequently for every integrable $J$ and almost every $x$,
\[
 \int e^{-\phi_h(x)}J(\Phi_xh)\,\dd\nu(h)
 =\langle U_xJ,U_{-x}^*1\rangle
 =\E_\nu[U_{-x}U_xJ]=\E_\nu J .
\]
The pairing here is first taken for bounded $J$ and then
extended by truncation.

\emph{Transfer to the welding law.} Take
$\eta\in C_c^\infty(\R^d)$ nonzero and apply
\eqref{eq:abelian-orbit} columnwise with the array norm to
$W(x)=\eta(x/R)G(\Phi_xh)$. Its divergence is
$\eta(x/R)Z(\Phi_xh)-R^{-1}(\nabla\eta)(x/R)\cdot G(\Phi_xh)$.
Take the joint $L^p$ norm for $e^{-\phi_h(x)}\dd x\,\dd\nu(h)$
and divide by $R^{d/p}\|\eta\|_p$. The change of measure just proved
gives, with $XG=(X_iG)_i$,
\[
 \|Z\|_p\le C_p\big(\sqrt{1+M}\,\|G\|_p+\|XG\|_p\big)
    +\frac{C_p\|\nabla\eta\|_p}{R\|\eta\|_p}\,\|G\|_p.
\]
Let $R\to\infty$ and use
$\sum_i |X_i F|^2\le B^2\|\widehat DF\|_{\HH}^2$
from \eqref{eq:abelian-hyp}.
\end{proof}
\label{sec:lp-bumps}

We now construct commuting directions for which both constants
in \eqref{eq:abelian-hyp} are uniform in $N$. Use normalized
Lebesgue measure on $\T$ for the spatial norms
$|\cdot|_q$. Fix a nonnegative even function
$\psi\in C_c^\infty((-\pi/8,\pi/8))$ of positive integral and put
\[
 \beta(\xi)=\frac{1}{2\pi}\int_\R\psi(y)e^{-\ii\xi y}\,\dd y .
\]
Then $\inf_{|\xi|\le2}\beta(\xi)>0$. For $N\ge1$ an integer, let
$\psi_N$ be the periodization of $N^{-1}\psi(Nx)$. Write
$x_j=\theta+2\pi j/N$ and $u_{N,j}=\psi_N(\cdot-x_j)$ for $0\le j<N$.
The fields commute since their supports are disjoint.

\begin{lemma}\label{lem:bump-frame}
For every $N\ge1$ and every offset $\theta\in\T$,
\[
 \left\|\sum_j c_j u_{N,j}\right\|_{\HH}\le C\|c\|_{\ell^2},
 \qquad
 \operatorname*{ess\,sup}_{h}
 \left\|\big(D_{u_{N,i}}\rho_{u_{N,j}}(h)\big)_{i,j}\right\|_{\ell^2\to\ell^2}
 \le C_\kappa.
\]
\end{lemma}
\begin{proof}
For real $c$ of unit norm put $v=\sum_jc_j u_{N,j}$. Disjointness gives
$|v^{(a)}|_2\le C_aN^{a-3/2}$ for $0\le a\le4$. Interpolation proves
the first bound. The matrix is symmetric by the score cocycle.
By \cite[Lemma 3.2]{U},
\[
 D_v\rho_v=H^\rho(v,v)+\rho_{\nabla_vv},
 \qquad |H^\rho(v,v)|\le C_\kappa .
\]
The identities extend to smooth fields by Fourier approximation.
Indeed the scores converge uniformly by the polynomial mode bounds,
the connection maps smooth fields continuously to smooth fields,
and the corrected Hessian converges in $L^\infty$ by its operator bound.
This also gives the derivative identity by testing on cylinders.

Write $\Lambda l_n=\omega_n l_n$ and
\[
 Q=-\Lambda\nabla_vv=v(\Lambda v)'+2v'\Lambda v .
\]
The identity follows by symmetrizing \eqref{eq:intro-conn}.
For a smooth dyadic partition of unity on the circle frequencies
write $\Delta_L$ for the block of size $L=1,2,4,\ldots$, including
zero in the first block. We claim
\begin{equation}\label{eq:bump-dyadic}
 \|\rho_{\nabla_vv}\|_\infty
  \le C_\kappa \sum_L L^{-1}|\Delta_L Q|_1,
 \qquad
 |\Delta_L Q|_1\le C\min\{N,L^3/N^2\}.
\end{equation}

For the first inequality, take a smooth cutoff equal to one on the
block and supported in a fixed enlargement. The trigonometric sum
of the scores $\rho_{l_n}$ with this cutoff has sup norm at most
$C_\kappa L^2$, uniformly in the normalized map. Indeed the stress
series in the proof of Lemma~\ref{lem:ordered-univalent} has this
bound at radius $e^{-1/L}$, and on either frequency half-line
the cutoff times $e^{|n|/L}$ has uniformly bounded convolution
kernel in $L^1$. Including the factor $1/\omega_n$ costs $O(L^{-3})$
on each such block. These kernel bounds follow by rescaling a smooth
compactly supported symbol and periodizing its inverse Fourier
transform, with the finitely many low modes handled separately.
Pair the resulting sum with $\Delta_L Q$ to obtain the claim.

For the second inequality, Cauchy--Schwarz and the spatial derivative
bounds give $|Q|_1\le C N$. For $L\le N$, the symmetric symbol of $Q$,
with $S=p+q$, is
\[
 \frac{\ii}{2}\big((p+2q)\omega_p+(2p+q)\omega_q\big).
\]
On $p\ge2,\ q\le-2$ the expression in parentheses equals
$(p-q)(S^3-S)$. The contribution of these pairs and their reversals
is thus bounded in $L^1$ by
$CL^3|v'|_2|v|_2$, by taking one input derivative on the corresponding
positive or negative frequency projection and up to three derivatives
on the output block. For every other contributing pair both inputs
have modulus at most $C L$, since they have the same sign or one is
a low mode. Split each input into the disjoint ranges $n\le-2$,
$|n|\le1$, $n\ge2$ and truncate to $|n|\le C L$.
The product formula for $Q$ and Cauchy--Schwarz bound these remaining
terms by $C L^4 |v|_2^2$. Hence
\[
 |\Delta_L Q|_1\le C(L^3N^{-2}+L^4N^{-3})\le C'L^3N^{-2}.
\]
This proves \eqref{eq:bump-dyadic}. Its sum is uniformly bounded
since $\sum_{L\le N}L^2/N^2+\sum_{L>N}N/L\le C$.
Write $A=(D_{u_{N,i}}\rho_{u_{N,j}})_{i,j}$. On the common event of
full probability obtained by taking a countable dense set of
real unit vectors,
\[
 \|A\|_{\rm op}=\sup_{|c|=1}|c^\top A c|
              =\sup_{|c|=1}|D_v\rho_v|\le C_\kappa,
 \qquad v=\sum_j c_j u_{N,j} .
\]
\end{proof}

Averaging over the offset $\theta$ reproduces an entire frequency
band. Fix $1<p<\infty$ and let $V$ be a finite Fourier field with
cylinder coefficients. We use the norm of Definition~\ref{new:coeff}.

\begin{proposition}\label{prop:bump-band}
If $V$ has support in $N\le |n|<2N$, then
\begin{equation}\label{eq:bump-band}
 \|I_{1,p}(V)\|_p\le C_{p,\kappa}\|V\|_{1,p;\HH}.
\end{equation}
For arbitrary $V$ and $s>3/2$,
\begin{equation}\label{eq:bump-lp}
 \|I_{1,p}(V)\|_p\le C_{p,\kappa,s}\|V\|_{1,p;H^s(\T)}.
\end{equation}
\end{proposition}
\begin{proof}
For $V=\sum_{N\le |n|<2N} V_n l_n$ put
\[
 c_j(\theta)=N\sum_{N\le |n|<2N}
        \frac{V_n e^{\ii n x_j}}{\beta(n/N)},\qquad
 V_\theta=\sum_{j=0}^{N-1}c_j(\theta)u_{N,j} .
\]
The Fourier coefficients of $\psi_N$ are $N^{-2}\beta(n/N)$.
Summation over $j$ at frequency $m$ gives
\[
 \widehat V_\theta(m)=
 \sum_{\substack{N\le|n|<2N\\ n\equiv m\pmod N}}
   V_n\,\frac{\beta(m/N)}{\beta(n/N)}\,e^{\ii(n-m)\theta}.
\]
Integration in $\theta$ leaves only $n=m$, so that
$\int_\T V_\theta\,\lambda(\dd\theta)=V$.
Each residue class modulo $N$ meets the band in at most four points.
Discrete Parseval and Cauchy--Schwarz give, pointwise and uniformly
in $\theta$,
\[
 \sum_j|c_j(\theta)|^2\le C N^3\sum_n|V_n|^2
       \le C'\|V\|_{\HH}^2,\qquad
 \sum_j\|\widehat D c_j(\theta)\|_{\HH}^2
       \le C\|\widehat D V\|_{\HH\otimes\HH}^2 .
\]
For the second bound apply the first one to the gradient coefficients
and sum in an orthonormal basis.
Proposition~\ref{prop:abelian} now gives the right side of
\eqref{eq:bump-band} as a uniform bound for
$\|\sum_j(c_j\rho_{u_{N,j}}-D_{u_{N,j}}c_j)\|_p$. Testing against a cylinder
and averaging in $\theta$ identifies the average of these divergences
with $I_{1,p}(V)$. This proves \eqref{eq:bump-band}.

For a dyadic block the right side of \eqref{eq:bump-band} is bounded
by $C_{p,\kappa}N^{3/2-s}\|V\|_{1,p;H^s(\T)}$. Sum over dyadic $N$,
add the zero mode using $T_0=-\partial_0$, and pass to the completion
by closedness.
\end{proof}

\passage{sub:4-5-2}

For dyadic $N=1,2,4,\ldots$ let $V_N$ be the restriction of a
finite cylinder field $V$ to $N\le |n|<2N$ and write $Z=\partial_0$.
First we record the consequence of \eqref{eq:bump-band} using
only one coefficient derivative. Let $H^{s,\alpha}$ have squared
weights $\wt n^{2s}(1+\log\wt n)^{2\alpha}$, and set $a=\max(p,2)$.
Minkowski's inequality for $p\le2$ and $\ell^2\subset\ell^p$
for $p\ge2$ give
\[
 \left(\sum_N (1+\log N)^{a\alpha}
                 \|V_N\|_{1,p;\HH}^{a}\right)^{1/a}
 \le C_\alpha\|V\|_{1,p;H^{3/2,\alpha}} .
\]
H\"older's inequality over the dyadic scales, with $T_0=-Z$
for the missing mode, yields
\begin{equation}\label{eq:log-general}
 \|I_{1,p}(V)\|_p\le C_{p,\kappa,\alpha}\|V\|_{1,p;H^{3/2,\alpha}},
 \qquad \alpha>1-1/a.
\end{equation}

To remove the logarithmic weight we need to sum the squares of
the outputs before taking the $L^p$ norm. When the rotation
frequency of a coefficient is small, the output frequency is
comparable to the spatial frequency of the field. For the other
coefficients we shall use one more derivative.
Choose a smooth even real function $\zeta$, equal to one near zero
and supported in $(-1/2,1/2)$. On each scalar coefficient let $S_N$
be the multiplier $\zeta(d/N)$ in right rotation weight $d$.
Its kernel $K_N$ is a periodized rescaled Schwartz function, so
\[
 \int_{-\pi}^{\pi}(1+N|\theta|)|K_N(\theta)|\,\lambda(\dd\theta)\le C .
\]
Right rotations act isometrically on the first derivative graph,
by rotating its derivative slot. Integration along each rotation
orbit then gives
\begin{equation}\label{eq:log-low-high}
 \|(1-S_N)V_N\|_{1,p;\HH}
 \le C N^{-1}\|ZV_N\|_{1,p;\HH}\le C' N^{-1}\|V\|_{2,p;\HH}.
\end{equation}
Indeed $\partial_n ZF=(\cD_2F)(l_n,l_0)
 +\ii c(n,0)\partial_n F$ with $c(n,0)=-n/\omega_n$.
The multipliers are limits of finite rotation sums in the graph
norm. By \eqref{eq:bump-band} the divergences of the remainders
in \eqref{eq:log-low-high} are summable in $L^p$.

Since $T_n$ shifts rotation weights by $-n$, the spectrum of
$Y_N^{\rm rot}=I_{1,p}(S_NV_N)$ lies in $N/2\le |d|\le5N/2$.
The circle Littlewood--Paley inequality \cite{Z}, applied on each
rotation orbit and integrated against $\nu$, gives
\begin{equation}\label{eq:log-square}
 \left\|\sum_N Y_N^{\rm rot}\right\|_p
 \le C_p\left\|\left(\sum_N |Y_N^{\rm rot}|^2\right)^{1/2}\right\|_p .
\end{equation}
Indeed, choose smooth real even dyadic multipliers $Q_N$,
equal to one on the indicated annuli and zero outside
$N/4<|d|<3N$. For $q=p/(p-1)$ and $\|g\|_q\le1$,
\[
 \left|\E_\nu\Big[g\sum_N Y_N^{\rm rot}\Big]\right|
 \le \left\|\Big(\sum_N |Q_Ng|^2\Big)^{1/2}\right\|_q
      \left\|\Big(\sum_N |Y_N^{\rm rot}|^2\Big)^{1/2}\right\|_p .
\]
The first factor is bounded by $C_q$ by the same circle inequality
and invariance of $\nu$. We next estimate the right
side of \eqref{eq:log-square} with a constant independent of
the number of bands.

\passage{sub:4-5-3}
\label{sec:lp-low}

When $1<p<2$, testing the divergence against its usual $L^p$
dual produces a derivative singular at zero. We regularize the
test using the sizes of the fields and their first derivatives.

We retain the bump fields $u_{N,i}$ of Lemma~\ref{lem:bump-frame}. The shifts of the
grids may be chosen separately for each $N$. Write
$X_{N,i}=D_{u_{N,i}}$ and $X_N=(X_{N,i})_i$. We use two uniform
bounds, with $w\in\HH$,
\begin{align}
 \sum_{N,i}|(w,u_{N,i})_{\HH}|^2
   &\le C\|w\|_{\HH}^2,\label{eq:low-bessel}\\
 \sup_N\sum_{i,j}|(w,\nabla_{u_{N,i}}u_{N,j})_{\HH}|^2
   &\le C\|w\|_{\HH}^2 .\label{eq:low-connection}
\end{align}
For \eqref{eq:low-bessel}, discrete Parseval in the grid index and
Cauchy--Schwarz within each residue class give
\[
 \sum_i|(w,u_{N,i})_{\HH}|^2
 \le C N^{-3}\sum_n \omega_n^2 |w_n|^2(1+|n|/N)^{-8}.
\]
Indeed $\beta$ is rapidly decreasing and the scaled frequencies in
one class have spacing one. Sum over dyadic $N$ to get
\eqref{eq:low-bessel}. For \eqref{eq:low-connection}, equip the
Fourier space $H_N^{\rm loc}$ with squared weights $N^3(1+|n|/N)^{10}$.
For $a=(a_i)_{i<N}$, writing $x_i=\theta+2\pi i/N$, we have
\[
 \left\|\sum_i a_i u_{N,i}\right\|_{H_N^{\rm loc}}^2
 =\frac1N\sum_{n\in\Z}(1+|n|/N)^{10}|\beta(n/N)|^2
                   \left|\sum_i a_i e^{-\ii n x_i}\right|^2
 \le C\sum_i|a_i|^2 .
\]
Here the sum of the weights times $|\beta|^2$ in each residue
class is bounded uniformly in $N$, and we used discrete Parseval.
The connection maps $H_N^{\rm loc}\otimes H_N^{\rm loc}$ boundedly into $\HH$ since
\[
 \sup_{N,b}\sum_{m+n=b}
 \frac{\omega_b |c(m,n)|^2}
 {N^6(1+|m|/N)^{10}(1+|n|/N)^{10}}<\infty.
\]
To see this, use $|c(m,n)|\le C\wt n$ and
$\omega_b\le CN^3(1+|m|/N)^3(1+|n|/N)^3$.
Taking the adjoint proves \eqref{eq:low-connection}.

Fix $1<p<2$ and consider a finite family of real cylinder fields
$V_N$ supported in distinct dyadic bands $N\le|n|<2N$.

\begin{lemma}\label{lem:low-vector}
Uniformly in the number and sizes of the bands,
\begin{equation}\label{eq:low-vector}
 \left\|\left(\sum_N |I_{1,p}(V_N)|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}
       \left\|\sum_N V_N\right\|_{2,p;\HH}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{The weights on each grid.} Fix all grid shifts.
Let $G_N$ be the vector of synthesis
coefficients $c_i(\theta)$ in the proof of
Proposition~\ref{prop:bump-band} for $V_N$. Write $\sigma_{N,i}$
for the corresponding scores and
\[
 \delta_N^{\rm loc} B=\sum_i(\sigma_{N,i}-X_{N,i})B_i,\qquad
 Y_N=\delta_N^{\rm loc} G_N .
\]
All array norms below are Euclidean. The proof of
Proposition~\ref{prop:abelian}, before using the synthesis bound
in its last step, gives
\begin{equation}\label{eq:low-orbit}
 \|\delta_N^{\rm loc} B\|_p\le C_{p,\kappa}
             \big(\|B\|_p+\|X_N B\|_p\big)
\end{equation}
also for arrays, contracting only the first index. This estimate
holds for every exponent in $(1,\infty)$. We now use it for $1<p<2$.
Let $\varepsilon_N>0$ and put
\[
 R_N^2=\varepsilon_N^2+\|V_N\|_{\HH}^2+
                           \|\widehat D V_N\|_{E_2}^2,\qquad
 R^2=\sum_N R_N^2,
\]
\[
 \alpha_N=R_N/R,\qquad L_N^2=R_N^2+\|\cD_2 V_N\|_{E_3}^2,\qquad
 L^2=\sum_N L_N^2 .
\]
By metricity, for a unit direction $w\in\HH$,
\[
 R_N D_w R_N
 =\langle V_N,D_w V_N\rangle+
   \langle\widehat D V_N,(\cD_2 V_N)(w,\cdot)\rangle .
\]
Here the second pairing contracts the derivative and coefficient
slots, and the identity follows by the cutoff argument below.
Cauchy--Schwarz and differentiation of $R$ and $\alpha_N$ give
\begin{equation}\label{eq:low-control}
 \|\widehat D R_N\|_{\HH}\le L_N,\qquad
 \|\widehat D R\|_{\HH}\le L,\qquad
 R\|\widehat D \alpha_N\|_{\HH}\le L_N+\alpha_N L .
\end{equation}
By the synthesis coefficient estimate and
\eqref{eq:low-connection},
\[
 |G_N|+|X_NG_N|\le C R_N,\qquad |X_N X_NG_N|\le C L_N .
\]
Indeed the second responses are the covariant Hessian on two bump
slots plus the gradient on the connection term. Synthesis is bounded
on each slot separately, and the coefficients of $G_N$ are obtained
by a constant bounded map from the band in $\HH$.

\emph{Derivatives of the local divergences.} Put
$\gamma=(2-p)/p\in(0,1)$. Commutativity yields
\[
 X_{N,j}Y_N
   =\sum_i(X_{N,j}\sigma_{N,i})G_{N,i}
      +\delta_N^{\rm loc}\big((X_{N,j}G_{N,i})_i\big).
\]
Apply \eqref{eq:low-orbit} to the array $\alpha_N^\gamma X_NG_N$
with the contraction in $i$. In moving $\alpha_N^\gamma$ through
$\delta_N^{\rm loc}$ and differentiating the array, the extra terms are
bounded by
\[
 C \alpha_N^{\gamma-1}|X_N\alpha_N|\,|X_NG_N|
     \le C \alpha_N^\gamma (L_N+\alpha_NL) .
\]
Here the factor $R_N=\alpha_NR$ compensates the negative power.
Lemma~\ref{lem:bump-frame} bounds the score matrix. Consequently
\begin{align}
 \sum_N \E_\nu\big[\alpha_N^{2-p}|X_NY_N|^p\big]
 &\le C_{p,\kappa}\E_\nu\sum_N \alpha_N^{2-p}(L_N+\alpha_N L)^p
 \le C'_{p,\kappa}\E_\nu L^p ,\label{eq:low-Y}
\end{align}
since H\"older's inequality with exponents $2/(2-p)$ and
$2/p$ gives
\[
 \sum_N\alpha_N^{2-p}L_N^p
 \le\left(\sum_N\alpha_N^2\right)^{(2-p)/2}
    \left(\sum_N L_N^2\right)^{p/2}=L^p .
\]

\emph{The regularized test.} For $Y=(Y_N)_N$ we have
\[
 |Y|^p\le R^p+
       2^{1-p/2}\sum_N Y_N^2(R^2+Y_N^2)^{(p-2)/2}.
\]
Indeed, on $|Y|>R$ each factor with negative exponent is at least
$(2|Y|^2)^{(p-2)/2}$. Use the test
$Y_N(R^2+Y_N^2)^{(p-2)/2}$ against $\delta_N^{\rm loc}G_N$.
Both partial derivatives of $(y,r)\mapsto y(r^2+y^2)^{(p-2)/2}$
are bounded by $C_p r^{p-2}$ for $r>0$. Thus
\begin{align*}
 \E_\nu |Y|^p
 &\le \E_\nu R^p+C_p\E_\nu\sum_N R^{p-2}|G_N|
                              (|X_NY_N|+|X_NR|)\\
 &\le C_{p,\kappa}\E_\nu\left[R^p+R^{p-1}L+
        R^{p-1}\left(\sum_N \alpha_N^{2-p}|X_NY_N|^p\right)^{1/p}\right]
 \le C'_{p,\kappa}\E_\nu L^p .
\end{align*}
For the terms with $X_NR$ use \eqref{eq:low-bessel} and
\eqref{eq:low-control}. For the others use $|G_N|\le C \alpha_N R$
and H\"older with $(1-\gamma)p/(p-1)=2$, then \eqref{eq:low-Y}.

\emph{Approximation of the weights and tests.} With the bands and
all $\varepsilon_N$ fixed, approximate $\widehat D V_N$ in the definition
of $R_N$ by the finite covector cutoffs of
Proposition~\ref{prop:cov-minimal}, componentwise in the coefficient
factor. Their covariant derivatives converge to $\cD_2 V_N$ in
every finite $L^q$. The cutoffs are contractions, and their
covariant derivatives are uniformly bounded for each fixed cylinder
by the commutator estimate in that proof. Differentiating their
squared norms cancels the skew connection term. The bounded chain
rule and the positive regularizations now give convergence of the
scalar functions and their gradients, proving \eqref{eq:low-control}
and allowing the indicated weights in \eqref{eq:low-orbit}.
For the last integration by parts the scores and their orbit
derivatives are bounded for fixed grids by Lemma~\ref{lem:bump-frame}
and smoothness of the fields. The orbit representatives in the proof
of Proposition~\ref{prop:abelian} give the ordinary chain rule on
each orbit. To verify the transposition directly, approximate the scores by
finite Fourier sums in the directions. Their derivatives along
the finitely many bump fields converge in $L^\infty$ by the
corrected Hessian identity. With the cutoffs above the arguments
of the test then belong to $\cA$. Approximate the regularized
function of these arguments in $C^1$ on their compact range by
polynomials and use Lemma~\ref{lem:test}, extending the directions
to the smooth bump fields by Fourier summation. Boundedness of the
arguments and convergence of the first derivatives in $L^p$ allow
passage to the limit.

\emph{Averaging over the shifts.} All the estimates are uniform
in the positive regularizations and the shifts. Let $\varepsilon_N$ decrease to zero and average over the grid shifts.
With $\Theta$ denoting the finite vector of shifts, the synthesis
formula gives $\E_\Theta Y_N=I_{1,p}(V_N)$ by transposition.
Jensen's inequality and disjointness of the spatial bands give
\[
 \E_\nu|\E_\Theta Y|^p
 \le C_{p,\kappa}\E_\nu
 \left(\sum_{j=0}^2
 \left|\cD_j\sum_N V_N\right|^2\right)^{p/2}.
\]
This proves \eqref{eq:low-vector}.
\end{proof}

It remains to sum the bands in the output. We use the rotation
of the coefficients to separate the frequencies.

\begin{proposition}\label{prop:lp-low}
For $1<p<2$,
\begin{equation}\label{eq:lp-low}
 \|I_{1,p}(V)\|_p\le C_{p,\kappa}\|V\|_{2,p;\HH},
       \qquad V\in W^{2,p}(\HH).
\end{equation}
\end{proposition}
\begin{proof}
Use the angular splitting in \eqref{eq:log-low-high}. The high
angular pieces are summable with bound $C\|V\|_{2,p;\HH}$.
For the other pieces apply \eqref{eq:log-square} and Lemma~\ref{lem:low-vector} to
$(S_NV_N)_N$. The simultaneous projections are bounded on the
coefficient Sobolev norm of order two. In fact every derivative
slot transforms unitarily under rotations by
\eqref{eq:intro-conn}, and for $j=0,1,2$,
\[
 \|(\cD_j S_NV_N)(h)\|
 \le \int_{-\pi}^{\pi}|K_N(\theta)|
           \|(\cD_j V_N)(h\circ R_\theta)\|
                             \frac{\dd\theta}{2\pi}.
\]
The right side is bounded by a constant times the circular maximal
function on the rotation orbit since $K_N$ is a periodized rescaled
Schwartz kernel. The Fefferman--Stein vector maximal inequality \cite{FSt} on
the circle, integrated in $h$ using rotation invariance, gives the
claim with $\ell^2$ in $N$. The projections are obtained by graph
approximation with finite rotation sums. Adding the zero mode and
passing to the completion proves \eqref{eq:lp-low}. 
\end{proof}

\subsection{The critical exponent for multiple integrals}\label{sec:4-6}
For $p>2$ we shall first smooth the coefficients by the heat
flow of the full gradient. At time $t$ the estimate for the
vector of divergences costs $t^{-1/2}$. Two coefficient
derivatives give a bound of order $t^{3/4}$ for the difference
between the original and the smoothed fields. Their product is
summable on a dyadic time scale.

\passage{sub:4-6-1}

Use the full gradient and define
\[
 \widehat A=\widehat D^*\widehat D,\quad \widehat P_t=e^{-t\widehat A},\qquad
 \mathcal R=\operatorname{Ric}+H^\rho,\quad
 L_1=\nabla^*\nabla+\mathcal R,\quad \widehat P_t^1=e^{-tL_1}.
\]
Here $\nabla$ is the minimal covector derivative of
Proposition~\ref{prop:cov-minimal} in $L^2$, and $\operatorname{Ric}$
is the Ricci contraction with the convention of \cite[Section 3.3]{U}.
Take $c_{\mathcal R}$ such that $\|\mathcal R\|_{L^\infty(\operatorname{op})}
\le c_{\mathcal R}$ by \cite[Lemmas 3.2--3.3]{U}. The scalar form is Markovian
by the chain rule and closure, and $\widehat P_t1=1$. The semigroups act
componentwise on any extra finite Hilbert factor. We use real
Hilbert spaces here and apply the estimates to pairs of real
fields for the complex case.

In the intertwining and domination formulas we take
$f\in\Dom\widehat D$ and $Y\in L^2(\HH)$, respectively.
We use pointwise Hilbert norms, including the norm of any
additional coefficient factor.

\begin{lemma}\label{lem:heat}
For $t>0$,
\begin{equation}\label{eq:heat-intertwine}
 \widehat D\widehat P_tf=\widehat P_t^1\widehat Df,\qquad
 |\widehat P_t^1Y|\le e^{c_{\mathcal R}t}\widehat P_t|Y|.
\end{equation}
For bounded $f$, $1<q<2$ and $0<t\le1$,
\begin{equation}\label{eq:reverse-heat}
 |\widehat D\widehat P_tf|\le
 C_{q,\kappa}t^{-1/2}(\widehat P_t|f|^q)^{1/q}.
\end{equation}
The constants are independent of the auxiliary Hilbert space.
\end{lemma}
\begin{proof}
\emph{Intertwining.} Write $dY$ for the array with entries $(\nabla_iY)_j-(\nabla_jY)_i$,
$i<j$, in a real orthonormal frame. The full Hodge identity
\cite[(3.19)]{U} extends by closure and polarization to the form
domain of $L_1$ and gives
\[
 \langle\nabla Y,\nabla Z\rangle_2+\langle\mathcal R Y,Z\rangle_2
 =\langle\widehat D^*Y,\widehat D^*Z\rangle_2+
                    \langle dY,dZ\rangle_2 .
\]
Indeed $\|dY\|_2\le\sqrt2\,\|\nabla Y\|_2$ and on the core
$\|\widehat D^*Y\|_2^2\le\|\nabla Y\|_2^2+c_{\mathcal R}\|Y\|_2^2$.
Thus both terms on the right pass to the limit along the same
approximants, using closedness of $\widehat D^*$. In particular
$L_1$ is nonnegative. Set $u=(\lambda+\widehat A)^{-1}f$,
$\lambda>0$, and $Y=\widehat D u$. By \cite[Lemma 3.6]{U} we have
$Y\in\Dom\nabla$ and
\[
 \|\nabla Y\|_2^2+\langle\mathcal R Y,Y\rangle_2
    =\|\widehat A u\|_2^2=\|\widehat D^*Y\|_2^2 .
\]
The Hodge identity then yields $\|dY\|_2^2=0$. Consequently
\[
 \lambda\langle Y,Z\rangle_2+
 \langle\nabla Y,\nabla Z\rangle_2+\langle\mathcal R Y,Z\rangle_2
 =\langle f,\widehat D^* Z\rangle_2=\langle\widehat Df,Z\rangle_2 .
\]
Hence $\widehat D(\lambda+\widehat A)^{-1}f=(\lambda+L_1)^{-1}\widehat Df$.
Iteration and the exponential formula give the first identity
of \eqref{eq:heat-intertwine} by closedness.

\emph{Domination.} Put $W=\widehat P_t^1Y$, $r_\epsilon=(|W|^2+\epsilon^2)^{1/2}$, $\epsilon>0$.
In norm identities we treat real and imaginary parts as separate
real coordinates. Metricity gives
\[
 \widehat D r_\epsilon=\langle W,\nabla W\rangle/r_\epsilon,
 \qquad |\widehat D r_\epsilon|\le|\nabla W| .
\]
For bounded nonnegative $g\in\Dom\widehat D$, the field
$gW/r_\epsilon$ belongs to $\Dom\nabla$. Apply the smooth map
$w\mapsto w/(|w|^2+\epsilon^2)^{1/2}$ to finite cylinder
approximants. Its derivative is bounded and its orthogonal
equivariance gives the covariant chain rule. Graph convergence
gives the assertion for $W/r_\epsilon$. Multiplication by $g$
then follows by bounded cylinder approximation and the product rule.
Testing the vector heat equation yields
\begin{align*}
 \langle\partial_t r_\epsilon,g\rangle_2+
   \langle\widehat D r_\epsilon,\widehat D g\rangle_2
 &=-\E_\nu\left[\frac{g}{r_\epsilon}
     \left(|\nabla W|^2-|\widehat D r_\epsilon|^2
                        +\langle\mathcal R W,W\rangle\right)\right]\\
 &\le c_{\mathcal R}\langle r_\epsilon,g\rangle_2 .
\end{align*}
Take $g=\widehat P_{T-t}g_0$ with $0<t<T$ and $g_0$ bounded and nonnegative.
Then $e^{-c_{\mathcal R}t}\langle r_\epsilon,\widehat P_{T-t}g_0\rangle_2$ is
nonincreasing. Integrate over compact subintervals and pass
to the endpoints by strong continuity. Letting $\epsilon\downarrow0$
proves domination.

\emph{The gradient estimate.} For $0<s<t$ set
$u_s=\widehat P_{t-s}f$ and
$r_s=(|u_s|^2+\epsilon^2)^{1/2}$. The scalar form chain rule gives
\begin{align*}
 \frac{\dd}{\dd s} \widehat P_s r_s^q
 &=\widehat P_s\left[q r_s^{q-2}|\widehat D u_s|^2
      +q(q-2)r_s^{q-4}|\langle u_s,\widehat D u_s\rangle|^2\right]\\
 &\ge q(q-1)\widehat P_s(r_s^{q-2}|\widehat D u_s|^2).
\end{align*}
This holds after testing against any bounded nonnegative function,
by differentiating the pairing with $\widehat P_s$ of that function and
using the form twice. The derivatives of the regularized function
are bounded on the range of $u_s$. By \eqref{eq:heat-intertwine},
Cauchy--Schwarz for $\widehat P_s$ and Jensen's inequality,
\begin{align*}
 e^{-2c_{\mathcal R}t}|\widehat D \widehat P_tf|^2
 &\le \widehat P_s(r_s^{q-2}|\widehat D u_s|^2)\,\widehat P_s r_s^{2-q},\\
 \widehat P_s r_s^{2-q}
 &\le (\widehat P_s r_s^q)^{(2-q)/q}
 \le \left(\widehat P_t(|f|^2+\epsilon^2)^{q/2}\right)^{(2-q)/q}.
\end{align*}
Put $H_\epsilon=\widehat P_t(|f|^2+\epsilon^2)^{q/2}$. Testing
the differential inequality with the nonnegative bounded multiplier
$H_\epsilon^{(2-q)/q}g$, for bounded $g\ge0$, and integrating in
$s$ bounds the right hand side by
\[
 \E_\nu\!\left[g H_\epsilon^{(2-q)/q}
       \big(H_\epsilon-(|\widehat P_tf|^2+\epsilon^2)^{q/2}\big)\right]
 \le \E_\nu[gH_\epsilon^{2/q}] .
\]
Here both endpoints follow by strong continuity. Since $g$ was
arbitrary, we obtain
\[
 q(q-1)t e^{-2c_{\mathcal R} t}|\widehat D \widehat P_tf|^2
 \le \left(\widehat P_t(|f|^2+\epsilon^2)^{q/2}\right)^{2/q}.
\]
Let $\epsilon\downarrow0$ to obtain \eqref{eq:reverse-heat}.
\end{proof}

\passage{sub:4-6-2}
\label{sec:lp-heat}

Again take a finite family of real cylinder fields $V_N$
supported on distinct dyadic bands $N\le |n|<2N$. We now allow
their coefficients to evolve simultaneously.

\begin{proposition}\label{prop:lp-mid}
For $2<p<\infty$,
\[
 \left\|\left(\sum_N|I_{1,p}(V_N)|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}\left\|\sum_N V_N\right\|_{2,p;\HH}.
\]
Consequently \eqref{eq:lp-low} holds also for $2<p<\infty$.
\end{proposition}
\begin{proof}
The heat operators of Lemma~\ref{lem:heat} act componentwise on
the finite coefficient factor. The derivative slots range over
the full frame. Write $|\cdot|$ for the pointwise Hilbert norm.

\emph{Admissible coefficients.} We first extend
\eqref{eq:bump-band} to bounded coefficients in the scalar $L^2$
form domain with bounded full gradients. Indeed, fix a bump grid and approximate the coefficients
in the $L^2$ form norm by cylinders. The locally bounded
change of measure in Proposition~\ref{prop:abelian} gives convergence
of the orbit functions and their first orbit derivatives in
$L^2(\dd\nu\,\dd x)$ on compact $x$-sets. Thus almost every orbit
function has the asserted weak derivatives, by distributional
testing and Fubini. The bounds on the coefficients and their gradients
give local $W^{1,p}$ regularity on these orbits.
After the cutoff in the transference argument, ordinary mollification
gives \eqref{eq:abelian-orbit} since the density is bounded above and
below on compact sets for each orbit. The remaining steps of
Propositions~\ref{prop:abelian} and~\ref{prop:bump-band} apply
unchanged. In particular the divergence is identified by testing
against cylinders, using the $L^2$ form approximation.

\emph{Divergences at a common positive time.} Let $F_N$ be bounded fields in finitely many disjoint dyadic bands
and $0<t\le1$. We claim that
\begin{equation}\label{eq:heat-bands}
 \left\|\left(\sum_N |I_{1,p}(\widehat P_t F_N)|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}t^{-1/2}
       \left\|\left(\sum_N |F_N|^2\right)^{1/2}\right\|_p .
\end{equation}
Put
\[
 W_N=\widehat P_t F_N,\quad r_N=\widehat P_t|F_N|+\varepsilon_N,\quad
 R^2=\sum_N r_N^2,
\]
\[
 \alpha_N=r_N/R,\qquad \gamma=1-2/p,\qquad S^2=\widehat P_t\sum_N|F_N|^2
\]
with $\varepsilon_N>0$. We have $|W_N|\le r_N$.
With $q=p/(p-1)$, \eqref{eq:reverse-heat} and interpolation
between moments of orders one and two give
\[
 |\widehat D W_N|+|\widehat D r_N|
 \le C_p t^{-1/2}(\widehat P_t|F_N|^q)^{1/q}
 \le C_p t^{-1/2} r_N^\gamma(\widehat P_t|F_N|^2)^{1/p}.
\]
The constants here and below may also depend on $\kappa$.
Using the middle bound and Jensen's inequality gives
$|\widehat D R|\le(\sum_N|\widehat D r_N|^2)^{1/2}
\le C_p t^{-1/2} S$.
All these functions and first derivatives are bounded for fixed
inputs and $t$. The positive regularizations allow the ordinary
form chain rule. In particular
\[
 |W_N|\,|\widehat D \alpha_N|/\alpha_N
 \le |\widehat D r_N|+\alpha_N |\widehat D R| .
\]

Since $\sum_N \alpha_N^2=1$, Jensen's inequality gives
\[
 \left(\sum_N|I_{1,p}(W_N)|^2\right)^{p/2}
 =\left(\sum_N\alpha_N^2
           \frac{|I_{1,p}(W_N)|^2}{\alpha_N^2}\right)^{p/2}
 \le\sum_N\alpha_N^{2-p}|I_{1,p}(W_N)|^p .
\]
Apply \eqref{eq:bump-band} to $\alpha_N^{-\gamma}W_N$, using
$I_{1,p}(gU)=gI_{1,p}(U)-\langle\widehat Dg,U\rangle$
on these finite fields. We obtain
\begin{align*}
 \E_\nu\left(\sum_N|I_{1,p}(W_N)|^2\right)^{p/2}
 &\le C_p\E_\nu\sum_N \alpha_N^{2-p}
 \big(|W_N|^p+|\widehat D W_N|^p+|\widehat D r_N|^p
                        +\alpha_N^p|\widehat D R|^p\big)\\
 &\le C'_p\E_\nu\big[R^p+t^{-p/2}R^{p-2}S^2+t^{-p/2}S^p\big].
\end{align*}
Indeed $\alpha_N^{2-p}r_N^{p\gamma}=R^{p-2}$, so that
\[
 \sum_N \alpha_N^{2-p}r_N^{p\gamma}\widehat P_t|F_N|^2
   =R^{p-2}S^2,\qquad
 \sum_N\alpha_N^{2-p}r_N^p=R^p.
\]
Since $R\le S+(\sum_N\varepsilon_N^2)^{1/2}$, letting all
$\varepsilon_N$ tend to zero and using the $L^{p/2}$ contraction
of $\widehat P_t$ proves \eqref{eq:heat-bands}.

\emph{Error of the heat approximation.} For a finite cylinder field $V$ we show that
\begin{equation}\label{eq:heat-diff}
 \|V-\widehat P_tV\|_p\le C_p t^{3/4}\|V\|_{2,p;\HH},
 \qquad 0<t\le1 .
\end{equation}
Write $Y=\widehat D V$, $Y_t=\widehat P_t^1Y$ and $Z_t=Y-Y_t$.
By Proposition~\ref{prop:cov-minimal}, $Y$ belongs to the
covariant form domain with $\nabla Y=\cD_2 V$.
The cylinder bounds and heat domination give uniform boundedness
of $Y_t,Z_t$ on this time interval. For $J(z)=|z|^{p-2}z$ we have
$\nabla J(Z_t)=J'(Z_t)\nabla Z_t$, with the differential acting on
the value slots. Indeed one may cut off $J$ radially outside a ball
containing the range, approximate this radial map in $C^1$ there by
smooth radial maps with uniformly bounded derivatives, and apply
the identity first to finite covectors. The connection terms obey
the identity by metricity. Approximation in the covariant form norm
and dominated convergence for the bounded differentials then give
the identity in the minimal domain. In this approximation the
finite covectors have cylinder coefficients, so the smooth radial
maps preserve the core.

For $t>0$ the $L^2$ evolution and the form of $L_1$ give
\begin{align*}
 \frac1p\frac{\dd}{\dd t}\|Z_t\|_p^p
 &=\E_\nu\langle\nabla Y-\nabla Z_t,\nabla J(Z_t)\rangle
     +\E_\nu\langle\mathcal RY_t,J(Z_t)\rangle\\
 &\le C_p\|Z_t\|_p^{p-2}\|\nabla Y\|_p^2
            +C\|Y_t\|_p\|Z_t\|_p^{p-1}.
\end{align*}
In fact the eigenvalues of $J'(z)$ lie between $|z|^{p-2}$
and $(p-1)|z|^{p-2}$, so the negative term absorbs the cross term
by Young's inequality. Differentiation of the norm is justified by
the uniform bounds and $L^2$ differentiability at positive times.
Since $\|Y_t\|_p+\|Z_t\|_p\le C\|Y\|_p$, we obtain
\[
 \|Z_t\|_p\le C_p\sqrt t\,\|V\|_{2,p;\HH}.
\]
Indeed for $\eta>0$,
\[
 \frac{\dd}{\dd t}(\|Z_t\|_p^p+\eta)^{2/p}
 \le C_{p,\kappa}\big(\|\nabla Y\|_p^2+\|Y_t\|_p\|Z_t\|_p\big)
 \le C'_{p,\kappa}\|V\|_{2,p;\HH}^2.
\]
Integrate from zero and let $\eta\downarrow0$. Continuity at zero in $L^p$
follows from boundedness and $L^2$ continuity.
Now $W_t=V-\widehat P_tV$ satisfies $\widehat D W_t=Z_t$ by
Lemma~\ref{lem:heat}. Testing its evolution with $J(W_t)$ gives
\[
 \frac1p\frac{\dd}{\dd t}\|W_t\|_p^p
 =\E_\nu\langle Y_t,\widehat D J(W_t)\rangle
 \le C_p\|W_t\|_p^{p-2}\|Y_t\|_p\|Z_t\|_p.
\]
Regularize the squared norm as before. Integration gives
\[
 \|W_t\|_p^2\le C_p\int_0^t\|Y_s\|_p\|Z_s\|_p\,\dd s
              \le C_{p,\kappa}t^{3/2}\|V\|_{2,p;\HH}^2,
\]
which proves \eqref{eq:heat-diff}.

\emph{Summation over time scales.} Take $V=\sum_N V_N$ as in Lemma~\ref{lem:low-vector}.
For $t_j=2^{-j}$ write
\[
 \widehat P_{t_m}V_N=\widehat P_1 V_N+
         \sum_{j=1}^m \widehat P_{t_j}(V_N-\widehat P_{t_j}V_N).
\]
The heat acts only on the coefficients, so orthogonality in the
spatial slot identifies the pointwise square sum of the input
differences with $|V-\widehat P_{t_j}V|^2$. By \eqref{eq:heat-bands}
and \eqref{eq:heat-diff} the vector of divergences of the $j$-th
summands has $L^p(\ell^2)$ norm at most
$C_p t_j^{1/4}\|V\|_{2,p;\HH}$. The series converges absolutely.
Since $\widehat P_{t_m}V_N\to V_N$ in $L^p$ for each $N$, closedness
identifies the limit and proves \eqref{eq:low-vector} for $p>2$.
Use the angular splitting, vector maximal bound and finite graph
approximation in the proof of Proposition~\ref{prop:lp-low}
to conclude \eqref{eq:lp-low} for $p>2$.
\end{proof}

\passage{sub:4-6-3}

We return to \eqref{eq:common}. The estimates with two
coefficient derivatives supply the first step of an induction on
the number of slots. In this induction the number of coefficient
derivatives stays fixed. Recall $s_{k,p}$ from
Definition~\ref{new:coeff} and fix $1<p<\infty$.

\begin{theorem}\label{thm:common}
For $k\ge2$,
\[
 s_{k,p}=k+\tfrac12,\qquad
 \eqref{eq:common}\quad\Longleftrightarrow\quad s\ge k+\tfrac12 .
\]
The same threshold holds for each integral separately, including
$I_k^{\rm pr}$ on horizontal tensors.
For deterministic inputs of every order $k\ge1$,
\eqref{eq:ordered-threshold} and \eqref{eq:cov-strong} hold with
$L^p$ in place of $L^2$.
\end{theorem}
\begin{proof}
Corollary~\ref{cor:lp-necessary} gives the necessary exponents
by testing on deterministic kernels. For these kernels it also
gives sufficiency for $p\le2$. For $p>2$ use
Proposition~\ref{thm:lp-deterministic}.

For the random bound fix $k\ge2$ and put $s(r)=r+1/2$ for
$1\le r\le k$. We claim that for every finite tensor $U$ of
length $r$ with cylinder coefficients,
\[
 \|\cJ_r(U)\|_p\le C_{p,k,\kappa}
           \|U\|_{k,p;B_{s(r)}^r},\qquad 1\le r\le k .
\]
At $r=1$ the equivalence of $H^{3/2}$ and $\HH$ gives
\[
 \|\cJ_1(U)\|_p=\|I_{1,p}(U)\|_p
 \le C_{p,\kappa}\|U\|_{2,p;\HH}
 \le C'_{p,\kappa}\|U\|_{k,p;B_{s(1)}^1}
\]
by Propositions~\ref{prop:lp-low} and \ref{prop:lp-mid} for
$p\ne2$, and Lemma~\ref{lem:end-first} for $p=2$.

For $r\ge2$ write $U=U'+U''$ according as $|n_1|\le|n_r|$ or
$|n_1|>|n_r|$. The two coordinate projections are contractions
on the coefficient graph. Interchange the first and last slots
of $U''$ by a sequence of adjacent transpositions. Denote the
resulting permutation by $\sigma$. Commuting at each step
gives, with signs absorbed in the maps $C_j$,
\[
 \cJ_r(U)=\cJ_r(U')+\cJ_r(\sigma U'')
             +\sum_{j=1}^{2r-3}\cJ_{r-1}(C_j U'').
\]
Indeed one moves the first slot to the end and then the original
last slot to the beginning. At each interchange
$[T_u,T_v]=-T_{[u,v]}$. Thus $C_j$ is a permutation followed
by one bracket contraction. By Lemma~\ref{lem:merger} and
$[u,v]=\nabla_u v-\nabla_v u$,
\[
 \|C_jU''\|_{k,p;B_{s(r-1)}^{r-1}}
     \le C_k\|U''\|_{k,p;B_{s(r)}^r}.
\]
Here $s(r-1)=s(r)-1$, and the contraction acts only on the
spatial slots. Both $U'$ and $\sigma U''$ satisfy the support
condition of Lemma~\ref{lem:end-restricted}. Its pointwise
bound, followed by the induction hypothesis on the remaining
terms, proves the claim.

Finally, \eqref{eq:covraw} and \eqref{eq:merge-norm} give
\[
 \|I_{k,p}(U)\|_p
 \le C_{p,k,\kappa}\sum_{r=1}^k
      \|M_{k,r}U\|_{k,p;B_{s(r)}^r}
 \le C'_{p,k,\kappa}\|U\|_{k,p;B_{s(k)}^k}.
\]
Finite tensors are dense in the coefficient graph. Closedness
of $I_{k,p}$ and of the ordered transpose on these spatial
weights gives the extension to the completion. Increasing $s$
only increases the norm on the right. For $I_k^{\rm pr}$ insert
$P_H$ at each merger in \eqref{eq:merge-norm}. Its norm is at
most one at all the spatial exponents used here. The negative
horizontal modes of Lemma~\ref{lem:high} give the lower bound.
\end{proof}

The argument at length one used two derivatives of the
coefficients. With one derivative, \eqref{eq:bump-lp} gives
the bound for every $s>3/2$, whereas $s<3/2$ is impossible
already for constant coefficients. Thus $s_{1,p}=3/2$ as an
infimum. To decide attainment for $p\ne2$ we first compare
differentiation with fractional powers of the generator.
\section{Sobolev spaces and Meyer inequalities}\label{ch:05}

Let $\widehat D$ be the full gradient and put
$\widehat A=\widehat D^*\widehat D$. The spectral theorem gives
\[
 \Dom\widehat A^{1/2}=\Dom\widehat D,\qquad
 \|\widehat A^{1/2}F\|_2=\|\widehat D F\|_2 .
\]
The corresponding comparison in $L^p(\nu)$, $1<p<\infty$,
involves two extensions of the derivative on cylinders. We may
close its graph or test by integration by parts. The Riesz transform estimate places the domain of the square
root between the two resulting domains. To prove equality we
shall solve heat equations with finitely many driving fields
and estimate their derivatives uniformly in the number of
fields.

At the next order there is a further distinction. To approximate
a differential in the covariant graph we can use cylinder fields.
Can we require these fields to be gradients of scalar cylinders?
We shall determine the domains obtained by successive
differentiation through order three and characterize the joint
cylinder closures inside these domains. At order four the
comparison leads to a commutator involving curvature and the
derivative of the score.

\subsection{Scalar and one-form potentials}\label{sec:5-1}
We begin with the estimate which plays the role of Meyer's first
inequality \cite[Section 1.5]{N}. The differential of the scalar
semigroup evolves by the semigroup on covectors. Both semigroups
enter the proof.

\passage{sub:5-1-1}
\label{mey:chapter}

Unless the horizontal gradient is specified we use the full
frame. Recall the scalar and covector operators of
Section~\ref{sub:4-6-1},
\[
 \widehat A=\widehat D^*\widehat D,\qquad
 \widehat P_t=e^{-t\widehat A},\qquad
 L_1=\nabla^*\nabla+\mathcal R,\qquad
 \mathcal R=\operatorname{Ric}+H^\rho .
\]
We use Lemma~\ref{lem:heat} with
$c_{\mathcal R}=\|\mathcal R\|_{L^\infty(\operatorname{op})}$.
The generator of the horizontal form
will continue to be denoted by $A=D^*D$.
Take $1<p<\infty$ and $q=p/(p-1)$.
Choose $b\ge1+c_{\mathcal R}$.
Put $B=b+\widehat A$, $B_1=b+L_1$. The subscript $p$ on
$\widehat A_p$ denotes the nonnegative generator convention
$\widehat P_t=\exp(-t\widehat A_p)$ on $L^p(\nu)$.
We write $B_p=b+\widehat A_p$.
For $s>0$ define
\begin{equation}\label{mey:pot}
 B_p^{-s/2}f=\frac1{\Gamma(s/2)}
       \int_0^\infty t^{s/2-1} e^{-bt}\widehat P_t f\,\dd t ,
\end{equation}
where $\Gamma$ is Euler's gamma function. Fubini's theorem and
the beta integral give $B_p^{-u}B_p^{-v}=B_p^{-(u+v)}$ for $u,v>0$.
For $s=2$ this formula gives the resolvent
$(b+\widehat A_p)^{-1}$. For an integer $m>s/2$, the resolvent power
$B_p^{-m}=B_p^{-s/2}B_p^{-(m-s/2)}$ is injective with dense range.
The factors commute, so $B_p^{-s/2}$ has the same properties.
We write $B_p^{s/2}$ for its inverse on that range.

Recall that $T_v=\rho_v-D_v$.

\begin{definition}\label{plus:weak}
For $F\in L^p(\nu)$ and $Y\in L^p(\nu;\HH)$ we write
$\widehat D_{\max,p}F=Y$ if
\begin{equation}\label{mey:weak}
 \E_\nu[G\langle Y,v\rangle]=\E_\nu[F T_vG]
          \qquad(G\in\cC,\ v\text{ a finite real Fourier field}).
\end{equation}
\end{definition}
The tests in \eqref{mey:weak} determine $Y$ uniquely by density.
Passing to the limit against each test proves closedness.
The closure of the gradient on $\cC$ is the minimal gradient
$\widehat D_p$ with domain $W^{1,p}$. In this section all
powers on scalar functions act componentwise on an extra Hilbert
factor when one is present.

The estimate we need for $\widehat D B^{-1/2}$ is immediate in
$L^2$. Indeed, for $F\in\Dom\widehat D$,
\[
 \|B^{1/2}F\|_2^2=b\|F\|_2^2+\|\widehat D F\|_2^2.
\]
For general $p$ we shall extend a function and a covector by
their respective Poisson semigroups and estimate a product of
the derivatives of the two extensions.

Write $Q_t=e^{-t\sqrt B}$ and $Q_t^1=e^{-t\sqrt{B_1}}$ on $L^2$.
Subordination, with probability density
$t e^{-t^2/(4s)}/(2\sqrt\pi s^{3/2})$ in $s>0$, and
Lemma~\ref{lem:heat} give
\begin{equation}\label{mey:sub}
 \widehat DQ_t f=Q_t^1\widehat D f,\qquad
 |Q_t^1 Y|\le e^{-t}\,\|Y\|_\infty
                  \quad (Y\in L^\infty).
\end{equation}
The first assertion holds for $f\in\Dom\widehat D$ by closedness.
Both Poisson families are contractions in all the $L^p$ spaces.

The following convexity estimate will control the product of
the gradients of the two extensions. We use the bilinear method of Carbonaro and Dragi\v{c}evi\'c \cite{CD}.
Let $r>2$, $s=r/(r-1)$, $a=2-s$ and $0<\eta<1$.
For two real Hilbert vectors $x,y$ put $u=|x|$, $v=|y|$ and
\begin{align*}
 \beta(x,y)&=u^r+v^s+\eta\,\Phi(u,v),\\
 \Phi(u,v)&=
 \begin{cases}
   u^2v^{a}, & u^r\le v^s,\\
   2u^r/r+(2/s-1)v^s, & u^r\ge v^s .
 \end{cases}
\end{align*}
The values and first partials agree at the interface. The function
is nondecreasing in both radii and $0\le\beta\le C_r(u^r+v^s)$.

Choose $\eta=\eta(r)$ sufficiently small and let $0<\epsilon<1$.
In the following estimate the same weight must work for all
the spatial derivatives at a point.

\begin{lemma}\label{mey:bell}
There are smooth functions $\beta_\epsilon$, nondecreasing in
both radii, such that
\[
 0\le\beta_\epsilon(x,y)\le C_r(u^r+v^s+\epsilon^s),
 \qquad \lim_{\epsilon\downarrow0}\beta_\epsilon(x,y)=\beta(x,y).
\]
At each point there is a $\tau>0$ independent of $h,k$ for which
\[
 \dd^2\beta_\epsilon[(h,k),(h,k)]
 \ge c_r(\tau |h|^2+\tau^{-1}|k|^2).
\]
For each $\epsilon$ the first two differentials are bounded on
bounded sets, independently of the dimensions.
\end{lemma}
\begin{proof}
In the first region $u\le v^{s-1}$. The second differential
of $\Phi$ in direction $(h,k)$ is bounded below by
\[
 2v^a|h|^2-4a|h||k|-a(1-a)v^{-a}|k|^2 .
\]
Use $4a|h||k|\le v^a|h|^2+4a^2 v^{-a}|k|^2$
and $\dd^2 v^s[k,k]\ge s(s-1)v^{-a}|k|^2$. Thus it suffices to
choose $\eta$ so that
$\eta(a(1-a)+4a^2)\le s(s-1)/2$. The two coefficients then
dominate $\eta v^a$ and $\tfrac12 s(s-1)v^{-a}$, respectively.
In the second region use $\tau=u^{r-2}$ and
$v^{-a}\ge u^{2-r}$. For $r=2$ the sum of the two squares
works directly.

To regularize, take the function of the two radii, extend it
evenly in each coordinate and convolve in $\R^2$ with a product
of smooth even nonnegative probability kernels supported in
$(-\epsilon,\epsilon)$. On positive arguments the distributional
Hessian has the preceding bounds, with no jump across the interface.
Local integrability at the axes follows from $a<1$ and the
bounds on the first region just used. Reflecting gives the
bounds on the whole plane. The function
$\tau_0=\max(u^{r-2},v^a)$ works on both regions. The convolved
two by two Hessian has the same lower bound with weights
$\tau_\epsilon$ and $(1/\tau_0)*\varphi_\epsilon$,
where $\tau_\epsilon=\tau_0*\varphi_\epsilon$ and
$\varphi_\epsilon$ is the product kernel.
Choose the one-dimensional kernels positive on their interiors
by rescaling fixed kernels. Then
$\tau_\epsilon\asymp_r (u+\epsilon)^{r-2}+(v+\epsilon)^a$
by integration on outer subintervals with the same signs as the
arguments. Jensen bounds the other weight below by
$1/\tau_\epsilon$. For tangential directions in the first factor
the radial coefficient is the mean of the first pure second
derivative on $[0,u]$. Restrict this mean to $[u/2,u]$.
For the second factor use the mean on $[v/2,v]$. Indeed, writing
$B_\epsilon$ for the convolved function on the plane, we obtain
\[
 \frac{\partial_uB_\epsilon(u,v)}{u}
 \ge\frac{c_r}{u}\int_{u/2}^u\tau_\epsilon(w,v)\,\dd w
 \ge c'_r\tau_\epsilon(u,v),\qquad
 \frac{\partial_vB_\epsilon(u,v)}{v}
 \ge\frac{c'_r}{\tau_\epsilon(u,v)} .
\]
The two quotients multiply the squared tangential components in
the Hilbert space Hessian. The radial components are estimated by
the two by two Hessian. At a zero radius use continuity.
Evenness gives smoothness at zero and convexity in each scalar
variable gives monotonicity. The growth bound follows by translation.
\end{proof}

Let $(v_j)$ be the full real orthonormal Fourier frame and put
$D_j=D_{v_j}$, $\nabla_j=\nabla_{v_j}$. For a bounded scalar $f$ and
a bounded covector $Y$ put $U=Q_t f$, $V=Q_t^1Y$ and write
\[
 |\overline D U|^2=|\partial_t U|^2+|\widehat D U|^2,\qquad
 |\overline\nabla V|^2=|\partial_t V|^2+|\nabla V|^2 .
\]

\begin{proposition}\label{mey:bil}
For $1<p<\infty$ and $q=p/(p-1)$,
\[
 \int_0^\infty t\,\E_\nu[|\overline D U|\,
            |\overline\nabla V|]\,\dd t\le C_p\|f\|_p\|Y\|_q .
\]
\end{proposition}
\begin{proof}
Take $r=\max(p,q)$ and place the argument with exponent $r$
first in $\beta_\epsilon$. At $p=q=2$ take $\beta_\epsilon(x,y)=|x|^2+|y|^2$. Denote this ordered function of
$U,V$ by $\Psi$. Put $J(t)=\E_\nu\Psi(U,V)$. On compact
subintervals of $(0,\infty)$ the equations
$U''=BU$, $V''=B_1V$ hold strongly in $L^2$.
The uniform bounds in \eqref{mey:sub} permit a smooth cutoff of
the radii outside the range. The first differential of this
cutoff has bounded derivative. For the spatial chain rule
approximate $U,V$ by respective scalar and finite field cores
in the two form norms. Equivariance under orthogonal transformations
of the covector variable gives, on the approximants,
\[
  \nabla_j\Psi_V=\Psi_{VU}D_j U+\Psi_{VV}\nabla_j V,\qquad
  D_j\Psi_U=\Psi_{UU}D_j U+\Psi_{UV}\nabla_j V
\]
in the full real frame. Approximating outer functions in $C^2$
on bounded sets if needed, boundedness of the Hessian and
dominated convergence against the limiting derivatives give the
identities on the form domains. The time derivatives follow
by the same chain rule in $L^2$, or by difference quotients.
Consequently
\begin{align*}
 J''(t)&=\E_\nu\sum_{j}
  \dd^2\Psi[(D_j U,\nabla_jV),(D_j U,\nabla_jV)]\\
 &\quad+\E_\nu\dd^2\Psi[(U',V'),(U',V')]
    +\E_\nu\{ b\Psi_U U+\langle\Psi_V,(b+\mathcal R)V\rangle\}\\
 &\ge c_p\E_\nu[|\overline D U|\,|\overline\nabla V|].
\end{align*}
Indeed $\Psi_V$ is a nonnegative multiple of $V$ and
$b+\mathcal R\ge I$. The scalar potential term has the same sign.
Summing the lower estimates of Lemma~\ref{mey:bell}, with the
reciprocal weight when $p<2$, gives
\[
 \tau|\overline D U|^2+\tau^{-1}|\overline\nabla V|^2
 \ge 2|\overline D U|\,|\overline\nabla V|.
\]
A bounded convex function on $(0,\infty)$ is nonincreasing. Hence
\[
 \int_\delta^T(t-\delta)J''(t)\,\dd t
 =(T-\delta)J'(T)-J(T)+J(\delta)\le J(\delta).
\]
Let $T\uparrow\infty$ and then $\delta\downarrow0$. By the
growth estimate of Lemma~\ref{mey:bell} the right side in the
limit is bounded by $C_p(\|f\|_p^p+\|Y\|_q^q+\epsilon^s)$ for
$p\ne2$, with the error omitted at $p=2$. Let $\epsilon\downarrow0$
and apply the result to $f/\|f\|_p$ and $Y/\|Y\|_q$ when both
norms are nonzero.
\end{proof}

\passage{sub:5-1-2}

We can now compare the two realizations of the gradient with
the square root of $B_p$.

\Needspace{7\baselineskip}
\begin{theorem}\label{mey:riesz}
For $1<p<\infty$,
\begin{align}
 \|\widehat D_{\max,p}B_p^{-1/2}f\|_p
     &\le C_p\|f\|_p \qquad(f\in L^p(\nu)),\label{mey:forw}\\
 W^{1,p}&\subset\Dom B_p^{1/2}\subset\Dom\widehat D_{\max,p},
                   \label{mey:inc}\\
 \|B_p^{1/2}F\|_p&\asymp_p
         \sqrt b\,\|F\|_p+\|\widehat D_pF\|_p
                         \qquad(F\in W^{1,p}).\label{mey:rev}
\end{align}
The constants are uniform in $b$ and in the Hilbert factor.
\end{theorem}
\begin{proof}
For $f\in\cC$ and bounded $Y$, \eqref{mey:sub} and the spectral
theorem give
\begin{equation}\label{mey:repro}
 \langle\widehat D B^{-1/2}f,Y\rangle_2
  =-4\int_0^\infty t\,
                \langle\widehat D Q_tf,\partial_t Q_t^1Y\rangle_2
                   \,\dd t .
\end{equation}
In fact $4\int_0^\infty t\sqrt x\,e^{-2t\sqrt x}\,\dd t=x^{-1/2}$
and $\widehat D B^{-1/2} f=B_1^{-1/2}\widehat D f$.
Proposition~\ref{mey:bil} gives \eqref{mey:forw} first on cylinders.
Approximation in $L^p$, \eqref{mey:pot} and \eqref{mey:weak}
give the weak derivative of the potential for every $f$.
This proves the second inclusion.

For the converse estimate take $F\in\cC$ and $g$ bounded.
The form identity gives
\[
 \langle B^{1/2}F,g\rangle_2
   =b\langle F,B^{-1/2}g\rangle_2+
            \langle\widehat D F,\widehat D B^{-1/2}g\rangle_2.
\]
By \eqref{mey:forw} at $q$ and $\|B_q^{-1/2}\|\le b^{-1/2}$,
\[
 |\langle B^{1/2}F,g\rangle_2|
 \le\big(\sqrt b\,\|F\|_p+C_q\|\widehat D F\|_p\big)\|g\|_q .
\]
Thus $B^{1/2}F\in L^p$ and consistency of \eqref{mey:pot}
identifies it with $B_p^{1/2}F$. Indeed the $L^p$ representative $h$ of $B^{1/2}F$ also belongs
to $L^2$, so $B_p^{-1/2}h=B^{-1/2}h=F$. Passing to the
minimal graph gives the first inclusion and the upper bound in
\eqref{mey:rev}. The reverse follows from
\eqref{mey:forw} and the potential norm. For Hilbert-valued
inputs apply the scalar inequalities to finite sums with
independent random signs and use the Khintchine inequalities,
then take limits.
\end{proof}

\passage{sub:5-1-3}

The potential formula \eqref{mey:pot} also defines spaces of
nonintegral order. We keep $b$ fixed and put $B_p^0=I$.

\begin{definition}\label{new:frac}
For $s\ge0$ set $H_{\widehat A}^{s,p}=\Dom B_p^{s/2}$ with norm
$\|B_p^{s/2}f\|_p$. For negative $s$ use the completion of $L^p$
in $\|B_p^{s/2}f\|_p$. \end{definition}
The index $s$ in $H_{\widehat A}^{s,p}$ measures regularity in
the welding variable. The space $H^s(\T)$ of a kernel slot
refers to the spatial variable.
Let $[\cdot,\cdot]_\theta$ denote complex interpolation.

We first derive a square function estimate for the shifted
semigroup.

The holomorphic multiplier theorem for symmetric contraction
semigroups \cite{mey:CD} gives the bounded holomorphic calculus
of $B_p$ on each sector of angle
$\varphi\in(\arcsin|1-2/p|,\pi/2)$. Indeed the smaller
sector in the multiplier theorem has positive angular distance
from the chosen boundary, so Cauchy estimates give the required
localized derivative bounds of any fixed order. In particular
\[
 \|B_p^{\ii y}\|_{p\to p}\le C_{p,\varphi} e^{\varphi |y|}.
\]
The integral formula \eqref{mey:pot} agrees with this calculus
by the scalar Laplace integral and consistency on $L^2\cap L^p$.

Fix $\gamma>0$ and put $\psi(z)=z^\gamma e^{-z}$.

\begin{lemma}\label{mey:sq}
For $g\in L^p(\nu)$,
\[
 \left\|\left(\int_0^\infty|\psi(tB)g|^2\,\frac{\dd t}{t}
                     \right)^{1/2}\right\|_p\asymp_{p,\gamma}\|g\|_p .
\]
\end{lemma}
\begin{proof}
For finitely supported signs with $|\varepsilon_j|\le1$,
$\sum_j\varepsilon_j\psi(2^ju z)$ is uniformly bounded on
the sector for $1\le u\le2$. This follows by summing the powers
below $2^j|z|=1$ and exponentials above. Taking independent symmetric signs and applying the multiplier
theorem and Khintchine's inequalities, we get, uniformly in $u$,
\[
 \left\|\left(\sum_j|\psi(2^juB)g|^2\right)^{1/2}\right\|_p
 \le C_{p,\gamma}\|g\|_p .
\]
The argument applies also to $z\psi'(z)$. The multiplier derivative
$u^{-1}(z\psi')(2^ju B)g$ is continuous in $L^p$ on $[1,2]$.
Integrating it from $1$ to $u$ gives absolutely continuous
versions for almost every welding, simultaneously for $j\in\Z$.
Consequently
\[
 \left(\sum_j\sup_{1\le u\le2}|\psi(2^juB)g|^2\right)^{1/2}
 \le\left(\sum_j|\psi(2^jB)g|^2\right)^{1/2}
   +\int_1^2\left(\sum_j|[(z\psi')(2^juB)]g|^2\right)^{1/2}
                         \frac{\dd u}{u}.
\]
Use the $L^p$ bounds and monotone convergence.
For the lower bound polarize the identity
$\int_0^\infty\psi(tx)^2\,\dd t/t=2^{-2\gamma}\Gamma(2\gamma)$
for $x>0$ on $L^2$, and apply the upper bound at $q$.
\end{proof}

Take $s_0<s_1$, $0<\theta<1$, $s=(1-\theta)s_0+\theta s_1$
and $1<p<\infty$. As usual, $q=p/(p-1)$.
\begin{theorem}\label{mey:fractional}
With respect to the integral pairing,
\begin{align}
 (H_{\widehat A}^{s,p})^*&=H_{\widehat A}^{-s,q},&
 [H_{\widehat A}^{s_0,p},H_{\widehat A}^{s_1,p}]_\theta
       &=H_{\widehat A}^{s,p} .\label{mey:scale}
\end{align}
For $0<s<1$, with $b$ fixed,
\begin{equation}\label{mey:square}
 \|F\|_{H_{\widehat A}^{s,p}}
 \asymp_{s,p,b}
 \|F\|_p+
 \left\|\left(\int_0^1
             |t^{1-s/2}B e^{-tB}F|^2\frac{\dd t}{t}\right)^{1/2}\right\|_p .
\end{equation}
Finiteness on the right characterizes the domain.
\end{theorem}
\begin{proof}
The powers $B^{a/2}$ act isometrically from level $s$ to level
$s-a$ by definition and density of their ranges.
Self-adjointness on $L^2$ and duality of \eqref{mey:pot}
give the first identity of \eqref{mey:scale} under the extended
integral pairing. For interpolation use
$s(z)=s_0+(s_1-s_0)z$. For $g\in L^p$ the strip function
\[
 e^{(z-\theta)^2} B^{-s(z)/2}g
\]
has boundary norms at most $C\|g\|_p$ by the imaginary power
bound. One can first multiply $g$ by $e^{-\epsilon B}$
and then take the limit in the boundary norms. Conversely, let $f$ be admissible for the interpolation couple,
with boundary norm at most one. For $h\in L^q$ use the bilinear
extension of the integral pairing in the analytic function
\[
 z\longmapsto e^{(z-\theta)^2}
     \langle f(z), B_q^{s(z)/2}e^{-\epsilon B}h\rangle .
\]
On the line $\Re z=j$, $j=0,1$, transfer $B^{s_j/2}$ to $f(z)$.
The imaginary powers and the Gaussian factor give the bound
$C\|h\|_q$, independently of $\epsilon$. The three-lines lemma
therefore gives
$\|B_p^{s/2}e^{-\epsilon B}f(\theta)\|_p\le C$.
Take a weakly convergent subsequence in $L^p$ and apply
$B^{-s/2}$ into $H_{\widehat A}^{s,p}$. Its image is
$f(\theta)$ by strong convergence of the heat semigroup on
$H_{\widehat A}^{s_0,p}$. This proves the interpolation formula
in the strip convention of \cite{mey:BL}.

Take $\gamma=1-s/2$ and $g=B_p^{s/2}F$ in Lemma~\ref{mey:sq}.
The integrand becomes $t^{1-s/2}B e^{-tB}F$.
The tail $t\ge1$ has square-function norm bounded by $C\|F\|_p$.
Indeed the multiplier bound gives
$\|B^j e^{-tB}\|_{p\to p}\le C_j t^{-j}e^{-bt/2}$ for $j=1,2$.
Bound the supremum on each $[n,n+1]$ by the endpoint and
the integral of the derivative, and sum.
For general $F$ with finite right side in \eqref{mey:square}
apply the estimate to $e^{-\epsilon B}F$.
Positivity and contraction give a uniform bound by moving
$e^{-\epsilon B}$ outside the pointwise time norm.
Weak compactness and closedness give $F\in H_{\widehat A}^{s,p}$.
\end{proof}

\begin{example}
Let $\widehat\mu_F$ be the spectral measure of $F\in L^2(\nu)$ for
$\widehat A$. For $0<s<1$, Tonelli's theorem gives
\begin{align*}
 \int_0^\infty \|F-e^{-tB}F\|_2^2\,\frac{\dd t}{t^{1+s}}
 &=\int_{[0,\infty)}\!\!\int_0^\infty
 (1-e^{-t(b+x)})^2\,\frac{\dd t}{t^{1+s}}\,\widehat\mu_F(\dd x)\\
 &=c_s\int_{[0,\infty)}(b+x)^s\,\widehat\mu_F(\dd x),\\
 c_s&=\int_0^\infty(1-e^{-u})^2\,\frac{\dd u}{u^{1+s}}.
\end{align*}
Since $0<c_s<\infty$, a single difference of the semigroup
already tests membership in $H_{\widehat A}^{s,2}$.
\end{example}

\subsection{Approximation of weak derivatives}\label{sec:5-2}
In \eqref{mey:inc} the middle space is defined by a scalar
potential, the outer ones by approximation and by duality.
To identify the three spaces we shall solve heat equations in
finitely many directions and estimate the gradients of their
solutions in the full frame.

\passage{sub:5-2-1}
\label{mey:domainchapter}

Fix $1<p<\infty$.
Let $D_{\max,p}$ be defined by \eqref{mey:weak} on horizontal
fields only, with values in $H$. Write $D_p$ for the corresponding
minimal gradient. For $k\ge1$ the weak covariant derivative of
an $E_k$-valued field uses the finite tests and the formal tensor
divergence in \eqref{eq:tensor-div}. The minimal tensor derivative
is the closure on finite cylinder tensors. Denote the minimal and weak realizations by $\nabla_p$ and
$\nabla_{\max,p}$, respectively. The input determines the rank.

The finite equations contain the scores of the driving fields.
We first put these scores in the minimal graph by comparing a
distance on inverse points with quasiconformal distortion. To
differentiate the finite equations uniformly in the cutoff we
shall decrease the weights of the high frequencies gradually.
The resulting estimate is used in the duality argument of
Section~\ref{sub:5-3-1}.

\passage{sub:5-2-2}

For a finite list $z=(z_i)_i$ of distinct labels in $\T$ put
$Q_z h=(q_{z_i}(h))_i$.
On the chamber of distinct points in their given cyclic order
use the metric whose squared dual norm at $x$ is
\[
  \left\|\sum_i \xi_i\widehat k_{x_i}\right\|_{\HH}^2,\qquad
  \langle v,\widehat k_x\rangle_{\HH}=v(x).
\]
The metric is continuous and positive definite by interpolation
with smooth functions. Its length distance $d_z$ is the infimum
of $\int_0^1\|v_t\|_{\HH}\,\dd t$ over controls
$\dot x_i=v_t(x_i)$ connecting the two configurations.
Indeed the least norm interpolant of the velocities at each
time is the linear combination of the evaluation vectors
obtained by inverting their Gram matrix. The sign of all the
velocities can be reversed in the definition of the norm.
Let $z^{(m)}$ consist of the first $m$ entries of a dense sequence
without repetitions and put
\[
 d(h,k)=\lim_m d_{z^{(m)}}(Q_{z^{(m)}}h,Q_{z^{(m)}}k).
\]
Forgetting points decreases the cost, so the limit exists in
$[0,\infty]$. The inverse maps are continuous and the labels
are dense. Hence $d(h,k)=0$ implies $h=k$.

Suppose $G$ is a bounded real random variable with a version
that is $L$-Lipschitz for $d$ on a set of full measure.
\begin{lemma}\label{mey:met}
For every $1<p<\infty$,
\[
 G\in W^{1,p},\qquad |\widehat D G|\le L\quad \nu\text{-a.s.}
\]
\end{lemma}
\begin{proof}
\emph{Functions of inverse angles.} We first approximate
$e^{\ii q_z}$ in the minimal graph.
Fix distinct labels $z,y$, and let $r\in(0,2\pi)$ be the positive
length from $q_z$ to $q_y$. For $a=1,l_1$ form the arc integrals
\[
 U_a=J_{a,{\bf1}_{[z,y)}}=\frac1{2\pi}\int_{q_z}^{q_z+r}a(x)\,\dd x.
\]
Here the arc runs in the positive direction. Approximate its indicator
by convolution on the target circle with positive smooth approximate
identities. The variations are bounded by two, and the Stieltjes
measures after composition with $h$ converge weakly to
$\delta_{q_z}-\delta_{q_y}$. In fact the functions converge in
$L^1(\lambda)$ for every $h$ and one can first test the measures
against smooth functions. Since $x\mapsto a(x)\widehat k_x$ is
norm continuous with compact range, the integrals against this
vector function converge in $\HH$, by approximation with finite
sums. The Stieltjes formula \eqref{fd:stieltjes} and dominated
convergence therefore put $U_a$ in every first graph, with
\[
 \widehat D U_a=
   \frac{a(q_z)\widehat k_{q_z}-a(q_y)\widehat k_{q_y}}{2\pi}.
\]
In particular $r=2\pi U_1$ and
$2\pi\ii U_{l_1}=e^{\ii q_z}(e^{\ii r}-1)$.

Set $s=\min(r,2\pi-r)$. For small $s$,
$|\widehat Dr|\le C s\sqrt{\log(e/s)}$ by Proposition~\ref{fd:kerneldiff}
and the smooth low modes. Take a smooth function $\chi$ equal
to one below $1$ and zero above $2$, with $0\le\chi\le1$.
Near the two endpoints put
$\chi_R(r)=\chi(\sqrt{\log(e/s)}/R)$ and extend by one away
from the endpoints for $R$ large. Then $|\widehat D\chi_R(r)|\le C/R$.
For fixed $R$ the function
\[
 \chi_R(r)\frac{2\pi\ii U_{l_1}}{e^{\ii r}-1}
                =\chi_R(r)e^{\ii q_z}
\]
is a smooth function of the arc integrals on their bounded range,
using the zero extension at both endpoints. The chain rule with
the two displayed derivatives gives its gradient
$e^{\ii q_z}\widehat D\chi_R(r)
 -\ii \chi_R(r)e^{\ii q_z}\widehat k_{q_z}$.
Let $R\to\infty$ in each first graph. Smooth periodic functions
of finitely many angles now belong to these graphs by extension
off the product of circles and the scalar chain rule, with
\[
 \widehat D \phi(Q_z)
     =-\sum_i\partial_i\phi(Q_z)\widehat k_{q_{z_i}}.
\]

\emph{Reduction to finitely many labels.} We may assume $L>0$
by taking a decreasing limit. Choose a compact
Lusin set $K$ of measure at least $1-\epsilon$ within the given
set where $|G|\le\|G\|_\infty$. Write $z=z^{(m)}$ and take
\[
 G_m(x)=\inf_{h\in K}\{G(h)+L d_z(x,Q_z h)\},
\]
clipped to $[-\|G\|_\infty,\|G\|_\infty]$. The functions $G_m(Q_z h)$
converge uniformly to $G$ on $K$. Indeed for $h\in K$, choose minimizers $k_m\in K$ and pass
to a subsequence with $k_m\to k$. For every fixed $j$,
\begin{align*}
 G(h)&\ge\lim_m G_m(Q_{z^{(m)}}h)\\
 &\ge G(k)+L d_{z^{(j)}}(Q_{z^{(j)}}h,Q_{z^{(j)}}k).
\end{align*}
Letting $j\to\infty$ gives the reverse bound by the Lipschitz
property. The approximating functions increase and are continuous
on $K$, so convergence is uniform.
The weak Euclidean differential of $G_m$ has dual metric norm
at most $L$ by local Lipschitz continuity and differentiation
along straight segments.

\emph{Smoothing near the boundary of the chamber.} Fix $m$.
At a gap $y$
between consecutive points the dual norm of $\dd y$ is at most
$C y\sqrt{\log(e/y)}$ for small $y$, by Proposition~\ref{fd:kerneldiff}
and the three smooth extra modes. A smooth cutoff of
$\sqrt{\log(e/y)}/R$ equal to one below $1$ and zero above $2$
has differential norm at most $C/R$. Multiply these cutoffs at
all small gaps, extending them by one away from zero. The resulting
compactly supported product with $G_m$ has differential norm
at most $L+C_m\|G\|_\infty/R$. In the one point case no cutoff
is necessary. On compact subsets convolution increases the bound
by a factor tending to one by uniform continuity and local
ellipticity of the metric. The smooth products approximate in
$L^p((Q_z)_*\nu)$ by sending the convolution radius to zero and
then $R$ to infinity. Now let $\epsilon\downarrow0$. Choosing
$m$, $R$ and the smoothing radius successively, we obtain smooth
angle functions $F_n$ with
\[
 \|F_n-G\|_p\longrightarrow0,\qquad
 |\widehat D F_n|\le L+1/n\quad\nu\text{-a.s.}
\]
The first step puts $F_n$ in the minimal graph. Take a weakly
convergent subsequence of their gradients. The graph and the
closed convex sets defined by $|Y|\le L+\delta$, $\delta>0$,
are weakly closed, which proves the lemma.
\end{proof}

To apply Lemma~\ref{mey:met} to the scores, we need a bound on the
change of the interior conformal map in terms of $d$. We first
extend a control for the inverse points to the disk.

Take removable weldings $h,k$ with $d(h,k)<\infty$. Write
$K(\Theta)$ for the maximal dilatation of a quasiconformal
mapping $\Theta$.

\begin{lemma}\label{mey:qc}
There is a quasiconformal self-map $\Theta$ of the disk, conformal
near zero, such that
\[
 \Theta(0)=0,\qquad \Theta|_{\T}=h^{-1}\circ k,\qquad
 \log K(\Theta)\le C d(h,k).
\]
\end{lemma}
\begin{proof}
For $z=z^{(m)}$, choose a control joining $Q_z h$ to $Q_z k$
with length at most $d(h,k)+1/m$. The spatial modulus
of a unit field is bounded by
$C y\sqrt{\log(e/y)}$ for small $y$. It has divergent reciprocal
integral at zero. Consequently the scalar controlled equations
have unique trajectories, by integrating the reciprocal modulus
in the difference inequality. Approximate each control in
$L^1([0,1];\HH)$ by piecewise constant smooth controls. If $v$ is the original
control and $\tilde v$ an approximation, put
$\eta=\int_0^1\|v_t-\tilde v_t\|_\infty\,\dd t$.
For two trajectories from the same point their distance $\ell(t)$
satisfies, until it reaches a fixed small level,
\[
 \ell(t)\le a(t)=\eta+C\int_0^t\|v_s\|_{\HH}
                 \ell(s)\sqrt{\log(e/\ell(s))}\,\dd s,
 \qquad
 \int_\eta^{a(t)}\frac{\dd y}{y\sqrt{\log(e/y)}}
 \le C\int_0^t\|v_s\|_{\HH}\,\dd s .
\]
Thus the endpoint error can be made
at most $1/m$, with an increase of length at most $1/m$.

In logarithmic coordinates $x+\ii s$ near the boundary, with
$s>0$ inside, take an even smooth compactly supported real
mollifier of integral one and denote spatial convolution at
scale $s$ by $v_s$. Extend $v$ as
\[
 \chi(s)\big(v_s(x)+\ii s\,\partial_xv_s(x)\big)
\]
with a smooth cutoff equal to one near zero and zero for $s\ge1$.
If $m_0$ is the Fourier transform of the mollifier, the relevant
multipliers in the antiholomorphic derivative are bounded by
\[
 |n m_0'(sn)|+s n^2\big(|m_0(sn)|+|m_0'(sn)|\big).
\]
Write $b_n(s)$ for this bound. Since $m_0'(0)=0$ and $m_0$
is rapidly decreasing with all its derivatives, we have
\[
 \sum_n\frac{b_n(s)^2}{\omega_n}
 \le C s^2 \sum_{1\le n\le1/s}n
       + C s^2\sum_{n>1/s} n(sn)^{-4}\le C ,
 \qquad 0<s<1 .
\]
Cauchy--Schwarz bounds the antiholomorphic derivative away from
the support of the derivative of the cutoff. The derivative of the cutoff costs at most
$C\|v\|_{\HH}$. Thus the traceless symmetric part of the velocity
derivative has norm at most $C\|v\|_{\HH}$. The difference of
the logarithmic stretching rates of any two unit directions is
bounded by twice this norm, which also holds in a conformal chart.
Integration gives $\log K\le C\int\|v_t\|_{\HH}\,\dd t$.

Reflect the disk maps across the circle. They are the identity
near zero and infinity. Compactness of normalized quasiconformal
maps and lower semicontinuity of the dilatation \cite{mey:LV}
give a limiting homeomorphism with the stated bound. Its boundary map sends $q_y(h)$ to $q_y(k)$ on a dense
sequence, and therefore equals $k^{-1}\circ h$. Restricting
its inverse to the disk gives $\Theta$.
\end{proof}

Let $F$ be a polynomial in finitely many coefficients
$a_n,\overline{a_n}$ of the normalized interior map.
Recall the uniform norm $\|\cdot\|_{\mathcal U}$ on the class
of normalized univalent functions in Section~\ref{sub:4-1-2}.

\begin{proposition}\label{mey:sc}
For $1<p<\infty$,
\[
 F\in W^{1,p},\qquad \|\widehat D F\|_{L^\infty(\nu;\HH)}<\infty .
\]
The same conclusions hold for each finite Fourier score and
all its iterated derivatives in finite Fourier directions.
\end{proposition}
\begin{proof}
Take removable $h,k$ at finite distance and choose $\Theta$
as in Lemma~\ref{mey:qc}. Write $f_h,g_h$ for the normalized pair
in \eqref{fd:normal}. Then $f_h\circ\Theta,g_h$ have boundary
correspondence $k$.
On $f_h(\mathbb D)$ prescribe the Beltrami coefficient of
$(f_h\circ\Theta)^{-1}$ and extend it by zero elsewhere.
Its norm is at most $\tanh(C d(h,k)/2)$. If $U$ straightens
this coefficient, the pair $U\circ f_h\circ\Theta,U\circ g_h$
is conformal and gives the normalized pair for $k$ after affine
normalization. Removability gives uniqueness.

Let $P$ be a holomorphic polynomial homogeneous of weighted
degree $m$. We shall need the estimate
\begin{equation}\label{mey:poly}
 |P(f_k)-P(f_h)|\le C(1+m)\|P\|_{\mathcal U}\,d(h,k).
\end{equation}
In the proof of Lemma~\ref{mey:qc} replace $\chi(s)$ by
$\chi((1+m)s)$. The bound for $\log K$ acquires the factor
$1+m$ and $\Theta$ is the identity on $|w|<R=e^{-1/(1+m)}$.
Thus the prescribed coefficient is zero on $f_h(R\mathbb D)$.
Conformal postcomposition and inversion preserve maximal
dilatation. Thus the norm of the prescribed coefficient is
$r=\|\mu_\Theta\|_\infty$. For $0<r<1/4$, let $U_z$ be
the sphere solution fixing $0,1,\infty$ for $z/r$ times the
prescribed coefficient. On $R\mathbb D$ the maps
$H_z=U_z\circ f_h/U_z'(0)$ are normalized univalent and their
Taylor coefficients vary holomorphically in $|z|<1$ by \cite{AB}.
Since $H_z(Rw)/R$ is normalized univalent on the disk,
$|P(H_z)|\le R^{-m}\|P\|_{\mathcal U}\le e\|P\|_{\mathcal U}$.
Now $f_k=H_r$ near zero. Cauchy's estimate gives
\eqref{mey:poly} since $r\le C(1+m)d(h,k)$. For $r=0$ the disk
map is the identity and for $r\ge1/4$ use the univalent bound.
Apply Lemma~\ref{mey:met} separately to the real and imaginary
parts of each homogeneous holomorphic component. Conjugation
preserves these bounds. Every mixed polynomial is a finite sum
of products $P\overline Q$. The graph product rule for bounded
functions gives the assertion for each such product.
The variation formulas of Lemma~\ref{lem:mark-action} and the
score polynomial formula give the last assertion.
\end{proof}

\passage{sub:5-2-3}

In the full real frame $(v_j)$ write $\rho_j=\rho_{v_j}$ and
$\Xi_j=\nabla_{v_j}$ on constant vectors. For a finite diagonal
multiplier $w\ge0$, constant on each pair of real modes,
put
\[
 A_w=\sum_j w_j T_{v_j}D_j,\qquad P_t^w=e^{-tA_w}.
\]
We realize $A_w$ by closing its form on $\cC$. In the real frame
$w_j$ is the weight at the frequency of $v_j$. A field $Y$ has
components $Y_j=\langle Y,v_j\rangle$. Write $D_I$ for a finite
word $D_{i_1}\cdots D_{i_a}$, including the empty word.
For $g\in\cC$ put $u_t=P_t^w g$. We first justify the
differentiations for fixed $w$. At this stage all bounds may
depend on $w$ and on the word.
\begin{lemma}\label{mey:finite}
For $1<p<\infty$ and every finite word $D_I$,
\[
 D_I u_t,\ \partial_t u_t\in W^{1,p},\qquad
 \partial_t u_t=-\sum_j w_j T_{v_j}D_j u_t\quad\text{in }W^{1,p}.
\]
These functions and their full gradients are bounded on bounded
time intervals.
\end{lemma}
\begin{proof}
We represent the finite heat flow by random changes of the
source coordinate. We need estimates for composition, for
differentiation of the likelihood and for the identification of
the resulting semigroup.

\emph{Composition by a smooth map.} For a smooth
orientation-preserving circle diffeomorphism $\theta$ put
\[
 \Phi_\theta h=h\circ\theta,\qquad
 J_\theta v=(v\circ\theta)/\theta'.
\]
Composition with $\Phi_\theta$ preserves cylinders by change of
variables. Along a smooth isotopy $\theta_t$ put
$v_t=\dot\theta_t/\theta_t'$ and $w_t^\circ=\dot\theta_t\circ\theta_t^{-1}$.
For a cylinder $G$,
\[
 \frac{\dd}{\dd t}(G\circ \Phi_{\theta_t})
   =(D_{v_t}G)\circ \Phi_{\theta_t}
   =D_{w_t^\circ}(G\circ \Phi_{\theta_t}).
\]
For a nonnegative cylinder $G$ and an isotopy from the identity,
integration by parts with the last expression gives
\[
 \left|\frac{\dd}{\dd t}\E_\nu[G\circ \Phi_{\theta_t}]\right|
 \le\|\rho_{w_t^\circ}\|_\infty\E_\nu[G\circ \Phi_{\theta_t}].
\]
The stress bound at radius $e^{-1/(1+|n|)}$ in the proof of
Lemma~\ref{lem:ordered-univalent} and the score formulas of
Lemma~\ref{lem:test} give $\|\rho_{l_n}\|_\infty\le C_\kappa\wt n^2$.
Thus for a smooth field $v=\sum_n\widehat v(n)l_n$,
\[
 \|\rho_v\|_\infty
 \le C_\kappa\sum_n(1+|n|)^2|\widehat v(n)|\le C'_\kappa\|v\|_{C^4}.
\]
Gronwall's inequality and measure determination give
\[
 \left\|\frac{\dd (\Phi_{\theta_1})_*\nu}{\dd\nu}\right\|_\infty
 \le\exp\left(C'_\kappa\int_0^1\|w_t^\circ\|_{C^4}\,\dd t\right).
\]
Apply the same argument to the inverse isotopy. If the maps and
their inverses have bounded $C^4$ norms, interpolate a lift with
the identity, choosing its displacement at zero in a fixed period.
The derivatives of these interpolants are bounded away from zero,
so the displayed bound is uniform. Composition thus acts on every
minimal first scalar graph, with
\[
 \widehat D(F\circ \Phi_\theta)
       =J_\theta^*(\widehat D F)\circ \Phi_\theta .
\]
The identity holds on cylinders and passes by closure.
The operator norm of $J_\theta$ on $\HH$ is bounded by a
polynomial of finitely many $C^m$ norms of $\theta,\theta^{-1}$,
by differentiation at integer orders one and two and interpolation.

\emph{Composition of the scores.} Smooth source changes preserve
the removable set. Indeed
extend the source change quasiconformally inside and straighten
as in the proof of Proposition~\ref{mey:sc}. The new curve is
$U(E)$ for the original removable curve $E$ and a quasiconformal
map $U$. If $T$ is a sphere homeomorphism conformal off $U(E)$,
the inverse of $T\circ U$ is quasiconformal off $T(U(E))$
with uniformly bounded dilatation. Straighten its coefficient
extended by zero using a sphere solution $V$. Then
$V\circ T\circ U$ is conformal off $E$, hence M\"obius.
So $T$ is quasiconformal. Removability implies that $E$ has
zero area, since otherwise a nonzero Beltrami coefficient
supported there would give a nontrivial deformation. Its
quasiconformal image has zero area as well \cite{mey:LV}.
Thus $T$ is conformal.

For $G$ a cylinder, a finite score or their products, a word of
length $a$ in the $D_j$ applied to $G\circ \Phi_\theta$ is obtained
by replacing every $v_j$ by $J_\theta v_j$ before composition.
For each fixed word there are $m,d$ and $C$ such that
\[
 \|D_I(G\circ\Phi_\theta)\|_\infty+
 \|\widehat D D_I(G\circ\Phi_\theta)\|_\infty
 \le C(1+\|\theta'\|_{C^m}+\|(\theta^{-1})'\|_{C^m})^d .
\] For cylinders use
\eqref{fd:cov} and the Stieltjes bound in \eqref{fd:stieltjes}.
For scores, a word in single Fourier modes is a sum of homogeneous
polynomials and conjugates of degrees at most the sum of the
absolute frequencies and the starting degree.
Equations~\eqref{eq:ordered-derivation} and \eqref{mey:poly}
bound the functions and their first gradients polynomially in
that sum for fixed length. Expand $J_\theta v_j$ in Fourier
series and sum absolutely. This proves the claim, also for
products by Leibniz' rule. Directional variation of these
functions on a smooth orbit follows from the smooth variation
of the normalized pair. Equivalently the Fourier formulas
extend to smooth velocities by the same estimates, using a
smooth extension to the disk in the variation formula of
\cite{C,AB}. In estimating the gradient the composition formula uses
$J_\theta^*$. The density bound was needed to justify the
formula by closure, but does not enter the displayed estimate.

\emph{The finite stochastic flow.} On an auxiliary probability
space with probability $\Prob_\beta$ and expectation $\E_\beta$
take independent standard real Brownian motions $\beta^j$, one for
each $w_j>0$, with their completed right-continuous natural
filtration. Use the product with the welding space, the initial
welding being independent of these motions. Let $\theta_t$ be the
inverse flow on the circle of
\[
 \dd x_t=-\sum_j \sqrt{2w_j}\, v_j(x_t)\circ\dd\beta_t^j .
\]
The smooth flow theorem \cite{mey:Kunita} gives finite moments of
all the smooth norms just used, uniformly on compact time intervals.
In this finite smooth case the bounds follow also by differentiating
the equation in the initial point. The first derivative solves
a scalar linear equation with bounded coefficients, as does its
reciprocal with the It\^o correction. Higher derivatives satisfy
linear equations with polynomial lower derivative terms. Induction,
the martingale maximal inequality and one additional derivative
for the spatial supremum yield the stated moment bounds.
Inverting the maps uses only these derivatives and powers of the
reciprocal first derivative.

Write $Y_t=h\circ\theta_t$. A change of measure will supply the
drift $-\sum_j w_j\rho_jD_j$. Set
\begin{align*}
 \zeta_j(t,h)&=-\sqrt{w_j/2}\,\rho_j(Y_t),\\
 Z_t(h)&=\exp\left(\sum_j\int_0^t\zeta_j(s,h)\,\dd\beta_s^j
                -\tfrac12\int_0^t|\zeta(s,h)|^2\,\dd s\right),\\
 S_tG(h)&=\E_\beta[Z_t(h)G(Y_t)] .
\end{align*}
Here we take the coefficient versions of the scores on the
removable set. The integrands are adapted and continuous there
by smooth variation along the flow. The inverse flow composes increments on the right. Differentiating
its composition with the forward flow gives
\[
 \dd\theta_t=\sum_j\sqrt{2w_j}\,\theta_t'v_j\circ\dd\beta_t^j .
\] The multiplicative rule
for $Z$ and independent increments give $S_{s+t}=S_s S_t$.
Put $c_w=\tfrac12\sum_jw_j\|\rho_j\|_\infty^2$. For $d\ge1$,
the exponential martingale with integrand $d\zeta$ gives
\[
 \E_\beta Z_t=1,\qquad
 \E_\beta Z_t^d\le \exp\{d(d-1)c_w t/2\}
                                    \quad \nu\text{-a.s.}
\]
\emph{Differentiation of the likelihood.} The moment estimates
hold also for left endpoint step approximations of $\zeta$.
For these approximations the product rule gives, with the same
symbols for the step processes,
\[
 \widehat D\log Z_t
 =\sum_j\int_0^t \widehat D\zeta_j(s)\,\dd\beta_s^j
    -\sum_j\int_0^t \zeta_j(s)\widehat D\zeta_j(s)\,\dd s .
\]
Each fixed word of directional derivatives obeys the analogous
formula with the Leibniz expansion in the second integral.
For a step process on a partition $\pi$, denote the exponential by
$Z_t^\pi$. At each order let $L$ stand for $D_I$ or
$\widehat D D_I$. The martingale inequality and
Cauchy--Schwarz give, for $a\ge2$ and $0\le t\le T$,
\begin{align*}
 \E_\beta |L\log Z_t^\pi|^a
 &\le C_{a,T}\int_0^t
  \E_\beta\!\left[
     \sum_j |L\zeta_j^\pi(s)|^a+
                |L(|\zeta^\pi(s)|^2)|^a\right]\dd s
 \le C_{a,T,I,w}
\end{align*}
uniformly in $\pi$ for almost every $h$. Here the last inequality
uses the composition estimates and the moments of the smooth
flow. The same bound for differences gives convergence as the
mesh tends to zero in the product $L^a$ spaces of noise and state.
Indeed composition on a fixed graph is continuous along a
smoothly varying diffeomorphism by cylinder approximation and
the locally uniform composition bounds. The Fourier expansions
converge locally uniformly in the smooth norms.
Apply closedness successively to each word in the first graph.
For the exponential use smooth truncations, H\"older's inequality
and the preceding uniform moment bound. Integration of graph-valued
functions commutes with the closed derivative. In particular, for each $D_I$ and $T<\infty$,
\[
 \sup_{0\le t\le T}
 \big(\|D_I S_tG\|_\infty+
               \|\widehat D D_I S_tG\|_\infty\big)<\infty .
\]
The same estimates and product space convergence give continuity
in every first graph of finite exponent.

\emph{Identification of the generator.} For cylinders and finite
coefficient polynomials, Stratonovich differentiation along
the inverse flow followed by conversion to It\^o form gives
\[
 \dd G(Y_t)=\sum_j\sqrt{2w_j}\,(D_j G)(Y_t)\,\dd\beta_t^j
               +\sum_jw_j(D_j^2G)(Y_t)\,\dd t .
\]
For the coefficient functions one can apply the rule locally
in smooth diffeomorphism coordinates, extending a small change
of coordinates by a smooth cutoff in a collar and using
\cite{AB} for the straightening map. In detail the extension
can be chosen as $(x,s)\mapsto(x+\chi(s)v(x),s)$ for a small
$C^2$ displacement $v$. Its inverse Beltrami coefficient on
a fixed interior image is twice continuously differentiable
as an $L^\infty$-valued function of $v$ in $C^4$, by differentiating
the inverse in the collar. The straightened Taylor coefficients
are analytic functions of the coefficient near zero and
normalization is smooth. Thus the finite-noise It\^o rule applies
in a Sobolev chart embedded in $C^4$, with two extra spatial
derivatives for the inverse flow equation. Stopping in such
charts and then using the preceding moment bounds gives the
displayed identity. Products give it for $A_wg$ as well.
In the product with $Z_t$ the quadratic covariation contributes
$-Z_t\sum_j w_j\rho_j(Y_t)(D_j G)(Y_t)\,\dd t$. Taking
expectations gives
\[
 S_tg-g=-\int_0^t S_s(A_wg)\,\dd s .
\]
This identity holds in each first graph by the preceding
bounds. In particular $\partial_t S_tg=-S_t(A_wg)$. To identify
the form generator we need also $\partial_t S_tg=-A_w S_tg$.
We prove the integral identity
\[
 S_s(S_tg)-S_tg=-\int_0^s S_a(A_w S_tg)\,\dd a
\]
using independent noises for the inner and outer expectations.

For fixed smooth $\theta$ the It\^o formula above applies to
$G\circ\Phi_\theta$ by conjugating the driving fields, and
therefore to products of such functions. To pass from finite
products to $S_tg$ we first localize the outer flow. Let $E_R$
be the event that the outer flow and its inverse have all
the finitely many required smooth norms bounded by $R$ up to
time $T$. On $E_R$ the composition densities are bounded by
$C_R$ as proved above. For bounded $J$, Cauchy--Schwarz in the
outer noise, the uniform second moment of $Z_s$ and integration
in $h$ yield
\[
 \sup_{0\le s\le T}\|S_s J\|_2
 \le C_{R,T}\|J\|_2+C_T\|J\|_\infty\Prob_\beta(E_R^c)^{1/2}.
\]
Indeed the part on $E_R$ is bounded in squared norm by
\[
 \sup_h\E_\beta Z_s(h)^2\,
       \E_\beta\big[{\bf1}_{E_R}\|J\circ\Phi_{\theta_s}\|_2^2\big]
 \le C_{R,T}\|J\|_2^2
\]
with the essential supremum in $h$. On $E_R^c$ use the uniform
bound for $J$. Write $G_m$ for the inner expectations after step
approximation of the integrands in $Z_t$. For fixed mesh the differentiated terms
are products of composed cylinders and scores with a smooth
outer function of finitely many values, conditional on the
inner noise. Cut off this outer function outside its range,
apply the rule to the independent outer flow and average.
Fubini is valid for fixed mesh by the finite Gaussian exponential
moments and the smooth flow estimates. Thus
\[
 S_sG_m-G_m=-\int_0^s S_a(A_wG_m)\,\dd a .
\]
For $H=G_m$ and $H=S_tg$, the first graph bounds put $H$ in
the closed $w$-form domain. For every $\phi\in\cC$ they give
\[
 \sum_j w_j\langle D_jH,D_j\phi\rangle_2
   =\left\langle\sum_j w_j(\rho_jD_jH-D_j^2H),\phi\right\rangle_2 .
\]
Indeed $D_jH\in W^{1,2}$, so the first order formula applies
by approximation. The right side identifies $A_wH$ by form
density. The preceding graph approximation now gives $G_m\to S_tg$
and $A_wG_m\to A_wS_tg$ in $L^2$. To see that the essential
bounds are uniform in $m$, take $|I|\le2$. Each term of
$D_I G_m$ is an inner expectation of $Z_t^{\pi_m}$ times at
most three factors, derivatives of $\log Z_t^{\pi_m}$ and of
the composed cylinder, including the cylinder itself. Apply
H\"older's inequality with exponent four and the moment bounds
above. The resulting bound is uniform in $m$ for almost every
initial welding. Apply the localization bound first at fixed $R$, then
let $R\to\infty$. This proves the integral identity. The same localization and
bounded cylinder approximation give $S_sJ\to J$ in $L^2$ for
bounded $J$ as $s\downarrow0$. Thus
\[
 \partial_t S_tg=\lim_{s\downarrow0}\frac{S_s(S_tg)-S_tg}{s}
   =-A_w S_tg\quad\text{in }L^2 .
\]
Uniqueness of the $L^2$ heat equation gives $S_tg=P_t^wg$.
Since $\partial_t S_tg=-S_t(A_wg)$ and the right side belongs
to each first graph, the equality with $-A_w S_tg$ also holds
in each such graph.
\end{proof}

We now seek a bound independent of $w$. A sharp cutoff alone
does not control the change in a weight when the connection shifts
a frequency across the cutoff. We use a logarithmic transition,
then a power tail, and only then truncate.

Fix $5/2<\alpha<3$. For integers $M\ge4$, $N>8M^2$ put
$w_n=a(\wt n){\bf1}_{\{|n|\le N\}}$, with
\begin{equation}\label{mey:taper}
 a(x)=
 \begin{cases}
 1,&x\le M,\\
 \big(1-(\log(x/M))/\log M\big)^2,
                   & M<x< M^2\exp(-1),\\
 (\log M)^{-2}\big(M^2\exp(-1)/x\big)^\alpha,
                   &x\ge M^2\exp(-1).
 \end{cases}
\end{equation}
In this subsection write $b_k=a(\wt k)$ for the taper values.
We shall take $N=N(M)$ sufficiently large before increasing $M$.
For real fields $F$ set
$|\nabla_wF|^2=\sum_j w_j|\nabla_j F|^2$.
For the coefficient estimates use the complex unit frame and
the nonnegative numbers
\[
 g(i,k)=\gamma(-i,k)
       =|c(i,k)|\sqrt{\frac{\omega_{i+k}}{\omega_i\omega_k}}.
\]
By \eqref{eq:end-gamma} and its proof, with $I=\wt i$, $K=\wt k$,
\begin{equation}\label{mey:g}
 g(i,k)\le C K I^{-3/2},\qquad
 g(i,k)\le C K^{3/2} I^{-2}\quad(I>3K),\qquad
 g(i,k)=g(-i,i+k).
\end{equation}
The last relation follows from metricity. In the real frame put
\[
 W_{jk}=\sum_i\langle\Xi_i v_k,v_j\rangle v_i .
\]
This series converges in $\HH$ by \eqref{mey:g}. In the last
two sums of the following lemma $j$ ranges over frequencies
above $N$, with both real modes of each frequency taken together.

\begin{lemma}\label{mey:cut}
For each $M$ one can choose $N$ arbitrarily large so that, with
constants independent of $M$,
\begin{align}
 \sup_k\sum_{i:\,|i+k|\le N}
 \frac{|w_k-w_{i+k}|^2}{w_{i+k}}g(i,k)^2&\le C ,
       \label{mey:in}\\
 \sup_i\sum_{k:\,|i+k|>N} w_k g(i,k)^2&\le C .\label{mey:edge}
\end{align}
The following operators on $\HH$ are uniformly bounded,
\begin{align}
 F&\mapsto \sum_{j,k} w_k F_k
                    (\rho_j W_{jk}-\Xi_j W_{jk}),
                 \label{mey:zero}\\
 F&\mapsto \sum_{j,k} w_k \langle F,\Xi_j v_k\rangle W_{jk} .
                 \label{mey:zerob}
\end{align}
The score bound is uniform almost surely.
\end{lemma}
\begin{proof}
\emph{Positive output weights.} First remove the cutoff in
\eqref{mey:in}, keeping the taper.
The logarithmic derivative of $a(x)$ with respect to $\log x$
has modulus at most $\alpha$ on each smooth piece. Thus
$a(x)/a(y)\le\max(x/y,y/x)^\alpha$, including across the
junctions. On $[K/2,2K]$ the weights are comparable to $b_k$.
The function of the radius $x=\wt n$ in \eqref{mey:taper}
satisfies
\[
 \left|x\,\frac{\dd}{\dd x}\sqrt{a(x)}\right|
       \le C(\log(2+x))^{-1/2}
\]
away from the junctions. For $I\le K/2$ this gives
\[
 \frac{|b_k-b_{i+k}|^2}{b_{i+k}}g(i,k)^2
 \le C|\sqrt{b_k}-\sqrt{b_{i+k}}|^2 K^2 I^{-3}
 \le\frac{C}{I\log(2+K)} .
\]
The sum over this range is bounded uniformly in $K$.
For $K/2<I\le3K$ use monotonicity, comparability up to factor
four in the radius and $|b_k-b_{i+k}|^2/b_{i+k}\le C$.
Here $g^2\le C/K$. For $I>3K$ the logarithmic slope of the weight has modulus
at most $\max(2,\alpha)=\alpha$, so the quotient is at most
$C(I/K)^\alpha$. The tail is bounded
by $C\sum_{I>3K}(I/K)^\alpha K^3 I^{-4}\le C_\alpha$.

\emph{Terms crossing the cutoff.} In \eqref{mey:in} only
$|k|>N$, $|i+k|\le N$ remains to be checked.
For $I\le K/2$ bound the sum by $C b_k K^2$, tending uniformly
to zero with $N$ for fixed $M$. For larger $I$ use
$w_{i+k}\le1$ and \eqref{mey:g}. In \eqref{mey:edge}, if
$I\ge N/2$, the sum is at most $C N^{-3}\sum_{K\le N+1}b_k K^2\le C$.
Otherwise only $O(I)$ indices at the edge contribute, giving
$C N^2b_N/I^2$. Increase $N$ to keep $N^2b_N\le1$.

\emph{The terms without derivatives.} For the score part of
\eqref{mey:zero} use the complex matrix
with entries in absolute value bounded by
\[
 C_\kappa w_k \wt{i+k}^{1/2}g(i,k){\bf1}_{\{|i+k|>N\}} .
\]
We used $\|\rho_{v_j}\|_\infty\le C_\kappa\wt j^{1/2}$
from the stress bound on a circle of radius $e^{-1/\wt j}$.
For each $k$ the sum over $i$ is at most $C w_k K^{3/2}$
by \eqref{mey:g}, summing separately above $3K$.
These bounds are summable over $k$ for fixed $M$ because
$\alpha>5/2$. Dominated convergence makes the sum over both
indices arbitrarily small.

For the remaining terms pair both real modes of each frequency
before summation. In complex coordinates the first operator
with $\Xi_j$ is diagonal in $k$, with entries bounded by
\[
 w_k\sum_{|j|>N}g(j-k,k)\,g(-j,j-k).
\]
Indeed the first connection takes mode $k$ in direction $j-k$
to $j$ and the returning connection has direction $-j$.
Equivalently use the two conjugate indices for the real
contraction of the $j$ slots. To bound the sum, first take $|j|>4K$. Then both factors are at most $CK^{3/2}/\wt j^2$
by \eqref{mey:g} and metricity. For $N<|j|\le4K$ set
$I=\wt{j-k}$. If $I<\wt j/3$ the product is bounded by
$C K I^{-3/2} I^{3/2}/\wt j^2\le C/K$.
Otherwise both factors are $O(K^{-1/2})$.
For \eqref{mey:zerob} the diagonal at $i$ is bounded by
\[
 \sum_{k:\,|i+k|>N}w_k g(i,k)\,g(-i-k,k)
 \le C\sum_k \frac{w_k K^2}{I^{3/2}\wt{i+k}^{3/2}} .
\]
For fixed $M$, $b_k K^2$ is bounded. The displayed tail
is at most $C_M\sum_{|j|>N}\wt j^{-3/2}\to0$.
Together these estimates prove all the bounds.
\end{proof}

In \eqref{mey:in} the output frequency still has a positive
weight. At a frequency beyond the cutoff we shall transpose the
derivative instead. This is the reason for the three remaining
estimates.

Choose $w=w(M)$ as in Lemma~\ref{mey:cut}, with $N(M)$ increasing.
Fix $2\le r<\infty$ and a real $g\in\cC$. In the convergence
statements $M\to\infty$.
\begin{proposition}\label{mey:approx}
For $t\ge0$,
\begin{align}
 \|\widehat D P_t^w g\|_r&\le e^{C_{r,\kappa}t}\|\widehat Dg\|_r ,
                  \label{mey:unif}\\
 P_t^w g&\to\widehat P_t g\quad\text{in }L^r,\qquad
 \widehat D P_t^w g\rightharpoonup
       \widehat D_r\widehat P_t g\quad\text{in }L^r(\HH).
                    \label{mey:lim}
\end{align}
\end{proposition}
\begin{proof}
\emph{The Hessian in one fixed direction.} Put $u=P_t^w g$,
$F=\widehat D u$, $U=wF$ and $Y=|F|^{r-2}F$.
By Lemma~\ref{mey:finite}, $U$ is a finite field in the minimal
covariant domain. For every fixed $j$, the array
\[
 H_{ji}=(\nabla_j F)_i=(\nabla_i F)_j
       = D_i F_j-\langle F,\Xi_i v_j\rangle
\]
is square summable in $i$, with bounded norm, by Lemma~\ref{mey:finite}
and \eqref{mey:g}. Indeed, approximate $u$ in $W^{1,2}$ by
cylinders $u_n$. For $G\in\cC$,
\begin{align*}
 \langle D_i F_j-D_j F_i,G\rangle_2
 &=\lim_n\big(\langle D_j u_n,T_{v_i}G\rangle_2-
                    \langle D_i u_n,T_{v_j}G\rangle_2\big)\\
 &=\E_\nu[G\langle F,[v_i,v_j]\rangle].
\end{align*}
Since $\Xi_i v_j-\Xi_j v_i=[v_i,v_j]$, this proves symmetry.
For fixed $j$, metricity gives
$\nabla_jY=J'(F)\nabla_j F$, $J(x)=|x|^{r-2}x$.
Indeed apply the formula to the cutoffs $Q_R F$ of
Proposition~\ref{prop:cov-minimal} and use the commutator bound
there for the fixed $j$. The chain rule then passes in the
directional graph, since $F$ is bounded.

\emph{The differentiated equation.} For a finite covector $Z$
in the minimal covariant domain the
polarized identity in the proof of Lemma~\ref{lem:heat} reads
\begin{align}
 \langle\widehat D A_w u,Z\rangle_2
  &=\langle\mathcal R U,Z\rangle_2+
      \sum_{i,j}\E_\nu[(\nabla_i U)_j(\nabla_j Z)_i],
                         \label{mey:cross}\\
 (\nabla_i U)_j&= w_j H_{ji}+([\Xi_i,w]F)_j .
                         \label{mey:decomp}
\end{align}
In complex coordinates each $(i,j)$ has a single input
frequency $k=j-i$. Thus \eqref{mey:in} gives
\[
 \sum_{i,j:\,w_j>0}\frac{|([\Xi_i,w]F)_j|^2}{w_j}
 \le C|F|^2 .
\]
Pairing these entries with $(\nabla_j Z)_i$ costs at most
$C|F||\nabla_w Z|$ by Cauchy--Schwarz.

For the remaining $j$ transpose the last derivative in
\eqref{mey:cross}. Before transposition the sum over these
indices equals
\[
 \sum_{j:\,w_j=0}\sum_k w_k
       \E_\nu[F_k\langle W_{jk},\nabla_j Z\rangle].
\]
Use $\nabla_j^*=\rho_j-\nabla_j$ and
$D_jF_k=H_{kj}+\langle F,\Xi_j v_k\rangle$.
The terms without $H$ are bounded by $C_\kappa\E_\nu[|F||Z|]$
by \eqref{mey:zero}--\eqref{mey:zerob}. The remaining pointwise
pairing is bounded by
\[
 |\nabla_w F|
 \left(\sum_{j:\,w_j=0}\sum_k w_k
             |\langle W_{jk},Z\rangle|^2\right)^{1/2}
 \le C|\nabla_w F|\,|Z|
\]
by \eqref{mey:edge} in the complex frame.
The transposition is first made over complete finite mode pairs.
The bounds and the convergent sums in Lemma~\ref{mey:cut}
justify the limit.

\emph{The energy estimate.} Use $Z=J(Q_R F)$, a finite field in the full form domain by
Lemma~\ref{mey:finite} and the scalar chain rule. Then
$Z\to Y$ and $\nabla_j Z\to\nabla_jY$ in $L^2$ for each
of the finitely many $j$ with $w_j>0$.
Sending $R$ to infinity and using
$\langle J'(F)h,h\rangle\ge |F|^{r-2}|h|^2$ gives
\begin{align*}
 -\frac1r\frac{\dd}{\dd t}\|F\|_r^r
 &=\langle\widehat D A_w u,Y\rangle_2\\
 &\ge\E_\nu[|F|^{r-2}|\nabla_w F|^2]
       -C_{r,\kappa}\E_\nu[|F|^{r-1}|\nabla_w F|+|F|^r]\\
 &\ge-C'_{r,\kappa}\|F\|_r^r .
\end{align*}
Integration gives \eqref{mey:unif}.

\emph{Identification of the limit.} For each mode $w_n$ increases to one as $M\to\infty$. Indeed in the middle
interval $1-\log(x/M)/\log M=2-\log x/\log M$ increases with $M$.
In the last interval $M^{2\alpha}(\log M)^{-2}$ increases and the
two expressions agree at the junction. Denote the closed form of
$A_w$ by $\mathcal E_w$ and its increasing limit by
$\mathcal E_\infty$, with domain given by
$\sup_M\mathcal E_{w(M)}(f,f)<\infty$, taking value $+\infty$
outside each form domain. Monotonicity follows by closing the
form inequalities on $\cC$. Cylinder approximation in $W^{1,2}$
and monotone convergence give
\[
 W^{1,2}\subset\Dom\mathcal E_\infty,\qquad
 \mathcal E_\infty(f,h)=\langle\widehat D f,\widehat D h\rangle_2
                      \quad(f,h\in W^{1,2}).
\]
Let $P_t^\infty$ be the semigroup of this densely defined form.
Monotone form convergence \cite[Chapter VIII]{Kato} gives
$P_t^w g\to P_t^\infty g$ strongly in $L^2$. By \eqref{mey:unif}
at $r=2$ and weak closedness of the minimal graph,
$P_t^\infty g\in W^{1,2}$ for every $t>0$. Thus for $h\in W^{1,2}$
\[
 -\langle\partial_t P_t^\infty g,h\rangle_2
 =\mathcal E_\infty(P_t^\infty g,h)
 =\langle\widehat D P_t^\infty g,\widehat D h\rangle_2 .
\]
In particular $P_t^\infty g\in\Dom\widehat A$ and the two
evolutions agree by uniqueness for the $L^2$ heat equation with
initial value $g$. This identifies the limit on a dense set
and hence throughout $L^2$.
The Markov bound $\|P_t^w g\|_\infty\le\|g\|_\infty$ now gives
strong convergence at every finite exponent. By \eqref{mey:unif}
the gradients are weakly relatively compact in $L^r$. The closed
minimal graph identifies every weak limit, proving \eqref{mey:lim}.
\end{proof}

\subsection{Identification of the first domains}\label{sec:5-3}
Proposition~\ref{mey:approx} places the heat evolution of a
cylinder in the minimal gradient domain. We shall first integrate
this fact against the kernel in \eqref{mey:pot}. A second use of
the finite equations, now with a weakly differentiable test, will
give the opposite inclusion.

\passage{sub:5-3-1}

\Needspace{7\baselineskip}
\begin{theorem}\label{mey:domain}
For $1<p<\infty$ the weak and minimal derivatives coincide,
\begin{align}
 \widehat D_p&=\widehat D_{\max,p},&
 W^{1,p}&=H_{\widehat A}^{1,p},\label{mey:fulleq}\\
 D_p&=D_{\max,p},&
 \nabla_p&=\nabla_{\max,p}\quad\text{at every fixed rank}.
                    \label{mey:horeq}
\end{align}
The norms in \eqref{mey:fulleq} are equivalent. In particular,
$[L^p,W^{1,p}]_s=H_{\widehat A}^{s,p}$ for $0<s<1$.
\end{theorem}
\begin{proof}
\emph{The scalar potential and the minimal graph.} For $g\in\cC$
the functions $\widehat P_t g$ belong to every minimal first
graph by \eqref{mey:lim}, using $r=\max(2,p)$ and the inclusion
$L^r\subset L^p$. For $t>0$ the gradient
is also given by Lemma~\ref{lem:heat} and is continuous there
in every finite $L^p$, by $L^2$ continuity and boundedness
on compact time intervals. Domination gives
$\|\widehat D\widehat P_tg\|_p\le e^{(b-1)t}\|\widehat Dg\|_p$.
Thus \eqref{mey:pot} at $s=1$ converges in the minimal graph
on cylinder inputs. Estimate \eqref{mey:forw} and density of
cylinders give $\Dom B_p^{1/2}\subset W^{1,p}$, hence equality.

\emph{From weak tests to the potential.} Let
$F\in\Dom\widehat D_{\max,p}$ and $Y=\widehat D_{\max,p}F$.
For $g\in\cC$ test \eqref{mey:weak} against $D_j P_s^w g$.
This is allowed by Lemma~\ref{mey:finite}, approximation in
$W^{1,q}$ and boundedness of each fixed score. Integrating the
finite equation gives
\[
 \langle F,g-P_t^wg\rangle
       =\int_0^t\langle Y,w\widehat DP_s^w g\rangle\,\dd s .
\]
Use \eqref{mey:unif}--\eqref{mey:lim} at $r=\max(2,q)$,
and $wY\to Y$ in $L^p$, to get
\[
 \langle F,g-\widehat P_tg\rangle
       =\int_0^t\langle Y,\widehat D\widehat P_s g\rangle\,\dd s .
\]
In particular, differentiating the pairing with $e^{-tB}g$
and integrating with $t^{-1/2}/\sqrt\pi$ gives
\begin{equation}\label{mey:weakpot}
 \langle F,B^{1/2}g\rangle
    = b\langle F,B^{-1/2}g\rangle+
                     \langle Y,\widehat D B^{-1/2}g\rangle .
\end{equation}
For the left side, Theorem~\ref{fd:gen} and the three low modes
give $g\in\Dom B$. Moreover \eqref{fd:mode} and
Proposition~\ref{prop:lp-score} at $\max(2,q)$ give
\[
 \sum_{n\ge2,\,\tau\in\{c,s\}}\|\rho_{e_{n,\tau}}D_{n,\tau}g\|_q
             \le C_{q,g,\kappa}\sum_{n\ge2}d_n^{-1/2}<\infty .
\]
Thus $Bg\in L^q$ by \eqref{fd:sum}. Consistency gives
$g=B_q^{-1}(Bg)\in\Dom B_q$. Since
$\|Be^{-tB}g\|_q=\|e^{-tB}Bg\|_q\le e^{-bt}\|Bg\|_q$,
\[
 \frac{1}{\sqrt\pi}\int_0^\infty t^{-1/2}Be^{-tB}g\,\dd t
         =B_q^{-1/2}Bg=B_q^{1/2}g
         \quad\text{in }L^q .
\]
On the right of \eqref{mey:weakpot} use the preceding gradient
domination.
The contraction estimate in \eqref{mey:pot} and \eqref{mey:forw}
give
\[
 |\langle F,B^{1/2}g\rangle|
 \le(\sqrt b\,\|F\|_p+C_q\|Y\|_p)\|g\|_q.
\]
Thus $\langle F,B^{1/2}g\rangle=\langle Z,g\rangle$ for some
$Z\in L^p$, or equivalently
\[
 \langle F-B_p^{-1/2}Z,B_q^{1/2}g\rangle=0,\qquad g\in\cC .
\]
The tests $B_q^{1/2}\cC$ are dense in $L^q$ by the minimal
domain equality at $q$ and \eqref{mey:rev}. It follows that
$F=B_p^{-1/2}Z\in W^{1,p}$. This proves \eqref{mey:fulleq}.

\passage{sub:5-3-2}

It remains to prove \eqref{mey:horeq}. A horizontal weak gradient
has no prescribed components in the three low modes. We smooth
in these directions first.

Let $F\in\Dom D_{\max,p}$, $Y=D_{\max,p}F$. The three low modes
span the Lie algebra of the circle M\"obius group.
Let $\psi_t^v$ denote the flow of $v$. Use the local chart
\[
 \theta_x=\psi_{x_1}^{1}\circ\psi_{x_2}^{\cos}
                        \circ\psi_{x_3}^{\sin},\qquad x\in\R^3 ,
\]
whose differential at zero sends the coordinate vectors to the
three low modes. Let $\eta$ be a smooth
nonnegative compactly supported probability density on $\R^3$,
$\eta_\epsilon(x)=\epsilon^{-3}\eta(x/\epsilon)$ and
\[
 F_\epsilon=\int\eta_\epsilon(x)F(h\circ\theta_x)\,\dd x .
\]
These compositions are locally bounded and strongly continuous
on $L^p$ by the argument in Lemma~\ref{mey:finite}.
Write $L_a(x)=(\partial_{x_a}\theta_x)/\theta_x'$ for the
three coordinate velocities. In the low frame they form a
smooth invertible matrix near zero. For $v\in\HH$ decompose
\[
 J_{\theta_x}v=P_HJ_{\theta_x}v+
                         \sum_a \lambda_a(x,v)L_a(x).
\]
The functions $\lambda_a$ are smooth bounded linear functionals
of $v$, smooth in $x$ in operator norm. This follows by changing
variables in each low Fourier coefficient. On horizontal $v$
their norms are $O(|x|)$ and those of their first $x$ derivatives
are $O(1)$.

For each finite Fourier field $v$ we claim the following identity
in the sense of \eqref{mey:weak},
\begin{align}
 D_vF_\epsilon
 &=\int\eta_\epsilon(x)
       \langle Y(h\circ\theta_x),P_HJ_{\theta_x}v\rangle\,\dd x
       \notag\\
 &\quad-\sum_a\int\partial_{x_a}
            \{\eta_\epsilon(x)\lambda_a(x,v)\}
                   F(h\circ\theta_x)\,\dd x .
                       \label{mey:mob}
\end{align}
To verify the formula, let $r_x$ be the density of
$(\Phi_{\theta_x})_*\nu$ with respect to $\nu$.
For a single low mode $u$ the proof of
\eqref{fd:flowlaw} applies since $\rho_u$ is bounded and
\eqref{fd:transpose} holds for $u$. Thus
\[
 \log r_{\psi_t^u}=\int_0^t\rho_u\circ\Phi_{\psi_{-s}^u}\,\dd s ,
 \qquad
 r_{\theta\circ\psi}=r_\psi\,(r_\theta\circ\Phi_{\psi^{-1}}),
\]
where the subscript denotes a map in place of its chart
coordinate. The second identity follows from
$\Phi_{\theta\circ\psi}=\Phi_\psi\circ\Phi_\theta$.
Proposition~\ref{mey:sc}, the composition rule and the product
rule imply that $r_x$ and $1/r_x$ are bounded in
$W^{1,q}\cap L^\infty$, locally uniformly in $x$.
For a test $G$ put $G_x=r_x(G\circ \Phi_{\theta_x^{-1}})$.
On pairing against a smooth cylinder, change of variables gives
\[
 T_{J_{\theta_x}v}G_x
     =r_x (T_vG)\circ \Phi_{\theta_x^{-1}},\qquad
 \partial_{x_a}G_x=T_{L_a(x)}G_x .
\]
Indeed, for a cylinder $H$ the first equality follows by
integrating
$(D_{J_{\theta_x}v}H)\circ\Phi_{\theta_x}
=D_v(H\circ\Phi_{\theta_x})$
against $G\,\dd\nu$. For the second, differentiate
$\langle H,G_x\rangle=\langle H\circ\Phi_{\theta_x},G\rangle$.
The graph bounds give these identities in $L^q$, with the second
interpreted distributionally in $x$. For a smooth
horizontal direction one may test the maximal identity against
$G_x$ by graph approximation and Fourier truncation of the
direction. Pair the two identities with $F$, use the decomposition
and integrate the parameter derivatives by parts. This gives
\eqref{mey:mob}.

For fixed $\epsilon$ the right side of \eqref{mey:mob} is
represented by a field in $L^p(\HH)$, by the operator bounds on
$J_{\theta_x}$ and $\lambda_a(x,\cdot)$. Thus
$F_\epsilon\in W^{1,p}$ by \eqref{mey:fulleq}.
For horizontal $v$ the second line of \eqref{mey:mob} can use
$F(h\circ\theta_x)-F(h)$ in place of $F(h\circ\theta_x)$.
Its operator norm in $L^p(H)$ is at most
$C\sup_{|x|\le C\epsilon}\|F\circ \Phi_{\theta_x}-F\|_p\to0$.
The first line converges to $Y$ in this norm by strong continuity
of composition and of $J_{\theta_x}^*$ on the fibre. Indeed let
$\Lambda$ be the Fourier multiplier with symbol $\omega_n$.
On smooth $u$, change of variables gives
\[
 J_\theta^*u=\Lambda^{-1}
       \left[\left(\frac{\Lambda u}{(\theta')^2}\right)
                            \circ\theta^{-1}\right].
\]
This tends to $u$ in $\HH$ as $\theta\to\id$ smoothly. The
uniform bounds extend convergence to all of $\HH$.
Since $F_\epsilon\to F$, horizontal graph closedness proves
$D_p=D_{\max,p}$.

\emph{The tensor graph.} For $V$ in the weak rank $k$ graph
write $Z=\nabla_{\max,p}V$.
Use the cutoffs $Q_R$ of Proposition~\ref{prop:cov-minimal}.
Let $\Xi_j^{(k)}$ be the sum of the connection matrices over
the $k$ slots. For a finite test tensor $e$ the weak identity is
\[
 D_j\langle V,e\rangle
    =\langle Z_j,e\rangle+\langle V,\Xi_j^{(k)}e\rangle .
\]
By \eqref{mey:g}, $\sum_j|\Xi_j^{(k)}e|^2<\infty$. The right
side therefore defines a full weak gradient in $L^p$, giving
$\langle V,e\rangle\in W^{1,p}$ by \eqref{mey:fulleq}.
Consequently $V_R=Q_R^{\otimes k}V$ belongs to the minimal
tensor domain and
\[
 (\nabla V_R)_j=Q_R^{\otimes k} Z_j+
                       [\Xi_j^{(k)},Q_R^{\otimes k}]V .
\]
The commutator has $L^p$ array norm at most $C k R^{-1}\|V\|_p$.
Passing to the graph limit proves \eqref{mey:horeq}. Interpolation
follows from Theorem~\ref{mey:fractional}.
\end{proof}

\passage{sub:5-3-3}

The identification of the weak graph has a useful consequence
for adjoints. Here a core is understood in the graph norm of a
single operator.

\begin{corollary}\label{mey:core}
For $1<p<\infty$ the finite cylinder fields of the appropriate
rank are a core for the divergences of both gradients and for
each $\delta_{k,p}$.
\end{corollary}
\begin{proof}
The adjoint at exponent $q$ of the restriction to finite
cylinder fields is the weak derivative. Theorem~\ref{mey:domain}
identifies it with the minimal derivative. Take adjoints again
and use reflexivity.
\end{proof}

The distinction between successive graph conditions and joint
cylinder approximation first arises at second order. Define
\[
 V^{2,2}=\{F\in W^{1,2}:\widehat DF\in\Dom\nabla_{\max,2}\}.
\]
Here $\nabla_{\max,2}$ acts on covectors.
\begin{proposition}\label{mey:second}
In the graph norm of $\widehat A$,
\[
 W^{2,2}=\overline{\cC}^{\,\Dom\widehat A}
         \subset V^{2,2}=\Dom\widehat A .
\]
For $F\in V^{2,2}$,
\[
 \|F\|_2+\|\widehat D F\|_2+\|\nabla\widehat D F\|_2
       \asymp_\kappa\|F\|_2+\|\widehat A F\|_2 .
\]
\end{proposition}
\begin{proof}
Proposition~\ref{prop:cov-minimal} gives the inclusion.
For $F\in V^{2,2}$, Theorem~\ref{mey:domain} puts $\widehat D F$
in the minimal covariant graph. The form identity of
Lemma~\ref{lem:heat} then gives
$\|\widehat\delta\widehat DF\|_2^2
 \le\|\nabla\widehat DF\|_2^2+C_\kappa\|\widehat DF\|_2^2$.
Conversely the full resolvent estimate used in that lemma gives
$\|\nabla\widehat DF\|_2^2\le
\|\widehat A F\|_2^2+C_\kappa\|\widehat DF\|_2^2$
on $\Dom\widehat A$. Use
$\|\widehat DF\|_2^2=\langle F,\widehat A F\rangle_2$
and restrict the norm comparison to the cylinder closure.
\end{proof}

To compare the two cylinder graphs directly, one can recover
the first derivative from a function and its Hessian. The heat
estimate of Section~\ref{sub:4-6-2} gives a first version of
this inequality. Fix $2\le p<\infty$.

\begin{proposition}\label{mey:interp2}
For $1<s<2$,
\[
 \Dom\cD_{2,p}=W^{2,p}\subset H_{\widehat A}^{s,p}
\]
with continuous inclusions. On this graph
\[
 \|\widehat D F\|_p^2
   \le C_{p,\kappa}\|F\|_p\big(\|F\|_p+\|\cD_{2,p}F\|_p\big).
\]
\end{proposition}
\begin{proof}
Take $F\in\cC$, $Y=\widehat D F$ and use the unshifted heat
operators of Lemma~\ref{lem:heat}. Put
$Z_t=Y-e^{-tL_1}Y$, $a=\|F\|_p$, $d=\|Y\|_p$ and
$c=\|\cD_2 F\|_p$. The energy calculation with
$|Z_t|^{p-2} Z_t$ in the proof of \eqref{eq:heat-diff}
also applies at $p=2$. For $0<t\le1$ it gives
\[
 \frac{\dd}{\dd t}\|Z_t\|_p^p
   \le C_{p,\kappa}\big(c^2\|Z_t\|_p^{p-2}+d\|Z_t\|_p^{p-1}\big).
\]
The initial value is zero by $L^2$ continuity and boundedness.
Integrating and taking the supremum up to $t$, then solving
the quadratic inequality, gives
$\sup_{s\le t}\|Z_s\|_p\le C_{p,\kappa}(\sqrt t\,c+td)$.
Since $Y-Z_t=\widehat D\widehat P_tF$, \eqref{eq:reverse-heat}
implies $d\le C_{p,\kappa}(t^{-1/2}a+\sqrt t\,c+td)$.
For $a>0$ take $t=t_0a/(a+c)$ with $t_0$ sufficiently small
and absorb the last term. Applying the resulting bound to
differences of cylinders proves the graph equality.

For the fractional inclusion fix the shift $b$. Pairing the
heat difference with $G\in\cC$ and using the form identity gives
\[
 |\langle \widehat P_t F-F,G\rangle|
 \le d\int_0^t \|\widehat D\widehat P_u G\|_q\,\dd u
 \le C_{p,\kappa}\sqrt t\,d\,\|G\|_q ,
 \qquad q=p/(p-1).
\]
The last step uses \eqref{eq:reverse-heat} with an exponent
strictly between one and $\min(2,q)$.
With the bound on $Z_t$ and the shift this gives
\[
 \|B_p^{1/2}(I-e^{-tB})F\|_p\le C_{p,\kappa,b}
               \sqrt t\,\|F\|_{2,p}\qquad(0<t\le1)
\]
by Theorem~\ref{mey:domain}. For $t\ge1$ use contraction
and commutation with $B_p^{1/2}$.
For $\gamma=(s-1)/2<1/2$ integrate against
$t^{-1-\gamma}\,\dd t$. The scalar identity
$\int_0^\infty(1-e^{-tx})t^{-1-\gamma}\,\dd t
 =\Gamma(1-\gamma)x^\gamma/\gamma$ applies on $L^2$ by
the spectral theorem for the cylinder $F\in\Dom\widehat A$.
The same integral converges absolutely in $L^p$, hence
represents $B_p^{s/2}F$ up to the given factor by consistency
of the inverse potential. Pass to the joint closure.
\end{proof}

\subsection{The first two tensor domains}\label{sec:5-4}
The first derivative of a scalar evolves under a corrected heat
equation on covectors. When the initial field already has tensor
values, an additional curvature term appears. We shall estimate
this term in the weak equation, then compare the heat flows in
two consecutive ranks.

\passage{sub:5-4-1}
\label{advm:ch}

Use the real fibres $E_r=\HH^{\otimes r}$, $E_0=\R$, and write
$\nabla^{[r]}$ for the closed covariant derivative from rank $r$
to rank $r+1$, with $\nabla^{[0]}=\widehat D$. Its transpose at the conjugate
exponent is $\delta_{r,p}$ as in \eqref{eq:tensor-div}, acting
on $L^p(\nu;E_{r+1})$ with values in $L^p(\nu;E_r)$.
The exponent of the derivative is
specified by the space. Throughout $1<p<\infty$ and $q=p/(p-1)$.
Put
\[
 A^{[r]}=(\nabla^{[r]})^*\nabla^{[r]},\qquad
 C_r=b+A^{[r]},\qquad T_r(t)=e^{-tC_r}
\]
in $L^2$, with $b$ fixed as in Section~\ref{sec:5-1}.
Thus $C_0=B$ and $C_1+\mathcal R=B_1$.
As in \eqref{mey:pot}, $C_r^{-s/2}$, $s>0$, is the integral
of $T_r(t)$ against $t^{s/2-1}\dd t/\Gamma(s/2)$. We shall
verify the required $L^p$ bounds. The positive power is the inverse
on the range of this integral. In tensor
expressions $\nabla$ acts at the rank of its argument.
\begin{definition}\label{new:successive}
Let $V_r^{0,p}=L^p(\nu;E_r)$. For $k\ge1$ put
\[
 V_r^{k,p}=\{Y\in\Dom\nabla^{[r]}:\nabla^{[r]}Y\in V_{r+1}^{k-1,p}\},
\]
where the first domain is taken in $L^p$. Write $\nabla^0Y=Y$,
$\nabla^jY=\nabla^{[r+j-1]}(\nabla^{j-1}Y)$ for $j\ge1$, and set
\[
 V^{k,p}=V_0^{k,p},\qquad
 \|Y\|_{V_r^{k,p}}=\sum_{j=0}^k\|\nabla^jY\|_p .
\]
\end{definition}
For scalars this agrees with the earlier $V^{2,2}$ at those indices.

To identify the first two generator domains, we need two
different contractions of the curvature of the connection.
One acts on the value tensor, the other on its differential.

Use $R(u,v)$ with the sign of \eqref{eq:mark-ricci}. Let $R^{[r]}$
act by the sum of $R$ on the $r$ slots, with zero action on scalars.
For the real orthonormal Fourier frame $(v_i)$, write $D_i=D_{v_i}$, $\rho_i=\rho_{v_i}$, and $\Xi_i=\nabla_{v_i}$ on constant vectors. With
$R^{[r]}_{ij}=R^{[r]}(v_i,v_j)$ set
\[
 (K_r Y)_{ij}=R^{[r]}_{ij}Y\quad(i<j),\qquad
 (M_r U)_j=\sum_i\big(\mathcal R_{ji} U_i+R^{[r]}_{ij}U_i\big).
\]
Here $Y\in E_r$, $U=(U_i)\in E_{r+1}$. Alternating arrays use the
sum of squares over $i<j$.

\begin{lemma}\label{advm:curv}
For $r\ge0$,
\[
 \|K_r\|_{\rm op}+\|M_r\|_{L^\infty(\nu;\operatorname{op})}
 \le C_\kappa(1+r).
\]
\end{lemma}
\begin{proof}
Extend the real metric bilinearly and use $u_n=l_n/\sqrt{\omega_n}$.
Let $a,N$ be the smallest and largest of the four weights
$\wt i,\wt j,\wt k,\wt m$. We claim that
\begin{equation}\label{advm:four}
 |\langle R(u_i,u_j)u_k,u_m\rangle|
 \le C a N^{-2}{\bf1}_{\{i+j+k+m=0\}} .
\end{equation}
Indeed, in the constant coordinates of \eqref{eq:cov-chart} the
curvature on three constant inputs is a difference of two first
derivatives of the Christoffel term and two insertions of that
term into itself. Lemma~\ref{lem:cov-symbol} and the insertion
bound give, before normalizing the inputs, an output at $i+j+k$
with coefficient at most
$C\wt i\wt j\wt k/\max(\wt i,\wt j,\wt k)$.
Metricity and torsion freeness give skew symmetry in each pair
and symmetry under interchange of the pairs. These are algebraic
identities on the finite Fourier fields, by the first Bianchi
identity and skew symmetry of the connection matrices.
Place the smallest weight last. Write the remaining weights in
increasing order as $d,e,N$. On the indicated hyperplane
$e\ge N/3$. The normalized bound is at most
\[
 C\,de\,\frac{a^{3/2}}{(deN)^{3/2}}
 \le C\,a/N^2 .
\]

For a fixed input $k$, grouping $2^{l-1}<N\le 2^l$ gives
\[
 \sum_{i,j}\|R(u_i,u_j)u_k\|^2
 \le C\sum_{2^l\ge\wt k}2^{2l}(\wt k)^2 2^{-4l}\le C'.
\]
The output frequencies for
distinct $k$ at fixed $i,j$ are distinct. This gives the bound
for $K_1$ by the unitary change of basis, equivalently using both
orders of each alternating pair and dividing the squared norm by
two. For the other contraction, group the input pair of frequencies
and the output pair by their common sum $s$ in the Hermitian
coordinates. The matrix in each block has rows $(j,s-j)$ and
columns $(i,s-i)$. Indeed contracting the real frame is equivalent
to using $\sum_i u_i\otimes u_{-i}$ on finite inputs. The entry
of the curvature term is
$\langle R(u_i,u_{-j})u_{s-i},u_{j-s}\rangle_{\rm bil}$.
By
\eqref{advm:four} its entries are bounded by $C/(\wt i+\wt j)$.
The two Schur tests follow from
$\sum_i(\wt i+\wt j)^{-1}\wt i^{-1/2}\le C\wt j^{-1/2}$.
Tensor the bounds with the remaining identity factors, sum over
slots and use boundedness of $\mathcal R$.
\end{proof}

\passage{sub:5-4-2}

Write $(d^{[r]}U)_{ij}=(\nabla_i U)_j-(\nabla_j U)_i$, $i<j$,
where $U$ has $r$ further slots. Denote the closure on finite
cylinder tensors by the same symbol, and set $d_1=d^{[0]}$.
Closability follows by transposition in each fixed component.
In this subsection $\delta_r=\delta_{r,2}$. All domains in the
next proposition are taken in $L^2$.

\begin{proposition}\label{advm:scalar}
For scalars and one-forms, respectively,
\[
 \operatorname{Ran}\widehat D\subset\ker d_1,\qquad
 \Dom\nabla^{[1]}=\Dom\widehat\delta\cap\Dom d_1 .
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:heat} and its proof give
$\widehat D u\in\Dom\nabla^{[1]}$, $d_1\widehat D u=0$
for $u\in\Dom\widehat A$. Resolvent approximation in the
scalar form graph proves the first inclusion.
For $Y\in\Dom\widehat\delta$ let $P$ be projection onto
$\overline{\operatorname{Ran}\widehat D}$ and put
$u_\epsilon=(\epsilon+\widehat A)^{-1}\widehat\delta Y$.
Polar decomposition and spectral convergence give
\[
 \widehat D u_\epsilon\longrightarrow P Y,\qquad
 \widehat A u_\epsilon\longrightarrow\widehat\delta Y
                      \quad\text{in }L^2 .
\]
The identity in Lemma~\ref{lem:heat} on gradient differences
makes the first sequence Cauchy in the covariant graph.
Thus $P Y$ is in that graph. If also $Y\in\Dom d_1$, approximate
it in the $d_1$ graph by finite cylinder fields $Y_n$.
The fields $(I-P)Y_n$ belong to the covariant graph, have zero
divergence and have exterior derivatives $d_1Y_n$.
The same identity on their differences proves convergence in
the covariant graph. Summing the components gives one inclusion.
The reverse follows from that identity on the defining core.
\end{proof}

The scalar form identity acquires one curvature term for
each additional value slot. For $U,Z\in\Dom\nabla^{[r+1]}$,
we have
\begin{align}
 &\langle\delta_r U,\delta_r Z\rangle_2+
   \langle d^{[r]}U,d^{[r]}Z\rangle_2 \notag\\
 &\hspace{18mm}=\langle\nabla U,\nabla Z\rangle_2+
                  \langle M_r U,Z\rangle_2 .
                                    \label{advm:gaff}
\end{align}
Indeed first take finite cylinder fields. Write $X_i$ for the
connection matrix on the $r$ value slots, and $c_{ij}^a$ for
$\langle\nabla_{v_i}v_j,v_a\rangle$. Relative to applying the
scalar identity on every value component, the two changes are
\[
 \delta_r U=\widehat\delta U-\sum_i X_i U_i,\qquad
 (\nabla_i U)_j=D_i U_j-\sum_a c_{ij}^a U_a+X_i U_j .
\]
Here $\widehat\delta$ acts componentwise. In
$\langle\delta_r U,\delta_r Z\rangle_2-
\sum_{i,j}\langle(\nabla_i U)_j,(\nabla_j Z)_i\rangle_2$
the mixed terms cancel. In fact $X_i^*=-X_i$ and
$D_i^*=\rho_i-D_i$ on these tests, so
\begin{align*}
 -\langle D_i^*U_i,X_j Z_j\rangle_2
   &=\langle X_jU_i,D_iZ_j\rangle_2,\\
 -\langle X_iU_i,D_j^*Z_j\rangle_2
   &=-\langle X_iD_jU_i,Z_j\rangle_2 .
\end{align*}
The remaining change is
\[
 \sum_{i,j}\left\langle
 \left([X_i,X_j]-\sum_a(c_{ij}^a-c_{ji}^a)X_a\right)U_i,Z_j
 \right\rangle_2
 =\sum_{i,j}\langle R^{[r]}_{ij}U_i,Z_j\rangle_2 .
\]
Metricity $c_{ia}^j=-c_{ij}^a$ gives the linear term.
This proves \eqref{advm:gaff} on the core. Lemma~\ref{advm:curv}
and closedness give the extension, including membership in both
domains on the left.

\begin{lemma}\label{advm:twograph}
At every rank $r\ge0$, in $L^2$,
\[
 \Dom A^{[r]}=V_r^{2,2},\qquad
 d^{[r]}\nabla Y=K_rY\quad(Y\in\Dom\nabla^{[r]}).
\]
\end{lemma}
\begin{proof}
\emph{Exterior derivative of a gradient.} For a finite cylinder
tensor $Y$, $\nabla Y$ belongs to the next covariant graph. For a constant Fourier vector $v$ this follows
from
\[
 \sum_{i}\wt i^2|\Xi_i v|^2<\infty,\qquad
 \sum_j|\Xi_j w|^2\le C\sum_m\wt m^2 |w_m|^2 ,
\]
by \eqref{mey:g} and orthogonality of shifts, using the frequency
of a real index in the weights. For fixed finite $v$, each output
frequency of $\Xi_i v$ has weight at most $C_v\wt i$.
Apply the second estimate in the
two slots of $(\Xi_i v)_i$, first truncating the array.
The product rule and Proposition~\ref{prop:cov-minimal} give
the assertion for finite cylinder tensors of any rank.
The curvature identity \eqref{eq:mark-ricci} with the metric
identification gives $d^{[r]}\nabla Y=K_rY$ on this core.
Approximate in the first graph and use Lemma~\ref{advm:curv}.

\emph{Scalar components.} Take $Y\in\Dom A^{[r]}$ and $U=\nabla Y$.
Then $\delta_r U=A^{[r]}Y$.
For a fixed finite value tensor $v\in E_r$ set $U^v_i=\langle U_i,v\rangle$.
We have
\[
 U^v=\widehat D\langle Y,v\rangle-
                  (\langle Y,X_i v\rangle)_i,\qquad
 \widehat\delta U^v=\langle A^{[r]}Y,v\rangle-
                      \sum_i\langle U_i,X_i v\rangle .
\]
The second identity follows by testing against a scalar cylinder
times $v$. The correction in the first identity belongs to the
covariant graph by contracting $Y$ with the constant tensor
$\nabla v$, whose first derivative is square integrable by the
preceding estimates. More explicitly, the two terms of its
product derivative are contractions of $\nabla Y$ with $\nabla v$
and of $Y$ with $\nabla^2 v$. Approximate $Y$ in the first graph
and $\nabla v$ by constant truncations in that graph. Thus $U^v$
is in both domains of Proposition~\ref{advm:scalar}.

\emph{Passage to the tensor norm.} Use the cutoffs $Q_R$ of
Proposition~\ref{prop:cov-minimal} on the value slots alone,
setting $P_R=Q_R^{\otimes r}$.
The preceding component argument puts $U_R=(I\otimes P_R)U$
in the covariant graph. Transposition and antisymmetrization give
\begin{align*}
 \delta_r U_R&=P_R\delta_r U-\sum_i[X_i,P_R]U_i,\\
 (d^{[r]}U_R)_{ij}&=P_R(d^{[r]}U)_{ij}
                    +[X_i,P_R]U_j-[X_j,P_R]U_i .
\end{align*}
For the second formula one may first approximate $U$ in its
exterior derivative graph. The array commutator bound from
Proposition~\ref{prop:cov-minimal} and its adjoint bound the
two errors by $C r R^{-1}\|U\|_2$ since the commutators are
symmetric. In particular $U_R$, $\delta_r U_R$, and $d^{[r]}U_R$
converge in their respective $L^2$ spaces. For $Z=U_R-U_S$,
\eqref{advm:gaff} gives
\[
 \|\nabla Z\|_2^2
 \le\|\delta_r Z\|_2^2+\|d^{[r]} Z\|_2^2+
      C_\kappa(1+r)\|Z\|_2^2\longrightarrow0 .
\]
Closedness gives $U\in\Dom\nabla^{[r+1]}$. Conversely, for
$Y\in V_r^{2,2}$, \eqref{advm:gaff} gives
$\nabla Y\in\Dom\delta_r$, so $Y\in\Dom A^{[r]}$.
\end{proof}

\passage{sub:5-4-3}

All constants in the next estimates may depend on $r,p,b,\kappa$.
The proof of domination in Lemma~\ref{lem:heat} applies to every
rank, with zero potential before the shift. The connection on the
value tensor is skew and obeys the same radial chain rule. Thus
\begin{equation}\label{advm:dom}
 |T_r(t)Y|\le e^{-bt}\widehat P_t|Y|.
\end{equation}
In particular the extensions to $1<p<\infty$ are strongly
continuous by bounded approximation. We use the positive
generator convention on these spaces and the negative powers
given by \eqref{mey:pot} with $T_r$ in the integrand.
The heat families are analytic on these $L^p$ spaces, with
\begin{equation}\label{advm:analytic}
 \|C_r T_r(t)\|_{p\to p}\le C_p t^{-1}e^{-bt/2}.
\end{equation}
To see this, apply strip interpolation to
$\exp(-t e^{\ii\theta z} A^{[r]})$ on $0\le\Re z\le1$,
$|\theta|\le\pi/4$. On the left use contraction at $1$ or
$\infty$, on the right the $L^2$ spectral bound. Pairing
finite simple functions with the usual interpolating families
gives a bounded sector about the positive axis for every
$1<p<\infty$. Cauchy's estimate in a smaller sector gives
\eqref{advm:analytic} after the shift. The potential law
$C_r^{-1/2}C_r^{-1/2}=C_r^{-1}$ follows by integrating twice.
Exponential stability gives $C_r^{-1}=\int_0^\infty T_r(t)\,\dd t$
as the bounded inverse of $C_r$. In particular $C_r^{-1/2}$ is
injective.

For $Y\in\Dom C_r$ in $L^2$ and
$Z\in\Dom\nabla^{[r+1]}$, equation \eqref{advm:gaff} gives
\begin{align}
 \langle C_rY,\delta_r Z\rangle_2
 &=b\langle\nabla Y,Z\rangle_2+
    \langle\nabla^2Y,\nabla Z\rangle_2\notag\\
 &\quad+\langle M_r\nabla Y,Z\rangle_2
              -\langle K_rY,d^{[r]}Z\rangle_2 .
                                      \label{advm:formcomm}
\end{align}
Consequently for $f,g$ in $L^2$ of ranks $r,r+1$ respectively,
$0<s<t$, $Y=T_r(t-s)f$, $Z=T_{r+1}(s)g$,
\begin{equation}\label{advm:int}
 \frac{\dd}{\dd s}\langle\nabla Y,Z\rangle_2
   =\langle M_r\nabla Y,Z\rangle_2
                 -\langle K_rY,d^{[r]}Z\rangle_2 .
\end{equation}
Indeed the derivative in $Z$ cancels the first two terms of
\eqref{advm:formcomm}. Both remaining terms are integrable by the
$L^2$ form estimates, with endpoint singularities at most of
order $1/2$.

Integrating \eqref{advm:int} will give a bound on the error
in commuting $\nabla$ with the heat flow. Its order at zero
is decisive for the square root estimate.

\Needspace{6\baselineskip}
\begin{lemma}\label{advm:heat}
For $t>0$ and $f\in L^p(\nu;E_r)$,
\begin{align}
 \|\nabla T_r(t) f\|_p&\le C t^{-1/2} e^{-bt/2}\|f\|_p ,
                                         \label{advm:ht}\\
 \| \nabla T_r(t) f-T_{r+1}(s)\nabla T_r(t-s) f\|_p
   &\le C\sqrt t\, e^{-bt/2}\|f\|_p,\quad 0\le s<t .
                                         \label{advm:err}
\end{align}
For $f$ in the first graph the last estimate holds also at $s=t$.
\end{lemma}
\begin{proof}
Take bounded inputs first. When $1<p\le2$ put $U=T_r(t)f$,
$h=(\epsilon^2+|U|^2)^{1/2}$. Testing the equation with
$h^{p-2}U$ gives
\[
 (p-1)\int h^{p-2}|\nabla U|^2\,\dd\nu
 \le\|C_r U\|_p\|U\|_p^{p-1},\qquad
 \|\nabla U\|_p^2
 \le\|h\|_p^{2-p}\int h^{p-2}|\nabla U|^2\,\dd\nu .
\]
Let $\epsilon\downarrow0$ and use \eqref{advm:analytic} to get
\[
 \|\nabla U\|_p^2\le (p-1)^{-1}\|C_r U\|_p\|U\|_p
       \le C t^{-1}e^{-bt}\|f\|_p^2 .
\]

For $p>2$ we use the bound at the conjugate exponent.
Fix $0<t\le1$ and set $Y=T_r(t-s)f$ for $0<s<t$. Testing
the derivative of $\widehat P_s |Y|^2$ against bounded
nonnegative functions gives
\[
 \frac{\dd}{\dd s}\widehat P_s |Y|^2
  =2\widehat P_s\big(|\nabla Y|^2+b|Y|^2\big),\qquad
 \int_0^t\widehat P_s|\nabla Y|^2\,\dd s
                    \le\tfrac12\widehat P_t|f|^2 .
\]
Here the derivative is weak on $(0,t)$. To verify it with test
$h_0$, put $h_s=\widehat P_s h_0$. The term
$-\langle\widehat D h_s,\widehat D|Y|^2\rangle_2$
cancels the mixed term in $2\langle C_rY,h_sY\rangle_2$.
Products follow by graph approximation with bounded radial
cutoffs. Integrate on compact subintervals and use strong $L^2$
continuity at the endpoints.
By Cauchy--Schwarz in time and Jensen's inequality
$|\widehat P_s h|^2\le\widehat P_s |h|^2$,
\[
 \left\|\int_0^t\widehat P_s|\nabla Y|\,\dd s\right\|_p
                         \le\sqrt{t/2}\,\|f\|_p .
\]
Let $q=p/(p-1)$. With $Z=T_{r+1}(s)g$,
\eqref{advm:dom} and symmetry of the scalar heat give
\[
 \int_0^t \E_\nu[|\nabla Y||Z|]\,\dd s
 \le\sqrt{t/2}\,\|f\|_p\|g\|_q .
\]
Integrate \eqref{advm:int} from zero to $s$ and average over
$0<s<t$. Lemma~\ref{advm:curv} bounds the pairing at zero by
\[
 (t^{-1}+C)\!\int_0^t\E_\nu[|\nabla Y||Z|]\,\dd s
      +C\|f\|_p\!\int_0^t\|\nabla T_{r+1}(s)g\|_q\,\dd s .
\]
The estimate already proved at $q<2$ applies to the last term.
Duality proves \eqref{advm:ht} on this interval. For $t>1$ write
$\nabla T_r(t)f=\nabla T_r(1)T_r(t-1)f$ and use
$e^{-b(t-1)}\le C_b t^{-1/2}e^{-bt/2}$.
Theorem~\ref{mey:domain} identifies the derivatives at $p$
by testing finite components, and closedness extends the bound
to general inputs.

For \eqref{advm:err}, integrate \eqref{advm:int} using
\eqref{advm:ht} at both exponents. The time cost is bounded by
\[
 C e^{-bt/2}\int_0^t\big((t-a)^{-1/2}+a^{-1/2}\big)\,\dd a .
\]
First take the endpoint $s=t$ for a finite cylinder tensor by
$L^2$ form continuity. Approximation in the first graph proves
that endpoint on the stated domain.
\end{proof}

For $\lambda>0$ set
\[
 p_\lambda(t)=\frac{\lambda e^{-\lambda^2/(4t)}}{2\sqrt\pi\,t^{3/2}},
 \qquad Q_r(\lambda)=\int_0^\infty p_\lambda(t)T_r(t)\,\dd t .
\]
By spectral calculus on $L^2$ this is $e^{-\lambda\sqrt{C_r}}$.

\begin{lemma}\label{advm:riesz}
For $f\in L^p(\nu;E_r)$ and $g\in L^p(\nu;E_{r+1})$,
\[
 \|\nabla C_r^{-1/2}f\|_p\le C\|f\|_p,\qquad
 \|\delta_{r,p} C_{r+1}^{-1/2}g\|_p\le C\|g\|_p .
\]
\end{lemma}
\begin{proof}
Take finite cylinder inputs $f,g$ and put $q=p/(p-1)$.
For the first estimate we test against $g$ of conjugate
exponent $q$. The proof of Proposition~\ref{mey:bil} on the two tensor fibres
gives
\begin{equation}\label{advm:bell}
 \int_0^\infty\lambda\,
 |\langle \nabla Q_r(\lambda)f,\partial_\lambda Q_{r+1}(\lambda)g
                    \rangle_2|\,\dd\lambda
 \le C_p\|f\|_p\|g\|_q .
\end{equation}
Indeed use its regularized $\beta_\epsilon$ on the two radii.
At each spatial index equivariance in each argument gives the
chain rule with its own skew connection. The second derivative
of the integrated function consists of its Hessian on the
spatial and extension derivatives, and the nonnegative term
$b(\langle\beta_x,x\rangle+\langle\beta_y,y\rangle)$.
The same integration in $\lambda$ proves the bound.

Subordinate both factors in \eqref{advm:bell} before taking
the absolute value. By self-adjointness the signed integral is
\[
 \int_{(0,\infty)^3}
 \lambda p_\lambda(t)\partial_\lambda p_\lambda(s)
 \langle T_{r+1}(s)\nabla T_r(t)f,g\rangle_2
 \,\dd t\,\dd s\,\dd\lambda .
\]
Replace $T_{r+1}(s)\nabla T_r(t)f$ by $\nabla T_r(s+t)f$.
By \eqref{advm:err} the resulting error in the signed integral
is at most $C\|f\|_p\|g\|_q$ times
\begin{align*}
 \int_0^\infty\int_0^\infty\int_0^\infty
 \lambda p_\lambda(t)|\partial_\lambda p_\lambda(s)|
 \sqrt{s+t}\,e^{-b(s+t)/2}\,\dd t\,\dd s\,\dd\lambda
 &\le C\int_0^\infty e^{-c\lambda}\,\dd\lambda .
\end{align*}
In fact $\lambda|\partial_\lambda p_\lambda|
\le C p_{\lambda/\sqrt2}$ and
$\sqrt x\,e^{-bx/2}\le C_b e^{-bx/4}$.
For the initial integral, Fubini follows from
$\|\nabla T_r(t)f\|_2\le e^{-bt}\|\nabla f\|_2$ by the form
identity and the same estimate on $\lambda|\partial_\lambda p_\lambda|$.
For the replaced term move the gradient onto the test by
transposition. The spectral integral on the scalar spectral
variable $x\ge b$ is
\[
 -4\int_0^\infty\lambda e^{-\lambda\sqrt x}
              \partial_\lambda e^{-\lambda\sqrt x}\,\dd\lambda
 =x^{-1/2}.
\]
Thus the replaced integral times $-4$ is
$\langle\nabla C_r^{-1/2} f,g\rangle_2$.
For the transposed integral Fubini follows from the same
subordination estimate without the square root and
$\delta_r g\in L^2$. This proves the first assertion by
\eqref{advm:bell}, duality and the weak graph identification.

Integrate the endpoint $s=t$ in \eqref{advm:err} against
$t^{-1/2}\dd t/\sqrt\pi$. For finite cylinder $f$ this yields
\[
 \|C_{r+1}^{-1/2}\nabla f-\nabla C_r^{-1/2}f\|_p
       \le C\|f\|_p .
\]
The identity is first read in $L^2$ using the form norm of $f$.
Hence $C_{r+1}^{-1/2}\nabla$ on the finite core is bounded
in $L^p$. Transposing the bound at exponent $q$ gives the second
assertion, since finite cylinders are a core for the first
tensor derivative.
\end{proof}

\passage{sub:5-4-4}

\Needspace{7\baselineskip}
\begin{theorem}\label{advm:tensor}
For every rank $r\ge0$ and $k\in\{1,2\}$,
\[
 \Dom C_r^{k/2}=V_r^{k,p},\qquad
 \|C_r^{k/2}Y\|_p\asymp_{r,p,b,\kappa}\|Y\|_{V_r^{k,p}} .
\]
\end{theorem}
\begin{proof}
\emph{One derivative.} By Lemma~\ref{advm:riesz} the range of
$C_r^{-1/2}$ is
contained in $V_r^{1,p}$. Conversely take a finite cylinder
tensor $Y$. For bounded $g$,
\[
 \langle C_r^{1/2}Y,g\rangle_2
 =b\langle Y,C_r^{-1/2}g\rangle_2+
   \langle\nabla Y,\nabla C_r^{-1/2}g\rangle_2 .
\]
Apply Lemma~\ref{advm:riesz} at the conjugate exponent.
Consistency of the negative powers identifies the resulting
$L^p$ representative. Approximation in the first graph proves
the assertion for $k=1$. In particular the second estimate of
Lemma~\ref{advm:riesz} gives
\begin{equation}\label{advm:div}
 \|\delta_{r,p}U\|_p\le C\|U\|_{V_{r+1}^{1,p}} .
\end{equation}

\emph{Two derivatives.} For $Y=C_r^{-1}f$ with bounded $f$
take $Z=C_{r+1}^{-1/2}g$
in \eqref{advm:formcomm}, initially for bounded $g$. By
Lemma~\ref{advm:twograph} and the form identity,
\begin{align*}
 \langle C_{r+1}^{1/2}\nabla Y,g\rangle_2
 &=\langle f,\delta_r Z\rangle_2-
   \langle M_r\nabla Y,Z\rangle_2+
   \langle K_rY,d^{[r]}Z\rangle_2 .
\end{align*}
The estimates at exponents $p,q$ give an absolute bound
$C\|f\|_p\|g\|_q$, since $|d^{[r]}Z|\le\sqrt2|\nabla Z|$.
Applying the consistent operator $C_{r+1}^{-1/2}$ to the
$L^p$ representative of this functional recovers $\nabla Y$ by
the $L^2$ identity. The first-order result at rank $r+1$ now bounds
$\|\nabla Y\|_{V_{r+1}^{1,p}}$ by $C\|f\|_p$.
Pass to arbitrary $f$ by closedness of the successive graphs.
Finally, if $Y\in V_r^{2,p}$ set
$f=bY+\delta_{r,p}\nabla Y$ using \eqref{advm:div}.
Testing with $Z=C_r^{-1}g$ at exponent $q$ gives
\[
 \langle f,Z\rangle
 =b\langle Y,Z\rangle+\langle\nabla Y,\nabla Z\rangle
 =\langle Y,g\rangle .
\]
For the last equality $\delta_{r,q}\nabla Z=g-bZ$ follows
first at exponent two on bounded inputs, then by the estimate
just proved and \eqref{advm:div}. Duality gives $Y=C_r^{-1}f$
and the reverse bound.
\end{proof}

\subsection{Higher scalar derivatives}\label{sec:5-5}
A scalar has three successive derivatives precisely when its
differential has two. At order two the correction $\mathcal R$
is a bounded perturbation of the covector generator. The next
step would require differentiating that correction. We first
keep it inside the generator, and then identify the additional
condition needed to pass to successive derivatives.

\passage{sub:5-5-1}

\Needspace{7\baselineskip}
\begin{theorem}\label{advm:scalarhigher}
For $k\in\{2,3\}$ the scalar domains satisfy
\begin{align}
 W^{k,p}&\subset V^{k,p}=H_{\widehat A}^{k,p},&
 \|B_p^{k/2}F\|_p&\asymp_{p,b,\kappa}\|F\|_{V^{k,p}},
                                           \label{advm:meyer}\\
 W^{k,p}&=\overline{\cC}^{\,H_{\widehat A}^{k,p}} .
                                           \label{advm:joint}
\end{align}
\end{theorem}
\begin{proof}
The case $k=2$ is Theorem~\ref{advm:tensor} at rank zero.
For the next derivative let $S(t)=e^{-tB_1}$.
In the convention $S(t)=e^{-tB_{1,p}}$, the $L^p$ generator
is $B_{1,p}=C_1+\mathcal R$ on $\Dom C_1$.
Indeed the integral equation
\[
 S(t)=T_1(t)-\int_0^t T_1(t-s)\mathcal R S(s)\,\dd s
\]
holds by bounded perturbation on $L^2$ and extends by iteration
in $L^p$. After division by $t$ the integral tends strongly
to $\mathcal R$ at zero. By Lemma~\ref{lem:heat} and density,
\[
 \widehat D T_0(t)F=S(t)\widehat D F\qquad(F\in W^{1,p}).
\]
In fact the identity extends first from the cylinder core in
the first graph, using the weak tests of Theorem~\ref{mey:domain}.

For $F\in V^{2,p}$ consider $(F-T_0(t)F)/t$. Its $L^p$ limit
is $B_pF$. The identity
\[
 \widehat D\,\frac{F-T_0(t)F}{t}
 =\frac{\widehat D F-S(t)\widehat D F}{t}
\]
shows that the gradients converge in $L^p$ precisely when
$\widehat D F\in\Dom C_1$. Closedness then gives
\begin{equation}\label{advm:third}
 \widehat D B_p F=(C_1+\mathcal R)\widehat D F .
\end{equation}
Conversely, if $B_pF\in W^{1,p}$ the identity
\[
 (F-T_0(t)F)/t=t^{-1}\int_0^t T_0(s)B_pF\,\dd s
\]
converges in $W^{1,p}$ by the intertwining. This proves
\[
 B_pF\in W^{1,p}
 \ \Longleftrightarrow\
 \widehat D F\in V_1^{2,p}
 \ \Longleftrightarrow\
 F\in V^{3,p}.
\]
Use \eqref{advm:third}, the boundedness of $\mathcal R$ and
Theorem~\ref{advm:tensor} successively at ranks zero and one.
Since $B_p^{-1/2}$ is bounded, this gives
\[
 \|B_p^{3/2}F\|_p\asymp
 \|B_p F\|_p+\|\widehat D B_p F\|_p
 \asymp\|F\|_{V^{2,p}}+\|C_1\widehat D F\|_p
 \asymp\|F\|_{V^{3,p}} .
\]
The tensor derivatives on cylinders are the successive ones by
Proposition~\ref{prop:cov-minimal}. Complete these norm equivalences
on the cylinders to obtain \eqref{advm:joint}.
\end{proof}

In particular $W^{2,2}=\Dom\widehat A$ if and only if $\cC$
is an operator core for $\widehat A$. We shall return to this
question on functions of finitely many inverse points in
Section~\ref{sec:8-5}.

\passage{sub:5-5-2}

The intertwining used in \eqref{advm:third} also compares
fractional powers at every nonnegative order. For $B_{1,p}$
use \eqref{mey:pot}
with $S(t)$ to define its powers. Powers of order zero are
identities. Write $R_p=\widehat D B_p^{-1/2}$ and let $R_q^*$
be the Banach adjoint of $R_q$ with $q=p/(p-1)$.

Fix $s\ge0$.
\begin{theorem}\label{advm:allpot}
The scalar domain and its norm satisfy
\begin{align}
 \Dom B_p^{(s+1)/2}
 &=\{F\in W^{1,p}:\widehat D F\in\Dom B_{1,p}^{s/2}\},
                                               \label{advm:allgraph}\\
 \|B_p^{(s+1)/2}F\|_p
 &\asymp_{s,p,b,\kappa}\|F\|_p+
                 \|B_{1,p}^{s/2}\widehat D F\|_p .\label{advm:allnorm}
\end{align}
On scalar and one-form inputs in $L^p$, respectively,
\begin{align}
 B_{1,p}^{s/2}\widehat D B_p^{-(s+1)/2}&=R_p,\notag\\
 B_p^{s/2}\delta_{0,p} B_{1,p}^{-(s+1)/2}&=R_q^* .
                                             \label{advm:alladj}
\end{align}
\end{theorem}
\begin{proof}
The choice of $b$ gives $\|S(t)\|_{p\to p}\le e^{-t}$ by
domination and bounded perturbation. Negative powers compose by
the beta integral. Each is injective by composition up to an
integer power and injectivity of the resolvent. Integrating the
heat identity in the first graph gives, for $a\ge0$,
\[
 \widehat D B_p^{-a}G=B_{1,p}^{-a}\widehat D G
                  \qquad(G\in W^{1,p}).
\]
With $a=s/2$ and $G=B_p^{-1/2}f$ this reads
\[
 \widehat D B_p^{-(s+1)/2} f=B_{1,p}^{-s/2}R_p f .
\]
Injectivity gives the first identity of \eqref{advm:alladj} and
the forward inclusion in \eqref{advm:allgraph}. For the
transpose, $G\in\cC$ and $U\in L^p(\nu;\HH)$ give
\begin{align*}
 \langle B_{1,p}^{-a-1/2}U,\widehat D G\rangle
 &=\langle U,\widehat D B_q^{-a-1/2}G\rangle\\
 &=\langle B_p^{-a}R_q^*U,G\rangle .
\end{align*}
The negative powers are in duality by the consistent symmetric
heat families. Density in the first graph proves
\eqref{advm:alladj} with $s=2a$.

For the converse, suppose $\widehat D F=B_{1,p}^{-a}U$ and
$F\in W^{1,p}$. Put $F_t=T_0(t)F$. By \eqref{advm:analytic},
$F_t$ belongs to every positive power domain for $t>0$.
Apply the first-graph identity to $G=B_p^aF_t$ and use
injectivity to get
\[
 \widehat D B_p^a F_t=S(t)U,\qquad
 \|B_p^{a+1/2}F_t\|_p\le C_p'
          \big(\|B_p^a F_t\|_p+\|U\|_p\big).
\]
For $0<\epsilon\le1$ split $I=T_0(\epsilon)+(I-T_0(\epsilon))$.
On the same power domain,
\[
 \|B_p^a f\|_p\le C_{a,\epsilon}\|f\|_p+
     \int_0^\epsilon\|B_p^{1/2}T_0(v)\|_{p\to p}\,\dd v\,
                                 \|B_p^{a+1/2}f\|_p .
\]
The first bound follows by factoring through any integer power
above $a$. For the second, integrate \eqref{advm:analytic}
against $u^{-1/2}\dd u/\sqrt\pi$ at time $u+v$ to obtain
$C v^{-1/2}$. Choose $\epsilon$ so that $2CC_p'\sqrt\epsilon<1/2$.
Absorption gives a uniform bound by $C(\|F\|_p+\|U\|_p)$.
Take a weakly convergent subsequence of $B_p^{a+1/2}F_t$ as
$t\downarrow0$ and apply $B_p^{-a-1/2}$. The limit maps to $F$.
This proves the reverse inclusion and the norm bound.
\end{proof}

\passage{sub:5-5-3}

To compare the potential space with the successive graph at
order $n$, commute the scalar generator past $n-2$ derivatives.
The last commutator will initially be a functional on finite
tests. All its entries are available one order lower.

Fix an integer $n\ge4$. Put $r=n-3$ and take
\[
 F\in V^{n-1,p},\qquad B_pF\in V^{n-3,p}.
\]
For $1\le j\le r$ define the rank $j$ fields
\[
 \Delta_j(F)=\nabla^j B_pF-C_j\nabla^j F\in L^p(\nu;E_j).
\]
In particular $\Delta_1(F)=\mathcal R\,\widehat D F$.
On finite cylinder tensors $Z$ of rank $r+1$ put
\begin{align}
 \langle\Delta_{r+1}(F),Z\rangle
  &=\langle\Delta_r(F),\delta_{r,q}Z\rangle+
          \langle M_r\nabla^{r+1}F,Z\rangle\notag\\
  &\quad-\langle K_r\nabla^rF,d^{[r]}Z\rangle .
                                             \label{advm:recur}
\end{align}
We write $\Delta_{r+1}(F)\in L^p$ when this functional has an
$L^p(\nu;E_{r+1})$ representative. All pairings here are integrals
against $\nu$.

\begin{theorem}\label{advm:raise}
Any two of the following conditions imply the third.
\[
 F\in V^{n,p},\qquad B_pF\in V^{n-2,p},\qquad
 \Delta_{n-2}(F)\in L^p .
\]
When they hold,
\begin{align}
 \Delta_{n-2}(F)&=\nabla^{n-2}B_p F-C_{n-2}\nabla^{n-2}F,
                                                    \label{advm:defect}\\
 \|F\|_{V^{n,p}}&\le C\big(\|F\|_{V^{n-1,p}}+
         \|B_pF\|_{V^{n-2,p}}+\|\Delta_{n-2}(F)\|_p\big),\notag\\
 \|B_pF\|_{V^{n-2,p}}&\le C\big(\|B_pF\|_{V^{n-3,p}}+
         \|F\|_{V^{n,p}}+\|\Delta_{n-2}(F)\|_p\big).\notag
\end{align}
\end{theorem}
\begin{proof}
Fix a rank $j\ge0$. For $Y\in V_j^{1,p}$ the functional
\[
 Z\longmapsto b\langle Y,Z\rangle+\langle\nabla Y,\nabla Z\rangle
\]
on finite tensor tests has an $L^p$ representative $g$ precisely
when $Y\in V_j^{2,p}$, in which case $C_jY=g$.
Indeed it extends to $V_j^{1,q}$ by first-graph density.
Test with $Z=C_j^{-1}h$ at exponent $q$ to get
$\langle Y,h\rangle=\langle g,C_j^{-1}h\rangle$.
Theorem~\ref{advm:tensor} proves the assertion in both directions.

Formula \eqref{advm:formcomm} holds for $Y\in V_r^{2,p}$
against finite cylinder tests. To see this, approximate $C_rY$
in $L^p$ by bounded fields, apply $C_r^{-1}$, and use
Theorem~\ref{advm:tensor} and the bounds for $K_r,M_r$.
With $Y=\nabla^r F$ and $U=\nabla Y$ it gives
\begin{align*}
 \langle\nabla^r B_pF,\delta_{r,q}Z\rangle
 &=b\langle U,Z\rangle+\langle\nabla U,\nabla Z\rangle
                          +\langle\Delta_{r+1}(F),Z\rangle .
\end{align*}
Representability on the left is equivalent to
$B_pF\in V^{n-2,p}$ by Theorem~\ref{mey:domain}.
For the first two terms on the right together it is equivalent
to $U\in V_{r+1}^{2,p}$ by the preceding argument.
This proves the assertion and \eqref{advm:defect}. The estimates
follow from the two graph bounds of Theorem~\ref{advm:tensor}.
\end{proof}

Suppose the successive and potential spaces agree at orders
$n-3,n-2,n-1$, as they do for $n=4$. The two spaces at order $n$
then lie in the common lower domain used in \eqref{advm:recur}.
They agree exactly when that functional is represented in $L^p$
on their union. In fact on each space this test alone gives the
inclusion in the other, since $B_p^{-1}$ raises potential order
by two. Each resulting inclusion is continuous by the closed
graph theorem. At $n=4$ we have $r=1$ and
$\Delta_1(F)=\mathcal R\,\widehat D F$. Since
$M_1\nabla^2F\in L^p$, the remaining functional is
\begin{equation}\label{advm:fourtest}
 Z\longmapsto
 \langle\mathcal R\,\widehat D F,\delta_{1,q}Z\rangle
          -\langle K_1\widehat D F,d^{[1]}Z\rangle .
\end{equation}
More explicitly, $V^{4,p}=H_{\widehat A}^{4,p}$ if and only
if for each $F$ in their union there is a finite $C_F$ such that
the absolute value of \eqref{advm:fourtest} is at most
$C_F\|Z\|_q$ for all finite cylinder tensors $Z$ of rank two.
This tests the sum of the two terms. The bound on the individual
coefficients only gives a bound in the first graph norm of $Z$.

\passage{sub:5-5-4}

For the two cylinder closures of Section~\ref{ch:03} we can
settle the comparison at every order. The operator $\cD_{k,p}$
closes the single highest derivative. The norm of $W^{k,p}$
also contains all the lower derivatives. A two-derivative
interpolation estimate in consecutive ranks recovers those terms.

Fix $k\ge2$ and $1<p<\infty$.
\begin{theorem}\label{advm:all}
The highest derivative determines the joint graph,
\[
 \Dom\cD_{k,p}=W^{k,p},\qquad
 \|F\|_{k,p}\asymp_{k,p,b,\kappa}\|F\|_p+\|\cD_{k,p}F\|_p .
\]
For integers $0<j<k$ and $F\in V^{k,p}$,
\[
 \|\nabla^j F\|_p\le C\|F\|_p^{1-j/k}
                    \big(\|F\|_p+\|\nabla^k F\|_p\big)^{j/k}.
\]
\end{theorem}
\begin{proof}
For $Y\in V_r^{2,p}$ split the identity
\[
 C_r^{1/2}Y=\frac1{2\sqrt\pi}
   \int_0^\infty t^{-3/2}(Y-T_r(t)Y)\,\dd t
\]
at $\|Y\|_p/\|C_rY\|_p$ for $Y\ne0$. The identity follows
by integration by parts from the negative half power on $C_rY$.
The two bounds $t\|C_r Y\|_p$ and $2\|Y\|_p$ on the difference
give $\|C_r^{1/2}Y\|_p^2\le C\|Y\|_p\|C_rY\|_p$.
By Theorem~\ref{advm:tensor}, applied to $Y=\nabla^{j-1}F$,
the numbers $a_i=\|\nabla^iF\|_p$ therefore satisfy
\[
 a_j^2\le C a_{j-1}(a_{j-1}+a_j+a_{j+1})
      \le \tfrac12 a_j^2+C'(a_{j-1}^2+a_{j-1}a_{j+1})
                  \qquad(0<j<k).
\]
For $0<\epsilon\le1$ put $x_i=\epsilon^ia_i$.
It follows that for every $\eta>0$,
$x_j\le\eta x_{j+1}+C_\eta x_{j-1}$,
with constants uniform in $\epsilon$. Inductively
$x_j\le\eta x_{j+1}+C_{j,\eta}x_0$ for all $\eta>0$.
Indeed, use the first inequality with $\eta/2$ and the preceding
inductive bound with parameter $1/(2C_{\eta/2})$.
Iterating backwards gives $x_j\le C(x_0+x_k)$.
Take $\epsilon=(a_0/(a_0+a_k))^{1/k}$ for $a_0>0$.
If $a_0=0$ all derivatives vanish. For the graph identity
apply the bound at $\epsilon=1$ to differences of cylinders.
Every approximating sequence in the single graph is Cauchy in
the joint graph, proving both assertions.
\end{proof}

To apply two divergences successively, we need one derivative
of the first output. We obtain it by transposing the form identity
\eqref{advm:gaff}.

\begin{corollary}\label{advm:double}
If $U\in V_{r+1}^{2,p}$, then $\delta_{r,p}U\in V_r^{1,p}$ and
\[
 \|\delta_{r,p} U\|_{V_r^{1,p}}
 \le C\|U\|_{V_{r+1}^{2,p}} .
\]
In particular $V_2^{2,p}\subset\Dom I_{2,p}$ and
$\|I_{2,p}(U)\|_p\le C\|U\|_{V_2^{2,p}}$.
\end{corollary}
\begin{proof}
Write $\tau$ for exchange of the first two derivative slots.
Polarize \eqref{advm:gaff} against a finite cylinder tensor $Z$.
Since $\tau$ commutes with covariant differentiation on the
existing slots, \eqref{advm:div} gives
\[
 \langle\delta_{r,p}U,\delta_{r,q}Z\rangle
   =\langle\tau\nabla U,\nabla Z\rangle+\langle M_r U,Z\rangle
   =\langle\delta_{r+1,p}(\tau\nabla U)+M_r U,Z\rangle .
\]
The first equality extends by approximation in the first graph
using \eqref{advm:div} at $p,q$. Theorem~\ref{mey:domain} gives
\[
 \nabla\delta_{r,p}U=\delta_{r+1,p}(\tau\nabla U)+M_rU,\qquad
 \|\nabla\delta_{r,p}U\|_p
 \le C\big(\|\nabla U\|_{V_{r+2}^{1,p}}+\|U\|_p\big).
\]
For $U\in V_2^{2,p}$ this proves $\delta_{1,p}U\in V_1^{1,p}$.
Apply \eqref{advm:div} at $r=0$ and
Proposition~\ref{prop:iteration} to the two successive divergences.
\end{proof}

In \eqref{advm:div} the norm of $U$ contains the connection
on each of its value slots. For a field with a single slot we
shall now ask how much the estimate changes if only the scalar
coefficients are differentiated.
\section{Estimates for the divergence}\label{ch:06}

In Section~\ref{ch:05} we estimated the divergence of a field
$V$ in terms of $V$ and $\nabla V$. Suppose now that
$V=\sum_j G_j v_j$ in the full real Fourier frame $(v_j)$.
To estimate the divergence, is it enough to differentiate the
coefficients $G_j$? Denote this derivative by
$\cD_1 V=\sum_j \widehat D G_j\otimes v_j$ as in
Definition~\ref{new:coeff}. We shall prove the inequality
\[
 \|I_{1,p}(V)\|_p\le C_{p,\kappa}
 \big(\|V\|_{L^p(\nu;\HH)}+
      \|\cD_1 V\|_{L^p(\nu;\HH^{\otimes2})}\big),
 \qquad V\in W^{1,p}(\HH),
\]
for $1<p<\infty$. This gives the critical spatial exponent $3/2$. In each Fourier
term we shall compare the frequency of the field on the circle
with the frequency of its coefficient under rotation. When the
latter is small we use the scalar heat semigroup to decompose the
coefficient. We then consider differentiation of a divergence,
successive integration and changes of coordinates with random
parameters.

\subsection{Rotation and the first integral}\label{sec:6-1}
A constant field in a high Fourier mode illustrates the
difference between the two derivatives.

\passage{sub:6-1-1}
\label{mey:crit}

We write $\widehat D V=\cD_1V$ for the coefficient derivative.
Put $D_j=D_{v_j}$,
$\rho_j=\rho_{v_j}$ and $\Xi_j v=\nabla_{v_j}v$ for constant
vectors $v$ of finite Fourier support. On finite cylinder fields
$\nabla_j V=D_j V+\Xi_j V$.

\begin{example}\label{plus:cost}
In the complex Fourier frame let $u_n=l_n/\sqrt{\omega_n}$,
$n\ge2$, and take $V(h)=u_n$ for all $h$. By \eqref{eq:intro-conn},
\[
 \widehat D V=0,\qquad
 \nabla_{l_0}V=-\ii n(1+\omega_n^{-1})u_n .
\]
Thus $\|\nabla V\|_p\ge n$, whereas
$\|I_{1,p}(V)\|_p=\|\rho_{u_n}\|_p\le C_{p,\kappa}$ by
Proposition~\ref{prop:lp-score}.
\end{example}

Use $B=b+\widehat A$ and $B_1=b+L_1$ from
Section~\ref{sec:5-1} with $b=1+\|\mathcal R\|_\infty$.
Let $\Lambda_1$ denote the positive diagonal operator with
eigenvalues $\wt n=1+|n|$ on the Fourier modes of $\HH$.
Write $V_N$ for the
projection onto $N\le |n|<2N$, $N=1,2,4,\ldots$, and $V_0$
for the constant spatial mode. Let $S_N$ act on the scalar
coefficients by the multiplier $\zeta(d/N)$ in right rotation
weight $d$, with the cutoff of \eqref{eq:log-low-high}.
For $1<p<\infty$ put
\[
 V^{\rm hi}=V_0+\sum_N(I-S_N)V_N,\qquad
 V^{\rm lo}=\sum_N S_NV_N,\qquad
 r_p=\min(p,2).
\]
The superscripts refer to rotation frequency relative to $N$.
The zero spatial mode is included in $V^{\rm hi}$ by convention.
We first split a field with finitely many bands. Both cutoffs
will extend to bounded operators on $W^{1,p}(\HH)$.

\passage{sub:6-1-2}

To treat high rotation frequencies we shall use the inequality
$\|\Lambda_1 V^{\rm hi}\|_p\le C_p(\|V_0\|_p+\|D_{l_0}V\|_p)$.
We first compare the heat equation on covectors with the scalar
equation on the coefficients and locate the spatial derivative
that must be estimated.

Let $Z$ have finite spatial support and coefficients in
$\Dom\widehat A$. In $BZ$ the scalar operator acts on each
coefficient. In $\Lambda_1\widehat D Z$ the multiplier
acts on the value of $Z$ and leaves the derivative slot unchanged.

\begin{lemma}\label{mey:compare}
We have $Z\in\Dom B_1$ and
\begin{equation}\label{mey:diff}
 |(B_1-B)Z|\le C_\kappa
       (|\Lambda_1\widehat D Z|+|\Lambda_1^2 Z|)
                   \quad \nu\text{-almost surely}.
\end{equation}
\end{lemma}
\begin{proof}
By finite spatial support, scalar graph approximation and
$\sum_j|\Xi_j v|^2<\infty$ for finite Fourier vectors $v$, we have
$Z\in\Dom\nabla$. Expand the form of $B_1$ against finite cylinder fields. Metricity
and constancy of the connection matrices in this frame give
\begin{equation}\label{mey:expand}
 (B_1-B)Z=\mathcal R Z-2\sum_j\Xi_jD_j Z
                 +\sum_j\rho_j\Xi_j Z-\sum_j\Xi_j^2Z .
\end{equation}
For the first sum use the complex frame and the coefficients
$g(j,k)$ of \eqref{mey:g}. The real contraction over the two
modes of a frequency becomes the sum of the terms
$\Xi_{u_j}D_{u_{-j}}$ over its two signed frequencies, with
$\Xi_{u_j}v=\nabla_{u_j}v$ on constant fields. The row bound
\[
 \sup_m\sum_{j+k=m}g(j,k)^2/\wt k^2
         \le C\sum_j\wt j^{-3}<\infty
\]
gives the first term of \eqref{mey:diff} by Cauchy--Schwarz
in each row and summation. In the second sum the matrix after
division by $\wt k^2$ in column $k$ is dominated by
$C_\kappa/(\wt{m-k}\wt k)$, since the unit scores have bound
$C_\kappa\wt j^{1/2}$. The matrix is Hilbert--Schmidt.
The negative of the last sum, taken in real mode pairs, is
diagonal with entries $\sum_j g(j,k)^2\le C\wt k^2$.
The series therefore represent $L^2$ fields. The form identity
on the core proves the domain assertion and \eqref{mey:diff}.
\end{proof}

We use a uniform bound for scalar heat operators acting at
different times. If $X(t)$ is a field depending on $t>0$,
denote by $\|X\|_{p,2}$ the $L^p(\nu)$ norm of
$(\int_0^\infty |X(t)|^2\,\dd t)^{1/2}$.

\begin{lemma}\label{mey:vec}
For $1<p<\infty$ and Hilbert-valued inputs,
\[
 \|e^{-tB}X(t)\|_{p,2}\le C_p\|X\|_{p,2},\qquad
 \|\widehat D e^{-tB} f\|_{p,2}\le C_p\|f\|_p .
\]
\end{lemma}
\begin{proof}
Fix $a>0$. Take a stationary reversible Markov chain
$(H_j)_{0\le j\le m}$ with transition $\widehat P_{a/2}$ and
initial law $\nu$, and denote expectation for this chain by $\E$.
We use the evaluation sigma-field before completion.
To obtain the kernel, identify the state space by a measurable isomorphism with a
Borel subset of $[0,1]$. This is possible because the metric
$d_\infty(h,k)+d_\infty(h^{-1},k^{-1})$ is complete and separable.
Apply the transition operator to indicators of rational initial
intervals. Positivity, preservation of constants and monotone
convergence give distribution functions after right-continuous
extension, outside a common null set. Invariance of $\nu$ puts
their mass on the state space almost surely. Reversibility gives
\[
 \widehat P_{ja/2}g(H_j)=\E[g(H_0)\mid H_j,\ldots,H_m],\qquad
 \widehat P_{ja}g(H_0)=\E[\widehat P_{ja/2}g(H_j)\mid H_0].
\]
Conditional Jensen and the reverse martingale maximal inequality
give, uniformly in $a,m$,
\[
 \left\|\max_{0\le j\le m}|\widehat P_{ja}g|\right\|_r
 \le \frac{r}{r-1}\|g\|_r,\qquad 1<r<\infty .
\]
For $g\ge0$ let $g^*$ denote the supremum over all nonnegative
dyadic times. The estimate passes to $g^*$ by monotone convergence,
and $\widehat P_tg\le g^*$ for each $t$ by strong continuity.

For $p>2$ take $g\ge0$ of norm one in $L^{(p/2)'}$. Jensen and
symmetry give
\[
 \int_0^\infty\E_\nu[g|e^{-tB}X(t)|^2]\,\dd t
 \le\int_0^\infty\E_\nu[(\widehat P_t g)|X(t)|^2]\,\dd t
 \le\|g^*\|_{(p/2)'}\|X\|_{p,2}^2 .
\]
One may first use stepwise dyadic times converging
to $t$, then pass by strong continuity on finite time intervals
and density of simple inputs. For $p=2$ integrate contraction
and for $p<2$ use self-adjointness and duality.
For the second assertion write
\[
 \widehat D e^{-tB} f=(\widehat D B^{-1/2}) B^{1/2} e^{-tB} f .
\]
Use Theorems~\ref{mey:riesz} and \ref{mey:domain} with the extra time Hilbert factor
and Lemma~\ref{mey:sq} at $\gamma=1/2$. For Hilbert-valued
$f$, the latter estimate follows by applying the scalar bound
to finite random signed sums of its components. Khintchine's
inequalities apply in $L^2(\dd t)$ on the output side.
\end{proof}

\begin{proposition}\label{mey:spatial}
If $V\in W^{1,p}(\HH)$ and $\Lambda_1 V\in L^p(\nu;\HH)$, then
\begin{equation}\label{mey:shift}
 V\in\Dom I_{1,p},\qquad
 \|I_{1,p}(V)\|_p
       \le C_{p,\kappa}(\|\widehat D V\|_p+\|\Lambda_1 V\|_p).
\end{equation}
\end{proposition}
\begin{proof}
Take finite cylinder fields and cylinder tests $f$. Set
\[
 Y_t=\widehat D e^{-tB}f=e^{-tB_1}\widehat D f,\qquad
 Z_t=e^{-t\Lambda_1^2} e^{-tB}V .
\]
The two generators of $Z_t$ commute since one acts on the
spatial slot and the other on the coefficients.
Differentiate $\langle Y_t,Z_t\rangle_2$ and use
Lemma~\ref{mey:compare} for $t>0$. The endpoint values at zero
and infinity give
\[
 \langle f,I_{1,p}(V)\rangle
   =\int_0^\infty
     \langle Y_t,(B_1+B+\Lambda_1^2) Z_t\rangle_2\,\dd t .
\]
Indeed $Y_t\to\widehat D f$, $Z_t\to V$ in $L^2$ as $t\downarrow0$,
and both tend to zero as $t\to\infty$. To bound the integral
use Lemmas~\ref{mey:sq} and \ref{mey:vec},
\begin{align*}
 \|Y_t\|_{q,2}&\le C_q\|f\|_q,\qquad q=p/(p-1),\\
 \|BZ_t\|_{p,2}
  &\le \|B^{1/2}e^{-tB}B^{1/2}V\|_{p,2}
    \le C_p\|B^{1/2}V\|_p ,\\
 \|\Lambda_1\widehat D Z_t\|_{p,2}
  &\le\|\widehat D e^{-tB}\Lambda_1 V\|_{p,2}
    \le C_p\|\Lambda_1V\|_p,\\
 \|\Lambda_1^2 Z_t\|_{p,2}
  &\le C_p\|\Lambda_1 e^{-t\Lambda_1^2}\Lambda_1 V\|_{p,2}
     =2^{-1/2} C_p\|\Lambda_1V\|_p .
\end{align*}
Apply \eqref{mey:diff}, Cauchy--Schwarz in time and
Theorem~\ref{mey:riesz}. This proves \eqref{mey:shift} on the
core. Truncate the spatial slot first, approximate the remaining
coefficients in the scalar graph and use closedness.
\end{proof}

\begin{remark}\label{plus:costbound}
The same spatial loss can be seen directly from the form
estimate \eqref{advm:div}. For a finite field $V$ with spatial
components $z_n$ in the complex unit frame, orthogonality of
the shifts and \eqref{mey:g} give
\[
 \sum_j|\Xi_j V|^2
 =\sum_n |z_n|^2\sum_j g(j,n)^2
 \le C|\Lambda_1 V|^2.
\]
Consequently $\|\nabla V\|_p\le\|\widehat D V\|_p+
C\|\Lambda_1 V\|_p$. Example~\ref{plus:cost} shows why this
comparison alone cannot yield the required estimate.
\end{remark}

\passage{sub:6-1-3}

For $H^{3/2,\alpha}$ use the logarithmic weights of
\eqref{eq:log-general}. We first obtain a bound with an
$\ell^{r_p}$ sum of the spatial bands.

\Needspace{6\baselineskip}
\begin{theorem}\label{mey:critmain}
For $V\in W^{1,p}(\HH)$,
\begin{equation}\label{mey:high}
 V^{\rm hi}\in\Dom I_{1,p},\qquad
 \|I_{1,p}(V^{\rm hi})\|_p\le C_{p,\kappa}\|V\|_{1,p;\HH}.
\end{equation}
For a finite sum of bands,
\begin{align}
 \|I_{1,p}(V)\|_p
   &\le C_{p,\kappa}
       \left(\|V_0\|_{1,p;\HH}^{r_p}+
                  \sum_N\|V_N\|_{1,p;\HH}^{r_p}\right)^{1/r_p}.
                        \label{mey:besov}
\end{align}
This extends to the completion for the indicated norm.
In particular
\begin{equation}\label{mey:log}
 \|I_{1,p}(V)\|_p\le C_{p,\alpha,\kappa}
      \|V\|_{1,p;H^{3/2,\alpha}},\qquad
       \alpha>|1/p-1/2| .
\end{equation}
\end{theorem}
\begin{proof}
\emph{The high rotation part.} The simultaneous cutoffs $S_N$
are bounded in the first
coefficient graph by the vector maximal argument following
\eqref{eq:low-vector}. In fact rotations act isometrically on
the derivative slot, so the norm of each derivative of order
zero or one is bounded by the circular maximal function of the
corresponding input norm. Apply \cite{FSt} on each rotation
orbit. For $Z=\partial_0$, the analogous bound is
\begin{equation}\label{mey:angular}
 \left\|\left(\sum_N N^2|(I-S_N)V_N|^2\right)^{1/2}\right\|_p
       \le C_p\|ZV\|_p .
\end{equation}
Indeed, apply the multiplier $(1-\zeta(\xi))/(\ii\xi)$ at
$\xi=d/N$ to $ZV_N$. Split this multiplier into smooth annuli
$|\xi|\asymp2^j$ starting at a fixed positive radius.
The rescaled symbol and its first two derivatives are
$O(2^{-j})$ on a fixed annulus. Periodizing the resulting
kernels gives a maximal function bound $C2^{-j}$ on each
piece. Sum over $j$ and use \cite{FSt} again.
By orthogonality,
\[
 |\Lambda_1 V^{\rm hi}|^2\le|V_0|^2+
                       4\sum_N N^2|(I-S_N)V_N|^2 .
\]
Since $|ZV|\le|\widehat DV|$, \eqref{mey:angular} and
Proposition~\ref{mey:spatial} give \eqref{mey:high}.

\emph{The low rotation part.} The output rotation frequencies lie in
$[N/2,5N/2]$ in absolute value. Equations~\eqref{eq:log-square}
and \eqref{eq:bump-band} give
\begin{align*}
 \|I_{1,p}(V^{\rm lo})\|_p
 &\le C_p\left\|\left(\sum_N|I_{1,p}(S_NV_N)|^2\right)^{1/2}\right\|_p\\
 &\le C_{p,\kappa}
             \left(\sum_N\|V_N\|_{1,p;\HH}^{r_p}\right)^{1/r_p}.
\end{align*}
For $p\ge2$ the second step uses Minkowski in $L^{p/2}$,
and for $p<2$ it uses subadditivity of the power $p/2$.
The formula first applies by approximation of the rotation
multipliers in the graph on finite bands. Combine with
\eqref{mey:high}, observing that the right side of
\eqref{mey:besov} controls the first coefficient graph.
For $a=\max(p,2)$ the weighted $\ell^a$ norm of the band norms
with weights $(1+\log N)^\alpha$ is bounded by
$C_\alpha\|V\|_{1,p;H^{3/2,\alpha}}$ as in \eqref{eq:log-general}.
For $p\ne2$ put $1/d=1/r_p-1/a=|1/p-1/2|$.
H\"older on the dyadic index costs the factor
$(\sum_N(1+\log N)^{-\alpha d})^{1/d}$, finite for $\alpha>1/d$. For $p=2$, $r_p=a$ and the unweighted
square sum already suffices. This gives \eqref{mey:log}.
\end{proof}

\begin{corollary}\label{mey:reduction}
The bound $\|I_{1,p}V\|_p\le C\|V\|_{1,p;\HH}$ on
$W^{1,p}(\HH)$ is equivalent to
\begin{equation}\label{mey:remaining}
 \left\|\left(\sum_N|I_{1,p}(S_NV_N)|^2\right)^{1/2}\right\|_p
       \le C'\|V\|_{1,p;\HH}
\end{equation}
uniformly on finite cylinder fields.
\end{corollary}
\begin{proof}
Sufficiency follows from \eqref{mey:high} and the first
inequality in the preceding proof. Conversely randomize
$\sum_N\varepsilon_N S_NV_N$ by independent signs.
Its graph norm is independent of the signs by orthogonality
of the spatial bands and bounded by $C_p\|V\|_{1,p;\HH}$.
Indeed the same band projections act on the value slot of the
coefficient derivative. By Khintchine's inequalities,
\[
 \left\|\left(\sum_N|I_{1,p}(S_NV_N)|^2\right)^{1/2}\right\|_p^p
 \le C_p\E_\varepsilon\left\|I_{1,p}
       \left(\sum_N\varepsilon_NS_NV_N\right)\right\|_p^p
 \le C'_p\|V\|_{1,p;\HH}^p .
\]
\end{proof}

Lemma~\ref{lem:end-first} settles $p=2$. For the other
exponents we shall bound the square function of the uncut band
integrals. Applying that bound to $(S_NV_N)_N$ will give
\eqref{mey:remaining}.

\subsection{The endpoint below exponent two}\label{sec:6-2}
For $1<p<2$ decompose each coefficient into successive heat
differences. At the $j$th step multiply the square of the partial
sum of the integrals by a decreasing weight $w_j$. Summation by
parts then produces a positive term with coefficient
$w_{j-1}-w_j$. It will absorb the error from differentiating $w_j$.

\passage{sub:6-2-1}
\label{endpoint:ch}

Retain the operators $B,B_1$ and the spatial bands $V_N$ of
Section~\ref{sec:6-1}. We prove the estimates for real fields and
extend them by complexification. The spatial slots are fixed
when we differentiate coefficients. The second derivative of
each coefficient is its covariant Hessian.

We first treat a finite sequence of fields. Its terms will
later be chosen as heat differences. Put $1<p<2$, $a=2-p$ and
choose $0<r<1$ so that
$a<\sqrt{1-r}$. Consider a finite sequence of fields $U_j$ of
finite spatial support at times $0<t_j\le1$,
$t_{j+1}\le r t_j$ for $0\le j<m$.
Initially take coefficients in $\Dom B$ with
$U_j,\widehat D U_j$ bounded and $BU_j\in\Dom\widehat D$.
Put $F_j=\widehat D U_j$, $H_j=\nabla F_j$. The resolvent
identity in Lemma~\ref{lem:heat} gives
$F_j\in\Dom B_1$ and $B_1 F_j=\widehat D B U_j$.
For $\varepsilon>0$ define
\begin{align*}
 R_j^2&=t_j^{-1}|U_j|^2+|F_j|^2,&
 Q_j^2&=\varepsilon^2+\sum_{i=0}^j R_i^2,&
 w_j&=Q_j^{-a},\\
 Q&=Q_m,&
 L^2&=\sum_j t_j^2|\widehat D B U_j|^2,&
 K&=\E_\nu(Q^p+L^p).
\end{align*}
The norms include all coefficient indices. In particular the
weights are common to all spatial bands.

\begin{lemma}\label{endpoint:hess}
Uniformly in the number of heat times, the spatial support
and $\varepsilon>0$,
\[
 \sum_j\E_\nu w_j
   \big(R_j^2+t_j|H_j|^2+t_j|\widehat D Q_j|^2\big)
 \le C_{p,r}K .
\]
\end{lemma}
\begin{proof}
For $0<d<2$, integration of $x^{-d/2}$ between consecutive
squared radii gives
\begin{equation}\label{endpoint:power}
 \sum_j Q_j^{-d}R_j^2\le \frac{2}{2-d} Q^{2-d}.
\end{equation}
By the metric chain rule, as in Lemma~\ref{lem:heat},
\[
 |\widehat D Q_j|^2\le
             \sum_{i\le j}(t_i^{-1}|F_i|^2+|H_i|^2).
\]
Denote the two weighted energies by
\[
 E_H=\sum_j\E_\nu w_j t_j|H_j|^2,\qquad
 E_Q=\sum_j\E_\nu w_j t_j|\widehat D Q_j|^2 .
\]
Since $w_j\le w_i$ and $t_j\le r^{j-i}t_i$ for $j\ge i$,
\[
 E_Q\le (1-r)^{-1}\big(E_H+C_p K\big).
\]
Test $B_1 F_j=\widehat D B U_j$ with $t_jw_j F_j$.
The test belongs to the form domain by boundedness, the positive
regularization and the metric product rule. Since
$b+\mathcal R\ge I$ and $|F_j|\le Q_j$, we obtain
\[
 E_H\le
 \E_\nu L\left(\sum_j Q_j^{-2a}R_j^2\right)^{1/2}
             +a\sqrt{E_H E_Q}
 \le C_p K+\frac{a}{\sqrt{1-r}}\sqrt{E_H(E_H+C_p K)} .
\]
Indeed \eqref{endpoint:power} with $d=2a<2$ and H\"older give
\[
 \E_\nu L\left(\sum_j Q_j^{-2a}R_j^2\right)^{1/2}
 \le C_p\E_\nu[LQ^{p-1}]\le C_p K .
\]
Since $a/\sqrt{1-r}<1$, use $\sqrt{u(u+v)}\le u+v/2$ and absorb
the resulting multiple of $E_H$. Apply \eqref{endpoint:power}
once more with $d=a$.
\end{proof}

\passage{sub:6-2-2}

Use the grids of Lemma~\ref{lem:bump-frame}, with one shift per
band, the same at every heat time. Averages over any finite family
of shifts use the product of the normalized circle measures. Write $U_{j,N}$ for the projection of $U_j$ to band $N$.
Let $G_{j,N}$ be its vector of synthesis coefficients as in
Proposition~\ref{prop:bump-band}. Use $X_N$, $\delta_N^{\rm loc}$
of Section~\ref{sec:4-5} and set
\[
 Y_{j,N}=\delta_N^{\rm loc}G_{j,N},\qquad
 Y_j=(Y_{j,N})_N,\qquad
 M_j^2=\sum_N |X_NY_{j,N}|^2.
\]
Only the derivatives within the same grid occur in $M_j$.
Write $G_j=(G_{j,N})_N$. By discrete Parseval, the two grid bounds
\eqref{eq:low-bessel}--\eqref{eq:low-connection} and the formula
for the Hessian,
\begin{align}
 |G_j|^2&\le C|U_j|^2,\qquad
 \sum_N|X_N G_{j,N}|^2\le C|F_j|^2,\notag\\
 \sum_N |X_N X_NG_{j,N}|^2
     &\le C(|H_j|^2+|F_j|^2).
 \label{endpoint:grid}
\end{align}
In fact, for any scalar coefficient $f$ here,
\[
 X_{N,k}X_{N,l}f
  =(\nabla\widehat D f)(u_{N,k},u_{N,l})+
    \langle\widehat D f,\nabla_{u_{N,k}}u_{N,l}\rangle .
\]
Apply \eqref{eq:low-bessel} in the two slots of the first term
and \eqref{eq:low-connection} in the last. At fixed $N$ we thus
obtain an upper bound
$C(|\nabla\widehat D U_{j,N}|^2+|\widehat D U_{j,N}|^2)$
for $|X_N X_NG_{j,N}|^2$. The band projections act on the
coefficient factor, so their squares sum by orthogonality.

\begin{lemma}\label{endpoint:local}
Uniformly in the grid shifts,
\[
 \sum_j\E_\nu w_j\big(|Y_j|^2+t_j M_j^2\big)
       \le C_{p,r,\kappa} K .
\]
\end{lemma}
\begin{proof}
For a grid array $U$ write
\[
 \sqrt{w_j}\,\delta_N^{\rm loc}U
 =\delta_N^{\rm loc}(\sqrt{w_j}\,U)
       +\langle X_N\sqrt{w_j},U\rangle .
\]
The $L^2$ estimate \eqref{eq:low-orbit} and the product rule give
\[
 \E_\nu w_j|\delta_N^{\rm loc}U|^2
 \le C_\kappa\E_\nu w_j
 \left(|U|^2+|X_NU|^2+
        Q_j^{-2}|\widehat D Q_j|^2 |U|^2\right).
\]
Here $|X_N\sqrt{w_j}|\le C\sqrt{w_j}|\widehat D Q_j|/Q_j$.
Take $U=G_{j,N}$ and then $U=\sqrt{t_j}\,X_N G_{j,N}$,
contracting in the original synthesis index. Commuting within
the grid gives
\[
 X_{N,k}Y_{j,N}
   =\sum_i(X_{N,k}\rho_{u_{N,i}})G_{j,N,i}
       +\delta_N^{\rm loc}\big((X_{N,k}G_{j,N,i})_i\big).
\]
The score matrix has uniformly bounded operator norm by
Lemma~\ref{lem:bump-frame}. For each fixed grid its scores
belong to $W^{1,q}$ for all finite $q>1$. Indeed
\eqref{mey:poly} and the stress estimate give
$\|\widehat D\rho_{l_n}\|_\infty\le C_\kappa\wt n^3$,
and the Fourier coefficients of each grid direction decrease
faster than every inverse power. Thus the product derivatives
used here agree with the weak score derivatives on the grid.
Summing \eqref{endpoint:grid}, the factor multiplying
$Q_j^{-2}|\widehat D Q_j|^2$ is bounded by
$C(|U_j|^2+t_j|F_j|^2)\le Ct_jQ_j^2$.
Apply Lemma~\ref{endpoint:hess}.

We justify the use of the differentiated array. Contract
$F_j$ against a fixed smooth direction $v$. By \eqref{mey:g}, $\sum_l|\Xi_l v|^2<\infty$. Approximation
of $F_j$ in the covector graph therefore gives
\[
 \widehat D\langle F_j,v\rangle
   =\big(\langle\nabla_l F_j,v\rangle+
                         \langle F_j,\Xi_l v\rangle\big)_l
                         \quad\text{in }L^2 .
\]
This proves the second directional derivative formula used in
\eqref{endpoint:grid}. Its skew part vanishes on the commuting
grid because the Hessian is symmetric. For fixed grids the
weights, $G_{j,N}$ and $X_NG_{j,N}$ are bounded. Thus
$\sqrt{w_j}G_{j,N}$ and $\sqrt{t_jw_j}\,X_NG_{j,N}$ belong
to the first coefficient graph by the bounded product rule.
Cylinder approximation in that graph justifies both applications
of \eqref{eq:low-orbit}.
\end{proof}

The estimates so far control each heat piece separately. We
now sum the integrals before taking their norm.

\begin{proposition}\label{endpoint:telescope}
For the finite sequence $U_0,\ldots,U_m$,
\[
 \left\|\left(\sum_N\left|
             \sum_j I_{1,p}(U_{j,N})\right|^2\right)^{1/2}\right\|_p
 \le C_{p,r,\kappa} K^{1/p}.
\]
\end{proposition}
\begin{proof}
Set $Z_j=\sum_{i=0}^jY_i$, $Z_{-1}=0$ and $w_{-1}=\varepsilon^{-a}$.
Summation by parts gives
\begin{align*}
 &\E_\nu w_m|Z_m|^2+
   \sum_j\E_\nu (w_{j-1}-w_j)|Z_{j-1}|^2\\
 &\qquad=\sum_j\E_\nu w_j|Y_j|^2+
        2\sum_{j,N}\E_\nu\langle G_{j,N},X_N(w_j Z_{j-1,N})\rangle .
\end{align*}
Indeed
\[
 \sum_jw_j(|Z_j|^2-|Z_{j-1}|^2)
 =w_m|Z_m|^2+\sum_j(w_{j-1}-w_j)|Z_{j-1}|^2
\]
and $|Z_j|^2-|Z_{j-1}|^2=|Y_j|^2+2\langle Y_j,Z_{j-1}\rangle$.
For fixed grids $Y_{i,N}$ is bounded and in $W^{1,2}$ by the
contraction and score estimates in Lemma~\ref{endpoint:local}.
Thus $w_jZ_{j-1,N}\in W^{1,2}$ and the transposition follows by
first graph approximation.
When the derivative falls on $Z_{j-1,N}$ the absolute contribution
is at most
\[
 C\sum_{i<j}r^{(j-i)/2}\E_\nu
           \big[(\sqrt{w_j}R_j)(\sqrt{w_i t_i}M_i)\big]
 \le C_{p,r,\kappa}K
\]
by Cauchy--Schwarz at fixed $j-i$ and
Lemmas~\ref{endpoint:hess} and \ref{endpoint:local}. Here we used
$w_j\le w_i$ and $\sqrt{t_j/t_i}\le r^{(j-i)/2}$.
For the derivative on the weight use
\[
 w_{j-1}-w_j\ge \tfrac a2 w_j R_j^2/Q_j^2,\qquad
 |X_N w_j|\le Ca w_j |\widehat D Q_j|/Q_j .
\]
Since $|G_j|\le C\sqrt{t_j}R_j$, the sum of the absolute
contributions is bounded by
\begin{align*}
 &Ca\sum_j\E_\nu
 \left[\frac{\sqrt{w_j}R_j}{Q_j}|Z_{j-1}|
                 \sqrt{w_jt_j}|\widehat D Q_j|\right]\\
 &\qquad\le\tfrac12\sum_j\E_\nu(w_{j-1}-w_j)|Z_{j-1}|^2+
      C_p\sum_j\E_\nu w_j t_j|\widehat D Q_j|^2 .
\end{align*}
Absorb the first sum and use Lemma~\ref{endpoint:hess} again.
Finally,
\[
 \E_\nu |Z_m|^p
 \le (\E_\nu w_m|Z_m|^2)^{p/2}(\E_\nu Q^p)^{1-p/2}
 \le C_{p,r,\kappa} K .
\]
Let $\E_{\rm sh}$ denote averaging over the independent shifts.
By Proposition~\ref{prop:bump-band} and first graph approximation,
\[
 \E_{\rm sh}Z_{m,N}=\sum_{j=0}^m I_{1,p}(U_{j,N}),\qquad
 \E_\nu|\E_{\rm sh}Z_m|^p\le \E_{\rm sh}\E_\nu |Z_m|^p .
\]
The bound for fixed shifts is uniform, proving the assertion.
\end{proof}

\passage{sub:6-2-3}

Take $V\in W^{1,p}(\HH)$ with $1<p\le2$.

\Needspace{6\baselineskip}
\begin{theorem}\label{endpoint:below}
We have $V\in\Dom I_{1,p}$ and
\begin{align}
 \|I_{1,p}V\|_p+
 \left\|\left(\sum_N|I_{1,p}V_N|^2\right)^{1/2}\right\|_p
 &\le C_{p,\kappa}\|V\|_{1,p;\HH}.\label{endpoint:first}
\end{align}
\end{theorem}
\begin{proof}
The Hilbert case follows by applying Lemma~\ref{lem:end-first}
both to $V$ and to its individual bands. Let $1<p<2$ and start
with a finite cylinder field $V$. Write $f=B^{1/2}V$ and set
\[
 t_j=r^j,\qquad
 U_0=e^{-B}V,\qquad
 U_j=(e^{-t_jB}-e^{-t_{j-1}B})V\quad(j\ge1).
\]
At positive times the spectral theorem gives
$BU_j\in\Dom\widehat D$. The scalar heat contraction and
\eqref{eq:reverse-heat} bound $U_j$ and $\widehat D U_j$ for each
fixed $j$. Thus the preceding estimates apply. We have
\begin{align*}
 \left\|\left(\sum_{j\ge0}
      (t_j^{-1}|U_j|^2+|\widehat D U_j|^2+
               t_j^2|\widehat D B U_j|^2)\right)^{1/2}\right\|_p
 \le C_{p,r}\|f\|_p .
\end{align*}
Indeed, for $j\ge1$ put $\psi(z)=e^{-z}-e^{-z/r}$.
Use the multipliers $z^{-1/2}\psi(z),\psi(z),z\psi(z)$ at
$t_j B$ on $f$, followed for the last two by the Hilbert-valued
transform $\widehat D B^{-1/2}$ of Theorem~\ref{mey:riesz}.
Signed sums are uniformly bounded on any fixed smaller sector of
the right half-plane, by geometric decay at zero and exponential
decay at infinity. Apply the holomorphic calculus as in
Lemma~\ref{mey:sq} and randomize. At $j=0$ use the bounded
potential $B^{-1/2}$ and the heat estimates.

In particular $K\le C_{p,r}(\varepsilon^p+\|f\|_p^p)$,
independently of $m$. Since $\sum_{j=0}^m U_j=e^{-t_m B}V$,
the partial sums converge to $V$ in the first coefficient graph by Theorems~\ref{mey:riesz} and \ref{mey:domain} and
strong continuity on $L^p$.
Apply Proposition~\ref{endpoint:telescope} to these heat pieces,
let $\varepsilon\downarrow0$ and pass to the limit by
Proposition~\ref{prop:bump-band} on each of the finitely many
bands. This proves the square function bound in
\eqref{endpoint:first}. Applying it to the bounded simultaneous
cutoffs $S_N V_N$ gives \eqref{mey:remaining}, hence the scalar
estimate by Corollary~\ref{mey:reduction}. The cutoffs are limits
in the first graph of sums of rotated cylinders. Approximation
and closedness of $I_{1,p}$ prove both claims on the completion.
\end{proof}

\subsection{The endpoint above exponent two}\label{sec:6-3}
For $p>2$ the weight $Q_j^{p-2}$ increases, reversing the sign
in the summation by parts. We shall raise the partial sums to
the power $\ell=2p$ and pair them with a decreasing weight.
To control the derivatives of that weight we first need an
estimate for a Hessian multiplied by a function of the welding.

\passage{sub:6-3-1}
\label{epfour:ch}

Fix $2<p<\infty$. Let $r>2$ and write $d=d_1$ for the closed exterior derivative
on full one-forms of Proposition~\ref{advm:scalar}. Write $C_1=b+\nabla^*\nabla$ on full covectors,
as in Section~\ref{sec:5-4}. In the next estimate $w$ is positive,
bounded above and away from zero with bounded full gradient.
Let $v\in\Dom B$ in $L^2$ with $v,\widehat Dv,Bv$ bounded. Finite Hilbert factors are allowed, with the
connection acting only on the differential slot.

\begin{lemma}\label{epfour:hess}
The weighted Hessian satisfies
\[
 \|w\nabla\widehat Dv\|_r
 \le C_{r,\kappa}\left(
 \|w Bv\|_r+\|wv\|_r+
 \|(w+|\widehat D w|)|\widehat Dv|\|_r\right).
\]
\end{lemma}
\begin{proof}
Since $v\in\Dom B$, we have $\widehat Dv\in\Dom\widehat\delta$
and $\widehat\delta\widehat Dv=(B-b)v$.
Proposition~\ref{advm:scalar} gives $d\widehat Dv=0$ and
$\widehat Dv\in\Dom\nabla$ in $L^2$.
For a finite cylinder field $Y$, approximate $w$ in the scalar
graph to obtain
\[
 \nabla(wY)=\widehat D w\otimes Y+w\nabla Y .
\]
Since $w$ and $\widehat D w$ are bounded, multiplication by $w$
extends continuously to the first covector graph. Thus
$U=w\widehat Dv$ lies in that graph and satisfies
\[
 \widehat\delta U=w(B-b)v-\langle\widehat D w,\widehat Dv\rangle,
 \qquad dU=\widehat D w\wedge\widehat D v .
\]
The divergence formula follows by testing against scalar cylinders.
For bounded $g$ put
$Z=C_1^{-1/2}g$. The polarized identity in Lemma~\ref{lem:heat}
gives
\begin{align*}
 \langle C_1^{1/2}U,g\rangle_2
 &=\langle(b-\mathcal R)U,Z\rangle_2
   +\langle\widehat\delta U,\widehat\delta Z\rangle_2
   +\langle dU,dZ\rangle_2 .
\end{align*}
The $L^{r/(r-1)}$ norms of $Z,\widehat\delta Z,dZ$ are bounded
by $C_{r,\kappa}\|g\|_{r/(r-1)}$. Use the potential bound, the divergence
estimate at rank zero and the gradient estimate at rank one of
Lemma~\ref{advm:riesz}, together with $|dZ|\le\sqrt2|\nabla Z|$.
By duality,
\[
 \|C_1^{1/2}U\|_r\le C_{r,\kappa}
   (\|U\|_r+\|\widehat\delta U\|_r+\|dU\|_r).
\]
The representing function agrees with the spectral $L^2$ value by
testing on bounded $g$. Applying the same lemma to
$U=C_1^{-1/2}C_1^{1/2}U$ using consistency of the negative powers gives
\[
 \|\nabla U\|_r\le C_{r,\kappa}
   (\|U\|_r+\|\widehat\delta U\|_r+\|dU\|_r).
\]
All tensor estimates extend componentwise by random signs and
Khintchine's inequalities. Subtract $\widehat D w\otimes\widehat Dv$.
\end{proof}

\passage{sub:6-3-2}

We shall estimate the grid integrals in $L^{2p}$ and their
grid derivatives in $L^p$. Set
\[
 \ell=2p,\qquad\beta=2/\ell,\qquad\gamma=(p-2)/(\ell-2).
\]
Choose parameters satisfying
\[
 \max(\beta,\gamma)<\xi<1/2,\qquad
 \theta=2^{-1/\xi},\qquad 0<\eta<1,\qquad
 \sigma=2^{-1/2}\theta^{-\gamma/2}
                      \eta^{-(1-2/\ell)/2}<1 .
\]
Indeed $\lim_{\eta\uparrow1}\sigma=2^{(\gamma/\xi-1)/2}<1$.
Constants below may depend on these choices.

We begin with $f=(I+\delta B)^{-1}f^0$, where $\delta>0$ and
$f^0$ is bounded with finite spatial support. Then both $f$ and
$Bf=\delta^{-1}(f^0-f)$ are bounded by the scalar resolvent
formula. Put $V=B^{-1/2}f$ and $t_j=2^{-j}$ for
$0\le j\le m$. Use the heat differences
\[
 U_j=e^{-t_jB}V-{\bf1}_{j>0}e^{-2t_jB}V
      =\sqrt{t_j}e^{-t_jB/2}f_j .
\]
Here $f_j$ is the result of applying
$z^{-1/2}(e^{-z/2}-{\bf1}_{j>0}e^{-3z/2})$ at $z=t_jB$ to $f$.
Set $g_j=t_j B f_j$. All these inputs are bounded, using
$B^{-1/2}$ on $f,Bf$ for each fixed $j$. For $j\ge1$ the two
multipliers decay at zero as $O(|z|^{1/2})$ and $O(|z|^{3/2})$
and exponentially at infinity on each smaller sector. Apply the
signed multiplier bound as in the proof of Theorem~\ref{endpoint:below}.
At $j=0$ use $f_0=B^{-1/2}e^{-B/2}f$ and
$g_0=B^{1/2}e^{-B/2}f$, bounded in $L^p$ by the potential
estimate and holomorphic calculus. This gives
\[
 \left\|\left(\sum_j(|f_j|^2+|g_j|^2)\right)^{1/2}\right\|_p
       \le C_p\|f\|_p .
\]

Take a finite nonempty family of dyadic bands containing all
nonzero frequencies of $f$. Write $U_{j,N},f_{j,N},g_{j,N}$
for the respective projections onto band $N$, and set
$k_{j,N}=|f_{j,N}|+|g_{j,N}|$. Choose $\epsilon_{j,N}>0$ with
$\sum_{j,N}\epsilon_{j,N}^2=\epsilon^2$. The radius $R_{j,N}$ controls the field, and $L_{j,N}$ also
controls derivatives after interpolation. In the common radius
$Q_j$ the later times in the list enter with geometrically
decreasing weights. Set
\begin{align*}
 R_{j,N}&=\epsilon_{j,N}+\widehat P_{t_j/2}k_{j,N},&
 L_{j,N}&=\epsilon_{j,N}+
              \big(\widehat P_{t_j/2}(k_{j,N}^2)\big)^{1/2},\\
 Q_j^2&=\sum_{N,i}\theta^{(i-j)_+}R_{i,N}^2,&
 L^2&=\sum_{N,i}L_{i,N}^2 .
\end{align*}
Here $x_+=\max(x,0)$. In estimates within a band we suppress
the index $N$ on $R_{j,N},L_{j,N},k_{j,N}$ and their derived
weights. Then $R_j\le L_j$, $Q_j\le L$ and for $i\le j$,
$1\le Q_j/Q_i\le\theta^{-(j-i)/2}$.
Moving the heat operators to a nonnegative dual test in
$L^{(p/2)'}$ and using the maximal inequality in the proof of
Lemma~\ref{mey:vec} gives
\[
 \|L\|_p\le C_p(\epsilon+\|f\|_p).
\]
All weights formed from positive radii below are bounded above
and away from zero for each fixed finite regularized array.

\begin{lemma}\label{epfour:radii}
For every band $N$ and $0\le j\le m$,
\begin{align}
 t_j^{-1/2}|U_{j,N}|+\sqrt{t_j}|BU_{j,N}|&\le R_j,\notag\\
 |\widehat D U_{j,N}|+\sqrt{t_j}|\widehat D R_j|
       &\le C R_j^{1-\beta}L_j^\beta,\label{epfour:grad}\\
 \sqrt{t_j}|\widehat D Q_j|&\le C Q_j^{1-\xi}L^\xi .
 \label{epfour:q}
\end{align}
\end{lemma}
\begin{proof}
The first line follows by positivity. Put $s=\ell/(\ell-1)$ and
$P=\widehat P_{t_j/2}$. Since $1/s=1-\beta+\beta/2$,
\[
 (P k_j^s)^{1/s}\le(P k_j)^{1-\beta}(P k_j^2)^{\beta/2}
 \le R_j^{1-\beta} L_j^\beta .
\]
Apply \eqref{eq:reverse-heat} at $s$ to the expressions defining
$U_{j,N}$ and $R_j$ to obtain \eqref{epfour:grad}.
It remains valid with $\xi$ in place of $\beta$. Thus the norm
chain rule and H\"older give
\begin{align*}
 t_j|\widehat D Q_j|^2
 &\le C\sum_{N,i}\theta^{(i-j)_+}2^{i-j}
                   R_i^{2-2\xi}L_i^{2\xi}\\
 &\le C Q_j^{2-2\xi}
     \left(\sum_{N,i}\theta^{(i-j)_+}2^{(i-j)/\xi} L_i^2\right)^\xi
 \le C Q_j^{2-2\xi} L^{2\xi}.
\end{align*}
\end{proof}

We continue to suppress the band index $N$ in estimates on one
grid. Use the synthesis vector $G_j=G_{j,N}$ of $U_{j,N}$ and set
$Y_j=\delta_N^{\rm loc}G_j$, $X=X_N$, $Z_j=\sum_{i\le j}Y_i$,
$Z_{-1}=0$. The grid shifts stay fixed in time. Define
\[
 A_j=(L_j/R_j)^\beta,\quad \alpha_j=(L/Q_j)^\xi,\quad
 a_j=R_j Q_j^{-\gamma},\qquad
 w_j=R_j^{2/p-1}Q_j^{(p-2)/p}.
\]
The pointwise estimates give
\[
 \sqrt{t_j}(|\widehat D\log a_j|+|\widehat D\log w_j|)
      \le C(A_j+\alpha_j).
\]
For later use note that
\begin{equation}\label{epfour:cost}
 \sum_{N,j} Q_j^{p-2}R_j^2(A_j+\alpha_j)^\ell\le C L^p .
\end{equation}
Indeed $\beta\ell=2$ gives
\[
 \sum_{N,j}Q_j^{p-2}R_j^2 A_j^\ell
  =\sum_{N,j} Q_j^{p-2} L_j^2\le L^p .
\]
For the second power set $d_0=2+\ell\xi-p$.
Since $\gamma(\ell-2)=p-2$ and $\gamma<\xi<1/2$,
we have $0<2\gamma<d_0<2$. Put $P_{-1}=0$ and
$P_j^2=\sum_{N,i\le j} R_i^2\le Q_j^2$. Then
\[
 Q_j^{-d_0}\sum_N R_j^2\le P_j^{-d_0}(P_j^2-P_{j-1}^2).
\]
Sum by \eqref{endpoint:power} to get
\[
 L^{\ell\xi}\sum_{N,j}Q_j^{-d_0} R_j^2
 \le \frac{2}{2-d_0}L^{\ell\xi}P_m^{2-d_0}\le C L^p.
\]

\begin{lemma}\label{epfour:local}
For the grid integrals and their derivatives, uniformly over
all shifts,
\[
 \sum_{N,j}\E_\nu
 \left[a_j^{2-\ell}|Y_j|^\ell+
            w_j^p t_j^{p/2}|X Y_j|^p\right]\le C\E_\nu L^p .
\]
\end{lemma}
\begin{proof}
The array estimate \eqref{eq:low-orbit} follows from
Proposition~\ref{prop:abelian} for every exponent in $(1,\infty)$,
before estimating the synthesis coefficients.
Apply it at exponent $\ell$ to
$a_j^{2/\ell-1}G_j$. By \eqref{endpoint:grid} on one band,
\[
 |G_j|\le C\sqrt{t_j} R_j,\qquad |XG_j|\le C R_j A_j .
\]
Moving the multiplier through the divergence therefore gives
\[
 \E_\nu a_j^{2-\ell}|Y_j|^\ell
 \le C\E_\nu a_j^{2-\ell}R_j^\ell(A_j+\alpha_j)^\ell .
\]
Since $\gamma(\ell-2)=p-2$,
$a_j^{2-\ell}R_j^\ell=Q_j^{p-2}R_j^2$. Hence
\eqref{epfour:cost} bounds the sum.

As in Lemma~\ref{endpoint:local}, commute $X$ through the divergence
and apply \eqref{eq:low-orbit} at exponent $p$ to $w_j XG_j$.
Using the bounded score matrix and \eqref{endpoint:grid} gives
\begin{align*}
 \|\sqrt{t_j}w_j X Y_j\|_p
 &\le C\|w_j R_j (A_j+\alpha_j)^2\|_p
     +C\|\sqrt{t_j} w_j\nabla\widehat D U_{j,N}\|_p\\
 &\le C'\|w_j R_j(A_j+\alpha_j)^2\|_p .
\end{align*}
For the second line take $w=w_j$ in Lemma~\ref{epfour:hess} at
$r=p$. Indeed \eqref{epfour:grad} and the logarithmic derivative
bound give
\[
 \sqrt{t_j}(w_j+|\widehat D w_j|)|\widehat D U_{j,N}|
 \le C w_j R_j A_j(A_j+\alpha_j),
 \qquad
 \sqrt{t_j}w_j|B U_{j,N}|\le w_j R_j .
\]

For each fixed smooth grid direction $u$,
$\sum_a |\nabla_{v_a}u|^2<\infty$ in the full real frame by
\eqref{eq:end-gamma} and Fourier summation. Thus contraction of
a field $F$ in the first covector graph at $p$ gives
\[
 D_{v_a}\langle F,u\rangle
 =\langle\nabla_{v_a}F,u\rangle+\langle F,\nabla_{v_a}u\rangle
\]
by approximation in that graph. Apply this with
$F=\widehat D U_{j,N}$ and Lemma~\ref{epfour:hess} at $w=1$.
It puts $w_jXG_j$ in the first coefficient graph at $p$.
The array $a_j^{2/\ell-1}G_j$ belongs to the first graph at $\ell$
by the bounded gradients at fixed regularization and
Theorem~\ref{mey:domain}. Thus both orbit estimates extend
by approximation. All uniform bounds above use \eqref{endpoint:grid}.
Now $2p=\ell$ and $w_j^p R_j^p=Q_j^{p-2}R_j^2$. Sum using
\eqref{epfour:cost}.
\end{proof}

\passage{sub:6-3-3}

To compare the current weight with earlier ones we use two
sums of the $a_i^2$. The first discounts old terms and the second
is increasing. Within each spatial band set
\[
 b_j^2=\sum_{i\le j}\eta^{j-i}a_i^2,\qquad
 J_j^2=\sum_{i\le j}b_i^2 .
\]
By \eqref{endpoint:power} on the same cumulative sums,
\begin{equation}\label{epfour:mass}
 \sum_N J_m^2\le(1-\eta)^{-1}\sum_{N,j}a_j^2
            \le C L^{2-2\gamma}.
\end{equation}

The next estimate controls differentiation of the previous
partial sum and of its weight. Both terms occur on moving
$\delta_N^{\rm loc}$ from a new increment to the test.

\begin{lemma}\label{epfour:old}
Uniformly in $m$ and in the regularizing constants,
\[
 \sum_{N,j}\E_\nu
 \left[b_j^{2-\ell}|G_j|^p |X Z_{j-1}|^p+
 b_j^{2-2\ell}|G_j|^\ell|\widehat D J_j|^\ell\right]
 \le C\E_\nu L^p .
\]
\end{lemma}
\begin{proof}
Both terms follow from the same convolution estimate. For
$s\in\{p,\ell\}$ and $j\ge i$ we have
$b_j\ge\eta^{(j-i)/2}a_i$, $Q_j/Q_i\le\theta^{-(j-i)/2}$
and $1-2/s\le1-2/\ell$. Therefore
\[
 \frac{\sqrt{t_j}Q_j^\gamma b_j^{2/s-1}}
      {\sqrt{t_i}Q_i^\gamma a_i^{2/s-1}}
 \le \sigma^{j-i}.
\]
For $x_i\ge0$, Young's convolution inequality for the sequence
$(\sigma^i)_{i\ge0}$ gives
\[
 \sum_j \left(\sqrt{t_j}Q_j^\gamma b_j^{2/s-1}
                    \sum_{i\le j}x_i\right)^s
 \le (1-\sigma)^{-s}\sum_i
       (\sqrt{t_i}Q_i^\gamma a_i^{2/s-1}x_i)^s .
\]
Since $|G_j|\le C\sqrt{t_j}Q_j^\gamma b_j$, we have
\[
 b_j^{2-\ell}|G_j|^p\le C t_j^{p/2}Q_j^{p\gamma} b_j^{2-p},
 \qquad
 b_j^{2-2\ell}|G_j|^\ell\le C t_j^{\ell/2}Q_j^{\ell\gamma} b_j^{2-\ell}.
\]
For the first term use $|XZ_{j-1}|\le\sum_{i<j}|XY_i|$
and apply the convolution bound at $s=p$ with $x_i=|XY_i|$. Since
$Q_i^\gamma a_i^{2/p-1}=w_i$ by $\ell=2p$, Lemma~\ref{epfour:local}
applies. For the second term use
\[
 |\widehat D J_j|^2\le (1-\eta)^{-1}
                \sum_{i\le j}|\widehat D a_i|^2
\]
from the chain rule and apply the estimate at $s=\ell$ with
$x_i=|\widehat D a_i|$. The resulting summands satisfy
\[
 (\sqrt{t_i}Q_i^\gamma a_i^{2/\ell-1}|\widehat D a_i|)^\ell
 \le C Q_i^{p-2}R_i^2(A_i+\alpha_i)^\ell .
\]
Sum by \eqref{epfour:cost}.
\end{proof}

We can now sum the grid integrals. Let $V\in W^{1,p}(\HH)$
with $2<p<\infty$.

\Needspace{6\baselineskip}
\begin{theorem}\label{epfour:main}
We have $V\in\Dom I_{1,p}$ and
\[
 \|I_{1,p}V\|_p+
 \left\|\left(\sum_N|I_{1,p}V_N|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}\|V\|_{1,p;\HH}.
\]
\end{theorem}
\begin{proof}
\emph{The increment on a single grid.}
Put $\chi_j=J_j^{2-\ell}$. Then for $j\ge1$,
\[
 \chi_{j-1}-\chi_j\ge (\ell-2)b_j^2 J_j^{-\ell}/2 .
\]
For real fields the increment of the power is bounded by
\begin{align*}
 |Z_j|^\ell-|Z_{j-1}|^\ell
 &\le \ell |Z_{j-1}|^{\ell-2}Z_{j-1}Y_j\\
 &\quad+C_\ell(|Z_{j-1}|^{\ell-2}|Y_j|^2+|Y_j|^\ell).
\end{align*}
Multiply by $\chi_j$ and integrate. In the linear term move the divergence
onto $\chi_j |Z_{j-1}|^{\ell-2}Z_{j-1}$.
For each fixed grid and regularization, $Y_i$ is bounded by the
finite score formula and \eqref{epfour:grad}. The product rule in
the proof of Lemma~\ref{epfour:local} gives $Y_i\in W^{1,p}$.
Hence this test belongs to $W^{1,p}\subset W^{1,p/(p-1)}$.
Since $|X \chi_j|\le C J_j^{1-\ell}|\widehat D J_j|$, the resulting
integral is bounded in absolute value by
\[
 C_\ell\E_\nu |G_j|\left(
 \chi_j|Z_{j-1}|^{\ell-2}|XZ_{j-1}|+
 J_j^{1-\ell}|Z_{j-1}|^{\ell-1}|\widehat D J_j|\right).
\]
Young's inequality with conjugate pairs $(\ell/(\ell-2),p)$ and
$(\ell/(\ell-1),\ell)$ gives
\begin{align*}
 &\E_\nu \chi_j (|Z_j|^\ell-|Z_{j-1}|^\ell)\\
 &\le \tfrac{\ell-2}{4}\E_\nu b_j^2 J_j^{-\ell}|Z_{j-1}|^\ell\\
 &\quad+C_\ell\E_\nu\left[
 b_j^{2-\ell}(|Y_j|^\ell+|G_j|^p |X Z_{j-1}|^p)
       +b_j^{2-2\ell}|G_j|^\ell|\widehat D J_j|^\ell\right].
\end{align*}
Indeed the factor $J_j^{2-\ell}|Z_{j-1}|^{\ell-2}$ is
$(b_j^2J_j^{-\ell}|Z_{j-1}|^\ell)^{1-2/\ell}b_j^{-2(1-2/\ell)}$.
For the derivative of the weight, use
\[
 J_j^{1-\ell}|Z_{j-1}|^{\ell-1}
 =(b_j^2J_j^{-\ell}|Z_{j-1}|^\ell)^{1-1/\ell}b_j^{-2(1-1/\ell)} .
\]

\emph{Summation over times and bands.} On summing we have
\[
 \sum_{j=0}^m\chi_j(|Z_j|^\ell-|Z_{j-1}|^\ell)
 =\chi_m|Z_m|^\ell+\sum_{j=1}^m(\chi_{j-1}-\chi_j)|Z_{j-1}|^\ell .
\]
The last sum absorbs the first term of the estimate for the
increments, since $Z_{-1}=0$. Use $b_j\ge a_j$ and
Lemmas~\ref{epfour:local} and \ref{epfour:old} to conclude
\[
 \E_\nu\sum_N J_m^{2-\ell}|Z_m|^\ell\le C\E_\nu L^p.
\]
To restore the band index write $Z_{m,N},J_{m,N}$ for the
corresponding quantities. H\"older first gives
\[
 \sum_N |Z_{m,N}|^2\le
 \left(\sum_N J_{m,N}^{2-\ell}|Z_{m,N}|^\ell\right)^{2/\ell}
 \left(\sum_N J_{m,N}^2\right)^{1-2/\ell}.
\]
Raising to $p/2$ and applying H\"older in probability gives
\[
 \E_\nu\left(\sum_N |Z_{m,N}|^2\right)^{p/2}
 \le (C\E_\nu L^p)^{p/\ell}
   \left[\E_\nu\left(\sum_N J_{m,N}^2\right)^{p(\ell-2)/(2(\ell-p))}
   \right]^{1-p/\ell}
 \le C'\E_\nu L^p,
\]
by \eqref{epfour:mass} and $(1-\gamma)(\ell-2)=\ell-p$.

\emph{Passage to the first graph.} Average over the shifts using
Jensen's inequality and the
synthesis formula in Proposition~\ref{prop:bump-band}. Let
$\epsilon\downarrow0$, then $m\to\infty$. By
Theorems~\ref{mey:riesz} and \ref{mey:domain},
$B_p^{-1/2}$ is an isomorphism from $L^p$ onto the first
coefficient graph. Thus $e^{-t_m B}V\to V$ in that graph, and
the finitely many band integrals converge by
Proposition~\ref{prop:bump-band}. On a fixed finite set of bands
the resolvents preserve the spatial support and
$(I+\delta B_p)^{-1}f^0\to f^0$ in $L^p$ as $\delta\downarrow0$.
Since bounded $f^0$ are dense there, the corresponding $V$ are
dense in the first graph on these bands. The same proposition
extends the estimate to the whole graph on those bands.
Apply the resulting square function bound also to the simultaneous
rotation cutoffs as in the proof of
Theorem~\ref{endpoint:below}. Corollary~\ref{mey:reduction}
and closedness finish the proof.
\end{proof}

\passage{sub:6-3-4}

For $k=1$ the two integrals $I_{1,p}$ and $\cJ_1$ agree on
finite cylinder fields, and $H^{3/2}(\T)=\HH$
with equivalent norms. We can now complete the estimate of
Theorem~\ref{thm:common}.

\begin{theorem}\label{new:one}
For $1<p<\infty$,
\[
 \|I_{1,p}(V)\|_p\le C_{p,\kappa}\|V\|_{1,p;\HH},
 \qquad V\in W^{1,p}(\HH).
\]
Consequently $s_{1,p}=3/2$ and \eqref{eq:common} holds at this
exponent.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:end-first} for $p=2$ and
Theorems~\ref{endpoint:below} and \ref{epfour:main} on the two
sides of $2$. The estimate passes from finite fields to the
completion by closedness. For $s<3/2$ even the deterministic
estimate fails by Corollary~\ref{cor:lp-necessary} at order one.
\end{proof}

The estimate also applies to sums of fields smoothed for
different lengths of time. For $1<p<\infty$ consider a finite array
of fields
$f_{N,j}\in L^p(\nu;\HH)$ with spatial support in band $N$.
Put $s_j=2^{-j}$, $j\ge0$, and
$U_N=\sum_j\sqrt{s_j}e^{-s_jB}f_{N,j}$.

\begin{corollary}\label{endpoint:packet}
The dyadic sum satisfies
\[
 \left\|\left(\sum_N|I_{1,p}U_N|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}\left\|\left(\sum_{N,j}|f_{N,j}|^2\right)^{1/2}
                \right\|_p .
\]
\end{corollary}
\begin{proof}
Apply Theorems~\ref{endpoint:below}, \ref{epfour:main} and
\ref{mey:riesz} to reduce to the norm of $(B^{1/2}U_N)_N$.
Put $q=p/(p-1)$ and $\psi(z)=z^{1/2}e^{-z}$. For a test
array $g=(g_N)_N\in L^q(\ell^2(\HH))$,
\begin{align*}
 \left|\sum_N\langle B^{1/2}U_N,g_N\rangle\right|
 &=\left|\sum_{N,j}\langle f_{N,j},\psi(s_jB)g_N\rangle\right|\\
 &\le C_q\|(f_{N,j})_{N,j}\|_{L^p(\ell^2(\HH))}
         \|g\|_{L^q(\ell^2(\HH))}.
\end{align*}
Here we used the dyadic square bound in the proof of
Lemma~\ref{mey:sq} on the direct sum of the coefficient spaces.
\end{proof}

Combining the two ranges with the first graph equivalence in
Theorems~\ref{mey:riesz} and \ref{mey:domain} gives the full
potential estimate
\begin{equation}\label{endpoint:scalarlog}
 \|I_{1,p} B_p^{-1/2} f\|_p\le C_{p,\kappa}\|f\|_p,\qquad
 1<p<\infty .
\end{equation}
The heat times can also be chosen independently for individual
inputs. Fix a finite list of fields $f_i\in L^p(\nu;\HH)$ and
numbers $0<s_i\le1$.

\begin{corollary}\label{endpoint:time}
With a constant independent of the list,
\begin{equation}\label{endpoint:timeeq}
 \left\|\left(\sum_i s_i|I_{1,p}(e^{-s_i B}f_i)|^2\right)^{1/2}\right\|_p
 \le C_{p,\kappa}
       \left\|\left(\sum_i|f_i|^2\right)^{1/2}\right\|_p .
\end{equation}
\end{corollary}
\begin{proof}
First assume $p\ge2$. For bounded inputs put $U_i=\sqrt{s_i}e^{-s_i B}f_i$. By
\eqref{eq:reverse-heat} and Jensen,
\[
 |U_i|^2+|\widehat D U_i|^2\le C\widehat P_{s_i}|f_i|^2 .
\]
Sum and test against a nonnegative unit function in $L^{(p/2)'}$.
Use the heat maximal inequality from Lemma~\ref{mey:vec}, with
contraction on $L^\infty$ for $p=2$. By Theorem~\ref{mey:riesz}
on the direct sum of the coefficient spaces, with
$\psi(z)=z^{1/2}e^{-z}$,
\[
 \|(\psi(s_iB)f_i)_i\|_{L^p(\ell^2)}
 \le C_{p,\kappa}\|(f_i)_i\|_{L^p(\ell^2)} .
\]
The diagonal operator is self-adjoint in $L^2$. Density and
duality give this bound also for $1<p<2$. Use
$U_i=B^{-1/2}\psi(s_iB)f_i$ and apply \eqref{endpoint:scalarlog}
to random signed sums of the transformed inputs. Khintchine's
inequalities give \eqref{endpoint:timeeq}.
\end{proof}

\subsection{Differentiation and successive divergences}\label{sec:6-4}
A multiple integral can be evaluated by successive divergences
when the intermediate tensors are integrable. We first give an
estimate ensuring that this is possible. We then examine the
derivative of the resulting integral, first in a single direction
and then over the whole frame. A skew tensor will show exactly
where the iteration can fail at order two.

\passage{sub:6-4-1}

Recall $\delta_{m,p}$ of Section~\ref{sub:3-4-1}. Fix
$1<p<\infty$ and $k\ge1$. Starting from an $E_k$-valued
field $U$, form the successive divergences whenever they exist,
\[
 V_0=U,\qquad V_j=\delta_{k-j,p}V_{j-1}\quad(1\le j\le k).
\]
\begin{proposition}\label{new:intermediate}
If $U\in W^{k,p}(B_{k+1/2}^k)$, all the fields $V_j$ exist,
$V_k=I_{k,p}(U)$ and
\[
 \sum_{j=0}^k\|V_j\|_{L^p(E_{k-j})}
       \le C_{k,p,\kappa}\|U\|_{k,p;B_{k+1/2}^k}.
\]
\end{proposition}
\begin{proof}
For a finite cylinder kernel, expand the first $j$ steps of
\eqref{eq:tensor-div}. A term using $b$ operators $T_v$ has
$j-b$ mergers and $k-j$ free slots. Since the frame coefficients are
constant, it can be evaluated by first performing the mergers,
then applying $\cJ_b$ to the $b$ contracted slots, preserving their
order. The remaining slots are unchanged during this last operation.
By Lemma~\ref{lem:merger} the common exponent after the mergers
is at least $k-j+b+1/2$. This is at least $3/2$ whenever
there is a free slot. For $b\ge1$ the resulting kernel is therefore
bounded in $W^{k,p}(B_{b+1/2}^b\otimes E_{k-j})$ by the input norm.
For $2\le b\le j$ use Theorem~\ref{thm:common}. For $b=1$ use
Theorem~\ref{new:one}, since $B_{3/2}^1=\HH$ with equivalent
norms and the first coefficient derivative is available.
The term with $b=0$ uses only the merger bound.
To include the free slots expand in
an orthonormal basis of $E_{k-j}$ and denote the component kernels
by $K_i$. For independent symmetric signs $\varepsilon_i$ the
Hilbert-valued Khintchine inequality gives
\begin{align*}
 \left\|\left(\sum_i|\cJ_b(K_i)|^2\right)^{1/2}\right\|_p
 &\le C_p\left(\E_\varepsilon
         \left\|\cJ_b\!\left(\sum_i\varepsilon_i K_i\right)\right\|_p^p
                                               \right)^{1/p}\\
 &\le C_{k,p,\kappa}\sum_{a=0}^{k}
       \left\|\left(\sum_i\|\cD_aK_i\|^2\right)^{1/2}\right\|_p .
\end{align*}
Summing the finitely many terms proves the estimate on the core.
Approximate in the input norm and use closedness of each $\delta_{m,p}$
in succession. Proposition~\ref{prop:iteration} identifies the
last divergence with $I_{k,p}(U)$.
\end{proof}

At order two this gives two sufficient conditions for iteration.
Corollary~\ref{advm:double} uses covariant derivatives of the field.
Proposition~\ref{new:intermediate} uses derivatives of the
coefficients and spatial weights.

\passage{sub:6-4-2}

Write $M_f$ for multiplication by $f$. For finite fields $u,v$
the identities
\begin{equation}\label{eq:elementary}
 [D_u,T_v]=M_{D_u\rho_v}-D_{[u,v]},\qquad
 [T_u,T_v]=-T_{[u,v]}
\end{equation}
hold on $\cA$ by Lemma~\ref{lem:test}. For $G\in\cA$ and a list
$V=(v_1,\ldots,v_k)$ of finite fields write
$T_{b:a}=T_{v_b}\cdots T_{v_a}$ for $b\ge a$, and the identity
otherwise. Identify a list with its tensor in integral formulas.
Commuting $D_u$ past the transposes one at a time gives
\begin{align}
 D_u\cJ_k(GV)
   &=\cJ_k((D_uG)V)\notag\\
   &\quad+\sum_{r=1}^k
 T_{k:r+1}\left(M_{D_u\rho_{v_r}}-D_{[u,v_r]}\right)
 T_{r-1:1}G .\label{eq:comm-word}
\end{align}
For $I_k$,
use \eqref{eq:covraw} and apply \eqref{eq:comm-word} to each
resulting list. Equivalently, for $K=v_1\otimes\cdots\otimes v_k$ write
$K',K'_b$ as in \eqref{eq:dual-P} and put $C_u(K)=[D_u,P_K^\top]$. The recursion with $C_u(\varnothing)=0$ is
\begin{equation}\label{eq:comm-cov}
 C_u(K)=C_u(K')T_{v_1}
 +P_{K'}^\top\big(M_{D_u\rho_{v_1}}-D_{[u,v_1]}\big)
 -\sum_{b=2}^k C_u(K'_b).
\end{equation}
Thus $D_u I_k(GK)=I_k((D_uG)K)+C_u(K)G$.
Recursion in the number of derivatives and \eqref{eq:dual-P}
now evaluate all terms of \eqref{eq:two-integrals} by finite operations.
\begin{example}\label{plus:firstcomm}
With $H^\rho(u,v)=D_u\rho_v-\rho_{\nabla_u v}$,
\begin{align*}
 D_u I_1(Gv)
    &=I_1((D_uG)v)+G H^\rho(u,v)
       +G\rho_{\nabla_u v}-D_{[u,v]}G,\\
 I_1(u)I_1(v)
    &=I_2(u\otimes v)+H^\rho(u,v)
                      +\rho_{\nabla_u v+\nabla_v u}.
\end{align*}
The last identity uses symmetry of $H^\rho$, or directly
\eqref{eq:second}. In general the corrections are functions of the welding.
\end{example}

For estimates it is useful to keep the final direction as an
additional slot. Fix $k\ge1$, $1<p<\infty$, a finite real field
$u$ and a spatial exponent $s\ge k+3/2$. Recall the maps
$M_{k,r}$ of \eqref{eq:covraw}.

\begin{proposition}\label{prop:directional}
If $U\in W^{k+1,p}(B_s^k)$, then the weak derivative $D_u I_{k,p}(U)$
belongs to $L^p$ and
\begin{equation}\label{eq:comm-bound}
 D_u I_{k,p}(U)=\rho_u I_{k,p}(U)
 -\sum_{r=1}^k \cJ_{r+1}\big((M_{k,r}U)\otimes u\big).
\end{equation}
In particular,
\[
 \|D_u I_{k,p}(U)\|_p\le C_{k,s,p,u,\kappa}\|U\|_{k+1,p;B_s^k}.
\]
\end{proposition}
\begin{proof}
For finite cylinder kernels use $D_u=\rho_u-T_u$ and append $u$
to each word in \eqref{eq:covraw}. The new exponent satisfies
$s-k+r\ge r+3/2$. Since $r+1\ge2$, Theorem~\ref{thm:common}
controls every appended word. It also bounds the integral in the
first term for $k\ge2$. For $k=1$ use Theorem~\ref{new:one}.
Multiplication by $\rho_u$ is bounded on $L^p$.
Approximate in the stated norm. Against any $G\in\cA$ the left side
is paired by $\E_\nu[I_{k,p}(U)T_uG]$, which passes to the limit.
\end{proof}

The estimate depends on the extra direction $u$. To control
the entire gradient we shall use a polarized identity for the
divergence.

\passage{sub:6-4-3}
\label{xx:ch}

We work first in $L^2$ on the full frame. Write $\nabla$ for
the minimal derivative of a covector and $\nabla^*=\delta_{1,2}$.
Let $\tau$ exchange the two slots of $E_2$ and use $\mathcal R$
from the proof of Lemma~\ref{lem:heat}. It is a bounded symmetric
endomorphism. All identities of covectors use the metric
identification. In particular $(\nabla Y)_{ij}$ differentiates
in the first index.

Let $Y\in\Dom\nabla$.
\begin{theorem}\label{xx:exchange}
We have $Y\in\Dom\widehat\delta$ and
\begin{align}
 \widehat\delta Y\in\Dom\widehat D
   &\ \Longleftrightarrow\ \tau\nabla Y\in\Dom\nabla^*,\label{xx:dom}\\
 \widehat D\widehat\delta Y
   &=\nabla^*(\tau\nabla Y)+\mathcal R Y .\label{xx:comm}
\end{align}
On this domain,
\[
 \left|\|\widehat D\widehat\delta Y\|_2
         -\|\nabla^*(\tau\nabla Y)\|_2\right|
 \le\|\mathcal R\|_{\infty,\mathrm{op}}\,\|Y\|_2.
\]
\end{theorem}
\begin{proof}
For finite cylinder covectors $Y,Z$, expand the antisymmetric
term in \eqref{advm:gaff} at rank zero. This gives
\begin{align*}
 \sum_{i<j}\E_\nu[(\nabla_iY_j-\nabla_jY_i)
                 (\nabla_iZ_j-\nabla_jZ_i)]
  &=\langle (I-\tau)\nabla Y,\nabla Z\rangle_2,\\
 \langle\widehat\delta Y,\widehat\delta Z\rangle_2
  &=\langle\tau\nabla Y,\nabla Z\rangle_2+
    \langle\mathcal R Y,Z\rangle_2 .
\end{align*}
Taking $Z=Y$ and then differences shows that the finite divergence
extends in the minimal covector graph. Closedness identifies this
extension with $\widehat\delta$ there. For fixed $Y\in\Dom\nabla$,
boundedness of the second right hand side in $\|Z\|_2$ on the
finite core is equivalent to $\tau\nabla Y\in\Dom\nabla^*$.
Boundedness of the left hand side is the maximal weak test for
$\widehat D$ applied to $\widehat\delta Y$. The equality of the
weak and closed full gradients in Theorem~\ref{mey:domain} gives
\eqref{xx:dom}. The same identity identifies their representatives
and the triangle inequality gives the estimate.
\end{proof}

For $k\ge2$ put $Y=\delta_{1,2}\cdots\delta_{k-1,2}U$ when
the displayed intermediate integrals exist. If $Y\in\Dom\nabla$,
the two formulas apply with $\widehat\delta Y=I_{k,2}(U)$ by
Proposition~\ref{prop:iteration}. In particular the condition
on the right of \eqref{xx:dom} is a single tensor test for a
square integrable derivative of the integral.

The same domain test has an $L^p$ version. Use the tensor
divergences $\delta_{j,p}$ of \eqref{eq:tensor-div}.
In particular $\delta_{0,p}=I_{1,p}$. For $1<p<\infty$ let
$Y\in\Dom\nabla_p$ be a covector field. By \eqref{advm:div} at rank
zero, $Y\in\Dom\delta_{0,p}$.

\begin{proposition}\label{xx:lp}
The first derivative of the scalar divergence satisfies
\begin{align}
 \delta_{0,p}Y\in W^{1,p}
 &\ \Longleftrightarrow\
              \tau\nabla_p Y\in\Dom\delta_{1,p},\label{xx:lpdom}\\
 \widehat D_p\delta_{0,p}Y&=\delta_{1,p}(\tau\nabla_p Y)+\mathcal R Y .
 \label{xx:lpid}
\end{align}
For $p\ge2$ on this domain,
\[
 \|\delta_{0,p}Y\|_p^2
 \le (p-1)\|Y\|_p\,\|\delta_{1,p}(\tau\nabla_p Y)+\mathcal R Y\|_p .
\]
\end{proposition}
\begin{proof}
Put $q=p/(p-1)$. For a finite cylinder field $Z$,
$\delta_{0,q}Z\in W^{1,q}$ by Proposition~\ref{mey:sc}
and the cylinder rules. Approximate $Y$ in $\Dom\nabla_p$
by finite cylinder fields $Y_j$. Moving the scalar divergence
of $Y_j$ to the test and passing to the limit gives
\[
 \langle Y,\widehat D_q\delta_{0,q}Z\rangle
 =\langle \tau\nabla_p Y,\nabla_q Z\rangle+
   \langle\mathcal R Y,Z\rangle .
\]
On the left we have
$\langle\delta_{0,p}Y,\delta_{0,q}Z\rangle$. Theorem~\ref{mey:domain}
identifies boundedness of this pairing in $\|Z\|_q$ with
$\delta_{0,p}Y\in W^{1,p}$. Since
\[
 |\langle\mathcal R Y,Z\rangle|\le
   \|\mathcal R\|_\infty\|Y\|_p\|Z\|_q,
\]
boundedness on the right is equivalent to
$\tau\nabla_pY\in\Dom\delta_{1,p}$ by the defining core. This proves the equivalence and
identifies the gradient. Set $F=\delta_{0,p}Y$ and
$G=\widehat D_p F$.
For $p>2$ set $r_n(t)=t/(1+t/n)$ for $t\ge0$ and
$\phi_n(z)=r_n(|z|)^{p-2}z$. Use the real pairing also for complex
scalars. Since $0\le t r_n'(t)\le r_n(t)$, the map is $C^1$
with $\|\dd\phi_n(z)\|\le(p-1)r_n(|z|)^{p-2}$.
Hence $\phi_n(F)\in W^{1,p}\subset W^{1,q}$ and
\[
 \E_\nu[|F|^2 r_n(|F|)^{p-2}]
 =\langle Y,\widehat D_q\phi_n(F)\rangle
 \le(p-1)\|F\|_p^{p-2}\|Y\|_p\|G\|_p .
\]
Use monotone convergence and divide for $\|F\|_p>0$.
At $p=2$ test directly against $F$.
\end{proof}

\passage{sub:6-4-4}

We now consider the converse to iteration. In the pairing with
a scalar Hessian the skew part of a tensor disappears. A single
divergence can still detect it through the bracket.

On finite real tensors define $\operatorname{br}(u\otimes v)=[u,v]$
and extend linearly. For $K\in E_2$ define its weak
bracket component at a finite field $w$ by continuous extension of
$\langle\operatorname{br} K,w\rangle$. To justify the extension, in a
complex Fourier frame the squared norm at output index $r$ is
\[
  \omega_r\sum_{m+n=r}\frac{(m-n)^2}{\omega_m\omega_n}<\infty.
\]
The summand is $O_r((1+|m|)^{-4})$ on the tails. The notation
$\operatorname{br} K\in\HH$ means these components represent one vector
in the full fibre. Let $C_{\nabla} K$ denote the analogous weak
extension of $u\otimes v\mapsto\nabla_u v$. The representing
tensor for its $w$ component has entries
$-\langle\nabla_{v_i}w,v_j\rangle$ in a full real basis $(v_i)$. These
are square summable by metricity and \eqref{eq:intro-conn}.
Indeed for fixed input frequency $k$ of $w$, the coefficients $c(m,k)$
are $O_k((1+|m|)^{-2})$ on the tails. Thus
$C_{\nabla}(K-\tau K)=\operatorname{br} K$.

Fix a deterministic tensor $K\in E_2$ and $1<p<\infty$.
For $K=\sum K_{ij}v_i\otimes v_j$ finite put
$S(K)=\sum_j(\sum_i K_{ij}\rho_{v_i})v_j$.
By Proposition~\ref{prop:lp-score},
\[
 \|S(K)\|_{L^p(\HH)}\le C_{p,\kappa}|K|_{E_2},\qquad
 \E_\nu S(K)=0.
\]
Indeed $\E_\nu\rho_{v_i}=\E_\nu D_{v_i}1=0$. For $p\ge2$ take the $\ell^2$
sum of the scalar $L^p$ bounds by Minkowski, and otherwise use
$p=2$. The map therefore
extends to all deterministic tensors. Formula \eqref{eq:tensor-div}
tested against $G w$ for $G\in\cC$ and finite $w$ gives
\[
 \E_\nu\langle K,\nabla(Gw)\rangle
  =\E_\nu[G\langle S(K),w\rangle]
       -(\E_\nu G)\langle C_{\nabla} K,w\rangle
\]
by passage from finite tensors in $E_2$.

The resulting criterion has a particularly simple form on skew
tensors.

\Needspace{6\baselineskip}
\begin{theorem}\label{xx:strict}
The first divergence and its iteration satisfy
\begin{align*}
 K\in\Dom\delta_{1,p}&\ \Longleftrightarrow\ C_{\nabla} K\in\HH,\\
 \tau K=-K&\ \Longrightarrow\
 \left\{\begin{aligned}
 &I_{2,p}(K)=0,\\
 &K\in\Dom(\delta_{0,p}\delta_{1,p})
                  \quad\Longleftrightarrow\quad\operatorname{br} K\in\HH .
 \end{aligned}\right.
\end{align*}
The inclusion of the composition domain in $\Dom I_{2,p}$ is
strict even on deterministic horizontal tensors.
\end{theorem}
\begin{proof}
Taking $G=1$ forces $C_{\nabla} K=-\E_\nu\delta_{1,p}K$
on the domain. Conversely the displayed identity gives
$\delta_{1,p}K=S(K)-C_{\nabla} K$ if the weak contraction belongs
to $\HH$, since finite tests form the defining core. For a skew
tensor $2C_{\nabla} K=\operatorname{br} K$. The scalar Hessian is
symmetric by the bracket and torsion identities, so the defining
pairing for $I_{2,p}$ vanishes. If the first divergence exists,
test it against $\widehat DF$ for $F\in\cC$. This test is allowed
by Proposition~\ref{prop:cov-minimal} and gives
\[
 \E_\nu\langle\delta_{1,p} K,\widehat DF\rangle
  =\E_\nu\langle K,\cD_2F\rangle=0.
\]
Thus the last divergence also exists.

To prove strictness take $u(x)=\cos(2x)$,
$v(x)=\sum_{j\ge3}2^{-2j}\cos(2^jx)$ and
$K=u\otimes v-v\otimes u$. The squared $H$ norm of $v$ is
$\tfrac12\sum_{j\ge3}\omega_{2^j}2^{-4j}<\infty$.
The Fourier coefficient of $[u,v]$ at $2^j+2$ has modulus
$(2^j-2)2^{-2j}/4$. These frequencies receive no other
contributions, and
\[
 \sum_{j\ge3}\omega_{2^j+2}(2^j-2)^2 2^{-4j}=\infty.
\]
Hence $\operatorname{br} K=2[u,v]\notin\HH$.
\end{proof}

For the truncation $v^{(m)}$ through frequency $2^m$ put
$K^{(m)}=u\otimes v^{(m)}-v^{(m)}\otimes u$. We have proved
\[
 K^{(m)}\longrightarrow K\text{ in }E_2,\qquad
 I_{2,p}(K^{(m)})=I_{2,p}(K)=0,
\]
whereas
\[
 \|\delta_{1,p}K^{(m)}\|_p
 \ge|\E_\nu\delta_{1,p}K^{(m)}|_{\HH}
 =|[u,v^{(m)}]|_{\HH}\longrightarrow\infty .
\]

\subsection{Simultaneous random changes of coordinates}\label{sec:6-5}
For a single random parameter the likelihood in
Section~\ref{sec:2-3} contains a scalar Jacobian. If all parameters
are read at the initial welding, the equations for their inverse
values are coupled. Their derivative supplies a determinant.
We shall obtain this determinant for countably many parameters
from finite changes of variables.

\passage{sub:6-5-1}
\label{ram:ch}

The order of the flows is fixed. Only their durations depend
on the welding.

Let $(v_i)_{i\ge1}$ be real finite horizontal Fourier fields, and
write $M_i=\|\rho_{v_i}\|_\infty$. For each $i$, take a real function
$a_i$ of finitely many inverse angles, of class $C^1$ on their
torus. Denote bounds on $|a_i|$ and on the sum of the absolute
values of its partial derivatives by $c_i>0$ and $L_i$ respectively.
In particular $a_i$ is $L_i$-Lipschitz for
$d_-(h,g)=d_\infty(h^{-1},g^{-1})$. Write $c=(c_i)_i$, $L=(L_i)_i$,
$M=(M_i)_i$ and $b=(b_i)_i$ with $b_i=\|v_i\|_\infty$.
Assume
\begin{gather}
 c,L,M,(\|v_i\|_{C^4})_i\in\ell^2,
 \quad K=\exp\left(\sum_i c_i\|v_i'\|_\infty\right),\notag\\
 \eta=K\|L\|_{\ell^2}\|b\|_{\ell^2}<1 .\label{ram:small}
\end{gather}
The finite-dimensional case is included by adding zero fields.
Write $C=\prod_i[-c_i,c_i]\subset\ell^2$, and for $t\in C$ set
\[
 \Psi_t=\psi_{t_1}^{v_1}\circ\psi_{t_2}^{v_2}\circ\cdots,\qquad
 R(t)h=h\circ\Psi_t,\qquad U h=R(a(h))h .
\]
Truncation after $n$ means replacement of $t$ by $\pi_n t$,
where $\pi_n$ sets the remaining components to zero.

For a target $y$ the equation $Uh=y$ requires
$h=R(t)^{-1}y$ and $t=a(h)$. In this subsection $B(t,y)$ denotes
the matrix of parameter derivatives of $F_y$ given by
\[
 F_y(t)=a(R(t)^{-1}y),\qquad B_{ij}(t,y)=\partial_{t_j}F_{y,i}(t).
\]
We verify the convergence of these products and a bound on
the matrix entries. Each coordinate can be varied on a slightly
larger box. Both $\Psi_t$ and its inverse have uniform $C^3$
bounds. To see this, the logarithm of
the first derivative is the sum of the successive integrals
of $v_i'$ along the flows. Its absolute value is at most $\log K$.
Differentiating that sum once costs at most
$K\sum_i c_i\|v_i''\|_\infty$. Differentiating twice costs at most
\[
 K^2\sum_i c_i\|v_i'''\|_\infty+
 K^2\left(\sum_i c_i\|v_i''\|_\infty\right)^2 .
\]
The same estimates apply to subwords in either direction. The
tail maps tend uniformly to the identity in $C^2$ by these estimates
and the displacement bound $\sum_{i>n}c_i b_i$. Writing $T_j=\sum_i c_i\|v_i^{(j)}\|_\infty$,
one further derivative bounds the third derivative of the log
derivative by $K^3(T_4+4T_2T_3+2T_2^3)$ on every finite word.
This gives uniform fourth derivative bounds and hence convergence
in $C^3$ by interpolation. In particular,
\begin{equation}\label{ram:entries}
 \sup_x|\partial_{t_j}\Psi_t(x)|\le K b_j,\qquad
 |B_{ij}(t,y)|\le K L_i b_j ,
\end{equation}
since the inverse of $R(t)^{-1}y$ is $\Psi_t\circ y^{-1}$.
Each entry is continuous in $(t,y)$ by the formula for a derivative
inserted between the two subwords. Hence $B$ is continuous in
Hilbert--Schmidt norm, with $\|B\|_{\rm HS}\le\eta$.
The mean value formula on finite segments and truncation give
$\|F_y(t)-F_y(t')\|_2\le\eta\|t-t'\|_2$ on $C$.
Since $C$ is a closed subset of $\ell^2$ and $F_y(C)\subset C$,
there is a unique solution $\tau(y)\in C$ of
\[
 \tau(y)=F_y(\tau(y)).
\]
In particular
\[
 (1-\eta)\|\tau(y')-\tau(y)\|_2
 \le\|F_{y'}(\tau(y))-F_y(\tau(y))\|_2.
\]
For $y'\to y$ the right side tends to zero by coordinate
continuity and domination by $(2c_i)_i$. Substitution gives
$U^{-1}y=R(\tau(y))^{-1}y$.

For a matrix $B$ satisfying \eqref{ram:entries} set
\begin{equation}\label{ram:det}
 J(B)=\exp\left(-\sum_i B_{ii}-
                  \sum_{k=2}^\infty\frac{\operatorname{tr}(B^k)}{k}\right).
\end{equation}
The diagonal sum is absolutely convergent in this frame. The
factor obtained by exponentiating the terms $k\ge2$ is the
regularized determinant $\det_2(I-B)$.
Indeed $|\operatorname{tr}(B^k)|\le\eta^k$ for $k\ge2$, by the
Hilbert--Schmidt product inequality. Finite truncations and the
power series for the logarithm give
\[
 J(B)=\lim_n\det(I_n-(B_{ij})_{i,j\le n}),\qquad
 1-\eta\le J(B)\le(1-\eta)^{-1}.
\]
Here $\sum_i|B_{ii}|\le\eta$, so
$|\log J(B)|\le\sum_{k\ge1}\eta^k/k=-\log(1-\eta)$.

For the matrices arising from angle functions we can identify
$J(B)$ with the ordinary Fredholm determinant. Write
$a_i=\alpha_i((q_{z_{ik}})_k)$, $x_{ik}=q_{z_{ik}}(y)$ and
$\xi_i=(\Psi_t(x_{ik}))_k$. With $(e_j)$ the coordinate basis put
\[
 T e_j=\partial_{t_j}\Psi_t,\qquad
 (Sv)_i=\sum_k\partial_k\alpha_i(\xi_i)v(x_{ik}).
\]
These maps factor $B=ST$ through the ordinary space $H^1(\T)$.
The inserted derivative gives $\|T e_j\|_{H^1}\le C\|v_j\|_{C^1}$
and point evaluation gives $\|S^*e_i\|_{H^1}\le C L_i$.
Thus both factors are Hilbert--Schmidt, $B$ is trace class and
$J(B)=\det(I-B)$.

For deterministic $t$ write $r(t,\cdot)$ for the density of
$R(t)_*\nu$ relative to $\nu$, using the version continuous in $t$
constructed below. Set
\[
 U_nh=R(\pi_n a(h))h,\qquad
 r_U(y)=\frac{r(\tau(y),y)}{J(B(\tau(y),y))},\qquad
 C_*=(1-\eta)^{-1}\exp\left(\sum_i c_i M_i\right).
\]

\passage{sub:6-5-2}

The box $C$ is compact in $\ell^2$ because
$\sup_{t\in C}\|(I-\pi_n)t\|_2^2\le\sum_{i>n}c_i^2\to0$.
A version defined only for each fixed $t$ need not be valid at
$t=\tau(y)$. We construct one exceptional set of $y$ for the
whole parameter box.

\begin{lemma}\label{ram:version}
There is a jointly measurable version of $r$ such that for
$\nu$-almost every $y$ the function $t\mapsto\log r(t,y)$ is
continuous on $C$ and
\[
 \sup_{t\in C}|\log r(t,y)|\le\sum_i c_iM_i .
\]
\end{lemma}
\begin{proof}
For $n<\infty$ use only the first $n$ fields. For a fixed
$i\le n$ write
$V_{i,n}(t)=R_{t_n}^{v_n}\circ\cdots\circ R_{t_i}^{v_i}$.
We claim that for $G=\rho_{v_i}$ the function
$G(V_{i,n}(t)^{-1}y)$ has a version satisfying
\begin{equation}\label{ram:osc}
 |G(V_{i,n}(t)^{-1}y)-G(V_{i,n}(t')^{-1}y)|
    \le C_i'\sum_{j=i}^n \|v_j\|_{C^4}|t_j-t_j'|
\end{equation}
for all $t,t'$ outside a single exceptional set of $y$.
The constant is independent of $n$.

For a smooth cylinder $G$ the partial derivative in $t_j$ is the
response of $G$ at $V_{i,n}(t)^{-1}y$ in the direction obtained by
transporting $-v_j$ by the inverse prefix circle map. In detail,
if the inverse word is $y\circ A\circ\psi_{-t_j}^{v_j}\circ D_0$,
the direction is $-v_j(D_0)/D_0'$. Its full fibre norm is at most
$C\|v_j\|_{C^4}$ by the $C^3$ bounds, the lower derivative bound
and the embedding of ordinary circle $H^2$ in $\HH$.
Approximate $\rho_{v_i}$ by cylinders in the full first graph
by Proposition~\ref{mey:sc}. The change of variables in
Theorem~\ref{fd:likelihood} bounds the $L^2$ composition norms
uniformly by $\exp(\sum_j c_jM_j/2)$. Indeed, for each fixed
word and each integration time the image law is equivalent to
$\nu$. Fubini therefore allows the essential bounds $M_j$ in
the integrated score formula for this word. Thus on each parameter
box the weak partial derivatives converge in product $L^2$ to
the pairings with $\widehat D\rho_{v_i}$. They are bounded in
absolute value in the limit by $C_i'\|v_j\|_{C^4}$. Fubini and
mollification on smaller boxes give \eqref{ram:osc}, extending
to the boundary by continuity. At each fixed parameter the
continuous version represents the correct class by $L^2$
continuity, first on cylinders and then by approximation.

Take the limit along fixed measurable nearest-grid projections
on each box to obtain jointly measurable versions. On countable
dense parameter sets, equivalence of the image laws gives
$|G(V_{i,n}(t)^{-1}y)|\le M_i$ almost everywhere. On each face
where the extra parameters vanish, the versions for different
$n$ likewise agree on a countable dense set. Intersect over $i,n$
and extend by continuity. The
finite change of variables formula yields
\[
 \log r(\pi_n t,y)=
 \sum_{i=1}^n\int_0^{t_i}
 G_i\big(V_{i,n}(s,t_{i+1},\ldots,t_n)^{-1}y\big)\,\dd s ,
 \qquad G_i=\rho_{v_i}.
\]
For each fixed summand \eqref{ram:osc} gives uniform convergence
in $t$ since $\sum_j c_j\|v_j\|_{C^4}<\infty$. The summands
are bounded by $c_iM_i$. The uniform limit thus gives the required
continuous version. In particular, for $m\ge1$ we have
\begin{align*}
 |\log r(t,y)-\log r(t',y)|
 &\le \sum_{i\le m} M_i|t_i-t_i'|+2\sum_{i>m}c_iM_i\\
 &\quad+\sum_{i\le m}c_i C_i'
          \sum_{j>i}\|v_j\|_{C^4}|t_j-t_j'|.
\end{align*}
This modulus is uniform on the common set of full measure. For each fixed $t$, testing against bounded
continuous functions and using $R(\pi_n t)h\to R(t)h$ identifies
its exponential with the likelihood.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}\label{ram:main}
The map $U$ is a homeomorphism and $U_*\nu\sim\nu$. Moreover
\begin{equation}\label{ram:density}
 \frac{\dd(U_n)_*\nu}{\dd\nu}
 \longrightarrow \frac{\dd U_*\nu}{\dd\nu}=r_U
 \quad\text{in }L^\infty(\nu),\qquad
 C_*^{-1}\le r_U\le C_*\quad \nu\text{-a.e.}
\end{equation}
\end{theorem}
\begin{proof}
The contraction estimate and the uniform convergence of the
products give continuity of $U$ and of its inverse.

\emph{The finite-dimensional Jacobian.} In dimension $n$ let $t$ range over the box
$C_n=\prod_{i\le n}[-c_i,c_i]$. Extend the box slightly, to
$C_n'=\prod_{i\le n}[-(1+\epsilon)c_i,(1+\epsilon)c_i]$,
so that \eqref{ram:small} still holds with enlarged $K$.
Write $F_{y,n}(t)$ for the first $n$ output coordinates with
all input parameters after $n$ zero. Set $H_y(t)=t-F_{y,n}(t)$.
For $|s|$ sufficiently small the contraction $t\mapsto s+F_{y,n}(t)$
maps $C_n'$ into its interior. Thus $H_y$ is injective there,
its image contains a common neighborhood of zero, and
$\det H_y'(t)>0$. Let $\tau_n(y)$ be its zero padded with zeros.

For a nonnegative approximate identity $\chi_\delta$ supported
in the ball of radius $\delta$ and a bounded continuous $g$, use
deterministic changes of variables followed by $s=H_y(t)$.
This gives
\begin{align*}
 &\int_{C_n'}\E_\nu[g(R(t)h)\chi_\delta(t-(a_i(h))_{i\le n})]\,\dd t\\
 &\quad=\int g(y)\int_{C_n'}r(t,y)\chi_\delta(H_y(t))\,\dd t\,\nu(\dd y)\\
 &\quad\longrightarrow
 \int g(y)\frac{r(\tau_n(y),y)}
      {\det(I_n-(B_{ij}(\tau_n(y),y))_{i,j\le n})}\,\nu(\dd y).
\end{align*}
Lemma~\ref{ram:version} applies on the enlarged box, and its
restriction agrees on $C_n$ by continuity. If $\eta'<1$ denotes the contraction bound on $C_n'$, the
Jacobian is at least $1-\eta'$. Thus after substitution the
integrand against $\chi_\delta(s)\,\dd s$ is bounded by
$\|g\|_\infty(1-\eta')^{-1}\exp((1+\epsilon)\sum_{i\le n}c_iM_i)$.
This justifies the limit by continuity at $s=0$ and dominated
convergence in $y$. On the left the limit is $\E_\nu g(U_nh)$.

\emph{Uniform convergence of the densities.} Since
$\tau_n(y)=\pi_n F_y(\tau_n(y))$ and
$\tau(y)=F_y(\tau(y))$, the contraction estimate gives
\[
 \|\tau_n(y)-\tau(y)\|_2
   \le(1-\eta)^{-1}\|(I-\pi_n)c\|_2 .
\]
The truncated matrices converge in Hilbert--Schmidt norm and the
diagonal sums converge by \eqref{ram:entries}. The convergence is uniform outside a single null set.
Indeed each entry has a modulus of continuity in the parameter
independent of $y$, by compactness of its finite angle torus
and the insertion formula. Equation \eqref{ram:entries} gives
\begin{align*}
 \sum_{i>m\ {\rm or}\ j>m}|B_{ij}|^2
 &\le K^2\Big(\|b\|_2^2\sum_{i>m}L_i^2+
                    \|L\|_2^2\sum_{j>m}b_j^2\Big),\\
 \sum_{i>m}|B_{ii}|&\le K\sum_{i>m}L_i b_i .
\end{align*}
For two such matrices $B,D$ we have
\[
 |\operatorname{tr}(B^k-D^k)|
 \le k\eta^{k-1}\|B-D\|_{\rm HS},\qquad k\ge2,
\]
by expanding the difference and using two Hilbert--Schmidt factors
in each term. Thus \eqref{ram:det} converges uniformly along
the truncations. For the log likelihood,
\eqref{ram:osc} supplies a common modulus for each finite list
of summands and $\sum_{i>m} c_i M_i$ controls the rest.
Consequently the quotients converge in $L^\infty(\nu)$ to $r_U$.
The determinant and likelihood bounds give
$C_*^{-1}\le r_U\le C_*$. Since $U_nh\to Uh$, testing once more
against bounded continuous $g$ identifies $r_U\,\dd\nu$ with
$U_*\nu$. This proves \eqref{ram:density} and equivalence, also
on the completed sigma-field.
\end{proof}

\begin{example}
Take $a_i(h)=c_i\sin q_{z_i}(h)$ for a dense sequence
of labels and $v_i$ distinct Fourier modes with amplitudes small
enough for \eqref{ram:small}. All components are read before any
of the flows act. In the one-dimensional case put
$\theta=q_{z_1}(U^{-1}y)$. Then
\[
 B_{11}(\tau(y),y)=-D_{v_1}a_1(U^{-1}y)
       =c_1\cos\theta\,v_1(\theta),\qquad
 r_U(y)=\frac{r(c_1\sin\theta,y)}{1-c_1\cos\theta\,v_1(\theta)}.
\]
This is the factor in \eqref{rx:jac}.
\end{example}

The preceding formula uses the inverse points to specify a change
of variables. In the next chapter we use their derivatives to study
the joint distribution of the points themselves.

\EndHeading{Notes and comments}
For the construction of multiple Wiener integrals, the duality
between the derivative and the divergence, and the inequalities
of Meyer on Gaussian space, see \cite[Chapter 1]{N}. In the
welding problem the first variation and the score are taken
from \cite{C}. The coefficient representation and the rotation
mark are treated in \cite[Section 8]{D}. The connection and the
covector heat equation used here are discussed in
\cite[Section 3]{U}. For the conjugation of Fourier multipliers
by circle diffeomorphisms see \cite{EK}.

The proof of the divergence estimate uses the bilinear estimate
of Carbonaro and Dragi\v{c}evi\'c \cite{CD} and the vector maximal
inequality of Fefferman and Stein \cite{FSt}. The distinction
between the two higher Sobolev domains persists in
\eqref{advm:joint}. Already for $p=2$ at order two, replacing
the closure on the right by the entire potential space requires
that scalar cylinders form an operator core for $\widehat A$.
For the deterministic changes of coordinates underlying
Theorem~\ref{ram:main}, see \cite{FS,Fan}.
\chapter{Regularity of probability laws}\label{pt:III}

Let $h$ be a rotationally marked welding of law $\nu$,
$0<\kappa\le4$. The point $h^{-1}(z)$ is uniformly distributed
on the circle. For two distinct labels $z_1,z_2$, what can we say
about the joint law of $h^{-1}(z_1)$ and $h^{-1}(z_2)$? The two
derivatives are linearly independent, but become nearly parallel
when the points are close.

We shall first use the duality between the horizontal gradient $D$
and its adjoint $\delta$ to obtain criteria for the existence and
regularity of densities. For inverse marks we shall study separately
the regularity in the open set of distinct points and the behaviour
at its boundary. We shall then use weighted densities to define
generalized functionals and to condition on the values of the marks.

\section{Density criteria and integration by parts}\label{ch:07}

Let $F\in\Dom D$ be real. Suppose that some $u\in\Dom\delta$
satisfies $\langle DF,u\rangle_H=1$ almost surely. Given
$\varphi\in C_c^\infty(\R)$, set
$\Phi(t)=\int_{-\infty}^t\varphi(x)\,\dd x$. The chain rule gives
\[
 \E_\nu\varphi(F)
 =\E_\nu\langle D\Phi(F),u\rangle_H
 =\E_\nu[\Phi(F)\delta u]
 =\int_\R\varphi(x)\E_\nu[{\bf1}_{\{F>x\}}\delta u]\,\dd x .
\]
Consequently $F$ has density
$p_F(x)=\E_\nu[{\bf1}_{\{F>x\}}\delta u]$. In particular $F$
has no atoms, so dominated convergence gives the continuity of
$p_F$. Since $\E_\nu\delta u=0$,
\[
 p_F(x)=\E_\nu[({\bf1}_{\{F>x\}}-\nu(F>x))\delta u]
 \le\sqrt{\nu(F>x)\nu(F\le x)}\,\|\delta u\|_2 .
\]
On $\{\|DF\|_H>0\}$ the solution of least norm is
$u_0=DF/\|DF\|_H^2$. If this event has probability one,
\[
 \E_\nu\|u_0\|_H^2=\E_\nu\|DF\|_H^{-2}.
\]
Finiteness of this expectation gives the required square
integrability. To take the divergence of $u_0$ we shall also
estimate its derivative. We do this directly for a random vector.

\subsection{The response covariance of a random vector}\label{sec:7-1}
For a finite horizontal Fourier field $v$ and a cylinder $G\in\cC$,
recall that
\[
 D_vG=\langle DG,v\rangle_H,\qquad
 \rho_v=\delta v,\qquad \delta(Gv)=\rho_vG-D_vG .
\]

\passage{sub:7-1-1}

\label{sec:matrix}\label{bk:11}

Let $F=(F_1,\ldots,F_m)\in(\Dom D)^m$. For almost every
welding the first variations of $F$ define an operator
$A_F:H\to\R^m$. Put
\begin{equation}\label{ma:def}
 A_F v=(\langle DF_i,v\rangle_H)_i,\qquad
 \Gamma_F=A_FA_F^*,\qquad L_F=\lambda_{\min}(\Gamma_F).
\end{equation}
\begin{definition}\label{ma:cov-def}
The matrix $\Gamma_F=(\langle DF_i,DF_j\rangle_H)_{i,j=1}^m$ is the
\emph{response covariance matrix} of $F$. The vector $F$ has
\emph{full rank} on the event $\{L_F>0\}$.
\end{definition}

For angular observations we use local angular coordinates.
On $\{L_F>0\}$ put $U=A_F^*\Gamma_F^{-1}$ and denote its columns
by $U_i$. Given $a\in\R^m$, the field $Ua$ solves $A_Fv=a$.
Every other solution is $Ua+w$ with $w\in\ker A_F$. Since
$\operatorname{Ran}U=(\ker A_F)^\perp$,
\[
 \|Ua+w\|_H^2=a^\top\Gamma_F^{-1}a+\|w\|_H^2,\qquad
 \|U\|_{\rm op}^2=L_F^{-1}.
\]
Thus $L_F^{-1}$ is the largest minimum energy required to produce
a unit displacement in $\R^m$.

To differentiate $A_F$ we use the connection on the full space
introduced in Section~\ref{sec:3-2}, following \cite{U}. The space $\HH$ adds frequencies $0,\pm1$ with
squared norms $1,2,2$ for $l_j(x)=e^{\ii jx}$. Let $P:\HH\to H$
be the orthogonal projection, $\widehat D$ the full gradient and
$\nabla$ the metric covariant derivative. Thus $D=P\widehat D$
on $\cC$. Recall that $W^{2,4}$ is the domain of the closure in $L^4$
of $(\widehat D,\nabla\widehat D)$ on $\cC$.
Extend $A_F$ by zero on the low modes and view its rows as vectors in $\HH$. We use Hilbert tensor
norms unless the operator norm is indicated.

\passage{sub:7-1-2}

Index the real orthonormal horizontal Fourier basis $(e_j)$ by frequency and by cosine or sine. Let $J_N=\{(n,\sigma):2\le n\le N,\ \sigma\in\{c,s\}\}$ and let
$P_N$ project onto the span of $(e_j)_{j\in J_N}$. For
$\Gamma_{F,N}=A_FP_NA_F^*$, the Cauchy--Binet identity gives
\begin{equation}\label{ma:minor}
 \det\Gamma_{F,N}
 =\sum_{\substack{J\subset J_N\\ |J|=m}}
    \big|\det(D_{e_j}F_i)_{1\le i\le m,\,j\in J}\big|^2
 \ \uparrow\ \det\Gamma_F .
\end{equation}
Indeed $P_N\to P$ strongly and $A_FP=A_F$. Consequently
\[
 \{L_F>0\}=\bigcup_{N\ge2}\{\det\Gamma_{F,N}>0\},
 \qquad L_F\ge\lambda_{\min}(\Gamma_{F,N}).
\]
A single nonsingular minor therefore suffices to detect full rank.

For $F\in(\Dom D)^m$ and $\varphi\in C_c^\infty(\R^m)$ the chain rule gives
\begin{equation}\label{ma:chain}
 D\varphi(F)=A_F^*(\nabla\varphi)(F).
\end{equation}
Indeed, if $F^{(n)}\in\cC^m$ converges to $F$ in the first graph norm,
then $A_{F^{(n)}}\to A_F$ in $L^2$. Along a subsequence,
$F^{(n)}\to F$ almost surely. The error in the derivatives is bounded
in $L^2$ by
\[
 \|\nabla\varphi\|_\infty\|A_{F^{(n)}}-A_F\|_2+
 \big\| A_F^*\big(\nabla\varphi(F^{(n)})-\nabla\varphi(F)\big)\big\|_2 .
\]
The second term tends to zero by dominated convergence.
Closedness gives \eqref{ma:chain}. Hence, on $\{L_F>0\}$,
$\partial_i\varphi(F)=\langle D\varphi(F),U_i\rangle_H$.

We can transfer $\partial_i$ from the test function to a divergence
as soon as $L_F>0$ almost surely and $U_i\in\Dom\delta$. We shall
use an estimate for $\nabla U_i$.

\passage{sub:7-1-3}

Let $F\in(W^{2,4})^m$. The bound on $\nabla\widehat D F_i$ must
first be transferred to $\nabla D F_i$. This introduces the
commutator of the connection with $P$.

Use the full real orthonormal Fourier frame $(v_a)_a$, including
the low vectors in $J_{\rm low}=\{1,\cos x,\sin x\}$. For a vector field
$V$ with finitely many cylinder components, write
$\nabla_a V=D_{v_a}V+\Xi_{v_a}V$. With
$\omega_j=\|l_j\|_{\HH}^2$ in the complexified metric,
the metric connection of \cite[(3.4)--(3.5)]{U} is
\[
 \Xi_{l_j}l_k=\frac{\ii}{2}
 \left(j-k-\frac{(j+2k)\omega_j+(2j+k)\omega_k}
                       {\omega_{j+k}}\right)l_{j+k}.
\]
Write $\Xi_a=\Xi_{v_a}$. By the minimal $L^p$ graph of $\nabla$
we mean the closure of the graph on finite cylinder fields, taking
derivatives in all the frame directions.

For $u,v\in\HH$ put $(u\otimes v)w=u\langle v,w\rangle$.
Skew symmetry and $I-P=\sum_{v\in J_{\rm low}}v\otimes v$ give
\begin{align*}
 [\Xi_a,P]&=-\sum_{v\in J_{\rm low}}
 \big((\Xi_a v)\otimes v+v\otimes(\Xi_a v)\big),\\
 \sum_a\|[\Xi_a,P]\|_{\rm op}^2
 &\le 4|J_{\rm low}|\sum_{v\in J_{\rm low}}\sum_a\|\Xi_a v\|^2<\infty
\end{align*}
as in \cite[(3.21)]{U}. Indeed, for $q\in\{0,\pm1\}$ and
$|j|\ge4$ the high frequency weights satisfy
$(j-q)\omega_{j+q}=(j+2q)\omega_j$. Hence in
\eqref{eq:intro-conn}
\[
 c(j,q)=-\frac{(2j+q)\omega_q}{2\omega_{j+q}},\qquad
 \sum_{|j|\ge4}\frac{\|\Xi_{l_j}l_q\|^2}{\omega_j}
 =\sum_{|j|\ge4}|c(j,q)|^2\,\frac{\omega_{j+q}}{\omega_j}
 \le C\sum_{|j|\ge4}|j|^{-4}.
\]
Changing from the complex to the real orthonormal frame preserves
the sum. It follows that the finite-field identity
$\nabla_a(PV)=P\nabla_a V+[\Xi_a,P]V$ passes to the minimal graph.
For cylinders the full gradient belongs to this graph in $L^4$
by Proposition~\ref{prop:cov-minimal}. Approximating $F_i$
in $W^{2,4}$ and applying closedness row by row gives
\begin{equation}\label{ma:project}
 \nabla_a(DF_i)=P\nabla_a\widehat D F_i+
              [\Xi_a,P]\widehat D F_i,\qquad
 \nabla A_F\in L^4 .
\end{equation}

For $\epsilon>0$ put
$R_\epsilon=(A_FA_F^*+\epsilon I)^{-1}$ and
$U_\epsilon=A_F^*R_\epsilon$. Write $B_a=\nabla_a A_F$, with rows
$\nabla_a(DF_i)$.
For finite cylinder rows, compatibility with the metric gives
\[
 D_{v_a}(A_FA_F^*)=B_aA_F^*+A_FB_a^*,\qquad
 D_{v_a}R_\epsilon=-R_\epsilon(B_aA_F^*+A_FB_a^*)R_\epsilon .
\]
Applying the product rule to $A_F^*R_\epsilon$ yields
\begin{equation}\label{ma:inverse}
 \nabla_a U_\epsilon
 =(I-U_\epsilon A_F)B_a^*R_\epsilon
      -U_\epsilon B_a U_\epsilon .
\end{equation}
For $\sigma$ running over the singular values of $A_F$, the relevant
multipliers are $\epsilon/(\sigma^2+\epsilon)$,
$(\sigma^2+\epsilon)^{-1}$ and $\sigma/(\sigma^2+\epsilon)$.
In particular,
\[
 \|I-U_\epsilon A_F\|_{\rm op}\le1,\qquad
 \|U_\epsilon\|_{\rm op}^2\le\|R_\epsilon\|_{\rm op}
       =(L_F+\epsilon)^{-1}.
\]
These statements hold on the full space, with $I-U_\epsilon A_F$
acting as the identity on $\ker A_F$.

To extend \eqref{ma:inverse}, approximate the rows of $A_F$ in the
minimal $L^4$ graph by finite cylinder rows. For fixed $\epsilon$
their regularized inverses again have finite cylinder components,
by smooth composition on the bounded range of the entries.
Let $A_n$ denote the approximating matrices and pass to a
subsequence on which $A_n\to A_F$ almost surely. The corresponding
inverses converge in $L^4$ by the bound $\sqrt{m/\epsilon}$.
Write the right side of \eqref{ma:inverse}, in all directions, as
$T_\epsilon(A_F)\nabla A_F$. The preceding bounds give
\begin{align*}
 &\|T_\epsilon(A_n)\nabla A_n-T_\epsilon(A_F)\nabla A_F\|_4\\
 &\quad\le(2/\epsilon)\|\nabla A_n-\nabla A_F\|_4
   +\|(T_\epsilon(A_n)-T_\epsilon(A_F))\nabla A_F\|_4\longrightarrow0 .
\end{align*}
The last term tends to zero by continuity and dominated convergence.
Thus $U_\epsilon$ belongs columnwise to the minimal graph, with
\begin{equation}\label{ma:bounds}
 \|U_\epsilon\|^2\le m(L_F+\epsilon)^{-1},\qquad
 \|\nabla U_\epsilon\|\le 2(L_F+\epsilon)^{-1}\|\nabla A_F\|.
\end{equation}

\passage{sub:7-1-4}

In the integration by parts formula on Wiener space one takes
the divergence of each column of the right inverse
\cite[Section 2.1]{N}. Here the same argument uses
\eqref{ma:project} to account for the horizontal projection.

For a density $p$ on $\R^m$ the logarithmic derivative
$\nabla p/p$ on $\{p>0\}$ is called its score. We take derivatives
of a density in the weak sense and extend the score by zero on
$\{p=0\}$. Conditional expectations in products with $p$ are
understood with the same convention. We put $L_F^{-1}=+\infty$ on
$\{L_F=0\}$.

For $F\in(W^{2,4})^m$ consider the condition
\begin{equation}\label{ma:integrable}
 \E_\nu\big[L_F^{-1}+L_F^{-2}\|\nabla A_F\|^2\big]<\infty .
\end{equation}
In particular, $L_F^{-1}\in L^4(\nu)$ suffices, since
\[
 \E_\nu[L_F^{-2}\|\nabla A_F\|^2]
 \le \|L_F^{-1}\|_4^2\|\nabla A_F\|_4^2
\]
and \eqref{ma:project} applies.

\begin{theorem}\label{ma:main}
Under \eqref{ma:integrable},
$U_i\in\Dom\delta$, $F_*\nu=p\,\dd y$ and $\sqrt p\in W^{1,2}(\R^m)$.
Moreover,
\begin{align}
 \partial_i p(y)&=-p(y)\E_\nu[\delta U_i\mid F=y]\quad
       \text{for almost every }y,
       \label{ma:score}\\
 4\int_{\R^m}|\nabla\sqrt p|^2\,\dd y
 &\le\sum_{i=1}^m\|\delta U_i\|_2^2
 \le C_{m,\kappa}\E_\nu[L_F^{-1}+L_F^{-2}\|\nabla A_F\|^2].
 \label{ma:sqrt}
\end{align}
\end{theorem}
\begin{proof}
\emph{The divergence of the columns.}
By \eqref{ma:integrable}, $L_F>0$ almost surely.
The matrices $R_\epsilon$ converge almost surely to $\Gamma_F^{-1}$.
In \eqref{ma:inverse} the squared norm of the right hand side is bounded
by $4L_F^{-2}\|\nabla A_F\|^2$. Thus \eqref{ma:bounds} and dominated
convergence give $U_\epsilon\to U$ in the minimal $L^2$ graph.

Write $\widehat\delta=\widehat D^*$. For a vector $V$ in this graph
the full Hodge identity
\cite[(3.19)]{U} and closure give
\[
 \|\widehat\delta V\|_2^2
 \le\|\nabla V\|_2^2+C_\kappa\|V\|_2^2 .
\]
If $PV=V$, testing against cylinders gives
$\E_\nu\langle DG,V\rangle=\E_\nu\langle\widehat DG,V\rangle
 =\E_\nu[G\widehat\delta V]$. Thus $V\in\Dom\delta$ with
$\delta V=\widehat\delta V$. Applying this to the columns and
using \eqref{ma:bounds} gives
\[
 \sum_{i=1}^m\|\delta U_i\|_2^2
 \le m C_\kappa\E_\nu L_F^{-1}+4\E_\nu[L_F^{-2}\|\nabla A_F\|^2].
\]

\emph{The image measure.}
Let $\mu=F_*\nu$ and choose $g_i\in L^2(\mu)$ with
$g_i(F)=\E_\nu[\delta U_i\mid F]$. By $A_FU=I$ and \eqref{ma:chain},
\[
 \int\partial_i\varphi\,\dd\mu
 =\E_\nu\langle D\varphi(F),U_i\rangle
 =\int\varphi g_i\,\dd\mu,\qquad
 \varphi\in C_c^\infty(\R^m).
\]
For the centered Gaussian density $k_t$ of covariance $tI$,
$t>0$, put $p_t=k_t*\mu$. Then
$\partial_i p_t=-k_t*(g_i\mu)$ in distributions and pointwise.
Cauchy--Schwarz gives
\[
 4|\partial_i\sqrt{p_t}|^2
 =\frac{|k_t*(g_i\mu)|^2}{p_t}\le k_t*(g_i^2\mu).
\]
Since $\|\sqrt{p_t}\|_2=1$, the integrated bounds give weak
compactness in $H^1(\R^m)$. Rellich compactness on balls gives,
along a sequence $t\downarrow0$, a weak $H^1$ limit $u\ge0$
with $\sqrt{p_t}\to u$ in $L^2_{\rm loc}$. Thus $p_t\to u^2$
in $L^1_{\rm loc}$, while $p_t\,\dd y$ converges weakly to $\mu$.
Consequently $\mu=p\,\dd y$ with $p=u^2$, and the distributional
identity gives \eqref{ma:score}. Weak lower semicontinuity and
$\int g_i^2\,\dd\mu\le\|\delta U_i\|_2^2$ prove \eqref{ma:sqrt}.
\end{proof}

\subsection{Criteria for absolute continuity}\label{sec:7-2}
The integrability condition in Theorem~\ref{ma:main} controls a derivative
of the density. To obtain absolute continuity alone we can dispense
with inverse moments. In fact we may first condition the covariance
on the observation and then take its rank.

\passage{sub:7-2-1}

\label{sec:ac}\label{bk:12}

Let $F=(F_1,\ldots,F_m)$ with $F_i\in\Dom D$. Write
$\mu=F_*\nu$ and let $\mathcal L^m$ denote Lebesgue measure.
The entries of the response covariance $\Gamma_F$ are integrable.
Define the conditional matrix and its full rank set by
\[
 \overline\Gamma_F(F)=\E_\nu[\Gamma_F\mid F],\qquad
 U_F=\{y\in\R^m:\det\overline\Gamma_F(y)>0\}.
\]
We choose a positive semidefinite version.

For $1\le r\le m$ let $\mathcal H^r$ denote
$r$-dimensional Hausdorff measure on $\R^m$.

The implication from pointwise full rank to absolute continuity
is the energy image density theorem of Eriksson-Bique and Murugan
\cite[Theorem 1.7]{EM} applied to the response form. We give the
proof by normal currents in the Fourier frame, following
\cite[Section 4.2]{EM}. The essential point is to identify the
range of the conditional matrix with the span of a countable
family of vector fields on $\R^m$.

Enumerate the horizontal basis as $(e_j)_{j\ge1}$. Let $(g_k)_{k\ge1}$ be a countable family of
real bounded smooth cylinders dense in $L^2(\nu)$. Such a family
exists by separability and density of $\cC$. Write
$D_{e_j}F=(D_{e_j}F_i)_{i=1}^m$. For each pair define a finite
vector measure $T_{jk}$ and its density $b_{jk}$ by
\[
 T_{jk}=F_*(g_kD_{e_j}F\,\nu)=b_{jk}\mu,\qquad
 b_{jk}(F)=\E_\nu[g_kD_{e_j}F\mid F].
\]
For $\phi\in C_c^\infty(\R^m)$, \eqref{ma:chain} and the identity
$\delta(g_ke_j)=g_k\rho_{e_j}-D_{e_j}g_k$ give
\begin{align}
 \int_{\R^m}\nabla\phi\cdot\dd T_{jk}
  &=\E_\nu[g_k D_{e_j}\phi(F)]\notag\\
  &=\E_\nu[\phi(F)(g_k\rho_{e_j}-D_{e_j}g_k)].
 \label{ac:current}
\end{align}
Both $g_kD_{e_j}F$ and $\delta(g_ke_j)$ are integrable. Hence
$T_{jk}$ is a normal one-dimensional current. Indeed,
\[
 |T_{jk}|(\R^m)<\infty,\qquad
 \operatorname{div} T_{jk}=-F_*(\delta(g_ke_j)\nu),
\]
and the latter is a finite signed measure.

For $m=1$ put $\sigma_{jk}=F_*(\delta(g_ke_j)\nu)$. Since
$\sigma_{jk}(\R)=0$ we have
\begin{equation}\label{ac:scalar}
 T_{jk}(\dd y)=\sigma_{jk}((y,\infty))\,\dd y,\qquad
 \left\|\frac{\dd T_{jk}}{\dd y}\right\|_\infty
 \le\tfrac12\E_\nu|g_k\rho_{e_j}-D_{e_j}g_k|.
\end{equation}
Both sides in the measure identity have distributional derivative
$-\sigma_{jk}$. The possible constant density vanishes by testing on
translates tending to $+\infty$, since $T_{jk}$ has finite mass and
the tail tends to zero. Finally
$2|\sigma_{jk}((y,\infty))|\le|\sigma_{jk}|(\R)$.

The weights $g_k$ allow us to recover directions lost by
conditioning $D_{e_j}F$ alone.

\begin{lemma}\label{ac:span}
\begin{align*}
 \operatorname{Ran}\overline\Gamma_F(y)
   &=\operatorname{span}\{b_{jk}(y):j,k\ge1\}
        &&\text{for }\mu\text{-almost every }y,\\
 \operatorname{Ran}\Gamma_F
   &\subset\operatorname{Ran}\overline\Gamma_F(F)
        &&\nu\text{-almost surely}.
\end{align*}
\end{lemma}
\begin{proof}
For any bounded measurable column $a(y)\in\R^m$,
\begin{equation}\label{ac:square}
 a(F)^\top\overline\Gamma_F(F)a(F)
  =\E_\nu\left[\sum_j |a(F)\cdot D_{e_j}F|^2\,\middle|\,F\right].
\end{equation}
Let $a$ run through the columns of the projection onto
$\ker\overline\Gamma_F(y)$. This projection is measurable as the
limit of $(I+n\overline\Gamma_F(y))^{-1}$. By \eqref{ac:square},
\[
 a(F)\cdot D_{e_j}F=0\quad\text{a.s.},\qquad
 a(y)\cdot b_{jk}(y)=0\quad\mu\text{-a.e.}
\]
The first equality implies the range inclusion, and the second
gives one inclusion in the range identity.

Conversely take the projection onto the orthogonal complement of
the span of the $b_{jk}(y)$. Its columns are measurable, by
Gram--Schmidt on finite lists followed by pointwise convergence.
For each such column $a$,
\[
 \E_\nu[g_k\,a(F)\cdot D_{e_j}F]
       =\int a(y)\cdot b_{jk}(y)\,\mu(\dd y)=0 .
\]
Density in $L^2$ gives $a(F)\cdot D_{e_j}F=0$ for every $j$
almost surely. Thus \eqref{ac:square} places $a(y)$ in
$\ker\overline\Gamma_F(y)$ for $\mu$-almost every $y$.
\end{proof}

\passage{sub:7-2-2}

We can now state the criterion. In its second assertion
$r$ is an integer between $1$ and $m$.

\begin{theorem}\label{ac:main}
For any event $A$,
\begin{align}
 F_*({\bf1}_{A\cap\{\det\Gamma_F>0\}}\nu)
   &\ll {\bf1}_{U_F}\mu\ll\mathcal L^m ,\label{ac:image}\\
 {\bf1}_{\{\operatorname{rank}\overline\Gamma_F\ge r\}}\mu
   &\ll\mathcal H^r .\label{ac:rank}
\end{align}
\end{theorem}
\begin{proof}
Choose $m$ currents from \eqref{ac:current}, with densities
$b_1,\ldots,b_m$. On the set
$E=\{y:\det[b_1(y),\ldots,b_m(y)]\ne0\}$ the restriction
$\mathbf 1_E\mu$ is absolutely continuous with respect to each mass
measure $|b_i|\mu$. Their unit directions $b_i/|b_i|$ span
$\R^m$ there. The normal current criterion of De Philippis and
Rindler \cite[Corollary 1.12]{DPR} gives
$\mathbf 1_E\mu\ll\mathcal L^m$ when applied to the original
currents and the restricted measure $\mathbf 1_E\mu$.
For $m=1$ this follows directly from \eqref{ac:scalar}.
The countable union of the sets $E$ covers $U_F$ up to a null set
by Lemma~\ref{ac:span}. The range inclusion in that lemma proves
the first absolute continuity in \eqref{ac:image}.

To prove \eqref{ac:rank} it suffices to take integer $r$.
Indeed the rank condition is unchanged upon replacing $r$ by
$\lceil r\rceil$, and an $\mathcal H^r$-null set is also
$\mathcal H^{\lceil r\rceil}$-null. Let $B\subset\R^m$ be measurable with
$\mathcal H^r(B)=0$. Every projection onto $r$ coordinates has
Lebesgue outer measure zero, since the projection is Lipschitz.

For a set $I$ of $r$ coordinate indices write $\pi_I$ for the
corresponding projection and $F_I=\pi_I F$. Then
\[
 \overline\Gamma_{F_I}(F_I)
   =\E_\nu[\pi_I\overline\Gamma_F(F)\pi_I^\top\mid F_I].
\]
As in \eqref{ac:square}, the matrix inside the expectation has
range contained in the range of the left side almost surely.
Choose a measurable Lebesgue null superset $B_I$ of $\pi_I B$. By
\eqref{ac:image} applied to $F_I$,
\begin{align*}
 &\nu\{F\in B,\ \det(\pi_I\overline\Gamma_F(F)\pi_I^\top)>0\}\\
 &\qquad\le\nu\{F_I\in B_I\cap U_{F_I}\}=0 .
\end{align*}
Every positive semidefinite matrix of rank at least $r$ has some
positive principal minor of order $r$. Taking the finite union
proves \eqref{ac:rank}.
\end{proof}

One can also condition on part of a vector. The relevant
derivatives are those left over after orthogonal projection
away from the observed coordinates.

For $F=(Y,Z)$ of dimensions $p,q\ge1$ set
$A=\Gamma_Y$, $B=(\langle DY_i,DZ_j\rangle_H)_{ij}$ and
$C=\Gamma_Z$. On $\{\det A>0\}$ let $\Pi_Y$ project in $H$ onto
$\operatorname{span}\{DY_1,\ldots,DY_p\}$. Define
\[
 S=C-B^\top A^{-1}B
   =\big(\langle(I-\Pi_Y)DZ_i,(I-\Pi_Y)DZ_j\rangle_H\big)_{ij},
 \qquad E=\{\det A>0,\ \det S>0\}.
\]

\begin{corollary}\label{ac:condition}
For almost every $y$ under the law of $Y$,
\[
 \nu\{Z\in\dd z,\ E\mid Y=y\}\ll\mathcal L^q(\dd z).
\]
\end{corollary}
\begin{proof}
On $E$ the block determinant is $\det A\det S>0$.
Let $p_E(y,z)$ be the density of $F_*({\bf1}_E\nu)$ given by
Theorem~\ref{ac:main}, and put $r_E(y)=\int p_E(y,z)\,\dd z$.
With $\mu_Y$ the law of $Y$, the marginal
$r_E(y)\,\dd y$ is dominated by $\mu_Y$. Disintegration gives
the conditional density
\[
 \frac{\dd(r_E\mathcal L^p)}{\dd\mu_Y}(y)
       \frac{p_E(y,z)}{r_E(y)}
\]
where $0<r_E(y)<\infty$, with value zero elsewhere. This also covers
a singular component of $\mu_Y$ outside the restriction.
\end{proof}

The rank also detects the dimension of a smooth constraint.
If $M$ is a smooth embedded submanifold of $\R^m$ of dimension
$r\ge1$, then almost surely on $\{F\in M\}$,
$\operatorname{Ran}\Gamma_F\subset T_F M$. Moreover,
\[
 F_*({\bf1}_{\{F\in M,\ \operatorname{rank}\Gamma_F=r\}}\nu)
       \ll\mathcal H^r|_M ,
\]
as follows from \eqref{ac:rank} and Lemma~\ref{ac:span}.
For the inclusion, take a local defining function $u$ of $M$
multiplied by a smooth cutoff equal to one on a smaller chart.
The scalar case of \eqref{ac:image} and the chain rule give
\[
 0=D(u(F))=A_F^*\nabla u(F)\quad\text{a.s. on }\{u(F)=0\}.
\]
Apply this identity to a defining system in each of a countable
family of smaller charts covering $M$.

\begin{example}
For $z\in\T$, write $q_z=h^{-1}(z)$. Let $F=(\cos q_z,\sin q_z)$ and $e(x)=(-\sin x,\cos x)$.
Since $Dq_z=-k_{q_z}$ in an angular chart and $K(0)=1/2$,
\[
 \Gamma_F=\tfrac12 e(q_z)e(q_z)^\top,\qquad
 \overline\Gamma_F(F)=\Gamma_F .
\]
The rank is one. The law is normalized length measure on the
unit circle in $\R^2$, in agreement with \eqref{ac:rank}. The
mean of the same matrix is $I_2/4$. Thus replacing the conditional
expectation in \eqref{ac:rank} by an ordinary expectation would
incorrectly imply that the circle law has a planar density.
\end{example}

\passage{sub:7-2-3}

We now verify full rank for two types of observation made on the
same welding. Let $d\ge1$, and for real
$A_1,\ldots,A_d\in C^\infty(\T^2)$ put
\[
 J_{A_i}(h)=\int_\T A_i(x,h(x))\,\lambda(\dd x),\quad
 B_i=\partial_2 A_i,\quad J=(J_{A_1},\ldots,J_{A_d}).
\]
For $m\ge0$ fix distinct labels $z_1,\ldots,z_m$, put
$q_y=h^{-1}(y)$ and write $Q_z=(q_{z_1},\ldots,q_{z_m})$.
Covariances of angles use local angular coordinates.
Consider either of the following two classes.
\begin{enumerate}[label=\roman*.]
\item The $B_i$ are linearly independent on $\T^2$ and
$x\mapsto B_i(x,y)$ is real analytic for each $y$.
\item $A_i(x,y)=a_i(x)b(y)$, the smooth functions $a_i$ are linearly
independent, and the zero set of $b'$ has empty interior.
\end{enumerate}

\begin{example}\label{ac:examples}
The first class includes the real and imaginary parts of any finite
list of distinct Fourier observations
\[
 \int_\T e^{\ii(px+qh(x))}\,\lambda(\dd x),
 \qquad (p,q)\in\Z\times\{1,2,\ldots\}.
\]
Indeed the frequencies and their negatives are distinct, and
$\partial_2$ acts invertibly on each sine and cosine pair.
The second class includes $b(y)=\sin y$ and nonzero smooth bumps
$a_i$ of disjoint supports. An invertible real
linear recombination preserves the respective hypotheses.
\end{example}

We first isolate the marks. Their absolute continuity will also
exclude certain relations among the derivatives of the averages.

\begin{lemma}\label{ac:angles}
For $m\ge1$, $(Q_z)_*\nu\ll\lambda^{\otimes m}$.
\end{lemma}
\begin{proof}
Cover the circle by smaller arcs whose angular lifts agree there
with smooth periodic real functions. For each such function $\psi$,
Proposition~\ref{fd:point} gives
$\psi(q_y)\in\Dom D$ with
$D_v\psi(q_y)=-\psi'(q_y)v(q_y)$ for finite horizontal fields $v$.
On a product of smaller arcs a real relation among the rows of the
derivative thus implies
\[
 \sum_{j=1}^m u_j e^{\ii n q_{z_j}}=0,\qquad 2\le n\le m+1.
\]
The determinant is a Vandermonde determinant times
$\prod_j e^{2\ii q_{z_j}}$, which is nonzero by injectivity.
Apply \eqref{ac:image} with the event that $Q_z$ lies in the chosen
product and take a finite cover.
\end{proof}

Write $\dd h$ for the Stieltjes measure of an increasing lift, of
mass $2\pi$ on the circle. A measure annihilating the horizontal frame can still
have Fourier modes $0,\pm1$. We shall exclude this possibility for
linear combinations of graph derivatives, allowing the coefficients
to depend on the welding.

For $c\in\R^d$ put
$B_c(x,y)=\sum_i c_i B_i(x,y)$ and let
$V_0=\operatorname{span}\{1,\cos x,\sin x\}$.

\begin{lemma}\label{ac:ode}
Almost surely, for all $c\in\R^d$ and $g\in V_0$,
\begin{equation}\label{ac:low}
 B_c(x,h(x))\,\dd h(x)=g(x)\,\dd x\quad\Longrightarrow\quad g=0 .
\end{equation}
\end{lemma}
\begin{proof}
Pushing forward by $h$ and writing $q(y)=q_y$ gives
\[
 \sum_i c_i B_i(q(y),y)\,\dd y=g(q(y))\,\dd q(y).
\]
If $g\ne0$, some closed interval $[a,b]\subset(0,2\pi)$ of positive
length with rational endpoints satisfies
$\inf_{[a,b]}|g(q(y))|>0$. Division shows that any lift $u$ of $q$
on that interval has continuous derivative and solves
\[
 u'=\frac{\sum_i c_i B_i(u,y)}{g(u)},\qquad u(a)=s.
\]
Fix $d+5$ distinct labels $y_1,\ldots,y_{d+5}$ in $(a,b)$.
Writing $g(x)=g_0+g_1\cos x+g_2\sin x$, consider the map
\[
 (s,c,g_0,g_1,g_2)\longmapsto
 \big(u(y_1),\ldots,u(y_{d+5})\big)\pmod {2\pi}.
\]
Its domain, the parameters for which $u$ exists on $[a,b]$ and
$g(u)$ never vanishes, is open in $\R^{d+4}$.
Indeed each such trajectory has a compact tube on which the
denominator stays separated from zero under small parameter
perturbations. Smooth dependence for ordinary differential equations
on this tube makes the map $C^1$. Its domain is covered by countably
many compact cubes on which the map is Lipschitz. Since $d+4<d+5$,
the image is $\lambda^{\otimes(d+5)}$-null.
Lemma~\ref{ac:angles} excludes this image almost surely.
There are countably many intervals to consider.
\end{proof}

We return to the two classes of functions $A_1,\ldots,A_d$
considered above.

\begin{theorem}\label{ac:joint}
In either class,
\begin{align*}
 \operatorname{rank}\Gamma_{(J,Q_z)}&=d+m
       \quad \nu\text{-almost surely},\\
 (J,Q_z)_*\nu&\ll\mathcal L^d\otimes\lambda^{\otimes m}.
\end{align*}
In particular the conditional law of $J$ given $Q_z$ is almost surely
absolutely continuous.
\end{theorem}
\begin{proof}
For $A(x,y)=a(x)b(y)$ write $J_{a,b}=J_A$. Substitution and
Stieltjes integration by parts as in \eqref{fd:stieltjes} and \cite{C} give
\begin{equation}\label{ac:graph}
 D_vJ_A=-J_{(av)',b}
       =\frac1{2\pi}\int_\T v(x)\partial_2A(x,h(x))\,\dd h(x).
\end{equation}
The last expression is bounded by
$C\|v\|_H\|\partial_2 A\|_\infty$ since $H$ embeds into $C(\T)$.
The bound holds for finite tensor sums by the integral formula.
Approximation in $C^1(\T^2)$ by trigonometric polynomials and
closedness give $J_{A_i}\in\Dom D$ with the same integral formula.

Work on a common set of full measure for Lemma~\ref{ac:ode} and
the derivative identities in the countable Fourier frame and the
finitely many charts.
A relation with coefficients $(c,u)\in\R^d\times\R^m$ among the
derivative rows in angular charts would imply that
\[
 \sum_i c_i B_i(x,h(x))\,\dd h(x)
        -2\pi\sum_j u_j\delta_{q_{z_j}}
\]
annihilates all sines and cosines of frequencies at least two.
Uniqueness of Fourier coefficients for finite measures identifies
this measure with $g(x)\,\dd x$ for $g$ as in \eqref{ac:low}.
Since $\dd h$ has no atoms, all $u_j$ vanish. Lemma~\ref{ac:ode}
then gives $g=0$. Full support of $\dd h$ and continuity imply
\begin{equation}\label{ac:relation}
 \sum_i c_i B_i(x,h(x))=0\qquad(x\in\T).
\end{equation}

In class ii, $b'(h(x))\ne0$ on a dense set. Hence
$\sum_i c_i a_i=0$ everywhere and $c=0$.

In class i,
independence gives $d$ pairs $(x_j,y_j)$ at which the evaluation
matrix is invertible. Perturbing the $y_j$ we may take them distinct.
Fix these labels. The analytic function
\[
 (t_1,\ldots,t_d)\longmapsto\det[B_i(t_j,y_j)]_{i,j=1}^d
\]
is nonzero at $(x_1,\ldots,x_d)$. Its zero set is null by induction
and Fubini. Indeed the exceptional first $d-1$ coordinates for which
the last variable gives the zero function lie in the null set of
the slice at $t_d=x_d$. All other fibres have isolated zeros.
Lemma~\ref{ac:angles} gives invertibility at $t_j=q_{y_j}$
almost surely. Evaluating \eqref{ac:relation} at these points yields
$c=0$.

Thus the derivative rows are independent. Applying
\eqref{ac:image} in the finite angular cover gives the joint law
assertion. Disintegration as in Corollary~\ref{ac:condition}
gives the conditional assertion.
\end{proof}

\subsection{Smoothness by repeated integration by parts}\label{sec:7-3}
Suppose we have written
$\E_\nu[G\,\partial_i\phi(F)]=\E_\nu[\phi(F)H_iG]$.
A second integration by parts requires control of $H_iG$ in
the same class as $G$. We shall construct such a class using
the Fourier directions. The number of directions needed to
invert the covariance will be allowed to depend on the welding.

\passage{sub:7-3-1}

\label{sec:higher}\label{bk:13}

For a horizontal basis index $j=(n,\sigma)$ put $n_j=n$ and
$D_j=D_{e_j}$. On $L^p(\nu)$, $1<p<\infty$, we take $D_j$
to be the generator of the group
$S_tG(h)=G(h\circ\psi_t^{e_j})$ for the flow of $e_j$. For a word $w=(j_1,\ldots,j_l)$
let $D_w=D_{j_1}\cdots D_{j_l}$ with $D_\varnothing=I$, and set
\[
 s_{k,p,B}(G)=\max_{0\le l\le k}\ 
  \sup_{|w|=l}\frac{\|D_wG\|_p}
                  {\prod_{a=1}^l(1+n_{j_a})^B},\qquad B\ge0 .
\]
Use the value $+\infty$ if a derivative does not exist.
\begin{definition}\label{hi:test-def}
A random variable $G$ is a \emph{smooth directional test} if for
each integer $k\ge0$ there is a $B\ge0$ such that $s_{k,p,B}(G)<\infty$
for every $1<p<\infty$.
\end{definition}

Denote this space by $\mathcal S$, allowing complex tests with
bilinear duality. The exponent $B$ may depend on $k$ but is
uniform in $p$.

For a real $F\in\mathcal S^m$ use the finite matrices
\[
 A_N=(D_jF_i)_{1\le i\le m,\,j\in J_N},\qquad
 \Gamma_{F,N}=A_N A_N^\top,\qquad B_N=\det\Gamma_{F,N}.
\]
These matrices involve only finitely many derivatives, even
when $\sum_j|D_jF|^2$ diverges. We require that for some $a>0$
\begin{equation}\label{hi:nd}
 \nu\{B_N\le2N^{-a}\}=O_M(N^{-M})
 \quad\text{for every }M>0,\qquad N=2,4,8,\ldots .
\end{equation}
For an ordered list $\alpha=(i_1,\ldots,i_l)$ of coordinates put
$\partial_\alpha=\partial_{i_1}\cdots\partial_{i_l}$.

Our aim is to transfer $\partial_\alpha$ in
$\E_\nu[G\,\partial_\alpha\phi(F)]$ to the weight $G$. We first
give two ways of checking \eqref{hi:nd} when the full horizontal
gradient exists.

Condition \eqref{hi:nd} holds, for instance, if the Gram determinant
associated with a fixed finite family of horizontal Fourier fields
has all inverse moments. Indeed, write $V$
for their coefficient matrix in $J_{N_0}$ and $R=A_{N_0}V$.
For $N\ge N_0$,
\[
 RR^\top\le\|V\|_{\rm op}^2\Gamma_{F,N},\qquad
 \nu\{B_N\le 2N^{-a}\}
 \le (2\|V\|_{\rm op}^{2m})^q N^{-aq}\E_\nu[(\det RR^\top)^{-q}]
\]
for every $q>0$. The following sufficient conditions permit the
number of fields to grow with $N$. Take
$F\in\mathcal S^m\cap(\Dom D)^m$ with $\|A_F\|\in\bigcap_{p>1}L^p$.
Then $A_N$ represents $A_FP_N$ on the range of $P_N$. For $s>0$ put
\[
 C_s=\sum_j(1+n_j)^{-2s}(D_jF)(D_jF)^\top .
\]

\begin{proposition}\label{hi:trunc}
Either of the following conditions implies \eqref{hi:nd}.
\begin{enumerate}[label=\roman*.]
\item $L_F^{-1}$ has all positive moments and for some $d>0$,
$\|A_F(I-P_N)\|_{L^p(\nu)}\le C_pN^{-d}$ for all $p>1$.
\item For some $s>0$, $\lambda_{\min}(C_s)^{-1}$ has all
positive moments.
\end{enumerate}
\end{proposition}
\begin{proof}
In the first case
$\lambda_{\min}(\Gamma_{F,N})\ge L_F-\|A_F(I-P_N)\|^2$.
Outside an event of probability $O_M(N^{-M})$ we have
$L_F\ge 2N^{-d}$ and $\|A_F(I-P_N)\|^2\le N^{-d}$, by Markov's
inequality at arbitrarily high orders. Thus $B_N\ge N^{-md}$
there. Choose $a>md$.

In case ii,
\[
 \lambda_{\min}(\Gamma_{F,N})\ge
 \lambda_{\min}(C_s)-N^{-2s}\|A_F\|^2 .
\]
Apply the same argument with $d=s$ and choose $a>ms$.
\end{proof}

\passage{sub:7-3-2}

For each fixed $j$, Theorems~\ref{fd:likelihood} and~\ref{rx:acl}
identify the generator in $L^p$ with the closure of $D_j$ on
$\cC$. On $\Dom D$, approximation by cylinders and
closedness of the generator identify $D_jG=\langle DG,e_j\rangle$
in $L^2$. For $G,V\in\mathcal S$ we have
\begin{equation}\label{hi:dual}
 \E_\nu[G D_j V]=\E_\nu[V(\rho_{e_j}G-D_jG)] .
\end{equation}
Indeed the derivative of the likelihood at zero is $\rho_{e_j}$
in $L^2$, and the product difference quotient converges in $L^2$
by the two $L^4$ difference quotients. More generally,
\[
 \frac{S_t(GV)-GV}{t}=\frac{S_tG-G}{t}S_tV+
 G\frac{S_tV-V}{t}
\]
gives the product rule in $L^p$ from the two $L^{2p}$ graphs.
The integral mean value formula proves the corresponding chain
rule for smooth maps with derivatives of polynomial growth.
Iteration and H\"older's inequality show that $\mathcal S$ is
an algebra stable under these compositions and each fixed $D_j$.

For the normalized interior map $f=f_h$ and its stress
coefficients in \eqref{fd:stress} recall from
\eqref{fd:rho} that $\rho_{l_n}=\ii\overline{t_n}$ and
$\rho_{l_{-n}}=-\ii t_n$ for $n\ge2$.
Each $t_n$ is a polynomial of weighted degree $n$ in the
coefficients of $f$, with weight $j$ on the coefficient of $w^{j+1}$.

To iterate \eqref{hi:dual} we need a bound on the derivatives
of the scores, uniform in the choice of directions. For $k\ge |w|$,
\begin{equation}\label{hi:poly}
 \|D_w\rho_{e_j}\|_\infty
 \le C_{k,\kappa}(1+n_j)^{k+3}
                  \prod_{a=1}^{|w|}(1+n_{j_a})^{k+3}.
\end{equation}
On normalized univalent
maps $\|t_n\|_\infty\le C_\kappa(1+n)^3$ by
\eqref{eq:ordered-stress} with $\eta=2$. At each differentiation
\eqref{eq:ordered-derivation} bounds the cost on a homogeneous polynomial of
degree $d$ by $C(d+n_{j_a})$, and the output degrees are at most
$d+n_{j_a}$. Splitting the real field into two modes gives the
bound $C_k(1+n_j+\sum_a n_{j_a})^{k+3}$, implying
\eqref{hi:poly}. The coefficient variations along each real
flow are bounded for fixed indices, hence are generator
derivatives by dominated convergence.

Cylinders and smooth functions of finitely many inverse points
belong to $\mathcal S$. For the former iterate
$D_vJ_{a,b}=-J_{(av)',b}$, and for the latter iterate
$D_v q_z=-v(q_z)$ in periodic coordinates. Each derivative of a
basis function up to order $k$ costs at most $C_k(1+n_j)^k$.
Both families also satisfy the tail estimate in part i of
Proposition~\ref{hi:trunc} with $d=1$. Indeed
\[
 |D_j J_{a,b}|
 \le\|a e_j\|_\infty\,\operatorname{Var}_{\T}(b\circ h)
 \le C_{a,b}\,n_j^{-3/2},
 \qquad |e_j(q_z)|\le C n_j^{-3/2}
\]
by Stieltjes integration by parts and monotonicity of $h$.
Here $\operatorname{Var}_{\T}$ denotes total variation.

The covariant spaces of Definition~\ref{new:joint} give another
source of tests. In fact
\[
 \bigcap_{k\ge1,\ 1<p<\infty}W^{k,p}\subset\mathcal S .
\]
 On cylinders replace an ordinary derivative
of a tensor component by its covariant derivative plus one
connection term in each slot. Formula~\eqref{eq:intro-conn} sends two modes to their sum with a
coefficient bounded by $C(1+|j|+|k|)^4$. Each word of length
$l$ thus gives at most $C_l$ components of covariant derivatives
through order $l$, evaluated on modes of frequency at most
$\sum_a n_{j_a}$, with at most $l$ connection factors.
Since $\|l_n\|_{\HH}\le C(1+|n|)^2$, we get
\[
 \|D_wG\|_p\le C_l(1+\textstyle\sum_a n_{j_a})^{6l}
                    \|G\|_{W^{l,p}} .
\]
Approximate in the joint graph and apply closedness of the
individual generators successively to the suffixes of $w$.

\passage{sub:7-3-3}

Return to $F\in\mathcal S^m$ satisfying \eqref{hi:nd}. We no
longer require a square summable gradient. Take $G\in\mathcal S$.
We split $G$ according to the first dyadic scales at which $B_N$
is sufficiently large. Fix $a$ as in \eqref{hi:nd}. Take a smooth
nondecreasing
$\chi:\R\to[0,1]$ equal to zero on $(-\infty,1]$ and one on
$[2,\infty)$. Put $\chi_N=\chi(N^aB_N)$, $\chi_1=0$, and
$\tau_N=\chi_N-\chi_{N/2}$ for dyadic $N\ge2$. By monotonicity
and \eqref{hi:nd},
\[
 0\le\tau_N\le1,\qquad\sum_N\tau_N=1\quad\nu\text{-almost surely}.
\]
Choose a smooth function $f$ vanishing on $(-\infty,1/2]$
and equal to $1/t$ for $t\ge1$. Write $\operatorname{adj}$
for the classical adjugate and define
\begin{align}
 U_N&=A_N^\top\operatorname{adj}(\Gamma_{F,N})\,N^a f(N^aB_N),
 \label{hi:lift}\\
 L_{i,N}V&=\sum_{j\in J_N}(\rho_{e_j}-D_j)((U_N)_{ji}V),
 & H_iG&=\sum_N L_{i,N}(\tau_N G).\label{hi:series}
\end{align}
On $\{N^aB_N\ge1\}$ we have $A_NU_N=I$. There are two ways
to repeat the integration by parts. Iteration of $H_i$ gives weights
in $\mathcal S$. To estimate a density using only finitely many
derivatives of $G$, we iterate $L_{i,N}$ at fixed $N$ and sum
after the last transfer. The two weights will give the same
integrals against functions of $F$.

\begin{lemma}\label{hi:decay}
The series defining $H_iG$ in \eqref{hi:series} converges in each
finite word graph in $L^p$, $1<p<\infty$, and $H_iG\in\mathcal S$.
For $l=|\alpha|\ge1$ and $B\ge0$,
\begin{equation}\label{hi:direct}
 \sum_N\|L_{i_l,N}\cdots L_{i_1,N}(\tau_N G)\|_1
       \le C_{F,l,B}\,s_{l,2,B}(G).
\end{equation}
\end{lemma}
\begin{proof}
For $N>2$, $\tau_N$ and all its directional derivatives vanish
outside
\[
 E_N=\{N^a B_N\ge1,\ (N/2)^aB_{N/2}\le2\}.
\]
For $N=2$ drop the second condition. This follows by the chain
rule, including at the endpoints since $\chi$ is flat there.
In particular $\nu(E_N)=O_M(N^{-M})$ for every $M$.

We must keep the frequencies in $D_w$ unrestricted, even when
the transfer uses only $J_N$. Fix $k\ge0$ and choose
$B'\ge k+l+3$ controlling $F$ through order $k+l+1$. Put $W(w)=\prod_{j\in w}(1+n_j)^{B'}$
with repetitions. For a coefficient $C_N$ equal to any entry of
$U_N$, a score with $j\in J_N$ or $\tau_N$, the product and
chain rules give, for $|w|\le k+l$,
\begin{equation}\label{hi:cost}
 \|D_w C_N\|_p\le C_p N^d W(w)
\end{equation}
for some finite $d$ independent of $p,N,w$. To see this, an
entry of $A_N$ costs at most $C_p(1+N)^{B'}W(w)$.
Each entry of $\Gamma_{F,N}$ is a sum of at most $2N$ products
of two such entries. The determinant and cofactors have degree
at most $m$ in these sums. Differentiation of a cutoff or $f$
through order $k+l$ introduces at most $k+l$ additional factors
$N^a$ and derivatives of the determinant. H\"older's inequality
only increases the moment order of each factor. In every product
the external subwords partition $w$, so their weights multiply
to $W(w)$. This proves \eqref{hi:cost}, using \eqref{hi:poly}
for the score.

Expand $D_wL_{i_l,N}\cdots L_{i_1,N}(\tau_NG)$ for $|w|\le k$.
There are at most $C_{k,l}N^l$ terms. Each has a derivative of
$\tau_N$, at most $2l$ other coefficient factors, and one
derivative of $G$ of order at most $k+l$. At most $l$ indices
are internal, all of frequency at most $N$. Taking $B'$ also
large enough for $G$ and using H\"older on $E_N$, we obtain
\[
 \sup_{|w|\le k}\frac{\|D_w L_{i_l,N}\cdots L_{i_1,N}(\tau_NG)\|_p}
                         {W(w)}
 \le C_p N^{d'}\nu(E_N)^{1/(2p)}
\]
for some finite $d'$. The right side is summable. Take $l=1$ and
use closedness of the generators successively along each word
to obtain $H_iG\in\mathcal S$.

For $k=0$ leave the
derivative of $G$ in $L^2$, bounded by
$(1+N)^{lB}s_{l,2,B}(G)$. Apply \eqref{hi:cost} to the other
factors with product in $L^4$, and use
$\|{\bf1}_{E_N}\|_4=\nu(E_N)^{1/4}$. Summation proves
\eqref{hi:direct}.
\end{proof}

For the maps $H_i$ of \eqref{hi:series} write
$H_\alpha=H_{i_l}\cdots H_{i_1}$ and $H_\varnothing=I$.
Take $G\in\mathcal S$ and $\phi\in C_b^\infty(\R^m)$.

\begin{theorem}\label{hi:main}
Assume \eqref{hi:nd}. There are linear maps
$H_i:\mathcal S\to\mathcal S$ such that
\begin{align}
 \E_\nu[G\,\partial_\alpha\phi(F)]
 &=\E_\nu[\phi(F)H_\alpha G],\label{hi:ibp}\\
 F_*(G\nu)&=p_{F,G}(y)\,\dd y,\qquad p_{F,G}\in C_b^\infty(\R^m),
 \label{hi:smooth}\\
 \partial_\alpha p_{F,G}
 &=(-1)^l p_{F,H_\alpha G}.\label{hi:value}
\end{align}
For every integer $r\ge0$ and every real $B\ge0$,
\begin{equation}\label{hi:bound}
 \|p_{F,G}\|_{C_b^r}\le C_{F,r,B}\,s_{r+m+1,2,B}(G).
\end{equation}
\end{theorem}
\begin{proof}
If $V\in\mathcal S$ vanishes off $E_N$, the chain rule and \eqref{hi:dual}
give
\[
 \E_\nu[V\partial_i\phi(F)]
 =\sum_{j\in J_N}\E_\nu[V(U_N)_{ji}D_j\phi(F)]
 =\E_\nu[\phi(F)L_{i,N}V].
\]
Take $V=\tau_N G$ and sum by Lemma~\ref{hi:decay}.
Since $H_iG\in\mathcal S$, iteration gives \eqref{hi:ibp}.

For the estimate, observe that every term in
$L_{i_l,N}\cdots L_{i_1,N}(\tau_NG)$ contains $\tau_N$ or one
of its derivatives, hence vanishes off $E_N$. Thus
\[
 \E_\nu[G\,\partial_\alpha\phi(F)]
 =\sum_N\E_\nu[\phi(F)L_{i_l,N}\cdots L_{i_1,N}(\tau_NG)] .
\]
For $\xi\in\R^m$ with
$|\xi|\ge1$ choose $i$ with $|\xi_i|\ge|\xi|/\sqrt m$. Take
$\phi(y)=e^{-\ii\xi\cdot y}$ and $\alpha=(i,\ldots,i)$ of length
$k$. By \eqref{hi:direct},
\[
 |\E_\nu[G e^{-\ii\xi\cdot F}]|
 \le C_{F,k,B}(1+|\xi|)^{-k}s_{k,2,B}(G).
\]
The estimate extends to the unit ball by increasing the constant.
For $k=r+m+1$ the right side is integrable against
$(1+|\xi|)^r\,\dd\xi$ whenever $s_{k,2,B}(G)<\infty$. For each
$r$ such a $B$ exists. Fourier inversion gives \eqref{hi:smooth}
and \eqref{hi:bound}. Testing against $C_c^\infty$ in \eqref{hi:ibp} proves
\eqref{hi:value}, first in distributions and then pointwise.
\end{proof}

\passage{sub:7-3-4}

Only the behavior of the determinants near the observations in
question enters a local regularity criterion. Let $V\subset\R^m$
be open. Replace \eqref{hi:nd} by the condition
that for each compact $K\subset V$ there is $a=a_K>0$ such that
\begin{equation}\label{hi:local}
 \nu\{F\in K,\ B_N\le2N^{-a}\}=O_{K,M}(N^{-M})
 \quad\text{for every } M>0 .
\end{equation}
For $G=1$ write $p_F=p_{F,1}$. On a ball $O$ whose closure lies
in $V$ choose $\chi_0\in C_c^\infty(V)$ equal to one near the
closure, and in \eqref{hi:series} use $a$ for
$K=\operatorname{supp}\chi_0$. Write $Z=(Z_1,\ldots,Z_m)$ with
\[
 Z_i=\sum_N L_{i,N}\big(\tau_N\chi_0(F)\big).
\]
The proof below gives convergence of this series in every $L^p$,
$1<p<\infty$.

\begin{proposition}\label{hi:pos}
Under \eqref{hi:local}, $F_*(G\nu)$ has a smooth density on $V$
for every $G\in\mathcal S$. If
$\|\E_\nu[Z\mid F]\|\le C_O$ almost surely on $\{F\in O\}$, then
\[
 p_F(y)\le e^{C_O|y-x|}p_F(x),\qquad x,y\in O .
\]
If the bound holds locally throughout a connected $V$ of positive
image mass, $p_F>0$ there.
\end{proposition}
\begin{proof}
In \eqref{hi:direct} use $\chi_0(F)G$ in place of $G$.
Every derivative retains a factor supported on $\{F\in K\}$,
so the proof of Lemma~\ref{hi:decay} uses only $\nu(E_N\cap
\{F\in K\})$. On $\{F\in K\}$ we have $\sum_N\tau_N=1$ almost surely
by \eqref{hi:local}. The finite transfers and Fourier estimate
in the proof of Theorem~\ref{hi:main} give a smooth density on $O$.
For $G=1$, tests supported in $O$ give
\[
 \nabla p_F(y)=-p_F(y)\E_\nu[Z\mid F=y]\quad\text{a.e. in }O .
\]
Under the conditional bound, continuity gives
$|\nabla p_F|\le C_O p_F$ throughout $O$. Gronwall's inequality
along the segment from $x$ to $y$ yields the assertion. If the
bound holds locally, the zero set is open and closed in $V$.
The positive mass assumption excludes $V$ itself.
\end{proof}

For example, if $B_{N_0}\ge c_K>0$ on $\{F\in K\}$ and the
first two derivatives of $F$ in $J_{N_0}$ are bounded there,
one finite lift suffices. In \eqref{hi:lift} replace $N^a f(N^aB_N)$
by $c_K^{-1}f(B_{N_0}/c_K)$ and take $N=N_0$ in all other factors.
The lifted coefficients and their first directional derivatives
are bounded on the event. The finitely many scores are bounded,
so $Z$ for this single transfer is bounded.

\subsection{Analytic densities of inverse marks}\label{sec:7-4}
For inverse marks the formula $D_vq_z=-v(q_z)$ allows us to
estimate the cost of each integration by parts. A derivative with
respect to $z$ presents a different problem, since $h^{-1}$ need
have no classical derivative there. We shall transfer that derivative
on the exterior side of the welding.

\passage{sub:7-4-1}

\label{sec:analytic}\label{bk:14}

For $m\ge1$ and distinct labels $z=(z_1,\ldots,z_m)$ write
$Q_z(h)=(h^{-1}(z_1),\ldots,h^{-1}(z_m))$. Let $\Omega_z$ be the
configurations of distinct points with the same cyclic order as $z$.
We work on the open set
\[
 \mathcal O_m=\{(z,x)\in\T^m\times\T^m:
              z_i\ne z_j\ (i\ne j),\ x\in\Omega_z\}.
\]
For a configuration $y$ define
$r_i(y)=\min\{1,\min_{j\ne i}{\rm dist}_{\T}(y_i,y_j)\}$,
using angular distance and setting $r_1=1$ for a single point.
For multi-indices $\alpha,\beta$ put
\[
 k=|\alpha|+|\beta|,\qquad
 R_{\alpha,\beta}(z,x)=
 \prod_{i=1}^m r_i(z)^{-\alpha_i} r_i(x)^{-\beta_i}.
\]
A derivative in the $i$th coordinate will cost only the reciprocal
of the distance scale $r_i$. In particular, two other points may
approach one another without affecting this estimate. Below
$C=C(m,\kappa)$.

We first transfer repeated derivatives in a single coordinate.
A local Fourier estimate will then give the mixed derivatives.

Let $\mu$ be the law of $(z,Q_z(h))$ when $z$ has law
$\lambda^{\otimes m}$ independently of $h$ with law $\nu$. Denote
expectation for this product law by $\E_*$. For a finite horizontal field
$v$ and $y=x$ or $z$ write
\[
 Y_v^y=\sum_i v(y_i)\partial_{y_i},\qquad
 d_v(y)=\sum_i v'(y_i),\qquad
 \iota(\theta)=-\theta,\qquad v^\#(\theta)=-v(-\theta).
\]
We shall use the marked inversion identity
\begin{equation}\label{an:inversion}
 h^\#=\iota\circ h^{-1}\circ\iota,\qquad
 \operatorname{Law}_\nu(h^\#)=\nu .
\end{equation}
To prove \eqref{an:inversion}, write a loop separating $0$ and
$\infty$ as $e^s\gamma$, with interior conformal radius of
$\gamma$ equal to one. The M\"obius invariant loop measure in
these coordinates is proportional to $\dd s\,\nu^\#(\dd\gamma)$,
where $\nu^\#$ is the shape law \cite[(1.11)]{BJL}.
For $I(w)=1/w$ write $I\gamma=e^{b(\gamma)}\gamma'$ in the same
normalization. Since $I(e^s\gamma)=e^{b(\gamma)-s}\gamma'$,
integration on a unit interval of the new scale coordinate gives
$\operatorname{Law}_{\nu^\#}(\gamma')=\nu^\#$.
Choose the parametrizations $f,g$ of $\gamma$ with positive
derivatives at their respective centers and put $h_0=g^{-1}\circ f$
on the boundary.
The maps of $I\gamma$ are $I\circ g\circ I$ and $I\circ f\circ I$.
Thus $h_0^\#$ has the law of $h_0$. For an independent uniform
angle $\theta$, the marked welding is $h=R_\theta\circ h_0$,
where $R_\theta$ denotes rotation by $\theta$ \cite[Section 1.2]{BJ}.
Consequently
\[
 h^\#=h_0^\#\circ R_\theta
     =R_\theta\circ(R_{-\theta}\circ h_0^\#\circ R_\theta).
\]
Conditionally on $\theta$, the factor in parentheses has the law
of $h_0$, by rotation invariance of the unmarked loop law.

The absolute continuity assertion of Theorem~\ref{ac:joint}
also holds with $J$ evaluated at $h^{-1}$ and
$Q_z$ replaced by $(h(z_j))_j$. Indeed, let $\iota(x)=-x$.
By the marked inversion identity \eqref{an:inversion},
$h^\#=\iota\circ h^{-1}\circ\iota$ has law $\nu$.
Apply Theorem~\ref{ac:joint} to $h^\#$ with labels $-z_j$ and functions
$(x,y)\mapsto A_i(-x,-y)$, and reflect the output angles.

For a welding $g$ equal to $h$ or $h^\#$ let $P(g)$ be a polynomial
in the Taylor coefficients of its normalized interior map and
their conjugates.
All such polynomials are bounded, and $T_v=\rho_v-D_v$ preserves
this class. In the following identities functions of $(z,x)$ inside
$\E_*$ are evaluated at $x=Q_z(h)$. For $a\in C^\infty(\T^m)$
and $\phi\in C_c^\infty(\mathcal O_m)$,
\begin{align}
 \E_*[a(x)P(h)Y_v^x\phi]
 &= -\E_*[\phi\{(Y_v^x a)P(h)+a(x)(T_vP)(h)\}],\label{an:x}\\
 \E_*[a(z)P(h^\#)Y_v^z\phi]
 &= -\E_*[\phi\{(Y_v^z a+d_v a)P(h^\#)
                  +a(z)(T_{v^\#}P)(h^\#)\}].\label{an:z}
\end{align}
Indeed, for a real finite horizontal field $u$ put
$R_t^u g=g\circ\psi_t^u$. By \eqref{fd:flowlaw}, \eqref{fd:qm} and the bounded second
variation of each fixed polynomial along this flow, in $L^\infty(\nu)$,
\[
 \frac{\dd (R_t^u)_*(P\nu)}{\dd\nu}(g)
 =P(R_{-t}^u g)
       \exp\!\left(\int_{-t}^0\rho_u(R_s^u g)\,\dd s\right)
 =P(g)+t(T_uP)(g)+O_{u,P}(t^2).
\]
In fact the two factors differ from $P-tD_uP$ and $1+t\rho_u$
by $O_{u,P}(t^2)$ in the essential supremum norm.
For the first identity apply this formula at fixed $z$ to the
test $a(x)\phi(z,x)$ and use
$Q_z(R_t^v h)=\psi_{-t}^v Q_z(h)$.

To prove \eqref{an:z}, take $v$ real and differentiate
\[
 \E_*[a(z)P(h^\#)\phi(\psi_t^v z,Q_z(h))]
\]
at zero. Changing variables $w=\psi_t^v z$ moves the flow to the
weight, the Jacobian and the welding, since
\[
 Q_{\psi_{-t}^v w}(h)=Q_w(\psi_t^v\circ h),\qquad
 (\psi_t^v\circ h)^\#=h^\#\circ\psi_{-t}^{v^\#}.
\]
The weight and Jacobian give
\[
 \left.\frac{\dd}{\dd t}\right|_{t=0}
 \bigg(a(\psi_{-t}^v w)\prod_{j=1}^m(\psi_{-t}^v)'(w_j)\bigg)
 =-Y_v^w a-d_v(w)a .
\]
In the variable $g=h^\#$ the
right flow is $R_{-t}^{v^\#}$. Its weighted density derivative
is $-T_{v^\#}P$. The $L^\infty$ remainder allows the bounded test
$\phi(w,Q_w(g^\#))$ without differentiation of the forward
evaluations of $g$. Complex linearity gives the two formulas
for complex fields. Local coefficients $a$ can be used by a cutoff
equal to one near the test support.

\passage{sub:7-4-2}

Let $\mathcal U$ be the normalized univalent class on the disk,
with $f(w)=w+\sum_{j\ge1}a_j w^{j+1}$. Write $|P|_{\mathcal U}$
for the supremum of a holomorphic coefficient polynomial on this
class, and use the weighted degree $\deg a_j=j$. The coefficient
derivations $\ell_j$ of \cite[Section 4]{C} satisfy
$D_{l_j}P=\ii\ell_j P$ for $|j|\ge2$. We use
\begin{equation}\label{an:variation}
 |\ell_j P|_{\mathcal U}
 \le C (|j|+d)|P|_{\mathcal U},\qquad \deg P\le d .
\end{equation}
The bound must hold for an entire polynomial, uniformly in the
number of its homogeneous components. To see this, use the
normalized maps $H_\zeta$ in the
proof of Lemma~\ref{lem:ordered-univalent}. They are univalent on the disk
of radius $R=1-C_0\varepsilon$ for $|\zeta|<\varepsilon$,
$\varepsilon=c/(|j|+d)$, have holomorphic Taylor coefficients
in $\zeta$ and realize the coefficient variation $\pm\ell_j$ at
$\zeta=0$. For $g(w)=H_\zeta(Rw)/R$ the polynomial
$t\mapsto P(g(t\,\cdot)/t)$ has degree at most $d$ and modulus at
most $|P|_{\mathcal U}$ on $|t|=1$. At $t=R^{-1}$ it equals
$P(H_\zeta)$ and has modulus at most $R^{-d}|P|_{\mathcal U}$ by
the exterior maximum principle. Cauchy's estimate in $\zeta$ gives
\eqref{an:variation}.

We need horizontal fields which can separate one coordinate and
whose scores grow at most linearly with their largest frequency.
Fix a smooth nonnegative $\eta$ supported in $(2,3)$ and positive
on $[9/4,11/4]$. For an integer $L\ge 4m+8$ and a center $c\in\T$
define
\[
 F_L(t)=\frac{\sum_j\eta(j/L)e^{\ii jt}}{\sum_j\eta(j/L)},\qquad
 w_a(t)=\big[L(e^{\ii(t-c)}-1)\big]^a F_L(t-c),
 \qquad 0\le a<m .
\]
For a product $P\overline Q$ of holomorphic and antiholomorphic
polynomials call $|P|_{\mathcal U}|Q|_{\mathcal U}$ its size.
For a specified representation as a sum of such products we add
their sizes.

\begin{lemma}\label{an:band}
Let $v=w_a$ or $w_a^\#$ and $\max(\deg P,\deg Q)\le d$.
Then $T_v(P\overline Q)$ is a sum of products of degree at most
$d+4L$ in each factor and total size at most
\[
 C_{m,\kappa}(L+d)|P|_{\mathcal U}|Q|_{\mathcal U}.
\]
\end{lemma}
\begin{proof}
The Fourier coefficients of $w_a$ have the form
$e^{-\ii jc}L^{-1}\eta_{L,a}(j/L)$, where the functions
$\eta_{L,a}$ are supported in $[2,4]$ with all fixed derivatives
uniformly bounded. Indeed the numerator involves the $a$th
difference of $\eta$ with step $1/L$, multiplied by $L^a$, and
$\sum_j\eta(j/L)\asymp L$. Hence the Fourier coefficients have
bounded $\ell^1$ norm. The product rule, conjugation and
\eqref{an:variation} bound the derivative part. Each $\ell_j$ shifts
weighted degree by $-j$ on homogeneous polynomials.

For the multiplication part recall that $\rho_{l_{-j}}=-\ii t_j$
and $\rho_{l_j}=\ii\overline{t_j}$ for $j\ge2$. The stress
coefficients $t_j$ have degree $j$ and satisfy
\[
 \sup_{f\in\mathcal U}\sup_{\theta\in\T}
 \left|\sum_{j\ge1}t_j(f)e^{-j/L}e^{\ii j\theta}\right|
 \le C_\kappa L^2
\]
by the Schwarzian and quarter theorem estimates in
Lemma~\ref{lem:ordered-univalent}. The multiplier with symbol $\eta_{L,a}(j/L)e^{j/L}$ has
convolution kernel of bounded $L^1$ norm. Indeed, the functions
$t\mapsto\eta_{L,a}(t)e^t$ have uniformly bounded $C^2$ norm and
common compact support. Their inverse Fourier transforms are
bounded by $C_m(1+|x|)^{-2}$, and dilation and periodization preserve
the $L^1$ bound. Applying the multiplier, translating and multiplying
by $L^{-1}$ thus bounds the size of the score by $C_{m,\kappa}L$.
Reflection exchanges the two frequency half-lines.
\end{proof}

Fix $i$ and a configuration $y^0$, with $c=y_i^0$ and
$L=\lceil(4m+8)/r_i(y^0)\rceil$. For a small constant $b_0>0$,
write $U_s=\{y:\max_j|y_j-y_j^0|<s/L\}$ in complex angular
coordinates for $0<s\le b_0$. Define $b_a(y)$ on $U_{b_0}$ by
expanding a Lagrange interpolation polynomial,
\begin{equation}\label{an:interpolate}
 \frac{1}{F_L(y_i-c)}
 \prod_{j\ne i}\frac{e^{\ii(t-c)}-e^{\ii(y_j-c)}}
                       {e^{\ii(y_i-c)}-e^{\ii(y_j-c)}}
 =\sum_{a=0}^{m-1} b_a(y)\big[L(e^{\ii(t-c)}-1)\big]^a .
\end{equation}
These coefficients are holomorphic and uniformly bounded there.
Indeed $F_L(0)=1$, $|F_L'|\le C L$ on $|\operatorname{Im}t|\le1/L$,
and each denominator in the product has modulus at least
$c_m/L$ by the choice of $L$ and small $b_0$. If $E_j=e^{\ii(y_j-c)}$,
the constant and linear coefficients of each factor satisfy
\[
 \left|\frac{1-E_j}{E_i-E_j}\right|
 \le 1+\frac{|1-E_i|}{|E_i-E_j|}\le 1+C_m b_0,\qquad
 \frac1{L|E_i-E_j|}\le C_m .
\]
These estimates do not involve
distances between the other nodes. Multiplying by $F_L(t-c)$ and
evaluating at $t=y_j$ gives
\begin{equation}\label{an:unit}
 \partial_{y_i}=\sum_{a=0}^{m-1} b_a(y)Y_{w_a}^y .
\end{equation}

\begin{lemma}\label{an:pure}
For $y=x$ or $z$, $k\ge1$, and $\phi\in C_c^\infty(\mathcal O_m)$
supported where $y\in U_{b_0/2}$, one has
\[
 \left|\int\partial_{y_i}^{\,k}\phi\,\dd\mu\right|
       \le (C_{m,\kappa}L)^k k!\int|\phi|\,\dd\mu .
\]
\end{lemma}
\begin{proof}
Use \eqref{an:unit} at each transfer, with \eqref{an:x} for $x$
and \eqref{an:z} for $z$. At step $j$, $0\le j\le k$, write the weight
as a sum of products
$A(y)P(g)\overline{Q(g)}$ with $g=h$ for $y=x$ and $g=h^\#$ for
$y=z$. Bound it by the sum of the polynomial sizes multiplied by
$\sup_{U_{s_j}}|A|$, where $s_j=b_0(1-j/(2k))$. The initial bound
is one and each polynomial degree is at most $4jL$.
A transfer first multiplies $A$ by $b_a$. The terms
$Y_{w_a}^y(Ab_a)$ and $d_{w_a}Ab_a$ cost at most
$C_m k L\sup_{U_{s_j}}|A|$ on $U_{s_{j+1}}$, by Cauchy's estimate
and $|w_a|+L^{-1}|w_a'|\le C_m$ on the strip of width $b_0/L$.
For the remaining terms apply Lemma~\ref{an:band} with $d=4jL$.
Writing $M_j$ for the sum of the bounds at step $j$ and summing
over the $m$ fields gives
\[
 M_{j+1}\le C_{m,\kappa}(k+1+j)L M_j,\qquad
 M_k\le (C_{m,\kappa}kL)^k .
\]
Since $k^k\le e^k k!$, this proves the lemma.
\end{proof}

\passage{sub:7-4-3}

Recall the radii $r_i$ and let $R_{\alpha,\beta}$ be their
product with the negative powers specified above. Write
$k=|\alpha|+|\beta|$ and $C=C(m,\kappa)$.

\begin{theorem}\label{an:main}
The law of $Q_z$ has a density $p_z$ relative to
$\lambda^{\otimes m}$ which is strictly positive and jointly real
analytic in $(z,x)\in\mathcal O_m$. For $k\ge1$,
\begin{align}
 |\partial_z^\alpha\partial_x^\beta p_z(x)|
 &\le C^k k!\,R_{\alpha,\beta}(z,x)\,p_z(x),\label{an:joint}\\
 |\partial_z^\alpha\partial_x^\beta\log p_z(x)|
 &\le C^k k!\,R_{\alpha,\beta}(z,x).\label{an:log}
\end{align}
\end{theorem}
\begin{proof}
\emph{Pure derivatives.}
On each relatively compact coordinate box in $\mathcal O_m$,
a finite covering and Lemma~\ref{an:pure} imply that every pure derivative of $\mu$
is a measure locally dominated by a constant times $\mu$. For a
smooth compactly supported cutoff, pure derivatives of the cutoff
measure are therefore finite measures in all orders. Taking the
largest Fourier coordinate and integrating by parts gives decay
of arbitrary order. Fourier inversion supplies a smooth joint
density $p(z,x)$ relative to $\lambda^{\otimes 2m}$. Testing the
domination against bumps and using continuity gives pointwise
\begin{equation}\label{an:pure-density}
 |\partial_{y_i}^k p(z,x)|\le
 (C_{m,\kappa}/r_i(y))^k k!\,p(z,x),\qquad y=x,z .
\end{equation}

\emph{Fixed labels and positivity.}
Let $\phi$ be a smooth test supported in an observation box.
Choose a label neighborhood whose product with the box lies in
$\mathcal O_m$. By disintegration the identity
\[
 \E_\nu[\phi(Q_z)]=\int\phi(x)p(z,x)\,\dd\lambda^{\otimes m}(x)
\]
holds for almost every label in that neighborhood. Both sides are
continuous there by bounded convergence and local smoothness.
Thus it holds for every label. Covering $\Omega_z$ with such boxes
gives the density $p_z=p(z,\cdot)$ for each $z$, since $Q_z$
belongs to $\Omega_z$ almost surely. The case $k=1$ in
\eqref{an:pure-density} propagates any zero along paths in the
connected chamber, contradicting normalization. More explicitly,
on any compact subarc of a smooth path $x(t)$ in $\Omega_z$,
\[
 \left|\frac{\dd}{\dd t}p_z(x(t))\right|
 \le C p_z(x(t))\sum_i\frac{|x_i'(t)|}{r_i(x(t))}.
\]
Gronwall's inequality applies since the denominators are bounded
away from zero.

\emph{Mixed derivatives.}
Fix a center $(z^0,x^0)$ and use coordinates
$y_i=y_i^0+\varepsilon r_i(y^0)u_i^y$ for $y=z,x$ with a fixed
small $\varepsilon>0$. On the cube $(-1,1)^d$, $d=2m$, all
individual radii are comparable to their central values, by the
triangle inequality. Divide the rescaled density by its value at
the center and call the result $g$. Integrating the first logarithmic
derivatives and then using \eqref{an:pure-density} gives
\[
 \sup |g|\le C,\qquad
 \sup|\partial_j^N g|\le C^{N+1}N! \quad(1\le j\le d).
\]
Take a cutoff $\chi_N$ supported in the unit cube, equal to one on
the half cube, with $|\partial_j^a\chi_N|\le(CN)^a$ for $a\le N$.
Convolve the indicator of the cube of radius $3/4$ with $N$
smooth probability kernels of radius $1/(8N)$ and place the
derivatives on distinct factors. The product rule gives
\[
 \|\partial_j^N(\chi_N g)\|_\infty
 \le C^{N+1}\sum_{a=0}^N\binom Na N^a (N-a)!
 \le C^{N+1}N! e^N.
\]
Increasing $C$ and integrating in a largest frequency coordinate yield
\[
 |\widehat{\chi_N g}(\xi)|\le C^{N+1}N!(1+|\xi|)^{-N}.
\]
For a multi-index $\gamma$ of length $k$ use $N=k+d+1$.
Fourier inversion gives, uniformly on the half cube,
\[
 |\partial^\gamma g|\le C^{N+1}N!
 \int_{\R^d}(1+|\xi|)^{-d-1}\,\dd\xi
 \le C_d^{k+1} k! .
\]
Reversing the rescaling proves \eqref{an:joint}. For $u$ in
the half cube, Taylor's formula applied to $t\mapsto g(tu)$ gives
\[
 \left|g(u)-\sum_{|\gamma|\le n}
 \frac{\partial^\gamma g(0)}{\gamma!}u^\gamma\right|
 \le C_d(C_d\|u\|_1)^{n+1}.
\]
This proves analyticity. In the complex polydisk of radius
$\delta$ the sum of the moduli of the nonconstant terms is
bounded by
\[
 \sum_{k\ge1}C_d^{k+1}\sum_{|\gamma|=k}
             \frac{k!}{\gamma!}\delta^k
 = C_d\sum_{k\ge1}(C_d d\delta)^k\le\tfrac12
\]
for $\delta$ sufficiently small, independently of the center.
Since $g(0)=1$, Cauchy's estimate for the analytic logarithm gives
\eqref{an:log}.
\end{proof}

\passage{sub:7-4-4}

Fix $z$. To compute the conditional expectation of a coefficient
polynomial given $Q_z=x$, we divide the corresponding weighted
density by $p_z(x)$. We now track how the degree of the polynomial
affects the radius of analyticity.

For a coefficient polynomial
$P=\sum_j P_j\overline{Q_j}$ put
\[
 A_P=\sum_j|P_j|_{\mathcal U}|Q_j|_{\mathcal U},\qquad
 d_P=\max_j\{\deg P_j,\deg Q_j\},\qquad
 \sigma_i(x)=\big(d_P+r_i(x)^{-1}\big)^{-1}.
\]
The estimates hold for each representation of $P$.

Let $M_{P,z}(x)=\E_\nu[P(h)\mid Q_z=x]$.

\begin{proposition}\label{an:conditional}
For fixed $z$, $M_{P,z}$ has a real analytic version on $\Omega_z$
and, with $C=C(m,\kappa)$,
\[
 |\partial_x^\beta M_{P,z}(x)|
 \le C^{|\beta|+1}|\beta|!\,A_P \prod_i \sigma_i(x)^{-\beta_i}.
\]
\end{proposition}
\begin{proof}
At fixed $z$ the first transfer \eqref{an:x} still holds, with
expectation under $\nu$. Apply it to the complex measure
$\mu_{P,z}(B)=\E_\nu[P(h){\bf1}_{\{Q_z\in B\}}]$.
Use the interpolation construction at $x^0$ with
$L=\lceil(4m+8)/\sigma_i(x^0)\rceil$.
Indeed the argument in \eqref{an:interpolate} requires only the
lower bound $Lr_i(x^0)\ge4m+8$. In Lemma~\ref{an:pure}
the initial bound becomes $A_P$ and the degrees at step $j$ are
at most $d_P+4jL\le (1+4j)L$. Thus on the same local box,
\[
 \left|\int \partial_{x_i}^{\,k}\phi\,\dd\mu_{P,z}\right|
 \le A_P (C L)^k k!\int|\phi(x)|p_z(x)\,\dd\lambda^{\otimes m}(x).
\]
Pure derivative localization and Fourier inversion, as in the proof of
Theorem~\ref{an:main}, give a smooth density $u$ with
$|\partial_{x_i}^{\,k}u(x)|\le A_P C^k k!\sigma_i(x)^{-k}p_z(x)$.
This includes $k=0$ by conditional expectation.
On boxes of radii $\varepsilon \sigma_i(x^0)$ the widths remain
comparable to their central values and $p_z(x)\le C p_z(x^0)$ by
\eqref{an:log}. Apply the rescaled Fourier estimate in the proof
of Theorem~\ref{an:main} in $m$ dimensions. The resulting power
series of $u$ is bounded by $C A_P p_z(x^0)$ in a complex polydisk
of radii $c\sigma_i(x^0)$. By \eqref{an:joint} the series of
$p_z$ there has modulus at least $p_z(x^0)/2$ after reducing $c$.
Cauchy's estimate for $u/p_z$ proves the assertion.
\end{proof}

For a finite real horizontal field $v$, \eqref{an:x} gives the
conditional score explicitly,
\begin{equation}\label{an:score}
 S_v(x)=\E_\nu[\rho_v\mid Q_z=x]
       =d_v(x)+Y_v^x\log p_z(x).
\end{equation}
Both sides have analytic versions. Taking $P=\rho_v$ in the same
transfer gives
\[
 -Y_v^x S_v(x)=M_{D_v\rho_v,z}(x)-M_{\rho_v^2,z}(x)+S_v(x)^2.
\]
Thus the projected score and the conditional variance in this
identity can be evaluated at every interior configuration.

How much of the score can be recovered by observing finitely
many marks? The $L^2$ projection onto the observations is determined
by \eqref{an:score} on finite fields. By \eqref{fd:scorebound} it
extends continuously to all of $H$.
\begin{proposition}\label{new:project}
For any finite set of distinct labels, the operator
\[
       H\longrightarrow L^2(\nu),\qquad
       v\longmapsto \E_\nu[\rho_v\mid Q_z]
\]
is compact.
\end{proposition}
\begin{proof}
Take a finite horizontal field $v$ with $|v|_H\le1$ supported
on $|n|>N$, $N\ge2$. Parseval's identity and Cauchy--Schwarz give
\[
 \|v'\|_{L^2(\lambda)}^2\le\sup_{n>N}n^2/d_n\le C/N,\qquad
 \|v\|_\infty^2\le2\sum_{n>N}d_n^{-1}\le C/N^2.
\]
For a compact subset $K_0$ of $\Omega_z$,
$\nabla\log p_z$ is bounded on $K_0$. Each coordinate of $Q_z$
is uniform by \eqref{fd:marks}. It follows from \eqref{an:score} that
\[
 \|\mathbf1_{\{Q_z\in K_0\}}S_v(Q_z)\|_2
 \le m\|v'\|_{L^2(\lambda)}+C_{K_0,z}\|v\|_\infty .
\]
On the complementary event, conditional Jensen and
Proposition~\ref{prop:lp-score} give
\[
 \|\mathbf1_{\{Q_z\notin K_0\}}S_v(Q_z)\|_2
 \le \nu(Q_z\notin K_0)^{1/4}\|\rho_v\|_4
 \le C_\kappa\nu(Q_z\notin K_0)^{1/4}.
\]
Let $N$ tend to infinity and then exhaust the chamber by
compact sets. By \eqref{fd:scorebound} the estimate extends by
density to the whole Fourier tail. The operator is therefore
a norm limit of its finite rank Fourier truncations.
\end{proof}

\begin{example}
For one mark the density is constant. Hence $S_v(q_z)=v'(q_z)$
for a finite field and
\[
 \|\E_\nu[\rho_{e_{n,\tau}}\mid q_z]\|_2^2
          =\frac{n^2}{d_n},\qquad
 \|\rho_{e_{n,\tau}}\|_2^2=g_n\longrightarrow\alpha_\kappa .
\]
The observed fraction of the variance is equivalent to
$1/(\alpha_\kappa n)$.
\end{example}

\passage{sub:7-4-5}

Already for two marks the distance factors in
\eqref{an:joint} and \eqref{an:log} are necessary for estimates
uniform in the labels. For $0<s<2\pi$ let
$f_s(t)=p_{(0,s)}(0,t)$ on $0<t<2\pi$.
Right rotation invariance and continuity give
$p_{(0,s)}(u,u+t)=f_s(t)$ for every $u$. Integration in $u$ shows
that $f_s$ is the density of the oriented inverse gap relative
to $\lambda$.

\begin{proposition}\label{an:optimal}
For every $k\ge1$,
\begin{align*}
 \limsup_{t\downarrow0}\ \sup_{0<s<2\pi}
    t^k |f_s^{(k)}(t)|/f_s(t)&\ge k!,\\
 \limsup_{t\downarrow0}\ \sup_{0<s<2\pi}
    t^k |(\log f_s)^{(k)}(t)|&\ge (k-1)! .
\end{align*}
\end{proposition}
\begin{proof}
For each fixed $t_0\in(0,1)$, the log derivative bound
\eqref{an:log} on $[t_0/2,t_0]$ and normalization give
$\sup_s f_s(t_0)<\infty$. Indeed $f_s(u)\ge c f_s(t_0)$ for
$t_0/2\le u\le t_0$. Hence for each $j\ge1$,
\[
 \sup_s\big\{|f_s^{(j)}(t_0)|+|(\log f_s)^{(j)}(t_0)|\big\}<\infty .
\] As $s\downarrow0$ the inverse gap tends to zero almost
surely by continuity in a lift. Consequently the family cannot have
a uniform envelope $C t^{-\theta}$ on $(0,t_0)$ for any $\theta<1$.
Indeed such a bound would give, for $0<\delta<t_0$,
\[
 1=\lim_{s\downarrow0}\int_0^\delta f_s(t)\,
      \frac{\dd t}{2\pi}\le\frac{C\delta^{1-\theta}}{2\pi(1-\theta)} .
\]

If the first bound failed, for some $0<\theta<1$, some $t_0>0$
and $c<(\theta)_k=\prod_{j=0}^{k-1}(\theta+j)$ we would have
$|f_s^{(k)}(t)|\le ct^{-k} f_s(t)$ for $0<t<t_0$ and all $s$.
Set $M=\sup_{\varepsilon\le t\le t_0} t^\theta f_s(t)$.
Taylor's formula from $t_0$ gives
\[
 t^\theta f_s(t)\le C+
   \frac{c M t^\theta}{(k-1)!}
       \int_t^\infty (u-t)^{k-1}u^{-k-\theta}\,\dd u
 = C+\frac{c M}{(\theta)_k}.
\]
Here the substitution $v=t/u$ reduces the integral to
$t^{-\theta}\int_0^1 v^{\theta-1}(1-v)^{k-1}\,\dd v
=t^{-\theta}(k-1)!/(\theta)_k$. Taking the supremum bounds $M$
by $C/(1-c/(\theta)_k)$ independently of $\varepsilon,s$,
a contradiction.

Failure of the second bound would give
$|(\log f_s)^{(k)}(t)|\le ct^{-k}$ with $c<(k-1)!$. For $k\ge2$
the same integration for $(\log f_s)'$ gives
$|(\log f_s)'(t)|\le C+c/((k-1)!\,t)$. For $k=1$ this follows
directly. Integration from $t$ to $t_0$ gives
$f_s(t)\le C't^{-c/(k-1)!}$, again a contradiction.
\end{proof}

The bounds in \eqref{an:joint} and \eqref{an:log} are local in the
chamber. To integrate a derivative up to the boundary we need to
know how often inverse marks come close to each other.
\section{Collisions and inverse moments}\label{ch:08}

Suppose that two inverse marks are separated by an angle $r$.
As $r$ decreases to zero, the squared norm of the gradient of
their difference is of order $r^2\log(1/r)$. With a third mark
at distance $r$ on the other side of the first, one can form a
second difference for which the logarithm disappears. Thus the
smallest gap alone gives incomplete information about the inverse
covariance. We shall estimate the eigenvalues in terms of successive
distances and use the matching of quantum lengths to estimate the
probability of a small gap. These estimates also enter the study
of the domain of the operator on functions of finitely many marks.

\subsection{The geometry of a collision}\label{sec:8-1}
Fix $m\ge2$ and distinct target points $z_1,\ldots,z_m$.
We write $Q_z=(q_{z_1},\ldots,q_{z_m})$, where $q_y=h^{-1}(y)$,
and denote the corresponding open chamber by $\Omega_z$.

\passage{sub:8-1-1}

\label{sec:collisions}\label{bk:15}

In angular charts $D_v Q_{z,i}=-v(Q_{z,i})$. Summing the products
of these components over the horizontal sine and cosine frame gives
$\Gamma_{Q_z}=G(Q_z)$, where for $x\in\Omega_z$
\[
 G(x)_{ij}=K(x_i-x_j),\qquad
 K(t)=2\sum_{n\ge2}\frac{\cos(nt)}{d_n},\qquad d_n=n^3-n .
\]
Write $d$ for angular distance, taking values in $[0,\pi]$. To distinguish
an isolated pair from a cluster, we record two distances each
time we add a point. Start with $x_1$. At each step
select a remaining point at maximal distance from the selected set,
breaking ties by the original labels. Denote the resulting order by
$y_1,\ldots,y_m$. For $j\ge2$ let $h_j,k_j$ be the smallest and second
smallest distances from $y_j$ to earlier points, counting ties and
setting $k_2=\pi$. Put
\begin{equation}\label{col:weights}
 w_1=1,\qquad w_j=h_j^2\big(1+\log(k_j/h_j)\big),\qquad
 2\le j\le m.
\end{equation}
Let $w_j^\downarrow$ be their decreasing rearrangement and
$\lambda_j(G)$ the eigenvalues in decreasing order. Subscripts on
$\asymp$ indicate the allowed dependence of the constants.

The distinction between $h_j$ and $k_j$ is already visible in
the increments of the evaluation kernel. We examine these
increments first for a single pair and then for several
groups of points approaching distinct limits.

In the real Hilbert space $H$, let $k_x=K(\cdot-x)$, so that
$\langle v,k_x\rangle_H=v(x)$. In particular $G$ is the Gram matrix
of the $k_{x_i}$. Its positive definiteness follows from the
Vandermonde argument in Lemma~\ref{ac:angles}. Partial fractions give
\[
 2/d_n=1/(n-1)-2/n+1/(n+1).
\]
Shifting the indices and using
$\sum_{n\ge1}\cos(nt)/n=-\log(2|\sin(t/2)|)$ yields
\begin{align}
 K(t)&=2(1-\cos t)\log(2|\sin(t/2)|)-1+\tfrac32\cos t,
                  \qquad t\notin2\pi\Z,\label{col:kernel}\\
 K(t)&=\tfrac12+t^2\log|t|-\tfrac34t^2+
                O(t^4(1+|\log|t||)),\qquad t\to0.\label{col:expansion}
\end{align}
The value at zero is given by continuity. In particular, for
$d(x,y)=r$,
\begin{equation}\label{col:increment}
 \|k_x-k_y\|_H^2=2(K(0)-K(r))\asymp r^2(1+\log(\pi/r)).
\end{equation}
\begin{example}\label{col:pair}
Let $x_2=x_1+r$ with $0<r<\pi$. The variances in the two unit
directions $2^{-1/2}(1,\pm1)$ are $K(0)\pm K(r)$. Hence
\[
 \det G=(K(0)+K(r))(K(0)-K(r))
                 \sim r^2\log(1/r)\qquad(r\downarrow0).
\]
Add $x_3=x_1+2r$. The variance in the unit direction
$6^{-1/2}(1,-2,1)$ is
\[
 K(0)-\tfrac43 K(r)+\tfrac13 K(2r)
       =\tfrac43(\log 2)r^2+o(r^2).
\]
The logarithm cancels because the coefficients annihilate both
constant and linear functions on this triple.
\end{example}

\passage{sub:8-1-2}

When the shape of each cluster is fixed, one can identify the
leading constants as well as the orders of the eigenvalues.
Let $c_1,\ldots,c_{n_c}$ be distinct centers. In cluster $a$ take
$l_a$ points, with $\sum_a l_a=m$. In a cluster of size $l_a\ge2$
take distinct fixed real offsets $t_{a,i}$ and put
$x_{a,i}=c_a+\epsilon_a t_{a,i}$, where $\epsilon_a\downarrow0$
at arbitrary relative speeds. A singleton stays at its center.
Write $J=\{a:l_a\ge2\}$ and $t_a=(t_{a,i})_{1\le i\le l_a}$
for $a\in J$. Put
\[
 C_{ab'}=K(c_a-c_{b'}),\quad
 L=\operatorname{diag}(\sqrt{l_1},\ldots,\sqrt{l_{n_c}}),\quad
 \sigma_a=\|t_a-\overline t_a{\bf1}\|_2\quad(a\in J),
\]
where $\overline t_a$ is the arithmetic mean. In each cluster use
the unit constant vector. For $a\in J$ append
$(t_a-\overline t_a{\bf1})/\sigma_a$ and the columns of $B_a$,
an orthonormal basis of $\{{\bf1},t_a\}^{\perp}$.
Let $P$ be the orthogonal matrix with the constant vectors first,
then the linear vectors, then the remaining columns. Write
\[
 M_a=B_a^\top
 \big[(t_{a,i}-t_{a,j})^2\log|t_{a,i}-t_{a,j}|\big]_{ij}B_a
\]
with zero diagonal inside the brackets. Empty blocks have determinant
one. In the indicated basis set
\begin{align*}
 D_\epsilon&=\operatorname{diag}\left(
 I_{n_c},\ (\epsilon_a\sqrt{\log(1/\epsilon_a)})_{a\in J},
       \ (\epsilon_a I_{l_a-2})_{a\in J}\right),\\
 A&=\operatorname{diag}\left(LCL,\ (2\sigma_a^2)_{a\in J},
                                    \ (M_a)_{a\in J}\right).
\end{align*}

\begin{proposition}\label{col:clusters}
As all $\epsilon_a\downarrow0$, in operator norm,
\[
 D_\epsilon^{-1}P^\top G P D_\epsilon^{-1}\longrightarrow A>0 .
\]
Consequently
\begin{align}
 \lambda_j(G)&\sim\lambda_j(D_\epsilon A D_\epsilon),\qquad 1\le j\le m,
                  \label{col:eigen}\\
 \det G&\sim\det C\,\prod_{a=1}^{n_c} l_a
 \prod_{a\in J}\left(2\sigma_a^2\det M_a\,
     \epsilon_a^{2(l_a-1)}\log(1/\epsilon_a)\right).\label{col:det}
\end{align}
\end{proposition}
\begin{proof}
Consider first a single cluster and suppress the index $a$. Let
$R_{ij}=(t_i-t_j)^2$, $U_{ij}=R_{ij}\log|t_i-t_j|$ with $U_{ii}=0$.
By \eqref{col:expansion} its covariance block equals
\[
 \tfrac12{\bf1}{\bf1}^\top
 +\epsilon^2\{(\log\epsilon-3/4)R+U\}
 +O(\epsilon^4(1+|\log\epsilon|)).
\]
For $u,v\perp{\bf1}$, $u^\top Rv=-2(u^\top t)(v^\top t)$.
Thus the linear direction has leading coefficient $2\sigma^2$,
and the remaining block tends after rescaling to $B^\top U B$.
The mixed linear and remaining entries are $O(\epsilon^2)$ before
rescaling. The entries coupling the constant vector to a centered one are
$O(\epsilon^2(1+|\log\epsilon|))$.

To verify positivity of $B^\top U B$, take
$u\perp\operatorname{span}\{{\bf1},t\}$. The Fourier series gives
\[
 u^\top Uu=\lim_{\epsilon\downarrow0}
 \frac{2}{\epsilon^2}\sum_{n\ge2}
       \frac{\big|\sum_i u_i e^{\ii n\epsilon t_i}\big|^2}{d_n}
 =2\int_0^\infty
       \frac{\big|\sum_i u_i e^{\ii s t_i}\big|^2}{s^3}\,\dd s .
\]
Indeed the squared numerator is $O(\min(s^4,1))$. This bounds the
two tails of the Riemann sums uniformly by $O(\delta^2)$ on
$s<\delta$ and $O(R_0^{-2})$ on $s>R_0$. The integral is positive
for nonzero $u$ by independence of exponentials.

For two distinct centers the kernel is smooth in a neighborhood
of their difference. The linear vector annihilates constants and
each column of $B_a$ annihilates both constants and linear terms. Taylor expansion first in one argument and then in the other
bounds a mixed entry by $O(\epsilon_a^j\epsilon_{b'}^k)$, where the
orders $j,k$ are $0,1,2$ for the three types of vector. All such
entries with $j+k>0$ tend to zero after rescaling. The constant
block tends to $LCL$. This proves the matrix limit. For any $\eta>0$
and all sufficiently small scales,
\[
 (1-\eta)D_\epsilon A D_\epsilon
 \le P^\top G P\le (1+\eta)D_\epsilon A D_\epsilon
\]
in quadratic form order. The min--max principle and determinants
give \eqref{col:eigen}--\eqref{col:det}.
\end{proof}

In particular, if every collapsing group is a pair at distance
$r_a$, then
\[
 \det G\sim\det C\prod_{a\in J}2r_a^2\log(1/r_a).
\]
A single cluster of $l$ points produces one eigenvalue of order
$\epsilon^2\log(1/\epsilon)$ and $l-2$ of order $\epsilon^2$.

\passage{sub:8-1-3}

The covariance tends to a singular matrix at a collision.
How far is this boundary in the inverse metric? For a smooth real
function $f$ on the chamber put
$\Gamma(f)(x)=\nabla_x f^\top G(x)\nabla_x f$, where $\nabla_x$
denotes the ordinary angular gradient. Let $d_G$ be the length
distance of the metric $G^{-1}$. Its length integrand for a curve
$x(s)$ is $(\dot x^\top G^{-1}\dot x)^{1/2}$.
For $i\ne j$, take the oriented distance
$t_{ij}=x_j-x_i\bmod 2\pi$ in $(0,2\pi)$. Define
\[
 a(t)=2(K(0)-K(t)),\qquad
 s(t)=\int_\pi^t \frac{\dd u}{\sqrt{a(u)}} .
\]
In particular $s(2\pi-t)=-s(t)$. By \eqref{col:expansion},
\begin{equation}\label{col:intrinsic}
 \Gamma(t_{ij})=a(t_{ij}),\qquad
 \Gamma(s(t_{ij}))=1,\qquad
 s(t)=-\sqrt{2\log(1/t)}+O(1)\quad(t\downarrow0).
\end{equation}

\begin{proposition}\label{col:distance}
The metric $d_G$ is complete on $\Omega_z$, and for every
$0<u<2\pi$,
\[
 d_G(x,\{t_{ij}=u\})=|s(t_{ij}(x))-s(u)|.
\]
There exist $\chi_R\in C_c^\infty(\Omega_z)$, $R\ge1$, taking
values in $[0,1]$, with
\[
 \chi_R(x)\longrightarrow1,\qquad
 \sup_x\Gamma(\chi_R)(x)\le C_m/R^2.
\]
\end{proposition}
\begin{proof}
Along any smooth curve,
$|\frac{\dd}{\dd r} f(x(r))|\le
\sqrt{\Gamma(f)(x(r))}(\dot x^\top G^{-1}\dot x)^{1/2}$.
Hence all $s(t_{ij})$ are $1$-Lipschitz. Every bounded metric
ball stays away from the diagonals by \eqref{col:intrinsic}.
Its closure is contained in a compact subset of the chamber, on
which the metric is locally equivalent to the flat metric. This
proves completeness. 
For the reverse distance inequality set $f=s(t_{ij})$ and solve
$\dot x=\pm G\nabla_x f$ with the given initial point. Then
\[
 \dot x^\top G^{-1}\dot x=\Gamma(f)=1,\qquad
 \frac{\dd}{\dd r}f(x(r))=\pm\Gamma(f)=\pm1 .
\]
The curve exists for every finite time by the same compactness
argument. The sign towards $s(u)$ gives equality in the Lipschitz
bound.

Choose $\theta\in C_c^\infty(\R)$, $0\le\theta\le1$, equal to one on
$[-1,1]$, and set
$\chi_R=\prod_{i<j}\theta(s(t_{ij})/R)$. The divergence of $|s|$
at both ends gives compact support. By \eqref{col:intrinsic},
\[
 \sqrt{\Gamma(\chi_R)}\le R^{-1}\|\theta'\|_\infty
             \sum_{i<j}\sqrt{\Gamma(s(t_{ij}))}
 =R^{-1}\|\theta'\|_\infty\binom m2 .
\]
\end{proof}

After extension by zero across the diagonals, $\chi_R$ is smooth
on $\T^m$. With $p_z$ as in Theorem~\ref{an:main}, the form
\[
 f\longmapsto\int_{\Omega_z}\Gamma(f)\,p_z\,\dd\lambda^{\otimes m}
\]
on restrictions of smooth periodic functions is closable. Indeed,
on compact subsets of the chamber
its graph norm controls the ordinary first Sobolev norm by positivity
of $p_z$ and $G$. A sequence converging to zero in $L^2$ with
convergent weighted gradients therefore has zero limiting gradient on
each such subset, hence almost everywhere. The functions $1-\chi_R$
equal one near the diagonals and have squared form norm
\[
 \int_{\Omega_z}\{(1-\chi_R)^2+\Gamma(\chi_R)\}\,p_z\,\dd\lambda^{\otimes m}
 \longrightarrow0.
\]
In particular the diagonal has zero $1$-capacity for the form on
the closed chamber obtained from smooth restrictions. The same
cutoffs approximate any bounded smooth function of finite energy
on the open chamber in form norm, by the product rule and dominated
convergence.

\subsection{Estimates for arbitrary configurations}\label{sec:8-2}
The determinant is a product of squared distances obtained by
orthogonalizing the evaluation kernels. To estimate the individual
eigenvalues we shall also need interpolation coefficients that
remain bounded when earlier marks approach each other.

\passage{sub:8-2-1}

For the moment allow any insertion order and define $h_j,k_j,w_j$
as in \eqref{col:weights} for that order.
For $j\ge2$ let $V_j$ be the squared distance in $H$ of $k_{y_j}$
from the span of $k_{y_i}$ with $i<j$. Orthogonal projection gives
\begin{equation}\label{col:var}
 V_j=\sup\{|v(y_j)|^2:\ v\in H,\ \|v\|_H\le1,\ v(y_i)=0,\ i<j\}.
\end{equation}
In the maximal distance order we will prove $V_j\asymp w_j$
with absolute constants. The lower estimate holds for every order.

\begin{lemma}\label{col:lower}
For any insertion order, $V_j\ge c w_j$.
\end{lemma}
\begin{proof}
Write $h=h_j$ and $k=k_j$. To construct a test in $H$ with
small support we must eliminate the modes $0,\pm1$. Take
a real $\phi\in C_c^\infty((-1,1))$ and periodize
\[
 v_{R,a}(t)=R^4(\partial_t^3+\partial_t)\phi((t-a)/R),
 \qquad 0<R\le1 .
\]
This lies in $H$ since the multiplier vanishes at $0,\pm1$.
The Fourier coefficients satisfy
$|\widehat v_{R,a}(n)|\le C_\phi R^2(1+R|n|)^{-6}$
by rescaling and integration by parts. Thus for $R\le S\le1$,
\begin{equation}\label{col:bump}
 |\langle v_{R,a},v_{S,a}\rangle_H|
 \le C_\phi R^2 S^2\sum_{n\ge2}n^3(1+Sn)^{-6}
 \le C'_\phi(R/S)^2.
\end{equation}
First take $\phi(u)=u^3/6$ near zero, $a=y_j$, $R=h/(2\pi)$.
Then $v_{R,a}(a)=R$ and all earlier values vanish. This gives
$V_j\ge ch^2$.

For $k<16h$ this suffices. If $k\ge16h$, we gain a logarithm
by adding functions at several scales. Take $a$ to be the nearest
earlier point and use
$\phi(u)=u^4/24$ for $|u|\le1/4$. Sum $v_{R,a}$ over the scales
$R=4h\,2^\ell\le k/4$, $\ell=0,1,\ldots$. Every summand vanishes
at $a$ and misses the other earlier points, whose distances to $a$
are at least $k-h$. At the new point every summand equals
$\tau+\tau^3/6$, where $\tau$ is the signed displacement from
$a$ of modulus $h$. If there are $M$ scales, the value of the sum
has modulus at least $Mh$. Its squared norm is bounded by $CM$ by
\eqref{col:bump}. Since $M\asymp1+\log(k/h)$, \eqref{col:var}
gives the desired bound.
\end{proof}

For an upper bound we interpolate from the nearest two earlier
points. The choice of order now matters.

\begin{lemma}\label{col:upper}
In the maximal distance order one can choose real coefficients
$a_{ji}$, $i<j$, such that
\[
 \#\{i:a_{ji}\ne0\}\le2,\quad |a_{ji}|\le2,\qquad
 \left\|k_{y_j}-\sum_{i<j}a_{ji}k_{y_i}\right\|_H^2\le C w_j .
\]
\end{lemma}
\begin{proof}
For $j=2$ use $a_{21}=1$ and \eqref{col:increment}.
For $j\ge3$ the successive nearest distances are nonincreasing by
the selection rule. The earlier points are therefore separated by
at least $h=h_j$. Take the two nearest earlier points at signed
displacements $s,t$ from $y_j$, with $|s|=h$, $|t|=k_j=:k$. Then
$|t-s|\ge\max(h,k-h)\ge k/2$. Use the corresponding coefficients
$\alpha=t/(t-s)$ and $\beta=-s/(t-s)$. The identities
$\alpha+\beta=1$, $\alpha s+\beta t=0$ and the bounds
$|\alpha|\le2$, $|\beta|\le2h/k$ give
\[
 |1-\alpha e^{\ii ns}-\beta e^{\ii nt}|
       \le C\min\{n^2hk,|n|h,1\}.
\]
Indeed the quadratic remainder is bounded by
$\tfrac12 n^2(|\alpha|h^2+|\beta|k^2)$, and first differences
give $|n|(|\alpha|h+|\beta|k)$. The constant bound follows from
the triangle inequality. Thus the squared norm is at most
\[
 C\left(h^2 k^2\sum_{2\le n\le1/k}n+
        h^2\sum_{1/k<n\le1/h,\ n\ge2}\frac1n+
        \sum_{n>1/h,\ n\ge2}n^{-3}\right)
 \le C' h^2(1+\log(k/h)).
\]
\end{proof}

\passage{sub:8-2-2}

Let $g_i$ be the gaps between successive points in cyclic order,
including the final gap back to the first point. Their sum is $2\pi$.
Inserting a new point splits one gap as $a+b$ and multiplies the
product of the gaps by $ab/(a+b)$. The nearest distance to the
earlier points is $\min(a,b)$. Starting from a single gap of size
$2\pi$ gives
\begin{equation}\label{col:product}
 2\pi\,2^{1-m}\prod_{j=2}^m h_j
 \le \prod_{i=1}^m g_i\le 2\pi\prod_{j=2}^m h_j .
\end{equation}
Thus the product of the gaps controls the powers of $h_j$ in
\eqref{col:weights}, irrespective of the insertion order. This
already determines the threshold for integration against volume.

\begin{proposition}\label{col:lebesgue}
For $p>0$,
\[
 \int_{\Omega_z}(\det G(x))^{-p}\,\dd\lambda^{\otimes m}(x)<\infty
 \quad\Longleftrightarrow\quad p<\tfrac12 .
\]
The same equivalence holds with $\|G(x)^{-1}\|_{\rm op}^{p}$
as the integrand.
\end{proposition}
\begin{proof}
Orthogonalization, Lemma~\ref{col:lower} and \eqref{col:product}
give $\det G\ge c_m\prod_i g_i^2$. One base angle and the first
$m-1$ gaps give constant volume density on the product of the
circle and the gap simplex. The Dirichlet integral of
$\prod_i g_i^{-2p}$ is finite for $2p<1$. Since
$\operatorname{tr}G=m/2$, we have
$\|G^{-1}\|_{\rm op}\le (m/2)^{m-1}/\det G$.

Conversely let one gap $r$ tend to zero with all other gaps
bounded away from zero. A unit difference vector at this pair gives
$\lambda_m(G)\le K(0)-K(r)$, and the trace bound gives
$\det G\le C_m(K(0)-K(r))$. For $p\ge1/2$ the integral of
$r^{-2p}(1+\log(\pi/r))^{-p}$ diverges at zero.
\end{proof}

In particular the Riemannian volume for $G^{-1}$, with density
$(\det G)^{-1/2}$ in angular coordinates, is infinite. For the welding law, we must integrate against the density of
the inverse points. We now obtain the comparison for an arbitrary
configuration that we shall use in this integral.

\passage{sub:8-2-3}

Recall that $y_j$ is now chosen farthest from its predecessors.
Order the numbers $w_j$ in \eqref{col:weights} decreasingly to
obtain $w_j^\downarrow$.

\begin{theorem}\label{col:main}
For $x\in\Omega_z$,
\begin{equation}\label{col:comparison}
 \lambda_j(G(x))\asymp_m w_j^\downarrow(x),\quad
 1\le j\le m,\qquad
 \det G(x)\asymp_m\prod_{j=2}^m w_j(x).
\end{equation}
Consequently, for $p>0$,
\begin{align}
 \E_\nu[(\det\Gamma_{Q_z})^{-p}]
      &\asymp_{m,p}\E_\nu\prod_{j=2}^m w_j(Q_z)^{-p},\label{col:moment}\\
 \E_\nu\|\Gamma_{Q_z}^{-1}\|_{\rm op}^{p}
      &\asymp_{m,p}1+\sum_{j=2}^m \E_\nu w_j(Q_z)^{-p} .\label{col:matrixmoment}
\end{align}
\end{theorem}
\begin{proof}
Orthogonalization and Lemmas~\ref{col:lower}--\ref{col:upper}
give
\[
 \det G=K(0)\prod_{j=2}^m V_j\asymp_m\prod_{j=2}^m w_j .
\]
To compare the eigenvalues, let $\widetilde G$ be the Gram matrix
in the insertion order, $T$
the lower triangular matrix with diagonal one and entries
$-a_{ji}$ below it, and $W=\operatorname{diag}(w_1,\ldots,w_m)$.
The matrix
\[
 A_0=W^{-1/2}T\widetilde G T^\top W^{-1/2}
\]
has trace bounded by $Cm$ by Lemma~\ref{col:upper}, and determinant
bounded below by a positive constant depending only on $m$.
In particular,
\[
 \lambda_{\min}(A_0)\ge\frac{\det A_0}{(\operatorname{tr} A_0)^{m-1}}
       \ge c_m,\qquad
 c_m W\le T\widetilde G T^\top\le C_m W .
\]
Both $\|T\|_{\rm op}$ and $\|T^{-1}\|_{\rm op}$ are bounded in
terms of $m$ since $T-I$ has bounded entries and is nilpotent of
order at most $m$. The min--max principle gives
\[
 \|T^{-1}\|_{\rm op}^{-2}\lambda_j(G)
 \le\lambda_j(T\widetilde G T^\top)
 \le\|T\|_{\rm op}^2\lambda_j(G),
\]
which proves \eqref{col:comparison}.
All insertion distances are measurable by the finite selection
rule. Taking inverse powers and using
$\max_j w_j^{-p}\le\sum_jw_j^{-p}\le m\max_j w_j^{-p}$
proves \eqref{col:moment}--\eqref{col:matrixmoment} including
infinite values.
\end{proof}

\subsection{The law of a short inverse arc}\label{sec:8-3}
To integrate \eqref{col:comparison} under $\nu$ we must estimate
the probability of a collision. It will suffice to compare two
events, that some pair is close and that all the marks lie in a
short arc. The logarithmic correction to their probabilities
determines the endpoint in the inverse moment test.

\passage{sub:8-3-1}

Set $b=\kappa/4$ and define
\begin{equation}\label{ma:critical}
 D_b=\begin{cases}1-2b,&0<b\le1/3,\\
 (1-b)^2/(4b),&1/3<b\le1.\end{cases}
\end{equation}
For $x\in\Omega_z$ let $\Delta(x)$ be the minimum distance between
two coordinates divided by $2\pi$, and $R(x)$ the smallest
$\lambda$-length of a closed arc containing all coordinates.
Write $\Delta=\Delta(Q_z)$ and $R=R(Q_z)$.
With $D_b$ from \eqref{ma:critical}, for $0<b<1$ put
\[
 \ell=\begin{cases}0& b<1/3,\\1/2& b=1/3,\\3/2& b>1/3,\end{cases}
 \qquad A_b(r)=r^{D_b}(1+\log(1/r))^{-\ell},\quad 0<r<1.
\]

We shall test both events by following the image of a deterministic
short arc. The two boundary fields that describe its mass are
independent under a change of law. To return to $\nu$ we shall
need the ratio of their total masses.

Use the conformal maps $f,g$ of \cite[Section 4]{U}, with
$f(0)=0$, $f'(0)=1$, $g(\infty)=\infty$ and $h=g^{-1}\circ f$
on the circle. Write
\[
 \begin{gathered} C(h)=\log|g'(\infty)|,\qquad Q=\sqrt b+1/\sqrt b,\qquad
 \theta=(1-b)/b,\\ \beta_b=2-Q^2/2=-b\theta^2/2,\quad
 Z_{\beta_b}=\E_\nu e^{\beta_b C}.\end{gathered}
\]
We recall the field construction of \cite[(4.1)--(4.3), (4.12), (4.42)]{U}.
For fixed $h$ let $P_h$ be the law of the whole-plane Gaussian
free field trace $\varphi$ on the loop, with exterior harmonic
extension zero at infinity. Denote by $V$ its interior harmonic
extension at zero. The joint law used below is
\[
 \pi(\dd h,\dd\varphi)=
 Z_{\beta_b}^{-1}e^{\beta_b C(h)}\nu(\dd h)\,
 e^{QV-Q^2C(h)/2}P_h(\dd\varphi).
\]
Let $\omega_0,\omega_\infty$
be harmonic measure from zero and infinity on the loop, respectively.
Since the exterior mean vanishes,
$V=\langle\varphi,\omega_0-\omega_\infty\rangle$ under $P_h$.
The logarithmic energies in \cite[(4.1)]{U} give
\[
 \operatorname{Var}_{P_h}(V)
 =-\iint\log|x-y|\,\dd(\omega_0-\omega_\infty)(x)
                     \,\dd(\omega_0-\omega_\infty)(y)
 =2C-C=C .
\]
In particular $\E_{P_h}e^{QV-Q^2C/2}=1$ and
\[
 \operatorname{Law}_{P_h}(V)=N(0,C),\qquad
 \operatorname{Law}_\pi(V\mid h)=N(QC,C).
\]
Let $P_0$ remove the angular mean. The two real boundary fields
\[
 X_1=P_0(\varphi\circ f+Q\log|f'|),\qquad
 X_2=P_0(\varphi\circ g+Q\log|g'|)
\]
have joint law under $\pi$ equal to the product of two
centered Gaussian laws by \cite[(4.42)]{U}, each with covariance
$-2\log|e^{\ii x}-e^{\ii y}|$. These are the real fields
$2\operatorname{Re}Y,2\operatorname{Re}Z$ of that construction.

Write $M_i$ for their chaos measures relative to $\lambda$ at
multiplier $\sqrt b$, $T_i=M_i(\T)$, $\mu_i=M_i/T_i$. The
variance subtraction uses the marginal circle covariance, with
the same approximation on both sides. At $b=1$ use critical chaos
with the same deterministic normalization. Write $M_f,M_g$ for the uncentered boundary
lengths of $\varphi\circ f+Q\log|f'|$ and
$\varphi\circ g+Q\log|g'|$, in the same normalization.
The equality of lengths must be used \emph{before} normalization.
In the notation of \cite[proof of Corollary 1.7]{BJ},
the two pushforwards $f_*M_f$ and $g_*M_g$ both give quantum
length on the loop. The local equality of these measures is
\cite[Theorem 1.2]{PS}, including the critical case. The passage from the chordal
law to the loop uses the rooted Markov property on compact subarcs
away from the root and nonatomicity at the root
\cite[Section 5.2, before (5.17)]{U}. In these local charts a common
harmonic shift multiplies both measures on the arc by the same
factor. Under a dilation by $a>0$ and an additive adjustment $u$
of the field constant, both pulled back fields acquire $u+Q\log a$.
Thus both lengths are multiplied by $e^{\sqrt b(u+Q\log a)}$.
The equality persists under the disintegration by scale
in \cite[Section 5.2]{U}. Since $h=g^{-1}\circ f$ on the boundary,
$h_*M_f=M_g$. Restoring the two means yields
\begin{equation}\label{tail:match}
 e^{\sqrt b V}h_*M_1=e^{\sqrt b Q C}M_2 .
\end{equation}
Indeed the means of $\log|f'|,\log|g'|$ in the harmonic
regularization are $0,C$ by the mean value property. The trace
contributes $V,0$. Adding a constant $u$ multiplies the measure
by $e^{\sqrt b u}$, also at criticality. With radial parameter
$e^{-\epsilon}$ the Wick factor is $(1-e^{-2\epsilon})^b$,
whose ratio to $\epsilon^b$ tends to $2^b$ on each side.
Thus changing this convention preserves the equality. The trace
tilt and subsequent change of shape law preserve null sets.

Taking total masses and then normalizing in \eqref{tail:match} yields
\[
 \log(T_1/T_2)=\sqrt b(QC-V),\qquad h_*\mu_1=\mu_2 .
\]
In particular
\[
 \E_\pi[(T_1/T_2)^\theta\mid h]
 =\E_\pi[\exp\{-\theta\sqrt b\,(V-QC)\}\mid h]
 =e^{b\theta^2 C/2}=e^{-\beta_b C}.
\]
Consequently, for every nonnegative measurable function $H_0$
of the welding,
\begin{equation}\label{tail:untilt}
 \E_\nu H_0(h)=Z_{\beta_b}\E_\pi[(T_1/T_2)^\theta H_0(h)] .
\end{equation}
The conditioning in this argument is important. Given $h$ we
used only the Gaussian law of $V$. The product law of $X_1,X_2$
holds after integration over $h$ under $\pi$. In particular the
factor $(T_1/T_2)^\theta$ in \eqref{tail:untilt} can be separated
for events involving one field at a time.

\passage{sub:8-3-2}

We first evaluate the factor in \eqref{tail:untilt} coming from
the side containing the short arc. In the two estimates for arc masses below
$\Prob$ and $\E$ refer to the auxiliary Gaussian fields and walks.
Consider the subcritical circle chaos $M$ with reference measure
$\lambda$, field covariance $-2\log|e^{\ii x}-e^{\ii y}|$ and field
multiplier $\sqrt b$, $0<b<1$. Exponentials are normalized by
subtracting half their variance. With $T=M(\T)$ put
\[
 \theta=(1-b)/b,\qquad q_*=(1+b)/(2b),\qquad
 c=\max\{\theta,q_*\},\qquad \zeta(q)=(1+b)q-bq^2.
\]
For an arc $I$ write $r=\lambda(I)$. The maximum defining $c$
switches from $\theta$ to $q_*$ at $b=1/3$. In both regimes
\[
 \zeta(c)=1+D_b,\qquad
 r^{\zeta(c)}(1+\log(1/r))^{-\ell}=r A_b(r).
\]

We use subcritical convergence in $L^1$ under local mollification
\cite{Ber}. In our normalization R\'emy's formula with parameter
$2\sqrt b$ gives, with $\Gamma_{\rm E}$ Euler's gamma function,
\[
 \E T^p=\frac{\Gamma_{\rm E}(1-bp)}{\Gamma_{\rm E}(1-b)^p}
 \qquad(p<1/b)
\]
by \cite[Theorem 1.1]{Remy}. In particular, setting $H_0=1$ in
\eqref{tail:untilt} gives the normalization
\[
 Z_{\beta_b}^{-1}=\E T^\theta\,\E T^{-\theta}
  =\Gamma_{\rm E}(b)\Gamma_{\rm E}(2-b).
\]

We shall need the same range of moments for a mass on a fixed
interval. Map the interval affinely to $[0,1]$. For a field of
covariance
$-2\log|x-y|$ plus a bounded continuous correction, smooth local
mollification at scale $\epsilon$ gives covariance at most
$2\log(1/(|x-y|\vee\epsilon))+C$. For $N=\lceil1/\epsilon\rceil$,
the first $N$ circle frequencies have covariance
\[
 2\sum_{j=1}^N\frac{\cos(2\pi j(x-y))}{j}
   =2\log\frac1{\operatorname{dist}(x-y,\Z)\vee N^{-1}}+O(1).
\]
For distances below $N^{-1}$ compare with the harmonic sum
using $1-\cos t\le t^2/2$. Otherwise summation by parts bounds the
tail by $C/(N\operatorname{dist}(x-y,\Z))$.
The variance-normalized total $T_N$ of this partial field equals
the conditional expectation of $T$ given the first $N$ frequencies.
Indeed this follows first for the mollified exponential by Gaussian
projection, then by $L^1$ convergence and uniform convergence of
the projected covariance for fixed $N$.
Add an independent constant Gaussian of sufficiently large fixed
variance to the partial circle field to dominate the interval
covariance pointwise. For the interval mass $M_\epsilon$ with a
reference density bounded above and below by positive constants,
Kahane comparison \cite[Theorem 2.1]{RV} and Jensen give
\[
 \E M_\epsilon^p\le C_p\,\E T_N^p\le C_p\,\E T^p
 \quad(p<0\ \text{or}\ 1<p<1/b).
\]
For negative powers first use $(x+\delta)^p$ and then decrease
$\delta$ to zero. For $0<p\le1$ use the first moment. Fatou's lemma
gives the same bounds in the limit.

For the short arc the power of $T$ is negative, since
$c=\max\{\theta,q_*\}$ and we shall take $q>c$. The factor $T^{-q}$
normalizes the arc mass and $T^\theta$ comes from the change of law.

\begin{proposition}\label{rad:main}
For $c<q<1/b$ and $0<\lambda(I)\le1/2$,
\[
 \E[M(I)^q T^{\theta-q}]
   \asymp_{b,q} r^{\zeta(c)}(1+\log(1/r))^{-\ell}.
\]
\end{proposition}
\begin{proof}
\emph{Localization to a fixed arc.}
Write $a=q-\theta>0$. We first take $r$ small and place $I$ in
the middle half of a fixed proper arc $A$. We claim that
\begin{equation}\label{rad:loc}
 \E[M(I)^q(1+M(A))^{-a}]
 \lesssim \E[M(I)^qT^{-a}]
 \le \E[M(I)^q M(A)^{-a}].
\end{equation}
The upper bound follows from $T\ge M(A)$. For the lower bound put
$V=M(I)^q(1+M(A))^{-a}$. We first prove
$\E[VM(A^c)]\le C\E V$. For a mollified field, insertion
of the normalized exponential at $y\notin A$ translates the field
by the Gaussian change of measure. The mass element at $x$ acquires the factor
$\exp(b\,\operatorname{Cov}(X_\epsilon(x),X_\epsilon(y)))$,
where $X_\epsilon$ denotes the mollified field. This factor is
bounded below everywhere and bounded above on $I$, uniformly for
small $\epsilon$, by separation. After integrating over $y$,
Fatou's lemma on an almost surely convergent subsequence gives
the claimed bound since $V_\epsilon\le M_\epsilon(I)^q$ is uniformly
integrable by the moment estimate with $q<p<1/b$.
As $T\le(1+M(A))(1+M(A^c))$, Jensen's inequality under
$V\,\dd\Prob/\E V$ gives
\[
 \E[M(I)^q T^{-a}]
 \ge\E[V(1+M(A^c))^{-a}]
 \ge \E V\left(1+\frac{\E[VM(A^c)]}{\E V}\right)^{-a}
 \ge (1+C)^{-a}\E V .
\]

\medskip
\noindent\emph{A comparison for two powers.}
In either outer expression in \eqref{rad:loc}, a bounded change of
the covariance on $A$ changes the expectation by at most a constant
factor. For centered Gaussian vectors with interpolating covariance
$C_\tau=C_0+\tau(C_1-C_0)$, $0\le\tau\le1$, use a positive
quadrature with deterministic coefficients $a_i$ and random weights
\[
 w_i=a_i\exp\{\sqrt b\,X_i-b(C_\tau)_{ii}/2\}.
\]
Let $s,t$ be their sums on $I,A$, respectively, taking at least
one point of positive weight in $I$. For $d=0,1$
put $F=s^q(d+t)^{-a}$. Direct differentiation gives
\[
 \sum_{i,j} w_i w_j|\partial_{w_i}\partial_{w_j}F|
 \le (q|q-1|+2qa+a(a+1))F .
\]
Indeed the mass fractions contributing to $s$ sum to one, and
those contributing to $d+t$ sum to at most one. Under linear
interpolation of the two covariances, Gaussian integration by
parts gives the derivative of $\E F$ as
\[
 \frac b2\sum_{i,j}\Delta C_{ij}
       \E[w_iw_j\partial_{w_i}\partial_{w_j}F],
\]
where $\Delta C=C_1-C_0$. Indeed
\[
 \partial_{X_i}\partial_{X_j}F
 =b w_iw_j\partial_{w_i}\partial_{w_j}F+
   b{\bf1}_{\{i=j\}}w_i\partial_{w_i}F,
 \qquad
 \partial_\tau F\big|_X=-\tfrac b2\sum_i\Delta C_{ii}
                                     w_i\partial_{w_i}F .
\]
The first order terms thus cancel. All derivatives here have
finite expectations by the lognormal moment bounds. Singular
covariances follow by adding the same $\epsilon I$ at both
endpoints and letting $\epsilon$ tend to zero. Denoting expectation under
the interpolated covariance by $\E_\tau$, we get
\[
 |\log\E_1 F-\log\E_0 F|
 \le \tfrac b2 (q|q-1|+2qa+a(a+1))\max_{i,j}|\Delta C_{ij}| .
\]
At fixed regularization the quadrature limit follows by continuity
and Gaussian exponential integrability of the supremum on the arc.
For the chaos limit choose $\max(1,\theta)<p<1/b$.
Since $F\le t^\theta$,
the uniform $p$th moment bound on the regularized arc masses
gives uniform integrability. In particular the comparison
applies to kernels with bounded difference under a common
mollification. We will also use it conditionally, with arbitrary
fixed finite reference measures assigning positive mass to $I$,
for the Brownian field and its step approximations on a finite
union of intervals. For this application split the quadrature at
the endpoints of the steps. The supremum of the Brownian motion
on a fixed compact interval has exponential moments of every
order, so the same limit holds conditionally.

\medskip
\noindent\emph{Radial coordinates.}
Map $A$ affinely onto $[-1,1]$. Its reference density is a fixed
constant and the covariance differs by a bounded term from
$-2\log|x-y|$. Restrict first to compact subsets of the interior
when mollifying and exhaust the interval after comparison. The
bounds are uniform in this exhaustion and the integrands are
dominated by the total mass to power $\theta$.
Write $x=\sigma e^{-s}$ and $y=\sigma'e^{-u}$, with
$\sigma,\sigma'\in\{-1,1\}$ and $s,u\ge0$. The identity
\[
 -2\log|x-y|=2(s\wedge u)-2\log|1-\sigma\sigma'e^{-|s-u|}|
\]
gives the following representation of the Gaussian field with
covariance $-2\log|x-y|$,
\[
 \sqrt2 B_s+Y_\sigma(s),\qquad
 \E[Y_\sigma(s)Y_{\sigma'}(u)]
  =2\sum_{j\ge1}\frac{(\sigma\sigma')^j}{j}e^{-j|s-u|}.
\]
Here $B$ is a standard Brownian motion independent of $Y$.
Indeed one can take independent centered stationary Gaussian
processes $Y_j$ with covariance $e^{-j|s-u|}$ and set
$Y_\sigma=\sum_{j\ge1}\sqrt{2/j}\,\sigma^jY_j$ in distributions.
For each smooth compactly supported test $\phi$ the sum of
the variances of the paired terms is at most
$4\|\phi\|_2^2\sum_{j\ge1}j^{-2}$ by convolution.
The covariance formula follows by expanding
$-2\log|1-\sigma\sigma'e^{-|s-u|}|$. Let $Z_\sigma$ be the stationary
chaos of $Y_\sigma$ with multiplier $\sqrt b$ and reference
$\dd s$. The mass elements in the two charts, up to the fixed
reference factor, are
\[
 e^{\sqrt{2b}B_s-(1+b)s}Z_\sigma(\dd s).
\]
This factorization follows on each finite radial interval by
mollifying the independent fields, since the Brownian part is
continuous. For a direct comparison, restrict first to
$0<s<L$ on both sides and regularize both covariances after
the change of variables, using the same mollifier in $s$.
To check the coordinate change, condition on finitely many
orthonormal Gaussian variables obtained by testing the field against
smooth functions. The conditional mean of a variance-normalized
exponential is the variance-normalized exponential of the orthogonal
projection of its Gaussian argument. The coefficients of this
projection converge uniformly on compact subintervals since the
covariance paired with a smooth function is continuous. By
$L^1$ convergence of subcritical chaos, conditional expectations of
the two limiting measures thus agree after including the Jacobian
$e^{-s}$. An increasing sequence of such finite families generates
the field, so martingale convergence proves equality of the
measures. The covariance difference between the two models remains
bounded independently of $L$ since both are pulled back by the same
map. The omitted central arc has vanishing mass by the first
moment identity. More precisely, in the radial representation
its expected mass, apart from the fixed reference factor, is
$2\int_L^\infty e^{-s}\,\dd s=2e^{-L}$. The masses of the
increasing truncations converge almost surely. The moment bound
on the full interval, with $\max(1,\theta)<p<1/b$, and
$F\le t^\theta$ justify passage to the limit in the expectations.

For each integer $N\ge1$ choose $I$ on the positive side at
$N\le s<N+1$, with $r=\lambda(A)(1-e^{-1})e^{-N}/2$.
It lies in the middle half of $A$. The expectation in
Proposition~\ref{rad:main} depends only on $r$ by rotation
invariance and increases with $r$ by inclusion of arcs.
Thus it suffices to estimate these lengths and compare adjacent
scales.

\medskip
\noindent\emph{Discretization in the radial variable.}
Conditionally on $Z=(Z_+,Z_-)$ replace $B_s$ by
$B_{\lfloor s\rfloor}$. The covariance of the radial
Gaussian term $\sqrt2 B_s$ changes by at most two. With the new
variance subtraction the weight for $j\le s<j+1$ is
\[
 e^{\sqrt{2b}B_j-bj-s}
 =e^{\sqrt{2b}B_j-(1+b)j}e^{-(s-j)} .
\]
The comparison above applies first on $0\le s<L$ for integral
$L>N+1$. After averaging over $Z$, let $L\to\infty$ using
$v^q(d+w)^{-a}\le v^\theta$ for the two masses $v\le w$.
The numerator arc is fixed in this limit and its $\theta$th
moment is finite in both models.

Define
\[
 X_j=\sqrt{2b}B_j-(1+b)j,\quad
 U_{j,\sigma}=\int_j^{j+1}e^{-(s-j)} Z_\sigma(\dd s),
 \qquad U_j=U_{j,+}+U_{j,-}.
\]
For the two outer estimates in \eqref{rad:loc} the random factors
are now
\[
 e^{qX_N} U_{N,+}^{q}
       \left(d+\sum_{j\ge0} e^{X_j}U_j\right)^{-a},
       \qquad d=0,1.
\]
Fixed reference factors are absorbed in comparison constants.
The $U_{j,\sigma}$ have the fixed-interval moment bounds above,
uniformly in $j$, since the covariance for each sign differs from
$-2\log|s-u|$ by a bounded continuous term on a unit interval.

\medskip
\noindent\emph{Reduction to a Gaussian walk.}
Set $S_N=\max_{0\le j\le N}X_j$ and $A_N=\sum_{j=0}^N e^{X_j}$.
Let $\mathcal B_N=\sigma(B_0,\ldots,B_N)$ and take
$J=\min\{j:X_j=S_N,\ 0\le j\le N\}$. For an upper bound retain
only the term $e^{S_N}U_J$ in the denominator with $d=0$. H\"older's inequality, with
$p>1$ chosen so that $pq<1/b$, gives
\[
 \E[U_{N,+}^q U_J^{-a}\mid\mathcal B_N]\le C_{b,q}.
\]
For the lower bound use $\E[e^{X_{N+j}-X_N}\mid\mathcal B_N]=e^{-j}$
for $j\ge1$ and independence of $Z$ from $B$. Then
\[
 \E\left[1+\sum_{j\ge0}e^{X_j}U_j\,\middle|\,\mathcal B_N\right]
 =1+\E[U_0]\left(A_N+e^{X_N}\sum_{j\ge1}e^{-j}\right)
 \le C A_N .
\]
By stationarity and positivity choose $\delta>0$ so that
$\Prob(U_{N,+}>\delta\mid\mathcal B_N)>3/4$ for all $N$. Markov's
inequality gives
\[
 \Prob\left(U_{N,+}>\delta,\quad
 1+\sum_{j\ge0}e^{X_j}U_j\le4C A_N\,\middle|\,\mathcal B_N\right)
 \ge\tfrac12 .
\]
Combining these bounds with \eqref{rad:loc} gives
\begin{equation}\label{rad:sandwich}
 \E[e^{qX_N} A_N^{-a}]
 \lesssim\E[M(I)^q T^{-a}]
 \lesssim\E[e^{qX_N-aS_N}].
\end{equation}

Since $\E e^{cX_N}=e^{-N\zeta(c)}$, we can change measure by
\[
 \frac{\dd\Prob_c}{\dd\Prob}\bigg|_{\mathcal B_N}
   =\exp(cX_N+N\zeta(c)).
\]
The walk now
has increment variance $2b$ and drift $\mu=2bc-(1+b)\ge0$.
Write $\E_c$ for expectation under $\Prob_c$ and put
$\beta_0=q-c>0$. The two bounds
in \eqref{rad:sandwich} are $e^{-N\zeta(c)}$ times
\begin{equation}\label{rad:walk}
 \E_c[e^{\beta_0 X_N}A_N^{-a}],
 \qquad \E_c[e^{\beta_0 X_N-aS_N}]
\end{equation}
respectively. The alternatives are determined by
\[
 \mu=2b(c-q_*),\qquad a-\beta_0=c-\theta .
\]
When $b<1/3$, $\mu>0$ and
$\beta_0=a$. The upper expectation is at most one. Reversing the
order of increments, the lower one is
\[
 \E_c\Big(\sum_{j=0}^N e^{-X_j}\Big)^{-a}
 \ge \E_c\Big(\sum_{j\ge0} e^{-X_j}\Big)^{-a}>0
\]
by the strong law. This gives $\ell=0$.

\medskip
\noindent\emph{Centered walk estimates.}
In the other two cases $\mu=0$. Write
$u_N(t)=\mathbb P_c(S_N\le t)$ for $t\ge0$ and $u_0(t)=1$.
With constants depending on $b$, we claim
\begin{align}
 u_N(t)&\le C(1+t)(N+1)^{-1/2},\label{rad:surv}\\
 \mathbb P_c(S_N\le t,\, X_N\in\dd x)
 &\le C(1+t)(1+t-x)(N+1)^{-3/2}\,\dd x,\quad x\le t,\quad N\ge1.
 \label{rad:kernel}
\end{align}
By splitting at the unique time of the maximum, symmetry and
reversal of the initial increments give
$\sum_{j=0}^N u_j(0)u_{N-j}(0)=1$. Consequently
\[
 \left(\sum_{N\ge0}u_N(0)z^N\right)^2=\frac1{1-z},
 \qquad u_N(0)=4^{-N}\binom{2N}{N}.
\]

Realize the centered walk at integral times of a Brownian motion
with variance rate $2b$. For $t\ge1$ set $k=1+\lceil t^2\rceil$.
With probability at least $c_0/(1+t)$ its value at time $1$ lies
in $[-2,-1]$, the path thereafter stays below zero up to $k$,
and it ends below $-t$. Indeed, if
$g_s(y)=(4\pi bs)^{-1/2}e^{-y^2/(4bs)}$, the reflection
principle gives the transition density on the positive half-line
of the negative of this motion killed at zero as
\[
 g_s(v-u)-g_s(v+u)=g_s(v-u)(1-e^{-uv/(bs)}),\qquad u,v>0.
\]
For $s=k-1$, $1\le u\le2$ and $t\le v\le2t$, the factors on
the right are bounded below by $c/t$ and $c'/t$, respectively.
Integration in $v$ and over the indicated positions at time one
gives the claimed probability. Appending $N$ steps gives
$u_{N+k}(0)\ge c_0 u_N(t)/(1+t)$, which proves \eqref{rad:surv}
also for $t<1$ by monotonicity. For \eqref{rad:kernel} impose
the barrier on the first and last $\lfloor N/3\rfloor$ steps
only. Run the last segment backwards from $x$ by symmetry.
Writing $j=\lfloor N/3\rfloor$, the middle transition has
density at most $\|g_{N-2j}\|_\infty$. Integration over the two
end segments therefore bounds the density on the left of
\eqref{rad:kernel} by
\[
 u_j(t)\,\|g_{N-2j}\|_\infty\,u_j(t-x)
 \le C(1+t)(1+t-x)(N+1)^{-3/2}.
\]
For the sums below we use, for $\gamma=1/2$ or $3/2$,
\[
 \sum_{j=0}^N (j+1)^{-3/2}(N-j+1)^{-\gamma}
 \le C(N+1)^{-\gamma}.
\]
Indeed for $j\le N/2$ we sum the first factor. For $j>N/2$
the bound is $C(N+1)^{-3/2}(1+(N+1)^{1-\gamma})$.

Suppose first $b=1/3$, so $\beta_0=a$. Reverse and negate the
increments to write the two expectations in \eqref{rad:walk}
as $\E_c A_N^{-a}$ and $\E_c e^{-a S_N}$. The latter is
$O((N+1)^{-1/2})$ by integrating \eqref{rad:surv} against
$a e^{-at}\dd t$. For the lower bound take $E_N=\{S_N\le0\}$.
Then $\mathbb P_c(E_N)\asymp(N+1)^{-1/2}$ and
\[
 \E_c[A_N{\bf1}_{E_N}]
 \le u_N(0)+C\sum_{j=1}^N
 \frac{\int_{-\infty}^0 e^x(1-x)^2\,\dd x}
 {(j+1)^{3/2}(N-j+1)^{1/2}}
 \le C'(N+1)^{-1/2}.
\]
Here we used \eqref{rad:kernel} up to $j$ and \eqref{rad:surv}
after $j$. Thus
\[
 \E_c[A_N^{-a}]\ge\Prob_c(E_N)\big(\E_c[A_N\mid E_N]\big)^{-a}
 \gtrsim (N+1)^{-1/2},
\]
which gives $\ell=1/2$.

Finally $b>1/3$ gives $0<\beta_0<a$. Integrate the barrier estimate
\eqref{rad:kernel} to obtain
\[
 \E_c[e^{\beta_0 X_N-aS_N}]
 \le \frac{Ca}{(N+1)^{3/2}}\int_0^\infty
 e^{-at}(1+t)\int_{-\infty}^t e^{\beta_0 x}(1+t-x)\,\dd x\,\dd t
 \lesssim (N+1)^{-3/2}.
\]
Take $E_N=\{S_N\le1,\ -1\le X_N\le0\}$. Continuous survival below
one throughout $[0,N]$ with the same endpoint gives the lower
bound $\mathbb P_c(E_N)\gtrsim(N+1)^{-3/2}$ by the reflection formula
with $u=1$ and $1\le v\le2$. The reverse bound follows from
\eqref{rad:kernel}. Applying \eqref{rad:kernel} on both sides of
$j$ gives a bound for the contribution at an intermediate
position $x\le1$. In the second segment subtract $x$ from the
walk and use the barrier $1-x$. The density at $y\in[-1,0]$ is
then at most $C(2-x)(2-y)(N-j+1)^{-3/2}$. Consequently
\[
 \E_c[A_N{\bf1}_{E_N}]
 \le 2\mathbb P_c(E_N)+C\sum_{j=1}^{N-1}
 \frac{\int_{-\infty}^1 e^x(2-x)^2\,\dd x}
 {(j+1)^{3/2}(N-j+1)^{3/2}}
 \lesssim(N+1)^{-3/2}.
\]
Thus $\E_c[A_N\mid E_N]$ is bounded and $e^{\beta_0 X_N}\ge e^{-\beta_0}$
on $E_N$. Conditional Jensen gives the matching lower bound with
$\ell=3/2$. By \eqref{rad:sandwich}, in all three cases,
\[
 \E[M(I)^q T^{-a}]\asymp e^{-N\zeta(c)}(N+1)^{-\ell}
 \asymp r^{\zeta(c)}(1+\log(1/r))^{-\ell} .
\]
Comparison of adjacent scales gives the estimate for all small $r$. Larger lengths in the stated range follow
from monotonicity and $\E T^\theta<\infty$.
\end{proof}

\passage{sub:8-3-3}

At $b=1$ we have $\theta=\beta_b=0$ and the interval
$c<q<1/b$ has collapsed. We estimate directly the probability that
a small arc carries more than half the mass.
For a critical circle chaos $M$, write $\mu=M/M(\T)$ and
$B_s=\{x:\operatorname{dist}_{\T}(x,0)<s\}$. We use
\cite[Theorem 2.11]{Pow},
\[
 \E[M(B_s)^q]\asymp_q s^{2q-q^2},\qquad -\infty<q<1 .
\]
The covariance in this chart differs from $-2\log|x-y|$ by a
smooth function, and the reference density is constant.

\begin{lemma}\label{tail:cm}
For any $\xi>0$ and all sufficiently small $r$,
$\Prob\{\mu(B_r)>1/2\}\ge r^{1+\xi}$.
\end{lemma}
\begin{proof}
Let $X$ denote the field and $X_\epsilon$ its Poisson smoothing
at zero with radius $e^{-\epsilon}$. Set $t=\log(1/\epsilon)$,
$V_\epsilon=\E X_\epsilon^2$ and
$k_\epsilon(x)=\E[X(x)X_\epsilon]$. By Fourier summation,
\[
 V_\epsilon=2t+O(1),\qquad
 k_\epsilon(x)=-2\log|1-e^{-\epsilon+\ii x}|
       =2\log\frac1{|x|+\epsilon}+O(1),\quad |x|\le\pi.
\]
We shall shift $X$ by $ak_\epsilon$ and estimate the price of this
shift. Choose $a>1$ and $0<\delta<1$ with $a^2/(1-\delta)<1+\xi$.
Put $r=\epsilon^{1-\delta}$ and choose $0<\eta<1$ so that
$\delta(2a-2)>(2-\delta)\eta$.
For $0<q<\eta$, the moments of orders $-q$ and $q$ give
\begin{align*}
 \Prob\{M(B_\epsilon)<\epsilon^{2+\eta}\}
       &\le C\epsilon^{q\eta-q^2},\\
 \Prob\{M(B_s)>s^{2-\eta}\}
       &\le C s^{q\eta-q^2}\qquad (s\le1).
\end{align*}
Summation over dyadic $s$ and monotonicity give an almost surely
finite random constant $C_0$ with $M(B_s)\le C_0s^{2-\eta}$
for $s\le 2\pi$. The smooth shift $X\mapsto X+ak_\epsilon$
replaces $M$ by $\widetilde M=e^{ak_\epsilon}M$. Dyadic annuli give
\[
 \widetilde M(B_r^c)\le C C_0 r^{2-\eta-2a},\qquad
 \widetilde M(B_\epsilon)\ge c\epsilon^{2+\eta-2a}
\]
with probability tending to one. On this event,
\[
 \frac{\widetilde M(B_r^c)}{\widetilde M(B_\epsilon)}
 \le C' C_0\epsilon^{\delta(2a-2)-(2-\delta)\eta}.
\]
The exponent is positive, so the ratio tends to zero in probability.
If $E_r$ denotes the event
in the lemma and $\widetilde E_r$ its evaluation on the shifted
field, Gaussian translation yields
\[
 \Prob(E_r)=\E[{\bf1}_{\widetilde E_r}
       e^{-aX_\epsilon-a^2V_\epsilon/2}]
 \ge e^{-at^{3/4}-a^2V_\epsilon/2}
       \Prob(\widetilde E_r,\ |X_\epsilon|\le t^{3/4}).
\]
The last probability tends to one since $V_\epsilon=O(t)$.
Thus $\Prob(E_r)\ge\exp\{-a^2t-o(t)\}\ge r^{1+\xi}$ for
$t$ large, as $\log r=-(1-\delta)t$.
\end{proof}

\passage{sub:8-3-4}

The image of an arc under $h$ depends on both fields. To separate
them we compare its mass with the smallest and largest masses of
arcs of prescribed length. For a probability measure $\mu$ on the
circle and $0<t<1$ let
$m_\mu(t),B_\mu(t)$ be the infimum and supremum of $\mu(J)$
over closed arcs $J$ of $\lambda$-length $t$. The chaos measures
are almost surely nonatomic with full support, so the arc masses
are continuous in their endpoints. In particular
$B_{\mu_i}(t)\downarrow0$ as $t\downarrow0$.
For a deterministic arc $I$ of $\lambda$-length $r$ write
$L_I=\lambda(h(I))$.

\begin{proposition}\label{tail:arc}
For $0<b<1$ and $0<t<1$,
\[
 \nu\{L_I\ge t\}\le C_{b,t}r A_b(r).
\]
For some $t_0\in(0,1)$ independent of $I$, as $r\downarrow0$,
\[
 \nu\{L_I\ge t_0\}\ge
 \begin{cases}
 c_b r A_b(r),& b<1,\\
 c_\xi r^{1+\xi}\quad\text{for each }\xi>0,&b=1 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
For $b<1$ use $c,\zeta$ from Proposition~\ref{rad:main}.
Since $c<1/b$, choose $c<q'<q<1/b$. The identity
$\zeta(c)=1+D_b$ gives, for $v=q,q'$,
\begin{equation}\label{tail:rad}
 \E_\pi[T_1^\theta\mu_1(I)^v]\asymp r A_b(r).
\end{equation}
Since $h_*\mu_1=\mu_2$,
\[
 {\bf1}_{\{L_I\ge t\}}\le
 \left(\frac{\mu_1(I)}{m_{\mu_2}(t)}\right)^q .
\]
The two factors on the right are independent under $\pi$.
By \eqref{tail:untilt},
\[
 \nu\{L_I\ge t\}\le Z_{\beta_b}
 \E_\pi[T_1^\theta\mu_1(I)^q]\,
 \E_\pi[T_2^{-\theta}m_{\mu_2}(t)^{-q}].
\]
Choose finitely many deterministic arcs $J_j$ of length $t/4$
so that every arc of length $t$ contains one of them. The second
expectation is bounded by
$\sum_j\E_\pi[T_2^{q-\theta} M_2(J_j)^{-q}]<\infty$
by H\"older's inequality and $q-\theta<1/b$.

For the lower bound use
\[
 \E_\pi[T_1^\theta{\bf1}_{\{\mu_1(I)>u\}}]\ge
 \E_\pi[T_1^\theta\mu_1(I)^q]
 -u^{q-q'}\E_\pi[T_1^\theta\mu_1(I)^{q'}].
\]
By \eqref{tail:rad} choose $u>0$ small enough that the last
difference is at least $c_b r A_b(r)$. At $b=1$ use $u=1/2$
and Lemma~\ref{tail:cm} with a smaller exponent to absorb the
fixed angular normalization. In either case take $t_0>0$ such
that $\E_\pi[T_2^{-\theta}{\bf1}_{\{B_{\mu_2}(t_0)<u\}}]>0$.
Since $\mu_1(I)=\mu_2(h(I))$, we have
\[
 \{\mu_1(I)>u\}\cap\{B_{\mu_2}(t_0)<u\}\subset\{L_I>t_0\}.
\]
Multiplication of the two weighted expectations and $Z_{\beta_b}$
gives the lower bound.
\end{proof}

Recall that $\Delta$ is the minimum normalized distance and
$R$ the length of the shortest arc containing all the inverse
points. For $0<b<1$ the function $A_b$ includes the logarithmic
correction at $b=1/3$.

\begin{theorem}\label{tail:main}
As $r\downarrow0$,
\begin{align}
 \nu\{R\le r\}\asymp_{z,b}\nu\{\Delta\le r\}
       &\asymp_{z,b} A_b(r) &&(0<b<1),\label{tail:sub}\\
 \lim_{r\downarrow0}\frac{\log\nu\{R\le r\}}{\log r}
 =\lim_{r\downarrow0}\frac{\log\nu\{\Delta\le r\}}{\log r}
       &=0 &&(b=1).\label{tail:crit}
\end{align}
If $m=2$ and $b<1$, uniformly in $x\in\T$,
\begin{equation}\label{tail:density}
 p_z(x,x\pm2\pi r)\asymp_{z,b}r^{-1}A_b(r).
\end{equation}
\end{theorem}
\begin{proof}
Let $t_z>0$ be the minimum normalized distance between two labels.
Cover every arc of length at most $r$ by a member of a family of
at most $C/r$ arcs of length $3r$, using equally spaced initial
points with mesh at most $r$. If $\Delta\le r$, one of these arcs
has image of length at least $t_z$. Proposition~\ref{tail:arc}
gives the upper bound in \eqref{tail:sub}.

For the lower bound choose $z'$ in the same cyclic order as $z$,
contained in an arc of length $t_0/2$. For fixed $I$ with
$L_I\ge t_0$, the set of target rotations for which the rotated
image covers this arc has normalized length at least $t_0/2$.
Averaging over rotations of the welding gives
\[
 \nu\{Q_{z'}\in I^m\}\ge(t_0/2)\nu\{L_I\ge t_0\}.
\]
Sum over $\lfloor1/r\rfloor$ arcs of length $r$ with disjoint
interiors. Their endpoints have zero probability under any one
inverse point. Hence for small $r$,
\[
 \nu\{R(Q_{z'})\le r\}\ge
          \frac{t_0}{4r}\nu\{L_I\ge t_0\}.
\]
To transfer the estimate to $z$, join $z'$ to $z$ by a piecewise
smooth path $z(u)$ in the configuration chamber. Integrating
\eqref{an:log} in the labels gives, uniformly over $x\in\Omega_z$,
\[
 \left|\log\frac{p_z(x)}{p_{z'}(x)}\right|
 \le C\int_0^1\sum_i\frac{|\dot z_i(u)|}{r_i(z(u))}\,\dd u<\infty .
\]
The bound is independent of the distances between the $x_i$.
Thus integration over $\{x:R(x)\le r\}$ preserves the lower
estimate. Since $\Delta\le R$, this proves \eqref{tail:sub}.
At criticality, for every $\xi>0$,
$c_{\xi,z} r^\xi\le\nu\{R\le r\}\le\nu\{\Delta\le r\}\le1$,
which proves \eqref{tail:crit}.

For $m=2$, swapping the labels preserves the chamber. The same
comparison and right rotation invariance show that the densities
at opposite oriented gaps are comparable, and are independent of
the base point. For fixed $0<d<1$,
$A_b(dr)/A_b(r)\to d^{D_b}$. Choose $d$ sufficiently small
in \eqref{tail:sub} to get
$\nu\{dr<\Delta\le r\}\asymp A_b(r)$. Integrating
\eqref{an:log} in the gap from $dr$ to $r$ bounds the oscillation
of the log density by $C|\log d|$. Hence uniformly in $x$,
\[
 A_b(r)\asymp
 \int_{dr}^r\big(p_z(x,x+2\pi u)+p_z(x,x-2\pi u)\big)\,\dd u
 \asymp r p_z(x,x\pm2\pi r),
\]
as required.
\end{proof}

\subsection{Inverse moments of the response covariance}\label{sec:8-4}
We can now integrate the deterministic comparisons without
classifying the intermediate clusters. The minimum separation
$\Delta$ gives a lower bound on the determinant and the least
eigenvalue, while the covering arc length $R$ gives an upper bound.
Theorem~\ref{tail:main} supplies the same probability estimate at
both ends.

\passage{sub:8-4-1}

For $0<r<1$ write $L(r)=1+\log(1/r)$. Let $Y$ denote either
$\det\Gamma_{Q_z}$ or $\lambda_{\min}(\Gamma_{Q_z})$ and assign
the pair $(d_Y,j_Y)$ by
\[
\begin{array}{c|cc}
 Y & d_Y&j_Y\\ \hline
 \det\Gamma_{Q_z} & 2(m-1)&1\\
 \lambda_{\min}(\Gamma_{Q_z}),\quad m=2 &2&1\\
 \lambda_{\min}(\Gamma_{Q_z}),\quad m\ge3 &2&0 .
\end{array}
\]
The absence of the logarithm in the last row comes from the
third insertion in a cluster.

For $0<b<1$ set $\alpha_Y=D_b/d_Y$ and $\gamma_Y=\ell+j_Y\alpha_Y$.

\begin{proposition}\label{tail:small}
As $u\downarrow0$,
\begin{align}
 \nu\{Y\le u\}&\asymp_{z,b}u^{\alpha_Y}L(u)^{-\gamma_Y}
                  &&(b<1),\label{tail:smallprob}\\
 \lim_{u\downarrow0}\frac{\log\nu\{Y\le u\}}{\log u}
       &=0 &&(b=1).\label{tail:smallcrit}
\end{align}
\end{proposition}
\begin{proof}
In \eqref{col:weights} all insertion distances are at least
$2\pi\Delta$. For the second insertion,
$s^2(1+\log(\pi/s))$ increases on $(0,\pi]$. Hence
$w_2\gtrsim\Delta^2L(\Delta)$ and $w_j\gtrsim\Delta^2$
for $j\ge3$. When $R$ is small, all insertion distances are
at most $2\pi R$, so
\[
 w_2\lesssim R^2 L(R),\qquad w_j\lesssim R^2\quad(j\ge3)
\]
by $\sup_{0<v\le1}v^2(1+\log(1/v))<\infty$. Enlarging the upper
constant handles the remaining values of $R$. By
Theorem~\ref{col:main}, with $f_Y(r)=r^{d_Y}L(r)^{j_Y}$,
\[
 c_m f_Y(\Delta)\le Y\le C_m f_Y(R).
\]
Indeed for $m=2$ the smaller eigenvalue is comparable to $w_2$,
and for $m\ge3$ it is bounded above by a constant times $w_3$.

The function $f_Y$ is increasing and
$f_Y^{-1}(u)\asymp u^{1/d_Y}L(u)^{-j_Y/d_Y}$ near zero by
substitution. Therefore
\[
 \nu\{R\le f_Y^{-1}(u/C_m)\}
 \le\nu\{Y\le u\}
 \le\nu\{\Delta\le f_Y^{-1}(u/c_m)\}.
\]
Theorem~\ref{tail:main} gives both assertions.
\end{proof}

\passage{sub:8-4-2}

To state the two thresholds together, recall $D_b$ from
\eqref{ma:critical} and put
\[
 I_b=\begin{cases}
 (0,D_b),&0<b\le1/3,\\
 (0,D_b],&1/3<b<1,\\
 \varnothing,&b=1 .
 \end{cases}
\]

\begin{theorem}\label{ma:points}
For $p>0$,
\begin{align*}
 \E_\nu\|\Gamma_{Q_z}^{-1}\|_{\rm op}^{p}<\infty
 &\iff 2p\in I_b,\\
 \E_\nu[(\det\Gamma_{Q_z})^{-p}]<\infty
 &\iff 2(m-1)p\in I_b .
\end{align*}
\end{theorem}
\begin{proof}
For either $Y$ above, $p>0$ and $0<u_0<1$, Tonelli's theorem gives
\[
 \E_\nu[(Y^{-p}-u_0^{-p})_+]
      =p\int_0^{u_0} u^{-p-1}\nu\{Y\le u\}\,\dd u.
\]
When $b<1$, \eqref{tail:smallprob} makes this finite exactly for
$p<\alpha_Y$, or for $p=\alpha_Y$ and $\gamma_Y>1$. Indeed at
equality the integral is comparable to
$\int_{L(u_0)}^\infty t^{-\gamma_Y}\,\dd t$. Here
\[
 \gamma_Y\le D_b/2<1/2\quad(b<1/3),\qquad
 \gamma_Y\le2/3\quad(b=1/3),\qquad
 \gamma_Y\ge3/2\quad(1/3<b<1).
\]
At $b=1$, \eqref{tail:smallcrit} gives
$\nu\{Y\le u\}\ge u^{p/2}$ for all sufficiently small $u$, so
the integral diverges for every $p>0$.
Finally $\|\Gamma_{Q_z}^{-1}\|_{\rm op}=1/\lambda_{\min}(\Gamma_{Q_z})$.
\end{proof}

\begin{remark}\label{ma:criticalcase}
When $\kappa=4$ we have $D_b=0$ and $I_b=\varnothing$. Thus
$Q_z$ has an analytic density in the chamber although the inverse
covariance has no finite positive moment.
\end{remark}

\subsection{Finite observations and the second operator core}\label{sec:8-5}
We return to the full gradient $\widehat D$ and its nonnegative
operator $\widehat A=\widehat D^*\widehat D$. By
\eqref{advm:meyer}--\eqref{advm:joint}, the joint domain
$W^{2,2}$ is the closure of $\cC$ in $\Dom\widehat A$.
Does $W^{2,2}$ exhaust $\Dom\widehat A$? We shall prove equality on
every fixed observation space. To pass to an increasing sequence
of observations we shall derive a criterion involving the conditional
variance of the drift.

Write $B=\tau+\widehat A$, using $\tau$ for the positive shift
denoted by $b$ in Section~\ref{sec:5-1}. We use the full real Fourier
frame $(v_j)$, $D_j=D_{v_j}$ and $\rho_j=\widehat\delta v_j$.

\passage{sub:8-5-1}

Fix a nested sequence of finite target grids exhausting a countable
dense set, and let $\mathbf q_m$ be the vector of inverse points on the
$m$th grid. On the chamber of points in their prescribed cyclic
order write
\[
 U_a(x,y)=\frac1{2\pi}\int_x^y a(v)\,\dd v
\]
for the integral on the positive arc between two distinct
coordinates. Let $\mathcal P_m$ consist of real smooth functions
of finitely many such arc integrals with smooth periodic $a$ and
smooth periodic functions of individual coordinates. Complex
exponentials stand for pairs of real functions. Use smooth outer functions
on a neighborhood of the closed ranges of the arguments. These
tests and their ordinary derivatives of each fixed order are bounded
throughout the chamber.

Write $V^{k,p}$ for the successive
domain of Definition~\ref{new:successive}. By
Proposition~\ref{prop:cov-minimal} the successive derivatives
on $\cC$ are $\cD_j$, $1\le j\le k$. The two graph norms
therefore agree on $\cC$ and $W^{k,p}$ is a closed subspace
of $V^{k,p}$ for every $k$.

\begin{proposition}\label{advm:grid}
For $k\ge1$ and $1<p<\infty$,
\[
 W^{k,p}=
 \overline{\bigcup_m\{f(\mathbf q_m):f\in\mathcal P_m\}}^{\,V^{k,p}} .
\]
In particular every smooth function of a single inverse point
is in $W^{k,p}$, with bounded covariant derivatives through order $k$.
\end{proposition}
\begin{proof}
\emph{Arc integrals.}
For $x=q_z,y=q_w$, approximate the indicator in
$U_a(x,y)=J_{a,{\bf1}_{[z,w)}}$ by smooth positive convolution
on the target circle. The total variations stay bounded. In the
coordinate computation of Theorem~\ref{thm:cov-all-orders} each
fixed derivative converges by weak convergence of the Stieltjes
measures. Indeed, if $b_\epsilon$ is the convolved indicator and
$u$ is continuous, then for each $h$,
\[
 \int_\T u(x)\,\dd(b_\epsilon\circ h)(x)
 =\int_\T u(h^{-1}(y))b_\epsilon'(y)\,\dd y
 \longrightarrow u(q_z)-u(q_w).
\]
The tail estimate \eqref{eq:cov-tail} is uniform, since
its proof for a generator uses only the fixed derivatives of $a$
and the total variation of the second argument.
The resulting derivatives are those of $U_a$ computed along
smooth lifts. This puts the arc integrals in every joint graph,
with bounded derivatives.

\emph{A single inverse point.}
Fix $z$ and a refining cyclic partition of the target circle
containing $z$, with mesh tending to zero. Its inverse mesh
tends to zero for every welding by uniform continuity. Let $x_i$ be the consecutive inverse points,
$x_{m'+1}=x_1+2\pi$ on increasing lifts, and $r_i=x_{i+1}-x_i$.
For each partition set
\[
 F_{m'}=\sum_{i=1}^{m'}\frac{r_i}{2\pi}
                       \big(e^{\ii q_z}-e^{\ii x_i}\big).
\]
For $x_i\ne q_z$ the two factors are arc integrals, since
\[
 \frac{r_i}{2\pi}=U_1(x_i,x_{i+1}),\qquad
 e^{\ii q_z}-e^{\ii x_i}=2\pi\ii\,U_{l_1}(x_i,q_z).
\]
Hence $F_{m'}$ belongs to every joint graph. To control the
difference $e^{\ii q_z}-F_{m'}$ use orbit coordinates $\phi$.
The difference then takes the form
\[
 \frac1{2\pi}\sum_i(\phi(x_{i+1})-\phi(x_i))e^{\ii\phi(x_i)}
 \longrightarrow
 \int_\T e^{\ii\phi(x)}\phi'(x)\,\lambda(\dd x)=0 .
\]
For any fixed list of smooth directions the differentiated sums
are Riemann sums for the corresponding derivatives of the same
integral, for each welding. To obtain uniform tails, the terms
in which no derivative strikes the increment are uniformly
bounded on unnormalized modes. The other terms, up to a bounded
factor, have the form
\[
 \sum_i \big(l_{n_b}(x_{i+1})-l_{n_b}(x_i)\big)
                           l_{\sum_{a\ne b} n_a+1}(x_i).
\]
Direct estimation and cyclic summation by parts bound this by
$C\min(\wt{n_b},1+\sum_{a\ne b}|n_a|)$.
This is at most $C_k W(J)$ in the notation of
Lemma~\ref{lem:cov-multiplier}, whether or not $n_b$ has the
largest weight. The term $e^{\ii\phi(q_z)}$ alone has all its ordinary derivatives
bounded by one on unnormalized modes at the identity. The insertion
argument in the proof of Theorem~\ref{thm:cov-all-orders} therefore
gives \eqref{eq:cov-tail} for $F_{m'}$ uniformly in the partition.
Each fixed component of $\cD_j F_{m'}$ converges in $L^p$ by
dominated convergence. If $P_{\le N}^{(j)}$ keeps only components
of frequencies at most $N$ in all $j$ slots, then
\[
 \sup_{m'}\|(I-P_{\le N}^{(j)})\cD_jF_{m'}\|_{L^p(\nu;E_j)}^2
 \le C_j\sum_{M>N}\frac{(1+\log M)^{j-1}}{M^3}\longrightarrow0.
\]
We may therefore first truncate the frame and then let the mesh
tend to zero. This makes $F_{m'}$ Cauchy in the joint graph
with limit $e^{\ii q_z}$. For a smooth function of several
generators, insert a cutoff equal to one near their compact
joint range. In \eqref{fd:chainhigh} sum over a component index
for each block of the partition, using the corresponding mixed
derivative of the outer function. The H\"older estimate in
Proposition~\ref{fd:sobproduct} applies to each term. Taking real
and imaginary parts now gives the assertion for smooth functions
of the inverse points.

\emph{Approximation of cylinders.}
Conversely, approximate the target factor of $J_{a,b_0}$ by its
step functions on the grids. These have uniformly bounded
variation and converge uniformly to $b_0$. The same Stieltjes
and tail argument gives joint graph approximation by sums of arc
integrals. Apply the chain rule on the bounded ranges to obtain
the approximation for each cylinder. The first assertion now
follows since $W^{k,p}$ is closed in the successive graph.
\end{proof}

Write $\mu_m=(\mathbf q_m)_*\nu$. We now separate the drift into
its conditional mean and a centered term. In the following
formulas $i,l$ label observed points and $j$ indexes the full real
frame. Put
\begin{align*}
 \widehat G_{il}(x)&=\sum_j v_j(x_i)v_j(x_l),&
 \beta(h,x)&=\sum_j \rho_j(h)v_j(x),\\
 \beta_m(h)&=\big(\beta(h,q_z(h))\big)_{z\text{ in grid }m},&
 c_m(x)&=\E_\nu[\beta_m\mid \mathbf q_m=x],\\
 \Sigma_m(x)&=\E_\nu[(\beta_m-c_m(\mathbf q_m))(\beta_m-c_m(\mathbf q_m))^\top
                                      \mid \mathbf q_m=x].
\end{align*}
The series defining $\beta$ converges absolutely in
$L^2(\nu;C(\T))$ by the score variances of
Theorem~\ref{fd:response}, Lemma~\ref{lem:test} for the three low
modes and $\sum_j\|v_j\|_\infty<\infty$.
For $f\in\mathcal P_m$ define
\begin{align*}
 \bar B_m f&=\tau f-\sum_{i,l}\widehat G_{il}\partial_i\partial_l f
                                      -c_m\cdot\nabla_x f,\\
 H_m(f)&=\int (\nabla_x f)^\top\Sigma_m\nabla_x f\,\dd\mu_m .
\end{align*}
By a bounded finite observation we mean $g=g_0(\mathbf q_{m_0})$
for a bounded measurable $g_0$ on some grid. If $m\ge m_0$, regard
$g_0$ as a function on the larger grid by ignoring the additional
coordinates. Set
\[
 e_m(g)=\inf_{f\in\mathcal P_m}
       \big(\|g_0-\bar B_m f\|_{L^2(\mu_m)}^2+H_m(f)\big).
\]

Let $P_*$ project onto $(B\cC)^\perp$ in $L^2(\nu)$.

\begin{theorem}\label{advm:test}
For every bounded finite observation $g$,
\[
 e_m(g)\downarrow\|P_*g\|_2^2 .
\]
In particular,
\[
 W^{2,2}=\Dom\widehat A
 \quad\Longleftrightarrow\quad
 \lim_{m\to\infty} e_m(g)=0\quad\text{for all such }g .
\]
A sufficient condition for equality is that for each $g$ there be
tests $f_m\in\mathcal P_m$ along a subsequence satisfying
\[
 \|g_0-\bar B_m f_m\|_{L^2(\mu_m)}\longrightarrow0,\qquad
 \sup_m H_m(f_m)<\infty .
\]
\end{theorem}
\begin{proof}
Since $D_j q_z=-v_j(q_z)$ in local coordinates,
\[
 D_j f(\mathbf q_m)=-\sum_i v_j(x_i)\partial_i f(x)\big|_{x=\mathbf q_m}.
\]
Sum $(\rho_j-D_j)D_j f(\mathbf q_m)$ over complete real mode pairs.
The first-order term from differentiating the frame vanishes
because $v_j v_j'$ sums to zero on each pair. The second-order
terms converge absolutely, and the score terms converge in
$L^2$. Indeed, testing the partial sums against $G\in\cC$
and integrating by parts gives in the limit
$\E_\nu\langle\widehat Df(\mathbf q_m),\widehat DG\rangle_{\HH}$.
Since $\cC$ is a form core, the sum is $\widehat A f(\mathbf q_m)$.
Consequently
\[
 B f(\mathbf q_m)=(\bar B_m f)(\mathbf q_m)-
       (\beta_m-c_m(\mathbf q_m))\cdot\nabla_x f(\mathbf q_m).
\]
Conditioning on $\mathbf q_m$ gives
\[
 \|g-B f(\mathbf q_m)\|_2^2=
                \|g_0-\bar B_m f\|_{L^2(\mu_m)}^2+H_m(f).
\]
The tested images increase with the grids and their union is
dense in $\overline{B\cC}$ by Proposition~\ref{advm:grid} and
\eqref{advm:meyer}. This proves the limit. The bounded finite
observations are total, since a continuous inverse welding is
determined by its values on a dense set. As $B^{-1}$ is bounded
from $L^2$ to $\Dom B$ in graph norm, density of $B\cC$ is
equivalent to $W^{2,2}=\Dom\widehat A$.

For the sufficient condition, pair the centered term with
$Z\in L^2(\nu)$. By martingale convergence its contribution is
bounded in absolute value by
\[
 H_m(f_m)^{1/2}\,\|Z-\E_\nu[Z\mid \mathbf q_m]\|_2\longrightarrow0 .
\]
Thus $B f_m(\mathbf q_m)$ converges weakly to $g$, which puts $g$ in
the closed linear space $\overline{B\cC}$.
\end{proof}

\passage{sub:8-5-2}

We next characterize the functions of a fixed grid that belong
to the full operator domain. Let $d_m$ be the number of marks,
$\Omega_m$ their open chamber and $J_m f=f(\mathbf q_m)$.
Then $J_m:L^2(\mu_m)\to L^2(\nu)$ is an isometry and
$\Pi_m=J_mJ_m^*$ is conditional expectation given $\mathbf q_m$. Denote by $\bar B_m$ also the Friedrichs realization
of the differential expression above on $C_c^\infty(\Omega_m)$.
For locally weakly differentiable $f$ use the integral defining
$H_m(f)$, allowing the value $+\infty$.

The orthogonal decomposition in the proof of
Theorem~\ref{advm:test} extends to the full domain on this grid.

Let $p_m$ be the positive smooth density of $\mu_m$ on $\Omega_m$
given by Theorem~\ref{an:main}.
The matrix $\widehat G$ is smooth and locally uniformly positive
there. Smoothness follows by summing the Fourier series away
from zero as in \eqref{col:kernel}, and positivity follows
by interpolating arbitrary values at distinct points using
trigonometric polynomials. For compactly supported smooth $f,g$,
\begin{align*}
 \langle\bar B_m f,g\rangle_{\mu_m}
 &=\langle BJ_m f,J_m g\rangle_\nu\\
 &=\tau\langle f,g\rangle_{\mu_m}+
                  \int\nabla_x f^\top\widehat G\nabla_x g\,\dd\mu_m.
\end{align*}
Indeed extension by zero puts these tests in $\mathcal P_m$.
Thus
\[
 \bar B_m=\tau-p_m^{-1}\operatorname{div}_x(p_m\widehat G\nabla_x),
 \qquad c_m=p_m^{-1}\operatorname{div}_x(p_m\widehat G)
\]
with the divergence of the matrix taken by rows. To see the
second identity, integrate the form by parts and compare the two
expressions on a test agreeing with $x_i$ in a smaller coordinate
box. This identifies each component of $c_m$ almost everywhere.
We use the smooth version thus obtained.

For approximation in the operator graph, the cutoff must control the drift and its conditional variance as well as the
energy. Write $|u|_G^2=u^\top\widehat G u$ in this subsection. For a small
positive cyclic gap $r$ between consecutive coordinates, set
$L(r)=\log(e/r)$ as in Section~\ref{sec:8-4}. We claim
\begin{align}
 |\nabla_x r|_G^2
 &\le C\sum_{n\ge1} n^{-3}\min(1,n^2r^2)
                          \le Cr^2L(r),\notag\\
 |c_m\cdot\nabla_x r|+
       |\Sigma_m^{1/2}\nabla_x r|
 &\le C_\kappa rL(r).                         \label{advm:gapbound}
\end{align}
The first line follows by splitting the sum at $1/r$. For the
second, let $T(w)=\sum_{n\ge2}t_n w^n$ on the disk. The proof
of Lemma~\ref{lem:ordered-univalent}, followed by the Cauchy
estimate, gives for $0<s<1$
\[
 \sup_{|w|=s}|T(w)|\le C_\kappa s^2(1-s)^{-2},\qquad
 \sup_{|w|=s}|wT'(w)|\le C_\kappa s^2(1-s)^{-3}.
\]
The factors $s^2$ follow from the double zero at the origin.
Since $\int_0^1 s^{n-2}(1-s)^2\,\dd s=2/d_n$, the horizontal
part of the drift is
\[
 \beta^{\hor}(h,x)
 =2\operatorname{Im}\sum_{n\ge2}\frac{t_n e^{\ii n x}}{d_n}
 =\operatorname{Im}\int_0^1 \frac{(1-s)^2}{s^2}\,
                           T(se^{\ii x})\,\dd s .
\]
Termwise integration holds in $L^2(\nu;C(\T))$ since
$\sum_{n\ge2}\|t_n\|_2/d_n<\infty$ by \eqref{eq:weak-score}.
The integral is uniformly bounded. Its increment over a gap $r$
has modulus at most
\[
 C_\kappa\int_0^1\min\{1,r/(1-s)\}\,\dd s=C_\kappa rL(r).
\]
The remaining three modes have bounded scores and Lipschitz
basis functions. For $r=x_l-x_i$ in local coordinates the
increment $\beta(h,x_l)-\beta(h,x_i)$ at the observed points
has conditional mean $c_m\cdot\nabla_x r$ and conditional variance
$|\Sigma_m^{1/2}\nabla_x r|^2$. This proves the second line of
\eqref{advm:gapbound}. We may take $\Sigma_m$ bounded for each
fixed $m$.

Take a smooth nonnegative $\psi$ equal to $L$ near zero and
zero for $r\ge1$. Let $\theta$ be smooth with values in $[0,1]$,
one on $(-\infty,1]$ and zero on $[2,\infty)$. For $R\ge1$
let $\chi_R$ be the product of $\theta(\psi(r)/R^2)$ over all
cyclic gaps, with $\chi_R=1$ for one mark. Then $\chi_R$ has
compact support in the chamber and is eventually one on each
compact subset. On the transition region of a factor its
first two derivatives in $r$ are bounded by $C/(rR^2)$ and
$C/(r^2 R^2)$ for large $R$, with $L(r)\le 2R^2$.
Equation \eqref{advm:gapbound} and Cauchy--Schwarz give
\begin{align}
 |\nabla_x\chi_R|_G&\le C_m/R,\notag\\
 |(\bar B_m-\tau)\chi_R|+|\Sigma_m^{1/2}\nabla_x\chi_R|&\le C_m .
                                                    \label{advm:cutlift}
\end{align}
Indeed the second derivative of a single factor is multiplied
by $|\nabla_x r|_G^2$, so its contribution is at most
$C L(r)/R^2$. Products of first derivatives from two gaps are
bounded by $C/R^2$ after contraction with $\widehat G$.
The terms on the second line vanish eventually at each interior
point. Constants here may depend on $\kappa$.

\begin{lemma}\label{advm:chamber}
The compactly supported smooth functions are an operator core
for $\bar B_m$. They are also dense in
$\{f\in\Dom\bar B_m:H_m(f)<\infty\}$ for the norm
\[
 \|\bar B_m f\|_{L^2(\mu_m)}+H_m(f)^{1/2}.
\]
\end{lemma}
\begin{proof}
If $u\in L^2(\mu_m)$ is orthogonal to
$\bar B_m C_c^\infty(\Omega_m)$, then
$\operatorname{div}_x(p_m\widehat G\nabla_xu)=\tau p_mu$ in
distributions. Interior elliptic regularity gives smoothness
in the chamber. Testing against $\chi_R^2u$ and completing
the square gives
\[
 \tau\|\chi_Ru\|_2^2+
 \int|\nabla_x(\chi_Ru)|_G^2\,\dd\mu_m
 =\int |u|^2|\nabla_x\chi_R|_G^2\,\dd\mu_m
 \le C_m R^{-2}\|u\|_2^2 .
\]
Hence $u=0$. Since $\bar B_m\ge\tau I$, density of the range
gives the core assertion by applying $\bar B_m^{-1}$.

Every $f\in\Dom\bar B_m$ has locally square integrable weak
derivatives through order two by the interior elliptic estimate
and satisfies $\int|\nabla_x f|_G^2\,\dd\mu_m<\infty$ by the form
identity. Local mollification of $\chi_R f$ approximates it
in the operator graph norm and in the gradient seminorm
defined by $\Sigma_m$. Indeed, for functions $u$ supported in
a compact neighborhood $K\subset\Omega_m$ of the cutoff support,
\[
 \|\bar B_m u\|_{L^2(\mu_m)}+H_m(u)^{1/2}
 \le C_K\|u\|_{W^{2,2}(\Omega_m)}.
\]
Here the norm on the right is the ordinary local coordinate
Sobolev norm. Only essential boundedness of $\Sigma_m$ is used.
The commutators are
\begin{align*}
 \bar B_m(\chi_R f)-\chi_R\bar B_m f
 &=f(\bar B_m-\tau)\chi_R-2\nabla_x\chi_R^\top\widehat G\nabla_x f,\\
 \Sigma_m^{1/2}\nabla_x(\chi_R f)-\chi_R\Sigma_m^{1/2}\nabla_x f
 &=f\Sigma_m^{1/2}\nabla_x\chi_R .
\end{align*}
By \eqref{advm:cutlift} the mixed term has $L^2(\mu_m)$
norm at most $2C_mR^{-1}\||\nabla_x f|_G\|_2$. The terms with
factor $f$ are bounded by $C_m|f|$ and vanish eventually at every
interior point. Dominated convergence applies. For finite $H_m(f)$
both principal terms converge in $L^2$. Choose the mollification error to tend
to zero along this sequence.
\end{proof}

\passage{sub:8-5-3}

We now lift the graph of the chamber operator to $L^2(\nu)$.
As above $J_m f=f(\mathbf q_m)$ and $H_m(f)$ is the integral of
the conditional variance of the drift applied to $f$.

\begin{theorem}\label{advm:lift}
For each fixed grid,
\begin{align}
 J_m f\in\Dom B
 &\quad\Longleftrightarrow\quad f\in\Dom\bar B_m,\quad H_m(f)<\infty ,
                                                  \label{advm:liftiff}\\
 \Dom B\cap\operatorname{Ran}J_m
 &= W^{2,2}\cap\operatorname{Ran}J_m
 =\overline{J_m C_c^\infty(\Omega_m)}^{\,\Dom B} .
                                                  \label{advm:liftgraph}
\end{align}
For $J_m f\in\Dom B$,
\begin{align}
 BJ_m f&=J_m\bar B_m f-
   (\beta_m-c_m(\mathbf q_m))^\top(\nabla_x f)(\mathbf q_m),
                                                 \label{advm:output}\\
 \|BJ_m f\|_2^2&=\|\bar B_m f\|_{L^2(\mu_m)}^2+H_m(f).
                                                  \label{advm:split}
\end{align}
\end{theorem}
\begin{proof}
If $f\in\Dom\bar B_m$ and $H_m(f)<\infty$, use
Lemma~\ref{advm:chamber} to choose $f_i\in C_c^\infty(\Omega_m)$
with $\|\bar B_m(f_i-f)\|_2+H_m(f_i-f)^{1/2}\to0$.
The formula in the proof of Theorem~\ref{advm:test} gives
\[
 \|BJ_m(f_i-f_j)\|_2^2
 =\|\bar B_m(f_i-f_j)\|_2^2+H_m(f_i-f_j).
\]
Closedness, Proposition~\ref{advm:grid} and \eqref{advm:joint}
give $J_m f\in W^{2,2}$ and both output formulas.

Conversely suppose $J_m f\in\Dom B$. Testing against $J_m g$
for $g\in C_c^\infty(\Omega_m)$ yields
$\langle f,\bar B_m g\rangle=\langle J_m^*BJ_m f,g\rangle$.
The chamber core and self-adjointness give
$f\in\Dom\bar B_m$ with $\bar B_m f=J_m^* BJ_m f$.
For each $R$, $\chi_R f\in\Dom\bar B_m$ by local approximation,
$H_m(\chi_R f)<\infty$, and \eqref{advm:output} holds for
$\chi_R f$ by the first part of the proof.

We verify that $BJ_m(\chi_R f)=BJ_m f$ on the open set of
observations where $\chi_R$ is locally one. For $V\in\Dom B$
vanishing on this cylinder, take
a smooth mark cutoff $\eta$ supported there. The gradient of $V$
vanishes there by the first-order chain rule on level sets. For example, for a smooth
compactly supported $\zeta$ with $\zeta'(0)=1$, the functions
$\epsilon\zeta(V/\epsilon)$ tend to zero in $L^2$ and their
gradients tend to $\mathbf1_{\{V=0\}}\widehat DV$ in $L^2$.
Closedness gives the assertion.
For $G\in\cC$ the product rule now gives
\[
 \langle BV,\eta(\mathbf q_m)G\rangle
 =\tau\langle V,\eta(\mathbf q_m)G\rangle+
   \E_\nu\langle\widehat DV,\widehat D(\eta(\mathbf q_m)G)\rangle_{\HH}
 =0 .
\]
Density and a countable exhaustion prove locality. Apply it to
$V=J_m(\chi_R f-f)$ and let $R$ tend to infinity through the
integers to obtain
\eqref{advm:output} almost surely throughout the chamber.
Its centered term is in $L^2$, so conditioning yields
$H_m(f)<\infty$ and \eqref{advm:split}. This proves
\eqref{advm:liftiff} and \eqref{advm:liftgraph}.
\end{proof}

\passage{sub:8-5-4}

Theorem~\ref{advm:lift} concerns a single grid. To compare grids,
solve the conditional equation $\bar B_m f=u$ and measure the
remaining variance $H_m(f)$. Define an operator from $L^2(\mu_m)$ to
$L^2(\mu_m;\R^{d_m})$ by
\[
 N_m u=\Sigma_m^{1/2}\nabla_x\bar B_m^{-1}u,\qquad
 \Dom N_m=\{u:H_m(\bar B_m^{-1}u)<\infty\}.
\]
The chamber core shows that its domain is dense. If $u_i\to u$
then $\bar B_m^{-1}u_i\to\bar B_m^{-1}u$ in the form norm and
hence in $H^1$ on compact subsets. Local boundedness of $\Sigma_m$
identifies any strong limit of $N_m u_i$, proving closedness.
Put $S_m=N_m^*N_m$ and use $\mathbf1_I(S_m)$ for its spectral
projection on a Borel set $I$.

All the limits of operators in the next theorem are strong limits
in $L^2(\nu)$.

\begin{theorem}\label{advm:escape}
For each $a>0$,
\begin{align}
 J_m(I+S_m)^{-1}J_m^*&\longrightarrow I-P_*,
                                              \label{advm:reslimit}\\
 J_m\mathbf1_{(a,\infty)}(S_m)J_m^*&\longrightarrow P_* .
                                              \label{advm:highlimit}
\end{align}
In particular, at any one threshold $a>0$,
\[
 W^{2,2}=\Dom\widehat A
 \quad\Longleftrightarrow\quad
 \lim_{m\to\infty}\|\mathbf1_{(a,\infty)}(S_m)J_m^*g\|_2=0
\]
for every bounded finite observation $g$.
\end{theorem}
\begin{proof}
Let $P_m$ be the orthogonal projection onto
$B(\Dom B\cap\operatorname{Ran}J_m)$. This space is closed
since it is the inverse image of $\operatorname{Ran}J_m$
under the bounded operator $B^{-1}$. The spaces increase and
\[
 P_m\longrightarrow I-P_*\quad\text{strongly}.
\]
Indeed \eqref{advm:liftgraph} and Proposition~\ref{advm:grid}
give the two inclusions in
$\overline{\bigcup_m\operatorname{Ran}P_m}=\overline{B\cC}$.
For $u\in L^2(\mu_m)$ use \eqref{advm:output} to obtain
\begin{align*}
 \|(I-P_m)J_m u\|_2^2
 &=\inf_{v\in\Dom N_m}\{\|u-v\|_2^2+\|N_mv\|_2^2\}\\
 &=\|u\|_2^2-\langle u,(I+S_m)^{-1}u\rangle .
\end{align*}
The minimizer is $(I+S_m)^{-1}u$ by the closed form equation.
Polarization gives $J_m^*P_mJ_m=(I+S_m)^{-1}$.
Since $\Pi_m\to I$ strongly, $\Pi_mP_m\Pi_m\to I-P_*$
strongly as well.

For $x\in L^2(\nu)$ the scalar spectral inequalities give
\begin{align*}
 \|\mathbf1_{(a,\infty)}(S_m)J_m^*x\|_2^2
 &\le (1+a^{-1})\langle x,\Pi_m(I-P_m)\Pi_m x\rangle,\\
 \|\mathbf1_{[0,a]}(S_m)J_m^*x\|_2^2
 &\le (1+a)\langle x,\Pi_mP_m\Pi_m x\rangle .
\end{align*}
Use the first on $(I-P_*)x$ and the second on $P_*x$.
The two complementary projections sum after lifting to $\Pi_m$.
This proves \eqref{advm:highlimit}. Totality of the finite
observations gives the equivalence.
\end{proof}

By \eqref{advm:liftgraph}, the closure of $BJ_m\mathcal P_m$
is $\operatorname{Ran}P_m$. Compactly supported tests already
give a dense subspace and every test in $\mathcal P_m$ lifts into
$\Dom B$. For bounded $g$ measurable on an earlier grid and
$u_m=\bar B_m^{-1}J_m^*g$ the same calculation gives
\[
 \|P_*g\|_2^2\le e_m(g)
 =\langle J_m^*g,S_m(I+S_m)^{-1}J_m^*g\rangle .
\]
If $H_m(u_m)<\infty$, then $BJ_m u_m$ is orthogonal to $P_*g$
and its conditional mean is $g$. Thus
\[
 \|P_*g\|_2^2\le H_m(u_m)^{1/2}\|(I-\Pi_m)P_*g\|_2 .
\]
A nonzero component in the orthogonal complement forces
$H_m(u_m)\to\infty$, with infinite values allowed.
The spectral test remains meaningful even in that case.
Thus \eqref{advm:liftgraph} gives equality of the two domains on
each fixed grid, while \eqref{advm:highlimit} characterizes the
possible obstruction to approximation in the full graph norm.

So far the observation $x$ has varied over a set of full
$\mu_m$-measure when we condition on $\mathbf q_m=x$. We next ask
how to restrict a functional to one prescribed level.
\section{Generalized functionals and traces}\label{ch:09}

Let $F$ be a random vector having a density. Suppose that for
each smooth test $G$ the measure $F_*(G\nu)$ has a continuous
density $p_{F,G}$ near a given point $y$. We write $\delta_y(F)$
for the linear functional
\[
                 G\longmapsto p_{F,G}(y).
\]
If $p_{F,1}(y)>0$, the quotient $p_{F,G}(y)/p_{F,1}(y)$ gives
a value of the conditional mean at $y$. How many derivatives
of $G$ are needed to bound this quotient? For inverse marks
we shall also ask when one can restrict $G$ itself to the fibre
before taking the mean.

\subsection{Pullbacks of distributions}\label{sec:9-1}
The identity $\langle\delta_y(F),G\rangle=p_{F,G}(y)$ fixes the
normalization. We must use the same reference measure to take a
density and to regularize the point mass.

\passage{sub:9-1-1}

\label{sec:dist}\label{bk:16}

Let $\mathcal S$ be the class of smooth directional tests of
Definition~\ref{hi:test-def}. We consider two choices of $F$,
its target $M$ and an open subset $V$ of $M$.
\begin{itemize}
\item $F\in\mathcal S^m$ is real and satisfies \eqref{hi:nd},
and $M=V=\R^m$ with Lebesgue measure.
\item $F=Q_z$ for $m$ distinct labels, $M=\T^m$ with measure
$\lambda^{\otimes m}$, and $V=\Omega_z$.
\end{itemize}
Use the indicated measure in convolutions and distribution
pairings on $M$. For $G\in\mathcal S$ consider the finite measure
$F_*(G\nu)$, possibly signed or complex. We shall denote its
density on $V$ by $p_{F,G}$, and write $p_F=p_{F,1}$.

\begin{lemma}\label{dist:weight}
For either choice of $F$, the density $p_{F,G}$ exists on $V$.
It belongs to $C^\infty(V)$ and for
$r=0,1,\ldots$, $\chi\in C_c^\infty(V)$ and $B\ge0$,
\[
 \|\chi p_{F,G}\|_{C^r_b(M)}
 \le C_{F,\chi,r,B}\,s_{r+m+1,2,B}(G).
\]
\end{lemma}
\begin{proof}
In the Euclidean case apply Theorem~\ref{hi:main} and the product
rule. For marks, a fixed family of directions suffices on compact
subsets of the chamber. Let $I$ index the sine and cosine fields at
frequencies $2,\ldots,m+1$. For $x\in V$ set
\[
 A_{ij}(x)=-e_j(x_i)\quad(j\in I),\qquad
 R(x)=A(x)^\top(A(x)A(x)^\top)^{-1}.
\]
The inverse exists by the Vandermonde argument of
Lemma~\ref{ac:angles}. Multiply $R$ by a smooth cutoff supported
in $V$ and equal to one near $\operatorname{supp}\chi$, and denote
the resulting global matrix by $\widetilde R$. On this neighborhood,
for $\phi\in C^\infty(\T^m)$,
\[
 \partial_i\phi(F)=\sum_{j\in I}\widetilde R_{ji}(F)D_{e_j}\phi(F).
\]
Starting with $G_0=\chi(F)G$, transfer a derivative by replacing
the weight $H$ by
\[
 L_i H=\sum_{j\in I}(\rho_{e_j}-D_{e_j})
                       \big(\widetilde R_{ji}(F)H\big).
\]
Indeed $\E_\nu[H\partial_i\phi(F)]=\E_\nu[(L_iH)\phi(F)]$
for these weights by the scalar adjoint formula. At each step
the product rule leaves a derivative of $\chi$ of some order,
possibly zero, so all weights vanish off
$\{F\in\operatorname{supp}\chi\}$. For fixed $k$, all terms after
$k$ transfers are words of length at most $k$ in the directions
$I$ applied to $G$, times products of smooth functions of $F$,
scores and their derivatives. The coefficients of these words are bounded by \eqref{hi:poly}
and smoothness on the support of the cutoff. Hence
\[
 \|L_i^kG_0\|_1\le C_{k,B,F,\chi}\,s_{k,2,B}(G).
\]
At any nonzero frequency $n\in\Z^m$ choose $|n_i|\ge |n|/\sqrt m$.
Test with $e^{-\ii n\cdot x}$ and divide by $|n_i|^k$.
At zero use $|\E_\nu G_0|\le\|G_0\|_1$. Thus
\[
 |\E_\nu[G_0 e^{-\ii n\cdot F}]|
 \le C(1+|n|)^{-k}s_{k,2,B}(G).
\]
For $k=r+m+1$ the series and its derivatives through order $r$
converge absolutely. Taking cutoffs equal to one on successive
compact subsets gives compatible local densities by continuity.
\end{proof}

\passage{sub:9-1-2}

We use the bilinear
pairing $\langle U,G\rangle$, equal to $\E_\nu[UG]$ for ordinary
random variables, and measure a functional by
\[
 \|U\|_{-k,B}=
 \sup\{|\langle U,G\rangle|:G\in\mathcal S,\ s_{k,2,B}(G)\le1\},
 \qquad B\ge0 .
\]
This supremum tests $U$ only on the subspace where $s_{k,2,B}$
is finite. For fixed $k$ these subspaces exhaust $\mathcal S$
as $B$ increases.

Fix a compact set $K_0\subset V$ and $s\ge0$. We use $H^s(M)$ with
Fourier weight $(1+|\xi|^2)^{s/2}$ and its dual $H^{-s}(M)$.
Choose $\chi\in C_c^\infty(V)$ equal to one on a neighborhood of $K_0$.

\begin{definition}\label{dist:pullback}
Let $u\in H^{-s}(M)$ be supported in $K_0$. Its \emph{pullback} by
$F$ is the functional on $\mathcal S$ given by
\begin{equation}\label{dist:def}
 \langle u(F),G\rangle=\langle u,\chi p_{F,G}\rangle .
\end{equation}
\end{definition}

Two choices of $\chi$ differ by a function vanishing near
$\operatorname{supp}u$, so their pairings agree. For a smooth $u$
we obtain $\langle u(F),G\rangle=\E_\nu[u(F)G]$.

Take an even nonnegative $\eta\in C_c^\infty(\R^m)$ of integral one
supported in the unit ball. Write $\eta_\varepsilon$ for
$\varepsilon^{-m}\eta(\cdot/\varepsilon)$, periodized and multiplied
by $(2\pi)^m$ in the torus case. Let $u_\varepsilon=u*\eta_\varepsilon$.
For a horizontal basis field $e_j$ and $V_0\in\mathcal S$
define weak differentiation and multiplication by duality,
\[
 \langle D_{e_j}U,G\rangle=\langle U,(\rho_{e_j}-D_{e_j})G\rangle,
 \qquad\langle V_0 U,G\rangle=\langle U,V_0G\rangle.
\]
Both tests on the right belong to $\mathcal S$ by \eqref{hi:poly}
and the product rule.

Fix $0<\theta\le2$ and $B\ge0$. For a multi-index $\alpha$ put
$k=m+1+\lceil s+\theta\rceil$ and $l=m+3+|\alpha|$.
For $F=Q_z$, $D_{e_j}F_i$ denotes the derivative in angular
coordinates, namely $-e_j(F_i)$.
The constants below may depend on $F,K_0$, the mollifier, the
orders and the weights. They are uniform in $u,y,\varepsilon$.

\Needspace{7\baselineskip}
\begin{theorem}\label{dist:main}
For sufficiently small $\varepsilon>0$,
\begin{align}
 \|u(F)\|_{-k,B}
 +\varepsilon^{-\theta}\|u_\varepsilon(F)-u(F)\|_{-k,B}
 &\le C\|u\|_{H^{-s}(M)},\label{dist:rate}\\
 D_{e_j}u(F)&=\sum_{i=1}^m(D_{e_j}F_i)(\partial_i u)(F).
 \label{dist:chain}
\end{align}
For $y\in K_0$,
\begin{align}
 \langle(\partial^\alpha\delta_y)(F),G\rangle
 &=(-1)^{|\alpha|}\partial^\alpha p_{F,G}(y),\label{dist:point}\\
 \|(\partial^\alpha\eta_\varepsilon)(F-y)
              -(\partial^\alpha\delta_y)(F)\|_{-l,B}
 &\le C\varepsilon^2 .\label{dist:point-rate}
\end{align}
\end{theorem}
\begin{proof}
For small $\varepsilon$ the same cutoff equals one near
$\operatorname{supp}u_\varepsilon$. Put $f=\chi p_{F,G}$. With
$\widehat\eta$ the Euclidean Fourier transform, evenness gives
\[
 |1-\widehat\eta(\varepsilon\xi)|
 \le C\min\{1,\varepsilon^2|\xi|^2\}
 \le C\varepsilon^\theta|\xi|^\theta .
\]
The periodic multiplier at $n$ is $\widehat\eta(\varepsilon n)$.
Consequently
\begin{align*}
 |\langle u_\varepsilon(F)-u(F),G\rangle|
 &=|\langle u,\eta_\varepsilon*f-f\rangle|\\
 &\le C\varepsilon^\theta\|u\|_{H^{-s}}\|f\|_{H^{s+\theta}}\\
 &\le C'\varepsilon^\theta\|u\|_{H^{-s}}s_{k,2,B}(G).
\end{align*}
The last step uses compact support and Lemma~\ref{dist:weight}
with $r=\lceil s+\theta\rceil$. Pairing directly with $f$ gives
the first bound in \eqref{dist:rate}.

By the chain rule for $u_\varepsilon$,
\[
 \langle u_\varepsilon(F),(\rho_{e_j}-D_{e_j})G\rangle
 =\sum_i\langle(\partial_i u_\varepsilon)(F),(D_{e_j}F_i)G\rangle .
\]
Apply \eqref{dist:rate} on the left to $u$ and on the right to
$\partial_i u\in H^{-s-1}$. All tests belong to $\mathcal S$, so
$B$ can be chosen large enough at each required order. This proves
\eqref{dist:chain}.

Finally $\partial^\alpha\delta_y\in H^{-s}$ for
$s>m/2+|\alpha|$ by the Fourier criterion, and
\eqref{dist:point} follows by transposition. The regularized pairing
is $(-1)^{|\alpha|}(\eta_\varepsilon*\partial^\alpha f)(y)$.
Taylor's formula and the vanishing first moments bound the error
by $C\varepsilon^2\|f\|_{C^{|\alpha|+2}_b}$. Lemma~\ref{dist:weight}
yields \eqref{dist:point-rate}.
\end{proof}

The derivative in \eqref{dist:point} acts on the argument of the
point mass. A derivative in the level variable has the opposite sign,
\[
 \partial_{y_i}\langle\delta_y(F),G\rangle
       =-\langle(\partial_i\delta_y)(F),G\rangle .
\]
On $\{p_F>0\}$ put
\[
 (R_F G)(y)
   =\frac{\langle\delta_y(F),G\rangle}{p_F(y)} .
\]
This is a smooth version of $\E_\nu[G\mid F=y]$. For every such $y$
and $a\in C_c^\infty(V)$,
\begin{align*}
 (R_F 1)(y)&=1,\qquad
 (R_F[(a\circ F)G])(y)=a(y)(R_F G)(y),\\
 |(R_F G)(y)|^2
 &\le (R_F |G|^2)(y),\qquad
 |(R_F G)(y)|\le C p_F(y)^{-1}s_{m+1,2,B}(G)
 \quad(y\in K_0).
\end{align*}
Indeed multiplication by $a$ commutes with taking the weighted
density. A nonnegative test has a nonnegative continuous density,
so positivity holds at each level and gives Cauchy--Schwarz.
The last bound follows from Lemma~\ref{dist:weight}. By
Theorem~\ref{an:main} all levels in $\Omega_z$ are available for $Q_z$.

\subsection{Finite regularity and stability of densities}\label{sec:9-2}
We next ask how much regularity survives when only finitely many
derivatives and moments are available. At a Fourier cutoff $N$,
a lower bound on the covariance determinant permits integration
by parts with a cost growing as a power of $N$. The probability
of a small determinant controls the complementary term. Comparing
the two estimates on each frequency annulus gives a bound on the
regularity of the density.

\passage{sub:9-2-1}
\label{denx:quant}

Fix the observation dimension $m\ge1$.
Use the directional graphs $s_{k,p,B}$ and the matrices
$A_N,\Gamma_{F,N}$ of Section~\ref{sec:7-3}, with
$B_N=\det\Gamma_{F,N}$. Fix an integer $k\ge1$ and numbers
$a,d>0$, $B\ge0$. We use the exponents
\begin{align*}
 p&=8m(k+2)^2,&
 c&=a+1+(k+1)(B+k+3),\\
 c_1&=(2+3m)c,&
 \lambda_*&=k(1+3c_1),\qquad \tau=d/2,\qquad
 \sigma=k\min\{1,\tau/\lambda_*\}.
\end{align*}
Let $F$ take values in $\R^m$ and let $G$ be a scalar weight.
Assume
\begin{align}
 s_{k+1,p,B}(F)+s_{k,p,B}(G)&\le M,\label{denx:graph}\\
 \nu\{B_N\le 2N^{-a}\}&\le M N^{-d}
       \qquad(N=2,4,8,\ldots).
 \label{denx:prob}
\end{align}
For a vector the graph bound uses the sum of the component norms.
A local version of \eqref{denx:prob} suffices with the event
intersected with $\{F\in K\}$ if every $D_wG$, $|w|\le k$,
vanishes off $\{F\in K\}$ for a fixed measurable $K\subset\R^m$.
For example one may take $G=\chi(F)$ for
$\chi\in C_c^\infty(\R^m)$ and $K=\operatorname{supp}\chi$,
checking \eqref{denx:graph} at the required moment order.

Choose a smooth Fourier cutoff $\psi$ equal to one on the unit
ball and supported in the ball of radius two. Denote by $\Delta_0$
the multiplier $\psi$ and by $\Delta_j$ the multiplier
$\psi(2^{-j}\xi)-\psi(2^{-j+1}\xi)$ for $j\ge1$. The inhomogeneous
Besov norm of order $s$ used here is
$\sup_{j\ge0}2^{js}\|\Delta_j u\|_1$.
Use the full variation norm of a signed measure, so that for a
density it equals the $L^1$ norm.

The exponents used below come from counting factors in the
integration by parts formula. When one has better bounds on the
right inverses, the same proof gives improved exponents.

\passage{sub:9-2-2}

Use the functions $\chi_N,\tau_N$, the lift $U_N$ and the
operators $L_{i,N}$ of \eqref{hi:lift}--\eqref{hi:series}.
Here $\tau_N=\chi_N-\chi_{N/2}$, with $\chi_1=0$.
Write $\mu_N=F_*(\tau_NG\nu)$.
For a multi-index $\alpha$ of length $l\le k$ write
$i_1,\ldots,i_l$ for its successive coordinate indices.

\begin{lemma}\label{denx:cost}
In the sense of distributions,
\begin{align*}
 \partial^\alpha\mu_N
 &=(-1)^l F_*\big(L_{i_l,N}\cdots L_{i_1,N}(\tau_N G)\nu\big),\\
 \|\mu_N\|_{\rm TV}&\le C N^{-\tau},&
 \|\partial^\alpha\mu_N\|_{\rm TV}
      &\le C N^{l(1+3c_1)-\tau}.
\end{align*}
Each of these measures is absolutely continuous.
\end{lemma}
\begin{proof}
On the support of any differentiated cutoff difference,
$N^aB_N\ge1$ and, for $N>2$, $(N/2)^a B_{N/2}\le2$.
The first condition gives $A_N U_N=I$. Together with the
localization of $G$ the second restricts every term below to a
set $E_N$ with $\nu(E_N)\le C N^{-d}$. For $N=2$ we take
$E_2$ to be the whole space.

\emph{Bounds on products.}
All word indices in this calculation lie in $J_N$. Each differentiated
entry of $A_N$ through order $k$ costs at most $C N^c$ in
$L^p$ by \eqref{denx:graph}. A score through that order costs
$C N^c$ in $L^\infty$ by \eqref{hi:poly}. In the following count
a bound on a sum of products includes the number of summands.
\begin{itemize}
\item Through order $k$, an entry of $\Gamma_{F,N}$ costs at most
$CN^{1+2c}$ with two graph factors, since $|J_N|\le2N$.
A derivative of $N^aB_N$ thus costs at most $CN^{c_1}$ with $2m$
factors, since $a+m(1+2c)\le c_1$. The numerator $N^aA_N^\top\operatorname{adj}(\Gamma_{F,N})$
has the same bound.
\item A derivative of order $j\le k$ of $U_N$ costs at most
$C N^{(j+1)c_1}$ with at most $2m(j+1)$ factors. This follows by
the chain rule on the smooth scalar inverse cutoff of
\eqref{hi:lift}, all of whose derivatives are bounded.
For $\tau_N$ the corresponding bounds are $C N^{jc_1}$ and $2mj$.
\end{itemize}
After $l$ transfers each product has $l$ lift entries, at most $l$
scores, a cutoff difference and one derivative of $G$.
There are at most $l$ differentiations distributed among these
factors. Counting one $N$ per internal summation, $N^{c_1}$ for
each lift and score, and $N^{c_1}$ per differentiation, gives
$C N^{l(1+3c_1)}$. This count includes the word on $G$, since
an internal derivative there costs at most $(1+N)^B$ and $B\le c_1$. The number of graph factors is at most $4ml+1$.
Their product belongs to $L^2$ with the stated cost by H\"older,
since $2(4ml+1)\le p$. Cauchy--Schwarz on $E_N$ gives the
factor $N^{-\tau}$.

\emph{The transfer identity.}
Let $\phi\in C_c^\infty(\R^m)$ and let $V$ be the weight after
fewer than $k$ transfers, starting from $\tau_NG$. We must justify
\[
 \E_\nu[V\partial_i\phi(F)]
 =\sum_{j\in J_N}\E_\nu[V(U_N)_{ji}D_j\phi(F)]
 =\E_\nu[(L_{i,N}V)\phi(F)] .
\]
The first equality follows from $A_NU_N=I$ on the support of $V$.
For the second write $S_t$ for the directional composition group.
For a product of $d_0$ factors in the $L^p$ directional graph,
the telescoping identity for $S_t-I$ gives convergence of the
difference quotient in $L^{p/d_0}$ by H\"older. For a smooth
scalar cutoff $f$ with bounded derivatives the identity
\[
 \frac{S_tf(Y)-f(Y)}t
 =\frac{S_tY-Y}t\int_0^1 f'(Y+v(S_tY-Y))\,\dd v
\]
gives convergence in the graph exponent of $Y$ by boundedness
and convergence in probability of the integral. The vector
version applies to $\phi$. Iteration uses the same factor counts
as above, with one extra graph factor for the derivative of
$\phi(F)$. Since $p\ge2(4mk+2)$ the quotients converge at least
in $L^2$, which suffices for differentiation of the likelihood
in \eqref{fd:qm}. Iterating proves the distributional identity.

\emph{Absolute continuity at the last order.}
Every transferred weight vanishes off $\{N^aB_N\ge1\}$. We show
that the image of the law restricted to this event has a density.
Take a smooth function $\zeta$ with values in $[0,1]$, zero
below $3/4$ and one above $1$, and put
$\omega=F_*(\zeta(N^aB_N)\nu)$. For fixed $N$, one transfer with
an inverse cutoff agreeing with the true inverse above $3/4$ gives
$\|\partial_i\omega\|_{\rm TV}<\infty$. Here $G=1$, and we need
only the graph bound on $F$. For $u_\epsilon=\omega*\eta_\epsilon$
we have $\|\partial_i u_\epsilon\|_1\le\|\partial_i\omega\|_{\rm TV}$
and therefore
\begin{align*}
 \|u_\epsilon-u_\epsilon*\eta_{\epsilon'}\|_1
 &\le\int\|u_\epsilon-u_\epsilon(\cdot-y)\|_1
                                    \eta_{\epsilon'}(y)\,\dd y\\
 &\le C\epsilon'\sum_i\|\partial_i\omega\|_{\rm TV}.
\end{align*}
The double convolution is symmetric in $\epsilon,\epsilon'$, so
$(u_\epsilon)$ is Cauchy in $L^1$ with distributional limit
$\omega$. Hence
\[
 |\partial^\alpha\mu_N|
 \ll F_*({\bf1}_{\{N^aB_N\ge1\}}\nu)\le\omega\ll\mathcal L^m
 \qquad(0\le|\alpha|\le k).
\]
\end{proof}

We can now sum the contributions from the different scales.
The constant below depends only on $m,k,a,d,B,M,\kappa$ and the
Fourier cutoff.

\begin{theorem}\label{denx:finite}
Under \eqref{denx:graph}--\eqref{denx:prob},
$F_*(G\nu)=u\,\dd x$, where
\begin{align}
 \|\Delta_j u\|_1
 &\le C\,2^{-j\sigma}(1+j{\bf1}_{\{\tau=\lambda_*\}}),
      \qquad j\ge0,\label{denx:besov}\\
 \|u\|_{W^{k,1}}&\le C\qquad(\tau>\lambda_*).
 \label{denx:full}
\end{align}
For each integer $l\ge0$,
\[
 l<\sigma\ \Longrightarrow\ u\in W^{l,1},\qquad
 l+m<\sigma\ \Longrightarrow\ u\in C_b^l .
\]
\end{theorem}
\begin{proof}
Telescoping through the dyadic scale $2^l$ gives
\[
 \left\|F_*(G\nu)-\sum_{i=1}^l\mu_{2^i}\right\|_{\rm TV}
 \le \E_\nu[|G|(1-\chi_{2^l})]\le C2^{-l\tau}
\]
by Cauchy--Schwarz and \eqref{denx:prob}. Lemma~\ref{denx:cost}
thus gives an absolutely convergent
$L^1$ sum of densities, with convergence in $W^{k,1}$ when
$\tau>\lambda_*$. For $j\ge1$ the multiplier for $\Delta_j$
is a sum of $(2^{-j}\ii\xi_i)^k$ times smooth multipliers
supported on the same annulus. Indeed, at unit scale partition the
annulus into regions where $|\xi_i|\ge c_m$, divide by
$(\ii\xi_i)^k$ there and rescale. The resulting convolution kernels
have uniformly bounded $L^1$ norms. Thus
\[
 \|\Delta_j\mu_N\|_1
 \le C\min\{N^{-\tau},2^{-jk}N^{\lambda_*-\tau}\}.
\]
For $N_j=2^{jk/\lambda_*}$ this gives
\[
 \|\Delta_j u\|_1\le
 C2^{-jk}\sum_{N\le N_j}N^{\lambda_*-\tau}
       +C\sum_{N>N_j}N^{-\tau}
\]
with both sums over dyadic integers.
The geometric sums give \eqref{denx:besov}. At $\tau=\lambda_*$
the first sum counts $O(1+j)$ scales. The same argument applies to
any improved pair of positive exponents $\tau,\lambda_*$ in the
bound for $\Delta_j\mu_N$.
A smooth multiplier equal to one on the frequency support gives
\[
 \|\partial^\alpha\Delta_j u\|_1\le C_\alpha 2^{j|\alpha|}\|\Delta_j u\|_1,
 \qquad
 \|\partial^\alpha\Delta_j u\|_\infty
 \le C_\alpha 2^{j(|\alpha|+m)}\|\Delta_j u\|_1 .
\]
Summation proves the two embeddings.
\end{proof}

\passage{sub:9-2-3}

A fixed family of directions allows us to localize by the norm of
the right inverse. Choose finitely many real horizontal Fourier
fields. Let $A_0$ be the rectangular matrix of first
derivatives in those directions, $L_0=\lambda_{\min}(A_0A_0^\top)$.
Assume the derivatives of $F$ through order $k+1$ in this frame
and of $G$ through order $k$ are bounded, including $G$ itself.
Use the same directional generator graphs, at every finite moment
order. The only small probability to estimate is then the lower
tail of $L_0$.

\begin{proposition}\label{denx:eigen}
If $\nu\{L_0\le t\}\le C t^q$ for $0<t<1$ with $q>0$, then
$F_*(G\nu)=u\,\dd x$ and
\[
 \|\Delta_j u\|_1
 \le C' 2^{-j\min(k,q)}(1+j{\bf1}_{\{q=k\}}).
\]
For $q>k$ one has $u\in W^{k,1}$.
\end{proposition}
\begin{proof}
On full row rank matrices $A$ put $U=A^\top(AA^\top)^{-1}$
and $P=UA$. With $H$ a matrix increment one computes
\begin{align*}
 \mathrm dU[H]&=-UHU+(I-P)H^\top U^\top U,\\
 \mathrm dP[H]&=UH(I-P)+(I-P)H^\top U^\top .
\end{align*}
Each differentiation inserts one additional factor $U$ or $U^\top$
in every term. Since $P$ is an orthogonal projection, induction
gives, in operator norms,
\[
 \|\mathrm d^j U\|\le C_j\|U\|^{1+j},\qquad
 \|\mathrm d^j P\|\le C_j\|U\|^j .
\]
Take $A=A_0$. Choose a smooth nonincreasing cutoff $\eta$ on
$[0,\infty)$ equal to one up to one and zero from two onwards.
For dyadic $N\ge1$ set
\[
 \chi_N=\eta(\|U\|_{\rm HS}^2/N^2),\qquad
 \tau_N=\chi_N-\chi_{N/2},\qquad\chi_{1/2}=0,
\]
extending by zero at deficient rank. These cutoffs are smooth
in the matrix entries, as is the inverse multiplied by a cutoff
equal to one on $\|U\|_{\rm HS}\le2N$ and zero beyond $3N$.
On the support of each piece and its derivatives we have
$\|U\|_{\rm HS}\le2N$, and for $N>1$ also
$\|U\|_{\rm HS}\ge N/2$. Since
$L_0^{-1}\le\|U\|_{\rm HS}^2\le mL_0^{-1}$, this event has
probability at most $C'N^{-2q}$, also for $N=1$ with a larger
constant. Each directional word of length $j\le k$ costs
$C_j N^{j+1}$ on the inverse and $C_j N^j$ on the cutoff by
the matrix derivative bounds and the chain rule.

Transfer $l$ derivatives starting at $\tau_NG$ as in
Lemma~\ref{denx:cost}. A product has $l$ inverse factors,
at most $l$ additional differentiations and only bounded scores
and their derivatives. Thus each derivative measure of order
$l\le k$ has variation bounded by $C_lN^{2l-2q}$. Absolute
continuity follows by applying the first derivative argument of
the lemma to a slightly larger cutoff. The same dyadic summation
as in Theorem~\ref{denx:finite} applies with $\lambda_*=2k$ and
$\tau=2q$.
\end{proof}

\begin{example}\label{denx:arcsine}
Take $F=\cos q_z$ and the two real fields of frequency
two. Then $L_0=2\sin^2(q_z)/d_2$ and one can take $q=1/2$.
The density for $G=1$ is
$\mathbf1_{\{|x|<1\}}/(\pi\sqrt{1-x^2})$ by \eqref{fd:marks}.
Its integral over $(1-h,1)$ is comparable to $\sqrt h$ for small
$h>0$. Thus the variation of the translation by $h$ is at least
$c\sqrt h$. Conversely the dyadic bound gives an upper bound
$C\sum_{j\ge0}2^{-j/2}\min(1,2^j h)\le C'\sqrt h$ by the
first derivative multiplier estimate. This example attains the
index of Proposition~\ref{denx:eigen}.
\end{example}

\passage{sub:9-2-4}

The frequency estimates also convert a coupling bound into a
bound for differences of densities. Let $u,v$ be integrable
densities of equal total mass, possibly
signed, with finite first absolute moments. Put
\[
 W=\sup_{\operatorname{Lip}\phi\le1}
       \left|\int\phi(x)(u(x)-v(x))\,\dd x\right|,\qquad
 M_s=\sup_{j\ge0}2^{js}\big(\|\Delta_j u\|_1+\|\Delta_j v\|_1\big).
\]
For the laws of a coupling $(F,\widetilde F)$ we have
$W\le\E_\nu|F-\widetilde F|$. For the two image measures with
a common weight $G$, $W\le\E_\nu[|G||F-\widetilde F|]$.

\begin{proposition}\label{denx:stablelaw}
For $0\le l<s$, $l$ integral and $M_s<\infty$,
\[
 \|u-v\|_{W^{l,1}}
 \le C_{s,l} M_s^{(l+1)/(s+1)} W^{(s-l)/(s+1)} .
\]
If $l+m<s$, the $C_b^l$ bound has the same right side with
$l$ replaced by $l+m$.
\end{proposition}
\begin{proof}
Test $\Delta_j(u-v)$ against a function bounded by one.
The transpose convolution has Lipschitz constant $C2^j$ by
the kernel gradient bound. Hence
\[
 \|\Delta_j(u-v)\|_1\le C\min(2^j W,2^{-js}M_s).
\]
For $0<W<M_s$ split the sum of these bounds times $2^{jl}$
at $2^j=(M_s/W)^{1/(s+1)}$. For $W\ge M_s$ sum the second
bound alone, and $W=0$ gives equality of the densities.
The supremum estimate follows from the last multiplier estimate
in the proof of Theorem~\ref{denx:finite}.
\end{proof}

Under the hypotheses of Theorem~\ref{denx:finite} one can take
$s=\sigma$, except at $\tau=\lambda_*$ where any $s<k$ works.

One integration by parts gives a stability estimate directly in
terms of the divergences. For $F$ as in Theorem~\ref{ma:main},
let $M(F)=\sum_i\|\delta U_i\|_1$. Then \eqref{ma:score} gives
$\sum_i\|\partial_i p_F\|_1\le M(F)$. Convolution with
$\eta_\epsilon$ of Section~\ref{sec:9-1} gives, for two such vectors,
\[
 \|p_F-p_{\widetilde F}\|_1
 \le C_m\left[\epsilon \big(M(F)+M(\widetilde F)\big)
     +\epsilon^{-1}\E_\nu|F-\widetilde F|\right].
\]
Indeed the translation bound controls the two regularization
errors, while the kernel gradient controls the regularized
difference. Minimizing in $\epsilon$ yields
\[
 \|p_F-p_{\widetilde F}\|_1
 \le C_m\big[(M(F)+M(\widetilde F))\E_\nu|F-\widetilde F|\big]^{1/2}.
\]

\subsection{Negative orders and random perturbations}\label{sec:9-3}
Theorem~\ref{dist:main} estimates pullbacks by using $m+1$ extra
directional derivatives. To determine their exact order we shall
use a Hilbert norm on tests. A conditional $L^2$ estimate will
allow us to transfer one derivative in the observation variables
for each derivative of the test.

\passage{sub:9-3-1}
\label{denx:negative}

Take either of the two observations $(F,M,V)$ from
Section~\ref{sec:9-1}. All densities use the reference measure
there. For $B\ge0$ and a horizontal word $w$ put
$a_B(w)=\prod_{j\in w}(1+n_j)^{-B}$, counting multiplicities.
Fix an integer $k\ge1$ and take $B>k+1$. We use the graph
\begin{equation}\label{denx:hilbert}
 \|G\|_{k,B,2}^2=\sum_{l=0}^k\sum_{|w|=l}
              a_B(w)^2\|D_wG\|_2^2 .
\end{equation}
The empty word contributes $\|G\|_2^2$. Close the graph on the
tests $G\in\mathcal S$ of finite norm, denoting the resulting
Hilbert space by $X_{k,B}$. The cylinders belong to this graph since
iterating $D_jJ_{a,b}=-J_{(ae_j)',b}$ costs at most
$C_k\prod_{j\in w}(1+n_j)^k$ for each word, and the same estimate
holds for smooth functions of finitely many marks. The graph
domain is therefore dense in $L^2(\nu)$. For closability suppose $G_n\to0$ in $L^2$
and the arrays converge. For each fixed word, successively use
closedness of the directional generators on its suffixes to see
that every limiting coordinate is zero.

Let $R_{k,B}$ be the positive self-adjoint operator of the closed
quadratic form \eqref{denx:hilbert}, so that $R_{k,B}\ge I$ and
$\|R_{k,B}^{1/2}G\|_2=\|G\|_{k,B,2}$. In this subsection the weight $B$
is fixed. For $0\le s\le k$ put
\[
 X^s=\Dom R_{k,B}^{s/(2k)},\qquad
 \|G\|_{X^s}=\|R_{k,B}^{s/(2k)}G\|_2,\qquad
 X^{-s}=(X^s)^* ,
\]
using $L^2$ duality. Thus $X^k=X_{k,B}$. Throughout this subsection
the intermediate spaces are defined using the same $k$ and $B$.

Choose compact $K\subset V$ with $p_F>0$ in a neighborhood of $K$.
We use the pullback \eqref{dist:def} on distributions supported
in $K$. For $u$ of arbitrary finite order and compact support the
same formula makes sense since $p_{F,G}$ is smooth. Membership in
$X^{-s}$ means continuity on the finite graph tests in the $X^s$
norm. We take the norm to be infinite if continuity fails.

In the Euclidean case choose $B_0\ge0$ with
$s_{k+m+1,p,B_0}(F)<\infty$ for every $1<p<\infty$ and require
$B>B_0+1/2$ in addition to $B>k+1$.
For $F=Q_z$ it suffices to take $B>k+1$.

We will use the following interpolation observation. If $T$
is bounded between the $L^2$ spaces of two Hilbert scales and
between their order $k$ spaces with respective bounds $C_0,C_k$,
then its order $s$ bound is $C_0^{1-s/k}C_k^{s/k}$.
Indeed write the two order $k$ norms as $\|R_1 f\|_2,\|R_2 g\|_2$,
where $R_i\ge I$. Apply the three-lines inequality to matrix
elements of $R_2^z T R_1^{-z}$ with bounded spectral cutoffs on
both sides. Imaginary powers are unitary, and removal of the
cutoffs follows by the spectral theorem. The same argument works
with output order $0$ at one endpoint and any positive order at
the other.

\passage{sub:9-3-2}

Fix $\chi\in C_c^\infty(V)$ and $W\in\mathcal S$. Write
$T_W G=\chi p_{F,WG}$. We allow families of $F,W$ with uniform
directional bounds at each fixed order and with common constants
in \eqref{hi:local} on a neighborhood of $\operatorname{supp}\chi$.
For a family of angular observations assume that $\sin F_i$
and $\cos F_i$ are in $\mathcal S$ with these uniform bounds. Use
the global components
\[
 D_j F_i=(\cos F_i)D_j(\sin F_i)-(\sin F_i)D_j(\cos F_i).
\]
For these angular families we require a fixed finite set of
directions whose Gram determinant is uniformly bounded below
on the same neighborhood.

\begin{lemma}\label{denx:isometry}
For $B\ge0$ and every integer $k\ge0$,
\[
 \|T_W G\|_{H^k(M)}\le C s_{k,2,B}(G),\qquad G\in\mathcal S,
\]
uniformly over the indicated families.
\end{lemma}
\begin{proof}
Let $C_1,Z\in\mathcal S$, with $C_1$ vanishing outside the
event $\{F\in\operatorname{supp}\chi\}$. We first show
\begin{equation}\label{denx:cond}
 \|p_{F,C_1Z}\|_2
 \le\|p_{F,|C_1|^2}\|_\infty^{1/2}\|Z\|_2 .
\end{equation}
Indeed, test against $\phi$ and bound
$|\E_\nu[C_1 Z\phi(F)]|$ by
$\|Z\|_2(\int|\phi|^2p_{F,|C_1|^2})^{1/2}$.
Here and in the proof a density supported in the cutoff region
is extended by zero. The localized form of \eqref{hi:bound} is
\[
 \|\chi_1 p_{F,Y}\|_\infty
 \le C s_{m+1,2,B'}(Y)
\]
for any fixed $B'\ge0$ and slightly larger cutoff $\chi_1$.
Indeed the proof of \eqref{hi:direct} applies to $\chi_1(F)Y$,
putting only the derivative of $Y$ in $L^2$, and uses the local
small determinant bound on that cutoff. Fourier inversion then
gives the estimate. In the angular case use the finite lift as
in Lemma~\ref{dist:weight}. For general angular observations take
the smooth truncated inverse of the finite matrix on the cutoff
region. The same proof works in angular coordinates, using the
periodic derivatives of local lifts and periodic test functions.

For angular observations transfer $l\le k$ derivatives using the
same finite family at each step. The result is a finite sum of signed
densities $p_{F,C_1D_wG}$, $|w|\le l$. Each $C_1$ contains
a derivative of $\chi(F)$, possibly of order zero, and products
of derivatives of the lift, $W$ and scores. Its squared modulus
has bounded $s_{m+1,2,B'}$ for some $B'$, by \eqref{hi:poly}
and the graph product rule. Apply \eqref{denx:cond} and sum
the finite list. The case $k=0$ needs no transfer.

In the Euclidean case apply \eqref{hi:series} at each dyadic
$N$ with initial weight $\tau_N\chi(F)WG$, keeping the same
matrix through $l$ transfers. Expanding gives at most $C_kN^l$
densities $p_{F,C_{N,w}D_wG}$ per shell, all with $|w|\le l$
and indices in $J_N$. Each coefficient contains a derivative of
$\tau_N$ and one of $\chi(F)$, allowing order zero. For some
$B'$ and every $M_0>0$,
\[
 s_{m+1,2,B'}(|C_{N,w}|^2)\le C_{M_0}N^{-M_0}.
\]
In fact each external word $v$ of length at most $m+1$ produces
by \eqref{hi:cost} a sum bounded in $L^4$ by
$C N^{d'}a_{B'}(v)^{-1}$ for some finite $d'$. All products vanish
outside the event
$E_N=\{F\in\operatorname{supp}\chi,\ (N/2)^a B_{N/2}\le2\}$
for $N>2$. H\"older's inequality now gives
\[
 a_{B'}(v)\|D_v(|C_{N,w}|^2)\|_2
    \le C N^{d'}\nu(E_N)^{1/4}\le C_{M_0}N^{-M_0}
\]
by \eqref{hi:local}. Therefore \eqref{denx:cond}
and the localized density estimate give a total $L^2$ bound
at most
\[
 C_{M_0} s_{k,2,B}(G)
 \sum_{N=2,4,\ldots}N^{l+lB-M_0/2}.
\]
Choose $M_0>2k(1+B)+2$. The distributional derivative is the
sum of the transferred laws by \eqref{hi:ibp} with localization,
so this is the asserted bound.
\end{proof}

Return to the fixed pair $k,B$ defining $X^s$. For the lower
bound recall that $K$ is contained in the open set where $p_F>0$.

\begin{theorem}\label{denx:orders}
For $0\le s\le k$,
\[
 c\|u\|_{H^{-s}(M)}
 \le\|u(F)\|_{X^{-s}}
 \le C\|u\|_{H^{-s}(M)},\qquad \operatorname{supp}u\subset K.
\]
The upper bound holds without the positivity condition on $p_F$.
\end{theorem}
\begin{proof}
Take $\chi=1$ near $K$. By Lemma~\ref{denx:isometry},
$T_1$ maps $X^k$ to $H^k$ since
$s_{k,2,B}(G)\le\|G\|_{k,B,2}$. At order zero use the same
lemma. Interpolation and transposition give the upper bound.

For the converse we construct a right inverse of the density
map near $K$. Choose $\chi_0\in C_c^\infty(V)$ equal to one
near $K$ and supported where $p_F>0$. Put $a=\chi_0/p_F$,
extended by zero, and set
\[
 J\phi=(a\phi)(F),\qquad \phi\in C_c^\infty(M).
\]
Then $p_{F,J\phi}=\chi_0\phi$ and
$\|J\phi\|_2^2=\int|a\phi|^2p_F\le C\|\phi\|_2^2$, with the
reference measure of $M$. A word $D_wJ\phi$ is a sum
of at most $C_k$ terms $C_w(\partial^\alpha\phi)(F)$ with
$|\alpha|\le |w|$ and $C_w$ a product of a derivative of $a$
at $F$ and factors $D_vF_i$ on subwords partitioning $w$.
For $Q_z$ each such coefficient is bounded by
$C_k a_k(w)^{-1}$ on the support of $a$ by the formula
$D_j q_z=-e_j(q_z)$. In the Euclidean case the graph product
rule through order $m+1$ gives for the chosen $B_0$ and some $B_1<\infty$
\[
 s_{m+1,2,B_1}(|C_w|^2)\le C a_{B_0}(w)^{-2}.
\]
Indeed, the derivatives in each factor have order at most
$k+m+1$. Each index of $w$ occurs once per copy of $C_w$ and
contributes at most $(1+n_j)^{B_0}$, while $B_1$ controls the
external words.
The local weighted density estimate then yields, in either case,
\[
 \|D_wJ\phi\|_2\le C a_{B_0}(w)^{-1}\|\phi\|_{H^k},
\]
with $B_0=k$ for marks. Since
$\sum_j(1+n_j)^{-2(B-B_0)}<\infty$ for $B>B_0+1/2$, summation
and interpolation give $J:H^s\to X^s$ bounded. Finally
\[
 \langle u(F),J\phi\rangle
 =\langle u,\chi_0\phi\rangle=\langle u,\phi\rangle .
\]
Duality proves the lower bound including the necessity of
$u\in H^{-s}$.
\end{proof}

\passage{sub:9-3-3}

For a multi-index $\alpha$ and $y\in K$, set
$s_\alpha=m/2+|\alpha|$ and write
$U_y=(\partial^\alpha\delta_y)(F)$. Use the even mollifier
$\eta_\epsilon$ of Section~\ref{sec:9-1}, with a slightly
larger compact set in Theorem~\ref{denx:orders}.

\begin{corollary}\label{denx:delta}
With $B$ as in Theorem~\ref{denx:orders}, for $0\le s\le k$,
\[
 U_y\in X^{-s}\quad\Longleftrightarrow\quad s>s_\alpha .
\]
For $s_\alpha<s\le k$ put $a=s-s_\alpha$. Uniformly for $y\in K$,
\[
 \|(\partial^\alpha\eta_\epsilon)(F-y)-U_y\|_{X^{-s}}
 \asymp
 \begin{cases}
 \epsilon^a,&0<a<2,\\
 \epsilon^2\sqrt{\log(1/\epsilon)},&a=2,\\
 \epsilon^2,&a>2 .
 \end{cases}
\]
\end{corollary}
\begin{proof}
In Fourier variables the squared $H^{-s}$ norm of the point
distribution is the integral or sum of
$(1+|\xi|^2)^{-s}|\xi^\alpha|^2$ up to normalization.
On the annulus $2^j\le|\xi|<2^{j+1}$ its contribution is
comparable to $2^{2j(s_\alpha-s)}$ for large $j$, by restricting
below to a cone with every coordinate bounded away from zero on
the unit sphere. On the torus that cone contains at least $c2^{jm}$
lattice points per large annulus, by inscribing a rescaled cube.
For the approximation error the extra multiplier satisfies
\[
 |1-\widehat\eta(\epsilon\xi)|\asymp
          \min\{\epsilon^2|\xi|^2,1\}.
\]
Indeed the second moment matrix is positive definite, the
characteristic function has modulus strictly less than one at
nonzero frequencies by positivity on an open set, and it vanishes
at infinity. Choose $J$ with $2^J\le\epsilon^{-1}<2^{J+1}$.
By Theorem~\ref{denx:orders} the squared error is comparable to
\[
 \epsilon^4\sum_{j=0}^J 2^{(4-2a)j}
       +\sum_{j>J}2^{-2aj}.
\]
The first sum has $J+1$ equal terms when $a=2$. The two geometric
sums give the other cases.
\end{proof}

For inverse marks the unweighted horizontal form suffices up
to order one. Write $A=D^*D$ for the horizontal
response operator and $Y^s=\Dom(I+A)^{s/2}$ for $0\le s\le1$,
with norm $\|(I+A)^{s/2}G\|_2$ and dual $Y^{-s}$.

\begin{proposition}\label{denx:energy}
For $F=Q_z$, $K\Subset\Omega_z$, $0\le s\le1$,
\[
 \|u(Q_z)\|_{Y^{-s}}\asymp\|u\|_{H^{-s}(\T^m)},
 \qquad \operatorname{supp}u\subset K .
\]
Thus $\delta_y(Q_z)$ for $y\in\Omega_z$ is a continuous
functional on the horizontal form domain exactly when $m=1$.
\end{proposition}
\begin{proof}
Use $\mathcal S\cap\Dom D$ as test space. It contains the
cylinders and smooth functions of the marks and hence is a core
for $\Dom D$. In the angular proof of Lemma~\ref{denx:isometry},
one transfer uses the finite set $I$ from Lemma~\ref{dist:weight}.
For a cutoff $\chi$ equal to one near $K$, this gives
\[
 \|\chi p_{Q_z,G}\|_{H^1}
 \le C\left(\|G\|_2+\sum_{j\in I}\|D_jG\|_2\right)
 \le C'(\|G\|_2+\|DG\|_2).
\]
The second inequality follows from $D_jG=\langle DG,e_j\rangle_H$
by closure on cylinders. For $J\phi=(a\phi)(Q_z)$, where
$a=\chi_0/p_z$ as above, the response
chain rule gives
\[
 \|D J\phi\|_2^2
 =\int \nabla(a\phi)^\top\Gamma_{Q_z}(x)\nabla(a\phi)
                         p_z(x)\,\dd\lambda^{\otimes m}(x)
 \le C\|\phi\|_{H^1}^2
\]
for real $\phi$, with the Hermitian formula for complex tests.
Here $\Gamma_{Q_z}(x)=(K(x_i-x_j))_{i,j}$ in the notation of
Section~\ref{ch:08}. Interpolate the two maps with their order
zero bounds and use the same duality identities. The form core is dense in
$Y^s$ by spectral truncation. The point mass criterion now follows
from the preceding Fourier calculation.
\end{proof}

\passage{sub:9-3-4}

A useful feature of the density estimate in
Lemma~\ref{denx:isometry} is its uniformity under perturbation.
Fix $W=(W_1,\ldots,W_m)\in\mathcal S^m$ real and put
$F_t=F+tW$ for $|t|\le t_0$, with addition modulo $2\pi$ on
the torus. In the Euclidean case assume \eqref{hi:local}
uniformly in $t$ on a neighborhood of $K$. In the angular case
take $F=Q_z$ and suppose $W$ and its first derivatives in the
finite directions of Lemma~\ref{dist:weight} are bounded.
Then after reducing $t_0$, one finite lift suffices on a fixed
neighborhood of $K$. Indeed on $\{F_t\in K'\}$ for a slightly
larger compact set $K'\Subset\Omega_z$, $Q_z$ remains in a
compact subchamber. The least singular value of its finite
matrix has a positive minimum there and the matrix perturbation
has norm at most $C|t|$. The same argument works for Euclidean
observations having such a finite lift.

For an integer $l\ge0$ and a distribution $u$ compactly
supported in this neighborhood write
\[
 V_l(t,u)=\sum_{|\alpha|=l}\frac{l!}{\alpha!}
              W^\alpha(\partial^\alpha u)(F_t),
 \qquad W^\alpha=\prod_i W_i^{\alpha_i}.
\]
The products are defined on smooth tests by transposition.
Take $s\ge0$, integer $r\ge0$, $0<\theta\le1$ and
$k\ge s+r+\theta$. In the following estimate the test scale
$X^{-k}$ uses this integer $k$ and any $B>k+1$.

Fix a cutoff $\chi$ equal to one near $K$ and supported in the
neighborhood with the uniform local rank estimates. For
$G\in X^k$, $p_{F_t,GW^\alpha}$ denotes the local density of the
weighted law. To see that this is defined, choose tests $G_n$
approaching $G$ in $X^k$. Then
\[
 \|F_{t*}((G_n-G)W^\alpha\nu)\|_{\rm TV}
 \le\|G_n-G\|_2\|W^\alpha\|_2\longrightarrow0.
\]
On the other hand, for every cutoff $\chi_1$ supported in this
neighborhood, Lemma~\ref{denx:isometry} gives
\[
 \|\chi_1 p_{F_t,(G_n-G_j)W^\alpha}\|_{H^k}
 \le C_{\chi_1,\alpha}\|G_n-G_j\|_{X^k}.
\]
Thus the limiting density belongs locally to $H^k$, and these
bounds are uniform in $t$.

\begin{theorem}\label{denx:taylor}
Let $u\in H^{-s}(M)$ be supported in $K$. For $|t|\le t_0$,
\[
 \left\|u(F_t)-\sum_{l=0}^r\frac{t^l}{l!} V_l(0,u)\right\|_{X^{-k}}
 \le C |t|^{r+\theta}\|u\|_{H^{-s}} .
\]
For $G\in X^k$,
\[
 \left\|\chi\left(p_{F_t,G}
       -\sum_{|\alpha|\le r}\frac{(-t)^{|\alpha|}}{\alpha!}
               \partial^\alpha p_{F,G W^\alpha}\right)\right\|_{H^s}
 \le C_\chi |t|^{r+\theta}\|G\|_{X^k}.
\]
\end{theorem}
\begin{proof}
For smooth $u$ supported in a fixed compact subset of the chosen
neighborhood the ordinary
chain rule gives
$\partial_t^l u(F_t)=V_l(t,u)$. Pair with $G$ in the defining
graph of $X^k$. Lemma~\ref{denx:isometry} for the weights
$W^\alpha$ yields uniformly in $|v|\le t_0$
\[
 |\langle V_l(v,u),G\rangle|
 \le C_l\|u\|_{H^{l-k}}\|G\|_{X^k},
 \qquad 0\le l\le r+1 .
\]
Indeed move $\partial^\alpha$ onto a cutoff times the weighted
density and estimate in $H^{k-l}$. All differentiations of
pairings are justified by the finite moments of $W$ and $G$.
Let $R_t(u)$ be the remainder in the first formula of the
theorem. Taylor's integral formula of order $r$ gives
\[
 \|R_t(u)\|_{X^{-k}}
 \le C |t|^{r+1}\|u\|_{H^{r+1-k}} .
\]
For $r\ge1$, expand through order $r-1$ and subtract the last term to obtain
\[
 \|R_t(u)\|_{X^{-k}}\le C |t|^r\|u\|_{H^{r-k}} .
\]
For $r=0$ use the two separate order zero bounds.

To combine the inequalities, take $0<|t|\le1$ and split $u$
by the smooth multiplier $\psi(|t|\xi)$ of
Section~\ref{sec:9-2}. Multiply both pieces by a cutoff
equal to one near $\operatorname{supp}u$ and supported in the
common neighborhood. Denote the resulting low and high frequency
parts by $u_0$ and $u_1$. Then $u=u_0+u_1$ and
\[
 \|u_0\|_{H^{r+1-k}}\le C|t|^{\theta-1}\|u\|_{H^{r+\theta-k}},
 \qquad
 \|u_1\|_{H^{r-k}}\le C|t|^\theta\|u\|_{H^{r+\theta-k}} .
\]
Indeed the estimates before multiplication follow from the Fourier
weights. Multiplication by the cutoff is bounded at both orders,
by convolution with a rapidly decreasing kernel. On the torus use the same multiplier on lattice points.
Apply the first remainder bound to $u_0$ and the second to $u_1$,
using $r+\theta-k\le-s$. For $|t|\ge1$ the order $r$ bound alone
suffices. Smooth approximation inside a
slightly larger compact and the uniform pairing bounds extend
the estimate to $H^{-s}$.

Finally use a larger cutoff equal to one near
$\operatorname{supp}\chi$ in the argument above. We may then
apply the estimate to $\chi u$ for arbitrary smooth $u$.
Since
\[
 \langle V_l(0,\chi u),G\rangle
 =(-1)^l\sum_{|\alpha|=l}\frac{l!}{\alpha!}
           \langle u,\chi\,\partial^\alpha p_{F,G W^\alpha}\rangle ,
\]
transposition and density give the asserted $H^s$ estimate.
\end{proof}

If $k>m/2+r+\theta$, choose $m/2<s\le k-r-\theta$. Sobolev
embedding gives the density expansion pointwise on $K$ with a
uniform remainder.
For the law of a perturbed inverse mark this applies to any
smooth bounded function of finitely many marks as perturbation.
The coefficients depend on conditional moments of that function
on the unperturbed level sets.

\begin{example}\label{denx:onedrift}
Take $r=1$ and $G=1$. On the region where $\chi=1$ the derivative
at $t=0$ of the law of $F+tW$ has density
\[
 -\sum_{i=1}^m\partial_i p_{F,W_i}
  =-\operatorname{div}\big(p_F\,\E_\nu[W\mid F=\cdot]\big).
\]
In particular a perturbation with zero conditional mean makes no
first order contribution. The estimate of Theorem~\ref{denx:taylor}
bounds the localized density difference by $C_\chi |t|^{1+\theta}$
in $H^s$ in this case.
\end{example}

\subsection{Capacity and conditional measures}\label{sec:9-4}
For smooth tests a weighted density determines a value of the
conditional expectation at each level where $p_F>0$. For Sobolev
tests the choice of representative matters. We examine the sets
on which it can affect the answer. For the rest of this section
$k\ge1$ is an integer and $1<p<\infty$.

\passage{sub:9-4-1}
\label{cap:ch}

We use the full covariant graph $W^{k,p}$ of
Section~\ref{ch:03}. At first order we will also need the capacity
associated with the horizontal gradient.

For a set $B$ of weldings let $\mathcal U_B$ consist of the
$u\in W^{k,p}$ satisfying
\[
 u\ge0\quad\nu\text{-a.s.},\qquad
 u\ge1\quad\nu\text{-a.s. on some open neighborhood of }B .
\]
Open sets refer to the topology of the state space of weldings.

\begin{definition}\label{cap:def}
The Sobolev capacity of $B$ is defined by
\[
 c_{k,p}(B)=\inf_{u\in\mathcal U_B}\|u\|_{k,p},
 \qquad \operatorname{Cap}_{k,p}(B)=c_{k,p}(B)^p .
\]
\end{definition}

We call sets of zero capacity exceptional for $(k,p)$,
and a function quasi-continuous if it is continuous off open sets
of arbitrarily small capacity. A set exceptional at all orders and
exponents will be called slim. Write $\nu^*$ for outer probability.

\begin{proposition}\label{cap:qc}
For arbitrary sets $B,B_1,B_2,\ldots$,
\[
 c_{k,p}\Big(\bigcup_{i\ge1}B_i\Big)\le\sum_{i\ge1}c_{k,p}(B_i),
 \qquad \nu^*(B)^{1/p}\le c_{k,p}(B).
\]
Each $u\in W^{k,kp}$ has a quasi-continuous representative
$\widetilde u$, unique off an exceptional set, with
\begin{equation}\label{cap:est}
 c_{k,p}(|\widetilde u|>a)
   \le C_k\sum_{j=1}^k (a^{-1}\|u\|_{k,kp})^j,\qquad a>0 .
\end{equation}
Convergence in $W^{k,kp}$ admits a subsequence converging
outside an exceptional set.
\end{proposition}
\begin{proof}
If $u_i\in\mathcal U_{B_i}$ and $\sum_i\|u_i\|_{k,p}<\infty$,
then $\sum_i u_i\in\mathcal U_{\cup_i B_i}$ by nonnegativity
and completeness. Taking infima proves subadditivity.
The $L^p$ term gives the probability bound. For a cylinder use
$\eta(u/a)$ with $0\le\eta\le1$ smooth, zero on $[-1/2,1/2]$
and one off $(-1,1)$. Formula \eqref{fd:chainhigh} and H\"older
give, for real $u$,
\[
 \|\eta(u/a)\|_{k,p}\le
 C_k\sum_{j=1}^k a^{-j}\|u\|_{k,kp}^j.
\]
For the zeroth term use $\eta(u/a)\le2|u|/a$. Every term with
$j$ factors of positive derivative order is bounded by H\"older
with exponents $jp\le kp$. This proves \eqref{cap:est} on cylinders.
Real and imaginary parts give the complex case by subadditivity.
Choose cylinder approximants $u_n$ with
$\|u_n-u\|_{k,kp}\le2^{-3n}$. For
\[
 O_N=\bigcup_{n\ge N}\{|u_{n+1}-u_n|>2^{-n}\},
 \qquad c_{k,p}(O_N)\le C_k2^{-2N},
\]
the convergence on $O_N^c$ is uniform. Take the limit off
$\bigcap_N O_N$ and assign zero on the intersection. Use
$\{|\widetilde u|>a\}\subset O_N\cup\{|u_N|>a-2^{1-N}\}$
for large $N$ to pass the estimate.

If a quasi-continuous difference vanishes almost surely, then off
an open set $O$ of arbitrarily small cost
its nonzero set has the form $V\setminus O$ with $V$ open.
As $\nu(V\setminus O)=0$, every admissible function for $O$ is
at least one almost surely on $V\cup O$. Thus
$c_{k,p}(V\cup O)=c_{k,p}(O)$, proving uniqueness. Apply \eqref{cap:est} to differences
from the limit and choose a subsequence with summable costs at
thresholds $2^{-n}$.
\end{proof}

A common representative for $\bigcap_{k,p} W^{k,p}$ is obtained by
the same construction with $\|u-u_n\|_{n,n^2}\le2^{-3n}$ for
$n\ge2$. For each fixed $k,p$ the preceding estimates apply eventually,
since the measure has mass one and lower order closures are consistent.
The failure set is slim. For $k=1$ the argument also holds with just
$D$ and the horizontal graph norm, by the scalar chain rule.

\passage{sub:9-4-2}

Fix distinct labels $z=(z_1,\ldots,z_m)$ and put
$Q=Q_z$, $p_z=\dd Q_*\nu/\dd\lambda^{\otimes m}$. Work in the open
chamber $\Omega_z$ of distinct cyclically ordered points, with
$\Omega_z=\T$ for $m=1$. For $G\in L^1(\nu)$ write
$(R_zG)(Q)=\E_\nu[G\mid Q]$. Thus $R_z=R_{Q_z}$ on
$\mathcal S$ with the smooth version of Section~\ref{sec:9-1}. Use the ordinary Sobolev norm on
the torus, with derivatives through order $k$.

We take $G\in W^{k,p}$ and $f\in W^{k,p}(\T^m)$. Constants in the
next two estimates depend only on the cutoff, labels, $k,p$ and
$\kappa$.

\begin{proposition}\label{cap:map}
For $\chi\in C_c^\infty(\Omega_z)$,
\begin{align}
 \|\chi R_zG\|_{W^{k,p}(\T^m)}&\le C\|G\|_{k,p},\label{cap:trace}\\
 \|(\chi f)(Q)\|_{k,p}&\le C\|f\|_{W^{k,p}(\T^m)} .\label{cap:ext}
\end{align}
\end{proposition}
\begin{proof}
Take first $G\in\cC$. Transfer any list
of $j\le k$ derivatives of a test function by the finite right
inverse in Section~\ref{sec:9-1}, starting with $\chi(Q)G$.
Write $H$ for the resulting weight. Then
\[
 \partial^\alpha(\chi p_z R_z G)
       =(-1)^j p_z R_z H,\qquad
 |H|\le C\sum_{b=0}^j|\cD_bG|_{E_b}\quad (|\alpha|=j).
\]
Indeed all score derivatives used here are in the bounded algebra
of Lemma~\ref{lem:test}. Ordinary derivatives in each fixed finite
list are finite combinations of covariant components by
\eqref{eq:dual-P}. Since $p_z$ is smooth and strictly positive
near the support, conditional Jensen gives
\[
 \int |p_z R_z H|^p\,\dd\lambda^{\otimes m}
 \le\left(\sup_{\operatorname{supp}\chi}p_z\right)^{p-1}
         \E_\nu |H|^p .
\]
Multiplication by a smooth cutoff times $1/p_z$, equal to $1/p_z$
near $\operatorname{supp}\chi$, gives \eqref{cap:trace} for
cylinders. Pass to the closure using $L^p$ contraction of conditional
expectation.

For the reverse map use Proposition~\ref{advm:grid} on the sine
and cosine of each mark. In local coordinates on the compact
support their full covariant derivatives through order $k$ are
bounded. The chain rule gives
\[
 |\cD_j((\chi f)(Q))|\le C{\bf1}_{\{Q\in\operatorname{supp}\chi\}}
                 \sum_{|\beta|\le j}|\partial^\beta f(Q)|,\qquad j\le k .
\]
Integrate against the locally bounded density and use smooth
approximation on the torus.
\end{proof}

\passage{sub:9-4-3}

To compare capacities, we need to pass from an open neighborhood
of an entire fibre to a neighborhood of the corresponding level.
The conditional probability of the first neighborhood approaches
one as the level is approached.

\begin{lemma}\label{cap:open}
For every $y\in\Omega_z$ and open $O\supset Q^{-1}\{y\}$,
\[
 \lim_{\delta\downarrow0}\ \operatorname*{ess\,inf}_{|x-y|<\delta}
       R_z{\bf1}_O(x)=1 .
\]
\end{lemma}
\begin{proof}
Choose $m$ real finite horizontal fields giving an invertible
evaluation matrix at $y$, as in the proof of \eqref{cap:trace}.
Let $T_t$ be the word of their flows, $t\in\R^m$. It induces
$Q(T_th)=\Phi_t(Q(h))$, where $\Phi_t$ applies the inverse circle
map to each coordinate. For $x_0,x$ in a small neighborhood of $y$
there is a smooth branch $t=t(x_0,x)$ with $\Phi_t(x_0)=x$,
by the inverse function theorem. Its Jacobian in $x$ is invertible.

We first work with a disintegration defined almost everywhere.
The state space is Polish. Indeed
$d_\infty(h,g)+d_\infty(h^{-1},g^{-1})$ induces its topology,
and a Cauchy sequence has uniformly convergent maps and inverses
whose limits are mutually inverse and preserve cyclic order.
Separability follows from that of the space of continuous maps.
Take a regular disintegration $\nu_x$ over $Q$ on the evaluation
sigma-field before completion under $\nu$. At a fixed level
complete the fibre law under its own probability. For fixed small
$t$, Theorem~\ref{fd:likelihood} applied to the word bounds
$(T_t)_*\nu$ between $C^{-1}\nu$ and $C\nu$ with a common $C$.
Write $\mu=Q_*\nu$ and
$r_t=\dd(\Phi_t)_*\mu/\dd\mu$. Then $C^{-1}\le r_t\le C$
almost everywhere and the disintegration identity is
\[
 (T_t)_*\nu=\int r_t(x)(T_t)_*\nu_{\Phi_t^{-1}(x)}\,\mu(\dd x).
\]
The bounds on $(T_t)_*\nu$ give
$C^{-1}\nu_x\le r_t(x)(T_t)_*\nu_{\Phi_t^{-1}(x)}\le C\nu_x$
for almost every $x$. Substituting $x=\Phi_t(x_0)$ gives
\[
 C^{-2}\nu_{\Phi_t(x_0)}
 \le (T_t)_*\nu_{x_0}\le C^2\nu_{\Phi_t(x_0)}
\]
for almost every $x_0$ nearby. A countable generating algebra suffices for these inequalities
by the monotone class theorem. Their validity is therefore a
jointly measurable condition on $(t,x_0)$.

By Fubini choose $x_0$ near $y$ with
$\nu_{x_0}(Q=x_0)=1$ for which they hold for almost every $t$.
Change variables to $x$. For almost every such $x$,
\[
 \nu_x(O^c)\le C^2\int {\bf1}_{O^c}(T_{t(x_0,x)}h)\,\nu_{x_0}(\dd h).
\]
As $x\to y$ the integrand tends to zero for $\nu_{x_0}$-almost
every $h$, by continuity and the inclusion at $y$.
The right side therefore tends to zero along every sequence
$x\to y$, by dominated convergence. This proves the essential
limit since $p_z>0$ throughout the chamber.
\end{proof}

Let $c^{\T^m}_{k,p}$ use the same nonnegative test convention
with the torus Sobolev norm and Lebesgue measure. Fix a compact
$K\subset\Omega_z$. Write $\asymp_K$ with the indices, labels
and law fixed.

When $kp>m$, \eqref{cap:trace} and Sobolev embedding give a
continuous version of $R_zG$ in the chamber. Evaluations below
refer to this version.

\begin{theorem}\label{cap:fibre}
For compact $B\subset K$ and $y\in\Omega_z$,
\begin{align*}
 c_{k,p}(Q^{-1}B)&\asymp_K c^{\T^m}_{k,p}(B),\\
 \operatorname{Cap}_{k,p}(Q^{-1}\{y\})>0
             &\quad\Longleftrightarrow\quad kp>m .
\end{align*}
If $kp>m$, $G\mapsto R_zG(y)$ is a positive bounded functional
on $W^{k,p}$.
\end{theorem}
\begin{proof}
Choose $0\le\chi\le1$ supported in the chamber, equal to one
near $K$. Let $u$ be admissible for $Q^{-1}B$ and take an open
$O\supset Q^{-1}B$ with $u\ge1$ almost surely on $O$. Since
$R_z u\ge R_z{\bf1}_O$, Lemma~\ref{cap:open} and a finite cover
of $B$ give $2\chi R_z u\ge1$ almost everywhere on a neighborhood
of $B$. Thus \eqref{cap:trace} gives
\[
 c^{\T^m}_{k,p}(B)\le 2\|\chi R_z u\|_{W^{k,p}(\T^m)}
                  \le C_K\|u\|_{k,p}.
\]
Conversely $(\chi f)(Q)$ is admissible for $Q^{-1}B$ whenever
$f$ is admissible for $B$. Now apply \eqref{cap:ext} and take
infima.

If $kp>m$, the Sobolev embedding and \eqref{cap:trace} give the
evaluation bound. A nonnegative $G$ has nonnegative continuous
conditional mean since $p_z>0$. At any $y$ in the chamber choose
$K$ containing $y$. Continuity forces a torus majorant for
$\{y\}$ to have value at least one there, whence its norm is
bounded below by the reciprocal embedding constant.

For $kp<m$ take a nonnegative smooth cutoff in
a ball of radius $2\epsilon$, equal to one on the concentric ball
of radius $\epsilon$. Its norm is $O(\epsilon^{m/p-k})$.
If $kp=m$, in a chart centered at $y$ take
$\eta(\log(r_0/|x|)/L)$ with $r_0$ fixed small, extending by one at
zero. Here $\eta$ is smooth, zero on $(-\infty,0]$ and one on
$[1,\infty)$, with range in $[0,1]$. For $1\le j\le k$ its derivatives
are bounded on $r_0e^{-L}<|x|<r_0$ by $C_j L^{-1}|x|^{-j}$
and vanish elsewhere. At order $k$ the integral of the $p$th
power is bounded by
\[
 C L^{-p}\int_{r_0e^{-L}}^{r_0}r^{m-kp-1}\,\dd r=C L^{1-p}\to0.
\]
The lower positive orders give $O(L^{-p})$ and the function
tends to zero in $L^p$ by dominated convergence.
\end{proof}

\passage{sub:9-4-4}

Suppose $kp>m$. For every $y\in\Omega_z$ we shall construct a
probability $\nu_y$ such that
\[
 \nu_y(Q=y)=1,\qquad \int G\,\dd\nu_y=R_zG(y)\quad(G\in\cC).
\]
The proof of Lemma~\ref{cap:open} gives uniform tightness
of the conditional laws at almost all levels near $y$. Transport
a compact set of $\nu_{x_0}$-mass at least $1-\epsilon$ by the
compact set of parameters in a smaller closed chart. The resulting
compact set has mass at least $1-C^2\epsilon$ under those laws.
More explicitly, for a compact set $A$ with
$\nu_{x_0}(A)\ge1-\epsilon$ and a smaller closed chart $K_1$,
the compact image
\[
 A'=\{T_{t(x_0,x)}h:x\in K_1,\ h\in A\}
\]
satisfies $\nu_x((A')^c)\le C^2\nu_{x_0}(A^c)$ for almost all
$x\in K_1$. Use countably many such charts whose interiors cover
$\Omega_z$ and take $\epsilon=1/j$, $j\ge1$. After removing the
union of the corresponding exceptional sets, we obtain a single
full measure set of levels with local uniform tightness.

Use a countable determining algebra of bounded continuous
cylinders, for example rational polynomials in the real
trigonometric graph averages. Their joint moments determine the
laws of these bounded coordinates, and the coordinates generate
the evaluation sigma-field by approximation at each argument.
Restrict the preceding full measure set further so that
$\nu_x(Q=x)=1$ and the integrals on this algebra agree with
the continuous versions of $R_zG$ from \eqref{cap:trace}. The
remaining levels are dense because $p_z$ is strictly positive.
Along any sequence of these levels approaching $y$, local
uniform tightness gives a subsequential
weak limit. Its image by $Q$ is $\delta_y$ by continuity, and
its integrals on the algebra are the prescribed values at $y$.
Thus the limit is unique. Denote it by $\nu_y$. It agrees with
the original disintegration almost everywhere. Adding any one
cylinder to the list gives $\int G\,\dd\nu_y=R_zG(y)$ for all
cylinders, independently of the admissible pair $k,p$.

The map $y\mapsto\nu_y$ is weakly continuous. Indeed, the compact
sets $A'$ constructed above retain their lower mass bounds under
weak limits by the closed set inequality. Thus any sequence
$y_j\to y$ gives a tight sequence of probabilities. Every limit
has the prescribed integrals on the determining algebra by
continuity of $R_zG$, hence equals $\nu_y$. In particular
$y\mapsto \nu_y$ is a probability kernel on the uncompleted
state space.

Fix a compact $K\Subset\Omega_z$ and $y\in K$. For an open set
$O$, weak convergence and the trace bound applied
to a nonnegative admissible $u$ give
\[
 \nu_y(O)\le\liminf_{x\to y}\nu_x(O)
       \le R_z u(y)\le C_K\|u\|_{k,p},
\]
where the limit inferior is along levels of the preceding full
measure set further restricted for $u$. Thus $\nu_y^*(B')\le
C_K c_{k,p}(B')$ for all sets $B'$, with outer probability on the left. For $G\in W^{k,kp}$
the integral of $\widetilde G$ against this probability equals the
trace. Indeed, choose cylinders $G_n\to G$ in $W^{k,kp}$. For
$k\ge2$, \eqref{cap:trace}, Sobolev embedding and
\eqref{fd:prodineq} give
\[
 \int |G_n|^2\,\dd\nu_y
 \le C_K\||G_n|^2\|_{k,p}
 \le 2^k C_K\|G_n\|_{k,2p}^2
 \le 2^k C_K\|G_n\|_{k,kp}^2 .
\]
Thus the sequence is uniformly integrable under $\nu_y$. For
$k=1$, applying the evaluation bound to smooth approximations of
$|G_n-G_l|$ with derivative bounded by one gives
$\|G_n-G_l\|_{L^1(\nu_y)}\le C_K\|G_n-G_l\|_{1,p}$.
In both cases a subsequence converges to $\widetilde G$ outside
an exceptional set, hence $\nu_y$-almost surely. Integrating along
this subsequence proves the assertion.

\subsection{Restriction to a marked fibre}\label{sec:9-5}
The value $R_zG(y)$ averages $G$ over the fibre. For a cylinder
one can also restrict $G$ to the fibre and retain its variation
there. We first determine the exact order of the averaging
functional in the covariant scale. We then prove a restriction
theorem with values in $L^p(\nu_y)$.

\passage{sub:9-5-1}
\label{scale:ch}

Let $p=2$. Before comparing the norms of a distribution pulled
back by $Q_z$, we compare the test spaces themselves.

Fix an integer $k\ge1$. On the complexification of $W^{k,2}$ use
the equivalent Hilbert norm obtained by summing squares of the
derivative norms, including order zero. For $0\le s\le k$ put
\[
 W_{[k]}^s=[L^2(\nu),W^{k,2}]_{s/k},\qquad
 X_{k,B}^s=[L^2(\nu),X_{k,B}]_{s/k},\quad B>k+1 .
\]
Brackets denote complex interpolation, with the indicated spaces
at the endpoints. Negative indices use the dual with pivot $L^2(\nu)$.
The second scale is that of Section~\ref{sec:9-3} with the
two parameters restored.

Increasing $B$ decreases the norm of the directional graph.
To decide whether different exponents give different spaces, we
use a rapidly oscillating phase and then localize its amplitude. For real cylinders $a,\phi$
and $L>0$ put $G_L=a e^{\ii L\phi}$ and
\[
 b_B^2=\sum_j (1+n_j)^{-2B}|D_j\phi|^2,\qquad b_v=|D_v\phi|.
\]
Here $j$ runs over real horizontal basis indices and $v$ is a unit
vector of the full real Fourier basis. For either scale $Z^s$ considered below use a bound
$\|D_v^k F\|_2\le C_v\|F\|_{Z^k}$.
For $Z^s=W_{[k]}^s$ this follows by expressing the fixed ordered
derivative through covariant components. For $Z^s=X_{k,B}^s$ and
$v=e_j$ take $C_v=(1+n_j)^{kB}$.

\begin{lemma}\label{scale:phase}
For $0<s\le k$ and $\|a b_v^k\|_2>0$,
\begin{align*}
 \limsup_{L\to\infty}L^{-s}\|G_L\|_{X_{k,B}^s}
 &\le\|a\|_2^{1-s/k}\|a\,b_B^k\|_2^{s/k},\\
 \liminf_{L\to\infty}L^{-s}\|G_L\|_{Z^s}
 &\ge C_v^{-s/k}
 \frac{|\E_\nu[a^2(D_v\phi)^k]|}
 {\|a\, b_v^k\|_2^{1-s/k}\|a\|_2^{s/k}} .
\end{align*}
\end{lemma}
\begin{proof}
After removal of the exponential the leading term of degree $k$
in $D_wG_L$ is zero for $|w|<k$ and equals
$(\ii L)^ka\prod_{j\in w}D_j\phi$ for $|w|=k$.
All coefficients have finite weighted square sum since derivatives
of cylinders through order $k$ are bounded by
$C\prod_{j\in w}(1+n_j)^k$ by \eqref{fd:cov}. Thus
$L^{-k}\|G_L\|_{X_{k,B}}\to\|a b_B^k\|_2$.
Interpolate with $L^2$. For the transpose $T_v=\rho_v-D_v$ put
$h_L=L^{-k}T_v^k(a e^{-\ii L\phi})$.
By Lemma~\ref{lem:test},
\[
 \|h_L\|_{Z^{-k}}\le L^{-k}C_v\|a\|_2,\qquad
 h_L=\ii^k a e^{-\ii L\phi}(D_v\phi)^k+O_{L^2}(L^{-1}).
\]
For the directional graph the first estimate follows on its
defining tests by transferring $D_v$ exactly $k$ times and then
by closure.
Interpolation and the bilinear pairing give
\[
 \|h_L\|_{Z^{-s}}\le\|h_L\|_2^{1-s/k}\|h_L\|_{Z^{-k}}^{s/k},
 \qquad
 \E_\nu[h_L G_L]=\ii^k\E_\nu[a^2(D_v\phi)^k]+O(L^{-1}).
\]
\end{proof}

We can now compare the two interpolation scales.

\begin{theorem}\label{scale:strict}
For $0<s\le k$,
\begin{align}
 W_{[k]}^s&\subsetneq X_{k,B}^s &&(B>6k+1/2),\label{scale:cov}\\
 X_{k,B_1}^s&\subsetneq X_{k,B_2}^s &&(k+1<B_1<B_2).\label{scale:b}
\end{align}
Both embeddings are continuous.
\end{theorem}
\begin{proof}
The word estimate in Section~\ref{sec:7-3} and
$1+\sum n_j\le\prod(1+n_j)$ give on cylinders
\[
 \|F\|_{k,B,2}^2
 \le C_k\|F\|_{k,2}^2
 \sum_{l=0}^k\left(2\sum_{n\ge2}(1+n)^{-2B+12k}\right)^l .
\]
Pass to the completion. The second inclusion at order $k$ follows
by comparing the weights on the defining tests. Interpolation
gives both continuous inclusions.

Fix $h_0$ in the support of $\nu$. The vectors $\widehat D\phi(h_0)$
for real cylinders are dense in $\HH$. Indeed, an annihilating
field $v$ satisfies
\[
 \int_{\T}a(x)v(x)b'(h_0(x))\,\dd h_0(x)=0
\]
for all smooth $a,b$, with $\dd h_0$ the Stieltjes measure of an
increasing lift. The choices $\cos,\sin$ for $b$ and full support
of this measure give $v=0$. The full gradients are continuous
in the fibre norm by \eqref{fd:mode} and continuity of the coordinates.

Suppose the reverse bound holds in either inclusion, with
constant $C$. Apply Lemma~\ref{scale:phase} to compare its lower
bound with $C$ times its upper bound, where $Z^s$ is the smaller
space and $X_{k,B}$ the larger endpoint space.
Both expressions extend continuously in the amplitude $a\in L^2$
where the denominator is positive. We may therefore replace $a$
by $\nu(O)^{-1/2}{\bf1}_O$ for an open ball $O$ about $h_0$, by density
of the real cylinders in $L^2$. For $D_v\phi(h_0)\ne0$ the
denominator stays positive on sufficiently small balls.
As the balls shrink, continuity gives the inequality below,
which also holds when $D_v\phi(h_0)=0$.
\[
 C_v^{-s/k}|D_v\phi(h_0)|^s\le C b_B(h_0)^s .
\]
For \eqref{scale:cov} approximate the constant field $v=1$ by
gradients at $h_0$. The left side tends to a positive number and
the right side to zero. For \eqref{scale:b} approximate $v=e_j$.
Then $(1+n_j)^{-sB_1}\le C(1+n_j)^{-sB_2}$, impossible as
$n_j\to\infty$. Equality of the spaces would give the reverse
bound by the bounded inverse theorem.
\end{proof}

\passage{sub:9-5-2}

Let $Q=Q_z$ consist of $m$ distinct inverse marks,
$K\Subset\Omega_z$. For a distribution $u$ supported on $K$,
use \eqref{dist:def} to define $u(Q)$ initially on cylinders.
Use infinite norm if continuity fails. For the directional
norm retain the defining tests of Theorem~\ref{denx:orders}.

The strict inclusions in Theorem~\ref{scale:strict} leave the order
of distributions of the marks unchanged. We first construct
bounded maps between the space of tests on weldings and the
space of functions of the marks.

Take $\chi\in C_c^\infty(\Omega_z)$ equal to one near $K$, and
$\eta$ equal to one near $K$ and supported in the interior of
$\{\chi=1\}$. Put
\[
 T G=\chi p_zR_zG,\qquad Sf=(\eta f/p_z)(Q).
\]
By Proposition~\ref{cap:map}, $T:W^{l,2}\to H^l(\T^m)$ and
$S:H^l(\T^m)\to W^{l,2}$ are bounded for every integer $l\ge1$.
For $l=0$ use conditional Jensen and the local density bounds.
Thus $TSf=f$ near $K$ for smooth $f$.

In the point mass criterion below $y\in\Omega_z$ and $\beta$
is a multi-index.

\begin{theorem}\label{scale:mark}
For $0\le s\le k$ and $B>k+1$,
\[
 \|u(Q)\|_{W_{[k]}^{-s}}
 \asymp \|u\|_{H^{-s}(\T^m)}
 \asymp \|u(Q)\|_{X_{k,B}^{-s}} .
\]
In particular,
\[
 (\partial^\beta\delta_y)(Q)\in W_{[k]}^{-s}
     \quad\Longleftrightarrow\quad s>m/2+|\beta|.
\]
\end{theorem}
\begin{proof}
By interpolation $T:W_{[k]}^s\to H^s$ and
$S:H^s\to W_{[k]}^s$ are bounded. Duality gives the upper
bound. For the converse, take smooth $f$. Choose cylinders
approaching $Sf$ in $W^{l,2}$ for an integer $l\ge k$ exceeding
the order of $u$ plus $m/2$. Their images by $T$ converge in
the required classical differentiability norm by Sobolev embedding.
Thus if the pullback has finite norm,
\[
 |\langle u,f\rangle|
  =|\langle u(Q),Sf\rangle|
  \le C\|u(Q)\|_{W_{[k]}^{-s}}\|f\|_{H^s}.
\]
The other comparison follows from Theorem~\ref{denx:orders}.
The point mass criterion now follows from the Fourier estimate
in Corollary~\ref{denx:delta} applied to a compact neighborhood
of $y$.
\end{proof}

\passage{sub:9-5-3}
\label{ftr:ch}

For general $p$ the conditional mean alone does not control
$\int |G|^p\,\dd\nu_y$. We shall apply the ordinary Sobolev
inequality in a family of $m$ parameters moving the fibre.

Retain $Q$, $K$, $R_z$ and the fibre probabilities $\nu_y$ of
Section~\ref{sec:9-4}. Let $k\ge1$, $1<p<\infty$ and $kp>m$.
For a cylinder $G$ put $\operatorname{Tr}_y G=G|_{Q^{-1}\{y\}}$
as a class in $L^p(\nu_y)$.

Use the word $T_t$ of $m$ smooth Fourier flows in
Lemma~\ref{cap:open}. Write $\Phi_t$ for its action on $Q$.
Around each $y_0$ choose a neighborhood $U$ and a parameter
ball $B$ about zero such that $t\mapsto\Phi_t(y)$ is one-to-one
on $B$ for every $y\in U$, with Jacobian bounded above and below
in absolute value. Shrink both sets so that all images stay in
a compact subset of the chamber.

\begin{lemma}\label{ftr:mov}
For $t\in B$, $y\in U$ and nonnegative measurable $H_0$ on the
uncompleted state space,
\[
 C^{-1}\nu_{\Phi_t(y)}(H_0)
 \le\nu_y(H_0\circ T_t)\le C\nu_{\Phi_t(y)}(H_0).
\]
Consequently $\int_B\nu_y(H_0\circ T_t)\,\dd t\le C'\nu(H_0)$.
\end{lemma}
\begin{proof}
For fixed $t$, the two measure inequalities in the proof
of Lemma~\ref{cap:open} hold for almost every $y$. For bounded
continuous nonnegative $H_0$ the two integrals depend continuously
on $y$, by weak continuity of the kernel and continuity of $T_t$.
Since $p_z>0$, the inequalities hold for every $y\in U$.
Regularity of the measures extends them to all nonnegative
measurable functions.
Finally change variables $x=\Phi_t(y)$. Since $p_z$ is bounded
below on the compact neighborhood of all images,
\[
 \int_B \nu_y(H_0\circ T_t)\,\dd t
 \le C'\int_{\Phi_B(y)}\nu_x(H_0)p_z(x)\,\dd\lambda^{\otimes m}(x)
 \le C'\nu(H_0),
\]
where $\Phi_B(y)=\{\Phi_t(y):t\in B\}$.
\end{proof}

For a cylinder $G$ and $|\gamma|\le k$ one has
\begin{equation}\label{ftr:diff}
 |\partial_t^\gamma G(T_t h)|
 \le C\sum_{j=0}^{|\gamma|}|\cD_jG(T_t h)|_{E_j}.
\end{equation}
Indeed write $T_t h=h\circ\psi_t$. The derivative in $t_i$
acts by the right field $\partial_i\psi_t/\psi_t'$, smooth with
all required derivatives bounded on the closed parameter ball.
Further differentiations give ordinary response words in these
fields and their parameter derivatives. For a Fourier word of
length $l$ the component expansion used in Section~\ref{sec:7-3}
bounds its value by $C_l(1+\sum |n_i|)^{6l}$ times the sum on the
right of \eqref{ftr:diff}. The same expansion works for the three
low frequencies. Sum against the rapidly decreasing Fourier
coefficients. Truncation converges in the defining integral for
each cylinder word by \eqref{fd:cov}.

Our estimate for the trace holds at every point of $K$.

\begin{theorem}\label{ftr:main}
The restrictions have unique bounded extensions
$\operatorname{Tr}_y:W^{k,p}\to L^p(\nu_y)$ satisfying
\begin{align}
 \sup_{y\in K}\|\operatorname{Tr}_y G\|_{L^p(\nu_y)}
      &\le C_K\|G\|_{k,p},\label{ftr:est}\\
 \int\operatorname{Tr}_y G\,\dd\nu_y&=R_zG(y).
\end{align}
For every $G\in W^{k,p}$, the function
$y\mapsto\|\operatorname{Tr}_y G\|_{L^p(\nu_y)}$ is continuous
on $\Omega_z$.
\end{theorem}
\begin{proof}
Since $kp>m$ and $T_0 h=h$, point evaluation on $W^{k,p}(B)$
gives, for $G\in\cC$,
\[
 |G(h)|^p\le C\sum_{|\gamma|\le k}\int_B
                  |\partial_t^\gamma G(T_t h)|^p\,\dd t .
\]
Integrate in $h$ and use \eqref{ftr:diff} and Lemma~\ref{ftr:mov}
to obtain
\[
 \int |G|^p\,\dd\nu_y
 \le C\sum_{j=0}^k \int_B\!\int
      |\cD_jG(T_th)|_{E_j}^p\,\nu_y(\dd h)\,\dd t
 \le C'\|G\|_{k,p}^p .
\]
Take a finite cover of $K$. Completion gives \eqref{ftr:est},
and \eqref{cap:trace} gives the identity of means. Weak continuity
gives continuity of the norm for cylinders. The error in the norms
for any approximating sequence is uniform on $K$ by
\eqref{ftr:est}.
\end{proof}

\begin{example}\label{ftr:conditionalvariance}
For $p=2$, $2k>m$ and a real cylinder $G$, the difference between
the two operations is measured by
\[
 \|\operatorname{Tr}_y G-R_zG(y)\|_{L^2(\nu_y)}^2
     =R_z(G^2)(y)-R_zG(y)^2 .
\]
This identity holds at every interior level. In particular,
for $G=f(Q)$ with $f$ smooth, the right hand side vanishes.
Indeed, by Proposition~\ref{advm:grid}, approximate $G$ by
cylinders in $W^{k,4}$, apply the product bound
\eqref{fd:prodineq} to their squares, and use \eqref{ftr:est} and
\eqref{cap:trace} to pass to the limit.
\end{example}

\passage{sub:9-5-4}

A single representative realizes the restriction at every level,
with the exceptional set on each fibre measured under its own law.
For $G\in W^{k,p}$ choose cylinders $G_n$ with
$\sum_n\|G_n-G\|_{k,p}<\infty$ and set
$G^\sharp=\lim_nG_n$ where the limit exists and zero elsewhere.
Then
\[
 G^\sharp=G\quad\nu\text{-almost surely},\qquad
 G^\sharp=\operatorname{Tr}_yG\quad\nu_y\text{-almost surely for every }y .
\]
Indeed, for each $y$ the $L^1(\nu_y)$ norms of the differences
from the trace are summable. The same argument applies under $\nu$.

There is also a capacity estimate at the original exponent for
localized functions of $m\ge1$ marks, now without a restriction on $kp$.
Fix $\chi\in C_c^\infty(\Omega_z)$. For smooth $f$ on $\T^m$ put
$G=(\chi f)(Q)$. Then
\begin{equation}\label{ftr:level}
 c_{k,p}(|G|>a)\le C a^{-1}\|f\|_{W^{k,p}(\T^m)},\qquad a>0 .
\end{equation}
Indeed write $\chi f=(1-\Delta)^{-k/2}g$ on the torus.
For $|\alpha|\le k$ the multipliers
$(\ii\xi)^\alpha(1+|\xi|^2)^{-k/2}$ satisfy the periodic
Mikhlin bounds. Thus the potential maps $L^p$ continuously
to $W^{k,p}$. For the converse expand
$(1+|\xi|^2)^k=\sum_{|\alpha|\le k}c_\alpha \xi^{2\alpha}$
and use
\[
 \widehat g(\xi)=\sum_{|\alpha|\le k}c_\alpha
 \frac{(-\ii\xi)^\alpha}{(1+|\xi|^2)^{k/2}}\,
                  \widehat{\partial^\alpha(\chi f)}(\xi).
\]
Applying the same bounds to these multipliers gives $\|g\|_p\asymp\|\chi f\|_{W^{k,p}}$.
Positivity of the heat semigroup gives almost everywhere
\[
 |\chi f|\le(1-\Delta)^{-k/2}|g|
 =\frac1{\Gamma_{\rm E}(k/2)}
   \int_0^\infty t^{k/2-1}e^{-t} e^{t\Delta}|g|\,\dd t ,
\]
where $\Gamma_{\rm E}$ is Euler's gamma function. Multiply it by
a nonnegative smooth cutoff equal to one near $\operatorname{supp}\chi$
and supported in the chamber. By \eqref{cap:ext} its composition
with $Q$, divided by $a$, is admissible and has the required norm.
The threshold set is open since $G$ is continuous.
For $f\in W^{k,p}(\T^m)$ take smooth approximants with errors at
most $2^{-3n}$. Apply \eqref{ftr:level} to their differences with
thresholds $2^{-n}$ and sum over $n\ge N$. Off open sets of
$c_{k,p}$ cost $O(2^{-2N})$ the sequence converges uniformly.
Letting $N$ increase as in Proposition~\ref{cap:qc} gives
\eqref{ftr:level} for the resulting quasi-continuous version.

The restriction estimate concerns the full response frame. For the
stationary process, only horizontal directions contribute to the
bracket. In the next chapter we return to the horizontal energy.

\EndHeading{Notes and comments}
The integration by parts argument and the construction of
generalized functionals on Wiener space are described in
\cite[Section 2.1]{N}. For the absolute continuity criterion based
on rank, see \cite[Theorem 1.7]{EM} and the result on measures
in \cite[Corollary 1.12]{DPR}. In applying the criterion to
inverse marks, rank is a question about evaluations of vector
fields on the circle. Estimates of inverse moments require
additional information about the law of the points.

The representation by matching quantum lengths used in
Section~\ref{ch:08} draws on \cite{BJ,PS,U}. The estimates at
criticality use the results on critical Gaussian multiplicative
chaos in \cite{Pow}. The comparison of the second order domains
for each fixed set of marks leaves open the question of
approximation in the operator graph norm as the sets increase.
\chapter{The response semigroup and stochastic integration}\label{pt:IV}

Let $X$ be the stationary welding diffusion of Section~\ref{sec:2-5}
and let $\E$ denote expectation under its path law. For a real
observable $F\in L^2(\nu)$ write $P_t=e^{-tA}$, where $A=D^*D$.
Two properties of the horizontal derivative $D$ will be used in
this chapter. We have
\[
 \E[F(X_t)F(X_0)]=\|P_{t/2}F\|_2^2
\]
and, if $F\in\Dom D$,
\[
 \lim_{t\downarrow0}\frac1t\E|F(X_t)-F(X_0)|^2=2\|DF\|_2^2 .
\]
We shall first study the correlation of a Fourier score and the
effect of retaining only finitely many inverse marks. Bounds for
the laws of these marks will then allow us to examine the functional
inequalities of the full form. Finally we shall construct Brownian
coordinates from the marks and identify the stochastic integral
which accounts for the second limit.

\section{The spectrum of the response operator}\label{ch:10}

Suppose that $G=Au$ with $u\in\Dom A$. By
Proposition~\ref{new:mbr}, the generator martingale $M^u$ satisfies
\[
 \int_0^T G(X_s)\,\dd s=M_T^u+u(X_0)-u(X_T),\qquad
 \E|M_T^u|^2=2T\|Du\|_2^2 .
\]
The two boundary values involve $u$, whereas the second moment
of the martingale involves only $Du$. This suggests looking for
a condition on $G$ under which the gradients of approximate
solutions converge even when the equation $Au=G$ has no solution
in $L^2(\nu)$.

\subsection{The potential equation}\label{sec:10-1}
Writing $Au=\delta Du$ suggests a problem that makes sense without
a potential. Among fields with prescribed divergence $G$, find
one of least $L^2$ norm. Its squared norm will turn out to be the
integral of the stationary correlation of $G$.

\passage{sub:10-1-1}

\label{ch:op}\label{bk:17}

Retain the horizontal frame $e_j$, $j=(n,\tau)$, and write
$D_j=D_{e_j}$, $\rho_j=D_j^*1$. Unless otherwise specified,
norms and inner products of state functions are in $L^2(\nu)$.
For the closed response gradient $D$ we use
\begin{align*}
 \Gamma(F,G)&=\langle DF,DG\rangle_H,\quad \Gamma(F)=\Gamma(F,F),
 &\mathcal E(F,G)&=\E_\nu\Gamma(F,G),\\
 A&=D^*D,\qquad L=-A,\qquad P_t=e^{-tA},
 &\mathcal E(F)&=\mathcal E(F,F).
\end{align*}
The closed form on $\Dom D=\Dom A^{1/2}$ is conservative,
symmetric and strongly local. By Section~\ref{sec:2-5} and \cite[Theorems 1.2 and 1.6]{D},
$\ker A=\R1$ and for $F\in\cC$,
\begin{equation}\label{op:core}
 LF=\sum_j(D_j^2 F-\rho_jD_jF)\in L^\infty(\nu)
\end{equation}
with absolute convergence in $L^2$. Throughout we use the
Friedrichs realization determined by the form.

Write $L^2_0$ for the orthogonal
complement of $1$ and $E_A$ for the spectral resolution of $A$.
For $G\in L^2_0$ let $\mu_G(B)=\|E_A(B)G\|_2^2$ and put
\[
 \|G\|_{-1}^2=\int_{(0,\infty)}x^{-1}\,\mu_G(\dd x)
             \ \in[0,\infty].
\]
Let $\Pi$ denote orthogonal projection in $L^2(\nu;H)$ onto
$\overline{\operatorname{Ran}D}$. The infimum over the empty set
is $+\infty$. If the infimum is attained, write $V_G$ for the
field of smallest norm with divergence $G$.

For example, if $G=\delta V$ and $F\in\Dom D$, then
\[
 |\langle G,F\rangle_2|=|\langle V,DF\rangle_2|
      \le\|V\|_2\mathcal E(F)^{1/2}.
\]
To find the least possible constant, we first describe the
orthogonal projection $\Pi$.

For $F\in L^2(\nu)$ and $t>0$ the spectral calculus gives
\begin{equation}\label{op:heat}
 \|DP_tF\|_2^2\le(2et)^{-1}\|F\|_2^2,\qquad
 2\int_0^t\|DP_sF\|_2^2\,\dd s
      =\|F\|_2^2-\|P_tF\|_2^2 .
\end{equation}
Indeed $xe^{-2tx}\le(2et)^{-1}$ and the integral of
$2xe^{-2sx}$ is $1-e^{-2tx}$. Moreover $P_tF\to\E_\nu F$
in $L^2$ as $t\to\infty$, by dominated convergence off zero.
For $0<\alpha<1$, substitution and integration by parts give
\[
 \|A^{\alpha/2}F\|_2^2
 =\frac{\alpha}{\Gamma_{\rm E}(1-\alpha)}
    \int_0^\infty t^{-1-\alpha}
           \langle F,(I-P_t)F\rangle_2\,\dd t ,
\]
where $\Gamma_{\rm E}$ is Euler's gamma function. This identity
also characterizes the fractional domain.

To separate the gradient from the scalar operator, define $U_A$
on $\operatorname{Ran} A^{1/2}$ by $U_A A^{1/2}F=DF$. Since
\[
 \|A^{1/2}F\|_2=\|DF\|_2,\qquad
 \overline{\operatorname{Ran} A^{1/2}}=(\ker A)^\perp=L^2_0 ,
\]
$U_A$ extends isometrically to $L^2_0$. Extend it by zero on
constants. Then $U_AU_A^*=\Pi$ and $U_A^*U_A$ is centering.

The corresponding nonnegative operator on $L^2(\nu;H)$ is
$DD^*$. For $V$ in this space and $\epsilon>0$ consider the
variational equation
\[
 \epsilon\langle u_\epsilon,F\rangle_2+\mathcal E(u_\epsilon,F)
 =\langle V,DF\rangle_2,\qquad F\in\Dom D.
\]

\begin{proposition}\label{op:vector}
For $t\ge0$,
\begin{align*}
 \Dom\delta&=\{V:U_A^*V\in\Dom A^{1/2}\},
 & \delta V&=A^{1/2}U_A^*V,\\
 e^{-tDD^*}&=I-\Pi+U_A P_tU_A^*,
 & DP_tF&=e^{-tDD^*}DF\quad(F\in\Dom D).
\end{align*}
The variational equation has a unique solution $u_\epsilon\in\Dom D$.
As $\epsilon\downarrow0$,
\[
 \E_\nu u_\epsilon=0,\qquad
 Du_\epsilon\longrightarrow\Pi V,\qquad
 \sqrt\epsilon\,u_\epsilon\longrightarrow0\quad\text{in }L^2 .
\]
\end{proposition}
\begin{proof}
Pair $DF=U_A A^{1/2}F$ with $V$ and use self-adjointness of
$A^{1/2}$. On $\ker\delta$ the vector operator vanishes. Its
restriction to the orthogonal complement is $U_A A U_A^*$ with domain
$U_A(\Dom A\cap L^2_0)$, by the just established domain formula.
This proves both semigroup identities. For the variational equation put
\[
 u_\epsilon=A^{1/2}(\epsilon+A)^{-1}U_A^*V,\qquad
 Du_\epsilon=U_A A(\epsilon+A)^{-1}U_A^*V .
\]
Substitution proves the equation. Testing with $F=1$ gives
centering and testing the difference of two solutions against
itself gives uniqueness. On the spectral space of $U_A^*V$ the
multipliers
$x/(\epsilon+x)$ and $\sqrt{\epsilon x}/(\epsilon+x)$
are uniformly bounded and converge to $1$ and $0$ for $x>0$.
\end{proof}

\passage{sub:10-1-2}

Let $\dot H^1$ denote the completion of $\Dom D$ modulo constants
for the norm $\|DF\|_2$. The gradient maps $\dot H^1$ isometrically
onto $\operatorname{Ran}\Pi$. Its dual $\dot H^{-1}$ admits a
particularly useful representation. For $V\in L^2(\nu;H)$ set
\[
  (\partial^* V)(F)=\langle V,DF\rangle_2 .
\]
Then $\|\partial^* V\|_{\dot H^{-1}}=\|\Pi V\|_2$ and every
functional has this form by the Riesz representation theorem.
Its restriction to $\Dom D$ has an $L^2$ density precisely when
$V\in\Dom\delta$. To decide whether every centered $L^2$ function
is such a density, consider the bottom of the centered spectrum.

\begin{definition}\label{op:gap-def}
The \emph{spectral gap} of the horizontal form is
\[
 \Lambda(\nu)=
 \inf_{\substack{F\in\Dom D\\\operatorname{Var}_\nu F>0}}
             \frac{\mathcal E(F)}{\operatorname{Var}_\nu F}.
\]
\end{definition}

\begin{proposition}\label{op:gap}
The gap satisfies
\begin{align*}
 \Lambda(\nu)&=\inf\operatorname{spec}(A|_{L^2_0}),&
 \|P_t|_{L^2_0}\|_{2\to2}&=e^{-t\Lambda(\nu)},\\
 \Lambda(\nu)>0
 &\ \Longleftrightarrow\ \operatorname{Ran}D\text{ is closed}
 & &\ \Longleftrightarrow\ \operatorname{Ran}\delta=L^2_0 .
\end{align*}
\end{proposition}
\begin{proof}
For the first line integrate over the spectrum and test on
nonzero spectral projections near its lower edge. On
$\Dom D\cap L^2_0$ a positive gap is equivalent to
\[
               \|F\|_2\le C\|DF\|_2 .
\]
This estimate gives closed range by completeness. Conversely,
when the range is closed the inverse into the centered graph is
bounded by the closed graph theorem. If the lower
bound holds, $\delta U_A A^{-1/2}G=G$ for $G\in L^2_0$. If $\delta$
is onto $L^2_0$, the inverse of its restriction to
$\Dom\delta\cap\operatorname{Ran}\Pi$ is bounded by closedness.
Writing $F=\delta V$ with $\|V\|_2\le C\|F\|_2$ gives
$\|F\|_2^2\le C\|F\|_2\|DF\|_2$ for centered $F\in\Dom D$.
\end{proof}

\passage{sub:10-1-3}

We now return to a single $G$. The integral of
$\langle G,P_tG\rangle_2=\|P_{t/2}G\|_2^2$ is defined even when
infinite. Recall that $V_G$ denotes the solution of $\delta V=G$
of least norm when it exists.

\Needspace{7\baselineskip}
\begin{theorem}\label{op:pot}
For $G\in L^2_0$,
\begin{align}
 \|G\|_{-1}
 &=\sup_{\substack{F\in\cC\\ \mathcal E(F)\le1}}
       |\E_\nu[GF]|
 =\inf_{\substack{V\in\Dom\delta\\\delta V=G}}\|V\|_2 ,
 \label{op:dual}\\
 \|G\|_{-1}^2
 &=\int_0^\infty \langle G,P_tG\rangle_2\,\dd t .
 \label{op:gk}
\end{align}
If $\|G\|_{-1}<\infty$, the unique minimizer is
\begin{equation}\label{op:R}
 V_G=\lim_{\epsilon\downarrow0}D(\epsilon+A)^{-1}G
      =\Pi V\qquad(\delta V=G)
\end{equation}
in $L^2(\nu;H)$. Moreover,
\[
 G\in\operatorname{Ran}A
 \quad\Longleftrightarrow\quad
 \int_{(0,\infty)}x^{-2}\,\mu_G(\dd x)<\infty .
\]
\end{theorem}
\begin{proof}
Since $\cC$ is a form core we may take the supremum over $\Dom D$.
If $\|G\|_{-1}<\infty$, then
\[
 |\langle G,F\rangle_2|
 =|\langle A^{-1/2}G,A^{1/2}F\rangle_2|
 \le\|G\|_{-1}\mathcal E(F)^{1/2}.
\]
For the reverse inequality take $F_n=A^{-1}E_A([1/n,n])G$.
Each $F_n$ belongs to $\Dom A$ since the multiplier vanishes
near zero and outside $[1/n,n]$.
As $n\to\infty$,
\[
 \langle G,F_n\rangle_2=\mathcal E(F_n)
   =\int_{[1/n,n]}x^{-1}\,\mu_G(\dd x)
   \uparrow\|G\|_{-1}^2 .
\]
Normalize $F_n$ by its energy norm whenever that norm is positive.
This also proves the assertion when the supremum is infinite.

For $\delta V=G$ the supremum is bounded by $\|V\|_2$.
If $\|G\|_{-1}<\infty$, Proposition~\ref{op:vector} gives
\[
 V_G=U_A A^{-1/2}G,\qquad \delta V_G=G,\qquad
 V-V_G\in\ker\delta=(\operatorname{Ran}\Pi)^\perp.
\]
Thus $V_G=\Pi V$ and $\|V\|_2^2=\|G\|_{-1}^2+\|V-V_G\|_2^2$.
Moreover
\[
 \|D(\epsilon+A)^{-1}G-U_A A^{-1/2}G\|_2^2
 =\int\frac{\epsilon^2}{x(\epsilon+x)^2}\,\mu_G(\dd x)
       \longrightarrow0 .
\]
The integrand is bounded by $x^{-1}$. Tonelli's theorem applied
to $e^{-tx}$ gives \eqref{op:gk}. Finally, the spectral inverse
$A^{-1}G$ exists in $L^2_0$ exactly when
$\int x^{-2}\,\mu_G(\dd x)<\infty$. In that case the spectral
measure of $A^{-1}G$ is $x^{-2}\mu_G(\dd x)$. Its second moment
is $\|G\|_2^2$, so $A^{-1}G\in\Dom A$.
\end{proof}

\begin{example}\label{op:variance}
For real $G\in L^2_0$, the covariance at times $s,t$ is
$\langle G,P_{|s-t|}G\rangle_2$. Integrating on the two triangles
of $[0,T]^2$ gives
\[
 \frac1T\E\left|\int_0^T G(X_s)\,\dd s\right|^2
   =2\int_0^\infty (1-t/T)_+\|P_{t/2}G\|_2^2\,\dd t
   \uparrow 2\|G\|_{-1}^2 .
\]
In particular, if $G=\delta V$, the limit equals $2\|\Pi V\|_2^2$.
\end{example}

\subsection{Spectral measures of the Fourier scores}\label{sec:10-2}
For a centered function the first moment of its spectral measure
is its energy. By \eqref{op:dual} the reciprocal moment is the
minimum squared norm of a field with that divergence. For a Fourier
score at frequency $k$ we shall show that, after rescaling time by
$k^{-2}$ and normalizing the measure, these moments tend to $1/2$
and $2$. Their product tending to one will force concentration.

\passage{sub:10-2-1}

\label{ch:high}\label{bk:18}

Put $l_j(x)=e^{\ii jx}$,
$\omega_0=1$, $\omega_{\pm1}=2$ and
$\omega_j=d_{|j|}=|j|^3-|j|$ for $|j|\ge2$. Write $u_j=l_j/\sqrt{\omega_j}$
for $j\in\Z$. The transposition identity is bilinear.
Complex norms and energies use the Hermitian convention
$\mathcal E(F)=\E_\nu\langle DF,DF\rangle_{\rm Herm}$.
Write $S_j=\rho_{u_j}$ for the complex linear extension of the score.
The three low scores are those of \cite[Lemma 3.1]{U}, with $S_0=0$.
The horizontal indices form $I=\{j\in\Z:|j|\ge2\}$. By
Theorem~\ref{fd:response}, for $k\ge2$,
\begin{equation}\label{hi4:score}
 g_k=\|S_k\|_2^2=\alpha_\kappa+\frac{2}{k^2-1},
 \qquad \alpha_\kappa=\frac{1+6(\sqrt{\kappa}/2+2/\sqrt{\kappa})^2}{12}.
\end{equation}
Let $\pi_k$ be the spectral probability of $A/k^2$ in the unit
vector $S_k/\sqrt{g_k}$, and set
$C_k(t)=g_k^{-1}\langle P_{t/k^2}S_k,S_k\rangle_2$.
We shall see that either real unit mode at $k$ gives the same
spectral probability and correlation.

By the spectral theorem,
\[
 C_k(t)=\int e^{-tx}\,\pi_k(\dd x),\quad
 \int x\,\pi_k(\dd x)=\frac{\mathcal E(S_k)}{k^2g_k},\quad
 \int\frac{\pi_k(\dd x)}x=\frac{k^2\|S_k\|_{-1}^2}{g_k}.
\]

We shall estimate the first moment by the metric connection.
For the reciprocal moment we shall apply the Lie bracket twice,
keeping one frequency fixed in the second commutation.

Let $R_\alpha$ denote translation by $\alpha$ on $\T$.
The unitary action $F(h)\mapsto F(h\circ R_\alpha)$ intertwines
the derivative with rotation of its input. This follows by
conjugating the defining flows. The form is invariant and hence
every spectral projection commutes with rotations. Transposition
identifies the action on scores with the corresponding orthogonal
action on their fields. For any bounded real spectral multiplier,
the matrix of its pairings on the real score pair at $k$ is
symmetric and commutes with all plane rotations. It is therefore
scalar, and cross pairings at distinct positive frequencies vanish
by integration over $\alpha$. Since
$S_k=(\rho_{k,c}+\ii\rho_{k,s})/\sqrt2$, where
$\rho_{k,\tau}=\rho_{e_{k,\tau}}$, the assertion about real modes
follows. Truncation gives the same conclusion for positive
unbounded multipliers on their form domains.

The full frame extends $H$ by the three low modes. For integers $m,k$
use the connection coefficient from \cite[(3.4)]{U},
\[
 c(m,k)=\frac12\left(m-k-
 \frac{(m+2k)\omega_m+(2m+k)\omega_k}{\omega_{m+k}}\right).
\]
The corrected score Hessian $H^\rho(v,w)=D_v\rho_w-\rho_{\nabla_v w}$
has uniformly bounded operator norm almost surely by
\cite[Lemma 3.2]{U}. Consequently
\begin{equation}\label{hi4:der}
 D_{u_m} S_k=H^\rho(u_m,u_k)+
 \ii c(m,k)\sqrt{\frac{\omega_{m+k}}{\omega_m\omega_k}}\,S_{m+k},
 \qquad
 \sum_m\|H^\rho(u_m,u_k)\|_2^2\le C_\kappa .
\end{equation}
For $r,k\ge2$ substitution gives
\[
 c(r,k)=-\frac{(2r+k)d_k}{d_{r+k}},\qquad
 c(-r,k)=
 \begin{cases}
 -(r+k),&r\le k-2,\\
 -(r+k)/2,&|r-k|\le1,\\
 0,&r\ge k+2 .
 \end{cases}
\]
In the middle case the numerator of the fraction defining $c$
vanishes. In particular for $m\in I$,
\[
 |c(m,k)|\sqrt{\omega_{m+k}/\omega_k}\le C k .
\]
For positive $m$ this uses $(2m+k)(k/(k+m))^{3/2}\le C k$.
For negative $m$ it follows directly from the three cases.
Since $S_{-k}=\overline{S_k}$, \eqref{hi4:der} and the minimal
and maximal domain identity of \cite[Proposition 3.7]{U} give
\[
 S_k\in\Dom D,\qquad \|DS_k\|_2\le C_\kappa |k|\quad(k\in I).
\]

For the leading term in the energy put
$a_{m,k}=c(m,k)\sqrt{\omega_{m+k}/\omega_k}/k$.
For $k\ge 8$ and $|m|\le k/2$, $m\in I$, the displayed coefficients
give $|a_{m,k}+1|\le C |m|/k$ and $g_{k+m}=\alpha_\kappa+O_\kappa(k^{-2})$.
The remaining weights satisfy
$\sum_{|m|>k/2}\omega_m^{-1}=O(k^{-2})$. Hence
\[
 \sum_{m\in I}\frac{|a_{m,k}|^2\|S_{m+k}\|_2^2}{\omega_m}
 =\alpha_\kappa\sum_{m\in I}\omega_m^{-1}+O_\kappa(k^{-1})
 =\alpha_\kappa/2+O_\kappa(k^{-1}).
\]
Here $\sum_{r\ge2}1/d_r=1/4$ by partial fractions, and the error
from $|m|\le k/2$ is bounded by
$C_\kappa k^{-1}\sum_{m\in I}|m|/\omega_m$. In \eqref{hi4:der}
the Hessian part divided by $k$ has norm $O_\kappa(k^{-1})$ in
the Hilbert sum. More explicitly, the reverse triangle inequality
gives
\[
 \left|\frac{\mathcal E(S_k)^{1/2}}{k}-
  \left(\sum_{m\in I}
  \frac{|a_{m,k}|^2\|S_{m+k}\|_2^2}{\omega_m}\right)^{1/2}\right|
 \le \frac{C_\kappa}{k}.
\]
Both quantities are bounded. Squaring gives
$k^{-2}\mathcal E(S_k)=\alpha_\kappa/2+O_\kappa(k^{-1})$.

\passage{sub:10-2-2}

For the estimates below we need
$\|S_m\|_\infty\le C_\kappa\sqrt{|m|}$ for $m\in I$.
Indeed, for the normalized univalent map $f$ the stress series
of \cite[Section 5]{C} is
\[
 \alpha_\kappa Sf(z)+(f'(z)/f(z))^2
    =z^{-2}+\sum_{m\ge1}t_m z^{m-2},
 \qquad S_m=\ii\overline{t_m}/\sqrt{d_m}\quad(m\ge2),
\]
where $Sf$ is the Schwarzian. The Schwarzian bound and the
quarter theorem give absolute value at most
$C_\kappa(1-|z|)^{-2}$ on $1/2\le|z|<1$, as in
Lemma~\ref{lem:ordered-univalent}. Apply Cauchy's estimate at $1-1/m$.
Thus the score products below are integrable, and the directional
product rule of Section~\ref{sec:7-3} applies.

For $k,m,k-m\in I$ put
\[
 b_{k,m}=(k-2m)\sqrt{\frac{\omega_k}{\omega_{k-m}\omega_m}} .
\]
For $k\ge16$ let $I^{[k]}=\{m\in I:|m|\le k/4\}$ and
$B_k^2=\sum_{m\in I^{[k]}}b_{k,m}^2$.
The commutator $[D_{u_{k-m}},D_{u_m}]=\ii b_{k,m}D_{u_k}$
on $\cC$ follows from the right bracket $[v,w]=v'w-vw'$.
For the complexification, \eqref{op:dual} holds with the
bilinear pairing $\E_\nu[GF]$, by conjugating the test function
in the Hilbert space identity. For a complex cylinder $F$
the bracket gives
\begin{equation}\label{hi4:br}
 \ii b_{k,m}\E_\nu[S_k F]
  =\E_\nu[S_{k-m}D_{u_m}F]-\E_\nu[S_mD_{u_{k-m}}F].
\end{equation}
In the first term we shall sum the derivatives of $F$ over $m$.
For the second term we need an extra factor $k^{-1}$.

\begin{lemma}\label{hi4:err}
For $m\in I^{[k]}$ and $r=k-m-2$,
\[
 |\E_\nu[S_mD_{u_{k-m}}F]|
 \le\frac{C_\kappa}{k}\left(
  \sqrt{|m|}\,\|D_{u_2} F\|_2+
  |m|\,\|D_{u_r} F\|_2\right).
\]
\end{lemma}
\begin{proof}
Write $D_{u_{k-m}}=[D_{u_r},D_{u_2}]/(\ii b_{k-m,2})$
with $|b_{k-m,2}|\ge c k$. The numerator after transposition is
\[
 \E_\nu[(S_r S_m-D_{u_r}S_m)D_{u_2} F]
 -\E_\nu[(S_2 S_m-D_{u_2} S_m)D_{u_r} F].
\]
Since $r\ge2|m|$ and $r-|m|\ge2$, the coefficient of $S_{r+m}$
in $D_{u_r} S_m$ vanishes for $m<0$, by reversal of both signs
in $c$. For $m>0$ it has modulus
\[
 (2r+m)\frac{\sqrt{d_m}}{\sqrt{d_r d_{r+m}}}
 \le C m^{3/2}/r^2.
\]
Thus $\|D_{u_r} S_m\|_2\le C_\kappa$, while
$\|D_{u_2} S_m\|_2\le C_\kappa |m|$ by the positive moment
bound. The products satisfy
\[
 \|S_r S_m\|_2\le\|S_r\|_2\|S_m\|_\infty\le C_\kappa\sqrt{|m|},
 \qquad
 \|S_2 S_m\|_2\le\|S_2\|_\infty\|S_m\|_2\le C_\kappa .
\]
Divide by $|b_{k-m,2}|$ and apply Cauchy--Schwarz.
\end{proof}

\passage{sub:10-2-3}

The two commutations give enough control near the bottom of the
spectrum to bound the error in the correlation for all positive
times.

\begin{theorem}\label{hi4:main}
As $k\to\infty$,
\begin{align}
 k^{-2}\mathcal E(S_k)&=\tfrac12\alpha_\kappa+O_\kappa(k^{-1}),
 & k^2\|S_k\|_{-1}^2&=2\alpha_\kappa+
 O_\kappa(k^{-1}\log k),\label{hi4:mom}\\
 \int\frac{(x-1/2)^2}{x}\,\pi_k(\dd x)&=O_\kappa(k^{-1}\log k),
 &\pi_k&\Longrightarrow\delta_{1/2} .\label{hi4:conc}
\end{align}
The correlations satisfy
\begin{equation}\label{hi4:cov}
 \sup_{t\ge0}|C_k(t)-e^{-t/2}|+
 \int_0^\infty |C_k(t)-e^{-t/2}|\,\dd t
 \le C_\kappa\frac{\log k}{k},\qquad k\ge2.
\end{equation}
\end{theorem}
\begin{proof}
By the energy computation above it remains to bound the
reciprocal moment. On $I^{[k]}$,
\[
 b_{k,m}=\frac{k}{\sqrt{\omega_m}}\big(1+O(|m|/k)\big),\qquad
 |b_{k,m}|\le C k |m|^{-3/2}.
\]
In particular,
\[
 \left|B_k^2-\frac{k^2}{2}\right|
 \le C k\sum_{m\in I^{[k]}}\frac{|m|}{\omega_m}
       +k^2\sum_{m\in I\setminus I^{[k]}}\omega_m^{-1}
 \le C' k .
\]
Multiply \eqref{hi4:br} by $b_{k,m}$ and sum. For the first
term use Cauchy--Schwarz in $m$ and the frame identity
$\sum_{m\in I}\|D_{u_m}F\|_2^2=\mathcal E(F)$. For the second
use Lemma~\ref{hi4:err} and injectivity of $m\mapsto k-m-2$.
In fact,
\[
 \sum_{m\in I^{[k]}}|m|^{-1/2}\|D_{u_{k-m-2}}F\|_2
 \le \Big(\sum_{m\in I^{[k]}}|m|^{-1}\Big)^{1/2}\|DF\|_2 .
\]
This gives
\begin{align*}
 B_k^2|\E_\nu[S_k F]|
 &\le B_k\max_{m\in I^{[k]}}\sqrt{g_{k-m}}\,\|DF\|_2\\
 &\quad+C_\kappa\sum_{m\in I^{[k]}}
 \left(|m|^{-1}\|D_{u_2}F\|_2+
      |m|^{-1/2}\|D_{u_{k-m-2}}F\|_2\right)\\
 &\le\big(B_k\sqrt{\alpha_\kappa+O_\kappa(k^{-2})}
                  +C_\kappa\log k\big)\|DF\|_2 .
\end{align*}
Use \eqref{op:dual} and test the reverse bound with
$\overline{S_k}\in\Dom D$ by form density. We obtain
\[
 \frac{k^2g_k^2}{\mathcal E(S_k)}
 \le k^2\|S_k\|_{-1}^2
 \le \frac{k^2}{B_k^2}
   \left(\max_{m\in I^{[k]}}\sqrt{g_{k-m}}
         +\frac{C_\kappa\log k}{B_k}\right)^2 .
\]
Both ends equal $2\alpha_\kappa+O_\kappa(k^{-1}\log k)$. This completes
\eqref{hi4:mom}.

The first and reciprocal moments of $\pi_k$ are respectively
$1/2+O_\kappa(k^{-1})$ and $2+O_\kappa(k^{-1}\log k)$.
Since $(x-1/2)^2/x=x-1+1/(4x)$ is bounded away from zero
outside each neighborhood of $1/2$ in $(0,\infty)$, we obtain
\eqref{hi4:conc}.

To get the same order of error for the correlations, subtract
the linear term before estimating the exponential. Put
\[
 r_t(x)=e^{-tx}-e^{-t/2}+te^{-t/2}(x-1/2)\ge0 .
\]
We have $\int_0^\infty r_t(x)\,\dd t=4(x-1/2)^2/x$.
The bound $\sup_{t\ge0} r_t(x)\le C(x-1/2)^2/x$ follows from
Taylor's formula and $\sup_t t^2e^{-t/4}<\infty$ on $1/4\le x\le1$,
and from $r_t(x)\le C(1+x)$ elsewhere. Now
\[
 C_k(t)-e^{-t/2}=\int r_t(x)\,\pi_k(\dd x)
            -te^{-t/2}\int(x-1/2)\,\pi_k(\dd x).
\]
Since $r_t\ge0$, the supremum and the time integral of the
first term are bounded, respectively, by
\[
 C\int \frac{(x-1/2)^2}{x}\,\pi_k(\dd x),\qquad
 4\int \frac{(x-1/2)^2}{x}\,\pi_k(\dd x).
\]
The second term is $O_\kappa(k^{-1})$ in both norms since
$\int(x-1/2)\,\pi_k(\dd x)=O_\kappa(k^{-1})$. For the finitely many smaller frequencies use
$S_k=\delta u_k$ and \eqref{op:gk}. This proves \eqref{hi4:cov}.
\end{proof}

\subsection{The first layer of scores}\label{sec:10-3}
On Wiener space the Ornstein--Uhlenbeck semigroup acts by a scalar
on each homogeneous chaos \cite[Section 1.4]{N}. For weldings,
even the action on single integrals calls for a spectral estimate.
Right rotations separate distinct frequencies in all the pairings,
so we can pass from the preceding estimates to arbitrary square
summable combinations of scores.

\passage{sub:10-3-1}
\label{ly:ch}

Retain the complex scores $S_n$, their variances $g_{|n|}$
and the index set $I=\{n:|n|\ge2\}$ of Section~\ref{sec:10-2}.
For the horizontal integrals of Section~\ref{sec:3-5} we have
$U_0=1$. Thus the first layer is given by
\[
 \mathcal K_{0,1}=\overline{\Span}\{S_n:n\in I\},\qquad
 F_b=\sum_{n\in I} b_n S_n,\quad
 \|F_b\|_2^2=\sum_{n\in I}g_{|n|}|b_n|^2 .
\]
Indeed all the scores have mean zero, and right rotations act
on them by distinct characters. Write $\Pi_{0,1}$ for the
orthogonal projection onto $\mathcal K_{0,1}$ and $|b|_s^2=\sum_{n\in I}|n|^{2s}|b_n|^2$.

In the following formulas $b\in\ell^2(I)$, $1<p<\infty$.
A weak gradient means the simultaneous scalar tests of
\eqref{fd:weak}, with $L^p$ integrability of the array.
By Theorem~\ref{mey:domain} this is precisely the graph of $D_p$. Powers of $A$ are taken on the orthogonal complement of constants.

A squared norm in the first formula is taken to be infinite outside
the domain of the corresponding power.

\begin{theorem}\label{ly:main}
For $-1\le s\le1$,
\begin{equation}\label{ly:eq}
 \|A^{s/2}F_b\|_2^2
   =\sum_{n\in I}|b_n|^2 g_{|n|}|n|^{2s}
             \int x^s\,\pi_{|n|}(\dd x)\asymp_\kappa |b|_s^2 .
\end{equation}
Moreover,
\begin{align*}
 \|F_b\|_p&\asymp_{p,\kappa}|b|_0,\\
 F_b\in\Dom D_p&\ \Longleftrightarrow\ |b|_1<\infty,\\
 \|DF_b\|_{L^p(H)}&\asymp_{p,\kappa}|b|_1
                 \quad (|b|_1<\infty).
\end{align*}
\end{theorem}
\begin{proof}
\emph{Spectral powers.}
For bounded multipliers the pairings between distinct frequencies
vanish by rotation invariance. Apply this to $x^s\wedge M$ on
$(0,\infty)$ and let $M\to\infty$ to get the equality in
\eqref{ly:eq}. The first and reciprocal moments are uniformly
bounded by Theorem~\ref{hi4:main} and, at the finitely many low
frequencies, by $S_n\in\Dom D$ and $S_n=\delta u_n$.
For $|s|\le1$, $x^s\le x+x^{-1}$ and
\[
 1\le\int x^s\,\pi_k(\dd x)\int x^{-s}\,\pi_k(\dd x).
\]
This gives the norm equivalence. More precisely, uniformly
in $|s|\le1$,
\[
 |x^s-2^{-s}-s(1/2)^{s-1}(x-1/2)|\le C(x-1/2)^2/x ,
 \qquad
 \int x^s\,\pi_k(\dd x)=2^{-s}+O_\kappa(k^{-1}\log k).
\]
The scalar bound follows by Taylor expansion on $[1/4,1]$ and
comparison with $x+x^{-1}$ outside.

\emph{The first derivative in $L^p$.}
For finitely supported $b$ the deterministic integral estimate of
Theorem~\ref{thm:common} gives $\|F_b\|_p\le C_p |b|_0$.
For $p'=p/(p-1)$,
\[
 \alpha_\kappa |b|_0^2\le\|F_b\|_2^2
 \le\|F_b\|_p\|F_b\|_{p'}\le C_{p'}\|F_b\|_p |b|_0 .
\] In \eqref{hi4:der} the part involving $H^\rho$ is bounded in
the fibre by $C_\kappa |b|_0$. For the other part set
$v_b=\sum b_n u_n$. Orthogonality of the output frequencies
for fixed $m$ gives
\[
 \sum_{m\in I}|\nabla_{u_m}v_b|_{\HH}^2
 \le C\sum_{m\in I}\omega_m^{-1}\sum_n n^2|b_n|^2 .
\]
Here we used the bound following \eqref{hi4:der} and conjugation.
For $p\ge2$ apply Minkowski's inequality and
Proposition~\ref{prop:lp-score} to obtain
\[
 \left\|\left(\sum_{m\in I}|\rho_{\nabla_{u_m}v_b}|^2
         \right)^{1/2}\right\|_p
 \le \left(\sum_{m\in I}\|\rho_{\nabla_{u_m}v_b}\|_p^2\right)^{1/2}
 \le C_{p,\kappa}|b|_1 .
\]
For $p<2$ use the $L^2$ bound. These estimates give a weak
gradient in $L^p$, hence $F_b\in\Dom D_p$ by
Theorem~\ref{mey:domain}. Conversely \eqref{ly:eq} gives
\[
 c_\kappa |b|_1^2\le \|DF_b\|_2^2
 \le \|DF_b\|_p\|DF_b\|_{p'}
 \le C_{p',\kappa}\|DF_b\|_p |b|_1.
\]
For $|b|_1<\infty$, apply these estimates to differences of finite
partial sums and use closedness of $D_p$.

Conversely, if $F_b$ has weak gradient $Y$, average its right
translates
against the Fej\'er kernel of order $N$. Conjugating the basis
flows rotates each real plane isometrically, so the weak gradient
of the average has norm at most $\|Y\|_p$ by Minkowski. Its
coefficients are $(1-|n|/(N+1))_+ b_n$. The finite lower bound
gives
\[
 \sum_{n\in I} n^2(1-|n|/(N+1))_+^2 |b_n|^2
 \le C_{p,\kappa}\|Y\|_p^2.
\]
Monotone convergence proves necessity.
\end{proof}

\begin{example}\label{ly:series}
Take $b_n=n^{-1/2-\alpha}$ for $n\ge2$ and zero for $n\le-2$,
where $0<\alpha<1$. For $0\le s\le1$,
\[
 F_b\in\Dom A^{s/2}
 \quad\Longleftrightarrow\quad \sum_{n\ge2}n^{2s-1-2\alpha}<\infty
 \quad\Longleftrightarrow\quad s<\alpha .
\]
In particular $b_n=1/n$ on the positive half of $I$ gives a first
integral in every finite $L^p$ which has no weak gradient in any
$L^p$ with $p>1$.
\end{example}

\passage{sub:10-3-2}

The correlation estimate controls both the projection of the
evolved score onto the first layer and the component orthogonal
to it. Let $Q_N$ project onto the closed span of $S_n$ with
$|n|\ge N$, $N\ge2$.
Define $M$ on the layer by $M S_n=n^2 S_n/2$ with its diagonal
self-adjoint domain. We regard $e^{-tM}Q_N$ as an operator on
the whole space.

\begin{proposition}\label{ly:leak}
For $N\ge2$,
\begin{align*}
 \sup_{t\ge0}\|\Pi_{0,1} P_t Q_N-e^{-tM}Q_N\|_{2\to2}
   &\le C_\kappa N^{-1}\log N,\\
 \sup_{t\ge0}\|(I-\Pi_{0,1})P_tQ_N\|_{2\to2}^2
   &\le C_\kappa N^{-1}\log N.
\end{align*}
For every $t>0$, $P_t\Pi_{0,1}$ is compact.
\end{proposition}
\begin{proof}
In the normalized basis of scores, $\Pi_{0,1}P_t\Pi_{0,1}$
is diagonal with entries $C_{|n|}(n^2t)$. The first estimate
therefore follows from \eqref{hi4:cov}. Orthogonality under right rotations gives the
exact identity
\[
 \|(I-\Pi_{0,1})P_tF_b\|_2^2
   =\sum_n |b_n|^2 g_{|n|}
    \left(C_{|n|}(2n^2t)-C_{|n|}(n^2t)^2\right).
\]
The quantity in parentheses is nonnegative and, for $k=|n|$
and $s=n^2t$, at most
\[
 |C_k(2s)-e^{-s}|+2|C_k(s)-e^{-s/2}|
 \le C_\kappa k^{-1}\log k .
\]
This proves the second estimate. For fixed
$t>0$ the norm of $P_tQ_N$ tends to zero, leaving a finite rank
approximation $P_t(\Pi_{0,1}-Q_N)$.
\end{proof}

This compactness has a consequence for variations with small energy.
For any sequence $F_j\in\Dom D$ with $F_j\rightharpoonup0$
in $L^2$ and $\sup_j\mathcal E(F_j)<\infty$, compactness of
the adjoint $\Pi_{0,1}P_t$ gives
\[
 \limsup_j\|\Pi_{0,1} F_j\|_2
 \le \limsup_j\|\Pi_{0,1} P_tF_j\|_2+
             \sqrt{t\sup_j\mathcal E(F_j)}
 =\sqrt{t\sup_j\mathcal E(F_j)} .
\]
Letting $t\downarrow0$ gives $\Pi_{0,1} F_j\to0$ in $L^2$.

\subsection{Observation of finitely many marks}\label{sec:10-4}
We next compare two ways of evolving an observation. One can run
the stationary welding diffusion and condition on the initial
marks, or one can evolve by the form restricted to functions of
those marks. We shall see that the two procedures differ even for
one mark, and measure the difference by a conditional variance.

\passage{sub:10-4-1}

\label{ch:finite}\label{bk:19}

Throughout this subsection the diffusion and the restricted form
use the horizontal frame.

Fix $m\ge1$ distinct labels $z=(z_1,\ldots,z_m)$ on $\T$. Put
$q_y(h)=h^{-1}(y)$ and $Q_z=(q_{z_i})_{i=1}^m$. Let $\Omega_z$
be the connected chamber of distinct points in the cyclic order of
$z$, with $\Omega_z=\T$ for $m=1$. Write
\[
 \mu_z=(Q_z)_*\nu=p_z\,\lambda^{\otimes m},\qquad
 G_{ij}(x)=K(x_i-x_j),\qquad
 K(r)=2\sum_{n\ge2}\frac{\cos(nr)}{n^3-n}.
\]
By Theorem~\ref{an:main}, $p_z$ is positive and analytic in
$\Omega_z$. The matrix $G$ is positive definite by the Vandermonde
argument of Lemma~\ref{ac:angles}. Its diagonal entries are
$K(0)=1/2$ and its remaining entries are smooth since, off zero,
Abel summation gives
\[
 K''(r)+K(r)=2\log(2|\sin(r/2)|)+2\cos r
\]
first in distributions and then classically.
Let $J_z:L^2(\mu_z)\to L^2(\nu)$ be the isometry $J_z f=f(Q_z)$.
Set
\[
 \Pi_z=J_zJ_z^*,\qquad R_t^z=J_z^*P_tJ_z,\qquad
 \mathcal E_z(f,g)=\int_{\Omega_z}\nabla f^\top G\nabla g\,\dd\mu_z .
\]
Here $\Pi_z$ is conditional expectation given $Q_z$ and
$(R_t^z f)(Q_z(X_0))=\E[f(Q_z(X_t))\mid Q_z(X_0)]$.
We use the closure from $C_c^\infty(\Omega_z)$ for $\mathcal E_z$.
Write $\mathcal E_z(f)=\mathcal E_z(f,f)$ and let $A_z$ be the associated nonnegative self-adjoint operator.

Let $B(h,u)$ be the angular drift in
\cite[Propositions 3.5 and 4.2]{D}, given almost surely by
$\sum_j\rho_j(h)e_j(u)$.
Put $B_z(h)=(B(h,q_{z_i}(h)))_{i=1}^m$ and
\[
 b_z(x)=\E_\nu[B_z\mid Q_z=x],\qquad
 C_z(x)=\operatorname{Cov}_\nu(B_z\mid Q_z=x),\qquad
 a(x)=G(x)^{-1}\mathbf 1,
\]
where $\mathbf 1$ is the column of ones. The choice of $a$
corresponds to a common rotation of the marks, since $Ga=\mathbf1$.

We first identify the generator on the chamber. For real
$f,g\in C_c^\infty(\Omega_z)$ the response chain rule and \cite[Proposition 4.2]{D} give
\begin{align}
 LJ_z f
 &=\sum_{i,j}G_{ij}(Q_z)\partial_i\partial_j f(Q_z)
                 + B_z^\top\nabla f(Q_z),\label{fi:generator}\\
 \mathcal E(J_z f,J_z g)&=\mathcal E_z(f,g).\label{fi:form}
\end{align}
Indeed $D_j(\phi(q_{z_i}))=-\phi'(q_{z_i})e_j(q_{z_i})$
for smooth periodic $\phi$, and
\[
 \sum_j e_j(q_{z_i})e_j(q_{z_a})=K(q_{z_i}-q_{z_a}).
\]
The product rule for bounded functions in the generator domain
with bounded gradients gives \eqref{fi:generator} for trigonometric
polynomials in the angles. This rule follows by testing the scalar
form against products and using its first derivative rule.
Extend $f$ by zero to the torus and approximate in $C^2$ by
trigonometric polynomials. Boundedness of $B$ and closedness of
$L$ give the formula. In particular \eqref{fi:form} proves
closability.

\begin{proposition}\label{fi:generator-th}
The form domain is
\[
 \Dom\mathcal E_z=\left\{f\in L^2(\mu_z)\cap H^1_{\rm loc}(\Omega_z):
                 \int \nabla f^\top G\nabla f\,\dd\mu_z<\infty\right\}.
\]
On $C_c^\infty(\Omega_z)$,
\begin{equation}\label{fi:projection}
 -A_z f=J_z^*LJ_z f=p_z^{-1}\operatorname{div}(p_z G\nabla f),
 \qquad (b_z)_i=p_z^{-1}\sum_j\partial_j(p_z G_{ij}).
\end{equation}
The space $C_c^\infty(\Omega_z)$ is an operator core for $A_z$.
\end{proposition}
\begin{proof}
By local ellipticity and positivity of $p_z$ the form domain is
contained in the displayed space. For the reverse inclusion take
$f$ in that space and truncate at $\pm n$. The omitted
gradient has squared energy at most the integral of
$\nabla f^\top G\nabla f$ on $\{|f|\ge n\}$. For bounded $f$ use
the cutoffs $\chi_R$ of Proposition~\ref{col:distance}, with
$0\le\chi_R\le1$, $\chi_R\to1$ and
$\nabla\chi_R^\top G\nabla\chi_R\le C_m/R^2$. For $m=1$ use
$\chi_R=1$. The product rule gives
\[
 \mathcal E_z(f-\chi_R f,f-\chi_R f)
 \le 2\int(1-\chi_R)^2\nabla f^\top G\nabla f\,\dd\mu_z
                +2C_mR^{-2}\|f\|_2^2\longrightarrow0 ,
\]
where the left side denotes the gradient integral.
Mollify the compactly supported product in local coordinates.
This also gives $1\in\Dom\mathcal E_z$ with zero energy.

Integrating \eqref{fi:form} by parts gives \eqref{fi:projection}
against compactly supported tests. Comparison with
\eqref{fi:generator} using coordinate cutoffs identifies $b_z$
and gives its smooth version in the chamber.
For the core assertion suppose $u\in L^2(\mu_z)$ is orthogonal
to $(I+A_z)C_c^\infty(\Omega_z)$. In distributions
$\operatorname{div}(p_zG\nabla u)=p_z u$. Interior elliptic
regularity for smooth locally uniformly elliptic coefficients gives
$u\in C^\infty(\Omega_z)$. Test against $\chi_R^2 u$ for real $u$,
or apply the argument to real and imaginary parts. Completing the
square gives
\[
 \|\chi_R u\|_2^2+\mathcal E_z(\chi_R u,\chi_R u)
 =\int u^2\nabla\chi_R^\top G\nabla\chi_R\,\dd\mu_z
 \le C_mR^{-2}\|u\|_2^2 .
\]
Hence $u=0$. Density of the range gives the core assertion since
$\|(I+A_z)f\|_2$ is equivalent to the operator graph norm.
\end{proof}

The form restriction also has an intrinsic description,
\begin{equation}\label{fi:intersection}
 J_z\Dom\mathcal E_z=\Dom D\cap\operatorname{Ran}J_z .
\end{equation}
The inclusion from left to right follows from \eqref{fi:form} by
closure. For the converse, if $J_zf\in\Dom D$, then
\[
 |\langle f,A_z g\rangle|=|\mathcal E(J_z f,J_z g)|
 \le\|DJ_z f\|_2\|A_z^{1/2}g\|_2 .
\]
This holds on the operator core and hence on $\Dom A_z$.
Take $g={\bf1}_{[0,n]}(A_z)f$ and let $n$ increase. The resulting
bound $\|A_z^{1/2}g\|_2\le\|DJ_z f\|_2$ proves \eqref{fi:intersection}.

\passage{sub:10-4-2}

To detect the part of the drift hidden from $Q_z$, choose a
deterministic label $y$ in each gap of the target configuration.
We shall observe these labels one at a time.
For $m=1$ there is a single gap, the complement of the
marked point. Given $x\in\Omega_z$, let $I_y(x)$ denote the
corresponding open gap of the source configuration. For $u\in I_y(x)$ set
\[
 w_y(x,u)=\frac{p_{(z,y)}(x,u)}{p_z(x)},\quad
 k(x,u)=(K(x_j-u))_{j=1}^m,\quad v(x,u)=a(x)^\top k(x,u).
\]
The conditional density of $q_y$ given $Q_z=x$ is $w_y(x,\cdot)$
relative to $\lambda$ for almost every $x$. Let $b_z^y(x,u)$
denote the first $m$ components of $b_{(z,y)}(x,u)$, using
\eqref{fi:projection}.

\begin{lemma}\label{fi:transport}
Throughout the enlarged chamber,
\begin{equation}\label{fi:rotation}
 w_y(x,u)\,a(x)^\top(b_z^y(x,u)-b_z(x))
    =\partial_u\big[(v(x,u)-1)w_y(x,u)\big].
\end{equation}
\end{lemma}
\begin{proof}
Subtract the two formulas \eqref{fi:projection} for the drifts.
Using $p_{(z,y)}=p_z w_y$ gives
\[
 w_y(b_z^y-b_z)=G\nabla_x w_y+\partial_u(k w_y).
\]
Right rotation invariance and continuity of the densities give
$w_y(x+t\mathbf1,u+t)=w_y(x,u)$.
Consequently $\mathbf1^\top\nabla_x w_y=-\partial_u w_y$.
Multiply the preceding vector identity by $a^\top$.
\end{proof}

We now use the extra marks to estimate the conditional variance
of the drift. This variance also measures the failure of the
semigroup identity for the observed transition operators.

\begin{theorem}\label{fi:memory}
For $\mu_z$-almost every $x$,
\begin{equation}\label{fi:variance}
 a(x)^\top C_z(x)a(x)>0 .
\end{equation}
For $t>0$,
\begin{equation}\label{fi:defect}
 R_{2t}^z-(R_t^z)^2
 =J_z^*P_t(I-\Pi_z)P_tJ_z\ \ge0,\qquad R_{2t}^z\ne(R_t^z)^2 .
\end{equation}
For $f\in C_c^\infty(\Omega_z)$,
\begin{equation}\label{fi:first}
 \lim_{t\downarrow0}t^{-2}
 \langle f,(R_{2t}^z-(R_t^z)^2)f\rangle
 =\int \nabla f^\top C_z\nabla f\,\dd\mu_z .
\end{equation}
The process $Q_z(X)$ fails to be Markov in its natural filtration
on every interval of positive length.
\end{theorem}
\begin{proof}
The vector $b_z^y(x,u)$ is the conditional mean of $B_z$ given
$(Q_z,q_y)=(x,u)$. By conditional Jensen, for almost every $x$,
\[
 C_z(x)\ \ge\ \int_{I_y(x)}
      (b_z^y-b_z)(b_z^y-b_z)^\top w_y(x,u)\,\lambda(\dd u)
\]
as quadratic forms. The null set can be chosen simultaneously for
the finitely many $y$. Evaluating at $a(x)$ only after conditioning
requires no integrability of $G^{-1}$ near the boundary. By
\eqref{fi:rotation},
\begin{equation}\label{fi:lower}
 a^\top C_z a\ \ge\
 \int_{I_y(x)}
   \frac{|\partial_u((v-1)w_y)|^2}{w_y}\,\lambda(\dd u).
\end{equation}
Fix such an $x$ for which the conditional densities integrate to
one. If the left side vanished, $(v-1)w_y$ would be constant in
each gap. At every endpoint $x_i$, $k(x,x_i)$ is the $i$th
column of $G$, so $v(x,x_i)=1$. Since $K\in C^1(\T)$,
$|v(x,u)-1|\le C(x)\operatorname{dist}_{\T}(u,x_i)$.
A nonzero constant would contradict integrability of $w_y$ at
the endpoint. Strict positivity of every $w_y$ now implies
$v(x,\cdot)\equiv1$ by continuity. But
$\int v(x,u)\lambda(\dd u)=0$ because $K$ has no constant mode.
This proves \eqref{fi:variance}.

Self-adjointness gives the factorization in \eqref{fi:defect}.
Its quadratic form equals $\|(I-\Pi_z)P_tJ_z f\|_2^2$.
Use \eqref{fi:generator} and the generator limit in $L^2$ to obtain
\[
 t^{-1}(I-\Pi_z)P_tJ_z f\longrightarrow
       (B_z-b_z(Q_z))^\top\nabla f(Q_z).
\]
Taking squared norms proves \eqref{fi:first}.

If the defect operator were zero for
one $t>0$, the range of $J_z$ would be invariant under $P_t$ and,
by self-adjointness, would reduce it. Functional calculus with
$s\mapsto s^{r/t}$ on $[0,1]$ gives invariance under $P_r$
for every $r>0$. By \eqref{fi:first} the integral on its right
would vanish for all $f$. Test with each coordinate times a smooth
cutoff equal to one on a smaller coordinate ball. A countable cover
gives $C_z=0$ almost everywhere, contradicting \eqref{fi:variance}.
If the observed process were Markov on an interval of positive
length, choose three times $s,s+t,s+2t$ in that interval with
$t>0$ and write $Y_r=Q_z(X_r)$. For bounded $f$, stationarity
and the Markov property of $Y$ would imply
\[
 R_{2t}^z f(Y_s)=\E[f(Y_{s+2t})\mid Y_s]
      =\E[R_t^z f(Y_{s+t})\mid Y_s]=(R_t^z)^2 f(Y_s).
\]
By density this contradicts \eqref{fi:defect}.
\end{proof}

\passage{sub:10-4-3}

For a single mark the first trigonometric mode gives an explicit
comparison of the two correlations.

For $m=1$ right rotations give $p_z=1$, so $b_z=0$ and
$A_z=-\tfrac12\partial_x^2$. Let $F=e^{\ii q_z}$ and let
$\mu_F$ denote its spectral probability measure under $A$ in
the complexification. Then
\[
 \int s\,\dd\mu_F(s)=\tfrac12,\qquad
 \int(s-\tfrac12)^2\,\dd\mu_F(s)
   =\|(L+\tfrac12)F\|_2^2
   =\E_\nu |B_z|^2>0 .
\]
Indeed \eqref{fi:generator} gives the norm identity, and
\eqref{fi:variance} gives strict positivity. Thus
\begin{equation}\label{fi:strict}
 \E\cos(q_z(X_t)-q_z(X_0))
 =\int e^{-ts}\,\dd\mu_F(s)>e^{-t/2}\qquad(t>0)
\end{equation}
by strict convexity. Since $\E_\nu F=0$ and $\mu_F$ has positive
variance and mean $1/2$, it charges $(0,1/2)$. Consequently
$\Lambda(\nu)<1/2$.

\passage{sub:10-4-4}

If after each observation we restart the welding with its
conditional equilibrium law given the current marks, the
transition over $n$ equal steps is $(R_{t/n}^z)^n$. As the mesh
tends to zero this procedure recovers the chamber semigroup.

\begin{proposition}\label{fi:product}
For $f\in L^2(\mu_z)$ and $t\ge0$,
\begin{equation}\label{fi:repeated}
 (R_{t/n}^z)^n f\longrightarrow e^{-tA_z}f
          \qquad\text{in }L^2(\mu_z).
\end{equation}
For $\alpha>0$,
\begin{equation}\label{fi:order}
 J_z^*(\alpha+A)^{-1}J_z-(\alpha+A_z)^{-1}
            \ \ge0
\end{equation}
and the difference is nonzero.
\end{proposition}
\begin{proof}
For $r>0$ put $H_r=(I-R_r^z)/r$. Then $0\le rH_r\le I$
by spectral positivity of $P_r$. By \eqref{fi:generator} and
\eqref{fi:projection}, $H_r g\to A_zg$ on the operator core.
Hence
\[
 \|(I+H_r)^{-1}(I+A_z)g-g\|_2\le\|(A_z-H_r)g\|_2
       \longrightarrow0 .
\]
The range on the core is dense, so the resolvents converge
strongly. For fixed $t>0$ approximate $e^{-ts}$ uniformly on
$[0,\infty)$ by polynomials in $(1+s)^{-1}$.
This gives $e^{-tH_{t/n}} f\to e^{-tA_z}f$. By scalar calculus,
\[
 \|(R_{t/n}^z)^n-e^{-tH_{t/n}}\|_{\rm op}
 \le\sup_{0\le u\le1}|(1-u)^n-e^{-nu}|\longrightarrow0 .
\]
Indeed the difference is at most $e^{-n^{1/3}}$ for
$u\ge n^{-2/3}$, and otherwise $n|\log(1-u)+u|\le 2n^{-1/3}$
for large $n$. At $t=0$ both sides of \eqref{fi:repeated} equal $f$.

Set $U=(\alpha+A)^{-1}J_z f$ and
$V=J_z(\alpha+A_z)^{-1} f$.
The two variational equations give
$\alpha\langle U-V,V\rangle+\mathcal E(U-V,V)=0$. Therefore
\[
 \langle J_z f,U-V\rangle=\alpha\|U-V\|_2^2+\mathcal E(U-V,U-V)
 \ge0 ,
\]
which is \eqref{fi:order}.
If the difference vanished as an operator, $\operatorname{Ran}J_z$
would be invariant under $(\alpha+A)^{-1}$ and thus under $P_t$
by functional calculus. This contradicts \eqref{fi:defect}.
\end{proof}

\subsection{Approximation by increasing families of marks}\label{sec:10-5}
In \eqref{fi:repeated} the labels were fixed and the time step
decreased to zero. We now increase the number of labels. The
restricted forms then approximate the full form, and the chamber
semigroups recover the original evolution.

\passage{sub:10-5-1}

Fix a dense sequence of distinct labels. For the first $m$ labels
of this sequence replace the subscript $z$ by $m$ in the notation
of Section~\ref{sec:10-4}. In particular $A_m$ is the operator of
the restricted horizontal form.
For $\alpha>0$ let
\[
 \|u\|_\alpha^2=\alpha\|u\|_2^2+\mathcal E(u,u),\qquad
 V_m=J_m\Dom\mathcal E_m,\qquad
 S_t^{(m)}=J_m e^{-tA_m}J_m^* .
\]
The spaces $V_m$ are increasing and closed in this norm by
\eqref{fi:intersection}. Write $V=\Dom D$. For a form space
$W=V_m$ or $V$ let $W^0$ be its mean-zero subspace and set
\[
 \Lambda_k(W)=\inf_{\substack{U\subset W^0\\ \dim U=k}}
       \ \sup_{0\ne f\in U}\frac{\mathcal E(f,f)}{\|f\|_2^2},
 \qquad
 C_{\rm LS}(W)=\sup_{\substack{f\in W\\\mathcal E(f,f)>0}}
     \frac{\operatorname{Ent}_\nu(f^2)}{2\mathcal E(f,f)} ,
\]
where $\operatorname{Ent}_\nu(g)=\int g\log(g/\E_\nu g)\,\dd\nu$
for nonnegative $g$ of finite positive mass, with $0\log0=0$. Set $\operatorname{Ent}_\nu(0)=0$.
These variational levels include the bottom of the essential
spectrum when there are too few discrete eigenvalues. In particular $\Lambda_1(V)=\Lambda(\nu)$ as defined in Section~\ref{sec:10-1}. Write $C_{\rm LS}(\nu)=C_{\rm LS}(V)$.

\passage{sub:10-5-2}

Let $\epsilon_m$ be the largest angular gap of the first $m$
labels. Then $\epsilon_m\to0$ by compactness. Put
$\ell(r)=1+\log(2\pi/r)$ for $0<r\le2\pi$.
Use the cylinder core $\cC$ of smooth functions of finitely many
graph averages $J_{a,b}(h)=\int a(x)b(h(x))\,\lambda(\dd x)$.
We estimate the errors for the original horizontal operator $A$,
before taking conditional expectations on a grid.

\begin{proposition}\label{fi:graph}
For $F\in\cC$ there are $F_m\in V_m\cap\Dom A$ with
\begin{align*}
 \|F_m-F\|_\infty&\le C_F\epsilon_m,\\
 \|D(F_m-F)\|_{L^\infty(\nu;H)}
     &\le C_F\epsilon_m\sqrt{\ell(\epsilon_m)},\\
 \|A(F_m-F)\|_\infty&\le C_{F,\kappa}\epsilon_m\ell(\epsilon_m).
\end{align*}
\end{proposition}
\begin{proof}
Order the labels cyclically as $y_1,\ldots,y_m$ and put
$y_{m+1}=y_1+2\pi$ in a lift. On each interval
$[y_j,y_{j+1})$ replace $b$ by its left endpoint value to obtain
$b_m$. In an increasing lift of the inverse map,
\[
 J_{a,b_m}=\frac1{2\pi}\sum_{j=1}^m b(y_j)
                       \int_{q_{y_j}}^{q_{y_{j+1}}}a(x)\,\dd x .
\]
This depends only on the observed points, and the approximation
error is bounded by $\|a\|_\infty\|b'\|_\infty\epsilon_m$.

Let $k_u=K(\cdot-u)\in H$. For $c=b,b_m$ the formulas for target
functions of bounded variation in \cite[Lemma 3.2, Proposition 3.3 and Section 3.4]{D} give
$J_{a,c}\in\Dom A$ and
\begin{align}
 DJ_{a,c}&=\frac1{2\pi}\int a(q_y)k_{q_y}\,\dd c(y),\notag\\
 LJ_{a,c}&=-\frac1{2\pi}\int
     \left(\tfrac12 a'(q_y)+a(q_y)B(h,q_y)\right)\dd c(y).
 \label{fi:stieltjes}
\end{align}
For the second formula, integration by parts gives
\[
 \tfrac12 J_{a'',c}
 =-\frac1{4\pi}\int_\T a'(q_y)\,\dd c(y),\qquad
 \sum_j\rho_j D_jJ_{a,c}
 =\frac1{2\pi}\int_\T a(q_y)B(h,q_y)\,\dd c(y).
\]
In the last identity the sum converges in $L^2$ since
$\sum_j\|\rho_j\|_2\|e_j\|_\infty<\infty$.
By the Fourier series and \cite[Proposition 3.5]{D}, at angular
distance $r$,
\[
 \|k_u-k_v\|_H^2=2(K(0)-K(r))\le Cr^2\ell(r),\qquad
 |B(h,u)-B(h,v)|\le C_\kappa r\ell(r).
\]
Thus the integrands in \eqref{fi:stieltjes}, as functions of
the inverse angle, have moduli bounded by constants times
$\omega_\gamma(r)=r\ell(r)^\gamma$, for $\gamma=1/2,1$ respectively.
Both moduli extend continuously by zero at zero. On $(0,2\pi]$,
\[
 \omega_\gamma'=\ell^{\gamma-1}(\ell-\gamma)\ge0,\qquad
 \omega_\gamma''=-\frac{\gamma}{r}\ell^{\gamma-2}(\ell+1-\gamma)\le0 .
\]

The step approximation uses left endpoints, so the derivative
measure $\dd b_m$ assigns to the right endpoint $y_{j+1}$ the mass
$\int_{y_j}^{y_{j+1}} b'(y)\,\dd y$. Put
$\delta_j=y_{j+1}-y_j$ and $r_j=q_{y_{j+1}}-q_{y_j}$ in the lift.
Comparing each integral with its right endpoint value costs at most
a constant times
\[
 \frac1{2\pi}\sum_j \delta_j\omega_\gamma(r_j)
 \le\omega_\gamma\left(\frac1{2\pi}\sum_j\delta_j r_j\right)
 \le\omega_\gamma(\epsilon_m),
\]
by concavity, $\delta_j\le\epsilon_m$ and $\sum_j r_j=2\pi$.
This gives a uniform bound even when the inverse gaps $r_j$ have
no common modulus of continuity as functions of the target gaps.

For $F=\Phi(J_1,\ldots,J_d)$ use these steps in every component
to define $F_m$. The gradients and generators of the components
are uniformly bounded by \eqref{fi:stieltjes} and the total
variations of their target functions. The chain rule and
\[
 L\Phi(J)=\sum_i\partial_i\Phi(J)LJ_i+
       \sum_{i,j}\partial_{ij}\Phi(J)\langle DJ_i,DJ_j\rangle_H
\]
for both sets of averages give the three bounds, using bounded
derivatives through order three on their common compact range.
Finally \eqref{fi:intersection} gives $F_m\in V_m$.
\end{proof}

\passage{sub:10-5-3}

We shall use the approximation in the form norm for the
resolvents and in $L^2$ for small times. For $f\in L^2(\nu)$,
$\alpha>0$ and $0<T<\infty$, set
$u=(\alpha+A)^{-1}f$ and $u_m=J_m(\alpha+A_m)^{-1}J_m^* f$.

\begin{theorem}\label{fi:limit}
As $m\to\infty$,
\begin{align}
 \|u-u_m\|_\alpha&=\inf_{v\in V_m}\|u-v\|_\alpha\longrightarrow0,
       \label{fi:res}\\
 \sup_{0\le t\le T}\|S_t^{(m)}f-P_t f\|_2&\longrightarrow0,\label{fi:semi}\\
 \int_0^T\|D(S_t^{(m)}f-P_t f)\|_2^2\,\dd t&\longrightarrow0.
         \label{fi:energy}
\end{align}
For every $k\ge1$,
\begin{equation}\label{fi:ritz}
 \Lambda_k(V_m)\downarrow\Lambda_k(V),\qquad
 C_{\rm LS}(V_m)\uparrow C_{\rm LS}(\nu).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Resolvents and semigroups.}
Proposition~\ref{fi:graph} and the form core property of $\cC$
show that $\bigcup_m V_m$ is dense in $V$ in $\|\cdot\|_\alpha$.
In particular $\Pi_m\to I$ strongly on $L^2(\nu)$.
For $v\in V_m$ the two resolvent identities give
\[
 \alpha\langle u-u_m,v\rangle+\mathcal E(u-u_m,v)=0 .
\]
Thus $u_m$ is the orthogonal projection of $u$ for this inner
product, proving \eqref{fi:res}.

Taking $\alpha=1$, powers of the lifted resolvent converge strongly
by the contraction bound and $J_m^*J_m=I$. Polynomials without
constant term in $(1+s)^{-1}$ approximate every continuous
function vanishing at infinity on $[0,\infty)$. For $\eta>0$
the functions $s\mapsto e^{-ts}$, $\eta\le t\le T$, form a
compact family in the uniform norm. A finite net therefore gives
\eqref{fi:semi} on $[\eta,T]$. For $v\in V_n$, $m\ge n$,
spectral calculus and $(1-e^{-s})^2\le s$ give
\[
 \|S_t^{(m)}v-v\|_2^2\le t\mathcal E(v,v),\qquad
 \|P_t v-v\|_2^2\le t\mathcal E(v,v).
\]
Consequently, for every $m\ge n$,
\[
 \sup_{0\le t\le\eta}\|S_t^{(m)}f-P_t f\|_2
 \le2\|f-v\|_2+2\sqrt{\eta\,\mathcal E(v,v)}.
\]
First approximate $f$ by $v$ and then let $\eta\downarrow0$.

\emph{Energy convergence.}
The identity
\[
 2\int_0^T\|DS_t^{(m)}f\|_2^2\,\dd t
      =\|\Pi_m f\|_2^2-\|S_T^{(m)}f\|_2^2
      \longrightarrow \|f\|_2^2-\|P_T f\|_2^2
      =2\int_0^T\|DP_t f\|_2^2\,\dd t
\]
follows from spectral integration. Every weak limit of the
gradients equals $DP_\cdot f$ by \eqref{fi:semi} and weak
closedness of the graph of $D$ on the product with $[0,T]$.
Indeed the product graph is norm closed by taking a subsequence
converging in both spaces for almost every time. Convergence of
norms gives \eqref{fi:energy}.

\emph{Variational constants.}
The variational levels decrease by inclusion. Approximate a
basis of any $k$-dimensional subspace of $V^0$ in the form norm
by vectors in $V_m$, subtracting their means. Both the $L^2$
and energy Gram matrices converge. The first is eventually
positive definite, so the maximal Rayleigh quotients converge
by uniform convergence on the coefficient unit sphere. Taking
the infimum proves the first limit in \eqref{fi:ritz}.
For the second, assume the increasing limit $C_*$ of the
constants is finite, since otherwise inclusion suffices.
If $f_m\in V_m$ converges to $f$ in form norm, Fatou's lemma
applied along a subsequence and $s\log s\ge-1/e$ yield
\[
 \operatorname{Ent}_\nu(f^2)
 \le\liminf_m\operatorname{Ent}_\nu(f_m^2)
 \le 2C_*\mathcal E(f,f).
\]
Here the normalizing masses converge in $\R$ and zero-energy
functions are constant by local ellipticity on the connected
chamber. Taking the supremum proves \eqref{fi:ritz}.
\end{proof}

For $t=0$ the convergence in \eqref{fi:semi} is strong
convergence of $\Pi_m$ to the identity. For a fixed score this
ensures recovery from the marks. Over all unit directions the
error has a strictly positive limit.

\begin{corollary}\label{new:scoregap}
For each $v\in H$, $\Pi_m\rho_v\to\rho_v$ in $L^2(\nu)$. However,
\[
 \sup_{0\ne v\in H}\frac{\|(I-\Pi_m)\rho_v\|_2}{\|\rho_v\|_2}=1
 \quad(m\ge1),\qquad
 \lim_{m\to\infty}\sup_{|v|_H\le1}
       \|(I-\Pi_m)\rho_v\|_2^2=\alpha_\kappa .
\]
\end{corollary}
\begin{proof}
Strong convergence gives the first assertion. For fixed $m$,
$e_{n,c}\rightharpoonup0$ in $H$ as $n\to\infty$.
Proposition~\ref{new:project} implies
\[
 \|(I-\Pi_m)\rho_{e_{n,c}}\|_2^2
     =g_n-\|\Pi_m\rho_{e_{n,c}}\|_2^2\longrightarrow\alpha_\kappa.
\]
Since $\Pi_m$ is an orthogonal projection this proves the
relative error assertion and the lower bound. Let $P_N$ be
the projection onto the horizontal frequencies up to $N$.
By \eqref{fd:covariance},
\[
 \sup_{|v|_H\le1}\|(I-\Pi_m)\rho_v\|_2
 \le \sup_{|v|_H\le1}\|(I-\Pi_m)\rho_{P_N v}\|_2
       +\left(\alpha_\kappa+\frac{2}{(N+1)^2-1}\right)^{1/2}.
\]
For fixed $N$ the square of the first term is at most
\[
 \sum_{n=2}^N\sum_{\tau=c,s}
       \|(I-\Pi_m)\rho_{e_{n,\tau}}\|_2^2\longrightarrow0.
\]
Let $N\to\infty$.
\end{proof}

By \eqref{fi:ritz} a bound for the logarithmic Sobolev constant
of the full form must be uniform over all finite sets of marks
in a refining sequence. We next examine how the bounds depend
on the spacing of the marks.
\section{Functional inequalities}\label{ch:11}

Consider two distinct labels and the oriented arc joining
their inverse images. The energy density of the arc length
vanishes at a collision. The first question is whether the
law gives enough mass to short arcs to prevent a Poincar\'e
inequality. We shall express the energy in terms of the midpoint
and a new coordinate for the length. A collision then corresponds
to an infinite value of this coordinate.

For a fixed pair the tails in this coordinate have Gaussian
decay for $0<\kappa<4$ and polynomial decay for $\kappa=4$.
A different problem arises when the labels themselves approach
one another. We shall use this second limit to study the
semigroup on the full welding space.

\subsection{A fixed pair of marks below criticality}\label{sec:11-1}
Write $\mu_z$, $\mathcal E_z$ and $A_z$ for the observed law,
the restricted energy and the associated nonnegative operator of
Section~\ref{sec:10-4}. By \eqref{fi:repeated}, the semigroup
studied here is the limit of successive conditionings.

\passage{sub:11-1-1}

\label{ch:pair}\label{bk:20}

Fix distinct labels $z=(z_1,z_2)$. In $\Omega_z$ take the oriented
gap $t=x_2-x_1\bmod 2\pi$ in $(0,2\pi)$ and put
\[
 \begin{aligned}
 y&=x_1+t/2\bmod 2\pi,&
 a(t)&=2(K(0)-K(t)),\\
 s(t)&=\int_\pi^t\frac{\dd u}{\sqrt{a(u)}},&
 c(t)&=\tfrac12(K(0)+K(t)).
 \end{aligned}
\]
Here $y$ is the midpoint of the oriented arc and $s$ is the
energy coordinate of \eqref{col:intrinsic}. A collision takes
$s$ to $-\infty$ or $+\infty$ according to the orientation.
Under $\nu$ these variables are evaluated at $x=Q_z(h)$.

We first take $0<\kappa<4$. We retain $b=\kappa/4$, $D_b$ of
\eqref{ma:critical} and the exponent $\ell$ of the logarithmic
factor in $A_b$ from Section~\ref{sec:8-3}.

Write $C_{\rm LS}(\mu_z)$ for the best $C$ in
$\operatorname{Ent}_{\mu_z}(f^2)\le2C\mathcal E_z(f,f)$.
Use $\lambda_j(A_z)$ for eigenvalues in increasing order with
multiplicities starting at $j=0$ when the resolvent is compact.

For $u\ge0$ and $1<p<\infty$ let
\[
 q_*(u,p)=1+(p-1)\exp\big(2u/C_{\rm LS}(\mu_z)\big),
\]
with $1/\infty=0$.

We first determine the tails of $s(t)$. In this calculation
we shall need the constant term in the expansion at a collision.

By the kernel formula \eqref{col:kernel}, with $r=2\sin(t/2)$,
\begin{equation}\label{pa:kernel}
 a(t)=2r^2\big(\log(1/r)+3/4\big).
\end{equation}
In particular $s$ maps $(0,2\pi)$ increasingly onto $\R$ and
$s(2\pi-t)=-s(t)$. Also $0<c_*\le c(t)\le1/2$ with
$c_*=\min_{u\in\T}c(u)$, by continuity and positive definiteness
away from zero. Write $t(s)$ for the inverse map.
In the coordinates $(y,s)$, rotation invariance and the Jacobian give
\[
 \mu_z(\dd y,\dd s)=\lambda(\dd y)w_z(s)\,\dd s,\qquad
 w_z(s)=p_z(0,t(s))\sqrt{a(t(s))}/(2\pi).
\]
For a test $f$ in these coordinates,
\begin{equation}\label{pa:form}
 \mathcal E_z(f,f)=
 \int_{\T\times\R}\left(c(t(s))|\partial_y f|^2+
                  |\partial_s f|^2\right)\lambda(\dd y)w_z(s)\,\dd s .
\end{equation}
Indeed $\nabla y=(1/2,1/2)^\top$ and
$\nabla s=(-1,1)^\top/\sqrt a$, so
\[
 \nabla y^\top G\nabla y=c(t),\qquad
 \nabla s^\top G\nabla s=1,\qquad
 \nabla y^\top G\nabla s=0.
\]

\begin{lemma}\label{pa:shift}
There is an absolute $c_0>0$ such that, as $t\downarrow0$,
\[
 |s(t)|=\sqrt{2(\log(1/t)+3/4)}+c_0+O(t^2).
\]
Consequently, for $b<1$,
\begin{equation}\label{pa:weight}
 w_z(s)\asymp_{z,\kappa}
 (1+|s|)^{1-2\ell}\exp\big(-D_b(|s|-c_0)^2/2\big),
 \qquad s\in\R .
\end{equation}
\end{lemma}
\begin{proof}
For $0<u\le1$ put $a_0(u)=2u^2(\log(1/u)+3/4)$.
Since $a_0$ is increasing there,
$a(u)=a_0(2\sin(u/2))\le a_0(u)$. Expansion at zero gives
$a(u)/a_0(u)=1+O(u^2)$. Thus
\[
 c_0=\int_1^\pi\frac{\dd u}{\sqrt{a(u)}}-\sqrt{3/2}
       +\int_0^1\left(\frac1{\sqrt{a(u)}}-
                     \frac1{\sqrt{a_0(u)}}\right)\dd u
\]
is finite. The second integral is nonnegative, and $a\le2$ since
$|K|\le K(0)$. Hence
$c_0\ge(\pi-1)/\sqrt2-\sqrt{3/2}>0$.
Now
\[
 \int_t^1\frac{\dd u}{\sqrt{a_0(u)}}
 =\sqrt{2(\log(1/t)+3/4)}-\sqrt{3/2}.
\]
In fact $|a(u)^{-1/2}-a_0(u)^{-1/2}|\le
Cu^2a_0(u)^{-1/2}\le C'u$ on $(0,1]$. The integral of the
difference over $(0,t)$ is thus $O(t^2)$, proving the expansion.

For $t$ near zero, Theorem~\ref{tail:main} gives
\[
 p_z(0,\pm t)\asymp_{z,\kappa}
 t^{D_b-1}(1+\log(1/t))^{-\ell}.
\]
Multiplication by $\sqrt{a(t)}/(2\pi)$ leaves
$t^{D_b}(1+\log(1/t))^{1/2-\ell}$ up to constants. The expansion
of $|s|$ gives
$\log(1/t)=(|s|-c_0)^2/2-3/4+o(1)$.
Use symmetry of the coordinate for the other end, and positivity
and continuity on the intervening compact interval.
\end{proof}

\passage{sub:11-1-2}

We compare the gap law with a Gaussian by matching quantiles.
Let $\gamma$ be standard Gaussian measure on $\R$, with density
$\varphi$ and distribution function $\Phi$. Define $T_z$ by
\[
 \int_{-\infty}^{T_z(\xi)}w_z(s)\,\dd s=\Phi(\xi).
\]

\begin{lemma}\label{pa:quantile}
For $b<1$,
\[
 0<\inf_{\xi\in\R}T_z'(\xi)
    \le\sup_{\xi\in\R}T_z'(\xi)<\infty .
\]
\end{lemma}
\begin{proof}
For $v\to+\infty$ the two tails satisfy
\[
 \int_v^\infty w_z(\pm s)\,\dd s\asymp w_z(\pm v)/v .
\]
Indeed use \eqref{pa:weight} and put $s=v+r/v$. After dividing
by $w_z(\pm v)/v$ the integrand in $r$ is bounded above by
$C(1+r)e^{-D_b r/2}$ for large $v$, and below by a positive
constant for $0\le r\le1$. The same argument gives
$1-\Phi(v)\asymp\varphi(v)/v$.
Taking logarithms in the equality of the corresponding tails,
\[
 \tfrac12 D_b(|T_z(\xi)|-c_0)^2 + O(\log|T_z(\xi)|)
      =\tfrac12\xi^2+O(\log|\xi|).
\]
Hence $|T_z(\xi)|/|\xi|\to D_b^{-1/2}$ at both ends. In particular
\[
 T_z'(\xi)=\frac{\varphi(\xi)}{w_z(T_z(\xi))}
           \asymp\frac{|\xi|}{|T_z(\xi)|}
 \qquad (|\xi|\to\infty).
\]
Use positivity and continuity of the derivative on compact sets.
\end{proof}

For $g(y,\xi)=f(y,T_z(\xi))$ put
\[
 \mathcal E_0(g)=
 \int_{\T\times\R}\left(|\partial_y g|^2+|\partial_\xi g|^2\right)
                        \dd\lambda\,\dd\gamma .
\]
The change of variable preserves $L^p$ norms and entropy. By
\eqref{pa:form} it takes the compactly supported smooth core
bijectively onto the corresponding core, with
\begin{equation}\label{pa:comparison}
 \mathcal E_z(f,f)=\int\left(c(t(T_z(\xi)))|\partial_y g|^2+
          T_z'(\xi)^{-2}|\partial_\xi g|^2\right)\dd\lambda\,\dd\gamma
 \asymp_{z,\kappa}\mathcal E_0(g).
\end{equation}
The equivalence extends to the closed form domains.

\begin{lemma}\label{pa:reference}
For the product form,
\[
 \operatorname{Ent}_{\lambda\otimes\gamma}(g^2)\le 4\pi\mathcal E_0(g).
\]
The eigenvalues, counted with multiplicity, are
$n^2+j$ for $(n,j)\in\Z\times\{0,1,\ldots\}$. The corresponding
eigenfunctions form a complete orthonormal system in the
complexification.
\end{lemma}
\begin{proof}
Let $\gamma_2$ denote standard Gaussian measure on $\R^2$.
We use the Ornstein--Uhlenbeck semigroup \cite[Section 1.4]{N}
in the form
\[
 M_v h(x)=\int h\big(e^{-v}x+\sqrt{1-e^{-2v}}\,u\big)
                      \,\gamma_2(\dd u).
\]
This preserves $\gamma_2$. For smooth bounded $h$ with bounded
first two derivatives and $h\ge\epsilon>0$, differentiation and
Gaussian integration by parts give
\[
 \partial_v M_v h=(\Delta-x\cdot\nabla)M_v h,\qquad
 -\frac{\dd}{\dd v}\operatorname{Ent}_{\gamma_2}(M_v h)
 =\int\frac{|\nabla M_v h|^2}{M_v h}\,\dd\gamma_2
 \le e^{-2v}\int\frac{|\nabla h|^2}{h}\,\dd\gamma_2 .
\]
The bound uses $\nabla M_v h=e^{-v}M_v\nabla h$ and
Cauchy--Schwarz. At infinity the entropy tends to zero by bounded
convergence. Integrate and take $h=G^2+\epsilon$, then let
$\epsilon\downarrow0$. This gives
$\operatorname{Ent}_{\gamma_2}(G^2)\le2\int|\nabla G|^2\,\dd\gamma_2$.
Use $G(u,\xi)=g(2\pi\Phi(u),\xi)$ for smooth compactly supported
$g$. Since $(2\pi\varphi)^2\le2\pi$ and $2\pi\Phi$ sends $\gamma$
to $\lambda$ modulo $2\pi$, the entropy estimate follows.
Lower semicontinuity gives the closed domain assertion.

To identify the spectrum, define normalized Hermite polynomials by
\[
 e^{r\xi-r^2/2}=\sum_{j\ge0}H_j(\xi)\frac{r^j}{\sqrt{j!}} .
\]
Integrating the product at $r,r'$ gives $e^{rr'}$, so these
polynomials are orthonormal. Orthogonality of a function in
$L^2(\gamma)$ to all of them makes its Gaussian Laplace transform
zero by analyticity, hence the function vanishes by Fourier
uniqueness. Differentiating the generating function yields
$-H_j''+\xi H_j'=jH_j$. The functions
$e^{\ii ny}H_j(\xi)$ belong to the form domain by smooth cutoffs
at $|\xi|=R$ and Gaussian integrability of polynomials.
Integration by parts against the core gives the eigenvalue
$n^2+j$. Completeness follows from the two complete bases.
\end{proof}

\passage{sub:11-1-3}

The comparison of forms gives an upper bound for the logarithmic
Sobolev constant. The shift $c_0$ will give a strict lower bound.

\begin{theorem}\label{pa:sub}
For a fixed pair and $0<\kappa<4$,
\begin{align}
 \E_\nu e^{\alpha s(t)^2}<\infty
   &\quad\Longleftrightarrow\quad\alpha<D_b/2,
                       &&\alpha\in\R,\label{pa:exp}\\
 D_b^{-1}&< C_{\rm LS}(\mu_z)<\infty .\label{pa:ls}
\end{align}
The operator $A_z$ has compact resolvent and
\begin{equation}\label{pa:spectrum}
 \lambda_0(A_z)=0,\qquad
 \lambda_j(A_z)\asymp_{z,\kappa} j^{2/3}\quad(j\ge1).
\end{equation}
For $1<p\le q\le q_*(u,p)$,
\begin{equation}\label{pa:hc}
 \|e^{-uA_z} f\|_{L^q(\mu_z)}\le\|f\|_{L^p(\mu_z)} .
\end{equation}
\end{theorem}
\begin{proof}
\emph{Exponential moments and the strict bound.}
At $\alpha=D_b/2$, multiplication of \eqref{pa:weight} by
$e^{\alpha s^2}$ leaves a factor $e^{D_b c_0|s|}$ times a power
of $1+|s|$. Since $c_0>0$, the integral diverges. For other
$\alpha$ the quadratic term decides integrability. This proves
\eqref{pa:exp}.

By \eqref{pa:comparison} and Lemma~\ref{pa:reference} the logarithmic
Sobolev constant $C=C_{\rm LS}(\mu_z)$ is finite.
To see the strict lower bound, choose $\sigma\in\{-1,1\}$ with
$\int\sigma s w_z(s)\,\dd s\le0$. Set
$H(v)=\log\int e^{v\sigma s}w_z(s)\,\dd s$. All derivatives exist
by \eqref{pa:exp}. The test $e^{v\sigma s/2}$ belongs to the form
domain by \eqref{pa:form} and truncation. Applying the inequality
and dividing by $e^{H(v)}$ gives
\[
 vH'(v)-H(v)\le Cv^2/2,\qquad
 H(v)\le vH'(0)+Cv^2/2\le Cv^2/2\quad(v>0)
\]
by integration of $(H(v)/v)'$. On the interval
$c_0+v/D_b\le\sigma s\le c_0+v/D_b+1$,
\eqref{pa:weight} gives, for $v\ge1$,
\[
 H(v)\ge v^2/(2D_b)+c_0 v+(1-2\ell)\log v-O_{z,\kappa}(1).
\]
Indeed, on writing $\sigma s=c_0+v/D_b+x$, the exponent is
\[
 v\sigma s-\tfrac12D_b(\sigma s-c_0)^2
   =\tfrac{v^2}{2D_b}+c_0 v-\tfrac12D_bx^2,\qquad 0\le x\le1.
\]
The term $c_0v$ dominates $|\log v|$, ruling out $C\le D_b^{-1}$.

\emph{Spectral growth.}
For $\|g\|_2^2+\mathcal E_0(g)\le1$ the squared
$L^2$ norm of the projection onto the modes $n^2+j>R$ is at most
$(1+R)^{-1}$. This proves compactness of the embedding for the product form,
hence also for $\mathcal E_z$ by \eqref{pa:comparison}. It gives
compactness of the resolvent by its bounded map into the form
domain. For $R\ge1$ the count of modes $n^2+j\le R$ is comparable
to $R^{3/2}$, by bounding from below with
$|n|\le\sqrt{R/2}$, $j\le R/2$ and from above with
$|n|\le\sqrt R$, $j\le R$. Apply the min--max principle to
\eqref{pa:comparison} to obtain \eqref{pa:spectrum}.

\emph{Hypercontractivity.}
Suppose first that $f$ is bounded above and bounded below by a
positive constant.
Write $g_u=e^{-uA_z}f$, $r=r(u)=1+(p-1)e^{2u/C}$.
By the Markov property and conservation, $g_u$ has the same
upper and lower bounds. For $u>0$ it is differentiable in
$L^2(\mu_z)$ with derivative $-A_z g_u$. Thus the form chain
rule gives
\[
 \frac{\dd}{\dd u}\log\|g_u\|_{r}
 =\frac{r'\operatorname{Ent}_{\mu_z}(g_u^r)
       -4(r-1)\mathcal E_z(g_u^{r/2},g_u^{r/2})}
        {r^2\int g_u^r\,\dd\mu_z}\le0 .
\]
For the last inequality we used $r'=2(r-1)/C$ and the
logarithmic Sobolev inequality for $g_u^{r/2}$. Differentiation
is justified by Taylor expansion on the bounded range, with
remainder controlled by the squared $L^2$ increment.
Strong continuity and the uniform bounds give continuity at
zero. Integrate, use monotonicity of the probability norms
and approximate $|f|$ by bounded positive truncations.
Positivity gives $|e^{-uA_z}f|\le e^{-uA_z}|f|$, and
$L^p$ continuity followed by Fatou's lemma proves \eqref{pa:hc}.
\end{proof}

\subsection{Critical masses and angular densities}\label{sec:11-2}
At $\kappa=4$ the exponent $D_b$ vanishes.
Equation \eqref{tail:crit} gives the logarithmic asymptotic of
a cumulative probability. To estimate the density we need the
probability that a gap lies between two prescribed multiples of
a small scale.

\passage{sub:11-2-1}

Keep $z=(z_1,z_2)$ fixed and write $t$ for the oriented gap of
$Q_z$. Put
\[
 \Delta=\frac{\min(t,2\pi-t)}{2\pi},\qquad
 L(r)=1+\log(1/r),\qquad S=|s(t)|.
\]
The change of variables leading to \eqref{pa:form} still applies
and defines $w_z$ at criticality.

We shall ultimately need two separated source arcs, one at each
endpoint of the gap. We first estimate the mass of one arc and
identify the relative rotation in the boundary length coordinates.

Let $M$ be critical Gaussian multiplicative chaos on $\T$ with
reference measure $\lambda$, covariance
$-2\log|e^{\ii x}-e^{\ii y}|$ and multiplier one. Put
$\mu=M/M(\T)$. In the coupling of \eqref{tail:match}--\eqref{tail:untilt}
there are independent copies $\mu_1,\mu_2$ of $\mu$ and a welding
$h$ of law $\nu$ such that $h_*\mu_1=\mu_2$. Indeed at $\kappa=4$
the capacity tilt and the total mass power both vanish.

For $q>1$, $u>0$ and $A,B>0$ put
\[
 \Phi_{q,u}(A,B)=\left(\frac{A}{A+uB}\right)^q .
\]
In what follows, $\E$ and $\Prob$ refer to the auxiliary fields
or walks in the corresponding construction.

Here $I$ denotes a deterministic arc of normalized length $0<r<1/4$.
At $u=1$ the quantity $\Phi_{q,1}(M(I),M(I^c))$ is $\mu(I)^q$.
For smaller $u$ it is bounded below by $2^{-q}$ on
$\{\mu(I)\ge u\}$. We estimate its expectation uniformly in $u$.

\emph{Comparison of mass ratios.}
If two Gaussian covariances differ by at most $C$ on the sets
carrying $A,B$, their
expectations of $\Phi_{q,u}$ are comparable with constants depending
only on $q,C$. Here $A,B$ are the respective masses in a common
deterministic reference measure, with half the variance subtracted
in the exponential. Let $w_i=d_i\exp(\alpha X_i-
\alpha^2\operatorname{Var}X_i/2)$, where $d_i>0$ are the quadrature
weights and $X_i$ are the regularized field values. Both
$A$ and $A+uB$ are linear functions of the $w_i$ with nonnegative
coefficients. For $D_0=A+uB$, the product rule applied to $A^q D_0^{-q}$
and $\sum_iw_i\partial_i D_0=D_0$ give
\[
 \sum_{i,j} w_iw_j|\partial_{ij}\Phi_{q,u}|
 \le \{q(q-1)+2q^2+q(q+1)\}\Phi_{q,u}.
\]
Under linear covariance interpolation the derivative of the
expectation at multiplier $\alpha<1$ equals
$\frac12\alpha^2\sum_{i,j}\Delta C_{ij}
 \E[w_iw_j\partial_{ij}\Phi_{q,u}]$, with $\Delta C$ the covariance
difference. In this formula the terms with first derivatives
cancel the derivative of the subtracted variance. Thus, writing
$\E_t$ for expectation along the interpolation,
\[
 \left|\frac{\dd}{\dd t}\log\E_t\Phi_{q,u}\right|
 \le 2q^2\alpha^2\max_{i,j}|\Delta C_{ij}|.
\]
Integration gives the comparison. In particular we may use
independent copies on separated sets when their cross covariance
is bounded.

To pass to criticality we first establish the comparison for
$\alpha<1$. Use smooth mollification on compact subintervals of
the charts, and pass from quadrature to integrals at fixed smoothing.
Mollification preserves the bound on the covariance difference.
The subcritical masses converge under these approximations and
transform by the ordinary reference Jacobian for Wick normalization,
as in the proof of Proposition~\ref{rad:main}.
Multiply all masses by the common factor $(1-\alpha)^{-1}$ and let
$\alpha\uparrow1$. The near-critical limit
\cite[Theorem 3.1]{Pow} gives critical masses up to a common
deterministic factor. The ratio is bounded and homogeneous of
degree zero. This proves the comparison on any finite collection
of compact intervals. Independent piecewise constant Gaussian
factors can be conditioned on when taking these limits. Exhaust
the intervals and then the charts by bounded convergence, since
the endpoint sets are countable and the measures nonatomic.

\emph{A single critical mass.}
For a critical mass $Z$ on any of the fixed nonempty intervals
used below with reference density bounded above and below by positive
constants,
\[
 \Prob\{Z>v\}\asymp v^{-1}\quad (v\ge1),\qquad
 \E Z^p<\infty\quad(p<1)
\]
by \cite[Theorems 2.11 and 2.12]{Pow}. The fields here have twice
the covariance normalization of that reference. The angular chart
has smooth covariance correction to $-2\log|x-y|$. For a stationary
field used below the correction has a single cusp proportional to
$|x-y|$ plus a smooth term. This belongs locally to $H^{1+\epsilon}$
for $0<\epsilon<1/2$, since the first derivative in the difference
variable is a sign function plus a smooth function. This verifies
the local hypothesis in \cite[(2.1)]{Pow}.
In particular, for $v>0$,
\begin{equation}\label{crit:ratio}
 \E\left(\frac{Z}{Z+v}\right)^q\asymp_q 1\wedge v^{-1}.
\end{equation}
For $v\ge1$ the lower bound uses $Z>v$. For the upper bound use
\[
 \E[(1\wedge (Z/v))^q]=q v^{-q}\int_0^v x^{q-1}\Prob\{Z>x\}\,\dd x
 \le C_q/v .
\]
For $v<1$ use monotonicity.

\emph{Radial variables.}
Write $x=2\arctan(\sigma e^{-v})$ with $v\in\R$ and
$\sigma\in\{-1,1\}$. The reference measure on each branch is
$\dd v/(2\pi\cosh v)$. Let $B_v$, $v\in\R$, be a two-sided
standard Brownian motion with independent halves. Use a centered
Gaussian field $Y_\sigma$ independent of $B$, of covariance
\[
 \E[Y_\sigma(v)Y_{\sigma'}(w)]
 =2\sum_{l\ge1}(\sigma\sigma')^l e^{-l|v-w|}/l .
\]
Each term is a positive semidefinite kernel, by the covariance
of a stationary Ornstein--Uhlenbeck process multiplied by the
two signs to power $l$. For equal signs the sum is
$-2\log(1-e^{-|v-w|})$. Let $Z_\sigma$ be its stationary critical
measure with reference $\dd v$.

For $x,x'$ corresponding to $(v,\sigma),(w,\sigma')$, respectively,
the chord identity gives
\begin{align*}
 -2\log|e^{\ii x}-e^{\ii x'}|
 &=2{\bf1}_{\{vw>0\}}\min(|v|,|w|)
   +\E[Y_\sigma(v)Y_{\sigma'}(w)]\\
 &\quad+\log(1+e^{-2|v|})+\log(1+e^{-2|w|})-2\log 2 .
\end{align*}
Indeed the radial term comes from
$2\min(v,w)+2(-v)_++2(-w)_+$. The last line is bounded. The series for $Y_\sigma$ converges
against test functions in $L^2$ by the summable variance bound
in the proof of Proposition~\ref{rad:main}.
For $j\in\Z$ define
\[
 I_j=\{v:j\le v<j+1\},\qquad X_j=\sqrt2 B_j-2|j| .
\]
Replacing $B_v$ by $B_j$ on $I_j$ changes the covariance of the
Brownian term $\sqrt2 B$ by at most two. Its Wick factor on $I_j$
at criticality is $\exp(\sqrt2 B_j-|j|)$. Since
$(2\pi\cosh v)^{-1}\asymp e^{-|j|}$, the preceding comparison
allows us to use the model masses
\begin{equation}\label{crit:model}
 e^{X_j} Z_\sigma(\dd v),\qquad v\in I_j ,
\end{equation}
in expectations of $\Phi_{q,u}$ up to uniform factors. The bounded
change of deterministic weights affects the ratios by bounded
factors. The total in \eqref{crit:model} is finite almost surely
because, for $0<p<1$,
\[
 \sum_{j,\sigma}\E[e^{pX_j}Z_\sigma(I_j)^p]
    =2\E Z_+(I_0)^p\sum_{j\in\Z}e^{-p(2-p)|j|}<\infty .
\]

\emph{Centering the walk.}
For $N\ge3$ let $\Prob_*$ have density $e^{X_N+N}$
relative to the model law, and write $\E_*$ for its expectation.
Then $X_0,\ldots,X_N$ is a centered Gaussian walk with increment
variance two. Indeed if $\Delta X_j=X_j-X_{j-1}$ for $1\le j\le N$, the
density factors as $\prod_{j=1}^N e^{\Delta X_j+1}$, and
\[
 e^{x+1}\frac{e^{-(x+2)^2/4}}{\sqrt{4\pi}}
    =\frac{e^{-x^2/4}}{\sqrt{4\pi}} .
\]
The negative half and the increments after $N$ retain their
original laws. Put $H_j=\max_{0\le i\le j} X_i$.
The survival and killed transition bounds
\eqref{rad:surv}--\eqref{rad:kernel} give, for $1\le j\le N$,
$y\ge0$ and $x\le0$,
\begin{align*}
 \Prob_*(H_j\le0)&=4^{-j}\binom{2j}{j}\asymp (j+1)^{-1/2},\\
 \Prob_*(H_j\le y)&\le C(1+y)(j+1)^{-1/2},\\
 \Prob_*(H_j\le0,\ X_j\in\dd x)&\le C(1-x)(j+1)^{-3/2}\,\dd x .
\end{align*}
A constant rescaling of the centered walk gives these estimates
at variance two. Integrating the second bound against $e^{-y}\dd y$
gives $\E_* e^{-H_{N-2}}\le C/\sqrt N$. Also
\begin{equation}\label{crit:killed}
 \E_*\left[\sum_{j\in\Z}e^{pX_j}\,\middle|\,H_N\le0\right]
 \le C_p,\qquad 0<p<1 .
\end{equation}
In fact, from $1$ to $N$, before division by $\Prob_*(H_N\le0)$,
the Markov property gives the upper bound
\[
 C\sum_{j=1}^N
 \frac{\int_{-\infty}^0 e^{px}(1-x)^2\,\dd x}
 {(j+1)^{3/2}(N-j+1)^{1/2}}
 \le C_p N^{-1/2}.
\]
In the last sum take $j\le N/2$ and use summability of
$(j+1)^{-3/2}$. For $j>N/2$ use
$C N^{-3/2}\sum_{i\le N/2}(i+1)^{-1/2}=O(N^{-1})$.
For the two tails use independence of the increments outside
$[0,N]$ and
\[
 \E_*[e^{pX_{N+i}}\mid X_0,\ldots,X_N]
   = e^{pX_N-p(2-p)i},\qquad
 \E_*e^{pX_{-i}}=e^{-p(2-p)i}\quad(i\ge1).
\]
Both sums are bounded on $\{H_N\le0\}$.

We can now pass from a prescribed mass in the radial model to
the normalized mass of an arc $I$ with $0<r=\lambda(I)<1/4$.

\begin{proposition}\label{crit:mass}
For $q>1$ and $0<u\le1$,
\begin{align}
 \E[\mu(I)^q]&\asymp_q\frac{r}{\sqrt{L(r)}},
       \label{crit:moment}\\
 \Prob\{\mu(I)\ge u\}&\le C\frac{r}{u\sqrt{L(r)}} .\label{crit:upper}
\end{align}
For some $u_0>0$ independent of $I$,
$\Prob\{\mu(I)\ge u_0\}\ge c r/\sqrt{L(r)}$.
\end{proposition}
\begin{proof}
Take for $I$ the positive branch $v\in I_N$. Its normalized length
$r_N\asymp e^{-N}$ suffices by rotation invariance, monotonicity
and comparability of consecutive lengths. For an upper bound on
$\E\Phi_{q,u}(M(I),M(I^c))$ keep only the positive branch
$I_0,\ldots,I_{N-2}$ in the second argument. The cross covariance
of the stationary field with the numerator is bounded by separation.
In the comparison leading to \eqref{crit:model} we may therefore
use an independent copy of $Z_+$ on $I_N$, keeping the same
Brownian walk. Denote the mass of this copy by $Z$.
For the smallest maximizing index $J$ of $X_0,\ldots,X_{N-2}$,
the remaining denominator mass is at least
$e^{H_{N-2}}Z_+(I_J)$. Conditioning on the walk and the original
stationary field, then applying \eqref{crit:ratio}, gives
\begin{align*}
 \E\Phi_{q,u}(M(I),M(I^c))
 &\le C_q u^{-1}\E[e^{X_N-H_{N-2}}Z_+(I_J)^{-1}]\\
 &\le C_q' u^{-1} e^{-N}\E_*e^{-H_{N-2}}
 \le C_q''u^{-1}e^{-N}/\sqrt N.
\end{align*}
The random index depends only on the walk, so stationarity gives
a uniform inverse moment. At $u=1$ this gives the upper bound in
\eqref{crit:moment}. For \eqref{crit:upper} take $q=2$ and use
$\Phi_{2,u}(M(I),M(I^c))\ge1/4$ on $\{\mu(I)\ge u\}$.

For the lower bound at $u=1$ retain just the middle third of $I_N$
in the numerator, keeping the original complement in the second
argument. The same separation holds, since on opposite branches
the stationary covariance is $-2\log(1+e^{-|v-w|})$. We may use an
independent stationary mass on the middle third. Let
\[
 V_N=\sum_{(j,\sigma)\ne(N,+)} e^{X_j}Z_\sigma(I_j).
\]
Conditioning as above and using the lower bound of
\eqref{crit:ratio} now gives
\[
 \E\mu(I)^q\ge c_q\E[1\wedge(e^{X_N}/V_N)]
 \ge c_q e^{-N}\E_*[{\bf1}_{\{H_N\le0\}}/(1+V_N)] .
\]
By \eqref{crit:killed} and subadditivity of the power $p\in(0,1)$,
$\E_*[V_N^p\mid H_N\le0]\le C_p$. For $M_p=(2C_p)^{1/p}$, conditional Markov inequality gives
\[
 \E_*[(1+V_N)^{-1}\mid H_N\le0]
 \ge(1+M_p)^{-1}\Prob_*(V_N\le M_p\mid H_N\le0)
 \ge\frac{1}{2(1+M_p)} .
\] Since $\Prob_*(H_N\le0)\asymp N^{-1/2}$,
this proves \eqref{crit:moment}.

For the final assertion take $1<q'<q$ and use
\[
 \Prob\{\mu(I)\ge u_0\}
 \ge \E\mu(I)^q-u_0^{q-q'}\E\mu(I)^{q'} .
\]
A sufficiently small fixed $u_0$ gives the result.
\end{proof}

\passage{sub:11-2-2}

Matching two diffuse probability measures with full support on
the circle determines the correspondence up to a rotation in
mass coordinates. We shall identify the law of this rotation.
For related quantum length parametrizations see
\cite[Section 4.2]{FS} and \cite[Appendix B]{BJ}.

For the identification of the rotation in mass coordinates allow $0<\kappa\le4$. Use the lifted probability
$\pi$ in \eqref{tail:untilt} and \cite[(4.12), (4.42)]{U}.
Put $\eta=\sqrt\kappa/2$, $Q=\eta+1/\eta$ and denote the fields
by $Y,Z$. We also write $\pi$ for its image under
$(h,\varphi)\mapsto(h,Y,Z)$. Under $\pi$ the real fields $2\operatorname{Re}Y$ and
$2\operatorname{Re}Z$ are independent with common covariance
$-2\log|e^{\ii x}-e^{\ii y}|$. Write $X=2\operatorname{Re}Y$
and let $Y_n$ be its positive Fourier coefficients.
Let $\mu_Y,\mu_Z$ be the corresponding normalized chaos measures
at multiplier $\eta$, critical when $\eta=1$. For $u\in\T$ define
\[
 C_Y(u)=\mu_Y([0,u])\pmod 1,\qquad
 C_Z(u)=\mu_Z([0,u])\pmod 1
\]
using positively oriented arcs. These are homeomorphisms from
$\T$ to $\R/\Z$. By the matching identity, with
$\Theta=C_Y(h^{-1}(0))$,
\begin{equation}\label{ph:phase}
 C_Y(h^{-1}(u))=\Theta+C_Z(u)\pmod 1 .
\end{equation}

We shall first prove independence of $Y$ from $(Z,\Theta)$
under $\pi$ by using flows that fix the angular origin.
Rotations then determine the conditional Fourier coefficients
of $\Theta$.

Let $\psi$ be a time map of a real trigonometric field. Put
$c_\psi=\int_\T(X\circ\psi+Q\log\psi')\,\dd\lambda$ and let
$T_\psi Y$ be the positive frequencies of
$X\circ\psi+Q\log\psi'-c_\psi$. For
\[
 (h,Y,Z)\longmapsto (h\circ\psi,T_\psi Y,Z)
\]
the image density relative to $\pi$ is a function of $Y$ alone,
by \cite[(4.43)--(4.46)]{U}. Moreover
\begin{equation}\label{ph:cov}
 \mu_{T_\psi Y}=(\psi^{-1})_*\mu_Y,\qquad
 \Theta\longmapsto\Theta-C_Y(\psi(0)).
\end{equation}
For the first identity let $M^\alpha$ be the unnormalized
variance-subtracted mass at $0<\alpha<1$. The covariance of
$X\circ\psi$ differs from the circle covariance by a smooth kernel
whose diagonal is $-2\log\psi'$. Thus the variance correction from
the fixed circle normalization is $(\psi')^{-\alpha^2}$.
Including the reference Jacobian gives
\[
 M^\alpha_{T_\psi Y}
  =e^{-\alpha c_\psi}(\psi')^{\alpha Q-\alpha^2-1}
                       (\psi^{-1})_* M^\alpha_Y.
\]
Indeed, writing $C_\psi,C$ for the covariances of $X\circ\psi$
and $X$, respectively, we have
\[
 \exp\!\left(\tfrac12\alpha^2(C_\psi-C)(x,x)\right)
       =\psi'(x)^{-\alpha^2}.
\]
The Wick exponential with covariance $C_\psi$ contributes the
Jacobian $\psi'(x)^{-1}$ by the change of variables in the proof
of Proposition~\ref{rad:main}. At every smoothing scale we use the fixed
circle variance for the subtraction. The random variable $c_\psi$
is constant in the angular coordinate. Its factor
$e^{-\alpha c_\psi}$ therefore comes out of the exponential
pathwise. The smooth term contributes $\psi'(x)^{\alpha Q}$ in
the limit. Absolute continuity of the transformed law gives
convergence in probability for the same regularization.
At $\alpha=\eta<1$ the
exponent vanishes. At $\eta=1$ multiply by $(1-\alpha)^{-1}$
and use \cite[Theorem 3.1]{Pow}, again transferring convergence
in probability by absolute continuity. Normalization gives the
first identity in \eqref{ph:cov} and evaluation at
$\psi^{-1}(h^{-1}(0))$ gives the second.

For a bounded real measurable $g=g(Z,\Theta)$ and a polynomial
$P$ in finitely many $Y_r,\overline Y_r$, put
\[
 \Delta_g(P)=\E_\pi[gP]-\E_\pi[g]\,\E_\pi[P].
\]
For $n\ge1$ set
\[
 \Sigma_n=Qn^2Y_n-\sum_{k+l=n,\ k,l\ge1}klY_kY_l .
\]
Use $Y_{-j}=\overline Y_j$ and $Y_0=0$. On the polynomial
algebra define derivations $V_n,W$ by
\begin{align*}
 V_n Y_r&=Qn{\bf1}_{r=n}+(r-n)Y_{r-n},&
 V_n\overline Y_r&=-(r+n)\overline Y_{r+n},\\
 W Y_r&=rY_r,& W\overline Y_r&=-r\overline Y_r.
\end{align*}
The real flows of $\cos(nx)-1$ and $\sin(nx)$ fix zero and
therefore preserve $g$ by \eqref{ph:cov}. Differentiating the
image identity against $gP$, then combining the two equations
with coefficients $1,\ii$ and dividing by $\ii$, gives
\begin{equation}\label{ph:ward}
 \Delta_g((V_n-W)P)=\Delta_g(\overline\Sigma_n P).
\end{equation}
Indeed the complexified field derivative and score are respectively
$\ii(V_n-W)$ and $\ii\overline\Sigma_n$ by
\cite[(4.14)--(4.18)]{U}. The polynomial difference quotients
converge in $L^2$ by smooth transformation of the Fourier tests
against the Gaussian field. For the density the same convergence
follows from the integrated score and the local exponential
bounds in \cite[(4.45)--(4.46)]{U}. More explicitly, for the
real flow of $v$ let $\Sigma_v$ be its lifted score and $r_t$
its field density. Then
\[
 \frac{r_t-1}{t}
 =\int_0^1 r_{st}\,\Sigma_v(T_{\psi_{-st}}Y)\,\dd s
 \longrightarrow\Sigma_v(Y)\quad\text{in } L^2(\pi).
\]
Indeed $r_t=e^{-J_{-t}}$ with
$J_s=\int_0^s\Sigma_v(T_{\psi_a}Y)\,\dd a$. The integrand
converges in probability and is locally bounded in $L^4$ by the
cited estimates. Hence its $L^2$ limit is $\Sigma_v$ and
Minkowski's inequality gives the displayed convergence. Since $g$ is invariant, only
the polynomial and the density have been differentiated.
Subtracting the identity for $g=1$ multiplied by $\E_\pi g$
gives \eqref{ph:ward}.

Consider the two probability laws $\pi$ and
$Z_{\beta_b}(T_1/T_2)^\theta\pi$ on fields and weldings, with
$T_1,T_2$ and $\theta$ as in \eqref{tail:untilt}.

\begin{theorem}\label{ph:main}
Under either law, almost surely,
\[
 \operatorname{Law}(\Theta\mid Y,Z)=\operatorname{Unif}(\R/\Z).
\]
\end{theorem}
\begin{proof}
Give both $Y_r$ and $\overline Y_r$ weight $r$. On polynomials
$R$ in the conjugate variables alone put
\[
 B_n R=\overline\Sigma_n R-V_n R.
\]
By \cite[(4.37)--(4.38)]{U}, for every $N\ge1$ the homogeneous
space of weight $N$ in those variables is spanned by $B_nR$
with $1\le n\le N$ and $R$ homogeneous of weight $N-n$.
For a holomorphic polynomial $F$ homogeneous of weight $M$,
\eqref{ph:ward} gives
\[
 \Delta_g(F B_n R)
    =\Delta_g((V_n F)R)-\Delta_g(W(FR)).
\]
The last term has weight $M+N-n$ when nonzero. In $(V_n F)R$,
replacing $Y_r$ by $Y_{r-n}$ for $r>n$, or by the constant $Qn$
for $r=n$, gives weight $M+N-2n$. If $r<n$, the replacement
is proportional to $\overline Y_{n-r}$ and the weight is
$M-r+(n-r)+N-n=M+N-2r$.
All these weights are strictly below $M+N$. Starting from
$\Delta_g(1)=0$, the spanning property therefore gives
$\Delta_g=0$ by induction on total weight, first for terms of
positive conjugate weight and then by conjugation for the purely
holomorphic terms since $g$ is real.
Gaussian polynomial density in $L^2$ yields independence of $Y$
from $(Z,\Theta)$.

For a nonzero integer $k$ put
$m_k(Z)=\E_\pi[e^{2\pi\ii k\Theta}\mid Z]$.
Source rotation by $a$ preserves $\pi$ since its score is zero.
Let $Y'=T_{R_a}Y$ for $R_a(x)=x+a$. By \eqref{ph:cov} and
invariance of $\pi$,
\[
 m_k(Z)=\E_\pi[e^{2\pi\ii k(\Theta-C_Y(a))}\mid Y',Z]
       =e^{-2\pi\ii k C_Y(a)}m_k(Z),
\]
where we used independence and invertibility of the rotation on
fields for the second equality. Take a countable dense set of $a$.
Almost surely $C_Y$ sends this set to a dense subset of $\R/\Z$,
so $m_k(Z)=0$. Hence all the nonconstant conditional Fourier coefficients vanish
on a common event of probability one. By uniqueness of Fourier
coefficients the conditional law given $(Y,Z)$ is uniform.
For $W_0=Z_{\beta_b}(T_1/T_2)^\theta$ and any bounded measurable
$f$, the second law gives
\[
 \frac{\E_\pi[W_0 f(\Theta)\mid Y,Z]}{\E_\pi[W_0\mid Y,Z]}
  =\E_\pi[f(\Theta)\mid Y,Z]=\int_0^1 f(v)\,\dd v .
\]
In particular the matching with a specified phase is unique,
since $h^{-1}=C_Y^{-1}\circ(\Theta+C_Z)$ almost surely.
\end{proof}

\passage{sub:11-2-3}

We now return to $\kappa=4$. The uniform phase permits integration
over the starting point of an arc in the coordinate given by
boundary length.

To place the two inverse points in separated arcs we need a mixed
moment of their masses.

For two arcs $I,J$ write $d_0(I,J)$ for their shortest angular
distance divided by $2\pi$. In the next lemma suppose that
$\lambda(I),\lambda(J),d_0(I,J)$ all lie between $c r$ and
$C r$, for fixed $0<c<C<\infty$ and small $r>0$.

\begin{lemma}\label{an4:two}
For $p,q>0$ with $p+q>1$,
\[
 \E[\mu(I)^p\mu(J)^q]\asymp_{c,C,p,q} rL(r)^{-3/2}.
\]
In particular, for some $u_*>0$,
$\Prob\{\mu(I)\ge u_*,\ \mu(J)\ge u_*\}\gtrsim r L(r)^{-3/2}$.
\end{lemma}
\begin{proof}
For masses $A,B$ and total $T$ the same covariance comparison as
in Proposition~\ref{crit:mass} applies to $A^p B^q T^{-p-q}$.
Indeed, writing $F=A^pB^qT^{-p-q}$ in quadrature weights
$w_i$, the product rule gives
\[
 \sum_{i,j}w_iw_j|\partial_i\partial_jF|
       \le\big((2p+2q)^2+2p+2q\big)F .
\] We also allow deletion of part of the total
outside $I\cup J$ for upper bounds.

Rotate the two arcs so that, for $N=\lfloor\log(1/r)\rfloor$,
their stereographic coordinates have sign $+$ and lie in
$[N-m,N+m]$ for a fixed integer $m$. Indeed one can place the
left endpoint of the shorter containing arc at angle $2\pi r$.
Then $\tan(x/2)\asymp r$ on the arcs and
$|\dd v/\dd x|=1/\sin x\asymp 1/r$. Their lengths and separation
in $v$ are bounded above and below by positive constants.
In \eqref{crit:model} replace $B_j$ by $B_N$ throughout this
band of shells. The covariance changes by at most $4m$, and the
band mass elements are, up to bounded deterministic weights,
$e^{X_N} Z_\sigma(\dd v)$.

\emph{Upper bound.}
Outside the numerator arcs retain only the positive branch on shells $0\le j\le N-m-2$. The stationary
fields on the three sets can be made independent by the comparison,
since the cross covariances are bounded. Retain in this last set the
shell with the largest $X_j$, of value $H_{N-m-2}$. Choose
$0<p'<\min(1,p)$ and $0<q'<\min(1,q)$ with $a'=p'+q'>1$.
Reducing the powers of the two fractions and bounding their common
denominator below by the selected shell mass gives the upper bound
\[
 C\E e^{a'(X_N-H_{N-m-2})}
 = C e^{-N}\E_* e^{(a'-1)X_N-a'H_{N-m-2}}.
\]
Here we integrated the two positive moments of orders $p',q'$
and the inverse moment of order $a'$ by independence and stationarity.
Under $\Prob_*$ the last $m+2$ increments contribute a constant
Gaussian exponential moment. For $n=N-m-2$, the killed bound
\eqref{rad:kernel} integrated over the barrier gives
\begin{align*}
 \E_* e^{(a'-1)X_n-a'H_n}
 &\le \frac{C}{(1+n)^{3/2}}
   \int_0^\infty e^{-a'y}(1+y)
   \int_{-\infty}^y e^{(a'-1)x}(1+y-x)\,\dd x\,\dd y\\
 &\le C'(1+n)^{-3/2}.
\end{align*}

\emph{Lower bound.}
Keep the whole mass with the original stationary fields. Put $E_N=\{H_N\le1,\,-1\le X_N\le0\}$.
By the centered walk estimates in the proof of
Proposition~\ref{rad:main},
\[
 \Prob_*(E_N)\asymp N^{-3/2},\qquad
 \E_*\left[\sum_{j\in\Z}e^{d X_j}\,\middle|\,E_N\right]\le C_d
 \quad(0<d<1).
\]
Indeed embed the centered walk in Brownian motion of variance
parameter two. By reflection the continuous survival probability
with the indicated endpoint is
\[
 \frac1{\sqrt{4\pi N}}\int_{-1}^0
      \big(e^{-x^2/(4N)}-e^{-(2-x)^2/(4N)}\big)\,\dd x
       \asymp N^{-3/2}.
\]
This is a lower bound for $\Prob_*(E_N)$. The upper bound follows
from the killed density at time $N$. For $0<j<N$, the
two killed transition densities on either side of $j$ bound
$\E_*[e^{dX_j}{\bf1}_{E_N}]$ by
\[
 \frac{C\int_{-\infty}^1 e^{dx}(2-x)^2\,\dd x}
 {(1+j)^{3/2}(1+N-j)^{3/2}}.
\]
Sum over $j$, using the two geometric tails as in
\eqref{crit:killed}. Freezing the fixed band at $N$ preserves this
bound. Hence the model total has bounded conditional $d$th moment.
Each numerator has uniformly bounded conditional inverse moments
since $X_N\ge-1$ and each arc contains a stationary interval of a
fixed positive length. Markov's inequality bounds both numerators
below and the total above by fixed positive constants simultaneously
with conditional probability at least $1/2$. Undoing the tilt costs
at least $e^{-N}$ on $E_N$. This proves the lower bound for the
mixed moment. Finally,
\begin{align*}
 \Prob\{\mu(I)\ge u_*,\ \mu(J)\ge u_*\}
 &\ge\E[\mu(I)^2\mu(J)^2]\\
 &\quad-u_*\E[\mu(I)\mu(J)^2+\mu(I)^2\mu(J)] .
\end{align*}
Apply the moment estimates at $(2,2),(1,2),(2,1)$ and choose
$u_*$ sufficiently small.
\end{proof}

The second field enters through the distribution of the mass of
a fixed target arc. For a proper arc $J$ of positive length put
$H_J(v)=\Prob\{\mu(J)\le v\}$, $0\le v\le1$.

\begin{lemma}\label{an4:holder}
The function $H_J$ is strictly increasing and H\"older continuous
on $[0,1]$ with exponent $1/5$.
\end{lemma}
\begin{proof}
Take a smooth function $g$ positive in the interior of $J$ and
zero off $J$. Its centered part is a Cameron--Martin vector of
the circle field, since
$\sum_{n\ne0}|n||\widehat g(n)|^2<\infty$. Rescale $g$ so that
this vector has unit norm. Orthogonal Gaussian projection gives
a standard normal $\xi$ independent of the residual field, and
the normalized mass has the representation
\[
 \mu(\dd x)=\mu_\xi(\dd x),\qquad
 \mu_u(\dd x)=\frac{e^{u g(x)}M_0(\dd x)}
                    {\int e^{u g} \,\dd M_0}
\]
with $M_0$ independent of $\xi$, nonatomic and of full support.
Indeed subtract the smooth Gaussian component before taking the
chaos limit. The half-variance correction of that component is a
fixed continuous factor included in $M_0$, and the constant part
of the exponent cancels in the quotient.

Condition on $M_0$. The function $f(u)=\mu_u(J)$ increases from
zero to one as $u$ runs from $-\infty$ to $+\infty$. For a closed
subarc $K$ of positive length in the interior of $J$,
\[
 f'(u)=\mu_u(J^c)\int_J g\,\dd\mu_u
       \ge(\min_K g)\mu_u(J^c)\mu_u(K)>0 .
\]
Thus the conditional distribution charges every open interval in
$(0,1)$. To bound its concentration after averaging in $M_0$,
note that
\[
 \E[f'(\xi)^{-1/4}]
 \le C_J\E[M(\T)^{1/2} M(J^c)^{-1/4} M(K)^{-1/4}]<\infty
\]
by H\"older with exponents $3/2,6,6$ and the moment bounds above.
For any interval $B\subset[0,1]$ and $\delta>0$, conditioning
on $M_0$ and changing variables in the Gaussian integral gives
\[
 \Prob\{f(\xi)\in B\}
 \le\delta^{1/4}\E[f'(\xi)^{-1/4}]
      +\frac{|B|}{\delta\sqrt{2\pi}} .
\]
The first term bounds the event $\{f'(\xi)\le\delta\}$ and
the second comes from the Jacobian on the complementary event. Take
$\delta=|B|^{4/5}$ for $|B|>0$ and let $\delta\downarrow0$
for singletons.
\end{proof}

Recall that $t$ is the oriented angle between the inverse marks
and $w_z$ is the density in the energy coordinate $s=s(t)$.

\begin{theorem}\label{an4:sharp}
If $\kappa=4$, then
\[
 p_z(0,\pm t)\asymp_z \frac{1}{tL(t)^{3/2}}
       \quad(0<t<1),\qquad
 w_z(s)\asymp_z\frac{1}{(1+|s|)^2}
       \quad(s\in\R).
\]
\end{theorem}
\begin{proof}
Let $J$ be the positively oriented target arc from $z_1$ to $z_2$
and put $A_v(x)=\mu_Y([x,x+2\pi v])$ for $0<v<1$.
The uniform phase in Theorem~\ref{ph:main} gives
\begin{equation}\label{an4:ann}
 \nu\{2\pi r<t\le4\pi r\}
 =\E_\pi\int_\T
     [H_J(A_{2r}(x))-H_J(A_r(x))]\,\mu_Y(\dd x).
\end{equation}
Indeed given $Y,Z$ the first inverse point has distribution $\mu_Y$.
Given that point $x$, the second inverse point is reached when the
mass from $x$ equals $\mu_Z(J)$. Thus the gap condition is
$A_r(x)<\mu_Z(J)\le A_{2r}(x)$. Independence of $Y$ and $Z$
gives \eqref{an4:ann}.

Partition the source circle into $\lceil4/r\rceil$ equal arcs $I_i$,
of normalized lengths between $r/5$ and $r/4$. In coordinates
relative to the left endpoint of $I_i$ and in units of a full turn,
let $J_i^+=[r,9r/4]$ and $J_i^-=[5r/4,2r]$.
For $x\in I_i$ the increment $A_{2r}(x)-A_r(x)$ is between
$\mu_Y(J_i^-)$ and $\mu_Y(J_i^+)$. By the two lemmas,
\[
 \nu\{2\pi r<t\le4\pi r\}
 \le C_z\sum_i\E_\pi[\mu_Y(I_i)\mu_Y(J_i^+)^{1/5}]
 \le C_z' L(r)^{-3/2}.
\]
For the lower bound restrict the $i$th summand to the event
$\{\mu_Y(I_i)\ge u_*,\,\mu_Y(J_i^-)\ge u_*\}$. There the integral
over $I_i$ is at least
\[
 u_* \min_{0\le a\le1-u_*}[H_J(a+u_*)-H_J(a)]>0 .
\]
Lemma~\ref{an4:two} gives a lower bound of order $r L(r)^{-3/2}$
for each event. Summing the integrals over the disjoint $I_i$ gives the
matching estimate. No independence between these events is
required.

Right rotations identify the density of $t$ relative to $\lambda$
with $p_z(0,t)$. By \eqref{an:log} the oscillation of its
logarithm on $[2\pi r,4\pi r]$ is bounded independently of $r$.
Therefore
\[
 r p_z(0,2\pi r)\asymp_z
  \int_{2\pi r}^{4\pi r}p_z(0,t)\,\frac{\dd t}{2\pi}
 \asymp_z L(r)^{-3/2}.
\]
Interchange the two labels for the opposite endpoint. On compact subintervals use
positivity and continuity. Finally
$\sqrt{a(t)}\asymp t\sqrt{L(t)}$ and $|s(t)|\asymp\sqrt{L(t)}$
near zero. The density change in \eqref{pa:form} and the analogous
estimates at $2\pi$ give the second assertion.
\end{proof}

\subsection{Consequences of the collision estimates}\label{sec:11-3}
The derivative estimates of Section~\ref{ch:07} control a
translation that stays away from collisions. The estimates for
short gaps now allow us to include translations across a diagonal.
At criticality the same estimates determine the weak Poincar\'e
profile of a pair.

\passage{sub:11-3-1}

For distinct labels $z=(z_1,\ldots,z_m)$, $m\ge2$, extend the
density $p_z$ by zero off its chamber. Use $L^1$ relative to
$\lambda^{\otimes m}$ and write $\mathbf e_i$ for the $i$th
Euclidean unit vector. For small $u>0$ put
\[
 \omega_b(u)=
 \begin{cases}
 A_b(u), & b=\kappa/4<1,\\
 (1+\log(1/u))^{-1/2}, & b=1,
 \end{cases}
\]
where $A_b$ is defined before Theorem~\ref{tail:main}.

Use the smooth nonnegative mollifier $\eta_u$ of
Section~\ref{sec:9-1} on $\T^m$.

Translation of the labels themselves is simpler. The chamber
is unchanged under sufficiently small movements. If
$\max_i |v_i|/r_i(z)\le1/4$, with the label separations of
Section~\ref{sec:7-4}, then
\[
 \|p_{z+v}-p_z\|_1
 \le C_{m,\kappa}\sum_i |v_i|/r_i(z).
\]
Indeed along the straight lifted segment each separation is at
least half the original one. Integrate \eqref{an:joint} using
$\|p_{z+tv}\|_1=1$.

For translations of the observed angles the exponent changes,
because a translation may move mass across the diagonal.

\begin{theorem}\label{denx:modulus}
For each $i$, as $u\downarrow0$,
\begin{align*}
 \|p_z(\cdot+u\mathbf e_i)-p_z\|_1
 &\asymp \sup_{|v|\le u}\|p_z(\cdot+v)-p_z\|_1\\
 &\asymp\|p_z-\eta_u*p_z\|_1\asymp\omega_b(u).
\end{align*}
The comparisons are uniform on compact sets of distinct labels.
\end{theorem}
\begin{proof}
Write $d(x)$ for the least angular separation and $\delta_b=D_b$
for $b<1$, $\delta_b=0$ for $b=1$. For each fixed $i\ne j$, let $P_{ij}$
be the law of the angular difference of the corresponding marks.
Theorem~\ref{tail:main} and, at criticality, Theorem~\ref{an4:sharp}
give, for small $u$,
\[
 P_{ij}([-u,u])\asymp\omega_b(u),\qquad
 \frac{\dd P_{ij}}{\dd x}(x)\le C\omega_b(u)/u
        \quad(u/2\le|x|\le2u).
\]
For the critical first estimate integrate
$x^{-1}(1+\log(1/x))^{-3/2}$. Uniformity over compact sets
follows by integrating \eqref{an:log} in the two labels and
taking a finite cover. Hence $\nu\{d(Q_z)\le u\}\le C\omega_b(u)$
by the union bound.

For $|v|\le u$ the part of the translation difference on
$d(x)\le4u$ is bounded by $2\nu\{d(Q_z)\le6u\}$.
Elsewhere the segment stays in one chamber and
\eqref{an:joint} gives the bound
\[
 C u\int_{d(x)>2u}\frac{p_z(x)}{d(x)}\,
       \lambda^{\otimes m}(\dd x)
 \le C'u+C'\sum_{j:\,2^j u\le c,\ j\ge1}
                 2^{-j}\omega_b(2^{j+1}u)
 \le C''\omega_b(u).
\]
For the last inequality choose a fixed small $c$,
take $0<\delta<1-\delta_b$ and bound the ratio
$\omega_b(2^{j+1}u)/\omega_b(u)$ by $C_\delta 2^{(\delta_b+\delta)j}$.
Indeed for $2^{j+1}u\le 2c<1$,
\[
 \frac{1+\log(1/u)}{1+\log(1/(2^{j+1}u))}
 =1+\frac{(j+1)\log 2}{1+\log(1/(2^{j+1}u))}
 \le 1+(j+1)\log2 .
\]
Every fixed power of this ratio is bounded by $C_\delta 2^{\delta j}$. Averaging gives the mollification upper bound.

For the lower bounds fix $j\ne i$ and consider the event
$|x_i-x_j|\le\tau u$ in angular distance, $0<\tau<1/4$.
Under translation by $u\mathbf e_i$ its probability is at most
$C\tau\omega_b(u)$ by the annular density estimate. Under the
mollified law it is also at most $C\tau\omega_b(u)$, since the
projected smoothing kernel has density bounded by $C/u$ and support
in $[-2u,2u]$, and the original difference must have modulus at
most $3u$. The original probability is at least
$c\omega_b(\tau u)$ and
$\omega_b(\tau u)/\omega_b(u)\to\tau^{\delta_b}$ for fixed $\tau$.
Since $\delta_b<1$, choose $\tau$ so that
$c\tau^{\delta_b}>2C\tau$ and then take $u$ small.
This proves both lower bounds.
\end{proof}

\passage{sub:11-3-2}

Return to $\kappa=4$. Take any fixed configuration of $m\ge2$ distinct labels $z$.
At $x=Q_z(h)$ write $\Delta_m$ for the least pair distance
divided by $2\pi$ and $R_m$ for the least normalized length of
an arc containing the configuration. Let $G=G(x)$ be the Gram
matrix of Section~\ref{sec:10-4} and put
\[
 U_m=\log(1+\|G^{-1}\|_{\rm op}),\qquad
 W_m=\log(1+(\det G)^{-1}).
\]

\begin{proposition}\label{an4:many}
At $\kappa=4$, as $r\downarrow0$ and $v\to\infty$,
\begin{align*}
 \nu\{R_m\le r\}&\asymp_z \nu\{\Delta_m\le r\}
                         \asymp_z L(r)^{-1/2},\\
 \nu\{U_m>v\}&\asymp_z\nu\{W_m>v\}\asymp_z v^{-1/2}.
\end{align*}
For $p>0$, $\E_\nu[U_m^p+W_m^p]<\infty$ exactly when $p<1/2$.
\end{proposition}
\begin{proof}
Choose two consecutive target labels and the complementary closed
arc to their open gap. This arc contains every target label. By integration of Theorem~\ref{an4:sharp} the probability
that its inverse arc has normalized length at most $r$ is
comparable to
\[
 \int_0^{2\pi r} t^{-1}L(t)^{-3/2}\,\dd t\asymp L(r)^{-1/2}.
\]
This bounds the probability for $R_m$ from below.
Use $\Delta_m\le R_m$ and sum the two endpoint bounds over
all pairs for the upper bound.

For deterministic $x$, put $M_{ij}=e^{\ii(j+1)x_i}$,
$1\le i,j\le m$. Keeping the positive frequencies $2,\ldots,m+1$
in $K$ gives $G\ge d_{m+1}^{-1}MM^*$ as Hermitian matrices.
The Vandermonde formula and the trace bound give
\[
 c_m\Delta_m^{m(m-1)}\le c'_m|\det M|^2
     \le \det G\le (m/2)^{m-1}\lambda_{\min}(G).
\]
Testing the closest pair with the normalized difference vector
gives $\lambda_{\min}(G)\le a(2\pi\Delta_m)/2$. Consequently
$U_m\asymp_m W_m\asymp_m L(\Delta_m)$ by \eqref{pa:kernel}
and compactness away from collisions. The second line and the
moment criterion follow by tail integration.
\end{proof}

\passage{sub:11-3-3}

We return to a fixed pair at $\kappa=4$. The polynomial tail of
$w_z$ gives test functions whose energy is small relative to their
variance. To quantify this loss we allow an error controlled by
the oscillation.
For a bounded real function $f$ put
$\operatorname{osc}f=\operatorname{ess\,sup}f-\operatorname{ess\,inf}f$
with respect to $\mu_z$.

\begin{definition}\label{crit:profile}
The \emph{weak Poincar\'e profile} $\beta_z(v)$ is the least
$B\in[0,\infty]$ such that every bounded real form function satisfies
\[
 \operatorname{Var}_{\mu_z}f
 \le B\mathcal E_z(f)+v(\operatorname{osc}f)^2,\qquad v>0 .
\]
\end{definition}

Let $d_z(u)=\sup_{\operatorname{osc} f\le1}
 \operatorname{Var}_{\mu_z}(e^{-uA_z} f)$ over bounded real functions.
Use $\Delta$ and $S$ from Section~\ref{sec:11-2}.

\begin{theorem}\label{crit:main}
For $0<r<1/4$ and $p>0$,
\begin{equation}\label{crit:tails}
 \nu\{\Delta\le r\}\asymp_z L(r)^{-1/2},\qquad
 \E_\nu S^p<\infty\quad\Longleftrightarrow\quad p<1.
\end{equation}
Moreover,
\[
 \beta_z(v)\asymp_z v^{-2}\quad(v\downarrow0),\qquad
 d_z(u)\asymp_z u^{-1/2}\quad(u\to\infty).
\]
Neither the Poincar\'e inequality nor the logarithmic Sobolev
inequality holds on the smooth functions of the critical gap.
\end{theorem}
\begin{proof}
Integrating the density bounds in Theorem~\ref{an4:sharp} gives
\eqref{crit:tails} and $\nu\{S>R\}\asymp_z R^{-1}$ for $R\ge2$.
Take $\psi\in C^\infty(\R;[0,1])$ zero on $(-\infty,1]$
and one on $[2,\infty)$. Then $F_R=\psi(S/R)$ extends smoothly
across the diagonal and is constant near each end. By
\eqref{pa:form},
\[
 \operatorname{Var}_{\mu_z}F_R
 \ge\nu\{S\le R\}\nu\{S>2R\}\ge c_z/R,\qquad
 \mathcal E_z(F_R,F_R)\le C_z R^{-2}\nu\{S>R\}\le C_z' R^{-3}
\]
for large $R$. Hence there is no spectral gap. Since
$\operatorname{Ent}_{\mu_z}((1+\epsilon F_R)^2)
=2\epsilon^2\operatorname{Var}_{\mu_z}F_R+o(\epsilon^2)$, a
logarithmic Sobolev inequality would imply such a gap. Taking
$R=c_z/(2v)$ in the weak inequality gives the lower profile bound.

For the converse, average over $y$ and write
$g(s)=\int f(y,s)\lambda(\dd y)$. The conditional variance in
$y$ integrates to at most $c_*^{-1}\mathcal E_z(f,f)$ by the
circle Poincar\'e inequality and \eqref{pa:form}.
Use the continuous representative of $g\in H^1_{\rm loc}(\R)$.
Cauchy--Schwarz gives
\[
 |g(s)-g(0)|^2
 \le\left|\int_0^s w_z(v)^{-1}\dd v\right|
             \int_\R |g'|^2 w_z\,\dd v
 \le C_z(1+|s|)^3\mathcal E_z(f,f).
\]
Integrate against $w_z$ on $[-R,R]$ and use the oscillation on
the complement. This gives
\[
 \operatorname{Var}_{\mu_z}f\le
 C_z R^2\mathcal E_z(f,f)+C_z R^{-1}(\operatorname{osc} f)^2
 \quad(R\ge2).
\]
Taking $R$ proportional to $1/v$ proves the upper profile bound.

If $\operatorname{osc} f\le1$, write
$w(u)=\operatorname{Var}_{\mu_z}(e^{-uA_z}f)$. Apply the weak
inequality at $v=w(u)/2$ when $w(u)>0$, enlarging the bound on
$\beta_z(v)$ to $0<v\le1/8$ by monotonicity. Oscillation contracts,
so $w'(u)=-2\mathcal E_z(e^{-uA_z}f,e^{-uA_z}f)\le-c_z w(u)^3$.
Thus $w(u)^{-2}\ge w(0)^{-2}+2c_z u$ while $w(u)>0$.
For $F_R$ the spectral inequality $e^{-2ux}\ge1-2ux$ gives
\[
 w(u)\ge w(0)-2u\mathcal E_z(F_R,F_R)
       \ge c_z/R-2C_z' u/R^3.
\]
Choose $R=M\sqrt u$ with $M$ sufficiently large for the reverse
bound.
\end{proof}

\subsection{Rare observations and the full semigroup}\label{sec:11-4}
The logarithmic Sobolev bound for a fixed subcritical pair
depends on its labels. To see why, let the labels coalesce and
look at the rare event that their short arc has an inverse image
of macroscopic length. We shall construct functions supported on
this event with unit $L^2$ norm and bounded energy, and use them
to test the full semigroup.

\passage{sub:11-4-1}

\label{ch:rare}\label{bk:21}

For $0<r<1/4$ put $z(r)=(0,2\pi r)$ and let
$Y_r$ be the length relative to $\lambda$ of the oriented inverse
image of $[0,2\pi r]$. The constants $C_{\rm LS}(\mu_z)$ and $C_{\rm LS}(\nu)$ use the
same normalization, with twice the energy on the right.

Write $\sigma_{\rm ess}(A)$ for the spectrum after removing isolated
eigenvalues of finite multiplicity.

We first compute the probability of a large inverse image.
To construct smooth tests we shall then compare the gap density
at different points of a fixed interval of lengths.

Use $L_0(r)=1+\log(1/r)$. For $b=\kappa/4<1$ put
$A_b(r)=r^{D_b}L_0(r)^{-\ell}$ with $D_b,\ell$ as in Section~\ref{sec:11-1}.
The constants below may depend on the fixed length $u$.

\begin{proposition}\label{ra:rare}
For each $0<u<1$, as $r\downarrow0$,
\begin{align}
 \nu\{Y_r\ge u\}&\asymp_{u,b} r A_b(r) &&(b<1),\label{ra:prob}\\
 \nu\{Y_r\ge u\}&\asymp_u\frac{r}{\sqrt{L_0(r)}}
                    &&(b=1).\label{ra:probcrit}
\end{align}
\end{proposition}
\begin{proof}
For a fixed source arc $J$ let $V_J=\lambda(h(J))$. Averaging
target rotations under $\nu$ gives the exact identity
\begin{equation}\label{ra:rotate}
 \nu\{h(J)\subset[0,2\pi r]\}=\E_\nu[(r-V_J)_+] .
\end{equation}
Indeed the set of successful starting positions has length
$(r-V_J)_+$ in normalized units. For the lower bound choose a
fixed arc $J$ of length $u$. For the upper bound choose finitely
many arcs $J_i$ of length $u/4$ such that every arc of length
at least $u$ contains some $J_i$. Thus
\[
 \frac r2\,\nu\{V_J\le r/2\}
 \le \nu\{Y_r\ge u\}\le r\sum_i\nu\{V_{J_i}\le r\}.
\]
By the marked inversion identity \eqref{an:inversion}, each $V_J$
has the law of an oriented inverse gap at two fixed labels,
in normalized units. For a fixed ordered pair, swapping its labels
changes the density by bounded factors uniformly in the observations
by integration of \eqref{an:log} along a compact path in the
pair chamber. The probabilities of the two gap tails are therefore
comparable. Use Theorem~\ref{tail:main} and \eqref{crit:tails},
respectively, at $r$ and $r/2$.
\end{proof}

Fix a nonzero real $\phi\in C_c^\infty((1/4,3/4))$ with
$0\le\phi\le1$. Let $F_r=\phi(Y_r)$,
$E_r=\{1/4<Y_r<3/4\}$ and $\epsilon_r=\nu(E_r)$.
For $y\in(0,1)$ denote the density of $Y_r$ by
$w_r(y)=p_{z(r)}(0,2\pi y)$.
The observation derivative bound in \eqref{an:log} gives
\begin{equation}\label{ra:osc}
 \sup_{0<r<1/4}\sup_{1/4\le y\le3/4}
                |(\log w_r)'(y)|\le C_\kappa .
\end{equation}
Since $\int_{1/4}^{3/4}w_r(y)\,\dd y=\epsilon_r$, integration
of \eqref{ra:osc} gives $w_r(y)\asymp_\kappa\epsilon_r$ on this
interval uniformly as the labels merge. Also
$0<\epsilon_r\le4r$ since
$\E_\nu Y_r=\int_\T\nu\{h(x)\in[0,2\pi r]\}\lambda(\dd x)=r$.
Thus for every $1\le p<\infty$,
\begin{equation}\label{ra:cost}
 \|F_r\|_p^p\asymp_{p,\phi,\kappa}\epsilon_r,\qquad
 \mathcal E(F_r)=\int_0^1
 \frac{a(2\pi y)}{4\pi^2}|\phi'(y)|^2 w_r(y)\,\dd y
 \le C_\phi\epsilon_r .
\end{equation}
The derivative formula follows from \eqref{fi:form}.
In particular the quotient $\mathcal E(F_r)/\|F_r\|_2^2$
remains bounded while the probability of the support tends
to zero.

\passage{sub:11-4-2}

For a real bounded form function let
$\operatorname{osc}F=\operatorname{ess\,sup}F-\operatorname{ess\,inf}F$.
Define the best weak Poincar\'e profile and the uniform variance
of the heat flow by
\[
 \beta(v)=\sup_{\mathcal E(F)>0}
 \frac{(\operatorname{Var}_\nu F-v(\operatorname{osc}F)^2)_+}
      {\mathcal E(F)},\qquad
 d(t)=\sup_{\operatorname{osc}F\le1}\operatorname{Var}_\nu(P_tF).
\]
The first supremum uses bounded form functions, the second all
bounded functions. As on a single chamber, the profile $\beta$
may take the value $+\infty$.

\begin{proposition}\label{ra:weak}
For $v,t>0$,
\begin{align*}
 0<\beta(v)<\infty&\quad\Longrightarrow\quad
    d(t)\le v+\tfrac14 e^{-2t/\beta(v)},\\
 d(t)\le v&\quad\Longrightarrow\quad \beta(v)\le 2t .
\end{align*}
At $\kappa=4$,
\[
 \beta(v)\ge c v^{-2}\quad(v\downarrow0),\qquad
 d(t)\ge c t^{-1/2}\quad(t\to\infty).
\]
\end{proposition}
\begin{proof}
Let $w(t)=\operatorname{Var}_\nu(P_tF)$ for
$\operatorname{osc}F\le1$. Since the oscillation contracts,
$w'(t)=-2\mathcal E(P_tF)\le-2(w(t)-v)/\beta(v)$.
Integration gives $w(t)-v\le e^{-2t/\beta(v)}(w(0)-v)$ and
$w(0)\le1/4$. Conversely,
$w(0)-w(t)\le2t\mathcal E(F)$ by \eqref{op:heat} and energy
contraction. Rescale by the oscillation to obtain the implication.

At criticality the functions $F_R$ at the end of the proof of
Theorem~\ref{crit:main} have oscillation at most one, variance
at least $c_1/R$ and energy at most $C_1/R^3$.
Use $R=c_1/(2v)$ in the definition of $\beta$. In the inequality
$w(t)\ge w(0)-2t\mathcal E(F_R)$ use
$R=M\sqrt{t}$ with a sufficiently large fixed $M$.
\end{proof}

\passage{sub:11-4-3}

We shall apply the tests $F_r$ from \eqref{ra:cost} to the
entropy, the heat operator and the spectral projections.

\begin{theorem}\label{ra:main}
For every $0<\kappa\le4$,
\begin{align}
 C_{\rm LS}(\mu_{z(r)})&\ge c_\kappa\log(1/r)
          \quad(r\text{ small}),\qquad C_{\rm LS}(\nu)=\infty,\label{ra:ls}\\
 \|P_t\|_{L^p(\nu)\to L^q(\nu)}&=\infty
       \qquad(t>0,\ 1\le p<q\le\infty),\label{ra:hyper}\\
 \inf\sigma_{\rm ess}(A)&<\infty .
 \label{ra:ess}
\end{align}
Neither $P_t$ for $t>0$ nor $(I+A)^{-1}$ is compact.
At $\kappa=4$, $\inf\sigma_{\rm ess}(A)=0$.
\end{theorem}
\begin{proof}
By Jensen's inequality on $E_r$,
\[
 \operatorname{Ent}_\nu(F_r^2)\ge
                  \|F_r\|_2^2\log(1/\epsilon_r).
\]
Since the restricted and full energies agree on this test,
\eqref{ra:cost} and $\epsilon_r\le4r$ give
\[
 C_{\rm LS}(\nu)\ge C_{\rm LS}(\mu_{z(r)})
 \ge\frac{\|F_r\|_2^2\log(1/\epsilon_r)}{2\mathcal E(F_r)}
 \ge c_\kappa\log(1/r)
\]
for small $r$. Letting $r\downarrow0$ gives \eqref{ra:ls}.
The same test rules out an additional fixed multiple of
$\|F_r\|_2^2$ on the right of the entropy inequality.

By spectral Jensen and \eqref{ra:cost},
\[
 \langle F_r,P_t F_r\rangle_2
 \ge\|F_r\|_2^2\exp\{-t\mathcal E(F_r)/\|F_r\|_2^2\}
 \ge c e^{-Ct}\epsilon_r .
\]
If the norm in \eqref{ra:hyper} were finite, H\"older's inequality
with conjugate exponent $q'$ would give an upper bound by
$C_t\|F_r\|_{q'}\|F_r\|_p\le C_t'\epsilon_r^{1+1/p-1/q}$,
which is $o(\epsilon_r)$ since $p<q$. This contradicts the
lower bound.

The normalized functions $f_r=F_r/\|F_r\|_2$
converge weakly to zero, since
$|\langle f_r,g\rangle_2|\le\|{\bf1}_{E_r}g\|_2\to0$
for every $g\in L^2$. Their energies are bounded by a fixed $C$.
If the projection $E_A([0,2C+1])$ had finite rank, its image of
$f_r$ would tend to zero in norm. Yet
\[
 \|E_A([0,2C+1]) f_r\|_2^2
 \ge1-(2C+1)^{-1}\mathcal E(f_r)\ge1-C/(2C+1).
\] This proves \eqref{ra:ess}
since an infinite-rank projection on a compact spectral interval
requires a point of the essential spectrum there. Both $P_t$
and $(I+A)^{-1}$ are bounded below on this infinite-dimensional
subspace and hence cannot be compact.
At criticality the gap is zero and constants are the entire
nullspace. Thus zero cannot be an isolated eigenvalue of finite
multiplicity.
\end{proof}

\begin{remark}\label{ra:layer}
The normalized functions $f_r$ in the proof converge weakly to
zero and have bounded energy. By Proposition~\ref{ly:leak} and
the compactness argument following its proof,
$\|\Pi_{0,1}f_r\|_2\to0$. Thus the first layer does not account
for the failure of compactness.
\end{remark}

For $0<\kappa<4$ we know from \eqref{fi:strict} that
$0\le\Lambda(\nu)<1/2$. Divergence of the logarithmic Sobolev
constants in \eqref{ra:ls} leaves open whether the first
inequality is strict.

\subsection{Coalescing labels and the essential spectrum}\label{sec:11-5}
At criticality the poor relaxation of pairs with nearby labels
is stronger than the fixed pair bounds suggest. We now vary the
labels at each prescribed time to determine the full variance
supremum. Below criticality the same family of pairs leads to
a Gaussian limit after translation of the energy coordinate.

\passage{sub:11-5-1}
\label{denx:profile}

Recall the profile $\beta$ and the variance supremum $d$ for
the full form. For two distinct labels we use the definition
of $\beta_z$ in Section~\ref{sec:11-3} for all $0<\kappa\le4$.
Distinguish the two quantities
\[
 d_z(t)=\sup_{\operatorname{osc} f\le1}
       \operatorname{Var}_{\mu_z}(e^{-tA_z}f),\qquad
 d_z^{\rm obs}(t)=\sup_{\operatorname{osc} f\le1}
       \operatorname{Var}_{\mu_z}(R_t^z f),
\]
where the suprema are over real bounded functions.

For $0<r<1/4$ put
\[
 z(r)=(0,2\pi r),\qquad n_r=\log(1/r),\qquad
 S_r=s(2\pi Y_r).
\]
Here $Y_r$ is the normalized inverse gap and $s$ is the increasing
energy coordinate of Section~\ref{sec:11-1}. The signed coordinate
$S_r$ has density $w_{z(r)}$ with respect to $\dd s$.

For a fixed $F$ with $0\le F\le1$ we still have
$\operatorname{Var}_\nu(P_tF)\to0$ by Section~\ref{sec:2-5}.
The supremum in $d(t)$ is taken separately at each time. To
bound it from below we shall construct an observation of variance
close to $1/4$ and small energy. This requires a uniform upper
bound for the density of $S_r$. We start with a walk estimate
at a prescribed endpoint.

Write $X_j$ for the centered Gaussian walk with increment variance
two, $X_0=0$ and $H_j=\max_{0\le i\le j}X_i$. Denote its law by
$\Prob_*$ as on the tilted segment of \eqref{crit:model}.

\begin{lemma}\label{denx:walk}
For $a,\epsilon>0$, $N\ge2$ and $q\ge0$,
\[
 \E_*[e^{-aH_N-\epsilon|X_N+q|}]
 \le \frac{C}{N}\big(e^{-c q^2/N}+e^{-c q}\big).
\]
The constants may depend on $a,\epsilon$.
\end{lemma}
\begin{proof}
For $u,y\ge0$ put $p_j(u,y)=\Prob_*(H_j\le y,X_j\le-u)$.
By the survival bound used in \eqref{crit:killed},
$p_j(0,y)\le C(1+y)/\sqrt j$. Fix $2^{-1/2}<\gamma<1$.
Splitting at $k=\lfloor j/2\rfloor$, for $j\ge2$,
\[
 p_j(u,y)\le p_k(\gamma u,y)
    +C(1+y)j^{-1/2}\exp(-c_\gamma u^2/j).
\]
Indeed, either $X_k\le-\gamma u$ or the remaining independent
increment is at most $-(1-\gamma)u$. For $u^2\ge j$ iteration
down to time one gives the bound
\[
 \frac{C(1+y)}{\sqrt j}
 \sum_{\ell\ge0}2^{\ell/2}
     e^{-c_\gamma(2\gamma^2)^\ell u^2/j}
 \le \frac{C'(1+y)}{\sqrt j} e^{-c' u^2/j}.
\]
Indeed the successive times are $\lfloor j2^{-\ell}\rfloor$ and
the time-one term satisfies the same Gaussian estimate. For $u^2<j$
use survival alone.

Split at $\lfloor N/2\rfloor$. For an endpoint $x<0$ the
intermediate value is at most $x/2$ or the final increment has
absolute value at least $|x|/2$. Apply the preceding bound in
the first case and Gaussian density decay in the second to get
\[
 \Prob_*(H_N\le y,X_N\in\dd x)
 \le C(1+y)N^{-1} e^{-c(x_-)^2/N}\,\dd x,\qquad
 x_-=\max(-x,0).
\]
For $x\ge0$ use survival and the unrestricted density.
Integrate against $a e^{-ay}\dd y$ on $y\ge0$, then
against $e^{-\epsilon|x+q|}\dd x$. On $|x+q|\le q/2$ use $x_-\ge q/2$ and integrate
$e^{-\epsilon|x+q|}$. On the complement the same integral is at
most $2\epsilon^{-1}e^{-\epsilon q/2}$.
\end{proof}

We use this estimate to locate an inverse gap whose mass is
prescribed. Let $\mu$ be normalized critical circle chaos and $I,J$
subarcs of
an arc $K$ of normalized length at most $C_0u$. Their lengths and
separation are each at least $c_1u$ in the same units, where $c_1>0$ is fixed.
Write $A_1=\mu(I)$, $A_2=\mu(J)$, $A_3=\mu(K)$ and
$N=\lfloor\log(1/u)\rfloor$. Take $u$ sufficiently small.

\begin{lemma}\label{denx:two}
Uniformly for $0<t<1$, $q=\log(1/t)$,
\[
 \E[\min(A_1,A_2,t)\,{\bf1}_{\{A_3\ge t\}}]
 \le \frac{C u}{N}\big(e^{-c q^2/N}+e^{-cq}\big).
\]
\end{lemma}
\begin{proof}
Fix $0<\epsilon<1/4$, $p=(1-\epsilon)/2$.
The integrand is bounded up to a constant by
\[
 (A_1 A_2)^p t^\epsilon
       \left(\frac{A_3}{A_3+t}\right)^{2\epsilon}.
\]
Indeed $2p+\epsilon=1$ and on $\{A_3\ge t\}$ the fraction is
at least $1/2$. For unnormalized masses $M$ of total $T$ the
random factors are
\[
 M(I)^p M(J)^p T^{-2p}
 M(K)^{2\epsilon}\big(M(K)+tT\big)^{-2\epsilon}.
\]
The covariance comparison of Lemma~\ref{an4:two} applies uniformly
in $t$. Indeed for a product $F=\prod_l L_l^{b_l}$ of positive
affine forms in mass elements $w_i$ with nonnegative coefficients
and nonnegative constant terms,
\[
 \sum_{i,j}w_iw_j|\partial_i\partial_j F|
 \le \left((\textstyle\sum_l |b_l|)^2+
                 \textstyle\sum_l |b_l|\right)F.
\]
This follows from $\sum_i w_i\partial_iL_l\le L_l$ and the product
rule, also for overlapping sets. The normalized expression is
bounded, so the approximation and critical limit in the proof of
Proposition~\ref{crit:mass} apply.

\emph{Separation of the masses.}
Place $K$ in the positive band $[N-m,N+m]$ of the radial chart
with $m$ fixed. Freeze the Brownian part there at $N$ as in
Lemma~\ref{an4:two}. Retain in $T$ the band and the positive
shells $0,\ldots,k$ with $k=N-m-2$, increasing the expression
while keeping it bounded by one. By bounded cross covariance
we may now take the stationary fields on these shells and on
the band independent. After this comparison drop all but the
first maximizing shell among $0,\ldots,k$ in the retained total.
Its mass is comparable to
$e^{H_k}Z_0$, where $Z_0$ has the stationary unit interval law
conditionally on the walk. Write $Z_1,Z_2,Z_3$ for stationary
masses on $I,J,K$ in the band, absorbing bounded deterministic
weights into constants. The resulting upper bound is
\[
 C\E\left[
 e^{2p(X_N-H_k)}(Z_1Z_2)^p Z_0^{-2p}t^\epsilon
 \min\left(1,\frac{e^{X_N-H_k} Z_3}{t Z_0}\right)^{2\epsilon}
 \right].
\]
Here the walk still has drift $-2$. Conditionally on the walk both
$\E[(Z_1Z_2)^pZ_0^{-2p}]$ and
$\E[(Z_1Z_2)^p Z_3^{2\epsilon}Z_0^{-2p-2\epsilon}]$
are bounded uniformly. For the second use Cauchy--Schwarz with
$2p<1$ and $4\epsilon<1$. The mixed moment of $(Z_1Z_2)^{2p}$
is bounded by decoupling the two separated intervals by covariance
comparison. To justify the comparison for positive moments fix
$L>0$ and replace each mass $Z$ by $Z/(1+Z/L)$. At multiplier
$\alpha<1$ rescale both sets of masses by $(1-\alpha)^{-1}$
before this truncation. The affine estimate is uniform in
$L,\alpha$. Pass first to the critical limit as in
Proposition~\ref{crit:mass}, using boundedness at fixed $L$.
The common deterministic normalization of the limiting masses
can be absorbed into $L$ and a common factor. Now let
$L\uparrow\infty$ by monotone convergence. The individual orders are
below one, and the independent $Z_0$ has every inverse moment.

\emph{The endpoint estimate.}
Set $D_0=X_N-H_k$. After conditioning on the walk the two estimates
give separately the bounds
\[
 C e^{2pD_0-\epsilon q},\qquad
 C e^{2pD_0-\epsilon q+2\epsilon(D_0+q)} .
\]
Take their minimum and change measure by $e^{X_N+N}$ as in
\eqref{crit:model}. Since $2p=1-\epsilon$,
writing $w=X_N-H_k+q$ gives
$e^{-\epsilon w}\min(1,e^{2\epsilon w})=e^{-\epsilon|w|}$.
The resulting bound is
\[
 C e^{-N}\E_*\big[
 e^{-H_k}\exp(-\epsilon|X_N-H_k+q|)\big]
 \le C' e^{-N}\E_*\big[
 e^{-(1-\epsilon)H_k-\epsilon|X_k+q|}\big].
\]
Indeed
$|X_N-H_k+q|\ge |X_k+q|-H_k-|X_N-X_k|$ and
$\E_*\exp(\epsilon|X_N-X_k|)\le 2e^{(m+2)\epsilon^2}$.
The last $m+2$ tilted increments are independent of the past. Lemma~\ref{denx:walk} and
$e^{-N}\asymp u$ finish the proof.
\end{proof}

\passage{sub:11-5-2}

We can now estimate the full density of $S_r$ and the relaxation
of both operators attached to the pair $z(r)$.

\begin{theorem}\label{denx:crit}
Let $\kappa=4$. For all sufficiently small $r$,
\begin{align}
 \sup_{s\in\R}w_{z(r)}(s)&\le C/n_r,\qquad
 \sup_{s\ge0}w_{z(r)}(s)\le C\sqrt r,\label{denx:sbound}\\
 \min\{d_{z(r)}(t),d_{z(r)}^{\rm obs}(t)\}
       &\ge \tfrac14-C\sqrt t/n_r &&(t>0),\label{denx:long}\\
 \beta_{z(r)}(v)&\ge c_v n_r^2 &&(0<v<1/4).
 \label{denx:weakpair}
\end{align}
Consequently
\[
 \beta(v)=\infty\quad(0<v<1/4),\qquad
 d(t)=1/4\quad(0\le t<\infty).
\]
\end{theorem}
\begin{proof}
\emph{Density in the energy coordinate.}
Use the independent fields and phase of Theorem~\ref{ph:main}
and put $\tau=\mu_Z([0,2\pi r])$. Conditionally on the fields, the
endpoints in source mass coordinates are $\Theta,\Theta+\tau$
modulo one. To estimate $\nu\{u\le Y_r\le2u\}$ for small $u$,
partition the possible starting points into $\lceil4/u\rceil$
equal arcs $I$. In normalized units measured from the left
endpoint of $I$, the other endpoint must belong to $J=[u,9u/4]$
and $K=[0,9u/4]$ contains the entire arc. The admissible phases
have length at most
\[
 \min\{\mu_Y(I),\mu_Y(J),\tau\}\,
        {\bf1}_{\{\mu_Y(K)\ge\tau\}} .
\]
Indeed each endpoint separately is uniform in mass coordinates
and the first must lie within mass $\tau$ of the right end of $I$.

Apply Lemma~\ref{denx:two} conditionally on $\tau$ and sum over
$I$. The result is bounded by $C/N$ uniformly in $\tau$.
By rotation invariance $\E\tau=r$, so the contribution from
$\tau>\sqrt r$ is at most $C\sqrt r/N$. On the complement
$q=\log(1/\tau)\ge n_r/2$. With $n=n_r$ we obtain
\begin{equation}\label{denx:ann}
 \nu\{u\le Y_r\le2u\}
 \le \frac C N\big(e^{-c n^2/N}+e^{-cn}\big),
 \qquad N=\lfloor\log(1/u)\rfloor .
\end{equation}
By \eqref{an:log} the density of $Y_r$ anywhere in this annulus
is comparable to its mean there uniformly in the labels.
Since $\sqrt{a(2\pi u)}\asymp u\sqrt N$ by \eqref{pa:kernel},
\[
 w_{z(r)}(s(2\pi u))
 \le \frac C{\sqrt N}(e^{-c n^2/N}+e^{-cn})
 \le C'/n .
\]
The last inequality uses
$N^{-1/2}e^{-cn^2/N}=n^{-1}(n/\sqrt N)e^{-c(n/\sqrt N)^2}$
and $\sup_{v\ge0}v e^{-cv^2}<\infty$.
For the opposite orientation the initial phase is $\Theta+\tau$
and the prescribed mass is $1-\tau$. The same conditional bound,
now using only $C/N$, and $\E_\nu Y_r=r$ give
\[
 \nu\{u\le1-Y_r\le2u\}\le C\min(N^{-1},r)
 \qquad (u<1/4).
\]
Indeed the event implies $Y_r>1/2$. By \eqref{an:log} and
the symmetry of $a$,
\[
 w_{z(r)}(s(2\pi(1-u)))
 \le C\sqrt N\min(N^{-1},r)\le C\sqrt r .
\]
On the remaining compact interval away from both endpoints use
$\E_\nu Y_r=r$ and \eqref{an:log} to bound the density by $Cr$.
Since $\sqrt r=O(1/n_r)$, this proves \eqref{denx:sbound}.

\emph{A test at the median.}
Let $m_r$ be the median of $S_r$. It is negative since
$\nu(Y_r\ge1/2)\le 2r$. For $l>0$ let $f_l$ be zero below
$m_r-l$, linear of slope $1/l$ up to $m_r$ and one thereafter.
Regard it as a function of the energy coordinate. By
Proposition~\ref{fi:generator-th}, \eqref{pa:form} and
\eqref{denx:sbound},
\[
 \operatorname{Var}_{\mu_{z(r)}} f_l
   \ge 1/4-C l/n,\qquad
 \mathcal E_{z(r)}(f_l)\le C/(nl).
\]
Indeed $\mathbf1_{[m_r,\infty)}$ has variance $1/4$, and
\[
 \int |f_l-\mathbf1_{[m_r,\infty)}|\,w_{z(r)}\,\dd s
 \le\int_{m_r-l}^{m_r}w_{z(r)}\,\dd s\le C l/n.
\]
On the same interval the squared slope is $l^{-2}$.
The spectral inequality $1-e^{-t x}\le t x$ gives
\[
 \langle f_l,(I-R_t^{z(r)})f_l\rangle
 =\langle J_{z(r)} f_l,(I-P_t)J_{z(r)}f_l\rangle
 \le t\mathcal E_{z(r)}(f_l).
\]
The same upper bound holds for $I-e^{-tA_{z(r)}}$.
For either mean-preserving self-adjoint contraction $T$,
$I-T^2=2(I-T)-(I-T)^2\le2(I-T)$, so
\[
 \operatorname{Var}(Tf_l)
 \ge \operatorname{Var}(f_l)-2\langle f_l,(I-T)f_l\rangle
 \ge\tfrac14-C(l+t/l)/n .
\]
Choose $l=\sqrt t$ for \eqref{denx:long}, and $l=c_v' n$ with
$Cc_v'<(1/4-v)/2$ for \eqref{denx:weakpair}.
Now $\beta(v)\ge\beta_{z(r)}(v)$ by \eqref{fi:form} and
$d(t)\ge d_{z(r)}^{\rm obs}(t)$ by conditional expectation.
Let $r\downarrow0$ and use the upper bound $1/4$ for the variance
of a variable of oscillation at most one.
\end{proof}

\passage{sub:11-5-3}

Below criticality the gap on the energy scale has fluctuations
of order one about a moving center. Let $0<b=\kappa/4<1$.
With $c_0$ as in Lemma~\ref{pa:shift}, put
\[
 a_b=\frac{1+b}{1-b},\qquad
 \sigma_b^2=\frac{2b}{(1+b)(1-b)^2},\qquad
 U_r=S_r+\sqrt{2a_b n_r}+c_0 .
\]
Let $\gamma_b$ be the centered Gaussian law of variance $\sigma_b^2$.

For $f\in C_c^\infty(\R)$, \eqref{pa:form} gives
$\mathcal E(f(U_r))=\E_\nu|f'(U_r)|^2$. Thus a limit law for $U_r$ gives tests of
the variational levels of both the observed and the full forms.

The random source endpoint is sampled according to boundary
length, while the endpoint on the target circle is deterministic.
We shall use both local mass estimates in the following lemma.

Let $X$ be a real circle field of covariance
$C_X(x,y)=-2\log|e^{\ii x}-e^{\ii y}|$ with chaos $M$ at multiplier
$\sqrt b$ and total $T$. Write $I_\delta(x)$ for the oriented
arc of normalized length $\delta$ starting at $x$. For $d=0,1$
define
\[
 M_x^{(d)}(\dd y)=
     |e^{\ii y}-e^{\ii x}|^{-2bd}M(\dd y),\qquad
 X_\delta(x)=\int X(x+\delta u)\rho(u)\,\dd u ,
\]
where $\rho$ is a smooth nonnegative probability density supported
in $(-1,1)$. The last integral denotes field pairing.

\begin{lemma}\label{denx:root}
For fixed $x$ and $\delta\downarrow0$, with $L=\log(1/\delta)$,
\[
 \log M_x^{(d)}(I_\delta(x))
 =-(1+b-2bd)L+\sqrt b X_\delta(x)+O_{\Prob}(1).
\]
Both total masses are almost surely finite and positive.
Under the probability measure $\Prob(\dd X)M(\dd x)$, the pair
$(x,M)$ has the law of $(x,M_x^{(1)})$ under
$\lambda(\dd x)\Prob(\dd X)$.
\end{lemma}
\begin{proof}
Rescale the arc to $0<u<2\pi$ and subtract $X_\delta(x)$
from the rescaled field. Denote the Wick measure of this difference
with reference $\dd u/(2\pi)$ by $M_\delta^0$. Uniformly in $u$,
\[
 \operatorname{Var} X_\delta(x)=2L+O(1),\qquad
 \operatorname{Cov}(X(x+\delta u),X_\delta(x))=2L+O(1).
\]
The covariance of the difference field equals
$-2\log|u-v|+O(1)$ with uniformly bounded remainder. Factoring
out the subtracted variable in the Wick exponential gives
\[
 M(I_\delta(x))=
 \delta^{1+b}e^{\sqrt b X_\delta(x)}
       \int_0^{2\pi}e^{R_\delta(u)}M_\delta^0(\dd u),
 \qquad \sup_{\delta,u}|R_\delta(u)|<\infty .
\]
Indeed the deterministic exponent before extracting $\delta^b$
is $b\operatorname{Var}(X_\delta)/2-
b\operatorname{Cov}(X(x+\delta u),X_\delta)$.
Use smooth approximations and then convergence on the fixed
interval. The integral has uniformly bounded first and inverse moments
by the covariance comparison used in Proposition~\ref{rad:main}.
This proves the formula for $d=0$.

For $d=1$ the extra weight on the rescaled arc is comparable to
$\delta^{-2b}u^{-2b}$. For $0<p<\min(1,(1-b)/b)$ and $0<l<1$,
\[
 \E[M_\delta^0([l,2l])^p]\le C_p l^{(1+b)p-bp^2}.
\]
Indeed rescale the interval once more. Up to bounded covariance
error its field is a fixed logarithmic field plus an independent
Gaussian of variance $2\log(1/l)$. Apply covariance comparison
for the power $p$ and integrate the Gaussian factor.
For $l=2^{-j}$ the sum of the weighted moment bounds is
\[
 C_p\sum_{j\ge1}2^{-j((1-b)p-bp^2)}<\infty .
\]
Subadditivity bounds the $p$th moment of the weighted integral,
and the unweighted lower bound gives tightness of its reciprocal.
The same estimate on the other side of $x$ gives finiteness of
the weighted total.

Finally $\E M(\dd x)=\lambda(\dd x)$ by subcritical uniform
integrability. Insert one Wick exponential at $x$ in the smooth
approximation and translate the Gaussian field. For continuous
$\phi(x,y)$ vanishing near the diagonal the translated mass
integral converges to $\int\phi(x,y)e^{bC_X(x,y)}M(\dd y)$.
More precisely one may take a bounded continuous test of $x$ and
finitely many such integrals. On the original side convergence
follows from weak convergence of random measures, uniform on the
compact family $\{\phi(x,\cdot):x\in\T\}$, and uniform integrability
of the total. On the translated side the factors converge uniformly
away from the diagonal and the outer test is bounded. This
determines the joint law off the root. Thus for a bounded
continuous test $F$ of $x$ and the measure and for a continuous
cutoff $\chi$ vanishing near zero we have
\[
 \E\int_\T F(x,\chi(\cdot-x)M)\,M(\dd x)
  =\int_\T\E F(x,\chi(\cdot-x)M_x^{(1)})\,\lambda(\dd x).
\]
Both measures have zero mass at the root. Let $0\le\chi\le1$
increase to $\mathbf1_{\T\setminus\{0\}}$ and use bounded convergence.
\end{proof}

\passage{sub:11-5-4}

The two mass exponents in the lemma are $1-b$ at the random
source point and $1+b$ at the fixed target. Their ratio determines
the centering of $U_r$.

\begin{theorem}\label{denx:sub}
For every $G\in L^1(\nu)$ and $f\in C_b(\R)$,
\begin{equation}\label{denx:stable}
 \lim_{r\downarrow0}\E_\nu[G f(U_r)]
     =\E_\nu G\int f\,\dd\gamma_b .
\end{equation}
Moreover,
\begin{align}
 \Lambda(\nu)&\le\inf\sigma_{\rm ess}(A)
 \le \sigma_b^{-2}=\frac{(1+b)(1-b)^2}{2b},\label{denx:spec}\\
 \limsup_{r\downarrow0}\Lambda_1(J_{z(r)}\Dom\mathcal E_{z(r)})
   &\le \sigma_b^{-2} .\label{denx:gap}
\end{align}
\end{theorem}
\begin{proof}
\emph{Sampling the source endpoint.}
Let $X_1,X_2$ be independent subcritical fields with measures
$M_1,M_2$. Under the lift $\pi$ the first source point
$x=h^{-1}(0)$ has conditional law $M_1/M_1(\T)$ by
Theorem~\ref{ph:main}. Given the two normalized measures and $x$,
\eqref{ph:phase} determines $h$. The distribution functions
are continuous and strictly increasing, so their inverses are
measurable by rational approximation.

To compute with this law, write $\Prob^\circ$ for the product of
the law of the fields and $\lambda(\dd x)$. Write $M_{1,x}^{(1)}$
for the measure of Lemma~\ref{denx:root} formed from $M_1$, and put
\[
 T_1=M_{1,x}^{(1)}(\T),\qquad T_2=M_2(\T).
\]
Under $\Prob^\circ$ match $M_{1,x}^{(1)}/T_1$ to $M_2/T_2$ with
$h^{-1}(0)=x$. For every nonnegative measurable test $F$ of the
root and the two measures, the lemma gives
\[
 \E_\pi F(x,M_1,M_2)
 =\E\int_\T F(x,M_1,M_2)\,\frac{M_1(\dd x)}{M_1(\T)}
 =\E^\circ\left[\frac{F(x,M_{1,x}^{(1)},M_2)}{T_1}\right].
\]
In particular the law of the matched welding after weighting by
$1/T_1$ is $Z_{\beta_b}^{-1}e^{\beta_b C(h)}\nu(\dd h)$ by
\cite[(4.12)]{U}. We can remove this weight either directly or by
\eqref{tail:untilt}. In the notation of Section~\ref{sub:8-3-1},
\[
 \E_\nu G
 =Z_{\beta_b}\E^\circ\left[\frac{e^{-\beta_b C(h)}}{T_1}G(h)\right]
 =Z_{\beta_b}\E^\circ[T_1^{\theta-1}T_2^{-\theta}G(h)] .
\]
Taking $G=1$ shows that both densities integrate to one. The two
identities concern the welding marginal. In particular both
weights may be applied to integrable welding observables.

\emph{The two logarithmic masses.}
For $n=n_r$ and fixed $y\in\R$ put $N=a_bn+y\sqrt n$,
$\delta=e^{-N}$. Denote the normalized source and target masses of
$I_\delta(x)$ and $I_r(0)$ respectively by $V_1,V_2$. The lemma gives
\[
 \frac{\log V_1-\log V_2}{\sqrt n}
 =-(1-b)y+\frac{\sqrt b}{\sqrt n}
       (X_{1,\delta}(x)-X_{2,r}(0))+o_{\Prob}(1).
\]
Here $(1-b)a_b=1+b$, so the terms linear in $n$ cancel.
The logarithms of the totals divided by $\sqrt n$ vanish.
The Gaussian term tends to $\mathcal N(0,2b(a_b+1))$ independently
of every fixed integrable weight in the sense of \eqref{denx:stable}.
Indeed condition on $x$. The covariances with each of finitely
many smooth linear field tests are $O(n^{-1/2})$ uniformly in $x$,
and the variances follow from the lemma. For example, for a smooth test $\phi$ the absolute covariance
with $\langle X_1,\phi\rangle$ is at most
\[
 \frac{C_b}{\sqrt n}\|\phi\|_\infty
     \sup_{z\in\T}\int_\T |C_X(z,y)|\,\lambda(\dd y)=O(n^{-1/2}).
\]
Conditional joint Gaussian convergence, integration in $x$ and
$L^1$ approximation by bounded continuous tests of $x$ and finitely
many Fourier coordinates give the assertion.
An error tending to zero in probability preserves these limits by
truncation. The weight may include the displayed probability weight
times an integrable welding observable since the matched welding
is determined by the measures and $x$.

Now $Y_r\le\delta$ exactly when $V_1\ge V_2$. For a bounded
nonnegative welding observable $G$, with $\Psi$ the standard
normal distribution function, the preceding convergence gives
\[
 \lim_{r\downarrow0}
 \E_\nu\left[G\,\mathbf1_{\{\log(1/Y_r)\ge a_bn+y\sqrt n\}}\right]
 =\E_\nu G\left(1-\Psi\left(\frac{(1-b)y}{\sqrt{2b(a_b+1)}}\right)\right).
\]
Here the limiting Gaussian assigns zero mass to the threshold.
Taking differences and truncating $G$ extends this identity
to $L^1(\nu)$. Hence
\[
 \frac{\log(1/Y_r)-a_b n}{\sqrt n}
 \ \Longrightarrow\
 \mathcal N\left(0,\frac{2b(a_b+1)}{(1-b)^2}\right)
\]
with the same independence property. Put $L_r=\log(1/Y_r)$. We have $L_r/n\to a_b$ in probability.
By Lemma~\ref{pa:shift}, with the constant $\log(2\pi)$ absorbed
in the error,
\[
 U_r=\sqrt{2a_b n}-\sqrt{2L_r}+o_\nu(1)
   =-\frac{L_r-a_b n}{\sqrt{2a_b n}}+o_\nu(1),
\]
where the remainder tends to zero in probability. This proves
\eqref{denx:stable} since
$b(a_b+1)/(a_b(1-b)^2)=\sigma_b^2$.

\emph{The essential spectrum.}
For a nonconstant $f\in C_c^\infty(\R)$ take
$G_r=f(U_r)-\E_\nu f(U_r)$. Then $G_r\rightharpoonup0$ in $L^2$,
and \eqref{pa:form} gives
\[
 \frac{\mathcal E(G_r)}{\|G_r\|_2^2}
 \longrightarrow
 \frac{\int |f'|^2\,\dd\gamma_b}
      {\operatorname{Var}_{\gamma_b}f}.
\]
Let $a$ exceed the limiting quotient. Since
\[
 \frac{\mathcal E(G_r)}{\|G_r\|_2^2}\ge
 a\left(1-\frac{\|E_A([0,a])G_r\|_2^2}{\|G_r\|_2^2}\right),
\]
$E_A([0,a])$ has infinite rank. Otherwise its action on
$G_r/\|G_r\|_2$ would converge to zero in norm.
For the restricted gap use $G_r$ directly in the variational
principle. Finally take $f(u)=u\chi(u/R)$ with a smooth compactly
supported cutoff equal to one near zero, then let $R\to\infty$.
Dominated convergence gives \eqref{denx:spec}--\eqref{denx:gap}.
\end{proof}

For fixed $0<b<1$, strict positivity of $\Lambda(\nu)$ remains
undecided by these estimates. Together with \eqref{fi:ritz} they
give an upper bound of order $(1-b)^2$ as $b\uparrow1$.

\begin{corollary}\label{denx:near}
For $0<b<1$, $0<v<1/4$ and $t>0$,
\[
 \beta(v)\ge c_v\sigma_b^2,\qquad
 \liminf_{r\downarrow0}\min\{d_{z(r)}(t),d_{z(r)}^{\rm obs}(t)\}
 \ge \tfrac14-C\sqrt t/\sigma_b ,
\]
where $c_v,C$ are independent of $b$. In particular for fixed
$t>0$ the full variance supremum $d(t)$ tends to $1/4$ as
$b\uparrow1$.
\end{corollary}
\begin{proof}
Take a smooth nondecreasing $f$ equal to zero on $(-\infty,-1]$
and one on $[1,\infty)$. For $l>0$ put $F_r=f(U_r/l)$.
By \eqref{denx:stable} and the Gaussian density bound,
\begin{align*}
 \lim_{r\downarrow0}\operatorname{Var}_\nu F_r
 &=\operatorname{Var}_{\gamma_b}(f(\cdot/l))
         \ge1/4-C l/\sigma_b,\\
 \lim_{r\downarrow0}\mathcal E(F_r)
 &=l^{-2}\int|f'(x/l)|^2\,\gamma_b(\dd x)
         \le C/(l\sigma_b).
\end{align*}
Choose $l=c_v'\sigma_b$ with $Cc_v'<(1/4-v)/2$ for the weak
inequality, and $l=\sqrt t$ for the two contraction estimates
in the proof of Theorem~\ref{denx:crit}.
\end{proof}

\subsection{Uniform estimates for families of observations}\label{sec:11-6}
We shall study refinement of a grid and variation of its labels
separately. For a fixed number of marks we first keep the labels
separated. For subcritical pairs we shall then remove the
separation condition.

\passage{sub:11-6-1}

For the nested labels of Theorem~\ref{fi:limit} write $\beta_m$
for the profile of the form on $V_m$. For an arbitrary finite
configuration $z$ use the same definition of $d_z^{\rm obs}$ as
for a pair.

In the second limit the number of marks is fixed and $K$ is a
compact set of distinct configurations.

\begin{proposition}\label{denx:fixed}
For every $0<\kappa\le4$,
\[
 \beta_m(v)\uparrow\beta(v)\quad(v>0),\qquad
 \lim_{t\to\infty}\sup_{z\in K} d_z^{\rm obs}(t)=0 .
\]
For $\kappa=4$, $0<v<1/4$ and all sufficiently large $m$,
$\beta_m(v)\ge c_v(\log m)^2$.
\end{proposition}
\begin{proof}
Given a bounded form function $F$, approximate it in the form norm
from the nested spaces and truncate each approximant to the
essential range interval of $F$. This preserves convergence in $L^2$
and does not increase energy. More precisely, for the truncations $\widetilde F_m$ of the
approximants $F_m$,
\[
 \mathcal E(F)\le\liminf_m\mathcal E(\widetilde F_m)
 \le\limsup_m\mathcal E(\widetilde F_m)
 \le\lim_m\mathcal E(F_m)=\mathcal E(F).
\] The oscillations are at most
$\operatorname{osc} F$, proving the profile identity by taking
suprema. Among $m$ labels a consecutive gap has normalized length
at most $1/m$. Apply \eqref{denx:weakpair} and rotation invariance.

For the second limit it suffices by compactness and centering
to take $t_j\to\infty$, $z_j\to z$ in $K$ and $0\le f_j\le1$
on the respective observation spaces. Put
\[
 F_j=J_{z_j}f_j-\int f_j\,\dd\mu_{z_j},\quad
 G_j=P_{t_j}F_j,\quad g_j=J_{z_j}^*G_j .
\]
Then $|G_j|,|g_j|\le1$, $\mathcal E(G_j)\le C/t_j$ by
\eqref{op:heat} and $G_j\rightharpoonup0$ by self-adjointness and
strong convergence of $P_t$ to the mean. Eventually the chamber
is fixed. For each $\chi\in C_c^\infty(\Omega_z)$,
\[
 \|\chi p_{z_j}g_j\|_{H^1(\T^m)}
 \le C_\chi(\|G_j\|_2+\|DG_j\|_2).
\]
Indeed put $K_\chi=\operatorname{supp}\chi$ and apply the finite
lift $L_i$ of Lemma~\ref{dist:weight} with observation $Q_{z_j}$.
Its coefficients and first derivatives on the cutoff region
are bounded uniformly in $j$, and the finitely many scores
are bounded. Thus for $H= L_i(\chi(Q_{z_j})G_j)$,
\[
 \|H\|_2\le C_\chi(\|G_j\|_2+\|DG_j\|_2),\qquad
 \partial_i(\chi p_{z_j}g_j)
   =-p_{z_j}\E_\nu[H\mid Q_{z_j}=\cdot]
\]
in distributions. Conditional Cauchy--Schwarz gives
\[
 \|p_{z_j}\E_\nu[H\mid Q_{z_j}=\cdot]\|_{L^2(K_\chi,\lambda^{\otimes m})}^2
 \le \big(\sup_{K_\chi}p_{z_j}\big)\|H\|_2^2 .
\]
The supremum is bounded uniformly by Theorem~\ref{an:main}.
Use the same estimate with $H=\chi(Q_{z_j})G_j$ for the
undifferentiated term. The transfer first holds on cylinders and
passes to $G_j$ by approximation in the closed form.

For each smooth $\phi$ on the torus,
$J_{z_j}(\chi\phi)\to J_z(\chi\phi)$ in $L^2$ by continuity of the
inverse welding and bounded convergence. Hence
\[
 \int_{\T^m}\phi\chi p_{z_j}g_j\,\dd\lambda^{\otimes m}
 =\langle J_{z_j}(\chi\phi),G_j\rangle_2\longrightarrow0 .
\]
Compactness of $H^1$ in $L^2$ on the torus now gives
$\chi p_{z_j}g_j\to0$ strongly in $L^2$. On the compact support the densities
are bounded below uniformly by Theorem~\ref{an:main}. Finally
$\mu_{z_j}$ converges weakly to $\mu_z$, which gives arbitrarily
small limiting mass to closed shrinking neighborhoods of the
collision set. Exhausting the chamber yields
$\|g_j\|_{L^2(\mu_{z_j})}\to0$. Compactness of $K$ proves uniformity.
\end{proof}

\passage{sub:11-6-2}

Fix $0<b<1$. The shift in the energy coordinate will be written
$h_r=\sqrt{2a_b n_r}+c_0$, so that $U_r=S_r+h_r$. We use
the same definitions of $z(r),S_r,h_r,U_r$ for $r\le1/2$.
Denote the density of $U_r$ by $w_r^*(x)=w_{z(r)}(x-h_r)$.
The weak limit in \eqref{denx:stable} does not control the minimum
of $w_r^*$ on a compact interval. We obtain a uniform lower bound
by varying a single Gaussian coordinate of the target field.

The numerical constants denoted by $c_b,C_b$ may change between
estimates. To estimate the mass on the target side, write
$V=M(I_r(0))/T$ for subcritical circle chaos and $n=\log(1/r)$.

\begin{lemma}\label{denx:target}
For every fixed $d>0$, uniformly for
$L\ge1$ and $n\ge C_{b,d}L^2$,
\[
 \inf_{|y+(1+b)n|\le L\sqrt n}
       \Prob\{y\le\log V\le y+d\}
       \ge c_{b,d}e^{-C_{b,d}L^2}/\sqrt n .
\]
\end{lemma}
\begin{proof}
Take $\xi=X_r(0)$ as in Lemma~\ref{denx:root} and
$v_r=\operatorname{Var}\xi=2n+O(1)$. Put
\[
 k_r(u)=v_r^{-1}\operatorname{Cov}(X(u),\xi),\qquad
 X^0=X-k_r\xi .
\]
The field $X^0$ is independent of $\xi$. Convolution of the
logarithmic kernel gives, with $d_0(u)$ the circular distance
to zero,
\[
 \sup_{I_r(0)}|k_r-1|\le C/n,\qquad
 |k_r(u)|\le C n^{-1}\big(1+\log^+(1/(r\vee d_0(u)))\big).
\]
For the first estimate rescale by $r$. For the second, use
the same rescaling within distance $3r$ and comparability
of distances in the convolution elsewhere.
Let $M^0$ be the Wick measure of $X^0$. For a real parameter $z$
define
\[
 M_z(\dd u)=
    \exp\{\sqrt b\,k_r(u)z-bv_r k_r(u)^2/2\}M^0(\dd u),
 \qquad \ell_r(z)=\log\frac{M_z(I_r(0))}{M_z(\T)} .
\]
Then $M=M_\xi$, by factoring the smooth Gaussian component
in the Wick regularization. For $1\le A\le c\sqrt n$ with
sufficiently small $c>0$, uniformly in $A$,
\begin{equation}\label{denx:window}
 \sup_{|z|\le A\sqrt n}
   |\ell_r(z)+(1+b)n-\sqrt b\,z|=O_{\Prob}(1).
\end{equation}
Indeed on $I_r(0)$ the exponential factor equals
$\exp(\sqrt b\, z-bn+O(1))$ uniformly in this range.
On rescaling the arc, the covariance of $X^0$ there is
$-2\log|u-v|+O(1)$. Thus $M^0(I_r(0))/r$ has uniformly bounded
first and inverse moments. For the total, use
\[
 \E\sup_{|z|\le A\sqrt n} M_z(\T)
 \le\int_\T e^{\sqrt b A\sqrt n|k_r(u)|}\,\lambda(\dd u)
 \le C .
\]
Indeed the integrand is bounded by $C(1+d_0(u)^{-1/2})$.
A fixed arc at positive distance from zero supplies a lower
bound by a fixed constant times its $M^0$ mass. The inverse
moments there are uniformly bounded by covariance comparison.
This proves \eqref{denx:window}.

Choose $A=(L+2)/\sqrt b$ and increase $C_{b,d}$ so that
$A\le c\sqrt n$. By \eqref{denx:window}, with probability at
least $1/2$ in $X^0$ we have
\[
 \ell_r(-A\sqrt n)\le y\le y+d\le\ell_r(A\sqrt n)
 \qquad\text{for all } |y+(1+b)n|\le L\sqrt n .
\]
Moreover, with $I=I_r(0)$,
\[
 |\ell_r'(z)|=\sqrt b\left|
 \frac{\int_I k_r\,\dd M_z}{M_z(I)}
 -\frac{\int_\T k_r\,\dd M_z}{M_z(\T)}\right|
 \le 2\sqrt b\|k_r\|_\infty\le C .
\]
Between the last crossing of $y$ before the first crossing
of $y+d$ and that first crossing, $\ell_r$ stays in $[y,y+d]$.
The interval between these two crossings has length at least
$d/C$ by the Lipschitz bound. Integrate the independent
Gaussian density of $\xi$, bounded below there by
$c e^{-C A^2}/\sqrt n$.
\end{proof}

\begin{lemma}\label{denx:subtail}
There exist $C,c>0$ depending only on $b$ such that for large $n$
and $1\le u\le c\sqrt n$,
\[
 \nu\{|\log(1/Y_r)-a_b n|>u\sqrt n\}\le C e^{-c u^2}.
\]
\end{lemma}
\begin{proof}
Under the product law $\Prob^\circ$ of the proof of
Theorem~\ref{denx:sub}, with the first measure rooted at $x$, put
$N=a_b n\pm u\sqrt n$, decreasing $c$ so that $N\asymp_b n$.
Take $V_1,V_2$ as there, with $\delta=e^{-N}$. The proof
of Lemma~\ref{denx:root} gives
\[
 \log V_1-\log V_2
 =\mp(1-b)u\sqrt n+\sqrt b\big(X_{1,\delta}(x)-X_{2,r}(0)\big)+H,
 \qquad \E e^{c'|H|}\le C'
\]
for some $c'>0$. Indeed the residual masses after scaling have
uniformly bounded small positive and negative moments. The
rooted total $T_1$ satisfies $\E T_1^p=\E T^{1+p}$ by the
rooting identity, with $T$ the ordinary total. These moments
are finite for $p<(1-b)/b$, including negative orders. Apply
H\"older to the logarithmic remainders. The Gaussian term has
variance at most $C_b n$ given $x$. The two events in question
require a reversal of the leading sign at the corresponding
endpoint. Their probabilities in this model sum to at most
$C(e^{-c u^2}+e^{-c u\sqrt n})$.

Use the second formula in the proof of Theorem~\ref{denx:sub} to
return to $\nu$. The weight
$Z_{\beta_b} T_1^{\theta-1}T_2^{-\theta}$, $\theta=(1-b)/b$,
belongs to some $L^{1+\epsilon}(\Prob^\circ)$
since $(\theta-1)(1+\epsilon)<\theta$ for sufficiently small
$\epsilon>0$ and the second total has all inverse moments.
H\"older's inequality gives the asserted bound.
\end{proof}

We now combine the local lower bound for target masses with
the tail bound for the inverse gap. The suprema below range
over all pairs of distinct labels, and $d_z$ refers to the
semigroup of the restricted form.

\begin{theorem}\label{denx:uniform}
For $R\ge1$ and $0<r\le1/2$,
\begin{equation}\label{denx:local}
 \inf_{|x|\le R} w_r^*(x)\ge c_b e^{-C_b R^2},\qquad
 \nu\{|U_r|>R\}\le C_b e^{-c_b R^2}.
\end{equation}
There is a $p_b>0$ such that
\begin{align*}
 \sup_z\beta_z(v)&\le C_b v^{-p_b} &&(0<v\le1/4),\\
 \sup_z d_z(t)&\le C_b(1+t)^{-1/p_b} &&(t\ge0).
\end{align*}
\end{theorem}
\begin{proof}
\emph{Small target gaps.}
First take $n=n_r\ge C_b R^2$ with $C_b$ sufficiently large.
By Lemma~\ref{pa:shift},
\[
 |\log(1/Y_r)-a_b n|\le c_b R\sqrt n
 \quad\Longrightarrow\quad |U_r|\le R
\]
for sufficiently small $c_b$. For $c_bR\ge1$ apply
Lemma~\ref{denx:subtail} with $u=c_bR\le c\sqrt n$.
For $1\le R<1/c_b$ increase the constant in the upper bound
of \eqref{denx:local} until the right side is at least one.

In the rooted representation of Theorem~\ref{denx:sub}, put
$W(u)=M_{1,x}^{(1)}(I_u(x))/T_1$, where $T_1$ is the rooted total
of the first field. Independently let $V$ be as in
Lemma~\ref{denx:target} for the second field.
For $s(2\pi u)=s_0-h_r$, $|s_0|\le R$, we have
$|N-a_b n|\le C'_b R\sqrt n$ with $N=\log(1/u)$, by
Lemma~\ref{pa:shift}. First take $n\ge C_1(b)R^2$ so that
$N\asymp_b n$. This comparison and the bound with $C'_b$ persist
if $C_1(b)$ is increased. There are constants $L,M<\infty$ and
$d>0$, independent of $n,N,R$, for which the event
\begin{equation}\label{denx:rootwindow}
 T_1\le M,\quad |\log W(u)+(1+b)n|\le LR\sqrt n,\quad
 \log W(2u)-\log W(u)\ge d
\end{equation}
has probability at least $1/2$.
For the first two conditions use finiteness of the total,
Lemma~\ref{denx:root} and $\operatorname{Var}X_u(x)=2N+O(1)$.
For the third, rescale both arcs by $u$ and factor out
$u^{1-b}e^{\sqrt b X_u(x)}$ from both the inner mass and
the mass of the outer annulus. The residual inner mass has
a uniformly bounded positive moment by the dyadic estimate
of that lemma. The residual outer mass has uniformly bounded
inverse moments since its weight is bounded below on the
rescaled interval $[2\pi,4\pi]$. For residual masses $Z_{\rm in},Z_{\rm out}$, a small $p>0$
and $a>0$,
\[
 \Prob^\circ\{Z_{\rm out}/Z_{\rm in}<a\}
 \le \Prob^\circ\{Z_{\rm out}<\sqrt a\}
     +\Prob^\circ\{Z_{\rm in}>1/\sqrt a\}\le C_p a^{p/2}.
\]
Choose $a$ small, put $d=\log(1+a)$ and use the union bound
for the three conditions in \eqref{denx:rootwindow}.

The event $W(u)\le V\le W(2u)$ gives $u\le Y_r\le2u$.
Use the capacity weight for the lower bound. Under the product
law $\Prob^\circ$ in the proof of Theorem~\ref{denx:sub}, write
$E$ for the event in \eqref{denx:rootwindow}. Since $C(h)\ge0$ and $\beta_b\le0$,
\begin{align*}
 \nu\{u\le Y_r\le2u\}
 &= Z_{\beta_b}\E^\circ\left[\frac{e^{-\beta_b C(h)}}{T_1}
                   {\bf1}_{\{W(u)\le V\le W(2u)\}}\right]\\
 &\ge\frac{Z_{\beta_b}}{M}\E^\circ\left[{\bf1}_E
 \Prob^\circ\{\log W(u)\le\log V\le\log W(u)+d\mid x,X_1\}\right]\\
 &\ge c_b e^{-C_b R^2}/\sqrt n .
\end{align*}
Here the last step uses independence under $\Prob^\circ$ and
Lemma~\ref{denx:target} with window parameter $LR$. With $L,M,d$
now fixed we may increase $C_1(b)$ to at least $C_{b,d}L^2$.
By \eqref{an:log} on $[u,2u]$ and
$\sqrt{a(2\pi u)}\asymp u\sqrt N$,
\[
 w_r^*(s_0)
 = p_{z(r)}(0,2\pi u)\frac{\sqrt{a(2\pi u)}}{2\pi}
 \asymp \sqrt N\,\nu\{u\le Y_r\le2u\}\ge c_b e^{-C_bR^2},
\]
since $N\asymp_b n$.

\emph{Comparison with separated labels.}
For $n<C_b R^2$ compare with the fixed pair $z(1/2)$.
Integrating the label derivative in \eqref{an:log} gives
\[
 e^{-C(1+n)}w_{z(1/2)}(s)\le w_{z(r)}(s)
       \le e^{C(1+n)}w_{z(1/2)}(s).
\]
Since $h_r\le C'_b R$, \eqref{pa:weight} gives the claimed
lower bound on $|s+h_r|\le R$. When $R\ge K_b\sqrt n$ with
$K_b$ sufficiently large, $h_r\le R/2$ and the fixed Gaussian
tail in \eqref{pa:weight} absorbs the factor $e^{C(1+n)}$.
In the intermediate range $\sqrt{n/C_b}< R<K_b\sqrt n$,
use the upper tail estimate already proved at $\sqrt{n/C_b}$
and monotonicity, enlarging the constant for bounded $n$.
This proves \eqref{denx:local}.

\emph{The uniform weak inequality.}
Rotate and if necessary interchange the labels so that their
normalized separation is $r\le1/2$. Given $0<v\le1/4$, take
$R^2=C'_b\log(e/v)$ with $C'_b$ large enough that the tail in
\eqref{denx:local} is at most $v$. Put $w=w_r^*$ and
$c=c_b e^{-C_bR^2}$.
For a bounded form function in the coordinates of \eqref{pa:form}
take the locally absolutely continuous representative of
\[
 g(x)=\int_\T f(y,x-h_r)\,\lambda(\dd y),\qquad
 \int_\R |g'(x)|^2w(x)\,\dd x\le\mathcal E_z(f).
\]
Bound $\operatorname{Var}_w g$ by $\int |g-g(0)|^2 w\,\dd x$.
The angular variance costs at most
$c_*^{-1}\mathcal E_z(f)$ by \eqref{pa:form}. On the interval,
\[
 |g(s)-g(0)|^2\le (R/c)\int|g'|^2 w\,\dd s ,
\]
and outside it use $\operatorname{osc}f$. Thus
$\beta_z(v)\le c_*^{-1}+R/c\le C_b v^{-p_b}$ for some
$p_b>0$. For a datum of oscillation at most one write $q(t)$
for the variance under the restricted heat flow. Use $v=q(t)/2$
when $q(t)>0$. Then $q'(t)\le-c_b q(t)^{1+p_b}$ by energy
dissipation and contraction of oscillation. Hence, while
$q(t)>0$,
\[
 q(t)\le(q(0)^{-p_b}+c_b p_b t)^{-1/p_b}
      \le C_b(1+t)^{-1/p_b},
\]
as $q(0)\le 1/4$.
\end{proof}

The estimate on $\beta_z(v)$ allows growth as $v\downarrow0$.
A uniform spectral gap would require a bound independent of $v$.

We return now to a finite time interval. For stochastic integration
the essential estimate is available even at criticality. With
$\E$ denoting expectation under the stationary path law, for
$F\in L^2(\nu)$ we have
\[
 2\E\int_0^T |DP_{T-s}F(X_s)|_H^2\,\dd s
       =\|F\|_2^2-\|P_TF\|_2^2
       =\E|F(X_T)-P_TF(X_0)|^2 .
\]
The first equality follows from \eqref{fd:diss} and the second
from conditional expectation. The next section identifies the
Brownian motion for which the two sides are related by the
It\^o isometry.\par
\section{Stochastic integration and the It\^o formula}\label{ch:12}

Let $q_z$ denote the inverse mark at $z$ and put
$k_x=K(\cdot-x)$. For a smooth periodic function $a$,
\[
 D(a(q_z))=-a'(q_z)k_{q_z},\qquad 2\|k_x\|_H^2=1 .
\]
Thus each lifted angle has quadratic variation $t$ on $[0,t]$,
although its drift depends on the welding. We shall first compute
its occupation density. The joint brackets of a countable family
of angles will then determine a cylindrical Brownian motion in the
filtration of $X$. With this integrator the martingale part of
$f(X)$ has integrand $\sqrt2\,Df(X)$ for every $f\in\Dom D$.
We shall see how the regularity of $f$ determines the variation
of the remaining term.

\subsection{Occupation measures of the inverse marks}\label{sec:12-1}
Let $X$ be the stationary reversible response diffusion of
\cite[Theorems 1.1--1.2]{D}, with law $\Prob$ on path space and
one-time law $\nu$. We write $\E$ for expectation on path space
and $\E_\nu$ for integration on the state space. As in
Lemma~\ref{mr:raw}, the usual augmentation $(\mathcal F_t)$ of
the natural filtration satisfies
\[
 \mathcal F_t=\mathcal R_t
   =\sigma(X_s:0\le s\le t)\vee\mathcal N_{\Prob},
\]
where $\mathcal N_{\Prob}$ consists of all subsets of null sets
in the ambient path $\sigma$-field. We use continuous versions of
the processes below and identify indistinguishable versions.

\passage{sub:12-1-1}
\label{time:sec}

Fix $z\in\T$. Let $Y_t=q_z(X_t)$ and let $\theta_t$ be its
continuous lift with $\theta_0\in[0,2\pi)$. For the angular drift
$B(h,x)$ we use the bounded version, continuous in $x$, with
Fourier series $\sum_j\rho_{e_j}(h)e_j(x)$. Put
\[
      b_t=B(X_t,Y_t),\qquad
      M_t=\theta_t-\theta_0-\int_0^t b_s\,\dd s .
\]
When several labels occur, we write $N^z,Y^z$ for $M,Y$
and $\Theta^z$ for the lift $\theta$.
For any fixed finite set the $N^z$ are continuous martingales in
the state filtration with
\begin{equation}\label{time:sde}
 \begin{aligned}
 \dd\theta_t&=\dd M_t+b_t\,\dd t,\qquad |b_t|\le C_\kappa ,\\
 \dd\langle N^z,N^w\rangle_t&=2K(Y_t^z-Y_t^w)\,\dd t .
 \end{aligned}
\end{equation}
For a smooth real periodic function of finitely many angles,
\eqref{fi:generator} holds on the whole torus by trigonometric
approximation and \cite[Propositions 3.5 and 4.2]{D}.
For two such observables $F,G$, the martingale assertion of
Proposition~\ref{new:mbr} applies to $F,G,FG$. The three
martingales are continuous by their defining formulas.
Comparing the finite variation terms in the product rule gives
\[
 \dd\langle M^F,M^G\rangle_t
   =(L(FG)-F LG-G LF)(X_t)\,\dd t
   =2\langle DF,DG\rangle_H(X_t)\,\dd t .
\]
In particular, if $c=\cos q_z$ and $s=\sin q_z$,
then
\[
 Lc=-c/2-B(\cdot,q_z)s,\quad Ls=-s/2+B(\cdot,q_z)c,\quad
 cDs-sDc=-k_{q_z}.
\]
In a local chart the gradient of the argument at $(c,s)$ is
$(-s,c)$. Its Hessian on this tangent pair vanishes since
$\arg(1+\ii r)=\arctan r$ near zero. Thus the radial drift
drops out, and patching charts gives
\[
 \dd N^z=c(X)\,\dd M^s-s(X)\,\dd M^c .
\]
The bracket identity just proved gives
the mixed bracket $2\langle k_{Y_t^z},k_{Y_t^w}\rangle_H\,\dd t$
in \eqref{time:sde}.
Since $2K(0)=1$, each $N^z$ is standard Brownian by
L\'evy's characterization. We shall construct the common noise
in Section~\ref{sec:12-2}.

Return to one label. Its occupation measure and Fourier
coefficients are
\[
 \mu_t=\int_0^t\delta_{Y_s}\,\dd s,\qquad
 \widehat\mu_t(n)=\int_\T e^{-\ii na}\,\mu_t(\dd a).
\]
For level sets we use the state sigma-field generated by evaluations
before completion, so that tests are specified on every fibre.
For $a\in\T$ let $R_a$ denote rotation by $a$ and let $\nu_{z,a}$
be the law under $\nu$ of $h\circ R_{q_z(h)-a}$. We use normalized
angular measure $\lambda(\dd a)=\dd a/(2\pi)$. For a tuple
$z=(z_1,\ldots,z_m)$ of distinct labels let
$Q_z=(q_{z_1},\ldots,q_{z_m})$.

We construct the density of $\mu_t$ relative to $\lambda$,
first for one mark. The change in dimension two will follow
from an estimate of the capacity of a point.

Fix $T>0$. Take the local time $\ell_t^u$ of $\theta$ relative
to quadratic variation, with the occupation formula of \cite[Chapter VI]{RY}.
By \eqref{time:sde}, $\dd\langle\theta\rangle_t=\dd t$.
On $[0,T]$ Girsanov's theorem applies to the bounded integrand $b$
with density
$\exp(-\int_0^T b_s\,\dd M_s-\tfrac12\int_0^T b_s^2\,\dd s)$.
Under the equivalent probability $\theta-\theta_0$ is Brownian.
Joint continuity of Brownian local time therefore gives a continuous
occupation density in the original probability as well. Continuity
makes the versions on integer horizons consistent. Periodization gives
\[
 \Lambda_t(a)=2\pi\sum_{k\in\Z}\ell_t^{a+2\pi k}.
\]
Only finitely many terms are needed on a compact time interval for
$a$ in a fixed period.

Write $d(a,b)$ for angular distance. Let $\eta_\varepsilon$ be a
nonnegative smooth approximate identity of mass one relative to
$\lambda$, supported at distance at most $\varepsilon$ from zero.
Put
\[
 \Lambda_t^\varepsilon(a)
     =\int_0^t \eta_\varepsilon(Y_s-a)\,\dd s,\qquad 0\le t\le T .
\]

\begin{lemma}\label{time:holder}
For $p\ge2$ and $0\le s\le t\le T$,
\begin{align}
 \sup_a\|\Lambda_t(a)-\Lambda_s(a)\|_p
   &\le C_{p,T,\kappa}|t-s|^{1/2},\label{time:h1}\\
 \left\|\sup_{t\le T}|\Lambda_t(a)-\Lambda_t(b)|\right\|_p
   &\le C_{p,T,\kappa}d(a,b)^{1/2}.\label{time:h2}
\end{align}
For $0<\alpha<1/2$,
\begin{equation}\label{time:approx}
 \left\|\sup_{a\in\T,\ t\le T}
    |\Lambda_t^\varepsilon(a)-\Lambda_t(a)|\right\|_p
 \le C_{\alpha,p,T,\kappa}\varepsilon^\alpha .
\end{equation}
The convergence also holds uniformly almost surely.
\end{lemma}
\begin{proof}
Take the periodic function $g(x)=\pi x-x^2/2$ on $0\le x\le2\pi$.
Its distributional second derivative is $2\pi\delta_0-1$ with
respect to $\dd x$. The It\^o--Tanaka formula gives
\begin{equation}\label{time:green}
 \Lambda_t(a)=t+2\big(g(Y_t-a)-g(Y_0-a)\big)
 -2\int_0^t g'(Y_s-a)\,\dd M_s
 -2\int_0^t g'(Y_s-a)b_s\,\dd s .
\end{equation}
Set $g'(0)=0$, which does not affect the integrals by the
occupation formula. Since $g$ is Lipschitz with $|g'|\le\pi$, the three increments
on the right involving $g$ are bounded in $L^p$ by
\[
 2\pi\|\theta_t-\theta_s\|_p+
 C_p(t-s)^{1/2}+2\pi C_\kappa(t-s)
 \le C_{p,T,\kappa}(t-s)^{1/2}.
\]
Here we used \eqref{time:sde} and the martingale moment
inequality. This gives \eqref{time:h1}.

For $r=d(a,b)$ and a shorter arc $J$ joining $a,b$,
\[
 |g'(y-a)-g'(y-b)|\le r+2\pi{\bf1}_J(y),\qquad
 \left\|\int_0^T{\bf1}_J(Y_s)\,\dd s\right\|_p
 \le\int_J\|\Lambda_T(y)\|_p\lambda(\dd y)\le C r .
\]
Here we used \eqref{time:h1} at exponent $p$.
Put $H_s=g'(Y_s-a)-g'(Y_s-b)$. The martingale maximal
inequality gives
\[
 \left\|\sup_{t\le T}\left|\int_0^t H_s\,\dd M_s\right|\right\|_p
 \le C_p\left\|\int_0^T |H_s|^2\,\dd s\right\|_{p/2}^{1/2}
 \le C_{p,T,\kappa}(Tr^2+r)^{1/2}.
\]
For each remaining difference in \eqref{time:green}, the same
occupation bound and the Lipschitz property of $g$ bound the
$L^p$ norm of its time supremum in absolute value by $Cr$. This proves \eqref{time:h2}.

At dyadic level $j$ in space, the $L^q$ norm of the largest
adjacent increment in $C([0,T])$ is at most
$C_q 2^{-j(1/2-1/q)}$ by \eqref{time:h2}. Choose $q\ge p$
with $1/2-1/q>\alpha$. Summing these bounds with weights $2^{j\alpha}$
controls the spatial $\alpha$-H\"older seminorm by dyadic chaining.
Since
$\Lambda_t^\varepsilon(a)=\int\eta_\varepsilon(y-a)\Lambda_t(y)
\lambda(\dd y)$, this gives \eqref{time:approx}. The same argument
and \eqref{time:h1} give
$\E\sup_{a\in\T,\,0\le t\le T}|\Lambda_t(a)|^p<\infty$.
\end{proof}

\passage{sub:12-1-2}

The measure $\nu_{z,a}$ is supported on $q_z=a$. For bounded
measurable $F$ and $\phi$ on the state space and circle, respectively,
right rotation invariance and $q_z(h\circ R_u)=q_z(h)-u$ give
\begin{equation}\label{time:dis}
 \E_\nu[F(h)\phi(q_z(h))]
 =\int_\T\phi(a)\left(\int F\,\dd\nu_{z,a}\right)\lambda(\dd a).
\end{equation}
Indeed average over $u$ and change variables to $a=q_z(h)-u$.
The map $a\mapsto\nu_{z,a}$ is weakly continuous by the
continuity of rotations and dominated convergence. It therefore
agrees at every level with the scalar disintegration $\nu_a$
of Section~\ref{sub:9-4-4}. The two versions agree almost
everywhere by \eqref{time:dis}, and $\lambda$ has full support.

In particular the static delta functional with reference measure
$\lambda$ is $F\mapsto\int F\,\dd\nu_{z,a}$ on continuous bounded
tests. For each such test $F$, stationarity gives
\[
 \E\int_0^t F(X_s)\,\dd_s\Lambda_s^\varepsilon(a)
   =t\int_\T\eta_\varepsilon(y-a)
       \left(\int F\,\dd\nu_{z,y}\right)\lambda(\dd y).
\]
The right side tends to $t\int F\,\dd\nu_{z,a}$ by continuity in
$y$. On the left, uniform convergence of increasing functions gives
weak convergence of their Stieltjes measures. Continuity of
$s\mapsto F(X_s)$ and the moment bounds of Lemma~\ref{time:holder}
give convergence in $L^1$. Equality of the resulting finite
measures on the state space yields, for every bounded measurable
test and every $a$,
\[
 \E\int_0^t F(X_s)\,\dd_s\Lambda_s(a)=t\int F\,\dd\nu_{z,a}.
\]
In particular $\E\Lambda_t(a)=t$.

A direct bound connects this identity with the dual of the horizontal
form domain. For a smooth bounded cylinder $F$ set
$u_F(a)=\int F\,\dd\nu_{z,a}$ and
$\|F\|_D^2=\|F\|_2^2+\|DF\|_{L^2(\nu;H)}^2$.

\begin{proposition}\label{time:scalar-trace}
For all $a\ne b$, uniformly in $z$,
\[
 |u_F(a)|+\frac{|u_F(a)-u_F(b)|}{d(a,b)^{1/2}}
 \le C_\kappa\|F\|_D .
\]
Consequently $\eta_\varepsilon(q_z-a)$ converges to $\nu_{z,a}$
in the dual form norm with error $O_\kappa(\varepsilon^{1/2})$.
\end{proposition}
\begin{proof}
Let $v_1(x)=\cos(2x)$ and $v_2(x)=\sin(2x)$. For smooth periodic
$\phi$,
\[
 \phi'(q_z)=-\sum_{j=1}^2 v_j(q_z)D_{v_j}\phi(q_z).
\]
By \cite[Lemma 4.1]{D} and the product rule, integration by parts
is valid on these bounded form functions. Apply \eqref{time:dis}
to obtain the distributional derivative
\[
 u_F'(q_z)=\E_\nu\!\left[
   \sum_{j=1}^2 v_j(q_z)(\rho_{v_j}F-D_{v_j}F)
          \,\middle|\,q_z\right].
\]
Indeed
$D_{v_j}(v_j(q_z))=-v_j'(q_z)v_j(q_z)$, so the extra term
vanishes since $\sum_j v_jv_j'=0$.
Conditional Jensen and boundedness of the two scores give
\[
 \|u_F\|_{L^2(\lambda)}\le\|F\|_2,\qquad
 \|u_F'\|_{L^2(\lambda)}
 \le\sum_{j=1}^2\big(\|\rho_{v_j}\|_\infty\|F\|_2+
                 |v_j|_H\|DF\|_2\big)\le C_\kappa\|F\|_D .
\] The continuous representative
agrees everywhere with the rotation average by continuity of $F$.
Cauchy--Schwarz along a shorter arc gives
\[
 |u_F(a)-u_F(b)|\le (2\pi d(a,b))^{1/2}\|u_F'\|_{L^2(\lambda)}.
\]
Averaging in $b$ first against $\lambda$ and then against
$\eta_\varepsilon(b-a)\lambda(\dd b)$ controls the point evaluation
and the approximation error. Use density in the form norm. For a general form-domain element the trace means
this continuous extension.
\end{proof}

\begin{example}\label{time:gap}

A second scalar example is the oriented inverse gap
$r_t\in(0,2\pi)$ from $q_z(X_t)$ to $q_w(X_t)$ for $z\ne w$.
The bracket in \eqref{time:sde} gives
\[
 \dd\langle r_\cdot\rangle_t=c_{\rm gap}(r_t)\,\dd t,\qquad
 c_{\rm gap}(r)=4(K(0)-K(r))>0,\quad 0<r<2\pi.
\]
The strict inequality follows already from frequencies two and
three. On each compact time interval the path stays in a random
compact subinterval of $(0,2\pi)$ by continuity of the homeomorphisms.
Stopping on increasing deterministic compact subintervals, the drift
can be removed by Girsanov since the variance is bounded away from
zero there. The Brownian time change gives a continuous local time
$\ell_t^r(r_\cdot)$ relative to quadratic variation. Hence for every
bounded measurable $\phi$,
\[
 \int_0^t\phi(r_s)\,\dd s
   =\int_0^{2\pi}\phi(r)\frac{\ell_t^r(r_\cdot)}{c_{\rm gap}(r)}\,\dd r .
\]
This conversion from quadratic variation to time uses precisely the
variance in the direction of the gap.

\end{example}

\passage{sub:12-1-3}

Take $m\ge2$ and write $V_t=Q_z(X_t)$ for the vector of inverse
images of a fixed tuple $z$ of distinct labels. Recall that
$\Omega_z$ is the chamber of configurations with the prescribed
cyclic order, $p_z$ is the density of $Q_z$ relative to
$\lambda^{\otimes m}$ and $G_{ij}(x)=K(x_i-x_j)$. For
$f\in C^\infty(\T^m;\R)$ put
\[
 \mathcal E_z(f)=
 \int_{\Omega_z}\nabla f(x)^\top G(x)\nabla f(x)
                   p_z(x)\lambda^{\otimes m}(\dd x).
\]
We use reversibility of $X$ throughout. By \eqref{time:sde}
the drift of $f(V_t)$ is $A_f(X_t)$, where
\[
 A_f(h)=\sum_i B(h,x_i)\partial_i f(x)+
         \sum_{i,j}G_{ij}(x)\partial_i\partial_j f(x),
 \qquad x=Q_z(h).
\]

\begin{lemma}\label{time:pol}
For every fixed $x\in\Omega_z$,
$\Prob\{V_t=x\text{ for some }t\ge0\}=0$.
\end{lemma}
\begin{proof}
On $[0,T]$ put
\[
 M_t^+=f(V_t)-f(V_0)-\int_0^t A_f(X_s)\,\dd s .
\]
Define $M^-_t$ by the same expression for the reversed state
$(X_{T-s})_{s\le T}$. By reversibility they are martingales in the
respective natural filtrations, both with terminal second moment
$2T\mathcal E_z(f)$. Indeed the forward process is a martingale by
It\^o's formula in \eqref{time:sde}, and is adapted to the state
filtration by its displayed expression. Hence
\[
 2(f(V_t)-f(V_0))=M_t^+-(M_T^--M^-_{T-t}),
\]
so that
\begin{equation}\label{time:max}
 \E\sup_{t\le T}|f(V_t)|^2
 \le C\big(\E|f(V_0)|^2+T\mathcal E_z(f)\big).
\end{equation}

Use a coordinate ball about $x$ compactly contained in the chamber.
Both $p_z$ and $G$ are bounded there. For $m>2$ take a smooth
cutoff identically one on the ball of radius $\varepsilon$,
supported in the ball of radius $2\varepsilon$, with gradient
bounded by $C/\varepsilon$. The right side of \eqref{time:max}
is $O_T(\varepsilon^m+\varepsilon^{m-2})$.
For $m=2$ take a smooth radial cutoff identically one up to
$\varepsilon^2$ and zero beyond $\varepsilon$, with gradient
bounded by $C/(r|\log\varepsilon|)$ at radius $r$.
The corresponding bound is
\[
 C_T\left(\varepsilon^2+\frac{1}{|\log\varepsilon|^2}
                  \int_{\varepsilon^2}^\varepsilon\frac{\dd r}r\right)
 \longrightarrow0 .
\]
Hitting $x$ forces the supremum to be at least one. Let $T$
range over the positive integers.
\end{proof}

For example let $\eta_{\varepsilon,x}$ be a nonnegative smooth
approximate identity at $x$ relative to $\lambda^{\otimes m}$,
supported in the ball of radius $\varepsilon$. For a fixed interior
point $x$ and $T>0$,
\[
 \int_0^T\eta_{\varepsilon,x}(V_s)\,\dd s\longrightarrow0
          \quad\text{almost surely},\qquad
 \E\int_0^T\eta_{\varepsilon,x}(V_s)\,\dd s
           \longrightarrow T p_z(x)>0 .
\]
The first convergence follows from the positive distance of a compact
path avoiding $x$, the second from stationarity. In particular these
approximations are not uniformly integrable. The same cutoffs as in
Lemma~\ref{time:pol} have value one at $x$ while their pullbacks
$f(Q_z)$ tend to zero in the horizontal form norm, by the chain
rule and \cite[Lemma 4.1]{D}. Thus the point functional
$f(Q_z)\mapsto f(x)$ on smooth configuration tests is unbounded
in this norm.

Write $C_T=V([0,T])$ and let $D_T$ be a countable dense subset
of $[0,T]$. Continuity gives
\[
 \{x\in C_T\}=\left\{\inf_{s\in D_T}d_{\T^m}(x,V_s)=0\right\},
\]
with $d_{\T^m}$ the product distance. By Lemma~\ref{time:pol}
and Fubini's theorem,
\[
 \E\lambda^{\otimes m}(C_T)
   =\int_{\Omega_z}\Prob\{x\in C_T\}\,\lambda^{\otimes m}(\dd x)=0 .
\]
Taking integer $T$ gives a single null set of paths outside which
each occupation measure is carried by a compact set of zero volume.

\passage{sub:12-1-4}

In one dimension the remaining question is the decay of the
Fourier coefficients of $\Lambda_t$. The leading term in
$n\widehat\mu_t(n)$ is a stochastic integral. To average its
square we must control pairs of nearby frequencies.

For nonzero $n\in\Z$ define the complex martingale
$J_t(n)=\int_0^t e^{-\ii nY_s}\,\dd M_s$. In particular
$J_t(-n)=\overline{J_t(n)}$.

\begin{lemma}\label{time:br}
For $T<\infty$ and $N\ge2$,
\begin{equation}\label{time:bd}
 \E\sup_{0\le t\le T}
 \left|\frac1N\sum_{n=1}^N |J_t(n)|^2-t\right|^2
 \le C_{T,\kappa}\frac{\log(2N)}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Put $U_t(n)=|J_t(n)|^2-t$. These are square-integrable real
martingales with
\[
 \dd U_t(n)=
 \big[J_t(n)e^{\ii nY_t}+J_t(-n)e^{-\ii nY_t}\big]\dd M_t .
\]
For signed nonzero integers $j,l$ put $k=j+l$ and
\[
 A_{j,l}(t)=\E[J_t(j)J_t(l)e^{\ii kY_t}].
\]
The product rule gives $A_{j,l}(0)=0$ and, almost everywhere,
\begin{align*}
 A_{j,l}'(t)+\tfrac12 k^2 A_{j,l}(t)
 &= 1+\ii k\,\E\big[
 b_tJ_t(j)J_t(l)e^{\ii kY_t}\\
 &\hspace{39mm}+ J_t(j)e^{\ii jY_t}+J_t(l)e^{\ii lY_t}\big].
\end{align*}
The constant $1$ comes from
$\dd\langle J(j),J(l)\rangle_t=e^{-\ii kY_t}\,\dd t$
in the bilinear bracket. The two linear terms come from
$\dd\langle J(j),e^{\ii kY}\rangle_t=\ii k e^{\ii lY_t}\,\dd t$
and its counterpart with $j,l$ interchanged.
The martingale terms have zero expectation by the fourth moment
inequality and the bound $\langle\Re J(n)\rangle_t+\langle\Im J(n)\rangle_t=t$. Since $\E|J_t(j)|^2=t$, the right side has
modulus at most $1+C_{T,\kappa}|k|$ for $t\le T$. Integration gives
\[
 \sup_{t\le T}|A_{j,l}(t)|\le C_{T,\kappa}(1+|j+l|)^{-1},
\]
including $k=0$ by Cauchy--Schwarz. Thus for $n,m>0$,
\begin{align*}
 |\E[U_T(n)U_T(m)]|
 &\le\sum_{j=\pm n,\,l=\pm m}\int_0^T |A_{j,l}(t)|\,\dd t\\
 &\le C_{T,\kappa}\left(\frac1{1+|n-m|}+\frac1{1+n+m}\right).
\end{align*}
Doob's inequality and summation along diagonals now give
\[
 \E\sup_{t\le T}\left|\frac1N\sum_{n=1}^N U_t(n)\right|^2
 \le \frac4{N^2}\sum_{n,m\le N}|\E[U_T(n)U_T(m)]|
 \le \frac{C_{T,\kappa}}{N}\sum_{r=0}^N\frac1{1+r}.
\]
\end{proof}

We can now compare the occupation measures of one mark and of
several marks. For one mark the high frequencies give a sharp
Sobolev threshold.

\begin{theorem}\label{time:main}
The measure $\mu_t$ has a density $\Lambda_t$ relative to $\lambda$.
Almost surely $(t,a)\mapsto\Lambda_t(a)$ is continuous and
$t\mapsto\Lambda_t(a)$ is nondecreasing with $\Lambda_0(a)=0$.
For every bounded measurable state function $F$ and $a\in\T$,
\begin{equation}\label{time:trace}
 \E\int_0^t F(X_s)\,\dd_s\Lambda_s(a)=t\int F\,\dd\nu_{z,a}.
\end{equation}
For $T<\infty$, almost surely in $C[0,T]$ and in $L^2(\Prob;C[0,T])$,
\begin{equation}\label{time:spec}
 \frac{1}{N}\sum_{n=1}^N n^2|\widehat\mu_t(n)|^2
               \longrightarrow 4t.
\end{equation}
On a single event of probability one,
\[
 \Lambda_t\in H^s(\T)\quad\Longleftrightarrow\quad s<1/2
 \qquad(t>0,\ s\in\R).
\]
For each fixed tuple $z$ of length $m\ge2$, almost surely
\[
 \int_0^T\delta_{Q_z(X_s)}\,\dd s\ \perp\ \lambda^{\otimes m}
                  \qquad(0<T<\infty).
\]
\end{theorem}
\begin{proof}
The periodized local time constructed before Lemma~\ref{time:holder}
is a continuous scalar density by the occupation formula.
Disintegration in \eqref{time:dis} and approximation by
$\Lambda^\varepsilon$ give \eqref{time:trace}. For the vector
of marks, singularity follows from Lemma~\ref{time:pol} by
the preceding argument. We prove \eqref{time:spec} and deduce the
Sobolev threshold.

It\^o's formula
gives for $n\ge1$
\begin{equation}\label{time:remainder}
 n\widehat\mu_t(n)=-2\ii J_t(n)
  -2\ii\int_0^t b_s e^{-\ii nY_s}\,\dd s
  -\frac{2}{n}\big(e^{-\ii nY_t}-e^{-\ii nY_0}\big).
\end{equation}
For almost every path and each $t$, the signed measure
$\int_0^t b_s\delta_{Y_s}\,\dd s$ is dominated in total variation by
$C_\kappa\mu_t$. Its density belongs to $L^1(\lambda)$, so its Fourier
coefficients tend to zero by the Riemann--Lebesgue lemma. The convergence is uniform on $[0,T]$ by the common
Lipschitz constant $C_\kappa$ in time. Thus the last two terms of
\eqref{time:remainder} tend uniformly to zero almost surely and are
bounded by a deterministic constant depending on $\kappa,T$.

Lemma~\ref{time:br} gives uniform almost sure convergence of
$N^{-1}\sum_{n\le N}|J_t(n)|^2$ to $t$ along $N=j^2$ by
Borel--Cantelli. Write $A_N(t)=N^{-1}\sum_{n\le N}|J_t(n)|^2$.
For $j^2\le N\le(j+1)^2$,
\[
 \frac{j^2}{(j+1)^2}A_{j^2}(t)
 \le A_N(t)\le\frac{(j+1)^2}{j^2}A_{(j+1)^2}(t).
\]
This extends the uniform convergence to every $N$. Let $B_N(t)$
be the average of the squared moduli of the remainders in
\eqref{time:remainder}. By Cauchy--Schwarz,
\[
 \left|\frac1N\sum_{n=1}^N n^2|\widehat\mu_t(n)|^2-4A_N(t)\right|
       \le B_N(t)+4\sqrt{A_N(t)B_N(t)} .
\]
Now $\sup_{t\le T}B_N(t)\to0$ almost surely and in $L^2$ by
dominated convergence, while $\sup_{t\le T}A_N(t)$ is bounded in
$L^2$ by \eqref{time:bd}. This proves both limits in
\eqref{time:spec}.

Subtract \eqref{time:spec} at $N$ and $2N$ to obtain
\[
 \sum_{N<n\le2N} n^2|\widehat\mu_t(n)|^2=4tN+o(N)
\]
on one event for all $t>0$. For each such $t$ the contribution
of this block to the squared $H^s$ norm is comparable to
$t N^{2s-1}$ for all sufficiently large dyadic $N$. Summing over
the blocks and using reality of $\Lambda_t$ gives the claimed
threshold.
\end{proof}

\subsection{Brownian coordinates of the diffusion}\label{sec:12-2}
For finitely many labels the angular martingales determine the
noise in the span of their evaluation vectors. As the labels
become dense these spans exhaust $H$. The orthogonalization
must be performed at each time since the evaluation vectors
move with the inverse points.

\passage{sub:12-2-1}

\label{ch:ito}\label{bk:22}

We keep the normalization
\[
 L=-A=-\delta D,\qquad \Gamma(f,g)=\langle Df,Dg\rangle_H,
 \qquad \mathcal E(f,g)=\E_\nu\Gamma(f,g).
\]
Write $\Gamma(f)=\Gamma(f,f)$. To display the dependence on the
label we write $\Theta^z$ for the lift $\theta$ of $q_z(X)$ in
\eqref{time:sde}. The evaluation vector $k_x$ depends continuously
on $x$ in $H$, since
\[
 \langle k_x,k_y\rangle_H=K(x-y),\qquad
 \|k_x-k_y\|_H^2=2\{K(0)-K(x-y)\}.
\]

A cylindrical Brownian motion $W$ on $H$ means a linear
family $W_t(v)$ in $L^2(\Prob)$ whose coordinates on any finite
orthonormal system form a standard Brownian motion in
$(\mathcal F_t)$. We abbreviate $W^j=W(e_j)$.

For $f\in\Dom A$ and each label $z$, let
\begin{align*}
 M_t^f&=f(X_t)-f(X_0)-\int_0^t Lf(X_s)\,\dd s,\\
 N_t^z&=\Theta_t^z-\Theta_0^z-\int_0^t B(X_s,q_z(X_s))\,\dd s,
 \qquad u_t^z=-\sqrt2\,k_{q_z(X_t)} .
\end{align*}
In particular, $N^z$ is the angular martingale of \eqref{time:sde}.

Take the continuous version of the first expression from
\cite[Corollary 1.3]{D}. The processes are continuous square
integrable martingales on finite intervals. Indeed the bracket
identities of \cite[(3.45), Corollary 4.3]{D} give
\begin{align}
 \dd\langle M^f,M^g\rangle_t&=2\Gamma(f,g)(X_t)\,\dd t,
 &\dd\langle N^z,N^w\rangle_t
 &=\langle u_t^z,u_t^w\rangle_H\,\dd t,\label{ito:br}
\end{align}
with expected diagonal brackets $2t\mathcal E(f)$ and $t$.
The local martingales are adapted to the natural filtration by the
displayed expressions, so the square integrable versions are
martingales there. By \cite[Lemma 4.1 and Proposition 4.2]{D},
$a(q_z)\in\Dom A$ for a smooth periodic $a$, with
$D(a(q_z))=-a'(q_z)k_{q_z}$. Apply the first bracket identity
to $g=a(q_z)$ and compare with scalar It\^o calculus for
$a(\Theta^z)$. Taking $a=\sin,\cos$ and using the sum of the
squared derivatives gives
\begin{equation}\label{ito:mixed}
 \dd\langle M^f,N^z\rangle_t
       =\sqrt2\,\langle Df(X_t),u_t^z\rangle_H\,\dd t .
\end{equation}

\passage{sub:12-2-2}

Fix distinct dense labels $(z_i)_{i\ge1}$. At every state the
vectors $(u_t^{z_i})_i$ are total in $H$. Orthogonality means
vanishing at a dense set, since the inverse map is a homeomorphism.
Each finite subset is linearly independent by
Proposition~\ref{fd:kerneldiff}.
Applying Gram--Schmidt in order gives an orthonormal basis
\[
 g_i(t)=\sum_{r\le i} a_{ir}(t)u_t^{z_r}.
\]
The coefficients are continuous adapted functions of these finitely
many marked paths. They are bounded after stopping before the
corresponding Gram determinant approaches zero. Define
\[
 \beta_t^i=\sum_{r\le i}\int_0^t a_{ir}(s)\,\dd N_s^{z_r}.
\]
On each finite interval the determinant for the first $i$
labels has a strictly positive minimum by continuity and
absence of collisions. Thus localization defines $\beta^i$
on the whole interval. By \eqref{ito:br},
$\dd\langle\beta^i,\beta^j\rangle_t=\delta_{ij}\,\dd t$.
L\'evy's characterization for each finite vector gives independent
standard Brownian motions.

\begin{lemma}\label{ito:frame}
For $v\in H$ the series
\begin{equation}\label{ito:series}
 W_t(v)=\sum_{i\ge1}\int_0^t\langle v,g_i(s)\rangle_H\,\dd\beta_s^i
\end{equation}
converges in $L^2(\Prob;C([0,T]))$ for each $T<\infty$ and defines
a cylindrical Brownian motion. For every predictable $H$-valued
$U$ with $\E\int_0^T\|U_s\|_H^2\,\dd s<\infty$,
\begin{equation}\label{ito:rotate}
 \int_0^t\langle U_s,\dd W_s\rangle_H
 =\sum_{i\ge1}\int_0^t\langle U_s,g_i(s)\rangle_H\,\dd\beta_s^i .
\end{equation}
\end{lemma}
\begin{proof}
Doob's inequality bounds the expected squared supremum of the tail
after $n$ by $4\E\int_0^T\sum_{i>n}|\langle v,g_i(s)\rangle_H|^2\dd s$,
which tends to zero by Parseval and dominated convergence. For the first $n$ terms $W^{(n)}$ of the series,
\[
 \langle W^{(n)}(v),W^{(n)}(w)\rangle_t
 =\int_0^t\sum_{i\le n}\langle v,g_i(s)\rangle_H
                   \langle w,g_i(s)\rangle_H\,\dd s
 \longrightarrow t\langle v,w\rangle_H
\]
in $L^1(\Prob;C[0,T])$ by Parseval. Products of the martingales
converge in the same space by Cauchy--Schwarz. Thus the limits
have the stated brackets. Apply L\'evy's characterization to each
finite orthonormal system. Define the left side of
\eqref{ito:rotate} by summing the scalar integrals of
$\langle U,e_j\rangle_H$ against $W^j$. Both sides satisfy the same
isometry and the maximal bound just used, with $U_s$ in place of
$v$. For predictable steps times deterministic vectors they agree
by \eqref{ito:series}. Density proves the formula.
\end{proof}

The countable marked paths generate the completed natural
filtration of $X$. Indeed the evaluations on a dense set
generate the state $\sigma$-field for $X_s^{-1}$, and inversion
is continuous by Section~\ref{sub:1-1-1}. In particular the
drifts defining $N^z$ and the integrals in \eqref{ito:series}
are measurable in this filtration.

The frame just constructed gives a common integrator for all the marks.

\begin{theorem}\label{ito:noise}
There is a unique cylindrical Brownian motion $W$ in
$(\mathcal F_t)$ such that, for every deterministic label $z$,
\begin{equation}\label{ito:mark}
 \dd\Theta_t^z
 =B(X_t,q_z(X_t))\,\dd t-\sqrt2\langle k_{q_z(X_t)},\dd W_t\rangle_H .
\end{equation}
Any prescribed countable dense family of labels determines $W$.
For every $f\in\Dom A$ the process $f(X)$ has a continuous version with
\begin{equation}\label{ito:state}
 \dd f(X_t)=Lf(X_t)\,\dd t+\sqrt2\langle Df(X_t),\dd W_t\rangle_H .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{ito:br} and \eqref{ito:mixed},
\[
 \dd\langle N^z,\beta^i\rangle_t=\langle u_t^z,g_i(t)\rangle_H\,\dd t,
 \qquad
 \dd\langle M^f,\beta^i\rangle_t
  =\sqrt2\,\langle Df(X_t),g_i(t)\rangle_H\,\dd t.
\]
For any further fixed deterministic label $z$ we adjoin its
brackets with the countable family. The exceptional null set may
depend on $z$. The process
$Df(X_t)$ has a predictable representative in $\dd t\,\dd\Prob$
measure. Indeed bounded continuous state functions with finitely
many vector coordinates are dense in $L^2(\nu;H)$, and stationarity
transfers this approximation to time and paths. For either
martingale $M=N^z$ or $M=M^f$ write $U=u^z$ or
$U=\sqrt2\,Df(X_\cdot)$, respectively. Then
\[
 \E\left| M_T-\sum_{i\le n}\int_0^T
              \langle U_s,g_i(s)\rangle_H\,\dd\beta_s^i\right|^2
   =\E\int_0^T\sum_{i>n}|\langle U_s,g_i(s)\rangle_H|^2\,\dd s
   \longrightarrow0 .
\]
Doob's inequality and \eqref{ito:rotate} give both stochastic
equations. Conversely any noise satisfying \eqref{ito:mark} must
give $\dd\beta_t^i=\langle g_i(t),\dd W_t\rangle_H$ by the
triangular transformation. If $\widetilde W$ is such a noise,
the isometry for the difference gives
\[
 \E|\widetilde W_T(v)-W_T(v)|^2
 =\E\int_0^T
 \left|v-\sum_{i\le n}\langle v,g_i(s)\rangle_Hg_i(s)\right|_H^2
 \dd s+o(1)\longrightarrow0
\]
by \eqref{ito:series} and Parseval. Doob's inequality gives
indistinguishability for each $v\in H$.
\end{proof}

The sign of the noise follows from $D_vq_z=-v(q_z)$ in an angular
chart. Relative to the positive angular noise convention of
\cite{D,U} all Brownian coordinates have their signs reversed.
Uniqueness here concerns recovery of $W$ from the given process
$X$. The converse problem would ask for recovery of $X$ from
$(X_0,W)$.

\subsection{Stochastic integration along the welding}\label{sec:12-3}
We first record the integral isometry, including its conditional
form at stopping times. We then extend \eqref{ito:state} to
functions depending on time. A solution of the backward heat
equation will give a representation of martingales with
terminal value $g(X_T)$.

\passage{sub:12-3-1}

Let $E$ be a separable real Hilbert space. Denote the
Hilbert--Schmidt operators from $H$ to $E$ by $\mathcal L_2(H,E)$.
For a predictable process $U$ with
$\E\int_0^T\|U_s\|_{\mathcal L_2(H,E)}^2\,\dd s<\infty$, set
\[
 I_t(U)=\sum_j\int_0^t U_s e_j\,\dd W_s^j,\qquad
 \|U\|_{\mathcal L_2(H,E)}^2=\sum_j\|Ue_j\|_E^2.
\]
For $E=\R$ this agrees by Riesz identification with the integral
in \eqref{ito:rotate}.

For the change of variables formula, let $V_0$ be
$\mathcal F_0$-measurable with values in $E$ and $a$ progressively
measurable with $\int_0^T\|a_s\|_E\,\dd s<\infty$ almost surely.
Put
\[
 V_t=V_0+\int_0^t a_s\,\dd s+I_t(U).
\]
For $\Phi\in C^{1,2}([0,T]\times E;\R)$ primes denote
Fr\'echet derivatives with respect to the space variable.

\Needspace{6\baselineskip}
\begin{proposition}\label{ito:hilbert}
The sum defining $I(U)$ converges in $L^2(\Prob;C([0,T];E))$
independently of the basis. For stopping times $\sigma\le\tau\le T$,
\begin{align}
 \E[\|I_\tau(U)-I_\sigma(U)\|_E^2\mid\mathcal F_\sigma]
 &=\E\left[\int_\sigma^\tau\|U_s\|_{\mathcal L_2(H,E)}^2\,\dd s
            \,\middle|\,\mathcal F_\sigma\right],\label{ito:cond}\\
 \E\sup_{t\le T}\|I_t(U)\|_E^2
 &\le4\E\int_0^T\|U_s\|_{\mathcal L_2(H,E)}^2\,\dd s .\label{ito:max}
\end{align}
Moreover,
\begin{align}
 \dd\Phi(t,V_t)
 &=\Big[\partial_t\Phi+\Phi' a_t+
    \tfrac12\sum_j\Phi''[U_te_j,U_te_j]\Big](t,V_t)\,\dd t\notag\\
 &\quad+\Phi'(t,V_t)U_t\,\dd W_t .\label{ito:hilbert-chain}
\end{align}
\end{proposition}
\begin{proof}
For finite sums and finite dimensional range, the componentwise
It\^o isometry gives \eqref{ito:cond} by testing against events in
$\mathcal F_\sigma$ and integrating on $(\sigma,\tau]$.
Doob's inequality for the norm gives \eqref{ito:max}. Apply this
estimate to differences of finite projections in both spaces.
Their integrands converge in squared mean by Parseval and dominated
convergence. Testing the limit against $e\in E$ gives the scalar
integral of $U^*e$, independent of the basis by its definition on
predictable steps. This proves the first assertions. Stopping at
successive levels of the integrated squared norm extends the
integral to processes with almost surely finite integrated squared
norm.

Let $P_n^E$ project onto the first $n$ vectors of an orthonormal
basis of $E$. Apply the finite-dimensional It\^o formula to
$P_n^E V$, whose martingale coordinates have covariations
$\langle U_s^*e,U_s^*e'\rangle_H\,\dd s$ in directions $e,e'$ of
the range. Almost surely $P_n^E V\to V$ uniformly, since $V([0,T])$
is compact. The set of all these projected paths and the limit
path has compact union of its ranges, by uniform convergence.
Thus the derivatives of $\Phi$ converge uniformly along the paths
and are bounded there by a finite random constant. At each
$(t,\omega)$,
$\|(I-P_n^E)U_t\|_{\mathcal L_2(H,E)}\to0$ wherever $U_t$ is
Hilbert--Schmidt. For a bounded bilinear form $B_0$ and
Hilbert--Schmidt operators $R,S$,
\[
 \left|\sum_j\{B_0[Re_j,Re_j]-B_0[Se_j,Se_j]\}\right|
 \le\|B_0\|\,\|R-S\|_{\mathcal L_2}
                   (\|R\|_{\mathcal L_2}+\|S\|_{\mathcal L_2}).
\]
Dominated convergence therefore gives convergence of the
integrated drifts uniformly almost surely. For the martingale integrands the difference is bounded by
\[
 \|\Phi'(t,P_n^E V_t)-\Phi'(t,V_t)\|\,\|U_t\|_{\mathcal L_2}
 +\|\Phi'(t,P_n^E V_t)\|\,\|(I-P_n^E)U_t\|_{\mathcal L_2}.
\]
Its integrated squared norm tends to zero almost surely by
dominated convergence. If this integrated norm is $Q_n$ and the difference
of the integrals is $N^n$, stopping at level $\eta$ and applying
\eqref{ito:max} gives
\[
 \Prob\{\sup_{t\le T}|N_t^n|>\epsilon\}
       \le\Prob\{Q_n>\eta\}+4\eta/\epsilon^2 .
\]
Let $n\to\infty$ and then $\eta\downarrow0$.
\end{proof}

\passage{sub:12-3-2}

Use the Hilbert space
\[
 \mathcal W_T=H^1(0,T;L^2(\nu))\cap L^2(0,T;\Dom A)
\]
with squared norm the sum of the squared graph norms, and the continuous $L^2(\nu)$
representative in time. Write $\partial_t$ for its weak time
derivative. For $f=(f_1,\ldots,f_m)$ with entries in $\mathcal W_T$,
put $b_i=(\partial_t+L)f_i$ and
$\Gamma_{ij}(s,h)=\langle D f_i(s,h),D f_j(s,h)\rangle_H$.

Take a jointly measurable representative of $f$ which represents
its $L^2(\nu)$ trace at every time. To construct it, choose step
functions in time approximating that trace uniformly in $L^2(\nu)$
with errors at most $2^{-n}$. The measurable pointwise limit,
set to zero where it fails to exist, represents the trace at each
fixed time by summability. Put $Y_s=f(s,X_s)$ and let
$\Phi\in C^{1,2}([0,T]\times\R^m;\R)$. In the next formula
$\Phi_s,\Phi_i,\Phi_{ij}$ denote the time derivative and space
derivatives evaluated at $(s,Y_s)$.

\begin{lemma}\label{ito:dense}
Finite sums of smooth time functions times elements of $\Dom A$
are dense in $\mathcal W_T$. On these sums,
\begin{equation}\label{ito:eval}
 \E\sup_{s\le T}|f(s,X_s)|^2
 \le 3\|f(0)\|_2^2+
    3T\int_0^T\|(\partial_s+L)f(s)\|_2^2\,\dd s+
    24\int_0^T\mathcal E(f(s))\,\dd s .
\end{equation}
\end{lemma}
\begin{proof}
Spectral projection onto $[0,n]$ for $A$ commutes with the weak
time derivative and converges strongly in both defining norms.
On that range the graph norm is bounded by $(1+n)$ times the
state $L^2$ norm. Approximate there by finite orthogonal projections
in space and scalar smooth approximation in $H^1(0,T)$ in time.
For a finite sum, apply \eqref{ito:state} and the deterministic
product rule. Bound the drift by Cauchy--Schwarz and the martingale
by \eqref{ito:max}, using stationarity. This proves \eqref{ito:eval}.
The right side is controlled by $C_T\|f\|_{\mathcal W_T}^2$ since
$\mathcal E(u)=\langle u,Au\rangle_2$ and the initial trace is
continuous in $H^1(0,T;L^2(\nu))$.
\end{proof}

We first apply this estimate to each component of $f$ and then
to the solution of the backward heat equation before the terminal
time.

\begin{theorem}\label{ito:time}
The process $Y$ has a continuous version and
\begin{align}
 \dd\Phi(s,Y_s)
 &=\left[\Phi_s+\sum_i\Phi_i b_i(s,X_s)
       +\sum_{i,j}\Phi_{ij}\Gamma_{ij}(s,X_s)\right]\dd s
       \notag\\
 &\quad+\sqrt2\sum_i\Phi_i\langle Df_i(s,X_s),\dd W_s\rangle_H .
 \label{ito:time-chain}
\end{align}
For $g\in L^2(\nu)$, with continuous versions on $[0,T]$,
\begin{equation}\label{ito:terminal}
 \E[g(X_T)\mid\mathcal F_t]
 =P_{T-t}g(X_t)
 =P_T g(X_0)+\sqrt2\int_0^t
      \langle DP_{T-s}g(X_s),\dd W_s\rangle_H .
\end{equation}
\end{theorem}
\begin{proof}
For one component take the approximants of Lemma~\ref{ito:dense}.
By \eqref{ito:eval} the evaluations converge in
$L^2(\Prob;C([0,T]))$. At fixed $s$ the limit agrees with
$f(s,X_s)$ by stationarity and the continuous time trace in $L^2(\nu)$.
The drift converges in $L^2(\dd s\,\dd\Prob)$ before integration.
For the gradient the squared error equals
$\int_0^T\mathcal E(f_n(s)-f(s))\,\dd s$ by stationarity.
Hence \eqref{ito:max} allows passage in the stochastic integrals,
giving
\[
 Y_t^i=Y_0^i+\int_0^t b_i(s,X_s)\,\dd s+
       \sqrt2\int_0^t\langle D f_i(s,X_s),\dd W_s\rangle_H .
\]
Applying \eqref{ito:hilbert-chain} in $\R^m$ gives
\eqref{ito:time-chain}. The time-dependent vector integral uses
predictable representatives obtained by the same approximation.

For $s\le T-\epsilon$ the function $P_{T-s}g$ belongs to the
corresponding time graph and satisfies
$(\partial_s+L)P_{T-s}g=0$ by the spectral theorem. The Markov
property gives the first equality in \eqref{ito:terminal}.
The martingale in the second equality extends continuously to
$T$ by \eqref{ito:max} and
\[
 2\int_0^T\mathcal E(P_{T-s}g)\,\dd s
      =\|g\|_2^2-\|P_Tg\|_2^2 .
\]
This is the dissipation identity \eqref{fd:diss}. Finally
\[
 \E|g(X_T)-P_\epsilon g(X_{T-\epsilon})|^2
       =\|g\|_2^2-\|P_\epsilon g\|_2^2\longrightarrow0 .
\]
This identifies the terminal value.
\end{proof}

For a function independent of time one can also ask whether
the drift belongs to the state space $L^2(\nu)$. For
$f=(f_1,\ldots,f_m)\in(\Dom A)^m$ and $\Phi\in C_b^2(\R^m)$ put
\[
 H_\Phi=\sum_i \Phi_i(f)Lf_i+
                    \sum_{i,j}\Phi_{ij}(f)\Gamma(f_i,f_j).
\]
\begin{corollary}\label{ito:generator}
If $H_\Phi\in L^2(\nu)$, then
\[
               \Phi(f)\in\Dom A,\qquad L\Phi(f)=H_\Phi.
\]
\end{corollary}
\begin{proof}
The martingale in \eqref{ito:time-chain}
is square integrable by the bounded first derivatives. Condition
at time zero and divide by $t$ to obtain in $L^2(\nu)$
\[
 t^{-1}(P_t\Phi(f)-\Phi(f))
     =t^{-1}\int_0^t P_s H_\Phi\,\dd s\longrightarrow H_\Phi .
\]
\end{proof}
For the pathwise formula $L^1$ integrability of the second
order term along the path suffices. We next dispense with the
assumption $f_i\in\Dom A$.

\subsection{Functions of finite energy}\label{sec:12-4}
For $f\in\Dom D$ the term $Df$ still defines a stochastic
integral. To give a meaning to the drift $-\delta Df$, consider
first a divergence $\delta V$ in $L^2(\nu)$. Its time integral
is one half of the sum of two martingale increments taken in
opposite directions of time. Both increments admit estimates in
terms of $\|V\|_2$. This will allow us to pass to the form domain.

\passage{sub:12-4-1}

\label{ch:energy}\label{bk:23}

Fix a time interval $[0,T]$.

For $V\in L^2(\nu;H)$ put
\[
 J_t(V)=\sqrt2\int_0^t\langle V(X_s),\dd W_s\rangle_H .
\]
On $[0,T]$ let $\widehat X_s=X_{T-s}$ and use its own completed
natural filtration. By reversibility Theorem~\ref{ito:noise}
applies to $\widehat X$. Denote its Brownian family and integral by
$\widehat W$ and $\widehat J$. Write
\[
 J_{s,t}(V)=J_t(V)-J_s(V),\qquad
 J^-_{s,t}(V)=\widehat J_{T-s}(V)-\widehat J_{T-t}(V)
       \quad(0\le s\le t\le T).
\]
The second integral uses increasing time for $\widehat X$.
Recall the homogeneous dual $\dot H^{-1}$ from
Section~\ref{sec:10-1}. Every $g\in\dot H^{-1}$ has the form
$g=\partial^*V$ for $V\in L^2(\nu;H)$, with
\[
 g(f)=\langle V,Df\rangle_2,\qquad
 \|g\|_{-1}=\|\Pi V\|_2
 \quad(f\in\Dom D).
\]
Here $\Pi$ projects onto $\overline{\operatorname{Ran}D}$.
By Theorem~\ref{op:pot} a function $G\in L^2_0$ defines an element
of $\dot H^{-1}$ if and only if $G\in\Dom A^{-1/2}$. In that case
$\|G\|_{-1}=\|A^{-1/2}G\|_2$.

Time reversal cancels exactly the part of a field orthogonal
to gradients. This allows us to apply It\^o's formula to functions
of finite energy without assuming their generators have densities.

Let $f,g$ be bounded real state functions and $V\in L^2(\nu;H)$.
For $s<t$, stationarity and \eqref{ito:terminal} give
\begin{align}
 \E[f(X_s)g(X_t)J_{s,t}(V)]
 &=2\int_s^t
 \langle V,(P_{u-s}f)DP_{t-u}g\rangle_2\,\dd u,\label{en:forward}\\
 \E[f(X_s)g(X_t)J^-_{s,t}(V)]
 &=2\int_s^t
 \langle V,(P_{t-u}g)DP_{u-s}f\rangle_2\,\dd u.\label{en:back}
\end{align}
For the first identity expand $g(X_t)$ from $s$ and apply the
conditional integral isometry. The factor $f(X_s)$ conditional on
$X_u$ is $P_{u-s}f(X_u)$ by reversibility. Reverse time to obtain
the second identity. All integrals are finite since
$2\int_0^t\|DP_v g\|_2^2\,\dd v\le\|g\|_2^2$.

\begin{lemma}\label{en:cancel}
If $V\in\Dom\delta$, then
\[
 J_{s,t}(V)+J^-_{s,t}(V)
       =2\int_s^t\delta V(X_u)\,\dd u
\]
simultaneously for $0\le s\le t\le T$ almost surely.
\end{lemma}
\begin{proof}
The product of two bounded form functions is a form function
with the usual gradient, by smooth truncation and closure. The
sum of the right sides in \eqref{en:forward}--\eqref{en:back} is
\[
 2\int_s^t\E_\nu[(\delta V)(P_{u-s}f)(P_{t-u}g)]\,\dd u
 =2\E\left[f(X_s)g(X_t)\int_s^t\delta V(X_u)\,\dd u\right].
\]
Endpoint tests alone do not determine a path variable. Take a
product of bounded observations and split $[s,t]$ at the
observation times. On each resulting interval $[a,b]$ the
product is $C_-C_+$, with factors observed up to $a$ and from
$b$ onwards, respectively. Put
\[
 f(X_a)=\E[C_-\mid X_a],\qquad g(X_b)=\E[C_+\mid X_b].
\]
The Markov property at $a,b$ gives
\[
 \E[C_-C_+\mid\sigma(X_u:a\le u\le b)]=f(X_a)g(X_b).
\]
Both stochastic increments are measurable in the completed
segment $\sigma$-field. Indeed the construction of
Section~\ref{sub:12-2-2} on $[a,b]$ uses increments of the
lifted angles, their integrated drifts and limits of predictable
step integrals on this interval. More explicitly, for continuous
bounded $V$ the processes $V(X_r)$ on $[a,b]$ can be replaced by
left-endpoint steps in the isometry. For general $V$, approximate by
such fields and use
\[
 \E|J_{a,b}(V)-J_{a,b}(V_n)|^2
      =2(b-a)\|V-V_n\|_2^2.
\]
The same argument applies in reverse time.
The preceding endpoint identity therefore applies on $[a,b]$.
Sum over the intervals.
Density in $L^2(\mathcal F_T)$ proves equality for fixed times.
Take rational times and use continuity.
\end{proof}

Let $\mathcal P$ range over deterministic partitions of $[0,T]$
with mesh $|\mathcal P|$. We now extend integration in time from
state functions to elements of the dual energy space.

\begin{theorem}\label{en:fb}
There is a unique continuous linear map
$\mathcal I:\dot H^{-1}\to L^2(\Prob;C[0,T])$ such that
$\mathcal I_t(G)=\int_0^t G(X_u)\,\dd u$ for
$G\in L^2(\nu)\cap\dot H^{-1}$. For $g=\partial^*V$,
\begin{align}
 \mathcal I_t(g)-\mathcal I_s(g)
     &=\tfrac12\big(J_{s,t}(V)+J^-_{s,t}(V)\big),\label{en:fbid}\\
 \E\sup_{t\le T}|\mathcal I_t(g)|^2&\le C T\|g\|_{-1}^2,\label{en:max}\\
 \lim_{|\mathcal P|\to0}\E\sum_{[s,t]\in\mathcal P}
            |\mathcal I_t(g)-\mathcal I_s(g)|^2&=0.\notag
\end{align}
The process $\mathcal I(g)$ is adapted and consistent under
restriction to shorter time intervals. For $f\in\Dom D$ there is a continuous version with
\begin{equation}\label{en:dir}
 f(X_t)-f(X_0)=J_t(Df)-\mathcal I_t(\partial^*Df).
\end{equation}
\end{theorem}
\begin{proof}
For $G\in L^2\cap\dot H^{-1}$ let $V_G$ be the minimum norm field
of Theorem~\ref{op:pot}. By Lemma~\ref{en:cancel} and Doob's
inequality,
\begin{align*}
 \E\sup_{t\le T}\left|\int_0^t G(X_u)\,\dd u\right|^2
 &\le \tfrac12\E\sup_{t\le T}|J_t(V_G)|^2
      +2\E\sup_{t\le T}|\widehat J_t(V_G)|^2\\
 &\le 20T\|V_G\|_2^2=20T\|G\|_{-1}^2 .
\end{align*} For $g=\partial^*V$ approximate
$\Pi V$ by $Df_n$ with $f_n\in\Dom A$, since spectral truncation
gives form density of $\Dom A$. By orthogonality,
\[
 \|Af_n-g\|_{-1}
 =\|\Pi(Df_n-V)\|_2=\|Df_n-\Pi V\|_2\longrightarrow0.
\]
The estimate gives a unique extension by completion. Adaptedness
and consistency pass to the limit at each time and then to
continuous versions. For arbitrary $V$, $V-\Pi V$ belongs
to $\Dom\delta$ with divergence zero. Lemma~\ref{en:cancel}
and the isometries for $Df_n\to\Pi V$ give \eqref{en:fbid}.

For $f\in\Dom D$, take $f_n\to f$ in the form graph with
$f_n\in\Dom A$. In \eqref{ito:state} for $f_n$
both integrals converge in $L^2(\Prob;C[0,T])$ by the martingale
inequality and \eqref{en:max}. Stationarity identifies the limit
at each fixed time and gives \eqref{en:dir}. Finally, for any
deterministic partition $\mathcal P$ of $[0,T]$ and any
$G\in L^2\cap\dot H^{-1}$, \eqref{en:fbid} and the isometries yield
\[
 \E\sum_{[s,t]\in\mathcal P}|\mathcal I_t(g)-\mathcal I_s(g)|^2
 \le 4T\|g-G\|_{-1}^2+2T|\mathcal P|\|G\|_2^2 ,
\]
Indeed the expected squared increment of $\mathcal I(g-G)$ on
$[s,t]$ is at most $2(t-s)\|g-G\|_{-1}^2$, and that of the
ordinary time integral is at most $(t-s)^2\|G\|_2^2$.
Let the mesh tend to zero and then approximate $g$.
\end{proof}

\passage{sub:12-4-2}

For $u=(u_1,\ldots,u_m)\in(\Dom D)^m$ let $Y_t=u(X_t)$ be
the continuous version. Put $G_{ij}=\Gamma(u_i,u_j)$ and
$N^i=-\mathcal I(\partial^*Du_i)$. For $\phi\in C^2(\R^m)$
with bounded first and second derivatives define
\[
 V_\phi=\sum_i (\partial_i\phi)(u)Du_i,
 \qquad B_\phi=\sum_{i,j}(\partial_{ij}\phi)(u)G_{ij}.
\]
Here $V_\phi\in L^2(\nu;H)$ and $B_\phi\in L^1(\nu)$.

\Needspace{7\baselineskip}
\begin{proposition}\label{en:chain}
Along deterministic partitions of vanishing mesh, uniformly on
$[0,T]$ in probability, the left sums satisfy
\begin{align}
 &\sum_{[a,b]\in\mathcal P}\sum_i
 (\partial_i\phi)(Y_{a\wedge t})(N^i_{b\wedge t}-N^i_{a\wedge t})
 \ \longrightarrow\
 -\mathcal I_t(\partial^*V_\phi)-\int_0^t B_\phi(X_s)\,\dd s .
 \label{en:left}
\end{align}
In particular
$\phi(Y_t)-\phi(Y_0)=J_t(V_\phi)-\mathcal I_t(\partial^*V_\phi)$.
\end{proposition}
\begin{proof}
By the closed chain rule, $D\phi(u)=V_\phi$, so \eqref{en:dir}
gives the last identity. Write $M^i=J(Du_i)$ and use $\Delta$
for increments over the partition. Theorem~\ref{en:fb} gives
$\sum|\Delta N|^2\to0$ in $L^1$, while
$\sum|\Delta M|^2$ is bounded in $L^1$. Thus
\[
 \sum|\Delta M|\,|\Delta N|
 \le\Big(\sum|\Delta M|^2\sum|\Delta N|^2\Big)^{1/2}
 \longrightarrow0\quad\text{in }L^1.
\]
For a partial interval the extra increments are controlled by
the moduli of continuity of $M,N$ at the mesh size. Hence all
quadratic terms containing $\Delta N$ vanish uniformly in
probability in Taylor's formula for $\phi(Y_t)$. On a ball containing the
range of $Y$, the Taylor error is bounded by the modulus of
continuity of the Hessian at the largest increment times the
sum of squared increments. First stop at a fixed ball and then
let its radius increase. The first order martingale sums converge to $J_t(V_\phi)$
by dominated convergence in the isometry and Doob's inequality.
For the quadratic sums, fix $i,j$ and set
$H_s=\partial_{ij}\phi(Y_s)$. Write $\pi(s)$ for the left endpoint
of the partition interval $(a,b]$ containing $s$. By the product
rule the difference between the weighted sums of $\Delta M^i
\Delta M^j$ and $\int_0^t H_{\pi(s)}\,\dd\langle M^i,M^j\rangle_s$
is
\[
 \int_0^t H_{\pi(s)}(M_s^i-M_{\pi(s)}^i)\,\dd M_s^j
  +\int_0^t H_{\pi(s)}(M_s^j-M_{\pi(s)}^j)\,\dd M_s^i .
\]
The first bracket is bounded at $T$ by
$\|H\|_\infty^2\sup_{|s-r|\le|\mathcal P|}|M_s^i-M_r^i|^2
\langle M^j\rangle_T$, which tends to zero almost surely.
The second has the analogous bound. Stopping at a bracket level
and applying Doob's inequality yields convergence to zero uniformly
in probability. The integrals against the brackets converge
pathwise by continuity of $H$. Thus the quadratic terms converge to
\[
 \tfrac12\sum_{i,j}\int_0^t
   \partial_{ij}\phi(Y_s)\,\dd\langle M^i,M^j\rangle_s
       =\int_0^t B_\phi(X_s)\,\dd s .
\] Subtracting
these two limits proves \eqref{en:left}.
\end{proof}

For $u_i\in\Dom A$ the left side of \eqref{en:left} converges
also by ordinary integration against
$-\sum_i(\partial_i\phi)(Y_s)Au_i(X_s)\dd s$.
In general \eqref{en:left} defines the sum with the indicated
gradient integrand.

\passage{sub:12-4-3}

In \eqref{time:sde} the quadratic variation of the lifted point
is $t$. For $u(X)$ its density is $2\Gamma(u)(X)$. Thus a
level set must be weighted by the energy density of $u$.

Take $u\in\Dom A$ real, $Y_t=u(X_t)$ and $G=Au$.
For $a\in\R$ write $V_a={\bf1}_{\{u>a\}}Du$.
We use right local time $\ell_t^a(Y)$, with coefficient $1/2$
in the positive part formula. For $\epsilon>0$ set
\[
 \ell_t^{a,\epsilon}=\frac{2}{\epsilon}
   \int_0^t {\bf1}_{\{a<Y_s\le a+\epsilon\}}\Gamma(u)(X_s)\,\dd s .
\]
For $F\in\Dom D$ define the level functional
\[
 \mathcal T_a(F)=2\E_\nu\!\left[
   {\bf1}_{\{u>a\}}\{FG-\Gamma(F,u)\}\right].
\]
This is a continuous functional on the form domain with bound
$2(\|G\|_2+\|Du\|_2)$ in the dual of the joint graph norm.

For the two weighted identities take $F\in\Dom D$ bounded and
continuous and $\psi:\R\to\R$ bounded and measurable.

\begin{theorem}\label{en:tanaka}
For each $a\in\R$ we have, in $L^2(\Prob;C[0,T])$,
\begin{equation}\label{en:tan}
 \ell^{a,\epsilon}\longrightarrow\ell^a(Y)
 =2\left(\int_0^\cdot{\bf1}_{\{Y_s>a\}}G(X_s)\,\dd s
             -\mathcal I_\cdot(\partial^*V_a)\right).
\end{equation}
Moreover,
\begin{align}
 \E\int_0^t F(X_s)\,\dd_s\ell_s^a(Y)&=t\,\mathcal T_a(F),
      \label{en:trace}\\
 \int_\R\psi(a)\mathcal T_a(F)\,\dd a
   &=2\E_\nu[\psi(u)F\Gamma(u)].\label{en:occ}
\end{align}
\end{theorem}
\begin{proof}
Set $h_\epsilon(v)=0$ for $v\le a$, $h_\epsilon(v)=1$ for
$v\ge a+\epsilon$, and interpolate linearly. Let
$\phi_\epsilon(v)=\int_a^v h_\epsilon(w)\dd w$.
Then $\phi_\epsilon$ converges uniformly to $(v-a)_+$ and
$h_\epsilon\to{\bf1}_{(a,\infty)}$ pointwise everywhere.
By \eqref{ito:state}, $Y$ is a continuous semimartingale with drift
$-G(X_s)$ and quadratic variation density $2\Gamma(u)(X_s)$.
Its occupation formula gives
$\E_\nu[{\bf1}_{\{u=c\}}\Gamma(u)]=0$ for every $c$. Thus
smooth approximation at the two corners gives the form rule
$D h_\epsilon(u)=h_\epsilon'(u)Du$ with arbitrary endpoint
values of $h_\epsilon'$.

The It\^o formula for an absolutely continuous first derivative
\cite[Chapter VI]{RY} and \eqref{en:dir} applied to
$\phi_\epsilon(u)$ give
\[
 \tfrac12\ell_t^{a,\epsilon}
 =\int_0^t h_\epsilon(Y_s)G(X_s)\,\dd s-
          \mathcal I_t(\partial^*(h_\epsilon(u)Du)).
\]
Write $r_\epsilon=h_\epsilon-{\bf1}_{(a,\infty)}$. By
stationarity and \eqref{en:max} the squared $L^2$ errors in
the uniform norm are bounded respectively by
\[
 T^2\|r_\epsilon(u)G\|_2^2,\qquad
 CT\|r_\epsilon(u)Du\|_2^2 .
\]
Both vanish by dominated convergence. To identify the limit,
the form chain rule applied first to $\phi_\epsilon$ and then by
closure gives $D(u-a)_+=V_a$. By \eqref{en:dir} and the positive
part formula, respectively,
\begin{align*}
 (Y_t-a)_+-(Y_0-a)_+
 &=J_t(V_a)-\mathcal I_t(\partial^*V_a)\\
 &=J_t(V_a)-\int_0^t{\bf1}_{\{Y_s>a\}}G(X_s)\,\dd s
                    +\tfrac12\ell_t^a(Y).
\end{align*}
Comparison proves \eqref{en:tan}.

For the trace identity first use stationarity, followed by
the definition of $A$ tested against $Fh_\epsilon(u)$, to get
\begin{align*}
 \E\int_0^t F(X_s)\,\dd_s\ell_s^{a,\epsilon}
 &=2t\,\E_\nu[F h_\epsilon'(u)\Gamma(u)]\\
 &=2t\,\E_\nu[h_\epsilon(u)(FG-\Gamma(F,u))].
\end{align*}
The right side converges by domination. Uniform convergence in
probability of increasing functions gives weak convergence in
probability of their Stieltjes measures, by a subsequence argument.
Boundedness and continuity of $F(X_s)$ and the uniform second
moment bound for the terminal masses give convergence of expectations.
This proves \eqref{en:trace}. Apply the occupation formula with
weight $F(X_s)$, first for step weights in time, then by uniform
pathwise approximation. Taking expectations gives \eqref{en:occ}.
\end{proof}

\subsection{Semimartingales and finite variation}\label{sec:12-5}
In \eqref{en:dir} the second term has zero quadratic variation.
If $u(X)$ is a semimartingale, this term must have finite variation. We shall
recover the variation by sampling conditional mean increments
of the observable. The criterion is particularly explicit for
functions of one inverse mark.

\passage{sub:12-5-1}
\label{bv:ch}

For $u\in\Dom D$, use the continuous version $Y_t=u(X_t)$ from
Theorem~\ref{en:fb}. Write
\[
 M_t=\sqrt2\int_0^t\langle Du(X_s),\dd W_s\rangle_H,\qquad
 N_t=Y_t-Y_0-M_t.
\]

Fix $T>0$, put $h_n=T2^{-n}$, $t_i=ih_n$, and let
\[
 V_n(u)=\sum_{i<2^n}|P_{h_n}u-u|(X_{t_i}).
\]
Write $|N|_T$ for total variation on $[0,T]$, possibly infinite.
Convergence on $[0,\infty]$ uses the compactification $x/(1+x)$.

For comparison, the local criterion of Fukushima \cite[Theorem 6.1]{FukBV}
for the quasi-regular form in Section~\ref{sub:2-5-1} concerns the
associated process starting quasi-everywhere. With quasi-continuous
versions it asks for an increasing closed nest $K_j$ on which
\[
 |\mathcal E(u,g)|\le C_j\|g\|_\infty,\qquad
 g\in\Dom D\cap L^\infty,\quad g=0\text{ quasi-everywhere on }K_j^c .
\]
Here the union of the form spaces supported on $K_j$ must be form
dense. When the criterion holds, the signed smooth measure
representing $-\mathcal E(u,\cdot)$ on a suitable nest is the
Revuz measure of the finite variation part.
Under the equilibrium law we shall use the dyadic sums $V_n(u)$
to distinguish almost sure finiteness from integrability.

\begin{theorem}\label{bv:criterion}
Under the stationary law,
\begin{align}
 V_n(u)&\longrightarrow |N|_T\quad\text{in probability},\label{bv:limit}\\
 Y\text{ is a semimartingale on }[0,T]
       &\ \Longleftrightarrow\ (V_n(u))_{n\ge1}\text{ is tight on }[0,\infty).
       \notag
\end{align}
With both sides allowed to be infinite,
\begin{equation}\label{bv:exp}
 \frac{\E|N|_T}{T}
   =\lim_{h\downarrow0}\frac{\|P_hu-u\|_1}{h}
   =\sup_{\substack{g\in\Dom D\\ \|g\|_\infty\le1}}
       |\mathcal E(u,g)|.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Lower bound.} Put $\Delta_i N=N_{t_{i+1}}-N_{t_i}$ and
$d_i=\E[\Delta_i N\mid\mathcal F_{t_i}]$. By the Markov property
$d_i=(P_{h_n}u-u)(X_{t_i})$. Orthogonality and Doob's inequality give
\[
 \E\max_{k\le 2^n}\left|\sum_{i<k}(d_i-\Delta_i N)\right|^2
 \le4\sum_i\E|\Delta_i N|^2\longrightarrow0 .
\]
Let $N^{(n)}$ interpolate the partial sums of $d_i$ linearly.
By continuity of $N$ the displayed estimate gives $N^{(n)}\to N$
uniformly in probability. Since $|N^{(n)}|_T=V_n(u)$, lower
semicontinuity gives $|N|_T\le\liminf V_n(u)$ along every
subsequence with almost sure uniform convergence. In particular,
for $\chi(x)=x/(1+x)$, $\chi(\infty)=1$ and each $\epsilon>0$,
\[
 \Prob\{\chi(V_n(u))<\chi(|N|_T)-\epsilon\}\longrightarrow0 .
\]
Otherwise a violating subsequence would have an almost surely
uniformly convergent further subsequence.

\emph{Upper bound up to a stopping time.} For $R>0$ put
$\tau=\inf\{s\le T:|N|_s\ge R\}\wedge T$,
taking the infimum of the empty set to be infinity.
This is a stopping time since, for $0<t\le T$,
$\{\tau<t\}=\bigcup_{s\in\mathbb Q\cap[0,t)}\{|N|_s\ge R\}$
and the filtration is right-continuous. 

The stopped variation is bounded by $R$. This bound holds strictly before
$\tau$ by definition, and continuity allows passage of
each finite partition to $\tau$. This also covers immediate infinite
variation. Put $d_i^\tau=\E[\Delta_i N^\tau\mid\mathcal F_{t_i}]$.
For $B_t=|N^\tau|_t$, continuity and boundedness imply
\[
 \E\sum_i|\Delta_i B|^2
 \le R\,\E\max_i|\Delta_i B|\longrightarrow0,\qquad
 \E\left|\sum_i(\E[\Delta_iB\mid\mathcal F_{t_i}]-\Delta_iB)\right|^2
 \le \E\sum_i|\Delta_iB|^2 .
\]
Hence
\[
 \sum_i |d_i^\tau|\le\sum_i\E[\Delta_i B\mid\mathcal F_{t_i}]
              =B_T+o_{L^2}(1).
\]
The difference before stopping satisfies
\[
 \E\sum_i {\bf1}_{\{\tau>t_i\}}|d_i-d_i^\tau|
 \le\E\sum_i{\bf1}_{\{t_i<\tau<t_{i+1}\}}
                   |N_{t_{i+1}}-N_\tau|
 \le \E\sup_{|t-s|\le h_n}|N_t-N_s|\longrightarrow0 .
\]
Here $\E\sup_{s\le T}|N_s|^2<\infty$ by Theorem~\ref{en:fb}.
On $\{|N|_T<R\}$ we have $\tau=T$. Thus for $\epsilon>0$,
\[
 \Prob\{V_n(u)>|N|_T+\epsilon,\ |N|_T<R\}\longrightarrow0 .
\]
Letting $R$ increase covers the event of finite variation.
On $\{|N|_T=\infty\}$ the subsequence lower bound forces divergence
in probability, in the sense that
$\Prob\{V_n(u)\le R,\ |N|_T=\infty\}\to0$ for each finite $R$.
Together with the lower bound this proves
\eqref{bv:limit}. A continuous semimartingale of zero quadratic
variation has zero continuous local martingale part. Conversely,
a continuous adapted process of finite variation added to $M$ gives
a semimartingale. Finally \eqref{bv:limit} implies tightness on
$[0,\infty)$ exactly when $\Prob\{|N|_T<\infty\}=1$.

\emph{Expected variation.} Write $C$ for the supremum in
\eqref{bv:exp}. For bounded $g$
with $\|g\|_\infty\le1$, spectral calculus gives
\[
 |\langle u-P_hu,g\rangle_2|
   =\left|\int_0^h\mathcal E(u,P_sg)\,\dd s\right|\le Ch.
\]
The integral is justified by the $s^{-1/2}$ gradient bound.
For the reverse bound take $g\in\Dom D$ with $\|g\|_\infty\le1$.
Since $P_sg\to g$ in the form norm,
\[
 |\mathcal E(u,g)|
 =\lim_{h\downarrow0}h^{-1}|\langle u-P_hu,g\rangle_2|
 \le\liminf_{h\downarrow0}h^{-1}\|u-P_hu\|_1.
\]
Take the supremum, also when $C=\infty$.
Stationarity gives $\E V_n=T\|P_{h_n}u-u\|_1/h_n$.
Fatou yields $\E|N|_T\le TC$, and conditional Jensen gives
$\E V_n\le\E|N|_T$ for every $n$.
\end{proof}

\passage{sub:12-5-2}

Let $z\in\T$ and $Y_t^z=q_z(X_t)$, with continuous lift
$\theta_t$ as in \eqref{time:sde}. Use the angular occupation density
$\Lambda_t(a)$ with respect to $\lambda$. If $f\in H^1(\T)$ is real,
use its continuous representative. Approximation by trigonometric
polynomials and the uniform law give
\[
 f(q_z)\in\Dom D,\qquad
 D f(q_z)=-f'(q_z) k_{q_z},\qquad
 \mathcal E(f(q_z))=\tfrac12\|f'\|_{L^2(\lambda)}^2 .
\]
Write $\dd f'$ for the distributional derivative of $f'$ in
angular coordinates when this is a finite signed measure.

Put $b_s=B(X_s,Y_s^z)$. Derivatives in the integrals against
time and Brownian motion may be taken in any measurable version,
by stationarity and the uniform law of $Y_s^z$.

\begin{theorem}\label{bv:mark}
For every $T>0$,
\[
 f(Y^z)\text{ is a semimartingale on }[0,T]
       \ \Longleftrightarrow\ f'\in BV(\T).
\]
In this case
\begin{align}
 f(Y_t^z)-f(Y_0^z)
 &=-\sqrt2\int_0^t f'(Y_s^z)\langle k_{Y_s^z},\dd W_s\rangle_H
     +\int_0^t f'(Y_s^z)b_s\,\dd s \notag\\
 &\qquad+\frac1{4\pi}\int_\T\Lambda_t(a)\,\dd f'(a).
 \label{bv:tanaka}
\end{align}
\end{theorem}
\begin{proof}
For sufficiency smooth $f$ by periodic convolution. The martingale
terms converge uniformly in $L^2$ of the path supremum by isometry
and the maximal inequality. The same holds for the drift by boundedness
of $B$. The second order terms are
\[
 \tfrac12\int_0^t f_\epsilon''(Y_s^z)\,\dd s
 =\tfrac1{4\pi}\int_\T\Lambda_t(a) f_\epsilon''(a)\,\dd a .
\]
Almost surely $\{\Lambda_t:0\le t\le T\}$ is compact in $C(\T)$
by joint continuity. The measures $f_\epsilon''(a)\,\dd a$ converge
weakly to $\dd f'$ with uniformly bounded total variations.
A finite net therefore gives convergence uniformly in $t$.
The variation of the limit is bounded by
$(4\pi)^{-1}\int_\T\Lambda_T(a)\,|\dd f'|(\dd a)$,
where $|\dd f'|$ denotes the total variation measure.

For necessity change to the equivalent probability with density
$\exp(-\int_0^T b_s\,\dd N_s^z-\frac12\int_0^T b_s^2\,\dd s)$,
where $N^z$ is the martingale of \eqref{time:sde}. The bounded
drift makes the exponential a true martingale. The conditional expectation of the density given $\mathcal F_0$
is one, so the initial law is unchanged and $\theta-\theta_0$
is Brownian in the full filtration. Thus, writing $\E_{\rm new}$
for expectation under this law, the angle still has law $\lambda$
at all times and
\[
 \E_{\rm new}[f(Y_{t+h}^z)\mid\mathcal F_t]=H_h f(Y_t^z),
 \qquad H_h=e^{h\partial_x^2/2},\quad t+h\le T .
\]
Semimartingales are preserved by equivalent changes of law.
The proof of \eqref{bv:limit} applies
in this filtration with $H_h$ and $Y^z$. Indeed the remainder
after subtracting $\int f'(Y_s^z)\,\dd\theta_s$ has zero quadratic
variation in the required sense. This holds for smooth $f$, and
for the approximation error $g=f-f_\epsilon$ one has
\[
 \sum_i\E_{\rm new}|g(Y_{t_{i+1}}^z)-g(Y_{t_i}^z)|^2
 =2\sum_i\langle g,(I-H_{h_n})g\rangle_{L^2(\lambda)}
 \le T\|g'\|_2^2 .
\]
The same bound holds for the sum of martingale increment variances.
Take first the mesh to zero for the smooth approximant and then
$\epsilon\downarrow0$. The remainder has square integrable
supremum by boundedness of $f$, stationarity and Doob's inequality.
The stopped variation argument therefore applies without changing
the filtration.

Put $g_h=|H_h f-f|$, $Z_h=\sum_{i<T/h}g_h(Y_{ih}^z)$ for
$h=h_n$. Under the semimartingale assumption these random variables are
tight by the preceding argument. The periodic Gaussian kernel has
supremum at most $C_T s^{-1/2}$ for $0<s\le T$, by
summing the translates of the Gaussian density. In particular,
for $i<j$,
\[
 \E_{\rm new}[g_h(Y_{ih}^z)g_h(Y_{jh}^z)]
   =\langle g_h,H_{(j-i)h}g_h\rangle_{L^2(\lambda)}
   \le C_T((j-i)h)^{-1/2}\|g_h\|_1^2 .
\]
On the diagonal use $g_h^2\le 2\|f\|_\infty g_h$. Thus
\begin{align*}
 m_h=\E_{\rm new}Z_h&=(T/h)\|g_h\|_1,\\
 \E_{\rm new} Z_h^2
 &\le 2\|f\|_\infty m_h+
  2C_T(T/h)\|g_h\|_1^2\sum_{j=1}^{T/h}(jh)^{-1/2}
 \le 2\|f\|_\infty m_h+C_T' m_h^2 .
\end{align*}
If $m_h$ were unbounded, the inequality
\[
 \Prob_{\rm new}\{Z_h>m_h/2\}
 \ge \frac{m_h^2}{4\E_{\rm new}Z_h^2}\qquad(m_h>0)
\]
would contradict tightness.
For a smooth periodic test $\phi$, symmetry gives
\[
 \tfrac12|\langle f,\phi^{\prime\prime}\rangle_{L^2(\lambda)}|
  =\lim_{n\to\infty}\left|
    \left\langle\frac{H_{h_n}f-f}{h_n},\phi\right\rangle_{L^2(\lambda)}
                    \right|
  \le T^{-1}\sup_n m_{h_n}\|\phi\|_\infty .
\]
The functional thus extends to $C(\T)$ in the uniform norm.
By the Riesz representation theorem the distributional derivative
of $f'$ is a finite signed measure.
\end{proof}

\begin{example}\label{bv:corners}
For the distance $f(x)=d(x,0)$ on the circle one has
$\dd f'=2\delta_0-2\delta_\pi$. Thus the last term of
\eqref{bv:tanaka} is
\[
 \frac{\Lambda_t(0)-\Lambda_t(\pi)}{2\pi}.
\]
The positive and negative signs correspond to the minimum and
maximum of $f$. For an example outside the semimartingale domain take
\[
 f(x)=\sum_{j\ge1}2^{-3j/2}\cos(2^j x).
\]
The first derivative converges uniformly. The Fourier coefficients
of the second distributional derivative grow like $2^{j/2}$ at
$2^j$, which is impossible for a finite measure.

\end{example}

\passage{sub:12-5-3}

Return to $Y=u(X)$ and $M,N$ in Theorem~\ref{bv:criterion}.
Suppose $(V_n(u))_n$ is tight. Let $g$ be locally the difference of two
convex functions on $\R$. Write $g'_-$ for its left derivative
and $\mu_g$ for its second distributional derivative. With the
right local times of $Y$ one obtains
\begin{equation}\label{bv:dc}
 g(Y_t)-g(Y_0)=\int_0^t g'_-(Y_s)\,\dd M_s+
 \int_0^t g'_-(Y_s)\,\dd N_s+
           \frac12\int_\R \ell_t^a(Y)\,\mu_g(\dd a).
\end{equation}
Indeed stop on leaving $[-R,R]$, restricting first to $|Y_0|<R$.
On this interval write $g$ as an affine function plus the integral
of $(x-a)^+$ against $\mu_g$ restricted to $(-R,R)$. Apply the
semimartingale Tanaka formula \cite[Chapter VI]{RY}. Interchange
the stochastic integrals by approximation of bounded integrands
in $L^2(|\mu_g|\otimes\dd\langle M\rangle\,\dd\Prob)$ and isometry.
The finite variation integrals use ordinary Fubini. Let $R$ increase.
For $u\in\Dom A$, $N_t=\int_0^t Lu(X_s)\,\dd s$ and the last
term is determined by the traces in Theorem~\ref{en:tanaka}.

\passage{sub:12-5-4}

We now let the observable itself fluctuate with the driving noise.
On $[0,T]$ let $\mathcal B_T$ consist of real It\^o processes
\[
 a_t=a_0+\int_0^t b_s\,\dd s+\int_0^t\langle v_s,\dd W_s\rangle_H
\]
with $a_0$ measurable with respect to $\mathcal F_0$,
$b,v$ predictable and finite norm
\[
 \|a\|_{\mathcal B_T}=\|a_0\|_2+\|\int_0^T|b_s|\,\dd s\|_2+
(\E\int_0^T|v_s|^2\,\dd s)^{1/2}.
\]
The initial value, drift and stochastic integrand are unique
up to the corresponding null sets. Indeed if their sum defines
the zero process then its quadratic variation is
$\int_0^\cdot|v_s|_H^2\,\dd s=0$, and the remaining absolutely
continuous function vanishes. Completeness follows from the
three component norms and Doob's inequality.
Let $\|f\|_A=\|f\|_2+\|Af\|_2$ on $\Dom A$. Use the projective
tensor product $\mathcal B_T\widehat\otimes_\pi\Dom A$, the
completion of finite tensors for the infimum of
$\sum_j\|a^j\|_{\mathcal B_T}\|f_j\|_A$ over their representations.
For $U=\sum_j a^j\otimes f_j$ finite write
\[
 U_t=\sum_j a_t^j f_j,\quad b_t^U=\sum_j b_t^j f_j,\quad
 v_t^U=\sum_j v_t^j f_j,\qquad
 C_t^U=\sum_j\langle v_t^j,Df_j\rangle_H .
\]
The cross variation of the coefficients and the state produces
$C^U$. We take the contraction in $H$ before evaluating the
result at the current state.

\begin{theorem}\label{bv:wentzell}
The map $U\mapsto U_\cdot(X_\cdot)$ has a unique continuous
extension from finite tensors to a map
\[
 \mathcal B_T\widehat\otimes_\pi\Dom A\longrightarrow L^1(\Prob;C[0,T]).
\]
For this extension,
\begin{align}
 U_t(X_t)-U_0(X_0)
 &=\int_0^t (b_s^U+LU_s+\sqrt2 C_s^U)(X_s)\,\dd s\notag\\
 &\quad+\int_0^t
  \langle (v_s^U+\sqrt2 DU_s)(X_s),\dd W_s\rangle_H .\label{bv:iw}
\end{align}
Each drift term belongs to $L^1(\dd\Prob\,\dd s)$ and each
stochastic integrand to $L^1(\Prob;L^2(0,T;H))$.
\end{theorem}
\begin{proof}
For a single tensor apply the It\^o product rule and the
generator formula \eqref{ito:state}. The joint bracket has
density $\sqrt2\langle v_s,Df(X_s)\rangle_H$. The maximal inequality,
stationarity and $\|Df\|_2^2\le\|f\|_2\|Af\|_2$ give
\[
 \|\sup_{t\le T}|a_t|\|_2\le C\|a\|_{\mathcal B_T},\qquad
 \|\sup_{t\le T}|f(X_t)|\|_2\le C_T\|f\|_A.
\]
Write $f_s=f(X_s)$, with the same convention for $Df,Lf$.
For example, the cross variation term and the drift of the
coefficient satisfy
\begin{align*}
 \E\int_0^T |v_s|\,|(Df)_s|\,\dd s
 &\le \left(\E\int_0^T|v_s|^2\,\dd s\right)^{1/2}\sqrt T\,\|Df\|_2,\\
 \E\int_0^T |b_s f_s|\,\dd s
 &\le \left\|\int_0^T |b_s|\,\dd s\right\|_2
                       \left\|\sup_{s\le T}|f_s|\right\|_2.
\end{align*}
Applying Cauchy--Schwarz also to the remaining terms gives
\begin{align*}
 \E\int_0^T (|b_s f_s|+|a_s(Lf)_s|+|v_s|\,|(Df)_s|)\,\dd s
 &\le C_T\|a\|_{\mathcal B_T}\|f\|_A,\\
 \E\left(\int_0^T (|v_s f_s|^2+|a_s(Df)_s|^2)\,\dd s\right)^{1/2}
 &\le C_T\|a\|_{\mathcal B_T}\|f\|_A .
\end{align*}
The same bound holds for the expected supremum of the product.
Sum, take the infimum, and use the Burkholder--Davis--Gundy inequality
\[
 \E\sup_{t\le T}\left|\int_0^t\langle V_s,\dd W_s\rangle_H\right|
 \le C\,\E\left(\int_0^T|V_s|_H^2\,\dd s\right)^{1/2}.
\]
A Cauchy sequence of integrands in the norm on the right has a
predictable limit. Indeed a subsequence converges almost everywhere
for $\dd s\,\dd\Prob$ by convergence in measure on the product.
The inequality thus identifies the continuous extension with the
localized stochastic integral. The drift terms converge in $L^1$
and the field evaluations in $L^1(\Prob;C[0,T])$, giving
\eqref{bv:iw}.
\end{proof}

In particular a random series with summable products of graph norms
has a canonical evaluation along the path in this topology. The term
$C^U$ is defined by the same limit even though the state and the
coefficients of the field can be dependent.

\subsection{Starting the diffusion from a prescribed state}\label{sec:12-6}
Under equilibrium, changing a state function on a $\nu$-null set
does not affect its value at any fixed time almost surely.
At a prescribed initial state we must choose versions. The
horizontal energy determines which exceptional sets can be
discarded for the entire trajectory.

\passage{sub:12-6-1}
\label{loc:ch}

Write $\mathcal E_1(f)=\mathcal E(f)+\|f\|_2^2$.
By the spectral theorem,
$\Dom D=\Dom (I+A)^{1/2}$ and
$\mathcal E_1(f)=\|(I+A)^{1/2}f\|_2^2$.
For any set $B_0$ of weldings put
\[
 \operatorname{Cap}_{1,2;A}(B_0)
 =\inf_{\substack{O\supset B_0\\O\text{ open}}}
    \inf\{\mathcal E_1(f): f\in\Dom D,\ f\ge1\ 
                       \nu\text{-almost everywhere on }O\}.
\]
This capacity uses only the horizontal directions. By normal
contraction we can restrict to $0\le f\le1$. We write q.e.\ for
outside a set of zero capacity and denote quasi-continuous
versions by tildes.

Let $\Prob_h$ be the law of the properly associated diffusion of
Section~\ref{sub:2-5-1} started at $h$. Write $\E_h$ for its
expectation and use the usual augmentation of its filtration.

We use the Fukushima decomposition, the bracket theorem and the
Revuz correspondence for quasi-regular symmetric forms
\cite{loc:CF,FukBV}. In our normalization a positive continuous
additive functional $C$ has Revuz measure $\mu$ if
\begin{equation}\label{loc:rev}
 \E\int_0^t g(X_s)\,\dd C_s=t\int g\,\dd\mu
 \qquad(g\ge0).
\end{equation}
Here $\E$ averages $\Prob_h$ over $\nu$, and $g$ is measurable
before completion. This equilibrium version follows by additivity
and invariance from the small-time definition. Such measures are
smooth, in particular they charge no exceptional set. For a finite
measure of finite energy integral its potential $U_\alpha\mu$ solves
\[
 \mathcal E(U_\alpha\mu,f)+\alpha\langle U_\alpha\mu,f\rangle_2
       =\int\widetilde f\,\dd\mu,\qquad f\in\Dom D,\quad\alpha>0 .
\]
Its quasi-continuous version is
$\E_h\int_0^\infty e^{-\alpha t}\,\dd C_t$ q.e.

Fix a countable dense set $Z$ of labels and a countable family
$\mathcal U\subset\Dom D$ of real functions. Use the angular
drift and lift in \eqref{ito:mark}. For $u\in\mathcal U$ let
$M^u,N^{[u]}$ be the martingale and zero-energy parts of
$\widetilde u(X_t)-\widetilde u(X_0)$.

\Needspace{6\baselineskip}
\begin{theorem}\label{loc:ito}
For q.e.\ $h$, under $\Prob_h$ there exists a cylindrical
Brownian motion $W$ on $H$ such that, simultaneously for $z\in Z$
and $u\in\mathcal U$,
\begin{align}
 \dd\Theta_t^z&=B(X_t,q_z(X_t))\,\dd t
         -\sqrt2\langle k_{q_z(X_t)},\dd W_t\rangle_H,\label{loc:z}\\
 M_t^u&=\sqrt2\int_0^t\langle Du(X_s),\dd W_s\rangle_H,\label{loc:mart}\\
 N_t^{[u]}&=-\int_0^t Au(X_s)\,\dd s\qquad(u\in\mathcal U\cap\Dom A).
             \notag
\end{align}
The identities hold up to indistinguishability and are preserved
under stopping.
\end{theorem}
\begin{proof}
\emph{Energy measures.} The form is conservative, strongly local
and quasi-regular by Section~\ref{sub:2-5-1}. Its energy measure for $u$ is
$2\Gamma(u)\nu$. Indeed for bounded $u$ and bounded form tests $g$,
\[
 2\mathcal E(ug,u)-\mathcal E(u^2,g)
       =2\E_\nu[g\Gamma(u)] .
\]
For $u_n=(-n)\vee(u\wedge n)$ the gradients converge to $Du$ in
$L^2(\nu;H)$. In particular,
\[
 \|2\Gamma(u_n)-2\Gamma(u)\|_1
 \le2\|D(u_n-u)\|_2(\|Du_n\|_2+\|Du\|_2)\to0 .
\]
Energy measures converge in total variation under form
approximation by the polarized energy measure inequality
\cite[Section 3.6]{D}. This gives the identity for general $u$.
Thus by polarization the brackets are
$2\int_0^\cdot\Gamma(u,v)(X_s)\,\dd s$ for q.e.\ start. For
$u\in\Dom A$ the signed measure representing $-\mathcal E(u,\cdot)$
is $-Au\,\nu$, of finite energy integral in absolute value by
Cauchy--Schwarz. This identifies $N^{[u]}$. The same potential
criterion gives pathwise finiteness of $\int_0^t|Au(X_s)|\,\dd s$
for $u\in\Dom A$. For the brackets use the bounded densities
$g_n=2\Gamma(u)\wedge n$. Their additive functionals satisfy
\[
 0\le\int_0^t g_n(X_s)\,\dd s\le\langle M^u\rangle_t
\]
by positivity of the Revuz measure of the difference. Outside a
common exceptional set for $n$, monotone convergence gives
finiteness on compact intervals and uniqueness identifies the
bracket with the limiting integral.
Changes of representatives on $\nu$-null sets have zero time
integral q.e., by \eqref{loc:rev} and uniqueness in the Revuz
correspondence.

\emph{Angular coordinates.} Adjoin the sine and cosine of $q_z$
for every $z\in Z$ to the countable family.
For a smooth periodic $\phi$, \eqref{time:sde} under equilibrium
and conditional expectation give
\[
 P_t\phi(q_z)-\phi(q_z)=\int_0^t P_s g\,\dd s,\qquad
 g=\tfrac12\phi''(q_z)+B(\cdot,q_z)\phi'(q_z).
\]
Since $g$ is bounded, strong continuity puts $\phi(q_z)$ in
$\Dom A$ with $L\phi(q_z)=g$. Its continuous state version is
quasi-continuous. Put $c_z=\cos q_z$, $s_z=\sin q_z$ and
$\dd N^z=c_z(X)\dd M^{s_z}-s_z(X)\dd M^{c_z}$.
The calculation in local coordinates following \eqref{time:sde} uses only
the sine and cosine drifts and brackets. It gives
$\dd\Theta^z=\dd N^z+B(X,q_z(X))\dd t$. With $k_z(t)=k_{q_z(X_t)}$,
\[
 \dd\langle N^z,N^w\rangle_t=2\langle k_z(t),k_w(t)\rangle_H\,\dd t,
 \qquad
 \dd\langle M^u,N^z\rangle_t=-2\langle Du(X_t),k_z(t)\rangle_H\,\dd t .
\]
All these conclusions use only countably many exceptional sets.

\emph{Construction of the noise.} Fix a starting state outside
their union, also excluding the
exceptional set for infinite lifetime and continuous paths.
For $V=\sum_{z\in Z} a_z k_z$ with finitely many bounded predictable
coefficients put
\[
 I_t(V)=-2^{-1/2}\sum_z\int_0^t a_z\,\dd N^z.
\]
Its bracket is $\int_0^t|V|_H^2\dd s$. In particular the map
depends only on $V$ in $L^2(\dd s\,\dd\Prob_h;H)$.
For a predictable $V$ in this space on $[0,T]$, let $P_n(s)V_s$
be its projection on the first $n$ vectors $k_z(s)$.
The Gram matrices of these vectors are
invertible by Proposition~\ref{fd:kerneldiff}. Write $a^{(n)}_s$
for the predictable vector of coefficients of this projection,
obtained by inversion of the Gram matrix. Then
\[
 \lim_{n\to\infty}\lim_{R\to\infty}\E_h\int_0^T
 \big|{\bf1}_{\{|a^{(n)}_s|\le R\}}P_n(s)V_s-V_s\big|_H^2\,\dd s=0 .
\]
Indeed the integrand is bounded by $|V_s|_H^2$, and each state
sends the dense labels to a dense family. The isometry and Doob's
inequality extend $I$ continuously, with the bracket identity
preserved by polarization and $L^2$ convergence.
Thus $W_t(v)=I_t(v)$ for constant $v$ is cylindrical Brownian
motion by the bracket characterization. The identity
$I_t(V)=\int_0^t\langle V,\dd W\rangle_H$ follows first for
predictable steps, then by the isometry. Stopping at bounded values
of $\int_0^t|V_s|_H^2\dd s$ extends it to predictable fields
with almost surely finite integrated squared norm on compact
time intervals.
Take measurable versions of the gradients. Since $X$ is
continuous and adapted, $Du(X_s)$ is predictable. Localize at
$\int_0^t|Du(X_s)|_H^2\dd s=n$. For bounded predictable
combinations of the $k_z$ the mixed bracket follows by linearity.
For the passage to general $V$ use
\[
 \E_h\sup_{t\le T}|\langle M^u,I(V-V')\rangle_t|
 \le (2n)^{1/2}\left(\E_h\int_0^T|V_s-V'_s|_H^2\,\dd s\right)^{1/2}
\]
up to this stopping time. This gives
\[
 \dd\langle M^u,I(V)\rangle_t
 =\sqrt2\langle Du(X_t),V_t\rangle_H\,\dd t.
\]
Thus $\langle M^u-\sqrt2 I(Du(X))\rangle=0$ up to this time.
Let $n\to\infty$.
Taking $V=k_z$ gives \eqref{loc:z}.
\end{proof}

\passage{sub:12-6-2}

For real $u\in\Dom A$ put $Y=\widetilde u(X)$ and let $\ell^a(Y)$
be right local time in the convention of Theorem~\ref{en:tanaka}.
Write $\mathcal T_a$ for its level functional there. At a circle
label $z$ retain the conditional law $\nu_{z,a}$ and the occupation
density $\Lambda_t(a)$ relative to $\lambda$ from
Theorem~\ref{time:main}.

We use $\|f\|_{\mathcal E_1}^2=\mathcal E_1(f)$. The exceptional
set in the real case may depend on the level. For the angular
process one set will suffice for all levels.

\begin{theorem}\label{loc:levels}
For fixed $u,a$, the process $\ell^a(Y)$ is a positive continuous
additive functional. Its Revuz measure $\mu_a$ is finite and
satisfies
\begin{equation}\label{loc:trace}
 \int\widetilde f\,\dd\mu_a
 =2\E_\nu[{\bf1}_{\{u>a\}}\{fAu-\Gamma(f,u)\}]
 =\mathcal T_a(f),\qquad f\in\Dom D .
\end{equation}
For fixed $z$ and q.e.\ $h$ the field $(\Lambda_t(a))_{t,a}$
has a jointly continuous version under $\Prob_h$ with
\begin{align*}
 \operatorname{Revuz}(\Lambda_\cdot(a))&=\nu_{z,a},\\
 \|U_1\nu_{z,a}-U_1\nu_{z,b}\|_{\mathcal E_1}
 &\le C_\kappa d(a,b)^{1/2}\qquad(a,b\in\T).
\end{align*}
\end{theorem}
\begin{proof}
With $u$ included in Theorem~\ref{loc:ito}, the occupation
formula gives for q.e.\ start
\[
 \frac{2}{\epsilon}\int_0^t{\bf1}_{\{a<Y_s\le a+\epsilon\}}
          \Gamma(u)(X_s)\,\dd s
   =\frac1\epsilon\int_a^{a+\epsilon}\ell_t^b(Y)\,\dd b
   \longrightarrow \ell_t^a(Y).
\]
Use the right-continuous version in space \cite{RY}, first at
rational times. Monotonicity in time and continuity of the limit
give uniform convergence on compact time intervals by a finite
partition. Let $C_t^n$ denote the integral on the left at $\epsilon=1/n$,
and set $C_t=\limsup_n C_t^n$. These are adapted path functionals.
On the set of locally uniform convergence the limit is finite,
continuous and nondecreasing. For the time shift $\vartheta_s$,
\[
 C_t^n\circ\vartheta_s=C_{t+s}^n-C_s^n .
\]
Consequently every shifted path has the same convergence property
on this set, and $C_t\circ\vartheta_s=C_{t+s}-C_s$ for all $s,t$.
This gives the required positive continuous additive functional.

By Theorem~\ref{en:tanaka} and \eqref{loc:rev}, its Revuz measure
has mass $\mathcal T_a(1)$ and \eqref{loc:trace} holds for bounded
continuous form tests. For cylinders $f$, apply the formula to
$(f^2+\epsilon^2)^{1/2}-\epsilon$ to get
\[
 \int |f|\,\dd\mu_a
 \le 2(\|Au\|_2+\|Du\|_2)\|f\|_{\mathcal E_1}.
\]
Approximation in the form norm gives convergence in $L^1(\mu_a)$.
A subsequence converges q.e., and smoothness identifies its
limit with $\widetilde f$. This proves \eqref{loc:trace}.

For the angle, \eqref{loc:z} has unit bracket and bounded drift.
On any bounded time interval Girsanov's formula removes the drift
under an equivalent law. The real lift thus has jointly continuous
local times under the original law as well. For any representative
of $a\in\T$ put
\[
 \Lambda_t(a)=2\pi\sum_{j\in\Z}\ell_t^{a+2\pi j}(\Theta^z).
\]
The sum is locally finite in time and uniform in $a\in[0,2\pi]$
on each compact time interval for each path of continuity.
Equivalently it is the locally uniform limit in $(t,a)$ of the
periodic right occupation averages multiplied by $2\pi$.
These use only $q_z(X)$ and are additive. This construction uses
one exceptional set for the chosen label. In equilibrium the
occupation identity and joint continuity identify this version
with that of Theorem~\ref{time:main}. Hence \eqref{time:trace}
gives the Revuz measure at every $a$. As above, approximation of
absolute values extends Proposition~\ref{time:scalar-trace} to
quasi-continuous form tests. The Riesz isometry for $\mathcal E_1$ now gives
\[
 \|U_1\nu_{z,a}-U_1\nu_{z,b}\|_{\mathcal E_1}
 =\sup_{\mathcal E_1(f)\le1}
  \left|\int\widetilde f\,\dd(\nu_{z,a}-\nu_{z,b})\right|
 \le C_\kappa d(a,b)^{1/2}.
\]
\end{proof}

\passage{sub:12-6-3}

The identities also apply to functions locally in the generator
domain. Let $O_j$ increase through open sets and suppose $u=u_j$ q.e.\
on $O_j$, $u_j\in\Dom A$, using quasi-continuous versions.
Write $\tau_j$ for the first exit from $O_j$ and $\tau=\lim_j\tau_j$.
Include all $u_j$ in $\mathcal U$ in Theorem~\ref{loc:ito}.
Outside a common exceptional set of starting states the process avoids all the
exceptional sets of these identifications. Locality gives
$Du_j=Du_i$ almost everywhere on $O_i$ for $i\le j$.
The drift integrals also agree before $\tau_i$ by uniqueness
of the continuous semimartingale decomposition. On $[0,\tau)$
write $V$ and $b$ for the patched coefficients $Du_j(X)$ and
$-Au_j(X)$. For $\phi\in C^2(\R)$ and $t<\tau$,
\[
 \phi(u(X_t))-\phi(u(X_0))
 =\sqrt2\int_0^t\phi'(u(X_s))\langle V_s,\dd W_s\rangle_H
 +\int_0^t\{\phi'(u(X_s))b_s+\phi''(u(X_s))|V_s|_H^2\}\,\dd s .
\]
Indeed apply the scalar It\^o formula up to the exits, localizing
also the value and bracket, then increase the stops.

Under the stationary law, \eqref{ito:terminal} identifies the
integrand of the martingale with terminal value $g(X_T)$. A
general terminal variable can depend on the whole path. We now
turn to its representation in the natural filtration.

\EndHeading{Notes and comments}
The diffusion and its angular equations are treated in \cite{D}.
With our convention for the horizontal derivative the Brownian
coordinates in \eqref{ito:mark} have the opposite sign to those
of \cite{D,U}. On Wiener space the Ornstein--Uhlenbeck
semigroup acts by a scalar on the first chaos
\cite[Section 1.4]{N}. For the Fourier scores the convergence
of the rescaled spectral measures in \eqref{hi4:conc} accounts
for the exponential decay in the high frequency limit.

For local times of continuous semimartingales see
\cite[Chapter VI]{RY}. The relation between variation of the
zero energy term and measures associated with the form belongs
to the theory developed in \cite{loc:CF,FukBV}. For one inverse
mark the criterion can be expressed in terms of the derivative
of a function on the circle.
\chapter{Martingale representation and filtering}\label{pt:V}

A function of the terminal welding has a martingale representation
obtained by differentiating the heat semigroup. We shall first
extend this representation to an arbitrary square integrable
functional of the path. We then ask what becomes of the integrand
when only a finite number of points is observed. The change in the
drift of the observations leads to a quantitative test of the Markov
property. Finally, we use the representation in the full filtration
to study relative entropy and the fluctuations of additive
functionals.

\section{Representation and estimates}\label{ch:13}

Fix $T>0$. For $f\in L^2(\nu)$ and $0<s<T$, formula \eqref{ito:terminal}
gives
\[
 \E[f(X_T)\mid\mathcal F_s]=P_{T-s}f(X_s),\qquad
 \dd P_{T-s}f(X_s)=\sqrt2\langle DP_{T-s}f(X_s),\dd W_s\rangle_H .
\]
If the terminal variable depends on several observations, we
can still use this formula between consecutive observation
times. We hold the past values fixed and differentiate the
conditional mean with respect to the present state. Extension
by isometry gives a predictable integrand for every square
integrable terminal variable. When a derivative with respect
to the noise is available, its predictable projection gives
another expression for this integrand.

\subsection{Representation of martingales}\label{sec:13-1}
Work in the completed natural filtration of the stationary
process $X$, with the Brownian motion $W$ constructed in
Section~\ref{sec:12-2}.

\passage{sub:13-1-1}

\label{ch:representation}\label{bk:24}

Put $\E_t=\E[\,\cdot\mid\mathcal F_t]$. Write
$\mathcal P_T^2(H)$ for the predictable $H$-valued processes with
norm $\|U\|_{\mathcal P_T^2}^2=\E\int_0^T\|U_s\|_H^2\,\dd s$,
identifying processes equal $\dd s\,\dd\Prob$-almost everywhere.
For $U\in\mathcal P_T^2(H)$ put
\[
 I_t(U)=\int_0^t\langle U_s,\dd W_s\rangle_H,\qquad 0\le t\le T .
\]
All random variables in the representation formulas are real.
Complex variables can be treated componentwise.

Take $0=t_0<t_1<\cdots<t_n\le T$ and bounded measurable state
functions $f_0,\ldots,f_n$. For
$F=\prod_{i=0}^n f_i(X_{t_i})$, define
\begin{equation}\label{mr:back}
 g_n=f_n,\qquad
 g_i=f_i P_{t_{i+1}-t_i}g_{i+1}\quad(0\le i<n),\qquad
 C_i=\prod_{j=0}^{i-1}f_j(X_{t_j}).
\end{equation}
For $t_{i-1}\le s<t_i$ the Markov property gives
\[
                \E_sF=C_i(P_{t_i-s}g_i)(X_s).
\]
Only the second factor is differentiated.

\begin{definition}\label{new:pred}
The predictable response of the product $F$ in
\eqref{mr:back} is defined by
\begin{equation}\label{mr:pred}
 R_sF=C_i\,D P_{t_i-s}g_i(X_s),\qquad t_{i-1}<s<t_i,\quad 1\le i\le n.
\end{equation}
Set $R_sF=0$ on $[t_n,T]$ and at the partition times. In
particular $RF=0$ for a function of $X_0$ alone.
\end{definition}

We must check that this prescription is independent of the
product representation. First we verify square integrability.
For $g\in L^2(\nu)$ and $a>0$ recall the identity
\begin{equation}\label{mr:energy}
 2\int_0^a\|DP_u g\|_{L^2(\nu;H)}^2\,\dd u
       =\|g\|_2^2-\|P_a g\|_2^2
\end{equation}
from \eqref{fd:diss}. Thus even at the right endpoint of each
interval the integral in the following lemma is well defined.
To obtain a predictable representative approximate
$(s,h)\mapsto DP_{t_i-s}g_i(h)$ in $L^2(\dd s\,\nu(\dd h);H)$
on $(t_{i-1},t_i)$ by time steps with bounded continuous state
coefficients. Substitution of $X_s$ preserves the squared error
by stationarity, and $C_i$ is bounded and known at $t_{i-1}$.

Return to the product and the functions $g_i$ in
\eqref{mr:back}. On each of the intervals below we use the
continuous version provided by \eqref{ito:terminal}.

\begin{lemma}\label{mr:piece}
For each $1\le i\le n$ and $t_{i-1}\le t\le t_i$,
\[
 \E_t F-\E_{t_{i-1}}F
  =\sqrt2\, C_i\int_{t_{i-1}}^t
                \langle DP_{t_i-s}g_i(X_s),\dd W_s\rangle_H .
\]
\end{lemma}
\begin{proof}
For $t_{i-1}\le t\le t_i$ the Markov property gives
$\E_t F=C_i P_{t_i-t}g_i(X_t)$, with $P_0g_i=g_i$ at the
right endpoint. Apply \eqref{ito:terminal} with terminal time $t_i$
and subtract its values at $t$ and $t_{i-1}$. Multiplication
by the bounded $\mathcal F_{t_{i-1}}$-measurable variable $C_i$
gives the formula.
\end{proof}

\begin{example}
For bounded measurable $f,g$ and $0<u<T$, let $F=f(X_u)g(X_T)$. The two integrands
are
\[
 R_sF=
 \begin{cases}
 D P_{u-s}(f P_{T-u}g)(X_s),&0<s<u,\\
 f(X_u)\,D P_{T-s}g(X_s),&u<s<T .
 \end{cases}
\]
Before $u$ the function $f$ occurs inside the semigroup.
After $u$ its observed value multiplies the gradient. The
calculation requires no commutation of $D$ and $P_t$.
\end{example}

\passage{sub:13-1-2}

For stopping times $0\le\sigma\le\tau\le T$ use
$\E_\sigma=\E[\,\cdot\mid\mathcal F_\sigma]$. Let
$F,G\in L^2(\mathcal F_T)$ and $U\in\mathcal P_T^2(H)$.
\begin{theorem}\label{mr:rep}
Formula \eqref{mr:pred} extends linearly and continuously to a map
$R:L^2(\mathcal F_T)\to\mathcal P_T^2(H)$ with
\begin{align}
 \E_t F&=\E_0 F+\sqrt2\,I_t(RF), \label{mr:mart}\\
 \E|F-\E_0 F|^2&=2\|RF\|_{\mathcal P_T^2}^2,\qquad
 \sqrt2\,R I_T(U)=U .\label{mr:iso}
\end{align}
Moreover,
\begin{align}
 R(\E_\tau F)&={\bf1}_{(0,\tau]} RF,\label{mr:stop}\\
 \E_\sigma[(\E_\tau F-\E_\sigma F)(\E_\tau G-\E_\sigma G)]
 &=2\E_\sigma\int_\sigma^\tau\langle R_sF,R_sG\rangle_H\,\dd s .
 \label{mr:cov}
\end{align}
\end{theorem}
\begin{proof}
Summing Lemma~\ref{mr:piece} gives \eqref{mr:mart} on products
with $\E_0F=g_0(X_0)$. For a finite linear combination take the
same combination of the integrands. The It\^o isometry gives
\[
 2\E\int_0^T\|R_sF\|_H^2\,\dd s=\E|F-\E_0 F|^2\le\E|F|^2 .
\]
In particular a zero combination gives zero integrand, so the
definition is independent of the expression for $F$ and the
partition. Lemma~\ref{mr:raw} yields the unique continuous extension.
Doob's inequality gives convergence of the martingales in $L^2$
of the uniform norm, proving \eqref{mr:mart} simultaneously in $t$
with continuous versions. Taking $F=I_T(U)$ and applying uniqueness
in the It\^o isometry gives the second equality in \eqref{mr:iso}.

By optional sampling,
\[
 \E_t\E_\tau F=\E_{t\wedge\tau}F
       =\E_0F+\sqrt2\,I_t({\bf1}_{(0,\tau]}RF).
\]
Uniqueness gives \eqref{mr:stop}. Polarization of the conditional
isometry \eqref{ito:cond} on $(\sigma,\tau]$ gives
\eqref{mr:cov}.
\end{proof}

In particular $\sqrt2\,R$ is unitary from the orthogonal complement
of $L^2(\mathcal F_0)$ onto the full space of predictable integrands.
The term $\E_0 F$ retains the randomness of the initial welding.

\begin{corollary}\label{new:conditionalvariance}
For $F\in L^2(\mathcal F_T)$ and a stopping time $\sigma\le T$,
\[
 \E_\sigma|F-\E_\sigma F|^2
       =2\E_\sigma\int_\sigma^T |R_sF|_H^2\,\dd s .
\]
In particular $RF=0$ if and only if $F$ is measurable with
respect to the initial state, up to null sets.
\end{corollary}
\begin{proof}
Take $G=F$ and $\tau=T$ in \eqref{mr:cov}, then use
$L^2(\mathcal F_0)=L^2(\sigma(X_0))$.
\end{proof}

\passage{sub:13-1-3}

For $F\in L^1(\mathcal F_T)$ let $M^F_t=\E_tF$. We shall
continue to write $\sqrt2\,RF$ for the local integrand of $M^F$.
A predictable process $U$ is locally square integrable if its
restrictions $\mathbf1_{(0,\tau_n]}U$ belong to
$\mathcal P_T^2(H)$ for stopping times $\tau_n\uparrow T$ with
$\Prob(\tau_n=T)\to1$. We use the same convention for a
localizing sequence of a local martingale on $[0,T]$.
Equality of integrands
means equality $\dd t\,\dd\Prob$-almost everywhere.

\begin{proposition}\label{mr:lp}
Every real local martingale has a continuous version with a
unique locally square integrable integrand $U$ such that
\[
 M_t=M_0+I_t(U).
\]
For $1<p<\infty$ and $F\in L^p(\mathcal F_T)$,
\[
 \left\|\left(\int_0^T\|R_sF\|_H^2\,\dd s\right)^{1/2}\right\|_p
       \asymp_p\|F-\E_0 F\|_p .
\]
No finite family of real continuous local martingales has the
predictable representation property in this filtration.
\end{proposition}
\begin{proof}
For $F\in L^1$ take bounded truncations $F_n$. The weak maximal
inequality gives
\[
 \Prob\left\{\sup_{t\le T}|\E_t(F_n-F_m)|>\epsilon\right\}
 \le \epsilon^{-1}\E|F_n-F_m|.
\]
A subsequence converges uniformly almost surely to a continuous
version of $M^F$, by $L^1$ convergence at each fixed time.
Localizing first to true martingales and then stopping
their continuous increments at absolute level $k$ gives bounded
martingales after subtraction of the initial values. Theorem~\ref{mr:rep}
applies. The integrands agree up to the smaller stopping times
by \eqref{mr:stop}, giving the local representation. The norm
comparison follows from the two martingale square function
inequalities and Doob's $L^p$ inequality applied to
$\E_t(F-\E_0F)$.

If $N$ real local martingales represented all others, collect their
integrands in $N$ rows $U^a_s\in H$. Represent the first $N+1$
Brownian coordinates along orthonormal vectors $e_1,\ldots,e_{N+1}$
of $H$ by these martingales. Associativity and uniqueness of
stochastic integration would give
\[
 e_i\in\operatorname{span}\{U_s^a:1\le a\le N\}
 \quad(1\le i\le N+1)
\]
simultaneously for $\dd s\,\dd\Prob$-almost every $(s,\omega)$.
This contradicts orthonormality.
\end{proof}

\subsection{The Clark--Ocone formula}\label{sec:13-2}
The formula of Section~\ref{sec:13-1} constructs the integrand
by approximation with time cylinders. We now recover it directly
from conditional covariances with short Brownian increments.
When a derivative in the noise exists, its predictable projection
gives the same limit.

\passage{sub:13-2-1}

For $h\in H$ write $W_t(h)=\int_0^t\langle h,\dd W_s\rangle_H$.
For $F\in L^2(\mathcal F_T)$ and $\epsilon>0$ specify $C^\epsilon F$
by its scalar pairings
\begin{equation}\label{mr:quotient}
 \langle C_s^\epsilon F,h\rangle_H
 =\epsilon^{-1}\E_s\big[F(W_{(s+\epsilon)\wedge T}(h)-W_s(h))\big].
\end{equation}
Conditional covariances make sense throughout $L^2(\mathcal F_T)$.
Differentiation of the noise requires a domain, which we now
specify.

Write $\mathcal H_t$ for the completed sigma-field generated by
$X_0$ and $(W_s(h):s\le t,h\in H)$, with the path null
sets adjoined. Then $\mathcal H_t\subset\mathcal F_t$. For
$u\in L^2([0,T];H)$ deterministic put $W(u)=I_T(u)$. Fix a
finite collection $u_1,\ldots,u_d$ of such functions. Write
$\Omega$ for the underlying sample space.

\begin{definition}\label{new:noise}
On finite linear combinations of
\[
 F=a(X_0)\phi(W(u_1),\ldots,W(u_d)),\qquad
 \phi\in C_b^\infty(\R^d),\quad a\ \text{bounded measurable},
\]
define the noise derivative
\[
 D_s^W F
 =a(X_0)\sum_{j=1}^d(\partial_j\phi)(W(u_1),\ldots,W(u_d))u_j(s).
\]
Allowing all such collections, write $\mathbb D_W^{1,2}$ for
the domain of the graph closure of this operator from
$L^2(\mathcal H_T)$ to $L^2([0,T]\times\Omega,\dd s\,\dd\Prob;H)$.
\end{definition}
Closability will follow by Gaussian integration by parts.
For a square integrable process $V$ let $\Pi_{\rm pred} V$ be the orthogonal
projection onto $\mathcal P_T^2(H)$. Thus $\Pi_{\rm pred}V$ is characterized by
\[
 \E\int_r^t\langle(\Pi_{\rm pred}V)_s,h\rangle_H\,\xi\,\dd s
 =\E\int_r^t\langle V_s,h\rangle_H\,\xi\,\dd s
\]
for $0\le r<t\le T$, $h\in H$ and bounded
$\mathcal F_r$-measurable $\xi$.

\passage{sub:13-2-2}

As $W$ is independent of $X_0$, we may integrate by parts in
the Gaussian coordinates conditionally on $X_0$. For deterministic $u$ and smooth noise
tests write
$D_u^W F=\int_0^T\langle D_s^W F,u_s\rangle_H\,\dd s$.

\begin{lemma}\label{mr:gauss}
The operator $D^W$ on the noise tests is closable in
$L^2(\mathcal H_T)$. For
$F\in\mathbb D_W^{1,2}$ and $U\in\mathcal P_T^2(H)$,
\[
 \E[F I_T(U)]=\E\int_0^T
             \langle D_s^W F,U_s\rangle_H\,\dd s .
\]
\end{lemma}
\begin{proof}
For noise tests $F,G$ the finite Gaussian identity gives
\[
 \E[GD_u^W F]=\E[F\{G W(u)-D_u^W G\}].
\]
If $F_n\to0$ in $L^2$ and $D^W F_n\to Y$ in the process space,
then
\[
 \E\int_0^T\langle Y_s,Gu_s\rangle_H\,\dd s
      =\lim_n\E[F_n\{G W(u)-D_u^W G\}]=0 .
\]
The tests are dense in $L^2(\mathcal H_T)$ by conditioning on
finite Gaussian coordinates and smooth approximation. The
products $Gu$ are therefore total in the closed subspace of
$\mathcal H_T$-measurable processes containing $Y$. Hence $Y=0$.
This also proves independence of the expression for a test.

For $U_s=\xi h{\bf1}_{(r,t]}(s)$ with bounded
$\mathcal F_r$-measurable $\xi$, decompose
$W(u_j)=I_r(u_j)+I_T({\bf1}_{(r,T]}u_j)$.
Condition on $\mathcal F_r$. The remaining coordinates and
$W_t(h)-W_r(h)$ are jointly centered Gaussian with cross
covariances $\int_r^t\langle u_j(s),h\rangle_H\,\dd s$.
Conditional Gaussian integration by parts thus gives
\[
 \E_r[F(W_t(h)-W_r(h))]
   =\E_r\int_r^t\langle D_s^W F,h\rangle_H\,\dd s .
\]
Multiply by $\xi$ and take expectations. Approximate first in
the derivative graph and then in the predictable $L^2$ norm.
This argument permits $\xi$ to depend on the full past of $X$.
\end{proof}

\begin{theorem}\label{mr:co}
For each $F\in L^2(\mathcal F_T)$ and $\epsilon>0$ the pairings
in \eqref{mr:quotient} admit a common continuous adapted
representative. As $\epsilon\downarrow0$,
\begin{equation}\label{mr:quot}
 C^\epsilon F\longrightarrow\sqrt2\,RF
       \quad\text{in }\mathcal P_T^2(H).
\end{equation}
For $F\in\mathbb D_W^{1,2}$,
\begin{equation}\label{mr:CO}
 \sqrt2\,RF=\Pi_{\rm pred} D^W F,\qquad
 F=\E_0F+\int_0^T\langle(\Pi_{\rm pred} D^W F)_s,\dd W_s\rangle_H .
\end{equation}
\end{theorem}
\begin{proof}
Write $Z=\sqrt2\,RF$ and extend it by zero beyond $T$.
For each $h\in H$, \eqref{mr:mart} and the conditional
isometry on $(s,(s+\epsilon)\wedge T]$ give
\[
 \E_s[F(W_{(s+\epsilon)\wedge T}(h)-W_s(h))]
 =\E_s\int_s^{s+\epsilon}\langle Z_r,h\rangle_H\,\dd r.
\]
This yields the vector identity
\begin{equation}\label{mr:avg}
 C_s^\epsilon F=\E_s\left[\epsilon^{-1}
                     \int_s^{s+\epsilon} Z_r\,\dd r\right].
\end{equation}
For each $s$ the conditional expectation on the right is
$H$-valued. For fixed $\epsilon$ the unconditioned average $A_s$ inside
the brackets is continuous with $\E\sup_s\|A_s\|_H^2<\infty$.
Let $A^n$ be its piecewise linear interpolation on a dyadic time
grid. Each $\E_s A_s^n$ has a continuous version by continuity
of conditional martingales at the finitely many grid variables.
For vectors this follows by finite-dimensional approximation and
Doob's inequality. Moreover
\[
 \E\sup_s\|\E_s(A_s^n-A_s^l)\|_H^2
 \le4\E\sup_s\|A_s^n-A_s^l\|_H^2\longrightarrow0.
\]
Indeed at each rational $s$ the norm of the conditional
difference is bounded by
$\E_s\sup_u\|A_u^n-A_u^l\|_H$. Apply Doob's inequality and then
continuity. The limit agrees at each fixed $s$ with $\E_s A_s$ by
the $L^2$ convergence of the interpolations.
This constructs one continuous adapted $H$-valued representative.
Its pairings give versions of \eqref{mr:quotient}. For almost every
$s$, $Z_s$ is $\mathcal F_s$-measurable. Hence conditional Jensen
and ordinary Jensen give
\[
 \|C^\epsilon F-Z\|_{\mathcal P_T^2}^2
 \le\frac1\epsilon\int_0^\epsilon
       \E\int_0^T\|Z_{s+r}-Z_s\|_H^2\,\dd s\,\dd r
 \longrightarrow0
\]
by continuity of translations in $L^2$.

Finally \eqref{mr:mart} and Lemma~\ref{mr:gauss} yield
\[
 \sqrt2\,\E\int_0^T\langle R_sF,U_s\rangle_H\,\dd s
 =\E[F I_T(U)]
 =\E\int_0^T\langle D_s^W F,U_s\rangle_H\,\dd s
\]
for every $U\in\mathcal P_T^2(H)$ and $F\in\mathbb D_W^{1,2}$.
This is the defining equation of the projection in
\eqref{mr:CO}.
\end{proof}

\begin{example}
Let $e\in H$ have norm one and $a$ be a bounded measurable
state function. Put $F=a(X_0)(W_T(e)^2-T)$. By cutoff in the
one-dimensional Gaussian law, $D_s^W F=2a(X_0)W_T(e)e$ for
$0<s<T$. Hence
\[
  \sqrt2\,R_sF=2a(X_0)W_s(e)e,\qquad
  F=2a(X_0)\int_0^T W_s(e)\,\dd W_s(e).
\]
The initial factor passes through the predictable projection.
A factor depending on an observation at a positive time cannot
in general be taken outside that projection.
\end{example}

Equation \eqref{mr:CO} is the Clark--Ocone formula with $X_0$
held fixed. Compare the Brownian formula \cite[(1.63)]{N}.
The representation \eqref{mr:mart} took place in the full
filtration. What is lost if only $X_0$ and $W$ are observed?

Let $\Pi_{\mathcal H}$ denote the orthogonal projection
of integrands onto the processes predictable for $(\mathcal H_t)$.
\begin{proposition}\label{mr:sub}
For $F\in L^2(\mathcal F_T)$,
\begin{align}
 \E[F\mid\mathcal H_T]
     &=\E_0F+\sqrt2\,I_T(\Pi_{\mathcal H} RF),\label{mr:small}\\
 \E|F-\E[F\mid\mathcal H_T]|^2
     &=2\|(I-\Pi_{\mathcal H})RF\|_{\mathcal P_T^2}^2 .
\end{align}
In particular $\mathcal H_T=\mathcal F_T$ up to completion if and
only if $\Pi_{\mathcal H} RF=RF$ for every product in
\eqref{mr:back}.
\end{proposition}
\begin{proof}
For a deterministic $u\in L^2([0,T];H)$ put
\[
 Z_t(u)=\exp\left(I_t(u)-\tfrac12\int_0^t\|u_s\|_H^2\,\dd s\right).
\]
As $a$ ranges over bounded measurable functions and $u$ over
deterministic square integrable integrands, the span of
$a(X_0)Z_T(u)$ is dense in $L^2(\mathcal H_T)$.
Indeed the Brownian family is independent of $\mathcal F_0$.
On any finite collection of orthonormal Gaussian coordinates,
orthogonality to the exponential functions makes the Laplace
transform of the Gaussian density times the test zero. This
transform is entire by Cauchy--Schwarz, hence Fourier uniqueness
gives the zero test. Increase the collection along an orthonormal
basis of $L^2([0,T];H)$ and use martingale convergence. Since
\[
 a(X_0)Z_T(u)=a(X_0)+I_T(a(X_0)Z_\cdot(u)u),
\]
the space $L^2(\mathcal H_T)$ is the orthogonal sum of
$L^2(\mathcal F_0)$ and the integrals of
$\mathcal H$-predictable square integrable processes. Project
\eqref{mr:mart} using this decomposition and the It\^o isometry.
For the last assertion use Lemma~\ref{mr:raw} and the closedness
of $L^2(\mathcal H_T)$.
\end{proof}

\subsection{Conditional square functions}\label{sec:13-3}
In this subsection martingales start at zero unless an initial
value is specified. Theorem~\ref{mr:rep} expresses their square functions in terms
of predictable responses. Conditional bounds for these square
functions will control changes of path law. For general
martingale theory see \cite{RY,Kaz}.

\passage{sub:13-3-1}
\label{bm:ch}

Fix $T>0$. For a predictable integrand $u$ let
$A_t(u)=\int_0^t |u_s|_H^2\,\dd s$. We assume $A_T(u)<\infty$
almost surely.

\begin{definition}\label{new:bmo}
For $M=I(u)$ define
\[
 \|M\|_{\mathcal H^p}=\|A_T(u)^{1/2}\|_p\quad(1\le p<\infty),
 \qquad
 \|M\|_{\mathrm{BMO}}^2
 =\sup_{\tau\le T}\|\E_\tau[A_T(u)-A_\tau(u)]\|_\infty .
\]
The supremum is over stopping times. Use only integrands of finite
norm in each space.
\end{definition}
In particular, for $F\in L^2(\mathcal F_T)$
the martingale $M_t=\E_tF-\E_0F$ satisfies
\begin{equation}\label{bm:var}
 \|M\|_{\mathrm{BMO}}^2
  =2\sup_{\tau\le T}\left\|\E_\tau\int_\tau^T |R_sF|^2\,\dd s\right\|_\infty
  =\sup_{\tau\le T}\|\E_\tau|F-\E_\tau F|^2\|_\infty .
\end{equation}
For $F=f(X_T)$ with $f\in L^2(\nu)$, \eqref{ito:terminal}
and uniqueness in \eqref{mr:mart} give $R_sF=DP_{T-s}f(X_s)$.

For $I(v)\in\mathrm{BMO}$ consider the pairing
\[
 \Lambda_v(I(u))=\E\int_0^T\langle u_s,v_s\rangle_H\,\dd s .
\]

\begin{theorem}\label{bm:dual}
The map $I(v)\mapsto\Lambda_v$ is a linear bijection of
$\mathrm{BMO}$ onto $(\mathcal H^1)^*$ and
\[
 \|I(v)\|_{\mathrm{BMO}}\le\|\Lambda_v\|
          \le\sqrt2\|I(v)\|_{\mathrm{BMO}} .
\]
\end{theorem}
\begin{proof}
Let $S_t=(\epsilon+A_t(u))^{1/2}$ and $b=\|I(v)\|_{\mathrm{BMO}}$.
For stopped bounded square functions Fubini and conditioning give
\begin{align*}
 \E\int_0^T S_t\,\dd A_t(v)
 &=S_0\E A_T(v)+\E\int_0^T
           \E_t[A_T(v)-A_t(v)]\,\dd S_t\le b^2\E S_T,\\
 \int_0^T S_t^{-1}\,\dd A_t(u)&=2(S_T-S_0).
\end{align*}
Weighted Cauchy--Schwarz gives
\[
 \E\int_0^T|u_t|_H|v_t|_H\,\dd t
 \le\left(2\E(S_T-S_0)\,\E\int_0^TS_t\,\dd A_t(v)\right)^{1/2}
 \le\sqrt2\,b\,\E S_T .
\]
Stop first at bounded bracket levels. The BMO norm cannot
increase under stopping. Monotone convergence and then
$\epsilon\downarrow0$ give the upper bound. 
Conversely, if $\Lambda\in(\mathcal H^1)^*$, then
\[
 |\Lambda(I(u))|\le\|\Lambda\|\,\E A_T(u)^{1/2}
                  \le\|\Lambda\|\|u\|_{\mathcal P_T^2}.
\]
Write $v\in\mathcal P_T^2(H)$ for the Riesz representative of
this restriction.
For $B\in\mathcal F_\tau$ test with
$u={\bf1}_B{\bf1}_{(\tau,T]}v$ to obtain
\[
 \E[{\bf1}_B(A_T(v)-A_\tau(v))]
 \le\|\Lambda\|\Prob(B)^{1/2}
      \big(\E[{\bf1}_B(A_T(v)-A_\tau(v))]\big)^{1/2}.
\]
Hence $\E_\tau[A_T(v)-A_\tau(v)]\le\|\Lambda\|^2$ almost
surely. Stopping $A(u)$ at increasing levels gives density
in $\mathcal H^1$ by dominated convergence, so $\Lambda=\Lambda_v$.
Uniqueness follows from the Riesz representation.
\end{proof}

For $1\le p<\infty$ and $\sigma\le\tau\le T$,
the conditional maximal inequality gives
\[
 \E_\sigma\sup_{\sigma\le t\le\tau}|I_t(u)-I_\sigma(u)|^p
 \asymp_p \E_\sigma (A_\tau(u)-A_\sigma(u))^{p/2}.
\]
Indeed apply the ordinary inequalities to the integrand
$\mathbf1_B\mathbf1_{(\sigma,\tau]}u$, $B\in\mathcal F_\sigma$.
If $K_s$ is a predictable operator on $H$ with $\|K_s\|\le1$,
$u\mapsto Ku$ contracts both square function norms. For $1<p<\infty$
the transform $F\mapsto\sqrt2 I_T(K RF)$ is bounded on $L^p$
with norm depending only on $p$, by Proposition~\ref{mr:lp}.
These bounds hold uniformly for projections onto any family of
Fourier modes.

\passage{sub:13-3-2}

For $M=I(u)$ set $M^*=\sup_{t\le T}|M_t|$ and $S=A_T(u)^{1/2}$.
The same square function defines a quasi-norm for $0<p<1$.
In the expressions below we use $0\log^+0=0$. For
$F\in L^1(\mathcal F_T)$ use the local representation of
Proposition~\ref{mr:lp} to write $M_t=\E_t F-\E_0F$.

\begin{proposition}\label{bm:hp}
For every continuous local martingale $M=I(u)$ and $p>0$,
\[
 \|M^*\|_p\asymp_p\|S\|_p .
\]
If $M_t=\E_t F-\E_0F$ with $F\in L^1(\mathcal F_T)$, then
\begin{align}
 \sup_{\lambda>0}\lambda\Prob(S>\lambda)&\le 2\|F-\E_0F\|_1 ,
                         \label{bm:weak}\\
 \|S\|_1&\le C\left(d+\E\left[|F-\E_0F|
            \log^+\!\left(|F-\E_0F|/d\right)\right]\right)
                     \qquad(d>0). \label{bm:llog}
\end{align}
\end{proposition}
\begin{proof}
For $\lambda>0$, $\beta>1$ and $0<\epsilon<1$, stop first
when $|M|$ reaches $\lambda$. Stop the subsequent martingale
increment when its bracket reaches $\epsilon^2\lambda^2$.
The squared maximal probability bound gives
\[
 \Prob(M^*>\beta\lambda,\ S\le\epsilon\lambda)
 \le \frac{\epsilon^2}{(\beta-1)^2}\Prob(M^*\ge\lambda).
\]
For the reverse bound stop when the square function first reaches
$\lambda$. Stop the increment at absolute level $2\epsilon\lambda$.
Its expected bracket is bounded by
$4\epsilon^2\lambda^2\Prob(S\ge\lambda)$, whence
\[
 \Prob(S>\beta\lambda,\ M^*<\epsilon\lambda)
 \le\frac{4\epsilon^2}{\beta^2-1}\Prob(S\ge\lambda).
\]
All stops are capped at $T$. For the first inequality one may
use a bracket threshold slightly larger than $\epsilon^2\lambda^2$
and take a limit. Add the omitted tail in each bound, multiply
by $p\lambda^{p-1}$ and integrate, first stopping $M$ when
either $|M|$ or the square function reaches $n$. With $\beta=2$
the resulting bounds are
\begin{align*}
 (2^{-p}-\epsilon^2)\E(M^*)^p&\le\epsilon^{-p}\E S^p,\\
 (2^{-p}-4\epsilon^2/3)\E S^p&\le\epsilon^{-p}\E(M^*)^p.
\end{align*}
Choose $4\epsilon^2/3<2^{-p-1}$ and let $n\to\infty$.

Now let $G=F-\E_0F$ and stop $M$ at absolute level $\lambda$,
at time $\sigma$. Then
\[
 \lambda\Prob(M^*\ge\lambda)\le\E|G|,\qquad
 \E A_\sigma(u)=\E M_\sigma^2\le\lambda\E|G|.
\]
It follows that
\[
 \Prob(S>\lambda)\le\Prob(M^*\ge\lambda)
                     +\lambda^{-2}\E A_\sigma(u)
                 \le 2\lambda^{-1}\E|G| .
\]
The first bound refines to
$\lambda\Prob(M^*\ge\lambda)\le
2\E[|G|{\bf1}_{\{|G|\ge\lambda/2\}}]$ by conditioning at $\sigma$.
Integrate from $2d$ to infinity and use the norm comparison.
\end{proof}

\passage{sub:13-3-3}

For real $f\in L^2(\nu)$ set $F=f(X_T)$, $M_t=\E_tF-\E_0F$ and
$V_s f=P_s(f^2)-(P_s f)^2$ for $0\le s\le T$.
\begin{proposition}\label{bm:heat}
\[
 \|M\|_{\mathrm{BMO}}^2
  =\sup_{0<s\le T}\|V_s f\|_\infty
  =2\sup_{0<s\le T}
    \left\|\int_0^s P_r |DP_{s-r}f|^2\,\dd r\right\|_\infty .
\]
\end{proposition}
\begin{proof}
At a deterministic time $t$ the conditional variance is
$V_{T-t} f(X_t)$ by the Markov property. Stationarity gives
the lower bound for the BMO norm. Both conditional expectation
martingales of $F^2$ and $F$ have continuous versions by
Proposition~\ref{mr:lp}. A bound on a countable dense set of
times is therefore simultaneous, and optional sampling gives
the reverse inequality. To get the integral, use \eqref{bm:var}
at $t=T-s$, condition under the time integral and apply the
Markov property again. Integrability follows from
$2\int_0^s\|DP_r f\|_2^2\,\dd r=\|f\|_2^2-\|P_sf\|_2^2$.
\end{proof}

In particular, if $a\le f\le b$, then
$\|M\|_{\mathrm{BMO}}\le(b-a)/2$. Indeed,
$V_s f\le P_s[(f-(a+b)/2)^2]$. This estimate is independent of
the number of marks on which $f$ depends.

\subsection{Exponentials and parameter integrals}\label{sec:13-4}
The conditional bound on future quadratic variation has
two uses. It controls moments of a stochastic exponential, and
it permits us to compare the square function norms before and
after a change of probability. We first study the exponential
and then return to linear operations on the integrand.

\passage{sub:13-4-1}

Let $b=\|I(v)\|_{\mathrm{BMO}}<\infty$ and put
\[
 Z_t=\exp\{I_t(v)-A_t(v)/2\},\qquad
 r=1+e^{-2b^2}/4.
\]

Write $\dd Q=Z_T\,\dd\Prob$ once $\E Z_T=1$ has been proved.
For $h\in H$ put
\[
 W_t^Q(h)=W_t(h)-\int_0^t\langle v_s,h\rangle_H\,\dd s ,
 \qquad I_t^Q(u)=\int_0^t\langle u_s,\dd W_s^Q\rangle_H.
\]

\begin{theorem}\label{bm:exp}
The process $Z$ is a uniformly integrable martingale. For all
stopping times $\sigma\le\tau\le T$,
\begin{equation}\label{bm:rh}
 \E_\sigma[(Z_\tau/Z_\sigma)^r]\le2.
\end{equation}
Under $Q$, $X_0$ has law $\nu$ and $W^Q$ is a cylindrical
Brownian motion. For predictable $u$ with $A_T(u)<\infty$
almost surely,
\[
 \|I^Q(u)\|_{\mathrm{BMO}(Q)}
 \asymp_b \|I(u)\|_{\mathrm{BMO}(\Prob)} .
\]
\end{theorem}
\begin{proof}
\emph{Conditional moments.} If $\|I(u)\|_{\mathrm{BMO}}=d<\infty$,
then
\begin{equation}\label{bm:factorial}
 \E_\sigma(A_T(u)-A_\sigma(u))^j\le j!\,d^{2j}\quad(j\ge1).
\end{equation}
Indeed, for bounded brackets and $j\ge2$, conditional Fubini gives
\[
 \E_\sigma(A_T(u)-A_\sigma(u))^j
 =j\E_\sigma\int_\sigma^T
       \E_s[(A_T(u)-A_s(u))^{j-1}]\,\dd A_s(u)
 \le j!d^{2j}
\]
by induction. Stop at increasing bracket levels and apply
monotone convergence.

\emph{The exponential.} Set $B_t=\E_t A_T(v)-A_t(v)$. By \eqref{bm:factorial} and
Theorem~\ref{mr:rep}, $\dd B=\langle w,\dd W\rangle-\dd A(v)$,
and $0\le B\le b^2$ simultaneously by continuity.

To bound the conditional moment it suffices to find a function
$1\le\psi\le2$ on $[0,b^2]$ such that $Z^r\psi(B)$ is a
supermartingale. For $\psi(x)=2-e^{-2x}$ its drift divided by
$Z^r$ is
\[
 \left(\tfrac{r(r-1)}2\psi-\psi'\right)|v|^2
    +r\psi'\langle v,w\rangle+\tfrac12\psi'' |w|^2
 \le \big(r(r-1)-(2-r^2/2)e^{-2B}\big)|v|^2\le0.
\]
Indeed $r\psi'\langle v,w\rangle+\psi''|w|^2/2
=e^{-2B}(r^2|v|^2/2-2|w-rv/2|^2)$. For the last inequality use $r\le5/4$, $r-1=e^{-2b^2}/4$ and $B\le b^2$.
Since
$1\le\psi\le2$, positivity, localization and
optional sampling give \eqref{bm:rh}. The same bound at localizing
stops gives uniform integrability of the stopped exponentials,
so $Z$ is a true martingale. Apply Girsanov to each finite
projection. The initial assertion follows from $\E_0 Z_T=1$.

\emph{Change of probability.} Let $j$ be an integer at least $r/(r-1)$. Conditional H\"older
and \eqref{bm:factorial} give
\[
 \E_\sigma^Q[A_T(u)-A_\sigma(u)]
 \le 2^{1/r}(j!)^{1/j}d^2 .
\]
In particular $-v$ has bounded BMO norm under $Q$. The reciprocal
density is the stochastic exponential of $-I^Q(v)$. For any integrable $Q$-martingale $Y$ on $[0,T]$,
$ZY$ is a $\Prob$-martingale. By Proposition~\ref{mr:lp}
write $\dd(ZY)=\langle a,\dd W\rangle_H$. The quotient rule
after stopping $Z$ away from zero gives
\[
 \dd Y=\langle a/Z-Yv,\dd W^Q\rangle_H .
\]
In particular the conditional martingales needed for the
preceding argument are continuous and represented under $Q$.
Apply that argument to the reciprocal density to obtain the
reverse bound, with constants depending only on $b$.
\end{proof}

For $f\in\Dom A$ the formula along $X$ under $Q$ is consequently
\[
 \dd f(X_t)
   =\sqrt2\langle Df(X_t),\dd W_t^Q\rangle_H+
     \big(Lf(X_t)+\sqrt2\langle Df(X_t),v_t\rangle_H\big)\,\dd t .
\]
All integrals are defined locally by equivalence and
Cauchy--Schwarz. For $v=\sqrt2 RF$ with $F$ bounded,
\eqref{bm:var} gives $b\le\|F\|_\infty$.

\passage{sub:13-4-2}

Let $(S,\mu)$ be sigma finite, $1\le p<\infty$, and let
$a\mapsto u(a)$ be strongly measurable into predictable integrands
with the $\mathcal H^p$ norm. We use Bochner integrals.

\begin{proposition}\label{bm:fubini}
If $\int_S\|I(u(a))\|_{\mathcal H^p}\,\mu(\dd a)<\infty$, then
\[
 I_\cdot\left(\int_Su(a)\,\mu(\dd a)\right)
       =\int_S I_\cdot(u(a))\,\mu(\dd a)
                  \quad\text{in }L^p(\Prob;C[0,T]).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{bm:hp} the integral map is bounded from the
space of predictable fields in $L^p(\Prob;L^2(0,T;H))$ to
$L^p(\Prob;C[0,T])$, including at $p=1$. It therefore commutes
with Bochner integration.
\end{proof}
The same argument for $1<p<\infty$ and Proposition~\ref{mr:lp}
give $R\int F(a)\,\mu(\dd a)=\int RF(a)\,\mu(\dd a)$ whenever
the family is integrable in the $L^p(\mathcal F_T)$ norm.

\subsection{Optimal stopping}\label{sec:13-5}
A terminal observation has integrand $\sqrt2 RF$. For an observation
available throughout an interval, the decision to stop adds a
predictable compensator. On the contact set the original response
determines the integrand directly.

\passage{sub:13-5-1}
\label{os:ch}

Let $T>0$ and let $G$ be a continuous adapted real reward with
\[
 G_t=G_0+I_t(u)+\int_0^t b_s\,\dd s,\qquad
 G_0\in L^2(\mathcal F_0),\quad u\in\mathcal P_T^2(H),\qquad
 \E\int_0^T b_s^2\,\dd s<\infty ,
\]
where $b$ is predictable. For a stopping time $\sigma\le T$ write
$\mathcal T_{\sigma,T}$ for stopping times between $\sigma$ and $T$
and put $b^-=\max(-b,0)$. The value at $\sigma$ is the
essential supremum of $\E_\sigma G_\tau$ over
$\tau\in\mathcal T_{\sigma,T}$. We look for a continuous
version $S$ and predictable coefficients $v\in\mathcal P_T^2(H)$
and $k\in L^2(\dd t\,\dd\Prob)$ in its decomposition.
Write $\tau_\sigma=\inf\{t\in[\sigma,T]:S_t=G_t\}\wedge T$
for the first contact after or at $\sigma$, taking
$\inf\varnothing=\infty$.

\passage{sub:13-5-2}

For a dyadic partition $t_i=ih$, $h=T2^{-n}$, set $s_{2^n}=G_T$,
\[
 s_i=\max\{G_{t_i},\E_{t_i}s_{i+1}\},\qquad
 k_s^n=h^{-1}(s_i-\E_{t_i}s_{i+1}) \quad(t_i<s\le t_{i+1}).
\]
Backward induction gives the optimal value over grid stopping
times from $t_i$. Waiting until the first grid contact realizes
the maximum. Moreover,
\[
 0\le k_s^n\le h^{-1}\E_{t_i}\int_{t_i}^{t_{i+1}} b_r^-\,\dd r,
 \quad (s_i-G_{t_i})k_s^n=0,\qquad
 \E\int_0^T(k_s^n)^2\,\dd s\le \E\int_0^T (b_s^-)^2\,\dd s.
\]
Indeed
\[
 hk_s^n=(G_{t_i}-\E_{t_i}s_{i+1})^+
      \le \left(-\E_{t_i}\int_{t_i}^{t_{i+1}}b_r\,\dd r\right)^+.
\]
The maximum gives the contact identity and conditional Jensen
gives the squared norm bound.

For a weak limit point $k$ of $(k^n)$ in predictable $L^2$
define the candidate value process by
\[
 S_t=\E_t\left(G_T+\int_0^T k_s\,\dd s\right)-\int_0^t k_s\,\dd s.
\]

\begin{lemma}\label{os:lim}
A weakly convergent subsequence exists. For each such limit
$S$ has a continuous version with $\E\sup_{t\le T}|S_t|^2<\infty$
and $S\ge G$. Moreover,
\[
 0\le k\le b^-,\qquad (S-G)k=0
 \quad\dd t\,\dd\Prob\text{-almost everywhere}.
\]
\end{lemma}
\begin{proof}
The $L^2$ bound yields a weakly convergent subsequence.
The upper bound on $k^n$ is the orthogonal projection of $b^-$
onto the predictable grid fields. These projections converge strongly
to $b^-$ by density of simple predictable fields and refinement, giving
the weak bounds. Martingale continuity and the maximal inequality give
the asserted version. At each fixed dyadic $t=t_i$ one has
\[
 s_i=\E_t\left(G_T+\int_t^T k_s^n\,\dd s\right)
          \rightharpoonup S_t
\]
along the subsequence. The values increase under refinement and are bounded
in modulus by $\E_t\sup_{r\le T}|G_r|$. They therefore converge
strongly to $S_t$. This also proves $S\ge G$ by continuity.
Rounding every finer optimal time upwards to the coarser grid gives
\[
 0\le S_{t_i}-s_i\le \E_{t_i}\omega_G(h),\qquad
 \omega_G(h)=\sup_{|t-r|\le h}|G_t-G_r|.
\]
Since $\|\omega_G(h)\|_2\to0$, the step functions with values
$s_i-G_{t_i}$ converge strongly to $S-G$ in $L^2(\dd t\,\dd\Prob)$. Indeed their squared error is at most
\[
 3T\,\E\big[2\omega_G(h)^2+\omega_S(h)^2\big],
 \qquad \omega_S(h)=\sup_{|t-r|\le h}|S_t-S_r|,
\]
by conditional Jensen and comparison at the left endpoints.
Pair with $k^n$ to get $\E\int_0^T(S_s-G_s)k_s\,\dd s=0$.
\end{proof}

\begin{theorem}\label{os:main}
The value process has a unique continuous version $S$ with
unique predictable coefficients $v,k$ in the stated spaces. For every
stopping time $\sigma\le T$,
\begin{align}
 S_\sigma&=\operatorname*{ess\,sup}_{\tau\in\mathcal T_{\sigma,T}}
                     \E_\sigma G_\tau
          =\E_\sigma G_{\tau_\sigma},\label{os:value}\\
 S_t&=S_0+I_t(v)-\int_0^t k_s\,\dd s,\qquad
 v=\sqrt2 R\left(G_T+\int_0^T k_s\,\dd s\right),\label{os:dm}\\
 0&\le k\le{\bf1}_{\{S=G\}} b^-,\qquad
 {\bf1}_{\{S=G\}}v={\bf1}_{\{S=G\}}u
                   \quad\dd t\,\dd\Prob\text{-a.e.}
 \label{os:contact}
\end{align}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{mr:rep} to $G_T+\int_0^T k_s\,\dd s$,
where $k$ is any weak limit from Lemma~\ref{os:lim}.
This gives \eqref{os:dm}. Since $S_T=G_T$ and both processes
are continuous and adapted, $\tau_\sigma$ is a stopping time
and $S_{\tau_\sigma}=G_{\tau_\sigma}$ almost surely.
Since $S\ge G$ and $k$ vanishes before first contact, optional
sampling gives, for $\tau\in\mathcal T_{\sigma,T}$,
\[
 \E_\sigma G_\tau\le\E_\sigma S_\tau\le S_\sigma
       =\E_\sigma S_{\tau_\sigma}=\E_\sigma G_{\tau_\sigma}.
\]
This proves uniqueness
first at deterministic times and then up to indistinguishability.
The continuous martingale and finite variation terms are unique.
Put $Y=S-G\ge0$ and denote its right local time at $a$ by
$\ell_t^a(Y)$, normalized as in Tanaka's formula for the
positive part. The occupation density formula gives
\[
 \int_0^T{\bf1}_{\{Y_s=0\}}|v_s-u_s|_H^2\,\dd s
 =\int_{\R}{\bf1}_{\{0\}}(a)\ell_T^a(Y)\,\dd a=0 .
\]
Subtract the right Tanaka formula for $Y^+$ from the decomposition
of $Y$ to obtain the finer identity
\[
 k_s\,\dd s+\tfrac12\dd_s\ell_s^0(Y)
      =-{\bf1}_{\{S_s=G_s\}} b_s\,\dd s.
\]
This proves \eqref{os:contact}.
\end{proof}

For $f\in\Dom A$ take the continuous version of $G_t=f(X_t)$
given by \eqref{ito:state}. The hypotheses hold by stationarity.
The choice of version matters at stopping times, since a set
of zero stationary measure can be hit with positive probability.
On contact
$v_s=\sqrt2 Df(X_s)$, and $k_s\le(Af)^+(X_s)$ for $\dd s\,\dd\Prob$-almost every $(s,\omega)$.
Moreover the discrete state values are obtained by iterating
$g\mapsto f\vee P_hg$ backwards from $f$. At a fixed dyadic time
these values converge in $L^2(\nu)$, since evaluation at that
time is an isometry. The bound by $\E_{t_i}\omega_G(h)$ quantifies
the error of stopping on the grid.

\begin{example}
If $b\ge0$, then $G$ is a submartingale and
$S_t=\E_tG_T$. In this case $k=0$ and $v=\sqrt2\,RG_T$.
If $b\le0$, immediate stopping is optimal. Now $S=G$, $v=u$
and $k=-b$. The two cases follow from optional sampling and
uniqueness of the semimartingale decomposition.
\end{example}

The response in \eqref{os:dm} uses every observation of the
welding up to the present time. If only a finite set of inverse
points is visible, even the drift of an observed point must be
estimated from the past. This is the filtering problem of the
next section.
\section{Filtering}\label{ch:14}

Suppose that we observe the positions of a finite number of
inverse marks. Their present values determine the rates of
quadratic covariation. How much of the past is needed to predict
the drift? We shall compare the law of the observed paths with
laws having the same initial distribution and covariance, and
drift depending only on the present positions. Even for a
single mark the least relative entropy in this class is
strictly positive.

\subsection{Filtering of inverse points}\label{sec:14-1}
For one observed angle the instantaneous variance is one.
Subtracting the drift in the full filtration would give a Brownian
motion, but the drift need not be observable. We first construct
a Brownian motion from the observations alone.

\passage{sub:14-1-1}

\label{ch:innovations}\label{bk:25}

Fix $T>0$ and distinct deterministic labels $z_1,\ldots,z_m$.
Write $Q_z(h)=(h^{-1}(z_i))_{i=1}^m$, $Y_t=Q_z(X_t)$ and
$\mathcal Y_t$ for the completed right-continuous filtration of $Y$
on $[0,T]$, taking the completed observation sigma-field at $T$.
Use continuous lifts $\Theta$ of $Y$, with initial components in
$[0,2\pi)$. Let $\Omega_z\subset\T^m$ denote the open chamber of
distinct configurations in the cyclic order of the labels. On it
define
\[
 \begin{aligned}
 (C(y)v)_i&=-\sqrt2\,v(y_i),& G(y)_{ij}&=K(y_i-y_j),\\
 S(y)&=(2G(y))^{1/2},& U(y)&=S(y)^{-1}C(y)
 \end{aligned}
\]
for $v\in H$, with the positive square root. Here
$K(t)=2\sum_{n\ge2}\cos(nt)/(n^3-n)$.
By the covariance calculation of Section~\ref{sec:8-1},
$CC^*=2G>0$ and $UU^*=I_m$. The mark equation of Section~\ref{sec:12-2}
takes the form
\begin{equation}\label{in:mark}
 \dd\Theta_t=b_t\,\dd t+C(Y_t)\,\dd W_t,\qquad
 b_t=(B(X_t,Y_{t,i}))_{i=1}^m .
\end{equation}
In addition to boundedness, \cite[Proposition 3.5]{D} gives, with
$d$ denoting angular distance,
\begin{equation}\label{in:mod}
 |b_{t,i}-b_{t,j}|\le C_\kappa r\log(e/r),
 \qquad r=d(Y_{t,i},Y_{t,j})\le1,\quad i\ne j .
\end{equation}

For an integrable process $V$ let $\widehat V$ denote conditional
expectation on the $\mathcal Y$-predictable sigma-field under
$\dd t\,\dd\Prob$ on $[0,T]$. In particular
$\widehat f_t$ in a process integrand denotes the projection of
$f(X_t)$. Put $N_t^\Theta=\Theta_t-\Theta_0-\int_0^t\widehat b_s\,\dd s$.
For $r<t$ and a bounded $\mathcal Y_r$-measurable variable $A$,
$\mathcal Y_r\subset\mathcal F_r$ by right continuity, and
\[
 \E[A(N_t^\Theta-N_r^\Theta)]
       =\E\int_r^t A(b_s-\widehat b_s)\,\dd s=0.
\]
Thus $N^\Theta$ is a continuous observation martingale. Its
quadratic covariation matrix, computed from \eqref{in:mark},
is $\int_0^t S(Y_s)^2\,\dd s$. Define
\begin{equation}\label{in:innov}
 I_t=\int_0^t S(Y_s)^{-1}(\dd\Theta_s-\widehat b_s\,\dd s).
\end{equation}
In this subsection $I$ denotes the innovation process. The
inverses in this integral can be localized on compact subsets
of $\Omega_z$, since
$Y([0,T])\subset\Omega_z$ is compact almost surely. It follows
that $\langle I^i,I^j\rangle_t=t\mathbf1_{\{i=j\}}$, so $I$ is
Brownian by L\'evy's characterization. It remains to show that
$I$ represents every observation martingale.

For $f\in\Dom L$ put
\[
 \pi_t(f)=\E[f(X_t)\mid\mathcal Y_t],\qquad
 k_t(f)=\sqrt2\,U(Y_t)\widehat{Df}_t+
 S(Y_t)^{-1}\big(\widehat{fb}_t-\widehat f_t\,\widehat b_t\big),
\]
where $\widehat{fb}$ is the projection of $f(X_t)b_t$.
Here $L=-A$. The first summand in $k(f)$ comes from the
common Brownian motion in the state and observation equations.
The second is a conditional covariance with the unobserved drift.
Let $L^2_{\rm pred}(\dd t\,\dd\Prob;\R^m)$ refer to the
observation filtration.

Near a collision $S^{-1}$ can be large. We identify $k(f)$
first on compact subsets of the chamber and then use the
isometry of the stochastic integral. We follow the innovation
argument of \cite{FKK}.

\passage{sub:14-1-2}

Call a vector field $a:\Omega_z\to\R^m$ admissible if it is bounded,
locally Lipschitz and satisfies
\begin{equation}\label{in:admissible}
 |a_i(y)-a_j(y)|\le C_a r\log(e/r),
 \qquad r=d(y_i,y_j)\le1,\qquad i\ne j .
\end{equation}
For $m=1$ there is no spacing condition. Write $\mu$ for the law
of $Y$ on $[0,T]$ and $\mu_z$ for the law of $Y_0$. Given such $a$,
let $\mu^a$ be the law with the same initial distribution and
lifted equation
\begin{equation}\label{in:ref}
 \dd\Theta^a_t=a(Y_t^a)\,\dd t+S(Y_t^a)\,\dd J_t,\qquad
 Y_t^a=\Theta_t^a\bmod 2\pi ,
\end{equation}
where $J$ is a standard $m$-dimensional Brownian motion independent
of $Y_0^a$.

Define the function $\Psi$ and the differential operator
$L^a$ on $\Omega_z$ by
\[
 \Psi(y)=\sum_{i<j}\phi(y_i-y_j),\qquad
 \phi(u)=-\log|\sin(u/2)|,\qquad
 L^a=a\cdot\nabla+\sum_{i,j}G_{ij}\partial_i\partial_j .
\]
The empty sum is zero. For a process starting at $y\in\Omega_z$
write $\Prob_y,\E_y$ for probability and expectation and let $\tau_n^a=\inf\{t:\Psi(Y_t^a)\ge n\}$, where
$\inf\varnothing=\infty$.

\begin{lemma}\label{in:nohit}
For each $y\in\Omega_z$, \eqref{in:ref} has a pathwise unique
global strong solution. For every $T>0$,
\[
 \Prob_y(\tau_n^a\le T)\le
      \frac{1+\Psi(y)}{1+n}e^{CT},\qquad
 \Prob_y(Y_s^a\in\Omega_z\text{ for all }s\le T)=1 .
\]
\end{lemma}
\begin{proof}
Since $K$ is smooth off $0\bmod 2\pi$ and $G$ is positive
definite on $\Omega_z$, the matrix $S$ is smooth there. The
lifted equations have locally Lipschitz coefficients and admit
a unique strong solution up to the increasing limit of the
exit times.

For a single pair the drift of the summand is
\[
 (a_i-a_j)\phi'(y_i-y_j)
 +2(K(0)-K(y_i-y_j))\phi''(y_i-y_j).
\]
Near zero, $|\phi'|\le C/r$, $|\phi''|\le C/r^2$ and
$K(0)-K(r)\le Cr^2\log(e/r)$ by Section~\ref{sec:8-1}.
Hence $L^a\Psi\le C(1+\Psi)$ by \eqref{in:admissible}. It\^o's formula and Gronwall's inequality give
\[
 (1+n)\Prob_y\{\tau_n^a\le T\}
 \le \E_y[1+\Psi(Y_{T\wedge\tau_n^a}^a)]
 \le (1+\Psi(y))e^{CT}.
\]
The sublevel sets are compact in the chamber and the lifted
coefficients are bounded. This proves global existence, including
for arbitrary initial laws by integration of the exit probabilities
bounded by one. For a single point take $\Psi=0$.
\end{proof}

The preceding exit estimate allows us to remove the stops in a
change of probability without imposing a moment bound on the
inverse covariance. For admissible $a$ put
$\theta_t^a=S(Y_t)^{-1}(\widehat b_t-a(Y_t))$.
\begin{lemma}\label{in:equiv}
The laws $\mu^a$ and $\mu$ are equivalent. The density process
of $\mu^a$ with respect to $\mu$ is
\begin{equation}\label{in:exp}
 Z_t^a=\exp\left(-\int_0^t(\theta_s^a)^\top\,\dd I_s
                     -\tfrac12\int_0^t|\theta_s^a|^2\,\dd s\right).
\end{equation}
\end{lemma}
\begin{proof}
The innovation in \eqref{in:innov} is Brownian and the exit
times from the sublevel sets of $\Psi$ are observable.
Write $\tau_n=\inf\{t:\Psi(Y_t)\ge n\}$ with the convention
$\inf\varnothing=\infty$. On $[0,\tau_n)$, $S^{-1}$ is bounded
by a deterministic constant depending on $n$. The exponential
stopped at $\tau_n$ has expectation one by boundedness of the
stopped integrand. Under this change of measure
$I+\int_0^{\cdot\wedge\tau_n}\theta_s^a\,\dd s$ is Brownian,
and $Y_0$ has its original law by conditioning at zero.
Lemma~\ref{in:nohit} identifies the law up to exit with
that of \eqref{in:ref} stopped at the same level. Thus for every bounded nonnegative measurable
path function $F$,
\[
 \E[Z_T^a F(Y){\bf1}_{\{\tau_n>T\}}]
 =\int F(y){\bf1}_{\{\sup_{t\le T}\Psi(y_t)<n\}}\,\mu^a(\dd y).
\]
If the initial point lies outside the open sublevel set, both
exit times equal zero. Letting $n\to\infty$ proves the density assertion by
Lemma~\ref{in:nohit} and continuity of the original paths.
In particular $\E Z_T^a=1$, so the positive local martingale
$Z^a$ is a martingale. It is strictly positive since the path stays
on a compact subset of the chamber. The density is
$\mathcal Y_T$-measurable on the observation path space.
\end{proof}

We next compute the coefficient of the innovation in a
conditional expectation. Let $V$ be a real process with
\[
 \dd V_t=\alpha_t\,\dd t+\langle Z_t,\dd W_t\rangle_H,\qquad
 V_0\in L^2(\mathcal F_0),\qquad
 \E\int_0^T(|\alpha_t|^2+\|Z_t\|_H^2)\,\dd t<\infty .
\]
Assume the coefficients are predictable. Define
\[
 N_t=\E[V_t\mid\mathcal Y_t]-\int_0^t\widehat\alpha_s\,\dd s .
\]
For $r<t$, testing $N_t-N_r$ against bounded
$\mathcal Y_r$-measurable variables gives zero by the defining
property of the projection. Thus $N$ is a square integrable
$\mathcal Y$-martingale.

\begin{lemma}\label{in:gain}
If $N_t=N_0+\int_0^t\xi_s^\top\,\dd I_s$ with $\xi$ square
integrable and predictable in the observation filtration, then
$\dd t\,\dd\Prob$-almost everywhere,
\begin{equation}\label{in:project}
 \xi_t=U(Y_t)\widehat Z_t+
 S(Y_t)^{-1}\big(\widehat{Vb}_t-\widehat V_t\,\widehat b_t\big).
\end{equation}
\end{lemma}
\begin{proof}
Use a bounded $\mathcal Y$-predictable column $v$ supported up to
$\tau_n$. Put $H_t^v=\int_0^t v_s^\top\,\dd I_s$.
In the full filtration,
\[
 \dd H_t^v=v_t^\top U(Y_t)\,\dd W_t+
       v_t^\top S(Y_t)^{-1}(b_t-\widehat b_t)\,\dd t .
\]
The full-filtration decomposition follows from the equality of
stochastic integrals for predictable steps and approximation up
to $\tau_n$, where all coefficients are bounded. The projection
property and the martingale property of $H^v$ give
\begin{align*}
 \E\int_0^T v_s^\top\xi_s\,\dd s
 &=\E[N_T H_T^v]
   =\E[V_T H_T^v]-\E\int_0^T\alpha_s H_s^v\,\dd s \\
 &=\E\int_0^T v_s^\top
   \big[U(Y_s)Z_s+V_s S(Y_s)^{-1}(b_s-\widehat b_s)\big]\,\dd s .
\end{align*}
The last equality uses the product rule. The stochastic terms
have integrable maximal functions by the Burkholder--Davis--Gundy
inequality at exponent one, Cauchy--Schwarz and
$\E\sup_{t\le T}(|V_t|^2+|H_t^v|^2)<\infty$.
Project the bracketed integrand in $\dd s\,\dd\Prob$. The
matrix factors $U(Y_s)$ and $S(Y_s)^{-1}$ are observable, and
\[
 \widehat{V(b-\widehat b)}=\widehat{Vb}-\widehat V\,\widehat b .
\]
Arbitrariness of $v$ identifies $\xi$ on each stopped interval.
These intervals exhaust $[0,T]$ almost surely, which proves
\eqref{in:project}.
\end{proof}

\passage{sub:14-1-3}

\begin{theorem}\label{in:filter}
The innovation $I$ is an $m$-dimensional Brownian motion for
$(\mathcal Y_t)$ and $\mathcal Y_0=\sigma(Y_0)$ up to completion.
Every square integrable $\mathcal Y$-martingale $M$ has a unique
integrand $\xi\in L^2_{\rm pred}(\dd t\,\dd\Prob;\R^m)$ such that
\begin{equation}\label{in:rep}
 M_t=M_0+\int_0^t \xi_s^\top\,\dd I_s .
\end{equation}
For $f\in\Dom L$, $k(f)$ is square integrable and
\begin{equation}\label{in:ks}
 \pi_t(f)=\pi_0(f)+\int_0^t\widehat{Lf}_s\,\dd s
                   +\int_0^t k_s(f)^\top\,\dd I_s .
\end{equation}
\end{theorem}
\begin{proof}
Take $a=0$ in Lemma~\ref{in:equiv}, put $\theta=\theta^0$ and
$\dd\mathbb Q=Z_T^0\,\dd\Prob$ on $\mathcal Y_T$.
Under $\mathbb Q$,
$J=I+\int_0^\cdot\theta_s\,\dd s$ is Brownian and
$\dd\Theta_t=S(Y_t)\,\dd J_t$. By Lemma~\ref{in:nohit} the
solution is adapted to the completed filtration of $(Y_0,J)$.
Conversely, after stopping on compact sublevels of $\Psi$, left sums for
$J_t=\int_0^t S(Y_s)^{-1}\,\dd\Theta_s$ depend measurably on the
observation through $t$ and converge in probability. Removing the
stopping shows that $J_t$ belongs to the completion of the raw
observation sigma-field at $t$. Thus at every fixed $t$ the two raw sigma-fields agree
modulo null sets. To see right continuity, test conditioning at
$s\downarrow t$ on $a(Y_0)\exp\{\int_0^T u^\top\dd J-
\frac12\int_0^T|u|^2\,\dd r\}$, with $a$ bounded and $u$
deterministic in $L^2(0,T;\R^m)$. The conditional expectation
is the same expression stopped at $s$, by independence of
increments. Its limit in $L^2(\mathbb Q)$ is the expression
stopped at $t$. Density of these tests and reverse martingale
convergence give right continuity after augmentation, including
at zero. Equivalence preserves the completed observation
filtration and $\mathcal Y_0=\sigma(Y_0)$ modulo null sets.

\emph{Martingale representation.} Let $M$ be a square integrable
observation martingale under
$\Prob$, and put $R_t^0=1/Z_t^0$. By Bayes' formula $R^0M$ is
a $\mathbb Q$-martingale. The Brownian representation follows
by the exponential density argument in Proposition~\ref{mr:sub}, extended to
integrable terminal values by truncation and localization. Hence
\[
 \dd(R_t^0 M_t)=\eta_t^\top\,\dd J_t,\qquad
 \dd R_t^0=R_t^0\theta_t^\top\,\dd J_t
\]
for a locally square integrable vector $\eta$. The quotient rule gives
\[
 \dd M_t=(\eta_t/R_t^0-M_t\theta_t)^\top
                 (\dd J_t-\theta_t\,\dd t).
\]
This is \eqref{in:rep}. The integrand is in $L^2(\dd t\,\dd\Prob)$
by the stopped isometry and $\E\sup_{t\le T}|M_t|^2<\infty$.
Uniqueness follows from the isometry.

\emph{Conditional drift and integrand.} Take $V_t=f(X_t)$ in
the continuous version of \eqref{ito:state}.
Stationarity gives the integrability conditions of
Lemma~\ref{in:gain} with $\alpha_t=Lf(X_t)$ and
$Z_t=\sqrt2\,Df(X_t)$. The representation of $N$ and
\eqref{in:project} yield \eqref{in:ks} with a continuous version
of the conditional process.
\end{proof}

\begin{example}
Let $m=1$ and observe $Y_t=q_z(X_t)$. Since $2K(0)=1$, the
innovation in a continuous lift is
\[
 I_t=\Theta_t-\Theta_0-\int_0^t\widehat b_s\,\dd s .
\]
For another label $w$, put $V_t=\phi(q_w(X_t))$ with
$\phi\in C^\infty(\T)$. In the following formula hats act on
the displayed processes and $B_w(t)=B(X_t,q_w(X_t))$.
Abbreviate $r_t=q_w(X_t)$. Since $S=1$,
$D_v\phi(q_w)=-\phi'(q_w)v(q_w)$ gives
\begin{align*}
 \dd\E[V_t\mid\mathcal Y_t]
 &=\widehat{\big(\tfrac12\phi''(r)+B_w\phi'(r)\big)}_t\,\dd t\\
 &\quad+\left(
 2\widehat{K(Y-r)\phi'(r)}_t+
 \widehat{Vb}_t-\widehat V_t\,\widehat b_t\right)\dd I_t .
\end{align*}
At $w=z$ the covariance term vanishes and the remaining integrand
equals $\phi'(Y_t)$, as required by the scalar It\^o formula.

\end{example}

\passage{sub:14-1-4}

Let $(z_j)_{j\ge1}$ be distinct and dense in $\T$. In this argument
use a superscript $m$ for the observations of the first $m$ labels
and for the corresponding filtration and innovations. Write
$U_m(t)=U(Y_t^m)$, $S_m(t)=S(Y_t^m)$ and $C_m(t)=C(Y_t^m)$.
For a terminal $F\in L^2(\mathcal F_T)$ define
\[
 M_t=\E_t F,\quad Z_t=\sqrt2\,R_tF,\qquad
 M_t^m=\E[F\mid\mathcal Y_t^m],\qquad
 \dd M_t^m=(\xi_t^m)^\top\,\dd I_t^m.
\]
Here $Z$ is the full integrand of Theorem~\ref{mr:rep}, and
$\xi^m$ is the observation integrand of Theorem~\ref{in:filter}.

\begin{theorem}\label{in:recover}
For every $F\in L^2(\mathcal F_T)$, as $m\to\infty$,
\begin{align}
 \E\sup_{t\le T}|M_t^m-M_t|^2&\longrightarrow0,\label{in:path}\\
 \E\int_0^T\|U_m(t)^*\xi_t^m-Z_t\|_H^2\,\dd t
       &\longrightarrow0 .\label{in:strong}
\end{align}
\end{theorem}
\begin{proof}
For every $t$, $\bigvee_m\mathcal Y_t^m=\mathcal F_t$ up to
completion. Indeed the inverse welding at every time up to $t$
is determined by its values on the dense set. Each additional
evaluation is a pointwise limit of evaluations there, and inversion
is continuous on circle homeomorphisms with the uniform topology.
Apply Lemma~\ref{mr:raw} to the full filtration and
Theorem~\ref{in:filter} to each observation filtration.

Let $\Pi_m$ project onto $\mathcal Y^m$-predictable processes.
For $Z'=\xi\mathbf1_{(r,s]}$ with $\xi\in L^2(\mathcal F_r;H)$,
\[
 \|\Pi_m Z'-Z'\|_2^2
 \le(s-r)\|\E[\xi\mid\mathcal Y_r^m]-\xi\|_2^2\longrightarrow0 .
\]
Density of predictable steps gives strong convergence to the
identity, for scalar and $H$-valued processes alike.

Apply Lemma~\ref{in:gain} to $V=M$, $b=b^m$. For $j\le m$,
the $j$th component of $C_m U_m^*\xi^m$ equals
\begin{equation}\label{in:dense}
 (C_m\Pi_m Z)_j+\Pi_m(Mb_j)-(\Pi_m M)(\Pi_m b_j).
\end{equation}
Indeed $C_mU_m^*=S_m$. For fixed $j$ the vector representing
the $j$th row of $C_m$ is
$c_j(t)=-\sqrt2\,K(\cdot-q_{z_j}(X_t))$ of norm one.
The first term thus tends in $L^2$ to $\langle c_j,Z\rangle_H$.
For the difference of the last two terms use
\[
 \|(\Pi_m M)(\Pi_m b_j)-M b_j\|_2
 \le C_\kappa\|\Pi_m M-M\|_2 +\|M(\Pi_m b_j-b_j)\|_2 .
\]
Truncating $M$ in the second term gives convergence to zero by
boundedness of $b_j$ and strong convergence of the projections.
Also $\Pi_m(Mb_j)\to Mb_j$ in $L^2$.

In addition $U_m^*$ is an isometry and
\[
 \E\int_0^T\|U_m^*\xi^m\|_H^2\,\dd t
    =\E|M_T^m|^2-\E|M_0^m|^2
    \longrightarrow \E|F|^2-\E|M_0|^2
    =\E\int_0^T\|Z\|_H^2\,\dd t .
\]
The span of the $c_j$ with bounded full predictable coefficients
is dense in $\mathcal P_T^2(H)$. An orthogonal process vanishes
at all $q_{z_j}(X_t)$ simultaneously almost everywhere and hence
on the circle by continuity of $H$-functions. Testing
\eqref{in:dense} against these coefficients proves weak
convergence of $U_m^*\xi^m$ to $Z$. Norm convergence gives
\eqref{in:strong}.

For \eqref{in:path} take conditional expectations on a time grid.
Fix a deterministic partition $0=s_0<\cdots<s_l=T$ and put
$\omega_M(\delta)=\sup_{|r-t|\le\delta}|M_r-M_t|$, where
$\delta$ is the mesh. For $s_i\le t<s_{i+1}$, the tower
property and $\mathcal Y_t^m$-measurability of $M^m_{s_i}$ give
\[
 |M_t^m-M_t|
 \le \E[\omega_M(\delta)\mid\mathcal Y_t^m]+\omega_M(\delta)
    +\E[E_m\mid\mathcal Y_t^m]+E_m,\qquad
 E_m=\max_{0\le i\le l}|M_{s_i}^m-M_{s_i}|.
\]
Use rational times and continuity for the supremum. By Doob's
inequality its $L^2$ norm is at most
$3\|\omega_M(\delta)\|_2+3\|E_m\|_2$. The second term tends to
zero for each fixed partition, the first by dominated convergence
as the mesh tends to zero.
\end{proof}

In the full filtration the integral against $I^m$ also contains a
finite variation term. It follows from \eqref{in:path},
\eqref{in:strong} and Doob's inequality that
\[
 \E\sup_{t\le T}
 \left|\int_0^t(\xi_s^m)^\top S_m(s)^{-1}
            (b_s^m-(\Pi_m b^m)_s)\,\dd s\right|^2\longrightarrow0 .
\]
Only fixed rows of $C_m$ entered the argument. In particular
the estimate requires no uniform inverse moment of $G(Y_t^m)$.

\subsection{Entropy of observed paths}\label{sec:14-2}
Keep the initial distribution and the covariance matrix
of the observations fixed. Among diffusions with drift depending
only on the present configuration, which one best approximates
the observation law in relative entropy? The answer is obtained
by projecting the drift once more.

\passage{sub:14-2-1}

Return to a fixed design of $m$ labels. By Section~\ref{sec:7-4},
$\mu_z(\dd y)=p_z(y)\lambda^{\otimes m}(\dd y)$ with $p_z$ analytic
and positive in $\Omega_z$. Write $\partial_j=\partial_{y_j}$ and
define
\begin{equation}\label{in:barb}
 (b_z)_i(y)=p_z(y)^{-1}\sum_j\partial_j(p_z G_{ij})(y).
\end{equation}
For probabilities $\eta\ll\zeta$ use
$\operatorname{Ent}(\eta\mid\zeta)=\int\log(\dd\eta/\dd\zeta)\,\dd\eta$
with values in $[0,\infty]$.

For multiple labels the inverse matrix $S(y)^{-1}$ is
unbounded at collisions. We give a bound using the differences
of the components of the drift.

Put $\Delta(y)=(2\pi)^{-1}\min_{i\ne j} d(y_i,y_j)$ for $m\ge2$
and $\Delta=1$ for $m=1$. Suppose $u\in\R^m$ has $|u_i|\le c$
and $|u_i-u_j|\le cr\log(e/r)$ for $r=d(y_i,y_j)\le1$.
\begin{lemma}\label{in:interpolation}
Under these conditions,
\[
 |S(y)^{-1}u|\le C_m c(1+\log(1/\Delta(y))).
\]
\end{lemma}
\begin{proof}
Write $E(y)v=(v(y_i))_i$ for $v\in H$, so $E(y)E(y)^*=G(y)$.
Since $E(y)^*G(y)^{-1}u$ is orthogonal to $\ker E(y)$,
\[
 2|S(y)^{-1}u|^2=u^\top G(y)^{-1}u
       =\min\{|v|_H^2:E(y)v=u\}.
\]
We construct an interpolant one point at a time.

Take a real smooth function $\psi$ supported in $(-1,1)$ equal
to $s^3/6$ near zero. For $0<R\le1$ periodize the function
\[
 w_{R,x}(t)=R^4(\partial_t^3+\partial_t)\psi((t-x)/R).
\]
It has value $R$ at $x$ and vanishes in modes $0,\pm1$.
Rescaling gives $\|w_{R,x}'\|_\infty\le C$ and
$|\widehat w_{R,x}(n)|\le C R^2(1+R|n|)^{-5}$,
so $\|w_{R,x}\|_H\le C$ by summation.
Start with $v_1=u_1w_{1,y_1}$. Having interpolated the first
$j-1$ values, let $h_j$ be the distance from $y_j$ to the nearest
earlier point and set
\[
 R_j=h_j/(2\pi),\qquad
 v_j=v_{j-1}+\frac{u_j-v_{j-1}(y_j)}{R_j}w_{R_j,y_j}.
\]
Earlier values remain unchanged. Comparing with a nearest point
bounds the absolute coefficient by
$C(c(1+\log(1/\Delta))+\|v_{j-1}'\|_\infty)$, also for
$h_j>1$ by $|u_i|\le c$. Induction bounds
$\|v_m\|_H+\|v_m'\|_\infty$ as required.
\end{proof}

\begin{theorem}\label{in:memory}
The field $b_z$ is admissible. For each admissible drift $a$,
\begin{align}
 \operatorname{Ent}(\mu\mid\mu^a)
 &=\operatorname{Ent}(\mu\mid\mu^{b_z})
   +\frac T2\int_{\Omega_z}|S^{-1}(b_z-a)|^2\,\dd\mu_z,
   \label{in:split}\\
 \operatorname{Ent}(\mu\mid\mu^{b_z})
 &=\frac12\E\int_0^T
        |S(Y_t)^{-1}(\widehat b_t-b_z(Y_t))|^2\,\dd t>0 .
 \label{in:mem}
\end{align}
All terms are finite for $0<\kappa<4$, and also for one label at
$\kappa=4$. In these cases $b_z$ uniquely minimizes the
relative entropy over admissible drifts.
\end{theorem}
\begin{proof}
Let $\widetilde b(y)$ be the
conditional expectation of $b_0$
given $Y_0=y$. For $\phi,\psi\in C_c^\infty(\Omega_z)$,
the stationary generator identity and the chain rule yield
\[
 \int\psi\left(\widetilde b\cdot\nabla\phi+
          \sum_{i,j}G_{ij}\partial_i\partial_j\phi\right)\dd\mu_z
     =-\int\nabla\psi^\top G\nabla\phi\,\dd\mu_z .
\]
Indeed \eqref{in:mark} gives the generator on these functions by
It\^o's formula and the Markov property of $X$, or equivalently
by compression as in Section~\ref{sec:10-4}. Integrating by parts
in the chamber and choosing $\phi$ to agree with local coordinates
on the support of $\psi$ gives $\widetilde b=b_z$
$\mu_z$-almost everywhere. The right side of \eqref{in:barb} is
smooth in the chamber. Boundedness and \eqref{in:admissible} for
the conditional drift follow from \eqref{in:mod}, first almost
everywhere, then everywhere by positivity of $p_z$ and continuity.
At the cutoff distance $r=1$ one may enlarge the constant by the
uniform bound. Thus $b_z$ is admissible.

\emph{The entropy identity.} By Lemma~\ref{in:equiv}, at the
bounded stopping times
$\sigma_n=T\wedge\tau_n$ the relative entropy of the restrictions
to $\mathcal Y_{\sigma_n}$ is
\[
 \E[-\log Z_{\sigma_n}^a]
       =\tfrac12 \E\int_0^{\sigma_n}|\theta_t^a|^2\,\dd t .
\]
These entropies increase to the path entropy. Indeed
$1/Z_{\sigma_n}^a$ is the conditional expectation of $1/Z_T^a$
under the changed measure, and converges to it almost surely
since $\sigma_n=T$ eventually. Use conditional Jensen and Fatou
for $x\log x\ge-1/e$. Monotone convergence therefore gives
\begin{equation}\label{in:direct}
 \operatorname{Ent}(\mu\mid\mu^a)
    =\tfrac12\E\int_0^T
         |S(Y_t)^{-1}(\widehat b_t-a(Y_t))|^2\,\dd t .
\end{equation}
In $\dd t\,\dd\Prob$ measure, conditioning $\widehat b_t$ on
$(t,Y_t)$ gives $b_z(Y_t)$ by predictability of $Y$ and
stationarity. On $\{\Psi(Y_t)\le n\}$, put
$U_t=S(Y_t)^{-1}(\widehat b_t-b_z(Y_t))$ and
$V_t=S(Y_t)^{-1}(b_z(Y_t)-a(Y_t))$, extending both by zero.
They are bounded and $\E[U_t\mid t,Y_t]=0$ in the product space.
Hence
\[
 \E\int_0^T|U_t+V_t|^2\,\dd t
   =\E\int_0^T|U_t|^2\,\dd t+\E\int_0^T|V_t|^2\,\dd t .
\]
As $n\uparrow\infty$, apply monotone convergence to each of the
three nonnegative integrands separately. By
\eqref{in:direct} this gives \eqref{in:split} and the identity
in \eqref{in:mem}, including possible infinite values.

\emph{Finiteness and strict positivity.} Both $\widehat b$ and $a(Y)$ satisfy the bounds of
Lemma~\ref{in:interpolation}, since the distances in \eqref{in:mod}
are observable. For $\kappa<4$, Theorem~\ref{tail:main} gives
$\mu_z\{\Delta\le r\}\le C r^\epsilon$ for some $\epsilon>0$
and small $r$. Hence $\int(1+\log(1/\Delta))^2\,\dd\mu_z<\infty$,
which proves finiteness by \eqref{in:direct}. For $m=1$,
$S=1$ and the bounded drift suffices. In the finite cases equality
in the minimization requires $a=b_z$ almost everywhere
and thus everywhere in the chamber.

Finally, zero entropy in \eqref{in:mem} would identify the path law on
$[0,T]$ with a time-homogeneous Markov law. For $0<2s<T$ let
$R_s^z u(y)=\E[u(Y_s)\mid Y_0=y]$. The Markov property at times
$0,s,2s$ would imply $R_{2s}^z=(R_s^z)^2$ on $L^2(\mu_z)$,
contradicting Theorem~\ref{fi:memory}. This proves strict positivity.
\end{proof}

\begin{example}
For one label, $p_z=1$, $G=1/2$ and $b_z=0$. Thus the minimizing
law is stationary Brownian motion on the circle. The entropy
loss is
\[
 \operatorname{Ent}(\mu\mid\mu^0)
       =\tfrac12\E\int_0^T|\widehat b_t|^2\,\dd t>0 .
\]
Conditioning on the current point alone loses a nonzero part
of the predicted drift.
\end{example}
\passage{sub:14-2-2}

Use the subscript $T$ on a law for restriction to $[0,T]$ and put
\[
 h_z(T)=\operatorname{Ent}(\mu_T\mid\mu_T^{b_z}),\qquad
 H_t=S(Y_t)^{-1}(b_t-b_z(Y_t)).
\]
At $Y_0=y$ the conditional covariance of $H_0$ is
$V_z(y)=S(y)^{-1}C_z(y)S(y)^{-1}$, where $C_z$ is the conditional
covariance of the mark drift from Section~\ref{sec:10-4}. This is defined
locally on the chamber even when $H_0$ has no global second
moment. Let $\|\cdot\|_{\rm HS}$ be the Hilbert--Schmidt norm and set
\[
 c_z=\frac14\int_{\Omega_z}\|V_z(y)\|_{\rm HS}^2\,\mu_z(\dd y).
\]
Use the function $\Psi$ introduced before Lemma~\ref{in:nohit}. With
$D_n=\{\Psi(Y_0)\le n\}$, $n=1,2,\ldots$, and
$\mathcal Y_\infty=\sigma(\bigcup_{t\ge0}\mathcal Y_t)$ put
\[
 e_n(t)=\E\left|\E[{\bf1}_{D_n}H_0\mid\mathcal Y_t]\right|^2,
 \qquad e(t)=\sup_n e_n(t),\qquad 0\le t\le\infty .
\]
Each initial truncation is bounded. Since $D_n$ is observed at
time zero, the squared norms increase with $n$.

The growth in time is a consequence of reversibility. A prediction
from the past of the observed path becomes an estimate of a fixed
initial variable from a growing observation interval. We first
calculate how much of that variable can be recovered in a short
time.

For any $n$ with $\Prob(D_n)>0$ consider the law conditional on
$D_n$. Also allow the original law when $\kappa<4$ or $m=1$.
Under each of these laws $W$ remains Brownian, since the
conditioning event belongs to $\mathcal F_0$. The conditional law
of the initial state given $Y_0$ is unchanged on the retained set.
For this lemma and its proof $\Prob$ and $\E$ refer to the
selected law. The observation sigma-field at time zero is $\sigma(Y_0)$
modulo null sets under the selected law. The full initial
sigma-field still contains $X_0$. Hence $\E[H_0\mid\mathcal Y_0]=0$.

\begin{lemma}\label{in:early}
\[
 \lim_{t\downarrow0}t^{-1}\E|\E[H_0\mid\mathcal Y_t]|^2
      =\E\|V_z(Y_0)\|_{\rm HS}^2 .
\]
\end{lemma}
\begin{proof}
\emph{Control of small gaps.} Under the selected law $\Psi(Y_0)$
has finite moments of every order.
For the unrestricted case this follows from the power bound on
$\Delta$ in the proof of Theorem~\ref{in:memory} or from $\Psi=0$.
In \eqref{in:mark} the drift of $\Psi(Y)$ has absolute value at most
$C(1+\Psi)$ by the proof of Lemma~\ref{in:nohit}. Its bracket density
is bounded by the same expression. Indeed the contribution of
each pair has squared noise coefficient
\[
 4(K(0)-K(y_i-y_j))|\phi'(y_i-y_j)|^2
       \le C(1+\phi(y_i-y_j)),
\]
and the number of pairs is fixed. It\^o's formula up to compact
sublevel exits, Gronwall's inequality and Fatou's lemma give
\[
 \sup_{0\le s\le1}\E(1+\Psi(Y_s))^p
    \le C_p\,\E(1+\Psi(Y_0))^p,\qquad p\ge2 .
\]
Since $1+\log(1/\Delta)\le C_m(1+\Psi)$, Lemma~\ref{in:interpolation}
bounds all moments of $H_s$ uniformly on $[0,1]$.
For any bounded truncation $f$ of a component of $H$ the
unconditioned stationary squared increment is
$2\langle f,(I-P_s)f\rangle_2\to0$. The selected law has bounded
density relative to that law. Truncation and the moment bounds
therefore give $H_s\to H_0$ in every finite $L^p(\Prob)$.

\emph{Change to the reference law.} On $[0,1]$ put
$M_t=\int_0^t U(Y_s)\,\dd W_s$, an
$m$-dimensional Brownian motion in the full filtration. Set
$\rho=\inf\{t:\int_0^t|H_s|^2\,\dd s\ge1\}$.
For every $p\ge1$,
\[
 \Prob\{\rho\le t\}\le t^{p-1}\int_0^t\E|H_s|^{2p}\,\dd s
        \le C_p t^p .
\]
Change the full path measure on $[0,1]$ by the exponential of
$-\int_0^{\cdot\wedge\rho}H_s^\top\,\dd M_s$ with the usual
subtraction of half its bracket. Denote the new measure by
$\mathbb Q$. The bracket is bounded by one, so the exponential
is a martingale and
\[
 J_t=M_t+\int_0^{t\wedge\rho}H_s\,\dd s
\]
is Brownian under $\mathbb Q$ independently of $\mathcal F_0$.
Let $Y^*$ solve \eqref{in:ref} with drift $b_z$, initial point
$Y_0$ and driver $J$. The equation for $Y$ agrees with it up to
$\rho$ by definition of $H$. Pathwise uniqueness yields
$Y=Y^*$ until $\rho$. The completed sigma-field $\mathcal Y_t^*$
of $Y^*$ through time $t$ is generated by $Y_0$ and $J$ through $t$
by the invertibility of $S$.

\emph{Expansion of the conditional mean.} Let $Z_t$ be the
density of $\Prob$ relative to $\mathbb Q$ on $\mathcal F_t$.
Then $\dd Z_s=Z_s{\bf1}_{\{s\le\rho\}}H_s^\top\dd J_s$.
All positive and negative moments of $Z_s$ under $\mathbb Q$ are
bounded uniformly for $s\le1$ by the bracket bound applied to
each multiple of the stochastic logarithm. The convergence of $H_s$ just proved transfers to every finite
$L^p(\mathbb Q)$ by H\"older's inequality.
Consequently for every $p\ge2$,
\begin{align*}
 \|Z_t-1-H_0^\top J_t\|_{L^p(\mathbb Q)}
 &\le C_p\left(\int_0^t
    \|Z_s{\bf1}_{\{s\le\rho\}}H_s-H_0\|_{L^p(\mathbb Q)}^2
           \,\dd s\right)^{1/2}=o(\sqrt t).
\end{align*}
Here $Z_s\to1$ in every finite moment by continuity and uniform
integrability.

The initial law is unchanged. Under $\mathbb Q$ the conditional
mean of $H_0$ given $\mathcal Y_t^*$ is zero and its conditional
second moment matrix is $V_z(Y_0)$. Projecting the expansion of
$Z_t$ gives, for each finite $p\ge2$,
\begin{align*}
 \E_{\mathbb Q}[Z_t H_0\mid\mathcal Y_t^*]
       &= V_z(Y_0)J_t+o_{L^p(\mathbb Q)}(\sqrt t),\\
 \E_{\mathbb Q}[Z_t\mid\mathcal Y_t^*]
       &= 1+o_{L^p(\mathbb Q)}(\sqrt t).
\end{align*}
The reciprocal of the denominator has uniformly bounded moments
by conditional Jensen. Bayes' formula and H\"older's inequality
therefore give
\[
 \E[H_0\mid\mathcal Y_t^*]=V_z(Y_0)J_t+o_{L^2(\Prob)}(\sqrt t).
\]
By independence of $J$ and $\mathcal F_0$ under $\mathbb Q$,
\begin{align*}
 \E_{\mathbb Q}|V_z(Y_0)J_t|^2&=t\,\E\|V_z(Y_0)\|_{\rm HS}^2,\\
 \big|\E|V_z(Y_0)J_t|^2-\E_{\mathbb Q}|V_z(Y_0)J_t|^2\big|
 &\le\|Z_t-1\|_{L^2(\mathbb Q)}
      \|V_z(Y_0)J_t\|_{L^4(\mathbb Q)}^2=o(t).
\end{align*}

\emph{Removal of the stop.} Write $Y_{[0,t]}=y$, $Y^*_{[0,t]}=y^*$
and represent the conditional mean given both paths by $g(y,y^*)$.
Choose a measurable version on the product of the two path
spaces, extending by zero on the exceptional set. Both observation
filtrations are the completions of the sigma-fields of the paths
at the indicated time. Conditioning on the initial event $D_n$
preserves this assertion on the retained set, since that event
is measurable at time zero for both paths. Let $g_R$ be
its radial truncation to the ball of radius $R$.
The squared distance of this conditional mean to the subspace of
functions of $y$ is at most
\[
 \E|g(y,y^*)-g_R(y,y)|^2
 \le 2 R^{-2}\E|H_0|^4+8R^2\Prob\{\rho\le t\}.
\]
Indeed $\E|g|^4\le\E|H_0|^4$ by Jensen, and
$g_R(y,y^*)=g_R(y,y)$ on $\{\rho>t\}$. Interchanging the paths
gives the same bound for approximation by functions of $y^*$.
By the tower property the two conditional means are the orthogonal
projections of $g(y,y^*)$ onto the respective subspaces. We need
both estimates since neither observation sigma-field has been
assumed to contain the other. With $R=t^{-1}$ and $p=4$ both
squared distances are $O(t^2)$. Consequently
\[
 \|\E[H_0\mid\mathcal Y_t]-\E[H_0\mid\mathcal Y_t^*]\|_2=O(t).
\]
Since the second term has norm $O(\sqrt t)$, the squared
norms differ by $O(t^{3/2})$.
\end{proof}

\passage{sub:14-2-3}

\begin{theorem}\label{in:short}
The function $T\mapsto h_z(T)$ is convex for $0<\kappa\le4$ and
\begin{align}
 h_z(T)&=\tfrac12\int_0^T e(t)\,\dd t,\qquad
 \lim_{T\to\infty}\frac{h_z(T)}{T}=\tfrac12 e(\infty)>0,
                 \label{in:rate}\\
 \liminf_{T\downarrow0}\frac{h_z(T)}{T^2}&\ge c_z>0 .
                 \label{in:low}
\end{align}
The values $+\infty$ are allowed. If $\kappa<4$ or $m=1$, then
\[
 h_z(T)=c_z T^2+o(T^2)\quad(T\downarrow0),\qquad
 c_z+e(\infty)<\infty .
\]
\end{theorem}
\begin{proof}
Return to the stationary law. For almost every $t$ the defining
predictable projection satisfies
$\widehat b_t=\E[b_t\mid\mathcal Y_t]$. Indeed test on deterministic
time intervals against a countable generating family of functions
of earlier rational-time observations. Outside a common null set
of times the identities hold for every such test. These tests
generate $\mathcal Y_t$ up to completion by continuity and the
filtration equality proved in Theorem~\ref{in:filter}.
For $D_n(t)=\{\Psi(Y_t)\le n\}$, conditional projection and reversal
on $[0,t]$ now give
\begin{align*}
 \E\!\left[{\bf1}_{D_n(t)}
       |S(Y_t)^{-1}(\widehat b_t-b_z(Y_t))|^2\right]
 &=\E\left|\E[{\bf1}_{D_n(t)}H_t\mid\mathcal Y_t]\right|^2\\
 &= e_n(t).
\end{align*}
Indeed the map $X\mapsto(X_{t-s})_{0\le s\le t}$ preserves the
segment law and maps the observation sigma-field on that segment
onto itself. It sends $\mathbf1_{D_n(t)}H_t$ to $\mathbf1_{D_n}H_0$,
so their orthogonal projections have equal squared norms. For each $n$ the bounded initial variable yields a right-continuous
conditional martingale and hence a measurable $e_n$. Let $n$
increase, use monotone convergence in time and apply \eqref{in:mem}. This proves the first equality of
\eqref{in:rate}. For each $n$, conditional martingale convergence
gives $e_n(t)\uparrow e_n(\infty)$ as $t\to\infty$. Interchanging
the two suprema shows $e(t)\uparrow e(\infty)$. Integration gives
convexity and the long time limit, positive by \eqref{in:mem}.

Apply Lemma~\ref{in:early} under the law conditional on $D_n$
when $\Prob(D_n)>0$ and multiply by $\Prob(D_n)$. Since
$D_n\in\mathcal Y_0$,
\[
 \lim_{t\downarrow0}\frac{e_n(t)}{t}
     =\int_{\{\Psi\le n\}}\|V_z(y)\|_{\rm HS}^2\,\mu_z(\dd y).
\]
For a null $D_n$ both sides vanish. Integrate the lower bound
$e\ge e_n$ and let $n\uparrow\infty$ to obtain \eqref{in:low}.
Strict positivity follows from invertibility of $S$ and the
positive conditional variance in the direction $G^{-1}\mathbf1$
proved in Theorem~\ref{fi:memory}.

If $\kappa<4$ or $m=1$, the unrestricted version of the lemma
applies. In this case $e(t)=\E|\E[H_0\mid\mathcal Y_t]|^2$,
$e(\infty)\le\E|H_0|^2$ and $4c_z\le\E|H_0|^4$ by conditional
Jensen. Thus
\[
 h_z(T)=\tfrac12\int_0^T(4c_z t+o(t))\,\dd t=c_zT^2+o(T^2).
\]
\end{proof}

The first term in \eqref{in:split} measures a loss which cannot
be removed by changing a drift depending only on the present
positions. We next allow the density of a change of law to
depend on the whole path.
\section{Changes of law and martingale approximation}\label{unit:5.3}

We return to the filtration of the whole welding. A change of
probability on path space is described by the martingale of its
conditional densities. The representation of this martingale
will give the cost of the change in terms of the drift added to
the Brownian motion. We shall also use reversibility to examine
how the gradient component of a field enters the fluctuations of
its line integral and of the time integral of its divergence.

\subsection{Line integrals and changes of path law}\label{sec:14-3}
A square integrable state field determines two martingale
increments on an interval, one in each time direction. Half
their sum gives the time integral of the divergence. Half their
difference gives an oriented line integral. We first construct
this integral and then use the same noise to describe changes of
path law.

\passage{sub:14-3-1}

\label{ch:law}\label{bk:26}

Keep the notation of Section~\ref{sec:12-4}. Write $\Pi$
for the orthogonal projection onto the closure of the gradients
in $L^2(\nu;H)$. For $V\in L^2(\nu;H)$ let $J_{s,t}(V)$ and
$J^-_{s,t}(V)$ be the forward and reversed martingale integrals
on the same interval $[s,t]\subset[0,T]$.

\begin{definition}\label{law:oriented}
The oriented line integral of $V$ is
\begin{equation}\label{law:line}
 S_{s,t}(V)=\tfrac12(J_{s,t}(V)-J^-_{s,t}(V))
     =J_{s,t}(V)-\mathcal I_t(\partial^*V)+\mathcal I_s(\partial^*V).
\end{equation}
We write $S_t(V)=S_{0,t}(V)$.
\end{definition}
The reversal map on $[0,T]$ is $\mathfrak r_T X=(X_{T-u})_{0\le u\le T}$.
Write $\circ\,\dd$ for the continuous semimartingale Stratonovich
integral.

Recall from Section~\ref{sec:10-1} the partial isometry $U_A$ given by
$U_A A^{1/2}f=Df$, $U_A1=0$, and put
$\mu_g(B)=\|E_A(B)g\|_2^2$ for the spectral resolution $E_A$ of $A$.

The second equality in \eqref{law:line} follows from
\eqref{en:fbid}. In the next theorem $0\le s\le t\le T$.
\begin{theorem}\label{law:lines}
For $V\in L^2(\nu;H)$ the oriented integral satisfies
\begin{align}
 S_{s,t}(V)\circ\mathfrak r_T&=-S_{T-t,T-s}(V),&
 \E\sup_{t\le T}|S_t(V)|^2&\le C T\|V\|_2^2 .\label{law:orient}
\end{align}
For $f\in\Dom D$ and for bounded $u,v\in\Dom A$, respectively,
\begin{align}
 S_t(Df)&=f(X_t)-f(X_0),\label{law:exact}\\
 S_t(uDv)&=\int_0^t u(X_s)\circ\,\dd v(X_s).\label{law:strat}
\end{align}
Finite sums of fields of the latter type are dense in $L^2(\nu;H)$.
For general $V$,
\begin{equation}\label{law:var}
 \E|S_t(V)|^2
   =2t\|(I-\Pi)V\|_2^2+
     2\int_{(0,\infty)}\frac{1-e^{-tx}}{x}\,\mu_{U_A^*V}(\dd x).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Approximation by elementary fields.} For a countable
dense set of labels the vectors $k_{q_z(h)}$
span a dense subspace of $H$ for each $h$. Indeed an orthogonal
field vanishes on a dense set and is continuous. The gradient
vectors of the two functions $\cos q_z,\sin q_z$ span the same
line as $k_{q_z}$ and both functions belong to $\Dom A$.
If $V$ pairs to zero in $L^2(\nu;H)$ with every $uDv$ for $u\in\cC$
and these choices of $v$, density of $\cC$ gives
$\langle V,Dv\rangle_H=0$ almost surely for each $v$.
A countable intersection proves that $V=0$. Since
$\cC\subset\Dom A$, this proves the density assertion.

For bounded $u,v\in\Dom A$ the product $\Gamma(u,v)$ is
integrable. It need not be estimated in $L^2$ to interpret the
Stratonovich integral. On a partition $0=t_0<\cdots<t_N=t$ consider
\[
 \frac12\sum_i(u(X_{t_i})+u(X_{t_{i+1}}))
                    (v(X_{t_{i+1}})-v(X_{t_i})).
\]
As the mesh tends to zero, the left sums in increasing time
converge in probability to the forward It\^o integral against $v(X)$,
and the right sums equal the negative of the left sums for the
reversed path on $[T-t,T]$. The difference of the two left and
right conventions is given by their quadratic covariation.
Thus taking the average of the two sums gives the
Stratonovich integral. In particular the reversed contribution
has a minus sign.

\emph{Reversal.} Applying Doob's inequality in each direction gives
\[
 \E\sup_{t\le T}|S_t(V)|^2
 \le\tfrac12\E\sup_{t\le T}|J_t(V)|^2+
       2\E\sup_{t\le T}|\widehat J_t(V)|^2
 \le20 T\|V\|_2^2 .
\]
Formula \eqref{en:dir} gives \eqref{law:exact}.
For \eqref{law:strat} the forward left integral equals
\[
 J_t(uDv)-\int_0^t u(X_s)Av(X_s)\,\dd s .
\]
The backward left integral on $[T-t,T]$ equals
\[
 J^-_{0,t}(uDv)-\int_0^t u(X_s)Av(X_s)\,\dd s .
\]
Subtract and divide by two to obtain \eqref{law:strat},
first at each fixed time and then simultaneously by continuity.
Reversing each endpoint average changes its sign and reflects
its interval. This proves the first equality of \eqref{law:orient}
for finite sums of $uDv$. By the maximal bound and invariance
of the path law under reversal it extends in $L^2$ of the
uniform norm to all $V$. This argument also identifies the
integral on a subinterval as a measurable functional of that
segment up to completion.

\emph{Variance.} Put $V_0=(I-\Pi)V$. Since $\delta V_0=0$,
$S_t(V_0)=J_t(V_0)$. Its pairing with $f(X_t)-f(X_0)$ vanishes
for every $f\in L^2(\nu)$, by \eqref{ito:terminal} and
$\langle V_0,DP_{t-s}f\rangle_2=0$.
For the gradient component put
\[
 f_n=A^{-1/2}E_A([1/n,n])U_A^*V .
\]
Then $Df_n\to\Pi V$ and
\[
 \E|f_n(X_t)-f_n(X_0)|^2
 =2\int_{[1/n,n]}(1-e^{-tx})x^{-1}\,\mu_{U_A^*V}(\dd x).
\]
Use the maximal bound, monotone convergence and the isometry.
This proves \eqref{law:var}.
\end{proof}

In particular $t^{-1}\E|S_t(V)|^2\to2\|(I-\Pi)V\|_2^2$ as
$t\to\infty$. The variance at long times detects precisely the
part orthogonal to gradients.

\passage{sub:14-3-2}

Let $\mathbb Q$ be a probability on $\mathcal F_T$ with
$\mathbb Q\ll\Prob$. Write $Z_T=\dd\mathbb Q/\dd\Prob$,
$Z_t=\E[Z_T\mid\mathcal F_t]$, and $\mathbb Q_0$ for the law of
$X_0$ under $\mathbb Q$. Assume finite relative entropy,
\[
 \operatorname{Ent}(\mathbb Q\mid\Prob)=\E[Z_T\log Z_T]<\infty,
 \qquad 0\log0=0.
\]
We allow the density to vanish on a set of positive $\Prob$-measure.
Let $(e_j)$ be the real orthonormal frame of $H$ and put
$W_t^j=W_t(e_j)$.

\begin{theorem}\label{law:entropy}
There is a unique predictable $v\in L^2(\dd t\,\dd\mathbb Q;H)$
up to $\dd t\,\dd\mathbb Q$-equivalence such that the processes
\begin{equation}\label{law:girs}
 W_t^{\mathbb Q}(e_j)=W_t^j-\int_0^t\langle v_s,e_j\rangle_H\,\dd s
\end{equation}
are the coordinates of a cylindrical Brownian motion under
$\mathbb Q$ in the state filtration, completed under $\mathbb Q$. Moreover
\begin{align}
 \operatorname{Ent}(\mathbb Q\mid\Prob)&=
 \operatorname{Ent}(\mathbb Q_0\mid\nu)+
         \tfrac12\E_{\mathbb Q}\int_0^T\|v_s\|_H^2\,\dd s,
 \label{law:cost}\\
 \dd f(X_t)&=\big(Lf(X_t)+\sqrt2\langle Df(X_t),v_t\rangle_H\big)\dd t
       +\sqrt2\langle Df(X_t),\dd W_t^{\mathbb Q}\rangle_H
              \qquad(f\in\Dom A).\label{law:drift}
\end{align}
The stochastic integral in \eqref{law:drift} is local.
\end{theorem}
\begin{proof}
\emph{The density martingale.} By Proposition~\ref{mr:lp}, $Z$ has
a continuous version and admits a local representation
\[
 Z_t=Z_0+\int_0^t\langle \zeta_s,\dd W_s\rangle_H,\qquad
 \int_0^T\|\zeta_s\|_H^2\dd s<\infty\quad\Prob\text{-almost surely}.
\]
Indeed, on $\{Z_0\le n\}$ stop when $Z$ first reaches $n$ or
at $T$ and multiply the stopped process by this initial indicator.
The resulting martingale is bounded and its integrand is square
integrable by Theorem~\ref{mr:rep}. Uniqueness identifies these
integrands on the common stopped intervals. Almost every path
of $Z$ is bounded on $[0,T]$, so these intervals exhaust $[0,T]$.
Zero is absorbing by optional sampling and nonnegativity.
Uniqueness therefore gives $\zeta=0$ after the first zero. Put $v_s=\zeta_s/Z_s$ on $\{Z_s>0\}$
and zero otherwise. Almost surely under $\mathbb Q$ the minimum
of $Z$ on $[0,T]$ is positive, since paths that hit zero have
$Z_T=0$.

\emph{Brownian coordinates.} On the intervals with $1/n<Z<n$ and
$\int_0^\cdot\|v_s\|_H^2\dd s<n$, the product rule shows that
$Z W^{\mathbb Q}(e_j)$ has zero drift, since
$\dd\langle Z,W^j\rangle_s=Z_s\langle v_s,e_j\rangle_H\dd s$.
Use stopping also at bounded coordinate values and restrict to
$1/n<Z_0<n$ at the start. Conditional change of measure gives
the local martingale property under $\mathbb Q$ by exhaustion.
Quadratic covariations are $\delta_{ij}t$. The multidimensional
L\'evy characterization proves \eqref{law:girs}. Uniqueness of
the continuous semimartingale decomposition in each coordinate
gives uniqueness of $v$.

\emph{Entropy.} For $\epsilon>0$ apply It\^o's formula to
$h_\epsilon(x)=(x+\epsilon)\log(x+\epsilon)$ at $Z$, stopped at
\[
 \tau_n=\inf\left\{t:Z_t\ge n\ \text{or}\
             \int_0^t\|\zeta_s\|_H^2\dd s\ge n\right\}\wedge T .
\]
The stochastic term has zero expectation since before stopping
the derivative is bounded. Thus
\[
 \E h_\epsilon(Z_{\tau_n})-\E h_\epsilon(Z_0)
   =\tfrac12\E\int_0^{\tau_n}\frac{\|\zeta_s\|_H^2}{Z_s+\epsilon}\,\dd s .
\]
For $\epsilon\le1$, the absolute values on the left are dominated
by conditional expectations of $C(1+Z_T\log^+ Z_T)$ by convexity.
This family is uniformly integrable. Let $n\uparrow\infty$ and
then $\epsilon\downarrow0$, using monotone convergence on the
right and the vanishing of $\zeta$ after absorption. By conditioning,
\[
 \E\int_0^T Z_s\|v_s\|_H^2\dd s
       =\E_{\mathbb Q}\int_0^T\|v_s\|_H^2\dd s .
\]
Since $\mathcal F_0$ is generated by $X_0$ modulo null sets,
$Z_0=(\dd\mathbb Q_0/\dd\nu)(X_0)$. This gives \eqref{law:cost}.
Substitute \eqref{law:girs} in \eqref{ito:state}. Absolute
continuity preserves the almost sure finiteness of
$\int_0^T(\Gamma(f)(X_s)+|Lf(X_s)|)\dd s$ and convergence in
probability of the approximating sums. Cauchy--Schwarz controls
the additional drift. This proves \eqref{law:drift}.
\end{proof}

\passage{sub:14-3-3}

When the density is specified by a terminal observation, the
semigroup determines the drift explicitly. Take a state function
$g$ with $0<c\le g\le C<\infty$ and set
\[
 Z_T^g=\frac{g(X_T)}{P_Tg(X_0)},\qquad
 \dd\mathbb Q^g=Z_T^g\,\dd\Prob ,\qquad u_s=P_{T-s}g.
\]
The initial law remains $\nu$. The terminal representation and
the chain rule give $Z_s^g=u_s(X_s)/u_0(X_0)$ and
$v_s^g=\sqrt2\,D\log u_s(X_s)$ for almost every $s<T$.
The change in angular drift at label $z$ in \eqref{ito:mark}
therefore equals
\[
 -2\langle k_{q_z(X_s)},D\log u_s(X_s)\rangle_H .
\]
For $s<t\le T$ the Markov transition under this change is
\[
 \E_{\mathbb Q^g}[f(X_t)\mid\mathcal F_s]
       =\frac{P_{t-s}(f u_t)(X_s)}{u_s(X_s)}
\]
for bounded $f$, by conditioning the numerator and denominator.
For a bounded measurable state function $\phi$, let the supremum
below range over laws $\mathbb Q\ll\Prob$ of finite entropy
with initial marginal $\nu$. Write $v$ for the drift in
\eqref{law:girs}.

\begin{corollary}\label{law:endpoint}
The unique maximizing probability is $\mathbb Q^{e^\phi}$ and
\begin{equation}\label{law:variational}
 \int \log P_T e^\phi\,\dd\nu
 =\sup_{\mathbb Q_0=\nu}
 \left\{\E_{\mathbb Q}\phi(X_T)
             -\tfrac12\E_{\mathbb Q}\int_0^T\|v_s\|_H^2\,\dd s\right\}.
\end{equation}
\end{corollary}
\begin{proof}
The logarithm of the density of $\mathbb Q^{e^\phi}$ is
$\phi(X_T)-\log P_Te^\phi(X_0)$. By \eqref{law:cost},
\[
 \begin{aligned}
 \operatorname{Ent}(\mathbb Q\mid\mathbb Q^{e^\phi})
 &=\operatorname{Ent}(\mathbb Q\mid\Prob)
      -\E_{\mathbb Q}\phi(X_T)+\int\log P_Te^\phi\,\dd\nu\\
 &=\tfrac12\E_{\mathbb Q}\int_0^T\|v_s\|_H^2\,\dd s
      -\E_{\mathbb Q}\phi(X_T)+\int\log P_Te^\phi\,\dd\nu .
 \end{aligned}
\]
The left side is nonnegative by Jensen's inequality. It vanishes
exactly when $\mathbb Q=\mathbb Q^{e^\phi}$, an admissible
probability since $\phi$ is bounded.
\end{proof}

\passage{sub:14-3-4}

There are changes of drift that preserve the welding probability
and produce a strictly positive entropy per unit time under
reversal. For a real field $V\in L^\infty(\nu;H)$ with
$\partial^*V=0$ put
\[
 L_V f=Lf+\langle V,Df\rangle_H,\quad f\in\Dom A,\qquad
 Z_t^V=\exp\left\{\tfrac12 S_t(V)
              -\tfrac14\int_0^t\|V(X_s)\|_H^2\,\dd s\right\}.
\]
Since $S_t(V)=J_t(V)$, this is the stochastic exponential with
integrand $V(X_s)/\sqrt2$. Boundedness gives a martingale on
every finite interval. On $[0,T]$ write
$\dd\Prob_T^V=Z_T^V\dd\Prob$. These laws have finite entropy since the exponential has a finite second moment. The laws agree under restriction.
For a bounded measurable state function $f$ set
$P_t^V f(X_0)=\E[Z_t^V f(X_t)\mid X_0]$.

\begin{example}
To construct a nonzero field take $u=e_{2,c}$ and $v=e_{4,c}$.
Then $[u,v]=u'v-uv'$ is a nonzero combination of the sine modes
at $2$ and $6$. Set
\[
 V=(\delta v)u-(\delta u)v+[u,v].
\]
The fixed mode scores are bounded by \cite{C}. For $F\in\cC$,
the response commutator gives
\[
 \E_\nu\langle V,DF\rangle_H
   =\E_\nu[(D_vD_u-D_uD_v+D_{[u,v]})F]=0 .
\]
Density in the form graph gives $\partial^*V=0$.
Moreover $\E_\nu V=[u,v]\ne0$. Replacing $4$ by $4k$ for $k\ge1$
gives linearly independent fields, since the largest frequency
of the mean is $4k+2$ with nonzero coefficient.

\end{example}

\begin{theorem}\label{law:current}
Under $\Prob_T^V$ the process is stationary and Markov, with
marginal $\nu$ and semigroup $P_t^V$. The generator in $L^2(\nu)$ is
$L_V$ on $\Dom A$. For $T,t>0$,
\begin{align}
 (\mathfrak r_T)_*\Prob_T^V&=\Prob_T^{-V},
       & (P_t^V)^*&=P_t^{-V},\label{law:reverse}\\
 \operatorname{Ent}(\Prob_T^V\mid\Prob_T^{-V})
     &=T\|V\|_2^2,
       &\operatorname{Ent}(\Prob_T^V\mid\Prob)&=\tfrac14T\|V\|_2^2.
       \label{law:production}
\end{align}
For $1\le p<q\le\infty$,
\[
 \|P_t^V\|_{L^p(\nu)\to L^q(\nu)}=\infty ,
 \qquad P_t^V\ \text{is not compact on }L^2(\nu).
\]
\end{theorem}
\begin{proof}
\emph{Reversal and stationarity.} The first equality in
\eqref{law:reverse} follows by reversing
the density, using \eqref{law:orient} and reversibility of $\Prob$.
The initial marginal of either law is $\nu$ by the martingale
property. Thus both terminal marginals equal $\nu$, for every
horizon. To check the Markov property, the ratio $Z_{s+t}^V/Z_s^V$
is a functional of the segment $[s,s+t]$ with the same expression
as $Z_t^V$ on a path started at time $s$. Indeed approximate $V$
in $L^2(\nu;H)$ by the finite sums in Theorem~\ref{law:lines}.
For these sums use the endpoint averages on that interval.
The maximal estimate \eqref{law:orient} and stationarity pass
this identity to $V$ in probability. The ordinary time integral
is already a segment functional. Conditional change of law and
the Markov property under $\Prob$ therefore give
\[
 \E_{\Prob_T^V}[f(X_{s+t})\mid\mathcal F_s]=P_t^V f(X_s),
                   \qquad 0\le s\le s+t\le T .
\]
This proves stationarity and the semigroup identity. Reversing
two-time expectations proves the adjoint assertion.
The logarithm of the density relative to $\Prob_T^{-V}$ is
$S_T(V)$. Under $\Prob_T^V$ the Brownian drift is $V/\sqrt2$,
so \eqref{law:girs} gives
$\E_{\Prob_T^V} S_T(V)=T\|V\|_2^2$. The second entropy follows
from \eqref{law:cost}, or directly by subtracting the compensator
in $\log Z_T^V$.

\emph{Generator domain.} Stationarity gives contraction on
$L^2$. Strong continuity follows
first on bounded continuous functions by path continuity and then
by density. For $f\in\Dom A$ the martingale in \eqref{law:drift}
is square integrable by stationarity. Consequently
\[
 P_t^V f-f=\int_0^t P_s^V L_V f\,\dd s .
\]
The generator thus extends $L_V$. For $\alpha>0$ one has
\[
 \|\langle V,D(\alpha+A)^{-1}\cdot\rangle_H\|_{2\to2}
 \le\|V\|_\infty\sup_{x\ge0}\frac{\sqrt x}{\alpha+x}
 =\frac{\|V\|_\infty}{2\sqrt\alpha}.
\]
Hence $(\alpha-L_V)(\alpha+A)^{-1}$ is invertible for large
$\alpha$ by the geometric series. Surjectivity and injectivity of
the shifted generator give the asserted equality of domains.

\emph{Small sets.} For $0<r<1/4$ let $Y_r(h)$ be the normalized
length of
$h^{-1}([0,2\pi r])$, and set $E_r=\{1/4<Y_r<3/4\}$ and
$\epsilon_r=\nu(E_r)$. Take a nonzero smooth function
$0\le\phi\le1$ supported in $(1/4,3/4)$ and put $F_r=\phi(Y_r)$.
By the estimates in the proof of Theorem~\ref{ra:main}, $\epsilon_r\to0$,
$\|F_r\|_2^2\asymp\epsilon_r$ and $\mathcal E(F_r)\le C\epsilon_r$.
Spectral Jensen gives, for fixed $t>0$,
\[
 \Prob\{X_0,X_t\in E_r\}
 \ \ge\ \langle F_r,P_tF_r\rangle_2\ \ge\ c_t\epsilon_r ,
\]
where $0\le F_r\le{\bf1}_{E_r}$. By the exponential formula
$(Z_t^V)^{-1}\le e^{t\|V\|_\infty^2/2} Z_t^{-V}$. Cauchy--Schwarz
then gives
\[
 c_t^2\epsilon_r^2
 \le \Prob_t^V\{X_0,X_t\in E_r\}
       \E[{\bf1}_{E_r}(X_0)(Z_t^V)^{-1}]
 \le e^{t\|V\|_\infty^2/2}\epsilon_r
       \langle{\bf1}_{E_r},P_t^V{\bf1}_{E_r}\rangle_2 .
\]
If $P_t^V$ were bounded from $L^p$ to $L^q$, H\"older's
inequality would give
\[
 \langle{\bf1}_{E_r},P_t^V{\bf1}_{E_r}\rangle_2
    \le\|P_t^V\|_{p\to q}\epsilon_r^{1+1/p-1/q}
    =o(\epsilon_r).
\]
Compactness on $L^2$ would also give
$o(\epsilon_r)$ because $\epsilon_r^{-1/2}{\bf1}_{E_r}$ converges
weakly to zero. Both bounds contradict the displayed inequality.
\end{proof}

\subsection{Martingale approximation of additive functionals}\label{sec:14-4}
We work under the stationary path law. The time integral of a
centered observation can have diffusive fluctuations even if its
Poisson equation has no solution in $L^2(\nu)$. The object entering
the limit is the gradient of its weak potential. For Fourier scores
the gradient is close enough to an explicit response derivative
to control the martingale approximation in a stronger norm than
the norm of convergence in law.

\passage{sub:14-4-1}

\label{ch:limits}\label{bk:27}

Retain $\Pi$, $\partial^*$, $J_t$ and $\mathcal I_t$ from
Section~\ref{sec:12-4}. For a real $G\in\dot H^{-1}$ let $V_G$
be the unique element of $\overline{\operatorname{Ran}D}$ with
$\partial^*V_G=G$. By Section~\ref{sec:10-1},
\[
 V_{\partial^*U}=\Pi U,\qquad \|V_G\|_2=\|G\|_{-1},\qquad
 V_G=\lim_{\epsilon\downarrow0}D(\epsilon+A)^{-1}G
          \quad(G\in L^2_0\cap\dot H^{-1}).
\]
The last limit is in $L^2(\nu;H)$ and $L^2_0$ denotes the centered
subspace of $L^2(\nu)$. For $T>0$, $0\le t\le1$ and $v\in H$ set
\[
 Z_T^G(t)=T^{-1/2}\mathcal I_{Tt}(G),\qquad
 M_T^G(t)=T^{-1/2}J_{Tt}(V_G),\qquad
 W_T^v(t)=T^{-1/2}W_{Tt}(v).
\]
Here $W_t(v)$ is the cylindrical Brownian motion in direction $v$.
For $G\in L^2_0\cap\dot H^{-1}$ we have
$\mathcal I_t(G)=\int_0^tG(X_r)\,\dd r$.

For continuous paths write $\|\cdot\|_\infty$ for the uniform
norm on $[0,1]$. Let $\mathcal F_\infty=\sigma(\bigcup_{u\ge0}
\mathcal F_u)$. In the rest of this section convergence to a limit $Y$
independent of the original path means that for every bounded
$\mathcal F_\infty$-measurable $H_0$ and bounded continuous path
test $\phi$,
\begin{equation}\label{fl:mix}
 \E[H_0\phi(Y_T)]\longrightarrow\E H_0\,\E\phi(Y).
\end{equation}
The limit can be realized on an independent probability space.
We use the same expectation symbol for its law.

We use the reversible martingale approximation of Kipnis and
Varadhan \cite{KV}, retaining the driving noise in the joint
limit. We first control the error uniformly in time.

For $u\in\Dom D$ and $G\in\dot H^{-1}$, put $U=V_G-Du$.
The identity \eqref{en:dir} gives
\[
 \mathcal I_t(G)-J_t(V_G)
  = u(X_0)-u(X_t)+\mathcal I_t(\partial^*U)-J_t(U).
\]
Since $\|\partial^*U\|_{-1}=\|U\|_2$, \eqref{en:max} and Doob's
inequality yield
\begin{equation}\label{fl:error}
 \E\|Z_T^G-M_T^G\|_\infty^2
 \le C\|V_G-Du\|_2^2+
       \frac C T\,\E\sup_{0\le r\le T}|u(X_r)|^2 .
\end{equation}

\begin{lemma}\label{fl:boundary}
For every $u\in\Dom D$,
\[
 \lim_{T\to\infty}\frac1T\,\E\sup_{0\le r\le T}|u(X_r)|^2=0.
\]
\end{lemma}
\begin{proof}
Put $Y_j=\sup_{j\le r\le j+1}|u(X_r)|^2$. By continuity in
\eqref{en:dir} we can take the supremum over rational times,
so stationarity gives $Y_j\stackrel{\rm law}=Y_0$. The maximal
inequalities yield $\E Y_0\le C(\|u\|_2^2+\|Du\|_2^2)$. For $\epsilon>0$,
\[
 \frac1T\E\max_{0\le j\le\lfloor T\rfloor}Y_j
 \le\epsilon+(1+1/T)\E[Y_0{\bf1}_{\{Y_0>\epsilon T\}}].
\]
Let $T$ tend to infinity and then $\epsilon$ to zero.
\end{proof}

The bracket of the approximating martingale is itself a
time integral. Its density need only be integrable.

\begin{lemma}\label{fl:ergodic}
For each $a\in L^1(\nu)$, as $T\to\infty$,
\[
 \E\sup_{0\le t\le1}
 \left|T^{-1}\int_0^{Tt} a(X_r)\,\dd r-t\E_\nu a\right|
 \longrightarrow0 .
\]
\end{lemma}
\begin{proof}
For bounded $a$ write $g=a-\E_\nu a$. Stationarity gives
\[
 \E\left|T^{-1}\int_0^{Tt}g(X_r)\,\dd r\right|^2
 =2\int_0^t(t-v)\langle g,P_{Tv}g\rangle_2\,\dd v
 \longrightarrow0
\]
by strong convergence to equilibrium for $v>0$.
Use a finite time grid and the common Lipschitz bound $\|g\|_\infty$
to take the supremum. Replacing $a$ by a truncation $a_N$ costs
at most $2\|a-a_N\|_1$ in the asserted norm.
\end{proof}

\passage{sub:14-4-2}

Consider finite families $G_i\in\dot H^{-1}$, $1\le i\le d$,
and $v_j\in H$, $1\le j\le l$.
\begin{theorem}\label{fl:general}
For $G\in\dot H^{-1}$, as $T\to\infty$,
\begin{equation}\label{fl:approx}
 \E\|Z_T^G-M_T^G\|_\infty^2\longrightarrow0 .
\end{equation}
Moreover,
$\big((Z_T^{G_i})_{i=1}^d,(W_T^{v_j})_{j=1}^l\big)$ converges in
$C([0,1];\R^{d+l})$ in the sense of \eqref{fl:mix} to a
centered Brownian vector whose covariance at time one is
\begin{equation}\label{fl:matrix}
 \begin{pmatrix}
 (2\langle V_{G_i},V_{G_k}\rangle_2)_{i,k}
   &(\sqrt2\langle V_{G_i},v_j\rangle_2)_{i,j}\\
 (\sqrt2\langle v_j,V_{G_k}\rangle_2)_{j,k}
   &(\langle v_j,v_r\rangle_H)_{j,r}
 \end{pmatrix}.
\end{equation}
\end{theorem}
\begin{proof}
Let $E_A$ be the spectral resolution of $A$. For
$G\in L^2_0\cap\dot H^{-1}$ set $u_n=A^{-1}E_A([1/n,n])G$. Then
\[
 \|V_G-Du_n\|_2^2
   =\int_{(0,\infty)\setminus[1/n,n]}x^{-1}\,\mu_G(\dd x)
    \longrightarrow0 ,
\]
where $\mu_G(B)=\|E_A(B)G\|_2^2$. For general $G$ take $u_n\in\Dom D$
such that $Du_n\to V_G$ in $L^2$. Apply \eqref{fl:error} and
Lemma~\ref{fl:boundary} first at fixed $n$, then let $n\to\infty$.

It remains to treat the vector $N_T$ with coordinates $M_T^{G_i}$
and $W_T^{v_j}$. Its integrands before rescaling are the fields
$U_i=\sqrt2 V_{G_i}$ and $U_{d+j}=v_j$. If $Q$ denotes
\eqref{fl:matrix}, Lemma~\ref{fl:ergodic} gives
\[
 \langle N_T^i,N_T^j\rangle_t
 =T^{-1}\int_0^{Tt}\langle U_i(X_r),U_j(X_r)\rangle_H\,\dd r
 \longrightarrow tQ_{ij}
 \quad\text{in }L^1(\Prob;C[0,1]).
\]
No invertibility of $Q$ is needed. This convergence implies
tightness in the uniform topology.
Indeed each coordinate is a Brownian motion
at its own bracket by the continuous martingale time change
\cite[Chapter V]{RY}, extending the Brownian motion beyond its
terminal clock if necessary. On the event that this clock differs
uniformly from $tQ_{ii}$ by at most $\eta<1$, increments over
time steps of length $\delta$ are bounded by the Brownian modulus
on $[0,Q_{ii}+1]$ at scale $Q_{ii}\delta+2\eta$.
The exceptional probability tends to zero for each $\eta$.

To verify \eqref{fl:mix}, first take $H_0$ measurable at a fixed
time $r_0$. Let $\xi$ be a deterministic vector step function
on $[0,1]$. The integral over $[0,r_0/T]$ against $N_T$ tends to
zero in $L^2$. Start the scalar martingale
$Y_T=\int \xi^\top\dd N_T$ at $r_0/T$ and stop when its bracket
reaches $1+q$, where $q=\int_0^1\xi^\top Q\xi\,\dd t$.
In fact if $\xi$ has values $\xi_l$ on intervals $(s_l,s_{l+1}]$
and $B_T$ is the bracket matrix of $N_T$, then
\[
 \left|\sum_l\xi_l^\top(B_T(s_{l+1})-B_T(s_l))\xi_l-q\right|
 \le 2\sup_{s\le1}\|B_T(s)-sQ\|\sum_l|\xi_l|^2 .
\]
The right side tends to zero in $L^1$, and the omitted initial
bracket has expectation $O(r_0/T)$. Thus the stopping probability
tends to zero and the stopped terminal bracket tends in probability
to $q$. By It\^o's formula the
bounded exponential $\exp(\ii Y_T+\langle Y_T\rangle/2)$ is a
martingale for the rescaled filtration. Thus
\[
 \E\left[H_0\exp\left(\ii\int_0^1\xi^\top\dd N_T\right)\right]
      \longrightarrow e^{-q/2}\E H_0 .
\]
Letting $r_0\uparrow\infty$ and using
$\E[H_0\mid\mathcal F_{r_0}]\to H_0$ in $L^1$ gives
this identity for every bounded $\mathcal F_\infty$ test. For
nonnegative tests of positive mean, normalize the test to a
probability density. Tightness persists under this bounded change
of law, and the characteristic functions identify the unique
limit. Decompose signed tests and apply \eqref{fl:approx} to
finish the proof.
\end{proof}

\begin{example}
For a centered $f\in\Dom A$ take $G=Af$. Then $V_G=Df$ and
the approximating martingale has variance $2t\mathcal E(f)$
at time $t$ on the rescaled clock. Its covariance with
$W_T^v(t)$ is
\[
 \sqrt2\,t\,\E_\nu\langle Df,v\rangle_H
      =\sqrt2\,t\,\E_\nu[f\rho_v].
\]
Here stationarity gives the first identity and the adjoint
relation gives the second. Thus the joint limit records the
response to a deterministic field.
\end{example}

\subsection{The field of Fourier scores}\label{sec:14-5}
For the divergence of a deterministic direction $v$ the
integrand of the approximating martingale is determined by
$\Pi v$. Even a single Fourier mode has a nonzero component
orthogonal to the gradients. We calculate the two components
of the limiting covariance and ask in which sequence spaces
all the modes can be retained at once.

\passage{sub:14-5-1}

Put $j=(n,\tau)$ with $n\ge2$, $\tau\in\{c,s\}$ and write
\[
 \rho_j=\delta e_j,\quad \theta_n=\|\rho_{n,c}\|_{-1}^2,\quad
 Z_T=(Z_T^{\rho_j})_j,\quad M_T=(M_T^{\rho_j})_j,\quad
 \alpha_\kappa=\frac{1+6(\sqrt\kappa/2+2/\sqrt\kappa)^2}{12}.
\]
Let $w_n>0$ and write $\ell^2(w)$ for the real sequence space of
norm $\|x\|_w^2=\sum_{n,\tau} w_n |x_{n,\tau}|^2$ and
$\ell_s^2$ for $w_n=n^{2s}$. Denote truncation at frequency $N$
by $P_{\le N}$. On the limit space take mutually independent
standard Brownian motions $(B_j,\widetilde B_j)_j$ and put
\[
 Z_j=\sqrt2\,\theta_n B_j+
          \sqrt{2\theta_n(1-\theta_n)}\,\widetilde B_j .
\]
Indeed $0\le\theta_n\le1$ since $V_{\rho_j}=\Pi e_j$.

For $n\ge2$ set $g_n=\alpha_\kappa+2/(n^2-1)$. By the rotational
orthogonality and estimates of Section~\ref{sec:10-2},
\begin{align}
 \langle V_{\rho_j},e_i\rangle_2
 &=\langle V_{\rho_j},V_{\rho_i}\rangle_2
   ={\bf1}_{\{i=j\}}\theta_n,\qquad j=(n,\tau),\label{fl:proj}\\
 \|\rho_j\|_2^2&=g_n,\qquad
 n^{-2}\mathcal E(\rho_j)=\alpha_\kappa/2+O_\kappa(1/n),\notag\\
 n^2\theta_n&=2\alpha_\kappa+O_\kappa((\log n)/n),\qquad
 \|\rho_j\|_\infty\le C_\kappa\sqrt n .\label{fl:bounds}
\end{align}
The first identity uses $\Pi^2=\Pi=\Pi^*$, and the second
pairing follows by polarization of the inverse spectral form.

\begin{lemma}\label{fl:gain}
For $j=(n,\tau)$ with $n\ge2$ we have $0<\theta_n<1$ and,
uniformly in $T>0$,
\begin{equation}\label{fl:precise}
 \E\|Z_T^{\rho_j}-M_T^{\rho_j}\|_\infty^2
 \le C_\kappa n^{-3}\big(\log n+T^{-1}\big).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{fl:proj}, $\theta_n=0$ would imply
$V_{\rho_j}=0$, contradicting $\|\partial^*V_{\rho_j}\|_2^2
=\|\rho_j\|_2^2=g_n>0$. If $\theta_n=1$, then
$\Pi e_j=e_j$ and there are real cylinders $f_k$ with
$Df_k\to e_j$ in $L^2(\nu;H)$. We use the commutator identity
for a sum of brackets whose total is horizontal. For finite horizontal
$u_a,v_a$ with $w=\sum_a[u_a,v_a]\in H$ one has
\[
 \langle e_j,w\rangle_H
 =\lim_k\sum_a\E_\nu[(\delta u_a)D_{v_a}f_k
                      -(\delta v_a)D_{u_a}f_k]=0 .
\]
Indeed each score is centered and every directional derivative
on the right converges to a constant in $L^2$. Horizontality is
required of the sum $w$, since the individual brackets may
contain low modes. In the complexification,
the bracket of $e^{\ii(n+2)x}$ and $e^{-2\ii x}$ is
$\ii(n+4)e^{\ii nx}$. Its real and imaginary parts are such
sums, giving a contradiction.

For $u=2\rho_j/n^2$, duality and \eqref{fl:bounds} give
\[
 \|V_{\rho_j}-Du\|_2^2
 =\theta_n-\frac{4g_n}{n^2}+\frac{4\mathcal E(\rho_j)}{n^4}
 \le C_\kappa\frac{\log n}{n^3}.
\]
By stationarity on rational times and continuity,
$\sup_{r\le T}|u(X_r)|\le\|u\|_\infty$ almost surely.
Apply \eqref{fl:error} using $\|u\|_\infty^2\le C_\kappa n^{-3}$.
\end{proof}

\passage{sub:14-5-2}

Put $C_n(v)=g_n^{-1}\langle\rho_{n,c},P_{v/n^2}\rho_{n,c}\rangle_2$
for $v\ge0$, and
\[
 h_0(v)=2-\frac4v(1-e^{-v/2}),\quad v>0,\qquad h_0(0)=0.
\]
The quantity $v=n^2Tt$ compares the observation interval
with the relaxation time of the score. Write
$\log_+ r=\max(0,\log r)$ and let $\|\cdot\|_{1/2}$ denote the
norm of $\ell_{1/2}^2$. Take $j=(n,\tau)$, $n\ge2$.

\begin{proposition}\label{fl:var}
For $T>0$ and $0<t\le1$,
\begin{equation}\label{fl:finite}
 \E|Z_T^{\rho_j}(t)|^2
 =\frac{2g_n t}{n^2}\left(h_0(v)+
     O_\kappa\left((1\wedge v)\frac{\log n}{n}\right)\right).
\end{equation}
Uniformly in $T,t$ and $N\ge2$,
\begin{equation}\label{fl:log}
 \E\|P_{\le N}Z_T(t)\|_{1/2}^2
 =8\alpha_\kappa t\log_+\!\left(N(1\wedge\sqrt{Tt})\right)+O_\kappa(t).
\end{equation}
\end{proposition}
\begin{proof}
Stationarity and symmetry give
\[
 \E|Z_T^{\rho_j}(t)|^2=
 \frac{2g_n t}{n^2}\int_0^v (1-r/v)C_n(r)\,\dd r .
\]
With $e^{-r/2}$ in place of $C_n(r)$ the integral is $h_0(v)$.
By \eqref{hi4:cov},
\[
 \left|\int_0^v(1-r/v)(C_n(r)-e^{-r/2})\,\dd r\right|
 \le\min\{v\|C_n-e^{-\cdot/2}\|_\infty,\|C_n-e^{-\cdot/2}\|_1\}
 \le C_\kappa(1\wedge v)\frac{\log n}{n}.
\]
This proves \eqref{fl:finite}. Summing over both coordinates gives
$4\alpha_\kappa t\sum_{2\le n\le N}h_0(n^2Tt)/n+O_\kappa(t)$, since
$\sum n^{-2}\log n<\infty$. For $n\le (Tt)^{-1/2}$ use
$0\le h_0(n^2Tt)\le n^2Tt/2$. Above this threshold the error
from replacing $h_0$ by $2$ is bounded in the sum by
\[
 \frac4{Tt}\sum_{n>(Tt)^{-1/2},\ n\ge2}n^{-3}\le C .
\]
The harmonic sum gives \eqref{fl:log}.
\end{proof}

\passage{sub:14-5-3}

The logarithm in \eqref{fl:log} suggests a subtraction at
the critical index. For the Gaussian field $Z$ on the limit
space put
\[
 H_{\infty,N}(t)=\|P_{\le N}Z(t)\|_{1/2}^2-8\alpha_\kappa t\log N.
\]

\begin{proposition}\label{fl:ren}
There exists a continuous process $H_\infty$ on the limit
space with $\E\|H_\infty\|_\infty^2<\infty$ such that
\[
 \|H_{\infty,N}-H_\infty\|_\infty\longrightarrow0
 \quad\text{almost surely and in }L^2 .
\]
\end{proposition}
\begin{proof}
The expectations converge uniformly after subtraction, by
$\sum_{n\ge2}|4n\theta_n-8\alpha_\kappa/n|<\infty$.
For the centered terms put
$Y_n(t)=n\sum_\tau(Z_{n,\tau}(t)^2-2\theta_n t)$.
These are independent continuous martingales with
$\E Y_n(1)^2=16 n^2\theta_n^2$. For $m\le N$,
\[
 \E\max_{m\le k\le N}
      \left\|\sum_{n=m}^k Y_n\right\|_\infty^2
 \le4\E\left\|\sum_{n=m}^N Y_n\right\|_\infty^2
 \le256\sum_{n=m}^N n^2\theta_n^2\le C_\kappa/m .
\]
The first application of Doob's inequality uses the submartingale
of the uniform norms in the index $k$, by conditional Jensen.
The second uses the martingale in time. This gives the $L^2$
Cauchy property. Let $N\to\infty$ and sum the probability bounds
along dyadic $m$ to obtain the almost sure Cauchy property.
\end{proof}

Let $J_0$ be a finite set of real modes. In the following
limits $T\to\infty$ and the difference $Z_T-M_T$ is formed
coordinate by coordinate.
\begin{theorem}\label{fl:scores}
If $\sum_n w_n/n^2<\infty$, then
\begin{equation}\label{fl:sjoint}
 (Z_T,(W_T^{e_j})_{j\in J_0})\ \Longrightarrow\
 (Z,(B_j)_{j\in J_0})
 \quad\text{in } C([0,1];\ell^2(w)\times\R^{J_0})
\end{equation}
in the sense of \eqref{fl:mix}. If the sum diverges, then for every $N(T)\to\infty$ and
each fixed $0<t\le1$,
\begin{equation}\label{fl:escape}
 \|P_{\le N(T)} Z_T(t)\|_w\longrightarrow\infty
                        \quad\text{in probability}.
\end{equation}
The difference of the coordinate sequences satisfies
\begin{equation}\label{fl:better}
 \E\sup_{0\le t\le1}\|Z_T(t)-M_T(t)\|_w^2\longrightarrow0
 \quad\text{if }\sum_n w_n\frac{\log n}{n^3}<\infty.
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{fl:proj}, the covariance matrix \eqref{fl:matrix} on
any finite list of modes agrees with the displayed realization
of $(Z_j,B_j)_j$. Theorem~\ref{fl:general} gives convergence
of every finite truncation. By \eqref{en:max} and Doob's
inequality,
\[
 \sup_{T>0}\E\sum_{n>N,\tau}w_n\|Z_T^{\rho_{n,\tau}}\|_\infty^2
   +\E\sum_{n>N,\tau}w_n\|Z_{n,\tau}\|_\infty^2
 \le C\sum_{n>N}w_n\theta_n .
\]
Under the summability hypothesis this tends to zero, so both
sequences have continuous versions in $\ell^2(w)$. The estimate
persists under bounded changes of probability density. Approximate
by the finite truncations in the bounded Lipschitz tests under
each such probability measure. This gives \eqref{fl:sjoint}
and \eqref{fl:mix} by decomposition of the weight.

If the sum diverges, then for $t>0$,
\[
 \E e^{-\|P_{\le m}Z(t)\|_w^2}
    =\prod_{n=2}^m(1+4t w_n\theta_n)^{-1}\longrightarrow0,
\]
since $\sum_n w_n\theta_n=\infty$ by \eqref{fl:bounds}.
Here we used the two independent coordinates at each frequency
and $\log(1+x)\ge(\log2)\min(x,1)$ for $x\ge0$.
For each $m$, $N(T)\ge m$ eventually. Thus for $R>0$,
\[
 \limsup_{T\to\infty}
 \Prob\{\|P_{\le N(T)}Z_T(t)\|_w\le R\}
 \le e^{R^2}\E e^{-\|P_{\le m}Z(t)\|_w^2}
\]
by convergence of the first $m$ frequencies. Let $m\to\infty$
to obtain \eqref{fl:escape}. Finally, \eqref{fl:precise} provides a
summable majorant for the weighted squared errors when $T\ge1$
under the hypothesis of \eqref{fl:better}. Each coordinate error
vanishes by \eqref{fl:approx}. Dominated convergence proves the
asserted bound and the same summability constructs the continuous
version of the difference.
\end{proof}

Thus \eqref{fl:sjoint} holds exactly for $s<1/2$ in $\ell_s^2$,
and for $w_n=n/(\log n)^\beta$ exactly for $\beta>1$.
The remainder in \eqref{fl:better} has a continuous version
already in $\ell_s^2$ for every $s<1$.

In the approximation of $\mathcal I_t(G)$, the field $V_G$
minimizes the norm subject to $\partial^* V_G=G$. What happens
when a stochastic integral is given and only the terminal state
is retained?\par

\EndHeading{Notes and comments}
For the Clark--Ocone formula on Wiener space see \cite{N}.
Here the initial welding is random. Even when the terminal variable
is a function of the initial state and of the Brownian motion, the
initial term in the representation is a conditional expectation.
For estimates of continuous martingales and their exponentials see
\cite{RY,Kaz}.

The construction of the innovations follows the method of
Fujisaki, Kallianpur and Kunita \cite{FKK}. The approximation of
additive functionals uses the reversible argument of Kipnis and
Varadhan \cite{KV}. For the Fourier scores, the estimates of
Section~\ref{sec:10-2} permit one to control the errors for a
whole sequence of modes.
\chapter{Stochastic calculus on path space}\label{pt:VI}

Let $X$ be the stationary welding diffusion and let $f$ be a
smooth state cylinder. We know how to represent $f(X_T)$ by a
stochastic integral. Its integrand at time $s<T$ involves the
horizontal gradient of $P_{T-s}f$ at $X_s$. Can we obtain the
same integrand by first differentiating $f$ at $X_T$ and then
taking a conditional expectation?

To answer this question we transport the terminal differential
back to time $s$. This construction gives a derivative of
functions of the whole path. Its predictable projection yields
the martingale integrand. We shall also calculate the orthogonal
remainder for stochastic integrals and use the adjoint of the
derivative to integrate anticipating processes.

A second question concerns the information carried by the driving
Brownian motion. With the initial welding given, repeated
martingale representation gives the projection of a path variable
onto the noise. The error of this projection will provide tests
for recovery of the path.

\section{Parallel transport and the heat equation}\label{ch:15}

Suppose that we observe a stochastic integral only through the
welding at the terminal time. Which functions of the welding can
occur as conditional means of the integral? The backward heat
equation gives both the range of this projection and the integral
of least variance for a prescribed mean.

The projection formula involves the gradient of the heat
semigroup. To express this gradient in terms of the differential
of the terminal function we construct parallel transport along
the path. The connection mixes the horizontal directions with
three low modes. These give a correction to the heat equation for
covectors and will also enter the study of closed one-forms and
fractional capacities.

\subsection{Terminal projections of stochastic integrals}\label{sec:15-1}
Fix $T>0$. We use the stationary law $\Prob$ of $X$ and its completed
natural filtration $(\mathcal F_t)_{0\le t\le T}$. By
Lemma~\ref{mr:raw}, $\mathcal F_0$ is generated by $X_0$ and the
null sets of the full path space.

\passage{sub:15-1-1}

\label{ch:transfer}\label{bk:28}

Put $A=\delta D$, $L=-A$, $P_t=e^{-tA}$ and $Q_t=e^{-tD\delta}$.
The first semigroup acts on $L^2(\nu)$, the second on $L^2(\nu;H)$.
Let $(e_j)$ be the real orthonormal response frame and
$W^j=W(e_j)$ the Brownian coordinates of Theorem~\ref{ito:noise}.
Our normalization is
\begin{equation}\label{tf:state}
 \dd f(X_t)=Lf(X_t)\,\dd t+\sqrt2\langle Df(X_t),\dd W_t\rangle_H,
 \qquad f\in\Dom A .
\end{equation}
Put $j_t f=f(X_t)$ and write $j_t^*F$ for the state function
representing $\E[F\mid X_t]$, also for Hilbert-valued variables.
We write $\mathcal P_T^2(H)$ for the space of predictable processes
modulo $\dd s\,\dd\Prob$-null sets with
\[
 \|U\|_{\mathcal P_T^2}^2=\E\int_0^T|U_s|_H^2\,\dd s<\infty,
 \qquad I_t(U)=\int_0^t\langle U_s,\dd W_s\rangle_H,\quad t\le T .
\]
For $U\in\mathcal P_T^2(H)$ choose $\bar U_s=j_s^*U_s$ by conditioning
on $(s,X_s)$ under $T^{-1}\dd s\,\dd\Prob$.

\begin{definition}\label{tf:projection}
The terminal projection $B_T$ and its associated state field $K_T$ are
\[
 B_TU=j_T^*I_T(U),\qquad
 K_TU=\sqrt2\int_0^T Q_{T-s}\bar U_s\,\dd s .
\]
\end{definition}

For example, if $U_s=v$ for a fixed $v\in H$, then
\[
 (B_TU)(X_T)=\E[W_T(v)\mid X_T],\qquad
 K_TU=\sqrt2\int_0^TQ_rv\,\dd r .
\]
In general the integral defining $K_T$ is a Bochner integral in $L^2(\nu;H)$.
The It\^o isometry and conditional Jensen inequality give
\[
 \|B_TU\|_2\le\|U\|_{\mathcal P_T^2},\qquad
 \|K_TU\|_2\le\sqrt{2T}\,\|U\|_{\mathcal P_T^2}.
\]
To test whether a field $V\in L^2(\nu;H)$ has a divergence, choose
$U_s^V=(Q_sV)(X_s)$. Approximation by step functions in time and
stationarity give a predictable representative. This choice makes
$Q_{T-s}\bar U_s^V=Q_TV$ independent of $s$.

Observation of the whole path recovers even the driving noise.
For $f\in\cC$ put
\[
 M_t^f=j_t f-j_0 f+\int_0^t(A f)(X_s)\,\dd s .
\]
By Section~\ref{sub:2-5-4} these are continuous square integrable
martingales. Their brackets are given by
\begin{equation}\label{tf:bracket}
 \dd\langle M^f,M^g\rangle_t=
                   2\langle Df(X_t),Dg(X_t)\rangle_H\,\dd t .
\end{equation}

Take finite families $f_i\in\cC$ and bounded predictable scalar
processes $a_i$.

\begin{proposition}\label{tf:recover}
The assignment
\[
 \sum_i a_i(s) D f_i(X_s)\longmapsto
              2^{-1/2}\sum_i\int_0^T a_i(s)\,\dd M_s^{f_i}
\]
has a unique isometric extension to $\mathcal P_T^2(H)$. It equals
$I_T$ and sends $\mathbf1_{(0,t]}v$ to $W_t(v)$ for $v\in H$.
\end{proposition}
\begin{proof}
At each state $h$ the gradients of $J_{1,b}$, for $b$ ranging
over a real trigonometric basis, are total in $H$. Indeed if
$v\in H$ annihilates them then, since $H\subset H^1(\T)$,
\[
 \int_\T v'(x)b(h(x))\,\lambda(\dd x)=0
\]
first by approximation of $v$ and then for every $b\in C(\T)$
by uniform approximation. Composition with $h$ is onto $C(\T)$.
Thus $v$ is constant and its mean is zero. These gradient fields
have predictable versions by finite coordinate approximation.
If $U$ is orthogonal to the displayed domain, testing against
all bounded predictable coefficients gives
\[
 \langle U_s,DJ_{1,b}(X_s)\rangle_H=0
 \quad\dd s\,\dd\Prob\text{-a.e.}
\]
The exceptional set can be chosen independently of $b$ in the
countable basis. Thus $U=0$. Equation \eqref{tf:bracket} gives
the isometry on this dense domain.

Denote the extension up to $t$ by $N_t(U)$. Doob's inequality
gives convergence in $L^2(\Prob;C[0,T])$ under approximation of
the inputs. Passing to the limit in the martingale products in
$L^1$ yields
\[
 \langle N(U),N(V)\rangle_t
    =\int_0^t\langle U_s,V_s\rangle_H\,\dd s .
\]
On constant inputs the bracket matrix of any finite orthonormal
system is $tI$. L\'evy's characterization gives a cylindrical
Brownian motion $v\mapsto N_\cdot(v)$. For predictable steps $a$,
$N_t(aU)=\int_0^t a_s\,\dd N_s(U)$, first on the initial domain
and then by isometry. Hence $N$ is integration against this
Brownian motion. By \eqref{tf:state} it agrees with $I$ on the
dense domain, so $N_t(v)=W_t(v)$.
\end{proof}

\passage{sub:15-1-2}

Write $E_A$ for the spectral resolution of $A$. By polar decomposition
$D=U_A A^{1/2}$, where $U_A$ of Section~\ref{sec:14-3} is isometric on $L^2_0(\nu)$, the
mean-zero subspace, and $U_A 1=0$. Here $\ker A=\R1$ by
\cite[Theorem 1.6]{D}. Thus for $t>0$,
\begin{align*}
 Q_t&=I-U_A U_A^*+U_A P_tU_A^*,&
 DP_t&=Q_tD\quad\text{on }\Dom D,\\
 \delta Q_t&=A^{1/2}P_tU_A^*,&
 \|\delta Q_t\|_{2\to2}&\le(2et)^{-1/2}.
\end{align*}
Thus $Q_t$ fixes $\ker\delta$ and $\delta Q_t=P_t\delta$ on
$\Dom\delta$. The other ingredient in the proof is the backward
martingale of a terminal observation.

\begin{lemma}\label{tf:back}
If $f\in L^2(\nu)$, then in $L^2(\Prob)$
\[
 j_T f=j_0 P_Tf+\sqrt2\int_0^T
                  \langle DP_{T-s} f(X_s),\dd W_s\rangle_H .
\]
\end{lemma}
\begin{proof}
Evaluate \eqref{ito:terminal} at $T$. The endpoint passage from
$T-\epsilon$ follows from the isometry and the two identities
\begin{align*}
 2\int_0^T\|DP_r f\|_2^2\,\dd r&=\|f\|_2^2-\|P_T f\|_2^2,\\
 \|j_T f-j_{T-\epsilon}P_\epsilon f\|_2^2
    &=\|f\|_2^2-\|P_\epsilon f\|_2^2.
\end{align*}
A deterministic square integrable time-state function evaluated
at $X_s$ has a predictable representative by approximation with
time steps times continuous bounded state functions and stationarity.
\end{proof}

We return to the conditional expectation given the terminal state.

\begin{theorem}\label{tf:main}
For $U\in\mathcal P_T^2(H)$ and $f\in L^2(\nu)$,
\begin{align}
 K_TU&\in\Dom\delta,\qquad B_TU=\delta K_TU,\label{tf:adj}\\
 B_T^*f&=\big(\sqrt2\,(DP_{T-s}f)(X_s)\big)_{0<s<T},
 \qquad B_TB_T^*=I-P_{2T}.\label{tf:cois}
\end{align}
If $V\in L^2(\nu;H)$, then
\begin{align}
 (\sqrt2\,T)^{-1}B_TU^V&=\delta Q_TV,\label{tf:exact}\\
 V\in\Dom\delta
 &\iff \liminf_{T\downarrow0}T^{-1}\|B_TU^V\|_2<\infty .
 \label{tf:test}
\end{align}
For $V\in\Dom\delta$ the left side of \eqref{tf:exact} tends to
$\delta V$ in $L^2(\nu)$ as $T\downarrow0$.
\end{theorem}
\begin{proof}
Pair Lemma~\ref{tf:back} with $I_T(U)$. The initial term vanishes
and the isometry gives
\[
 \langle f,B_TU\rangle_2
  =\sqrt2\int_0^T\langle DP_{T-s}f,\bar U_s\rangle_2\,\dd s .
\]
This identifies $B_T^*$. By polarization,
\[
 \langle B_T^*f,B_T^*g\rangle_{\mathcal P_T^2}
 =\langle f,g\rangle_2-\langle P_Tf,P_Tg\rangle_2
 =\langle f,(I-P_{2T})g\rangle_2 .
\]
For $f\in\Dom D$, use $DP_{T-s}f=Q_{T-s}Df$ to obtain
\[
 \langle Df,K_TU\rangle_2=\langle f,B_TU\rangle_2,\qquad
 |\langle f,B_TU\rangle_2|\le \|f\|_2\|U\|_{\mathcal P_T^2}.
\]
This proves \eqref{tf:adj}, and $K_TU^V=\sqrt2\,T Q_TV$ gives
\eqref{tf:exact}. If the lower limit in \eqref{tf:test} is finite,
take $T_n\downarrow0$ along which $\delta Q_{T_n}V$ is bounded.
After passage to a subsequence,
\[
 Q_{T_n}V\longrightarrow V,\qquad \delta Q_{T_n}V\rightharpoonup g .
\]
Weak closedness of the graph gives $V\in\Dom\delta$ and $\delta V=g$.
Conversely, for $V\in\Dom\delta$, $\delta Q_TV=P_T\delta V\to\delta V$
in norm.
\end{proof}

In particular, a divergence-free field is invisible at the terminal
time. Indeed $Q_sV=V$ on $\ker\delta$, whence
\[
 B_TU^V=0,\qquad \E I_T(U^V)^2=T\|V\|_2^2 .
\]

For a constant field $v\in H$ we can use the Brownian coordinate
itself. With $b_t(X_t)=\E[W_t(v)\mid X_t]$, the isometry and
\eqref{fd:const} give, for $f\in L^2(\nu)$,
\[
 \langle f,b_t\rangle_2
   =\sqrt2\int_0^t\langle DP_s f,v\rangle_{L^2(\nu;H)}\,\dd s
   =\sqrt2\int_0^t\langle f,P_s\rho_v\rangle_2\,\dd s .
\]
By strong continuity,
\[
 \frac{b_t}{\sqrt2\,t}=\frac1t\int_0^t P_s\rho_v\,\dd s
                \longrightarrow \rho_v\quad\text{in }L^2(\nu)
                \qquad(t\downarrow0).
\]

\passage{sub:15-1-3}

We now prescribe the terminal projection and minimize the variance
of the integral. For $g\in L^2_0(\nu)$ put
\[
 \mu_g(S)=\|E_A(S)g\|_2^2,\qquad
 \|g\|_{-1}^2=\int_{(0,\infty)}x^{-1}\,\mu_g(\dd x),\qquad
 m_T(g)=\inf_{B_T U=g}\|U\|_{\mathcal P_T^2}^2 .
\]
The infimum of the empty set is infinite. By the It\^o isometry,
$m_T(g)$ is the least possible variance in this class when the
infimum is attained. For $\|g\|_{-1}<\infty$
write $V_g=U_A A^{-1/2}g$, the field of least norm with divergence
$g$ by Theorem~\ref{op:pot}.

\begin{theorem}\label{tf:min}
For $T>0$,
\[
 \operatorname{Ran}B_T=\operatorname{Ran}\delta
   =\{g\in L^2_0(\nu):\|g\|_{-1}<\infty\}.
\]
If $g$ belongs to this space, the minimum is attained by a unique
$U^{T,g}$, and
\begin{align}
 m_T(g)&=\int_{(0,\infty)}\frac{\mu_g(\dd x)}{1-e^{-2Tx}},\notag\\
 0&\le m_T(g)-\frac{\|g\|_{-1}^2}{2T}\le\|g\|_2^2,\notag\\
 \lim_{T\downarrow0}
 \left(m_T(g)-\frac{\|g\|_{-1}^2}{2T}\right)&=\tfrac12\|g\|_2^2,
 \label{tf:cost}\\
 \lim_{T\downarrow0}
 \int_0^1\E\big|\sqrt2\,T U_{rT}^{T,g}-V_g(X_0)\big|_H^2\,\dd r&=0 .
 \label{tf:limit}
\end{align}
\end{theorem}
\begin{proof}
Write $C_T=I-P_{2T}$ and $g_n=E_A([1/n,n])g$.
For $U_n=B_T^* C_T^{-1}g_n$ we have
\[
 B_TU_n=g_n,\qquad
 \|U_n\|^2_{\mathcal P_T^2}
 =\langle C_T^{-1}g_n,g_n\rangle_2
 =\langle U_n,U\rangle_{\mathcal P_T^2}\quad(B_TU=g).
\]
Thus $\|U_n\|_{\mathcal P_T^2}\le\|U\|_{\mathcal P_T^2}$ for
any solution $U$. Conversely, for $m>n$, orthogonality of disjoint
spectral bands gives
\[
 \|U_m-U_n\|_{\mathcal P_T^2}^2
 =\|U_m\|_{\mathcal P_T^2}^2-\|U_n\|_{\mathcal P_T^2}^2 .
\]
Under this bound the limit exists, solves the equation and belongs
to $(\ker B_T)^\perp$. It is therefore the unique minimizer.
Constants are orthogonal to the range, and monotone convergence gives
\[
 \sup_n\|U_n\|_{\mathcal P_T^2}^2=
 \int_{(0,\infty)}(1-e^{-2Tx})^{-1}\,\mu_g(\dd x).
\]
The bound
\[
 0\le(1-e^{-y})^{-1}-y^{-1}\le1,\qquad y>0
\]
and the limit $1/2$ at zero give the range and \eqref{tf:cost}.

For $0\le r<1$ set $b_r(y)=y e^{-(1-r)y/2}/(1-e^{-y})$.
By \eqref{tf:cois}, $\sqrt2\,T U_{rT}^{T,g}$ is the evaluation at
$X_{rT}$ of $U_A b_r(2TA) A^{-1/2}g$, first for $g_n$ and then
in $L^2(\dd r\,\dd\Prob;H)$. By stationarity the squared distance
to $V_g(X_{rT})$ in this space is
\[
 \int_{(0,\infty)}\frac{\mu_g(\dd x)}{x}
       \int_0^1 |b_r(2Tx)-1|^2\,\dd r .
\]
The inner integral tends to zero and is bounded by $C(1+Tx)$
since $\int_0^1 b_r(y)^2\,\dd r=y/(1-e^{-y})$. Use dominated
convergence for $T\le1$. Finally
$\E|V_g(X_s)-V_g(X_0)|^2=2\langle V_g,(I-P_s)V_g\rangle_2\to0$,
where $P_s$ acts componentwise. This proves \eqref{tf:limit}.
\end{proof}

\begin{example}\label{tf:band}
Let $g=E_A([a,b])g$, where $0<a<b<\infty$. Then
\[
 \frac{\|g\|_2^2}{1-e^{-2Tb}}\le m_T(g)
       \le\frac{\|g\|_2^2}{1-e^{-2Ta}} .
\]
In particular, on this spectral subspace the cost at large times
tends uniformly to $\|g\|_2^2$ on the unit ball. At small times the
leading term is the cost of solving $\delta V=g$, divided by $2T$.
\end{example}

\subsection{Orthogonal parallel transport}\label{sec:15-2}
The semigroup $Q_t$ suffices to project an integral. To compare
two covectors along a path \emph{before} taking a conditional
expectation, we need a transport that preserves their lengths.

\passage{sub:15-2-1}

\label{ch:transport}\label{bk:29}

The driving directions are horizontal, but the metric connection
mixes horizontal and low modes. Accordingly let $\HH$ be the
orthogonal sum of $H$ and the three-dimensional space with
orthonormal basis $1,\cos x,\sin x$. In the complexification
let $l_p(x)=e^{\ii px}$, $p\in\Z$, with squared norm
$\omega_0=1$, $\omega_{\pm1}=2$, $\omega_p=|p|^3-|p|$ for
$|p|\ge2$. Identify vectors and covectors by the real metric.
The connection matrices of \cite[(3.4)]{U} extend complex
linearly on finite Fourier vectors by
\begin{equation}\label{tr6:matrix}
 \Xi_{l_p}l_q=\frac{\ii}{2}\left(p-q-
  \frac{(p+2q)\omega_p+(2p+q)\omega_q}{\omega_{p+q}}\right)l_{p+q}.
\end{equation}
They are skew on the real frame for real input. Write
$\Xi_j=\Xi_{e_j}$ for the horizontal noise directions, $D_j=D_{e_j}$
and $\rho_j=\delta e_j$. Let $\nabla_H$ denote the closure on
finite Fourier sums with cylinder coefficients of
\[
 \nabla_j Y=D_jY+\Xi_jY,\qquad
 \nabla_H Y=(\nabla_jY)_j\in H\otimes\HH .
\]
Its target fibre is identified with the Hilbert--Schmidt operators
$H\to\HH$. We use $L^2$ with respect to $\nu$ for state fields.
Set
\[
 B_\nabla=\nabla_H^*\nabla_H,\qquad T_t^\nabla=e^{-tB_\nabla}.
\]
We verify closability below.

Let $P_N^{\rm f}$ be the orthogonal projection onto the full
fibre modes $|p|\le N$, and put
$\Xi_j^N=P_N^{\rm f}\Xi_jP_N^{\rm f}$. Use the currents of
Section~\ref{sec:14-3},
\[
 \xi_t^j=S_t(e_j)=\sqrt2 W_t^j-\int_0^t\rho_j(X_r)\,\dd r .
\]
For $s\le t$, start $U^N_{s,s}=I$ and solve in the Stratonovich
sense
\begin{equation}\label{tr6:finite}
 \dd U^N_{s,t}=\sum_j U^N_{s,t}\Xi_j^N\circ\dd\xi_t^j .
\end{equation}
Only frequencies up to $2N$ occur. The solution is orthogonal by
skew symmetry and equals the identity on the complementary modes.
All transport identities below hold almost surely. Continuity of
operator families in the strong topology means continuity on
each fixed vector on a common event of probability one.
Write $\mathfrak r_T X=(X_{T-r})_{0\le r\le T}$ for time reversal.
The sigma-field of a segment is the completion of
$\sigma(X_r:s\le r\le t)$.

We compare the adjoints of two truncations. A weak limit of unit
vectors may lose norm. The following estimates control the part
of a transported vector at high frequencies and yield convergence
in norm. Time reversal will then give convergence for the transports
themselves.

For a fixed finite Fourier vector $v$,
$\sum_j\|\Xi_j v\|^2<\infty$ by \eqref{tr6:matrix}. In fact
for fixed $q$ the coefficient in parentheses is
$O_q(|p|^{-2})$ for large $|p|$, and
$\omega_{p+q}/\omega_p$ stays bounded. Each row at fixed $j$
has finite support. For a finite cylinder field $Z$ we have
\[
 \langle \nabla_j Y,Z\rangle_2
    =\langle Y,(\rho_j-D_j-\Xi_j)Z\rangle_2.
\]
Testing a putative graph limit against these fields in each
direction proves closability.

Take a smooth function $\chi$ on $[0,\infty)$, with values in
$[0,1]$, equal to one on $[0,1]$ and zero on $[2,\infty)$.
For $R\ge2$ let $Q_R^{\rm f}$ be the even Fourier multiplier with
\[
 w_R(n)=\chi\big(\log\log(e+|n|)/R\big).
\]
It fixes the low modes. Put
\[
 C_{R,j}=[\Xi_j,Q_R^{\rm f}],\qquad
 K_R=\sum_j\big([\Xi_j,C_{R,j}]-\rho_j C_{R,j}\big).
\]
We sum first on finite Fourier inputs, using complete sine and
cosine pairs in the noise index, and then take bounded extensions.

\begin{lemma}\label{tr6:comm}
For $v\in\HH$,
\[
 \sum_j\|C_{R,j}v\|^2\le C R^{-2}\|v\|^2,\qquad
 \operatorname*{ess\,sup}_{h\sim\nu}\|K_R(h)\|_{\rm op}
       \le C_\kappa/R .
\]
\end{lemma}
\begin{proof}
The full sums, including the three low directions, satisfy the two
bounds by \cite[Lemma 3.5]{U}. The first bound restricts directly.
In the second, the omitted scores are bounded by \cite[Lemma 3.1]{U}.
It remains to estimate their double commutators. The zero mode
commutes with $Q_R^{\rm f}$. For $\cos x,\sin x$ the paired double
commutator is diagonal by rotation invariance. Write
$\Xi_{l_p}l_q=\ii c(p,q)l_{p+q}$. At frequency $n\ge4$ the entry is
\[
 2\sum_{\epsilon=\pm1}a_\epsilon(n)
                      (w_R(n+\epsilon)-w_R(n)),
 \qquad
 a_\epsilon(n)=
 \frac{\omega_{n+\epsilon}}{2\omega_n}|c(\epsilon,n)|^2 .
\]
Indeed the real pair $\cos x,\sin x$ produces the two conjugate
jumps $n\mapsto n\pm1$, each with squared coefficient
$\omega_{n\pm1}|c(\pm1,n)|^2/(2\omega_n)$.
By \eqref{tr6:matrix}, $a_\epsilon(n)=n^2/2+O(n)$. Write
$\Delta_\epsilon w_R(n)=w_R(n+\epsilon)-w_R(n)$. Differentiation
away from zero gives
\[
 n^2|(\Delta_{+1}+\Delta_{-1})w_R(n)|
       +n\sum_{\epsilon=\pm1}|\Delta_\epsilon w_R(n)|\le C/R .
\]
This bounds the paired entry by $C/R$. Negative frequencies give
the conjugate entries. For $|n|\le3$ the multiplier is constant
on all the indices used.
\end{proof}

Write $P_N^{\rm f}\HH=H_N$. On finite Fourier vectors put
$K_\infty=\sum_j\Xi_j^2$, $K^N=\sum_j(\Xi_j^N)^2$.
The first sum is taken in complete frequency pairs. Both matrices
are diagonal in the complex Fourier frame by rotation
equivariance of each paired sum. Their negatives have diagonal
entries $\sum_j\|\Xi_j v\|^2$ and $\sum_j\|\Xi_j^N v\|^2$
on a unit basis vector $v$. In particular
\begin{equation}\label{tr6:error}
 \epsilon_{N,R}=\|(K^N-K_\infty)Q_R^{\rm f}\|_{\rm op}\longrightarrow0
                \qquad(N\to\infty,\ R\text{ fixed}).
\end{equation}

Fix a finite Fourier vector $v$ of norm one and write
$Y_t^N=U^{N*}_{0,t}v$.

\begin{lemma}\label{tr6:cross}
If $Q_R^{\rm f}v=v$ and $H_N,H_M$ contain
the range of $Q_R^{\rm f}$, then
\[
 \E\sup_{t\le T}
  |1-\langle Y_t^N,Q_R^{\rm f} Y_t^M\rangle|
 \le C_\kappa(\sqrt T+T)/R+T(\epsilon_{N,R}+\epsilon_{M,R}).
\]
\end{lemma}
\begin{proof}
Taking adjoints and converting \eqref{tr6:finite} gives
\[
 \dd Y_t^N=-\sqrt2\sum_j\Xi_j^N Y_t^N\,\dd W_t^j
        +\left(K^N+\sum_j\rho_j(X_t)\Xi_j^N\right)Y_t^N\,\dd t .
\]
For the scalar pairing in the assertion the $j$th martingale
coefficient is $\sqrt2\langle Y_t^N,C_{R,j}Y_t^M\rangle$.
Its drift is the pairing of $Y_t^N,Y_t^M$ with
\begin{align*}
 &K^N Q_R^{\rm f}+Q_R^{\rm f} K^M-2\sum_j\Xi_j^N Q_R^{\rm f}\Xi_j^M
          -\sum_j\rho_j(X_t)(\Xi_j^NQ_R^{\rm f}-Q_R^{\rm f}\Xi_j^M)\\
 &\qquad=P_N^{\rm f} K_R(X_t) P_M^{\rm f}
              +(K^N-K_\infty)Q_R^{\rm f}+Q_R^{\rm f}(K^M-K_\infty).
\end{align*}
For the mixed term use $P_N^{\rm f}Q_R^{\rm f}=Q_R^{\rm f}P_M^{\rm f}=Q_R^{\rm f}$.
The two diagonal errors are supported on the range of $Q_R^{\rm f}$.
The identity is between finite compressions. In particular the
martingale pairing uses
$\Xi_j^N Q_R^{\rm f}-Q_R^{\rm f}\Xi_j^M
 =P_N^{\rm f} C_{R,j}P_M^{\rm f}$.
Lemma~\ref{tr6:comm} applies at $X_t$ for $\dd t\,\dd\Prob$-almost
every $(t,\omega)$ by stationarity. Both vectors have norm one.
The bracket is bounded by $CT/R^2$ and the total variation by
$C_\kappa T/R+T(\epsilon_{N,R}+\epsilon_{M,R})$. Doob's inequality
proves the bound.
\end{proof}

Taking $M=N$ controls the missing part of the pairing, since
\[
 \|(I-Q_R^{\rm f})^{1/2}Y_t^N\|^2=1-\langle Y_t^N,Q_R^{\rm f}Y_t^N\rangle .
\]
Indeed, writing $d_{NM}=1-\langle Y_t^N,Q_R^{\rm f}Y_t^M\rangle$,
Cauchy--Schwarz yields
\[
 \tfrac12\|Y_t^N-Y_t^M\|^2
 \le d_{NM}+\sqrt{d_{NN}d_{MM}}
 \le d_{NM}+\tfrac12(d_{NN}+d_{MM}).
\]
Apply Lemma~\ref{tr6:cross}, first letting $N,M\to\infty$ and
then $R\to\infty$. We obtain
\begin{equation}\label{tr6:forward}
 \E\sup_{t\le T}\|(U^{N*}_{0,t}-U^{M*}_{0,t})v\|^2\longrightarrow0 .
\end{equation}
By contraction this holds for every fixed $v\in\HH$.

\passage{sub:15-2-2}

We identify the heat equation of the truncated transport and then
pass to the limit in its resolvent. On $H_N$-valued fields put
$\nabla_j^N=D_j+\Xi_j^N$, $\nabla^N=(\nabla_j^N)_j$ and
$B_N=(\nabla^N)^*\nabla^N$. The connection term is bounded for
fixed $N$, so the form domain is $\Dom D$ componentwise. There
skew symmetry and integration by parts give
\[
 \langle\Xi_j^N Y,D_j Z\rangle_2+
 \langle D_j Y,\Xi_j^N Z\rangle_2
 =\langle\rho_j\Xi_j^N Y-2\Xi_j^N D_jY,Z\rangle_2 .
\]
Indeed each of the finitely many scores is bounded by the
estimate in the proof of Proposition~\ref{prop:lp-score}, so the
cylinder identity passes to both
form limits. Subtracting these terms and the bounded term
$-K^N Y$ leaves the form of $A$. Thus $\Dom B_N$ is $\Dom A$
componentwise, and
\begin{equation}\label{tr6:BN}
 B_N Y=AY-2\sum_j\Xi_j^N D_j Y-K^N Y+\sum_j\rho_j\Xi_j^N Y .
\end{equation}

\begin{lemma}\label{tr6:finiteheat}
For $Y\in L^2(\nu;H_N)$,
\begin{equation}\label{tr6:fheat}
 \E[U^N_{s,t}Y(X_t)\mid\mathcal F_s]=(e^{-(t-s)B_N}Y)(X_s).
\end{equation}
Moreover $U^N_{s,t}\circ\mathfrak r_T=U^{N*}_{T-t,T-s}$.
\end{lemma}
\begin{proof}
In It\^o form \eqref{tr6:finite} has drift
$U^N_{s,t}(K^N-\sum_j\rho_j(X_t)\Xi_j^N)$. Apply the product rule
and Theorem~\ref{ito:noise} for $Y\in\Dom B_N$. The mixed bracket
contributes $2U^N_{s,t}\sum_j\Xi_j^N D_j Y(X_t)\,\dd t$, so that
\begin{equation}\label{tr6:fito}
 \dd\big(U^N_{s,t}Y(X_t)\big)
 =\sqrt2\,U^N_{s,t}(\nabla^NY)(X_t)\,\dd W_t
       -U^N_{s,t}(B_NY)(X_t)\,\dd t .
\end{equation}
For $s\le r\le t$ replace $Y$ by $Y_r=e^{-(t-r)B_N}Y$.
Since $\partial_rY_r=B_NY_r$, the two drifts cancel.
Section~\ref{sub:12-3-2} applies because $Y_r$ is $C^1$ in
$L^2$ and continuous in the graph of $B_N$, equivalent by the
closed graph theorem to the componentwise graph of $A$.
Stationarity and orthogonality give square integrability of the
stochastic integral. Conditioning at $s$ proves \eqref{tr6:fheat}
on $\Dom B_N$, and contraction gives the result on $L^2$.

The increment of each current on $[s,t]$ is measurable in the
completed segment sigma-field by the endpoint sums and the
approximation of one-forms in Section~\ref{sec:14-3}. The same holds
for $U^N_{s,t}$ by the finite It\^o equation driven by these
increments, using left sums in successive approximations.
The transport composes on adjacent intervals by uniqueness.
Test a matrix entry of $U^N_{0,T}$ against
$\prod_{i=0}^d f_i(X_{t_i})$, where $0=t_0<\cdots<t_d=T$
and the $f_i$ are bounded real measurable. If $M_f$ denotes
multiplication by $f$, iteration of \eqref{tr6:fheat} gives
\[
 \E\left[\prod_i f_i(X_{t_i})\,\langle a,U^N_{0,T}b\rangle\right]
 =\langle a,M_{f_0}e^{-(t_1-t_0)B_N}M_{f_1}
        \cdots e^{-(t_d-t_{d-1})B_N}M_{f_d}b\rangle_2
\]
for constant $a,b\in H_N$. Each factor on the right is self-adjoint. Taking the adjoint of
the product and using reversibility gives
\[
 \E\left[\prod_i f_i(X_{t_i})\,
  \langle a,(U^N_{0,T}\circ\mathfrak r_T-U^{N*}_{0,T})b\rangle\right]=0.
\]
Both random matrices are functions of the segment. Density of time
cylinders therefore gives equality almost surely. Apply the same
argument to rational subintervals by stationarity. The finite
cocycle $U^N_{s,t}=U^{N*}_{0,s}U^N_{0,t}$ has continuous paths,
which gives the simultaneous assertion.
\end{proof}

The finite projections need not commute with the connection.
To identify the limiting form domain we use the smooth multipliers
of Lemma~\ref{tr6:comm} once more. Fix $\alpha>0$ and
$F\in L^2(\nu;\HH)$, and put
\[
 Y_N=(\alpha+B_N)^{-1}P_N^{\rm f}F,\qquad
 Y=(\alpha+B_\nabla)^{-1}F .
\]

\begin{lemma}\label{tr6:graphs}
In the respective $L^2$ spaces,
\[
 (Y_N,\nabla^N Y_N,B_NY_N)\longrightarrow(Y,\nabla_H Y,B_\nabla Y).
\]
Consequently $e^{-tB_N}P_N^{\rm f}F\to T_t^\nabla F$ in $L^2$
for all $t\ge0$.
\end{lemma}
\begin{proof}
Suppose first that $Z_N$ and $\nabla^N Z_N$ converge weakly to
$Z$ and $G$. For fixed $R$ and all sufficiently large $N$,
$Q_R^{\rm f} Z_N\in\Dom\nabla_H$ and
\[
 \nabla_j(Q_R^{\rm f} Z_N)=Q_R^{\rm f}\nabla_j^N Z_N+C_{R,j} Z_N .
\]
This follows by approximating the finitely many components in
$\Dom D$. Indeed the connection on a fixed finite input space
is bounded into the square sum of the output spaces. By
Lemma~\ref{tr6:comm} and weak closedness of the graph,
\[
 \nabla_j(Q_R^{\rm f} Z)=Q_R^{\rm f}G_j+C_{R,j}Z .
\]
Letting $R\to\infty$ gives $Z\in\Dom\nabla_H$ and $\nabla_H Z=G$.

The resolvent equation gives
\[
 \alpha\|Y_N\|_2^2+\|\nabla^NY_N\|_2^2=\langle F,Y_N\rangle_2 .
\]
Take a weakly convergent subsequence of the bounded pairs.
Its limit has the form $(Z,\nabla_HZ)$ by the preceding argument.
For any finite cylinder field $V$, $\nabla^NV=P_N^{\rm f}\nabla_HV$
for large $N$, with projection in the value slot. Passing to the
limit in the variational equation gives
\[
 \alpha\langle Z,V\rangle_2+\langle\nabla_H Z,\nabla_H V\rangle_2
       =\langle F,V\rangle_2 .
\]
By density this holds throughout $\Dom\nabla_H$, so $Z=Y$.
Every weakly convergent subsequence has this limit. Moreover
\[
 \alpha\|Y_N\|_2^2+\|\nabla^N Y_N\|_2^2
 \longrightarrow \langle F,Y\rangle_2
 =\alpha\|Y\|_2^2+\|\nabla_H Y\|_2^2.
\]
This proves strong convergence of both components.
Finally $B_NY_N=P_N^{\rm f}F-\alpha Y_N$.
For $t>0$ approximate $e^{-tx}$ uniformly on $[0,\infty)$
by polynomials in $(\alpha+x)^{-1}$ vanishing at zero in that
variable. At $t=0$ use strong convergence of the projections.
\end{proof}

We now remove the truncation. For a fixed $T$ we use the
same versions on the triangle $0\le s\le r\le t\le T$.

\begin{theorem}\label{tr6:parallel}
There exists a strongly continuous family of orthogonal operators
$U_{s,t}$ on $\HH$, measurable with respect to the segment $[s,t]$,
such that
\begin{align}
 \E\sup_{0\le s\le t\le T}
 \big(\|(U^N_{s,t}-U_{s,t})v\|^2+
      \|(U^{N*}_{s,t}-U_{s,t}^*)v\|^2\big)&\longrightarrow0
                \quad(v\in\HH),\label{tr6:conv}\\
 U_{s,s}=I,\qquad U_{s,r}U_{r,t}&=U_{s,t},\label{tr6:coc}\\
 U_{s,t}\circ\mathfrak r_T&=U_{T-t,T-s}^* .\label{tr6:rev}
\end{align}
For $Y\in L^2(\nu;\HH)$,
\begin{equation}\label{tr6:heat}
 \E[U_{s,t}Y(X_t)\mid\mathcal F_s]
       =(T_{t-s}^\nabla Y)(X_s).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Convergence on a time interval.}
For fixed $t$, Lemma~\ref{tr6:finiteheat} and reversal on $[0,t]$
turn \eqref{tr6:forward} into convergence of $U^N_{0,t}v$ in
$L^2(\Prob;\HH)$. To obtain uniform convergence fix a finite
Fourier vector $v$. For large $N$ the
It\^o equation for $U^N_{0,t}v$ has noise coefficients of squared
norm sum at most $2\sum_j\|\Xi_j v\|^2$. The drift has norm at
most
\[
 \|K^N v\|+\sum_j\|\rho_j\|_\infty\|\Xi_jv\|\le C_{\kappa,v}.
\]
Indeed $K^N v\to K_\infty v$, the column bound following
\eqref{tr6:matrix} is $O_v(n^{-2})$ at frequency $n$, and
for a real unit mode at frequency $n$ the score satisfies
$\|\rho_{n,\tau}\|_\infty\le C_\kappa n^2/\sqrt{\omega_n}
 \le C'_\kappa\sqrt n$ by the proof of
Proposition~\ref{prop:lp-score}. On a grid interval $[a,a+h]$, $h\le1$,
the fourth moment maximal inequality gives
\[
 \E\sup_{a\le t\le a+h}
      \|(U^N_{0,t}-U^N_{0,a})v\|^4\le C_{\kappa,v}h^2 .
\]
Sum over a uniform grid and use Cauchy--Schwarz to bound the
expected squared maximum oscillation by $C_{\kappa,v,T}\sqrt h$.
Fixed time convergence and then $h\downarrow0$ prove the Cauchy
property in $L^2(\Prob;C([0,T];\HH))$. This extends by density
to every $v$.

\emph{Passage to the two-parameter family.}
Apply \eqref{tr6:forward} and the preceding bound on a countable
dense family of vectors. Along one subsequence both the matrices
and their adjoints converge almost surely on these vectors,
uniformly in time. The norm bounds extend the convergence to all
vectors, uniformly on compact sets.
The limiting operators are mutual inverses and adjoints by passage
to the products. Define $U_{s,t}=U_{0,s}^*U_{0,t}$. The same
compact set argument on the range of $t\mapsto U_{0,t}v$ gives
uniform convergence on the entire time triangle along this
subsequence. Every subsequence admits such a further subsequence
with the same limits, giving \eqref{tr6:conv} by boundedness.
The limits agree on overlapping intervals. The composition,
reversal and segment measurability assertions pass from finite
fibres. In \eqref{tr6:fheat} take $P_N^{\rm f}Y$ as input.
Stationarity, contraction and approximation by simple fields
give convergence of the left side in $L^2$, while
Lemma~\ref{tr6:graphs} gives the right side of \eqref{tr6:heat}.
\end{proof}

\passage{sub:15-2-3}

The heat equation determines both the drift and the bracket of
a transported field. For $V\in L^2(\nu;H\otimes\HH)$ write
\[
 J^U_{s,t}(V)=\sqrt2\int_s^t U_{s,r}V(X_r)\,\dd W_r .
\]
Strong continuity and adaptedness of the transport give
predictable integrands by finite rank approximation and
stationarity. Its second moment is $2(t-s)\|V\|_2^2$.
In the energy identity below we set $\|\nabla_HY\|_2=\infty$ if
$Y\notin\Dom\nabla_H$.

\begin{theorem}\label{tr6:ito}
For $Y\in\Dom B_\nabla$ the process $Y(X_t)$ has a continuous
version and
\begin{equation}\label{tr6:itoeq}
 U_{s,t}Y(X_t)-Y(X_s)=J^U_{s,t}(\nabla_HY)
                    -\int_s^t U_{s,r}(B_\nabla Y)(X_r)\,\dd r .
\end{equation}
For $Y\in L^2(\nu;\HH)$,
\begin{align}
 U_{0,t}Y(X_t)&=(T_t^\nabla Y)(X_0)
 +\sqrt2\int_0^t U_{0,r}(\nabla_H T_{t-r}^\nabla Y)(X_r)\,\dd W_r,
                 \label{tr6:terminal}\\
 \lim_{t\downarrow0}
 \frac1{2t}\E\|U_{0,t}Y(X_t)-Y(X_0)\|^2&=\|\nabla_H Y\|_2^2.
                 \label{tr6:energy}
\end{align}
\end{theorem}
\begin{proof}
Apply \eqref{tr6:fito} for $s=0$ and $Y_N$ of Lemma~\ref{tr6:graphs}
with $F=(1+B_\nabla)Y$, $\alpha=1$. In each integral, if
$G_N\to G$ in the appropriate state $L^2$ space, then
\[
 \E\int_0^T\|U^N_{0,r}G_N(X_r)-U_{0,r}G(X_r)\|^2\,\dd r\to0 .
\]
Indeed this holds first for bounded simple $G$ of finite rank by
\eqref{tr6:conv}, and then by stationarity and orthogonality.
Doob's inequality for the martingale and Cauchy--Schwarz for the
drift now give convergence in $L^2(\Prob;C([0,T];\HH))$. At each
time the limit equals $U_{0,t}Y(X_t)$. Applying $U_{0,t}^*$
gives the continuous version. Subtract the identity at $s$ and
multiply by $U_{0,s}^*$ to obtain \eqref{tr6:itoeq}.

For a time dependent input in
$H^1(0,t;L^2)\cap L^2(0,t;\Dom B_\nabla)$ the additional drift
is the transported time derivative. Indeed spectral truncation
to bounded spectrum followed by time interpolation gives
approximation by finite sums of scalar time functions times
fixed vectors in the operator domain, in both norms. The time
Sobolev norm controls endpoint values and the graph norm controls
the gradient. The same maximal estimates give the asserted rule.
Apply it with $T_{t-r}^\nabla Y$ for $Y\in\Dom B_\nabla$.
The two drift terms cancel. Extend by density using
\[
 2\int_0^t\|\nabla_H T_r^\nabla Y\|_2^2\,\dd r
    =\|Y\|_2^2-\|T_t^\nabla Y\|_2^2 .
\]
Finally the quotient in \eqref{tr6:energy} equals
$t^{-1}\langle Y,(I-T_t^\nabla)Y\rangle_2$ by orthogonality and
\eqref{tr6:heat}. Spectral monotone convergence proves the limit.
\end{proof}

\passage{sub:15-2-4}

For $Y$ in the form domain the drift in \eqref{tr6:itoeq} need
not have an $L^2$ density. We recover its integral from two stochastic
integrals, one in each direction of time. Set
$\widehat X_r=X_{T-r}$ on $[0,T]$ and reconstruct $\widehat W$
from this reversed path. Write
\[
 J^{U,-}_{s,t}(V)=\sqrt2\int_{T-t}^{T-s}
          U_{T-r,t}^* V(\widehat X_r)\,\dd\widehat W_r .
\]
This increment is expressed in the fibre at $t$ by \eqref{tr6:rev}.
For $V\in L^2(\nu;H\otimes\HH)$ write
\[
 (\partial_\nabla^*V)(Y)=\langle V,\nabla_HY\rangle_2,\qquad
 \|\partial_\nabla^*V\|_{-1,\nabla}=\|\Pi_\nabla V\|_2 ,
\]
where $\Pi_\nabla$ projects onto $\overline{\operatorname{Ran}\nabla_H}$.
These functionals form the dual of the completion of
$\Dom\nabla_H/\ker\nabla_H$ in the gradient norm. For
$G=\nabla_H^*V$ with $V\in\Dom\nabla_H^*$ set
\[
 \mathcal I^U_t(G)=\int_0^t U_{0,r}G(X_r)\,\dd r .
\]

For a bounded $\HH$-valued state field $f$ and a bounded scalar
state function $g$ put $f_r=T^\nabla_{r-s} f$ and
$g_r=P_{t-r}g$ for $s<r<t$. By \eqref{tr6:heat} and orthogonality,
$|f_r|\le P_{r-s}|f|$. The forward integral differentiates $g_r$
and the backward integral differentiates $f_r$.

\begin{lemma}\label{tr6:pairings}
With the value slot of $V$ written last,
\begin{align*}
 \E\big[g(X_t)\langle f(X_s),J^U_{s,t}(V)\rangle\big]
     &=2\int_s^t\langle V,Dg_r\otimes f_r\rangle_2\,\dd r,\\
 \E\big[g(X_t)\langle f(X_s),U_{s,t}J^{U,-}_{s,t}(V)\rangle\big]
     &=2\int_s^t\langle V,g_r\nabla_H f_r\rangle_2\,\dd r .
\end{align*}
\end{lemma}
\begin{proof}
For the first identity use the terminal representation of
$g(X_t)$ from Section~\ref{sub:15-1-2} and the conditional It\^o
isometry on $[s,t]$. The integrand before taking expectation is
twice the pairing of $V(X_r)Dg_r(X_r)$ with $U_{s,r}^* f(X_s)$.
Given $X_r$, the conditional mean of the latter vector is
$f_r(X_r)$ by reversal and \eqref{tr6:heat}. For the second
identity transfer $U_{s,t}$ to $f(X_s)$ by adjunction.
Use \eqref{tr6:terminal} in reversed time, starting at $T-t$,
to write
\[
 U_{s,t}^* f(X_s)=f_t(X_t)+J^{U,-}_{s,t}(V^{f}),\qquad
 V^{f}_r=\nabla_H f_r .
\]
Here the backward integral of a time-dependent field uses
$V^f_{T-r}(\widehat X_r)$ at reversed time $r$, and
$f_t=T^\nabla_{t-s}f$.
In the isometry both value slots are transported by $U_{r,t}^*$,
so these operators cancel. Conditioning $g(X_t)$ on $X_r$ gives
$g_r(X_r)$. The scalar and vector heat energy identities and the
uniform bounds justify both integrals.
\end{proof}

For bounded $f_r,g_r$ in the respective form domains,
\[
 \nabla_H(g_r f_r)=Dg_r\otimes f_r+g_r\nabla_H f_r .
\]
Indeed approximate $g_r$ in the scalar form graph by uniformly
bounded cylinders converging almost everywhere, obtained by
smooth truncation. For each fixed cylinder the product rule
extends to $f_r$ by approximation in the vector graph, since the
cylinder and its gradient are bounded. Let the scalar approximants
converge, using boundedness of $f_r$ on the gradient difference
and dominated convergence on the remaining term.

The time integral is so far defined on $\operatorname{Ran}\nabla_H^*$.
The preceding identities allow us to pass to the completion in
the norm $\|\cdot\|_{-1,\nabla}$.

\begin{theorem}\label{tr6:div}
The operator $\mathcal I^U$ extends continuously and uniquely to the
dual energy space with values in $L^2(\Prob;C([0,T];\HH))$.
If $G=\partial_\nabla^*V$, then
\begin{align}
 \mathcal I^U_t(G)-\mathcal I^U_s(G)
   &=\tfrac12\big(U_{0,s}J^U_{s,t}(V)+
                       U_{0,t}J^{U,-}_{s,t}(V)\big),\label{tr6:both}\\
 \E\sup_{t\le T}\|\mathcal I^U_t(G)\|^2
   &\le CT\|G\|_{-1,\nabla}^2 .\label{tr6:max}
\end{align}
For $Y\in\Dom\nabla_H$ there is a continuous version satisfying
\begin{equation}\label{tr6:finiteenergy}
 U_{0,t}Y(X_t)-Y(X_0)=J^U_{0,t}(\nabla_H Y)
                  -\mathcal I^U_t(\partial_\nabla^*\nabla_H Y).
\end{equation}
For deterministic partitions $\pi$ of $[0,T]$, as $|\pi|\to0$,
\[
 \sum_{[a,b]\in\pi}\|\mathcal I_b^U(G)-\mathcal I_a^U(G)\|^2
        \longrightarrow0\quad\text{in }L^1(\Prob).
\]
\end{theorem}
\begin{proof}
\emph{Testing at the endpoints.}
For $V\in\Dom\nabla_H^*$ put $G=\nabla_H^*V$.
The sum of the right sides in Lemma~\ref{tr6:pairings} equals
\[
 2\int_s^t\langle G,g_r f_r\rangle_2\,\dd r
  =2\E\left[g(X_t)
     \left\langle f(X_s),\int_s^t U_{s,r}G(X_r)\,\dd r\right\rangle\right].
\]
The last identity uses conditional independence of past and
future given $X_r$, together with reversed transport.

\emph{Testing on the path.}
Fix $z\in\HH$ and a product of bounded scalar observations.
Split $[s,t]$ at their observation times. The forward increments
in \eqref{tr6:both} add by the cocycle. For the reverse increments
on $[a,b]\subset[s,t]$ use
\[
 U_{0,b}J^{U,-}_{a,b}(V)
 =\sqrt2\,U_{0,T}\int_{T-b}^{T-a}
        U_{T-r,T}^* V(\widehat X_r)\,\dd\widehat W_r .
\]
Indeed $U_{r,T}^*=U_{b,T}^*U_{r,b}^*$, and $U_{b,T}^*$ is known
at reversed time $T-b$. It can be taken outside the integral
before multiplication by $U_{0,T}$.

On $[a,b]$ the left test is $U_{0,a}^*z$ times the observations
through $a$. The right test consists of the remaining observations,
all at times $\ge b$. The two local stochastic increments are
measurable with respect to the segment. For
the forward increment replace $\dd W^j$ by
$(\dd\xi^j+\rho_j(X)\dd t)/\sqrt2$ in finite predictable sums
using segment information. Such sums approximate the integral
by continuity of the transport and $L^2$ approximation of $V$ by
bounded continuous fields of finite rank. The reversed argument
is identical. Conditional on the segment,
the two external tests can be replaced by their means given
$X_a$ and $X_b$, respectively, by the Markov property.
The equality just proved on $[a,b]$ annihilates this pairing.
Density of time cylinders gives \eqref{tr6:both} for fixed times.
Continuity of the transported increments gives it simultaneously.

\emph{Extension in the dual norm.}
Replacing $V$ by $\Pi_\nabla V$ does not change the divergence,
since $\ker\nabla_H^*=(\operatorname{Ran}\nabla_H)^\perp$.
Apply Doob's inequality to the forward integral and to the
reversed integral based at $T$. In the preceding representation with
$a=0$ and $b=t$, orthogonality gives a bound by twice the
reversed martingale maximum.
In fact, putting $V_0=\Pi_\nabla V$, the two martingales have
terminal second moments $2T\|V_0\|_2^2$. Hence the sum of their
maximal second moments is at most $16T\|V_0\|_2^2$. This gives
\eqref{tr6:max}. Since $\nabla_H$ is closed and
densely defined, $\Dom\nabla_H^*$ is dense. Approximation of
$V$ there and the two isometries give the unique extension,
\eqref{tr6:both}, and adaptedness by convergence of the forward
time integrals. Approximate any $Y\in\Dom\nabla_H$ in the form
graph by spectral truncations in $\Dom B_\nabla$. Use
\eqref{tr6:itoeq} and \eqref{tr6:max} to pass to the continuous
limit in \eqref{tr6:finiteenergy}.

Finally, for a partition $\pi$ and
$G_0\in\operatorname{Ran}\nabla_H^*$, the isometries in
\eqref{tr6:both} and Cauchy--Schwarz in time give
\[
 \E\sum_{[s,t]\in\pi}
     \|\mathcal I_t^U(G)-\mathcal I_s^U(G)\|^2
 \le 4T\|G-G_0\|_{-1,\nabla}^2
              +2T|\pi|\|G_0\|_2^2 .
\]
First let the mesh go to zero and then approximate $G$ in the
dual norm.
\end{proof}

\subsection{The differential of the horizontal semigroup}\label{sec:15-3}
There are two natural operations on a smooth state function.
We can evolve it under the horizontal heat equation and then
differentiate, or differentiate first and transport the resulting
covector. To make these operations agree in expectation we must
correct the generator of the transported covector. We compute
the first- and zeroth-order terms of this correction.

\passage{sub:15-3-1}

\label{ch:heat6}\label{bk:30}

We retain the connection \eqref{tr6:matrix} and the horizontal
covariant derivative $\nabla_H$ on $\HH$-valued fields.
Write $P_H$ and $P_{\rm low}$ for projection onto the horizontal and low
spaces, respectively. Use $i,j$ for horizontal indices, $a,b$ for
the low indices and $p,q,k$ for all frame indices. Write
$v_i=e_i$, $v_0=1$, $v_c=\cos x$, $v_s=\sin x$,
$D_p=D_{v_p}$ and $\rho_p=D_p^*1$. Let $\widehat D$ be the closure
of the full gradient on $\cC$. Thus $P_H\widehat Df=Df$ for
$f\in\Dom\widehat D$. Put
\[
 \widehat\delta=\widehat D^*,\qquad
 \widehat A=\widehat\delta\widehat D,\qquad
 A_{\rm low}=\sum_a D_a^*D_a \quad\text{on }\Dom\widehat A .
\]
The domain assertion for the last expression is proved below.
Let $\Xi_p=\Xi_{v_p}$, $c_{pq}^k=\langle\Xi_p v_q,v_k\rangle$
and use $\nabla$ for the closure of the full array on finite
cylinder covectors, with
\[
 (\nabla_p Y)_q=D_p Y_q-\sum_k c_{pq}^kY_k,\qquad c_{pq}^k=-c_{pk}^q.
\]
Let $\mathcal R=\operatorname{Ric}+H^\rho$ denote the bounded
curvature and score term in the full Hodge identity
\cite[(3.19)]{U}, with
$H^\rho_{pq}=D_p\rho_q-\sum_k c_{pq}^k\rho_k$.
Using $[S,T]=ST-TS$ define on finite vectors
\begin{align}
 (C_aY)_p&=\sum_k c_{pa}^kY_k,&
 (M_jY)_p&=2\sum_a c_{pa}^jY_a,\label{ht:M}\\
 N Y&=\mathcal R Y+\sum_a
 \big\{([\Xi_a,C_a]+C_a^2-\rho_a C_a)Y
                 -Y_a\widehat D\rho_a\big\} .\label{ht:N}
\end{align}
Here $\|\cdot\|_{\rm HS}$ denotes the Hilbert--Schmidt norm.
With the bounded extensions established below put
\begin{equation}\label{ht:op}
 B_{\rm cov} Y=B_\nabla Y+\sum_j M_j\nabla_jY+NY,\qquad Y\in\Dom B_\nabla .
\end{equation}

The full Hodge identity gives the equation with all directions
present. We first compute the contribution of $A_{\rm low}$.
Its subtraction must leave only horizontal derivatives in the
first-order term of \eqref{ht:op}.

By \cite[Lemma 3.1]{U} and Theorem~\ref{mey:domain}, the low scores are
bounded, $\widehat D$ equals its maximal weak realization, and
for $u\in\Dom\widehat A$, $F=\widehat Du$ satisfies
\begin{align}
 F&\in\Dom\nabla,\qquad (\nabla_p F)_q=(\nabla_q F)_p,\label{ht:sym}\\
 \langle\widehat Au,\widehat\delta Y\rangle_2
   &=\langle\nabla F,\nabla Y\rangle_2+\langle\mathcal R F,Y\rangle_2
                      \quad(Y\in\Dom\nabla).\label{ht:full}
\end{align}
Indeed $F\in\Dom\widehat\delta$ with $\widehat\delta F=\widehat A u$.
Proposition~\ref{advm:scalar} gives $d_1F=0$ and $F\in\Dom\nabla$.
Thus the exterior pairing drops out of \eqref{advm:gaff} at rank
zero, which gives \eqref{ht:full}. Hence
$\|\nabla F\|_2^2\le\|\widehat A u\|_2^2+C_\kappa\|F\|_2^2$.

\begin{lemma}\label{ht:tails}
The operators $C_a$ are Hilbert--Schmidt,
$[\Xi_a,C_a]$ extend boundedly, and
$\widehat D\rho_a\in L^\infty(\nu;\HH)$.
\end{lemma}
\begin{proof}
In the complex unit frame $l_m/\sqrt{\omega_m}$ and for
$n=0,\pm1$, $|m|\ge4$, the identity
$(m-n)\omega_{m+n}=(m+2n)\omega_m$ gives
\[
 \|\Xi_{l_m/\sqrt{\omega_m}}(l_n/\sqrt{\omega_n})\|
       \le C(1+|m|)^{-2}.
\]
For the reversed inputs \eqref{tr6:matrix} gives $O(1+|m|)$.
Thus in real frequency blocks the matrices $C_a,\Xi_a$ have
band width one and block bounds $C(1+|m|)^{-2}$ and
$C(1+|m|)$, respectively. Both products in the commutator
are bounded. Also $\sum_j\|M_j\|_{\rm HS}^2\le4\sum_a\|C_a\|_{\rm HS}^2$.
Use $D_p\rho_a=H^\rho_{pa}+\sum_k c_{pa}^k\rho_k$.
The column of $H^\rho$ has uniformly bounded norm by
\cite[Lemma 3.2]{U}. The second term is $O_\kappa((1+|m|)^{-3/2})$
in frequency $|m|$ by the fixed mode bound
$\|\rho_{m,\tau}\|_\infty\le C_\kappa\sqrt m$ used in the
proof of Theorem~\ref{tr6:parallel}. The identity for $D_p\rho_a$
holds weakly by transposition against cylinder tests. Theorem~\ref{mey:domain}
therefore gives $\rho_a\in\Dom\widehat D$ with the asserted bound.
\end{proof}

For $u,F$ as in \eqref{ht:sym} set $g_a=D_a u=F_a$.
Symmetry gives
\begin{equation}\label{ht:column}
 g_a\in\Dom\widehat D,\qquad
 \widehat Dg_a=\nabla_a F+C_a F.
\end{equation}
Indeed
$D_p g_a=(\nabla_p F)_a+(C_a F)_p=(\nabla_a F)_p+(C_a F)_p$
weakly. The right side is square integrable over all $p$, so the
maximal domain characterization applies. In particular,
$A_{\rm low}u=\sum_a(\rho_a-D_a)g_a\in L^2$.
We keep $u\in\Dom\widehat A$ and $F=\widehat D u$ fixed.

\begin{lemma}\label{ht:remove}
For $Y\in\Dom\nabla$,
\begin{align}
 \langle A_{\rm low}u,\widehat\delta Y\rangle_2
 &=\sum_a\langle\nabla_a F,\nabla_a Y\rangle_2
   -\left\langle\sum_j M_j\nabla_j F+(N-\mathcal R)F,Y\right\rangle_2 .
 \label{ht:sub}
\end{align}
For every $\eta>0$,
\begin{equation}\label{ht:one}
 \|A_{\rm low}u\|_2^2\le(1+\eta)\|\widehat A u\|_2^2+
                              C_{\eta,\kappa}\|\widehat Du\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $g\in\Dom\widehat D$ the distributional identity tested on
finite cylinder covectors is
\[
 \widehat D D_a^*g
  =(\nabla_a^*-C_a)\widehat Dg+g\widehat D\rho_a,\qquad
 \nabla_a^*=\rho_a-\nabla_a .
\]
For a cylinder the commutator $[D_p,D_a]=D_{[v_p,v_a]}$
with $[v,w]=v'w-vw'$ gives
\[
 D_pD_a^*g=(\rho_a-D_a)D_pg-
        \sum_k(c_{pa}^k-c_{ap}^k)D_kg+gD_p\rho_a .
\]
Since $(\Xi_a Y)_p=-\sum_k c_{ap}^k Y_k$, the signs agree with
the preceding vector identity. For general $g$, approximate in the
full gradient graph and pair the left side against $Y$ as
$\langle D_a^*g,\widehat\delta Y\rangle_2$. Set $g=g_a$ and
insert \eqref{ht:column}. The product terms become
\[
 \nabla_a^*(C_aF)-C_a\nabla_a F-C_a^2F
  =-2C_a\nabla_a F+
       (\rho_a C_a-[\Xi_a,C_a]-C_a^2)F .
\]
Indeed on finite approximants $F_m$ in the full covariant graph,
\[
 \nabla_a(C_aF_m)=C_a\nabla_aF_m+[\Xi_a,C_a]F_m
 \longrightarrow C_a\nabla_aF+[\Xi_a,C_a]F
 \quad\text{in }L^2 .
\]
This justifies the identity in the weak pairing, even though
$\Xi_a$ itself is unbounded. For each output $p$ use
\begin{align*}
 2\sum_{a,k}c_{pa}^k(\nabla_a F)_k
 &=2\sum_{a,j}c_{pa}^j(\nabla_j F)_a
   +2\sum_{a,b}c_{pa}^b(\nabla_b F)_a
 =\left(\sum_j M_j\nabla_j F\right)_p .
\end{align*}
In the last low sum, $(\nabla_bF)_a$ is symmetric and $c_{pa}^b$
is skew in $a,b$. This cancels all first derivatives in the missing
directions. Lemma~\ref{ht:tails} and the full form estimate extend
\eqref{ht:sub} from cylinder tests to $\Dom\nabla$.

Now $Y=P_{\rm low} F$ belongs to $\Dom\nabla$ by \eqref{ht:column} and
the square summable connection columns at the low modes.
We have $\widehat\delta Y=A_{\rm low}u$ and
$\nabla_aY=P_{\rm low}\nabla_a F+[\Xi_a,P_{\rm low}]F$, where the commutator
is bounded by finite band width. Hence
\[
 \|A_{\rm low}u\|_2^2
 \le\sum_a\|P_{\rm low}\nabla_a F\|_2^2+
 C_\kappa\|F\|_2(\|\nabla F\|_2+\|F\|_2).
\]
Apply Young's inequality and \eqref{ht:full} with $Y=F$.
\end{proof}

\passage{sub:15-3-2}

To remove the low squares without assuming a common operator
domain at the endpoint, assign them weight $\epsilon$ and first
differentiate the resolvent. For $0<\epsilon\le1$ let $A_\epsilon$
be the operator of $\|Df\|_2^2+\epsilon\|P_{\rm low}\widehat Df\|_2^2$
on $\Dom\widehat D$. On the vector side put
\begin{align*}
 b_\epsilon(F,Y)&=
 \langle\nabla_H F,\nabla_H Y\rangle_2+
 \epsilon\sum_a\langle\nabla_a F,\nabla_a Y\rangle_2\\
 &\quad+\left\langle(1-\epsilon)\sum_j M_j\nabla_j F+
        ((1-\epsilon)N+\epsilon\mathcal R)F,Y\right\rangle_2 .
\end{align*}
For $\epsilon=0$ use the same expression omitting low derivatives,
on $\Dom\nabla_H$. For positive $\epsilon$ the domain is $\Dom\nabla$.
All forms are closed sectorial after a common scalar shift. Indeed
\begin{equation}\label{ht:coerc}
 \operatorname{Re} b_\epsilon(Y,Y)\ge
 \tfrac12\|\nabla_H Y\|_2^2+\epsilon\sum_a\|\nabla_a Y\|_2^2
                  -C_\kappa\|Y\|_2^2 ,
\end{equation}
and the mixed term is bounded by $C\|\nabla_H F\|_2\|Y\|_2$.
In particular the operator of $b_0$ is exactly \eqref{ht:op},
since its last two terms are represented by $L^2$ vectors on
the form domain. The sectorial form theorem \cite[Chapter VI]{Kato} therefore
gives an analytic semigroup $T_t=e^{-tB_{\rm cov}}$ with
$\|T_t\|\le e^{C_\kappa t}$.
Fix $0<\epsilon\le1$, $\alpha>C_\kappa+1$ and $f\in\Dom\widehat D$.
Put $F_\epsilon=\widehat D(\alpha+A_\epsilon)^{-1}f$.

\begin{proposition}\label{ht:res}
We have
\[
 \Dom A_\epsilon=\Dom\widehat A,\qquad
 A_\epsilon=\widehat A-(1-\epsilon)A_{\rm low}.
\]
Moreover $F_\epsilon\in\Dom\nabla$ and
\[
 \alpha\langle F_\epsilon,Y\rangle_2+b_\epsilon(F_\epsilon,Y)
       =\langle\widehat Df,Y\rangle_2,\qquad Y\in\Dom\nabla .
\]
\end{proposition}
\begin{proof}
The scalar operator identity holds on $\Dom\widehat A$ by testing
the forms. For large $\beta$,
\[
 \|A_{\rm low}(\beta+\widehat A)^{-1}\|^2
     \le1+\eta+C_{\eta,\kappa}/(4\beta)
\]
by \eqref{ht:one}. Choose $\eta$ small and then $\beta$ large
so that $(1-\epsilon)\|A_{\rm low}(\beta+\widehat A)^{-1}\|<1$.
In the factorization
\[
 \beta+\widehat A-(1-\epsilon)A_{\rm low}
 =\big[I-(1-\epsilon)A_{\rm low}(\beta+\widehat A)^{-1}\big]
       (\beta+\widehat A)
\]
the first factor is invertible. Surjectivity on $\Dom\widehat A$
and injectivity of $\beta+A_\epsilon$ give equality of the domains.
Now \eqref{ht:sym} applies. Pair the resolvent equation with
$\widehat\delta Y$.
Subtract $(1-\epsilon)$ times \eqref{ht:sub} from
\eqref{ht:full} to obtain the vector equation.
\end{proof}

We now let $\epsilon$ decrease to zero. Recall that the scalar
semigroup is $P_t=e^{-tA}$ and that $\widehat D$ includes the
three low derivatives.

\begin{theorem}\label{ht:main}
The coefficients in \eqref{ht:op} satisfy
\[
 \sum_j\|M_j\|_{\rm HS}^2<\infty,\qquad
 \operatorname*{ess\,sup}_{h\sim\nu}\|N(h)\|_{\rm op}<\infty .
\]
The operator $-B_{\rm cov}$ generates an analytic semigroup $T_t$ on
$L^2(\nu;\HH)$. For $f\in\Dom\widehat D$ and $t\ge0$,
\begin{equation}\label{ht:inter}
 P_t f\in\Dom\widehat D,\qquad
 \widehat D P_t f=T_t\widehat D f,\qquad
 \|\widehat D P_t f\|_2\le e^{C_\kappa t}\|\widehat D f\|_2 .
\end{equation}
\end{theorem}
\begin{proof}
The coefficient assertions follow from Lemma~\ref{ht:tails}.
Let $u_\epsilon=(\alpha+A_\epsilon)^{-1}f$.
By \eqref{ht:coerc} and the vector resolvent equation,
\[
 \sup_{0<\epsilon\le1}\left(
 \|u_\epsilon\|_2^2+\|F_\epsilon\|_2^2+
 \|\nabla_H F_\epsilon\|_2^2+
 \epsilon\sum_a\|\nabla_a F_\epsilon\|_2^2\right)<\infty .
\]
Take a weakly convergent subsequence in the first three slots
as $\epsilon\downarrow0$. The two closed graphs are weakly closed, so the limits are
$u$, $F=\widehat D u$, $\nabla_H F$. For $g\in\cC$ the scalar
equation reads
\[
 \alpha\langle u_\epsilon,g\rangle_2+
 \langle P_HF_\epsilon,Dg\rangle_2
 =\langle f,g\rangle_2-\epsilon
 \langle P_{\rm low}F_\epsilon,P_{\rm low}\widehat Dg\rangle_2 .
\]
The last term tends to zero. By form density the limit satisfies
$u=(\alpha+A)^{-1}f$. For a finite cylinder covector $Y$,
\[
 \epsilon\Big|\sum_a\langle\nabla_aF_\epsilon,\nabla_aY\rangle_2\Big|
 \le\Big(\epsilon\sum_a\|\nabla_aF_\epsilon\|_2^2\Big)^{1/2}
     \Big(\epsilon\sum_a\|\nabla_aY\|_2^2\Big)^{1/2}\longrightarrow0 .
\]
The map $(G_j)_j\mapsto\sum_jM_jG_j$ is bounded on square
summable arrays by Lemma~\ref{ht:tails}, so all other terms pass
to the limit weakly. Extending the identity
from the core of $\nabla_H$ to its domain gives
\[
 \widehat D(\alpha+A)^{-1} f=(\alpha+B_{\rm cov})^{-1}\widehat D f .
\]
Iteration at $\alpha=n/t$ and the exponential formula yield
\[
 (I+tA/n)^{-n}f\to P_t f,\qquad
 \widehat D(I+tA/n)^{-n}f=(I+tB_{\rm cov}/n)^{-n}\widehat Df
             \to T_t\widehat D f .
\]
Use closedness and the semigroup bound.
\end{proof}

\passage{sub:15-3-3}

We shall need the integrated form estimate up to time zero,
when the initial differential may only be square integrable.

\begin{corollary}\label{ht:energy}
For $f\in\Dom\widehat D$ and $t>0$,
\[
 \widehat D P_t f\in\Dom B_\nabla,\qquad
 \int_0^t\|\nabla_H\widehat D P_s f\|_2^2\,\dd s
                 \le e^{2C_\kappa t}\|\widehat D f\|_2^2 .
\]
The derivative $\widehat D P_t f$ satisfies
$\partial_t\widehat D P_t f=-B_{\rm cov}\widehat D P_t f$ in $L^2$ for $t>0$.
\end{corollary}
\begin{proof}
Let $Y_t=T_t\widehat D f$. Analyticity gives
$Y_t\in\Dom B_{\rm cov}=\Dom B_\nabla$ and $Y_t'=-B_{\rm cov} Y_t$. By
\eqref{ht:coerc} at $\epsilon=0$,
\[
 -\frac{\dd}{\dd s}\big(e^{-2C_\kappa s}\|Y_s\|_2^2\big)
 \ge e^{-2C_\kappa s}\|\nabla_H Y_s\|_2^2 .
\]
Integrate over $[b,t]$ for $0<b<t$ and let $b\downarrow0$ by
strong continuity and monotone convergence. Apply \eqref{ht:inter}.
\end{proof}

\subsection{Closed one-forms and rotation}\label{sec:15-4}
When an inverse mark makes one turn, it returns to its starting
point while a continuous lift of its angle changes by $2\pi$.
Its differential is therefore a candidate for a closed form
with nonzero period. We first compute this period in the full
space and then ask what survives horizontal projection.

\passage{sub:15-4-1}
\label{hod:ch}

The period here is measured along the orbit of a rotation on
the state space. For the vanishing theorem on based Brownian
path spaces see \cite{hod:EY}.

Use real forms, the exterior norm summed over increasing indices
and the closed operator $d_1$ of Proposition~\ref{advm:scalar}.
In constant smooth directions the formula on finite cylinder forms is
\[
 d_1Y(u,v)=D_u(Y(v))-D_v(Y(u))-Y([u,v]).
\]
This follows from zero torsion. Let
\[
 \mathcal H^1_{\rm full}=\ker d_1\cap\ker\widehat\delta,\qquad
 \mathcal G=\overline{\operatorname{Ran}\widehat D}.
\]
The reduced cohomology is $\ker d_1/\mathcal G$.
Let $L_1$ be the full one-form operator of Lemma~\ref{lem:heat}.
Its form is the sum of the squared norms of $d_1$ and
$\widehat\delta$, on their common domain. We use $1$ also for
the constant unit rotation field. With $R_t(x)=x+t$ write
$v_t(x)=v(x+t)$, and put
\[
 (R_t^*Y)(h)(v)=Y(h\circ R_t)(v_t),\qquad
 P Y=\frac1{2\pi}\int_0^{2\pi}(R_t^*Y)(1)\,\dd t .
\]
Thus $PY$ is the rotation integral divided by $2\pi$.
For a label $z$, let $q_z(h)=h^{-1}(z)$ and put
\[
 c_z=\cos q_z,\qquad s_z=\sin q_z,\qquad
 \alpha_z=c_z\widehat D s_z-s_z\widehat D c_z .
\]
Write $[Y]$ for the class of a closed form modulo $\mathcal G$.

The maps $R_t^*$ are isometries by invariance of $\nu$ and of
the Fourier norm. Strong continuity follows on finite cylinder
forms by dominated convergence and then on $L^2$ by density. They act on two-forms by rotating
both inputs. On finite forms, differentiating
$h\circ\psi_s^v\circ R_t=h\circ R_t\circ\psi_s^{v_t}$ gives
$d_1 R_t^*=R_t^* d_1$. They also preserve exact forms since
$R_t^*\widehat Df=\widehat D(f(\cdot\circ R_t))$ on cylinders.
Both assertions extend by graph closure. To compare a form with
its translate, integrate its rotation component along the orbit.
For $Y\in\Dom d_1$ put $F_t=\int_0^t(R_s^*Y)(1)\,\dd s$.

\begin{lemma}\label{hod:primitive}
We have $F_t\in\Dom\widehat D$ and
\[
 \widehat D F_t= R_t^*Y-Y+\int_0^t(R_s^* d_1Y)(\cdot,1)\,\dd s .
\]
\end{lemma}
\begin{proof}
For a finite cylinder form,
\[
 \frac{\dd}{\dd s}(R_s^*Y)(v)
 =\big(D_{l_0}(Y(v_s))+Y(v_s')\big)(h\circ R_s).
\]
Here $D_{l_0}$ is differentiation in the constant direction. Since
$[v_s,1]=v_s'$, subtracting the displayed derivative from
$D_v((R_s^*Y)(1))$ gives $(R_s^* d_1Y)(v,1)$.
Integrate first on finite forms by Riemann sums in the gradient
graph. Contraction with $1$ has norm at most one. Approximation in
the $d_1$ graph and closedness of $\widehat D$ finish the proof.
\end{proof}

At $t=2\pi$ the two translates in Lemma~\ref{hod:primitive}
coincide. This identifies the period of a closed form.

\begin{theorem}\label{hod:main}
The orthogonal decomposition of one-forms is
\begin{equation}\label{hod:split}
 L^2(\nu;\HH)=\mathcal G\oplus\mathcal H^1_{\rm full}
       \oplus\overline{\operatorname{Ran}d_1^*},
 \qquad \ker L_1=\mathcal H^1_{\rm full} .
\end{equation}
Furthermore,
\[
 PY=\langle Y,1\rangle_2\quad(Y\in\ker d_1),\qquad
 R_t^*Y=Y\quad(Y\in\mathcal H^1_{\rm full}).
\]
For all labels $z,w$,
\[
 d_1\alpha_z=0,\qquad P\alpha_z=-1,\qquad
 [\alpha_w]=[\alpha_z]\ne0\quad\text{in }\ker d_1/\mathcal G .
\]
\end{theorem}
\begin{proof}
By Proposition~\ref{advm:scalar},
\[
 \mathcal G\subset\ker d_1,\qquad
 \mathcal G^\perp=\ker\widehat\delta,\qquad
 (\ker d_1)^\perp=\overline{\operatorname{Ran}d_1^*}.
\]
These identities and the form of $L_1$ give \eqref{hod:split}.
For closed $Y$, Lemma~\ref{hod:primitive} at $t=2\pi$ gives
$2\pi\widehat D(PY)=0$. By \eqref{fd:full} and irreducibility,
$PY$ is constant. Rotation invariance then yields
$PY=\E_\nu PY=\langle Y,1\rangle_2$.
The rotation preserves $\mathcal G$ and $\ker d_1$, hence also
$\mathcal G^\perp\cap\ker d_1$. For harmonic $Y$, the same lemma
gives $R_t^*Y-Y=\widehat D F_t\in
\mathcal G^\perp\cap\mathcal G=\{0\}$.

For cylinder $a$ and $f\in\Dom\widehat D$,
\[
 d_1(a\widehat Df)=\widehat Da\wedge\widehat Df .
\]
Indeed multiplication by $a$ preserves the $d_1$ graph by the
product formula on finite forms and boundedness of $a,\widehat Da$.
The same identity holds for $a\in\Dom\widehat D$ when
$\widehat Df$ is bounded, by approximation of $a$.
Proposition~\ref{advm:grid} and the inverse flow give
\[
 \alpha_z(v)=-v(q_z),\qquad
 d_1\alpha_z=2\widehat D c_z\wedge\widehat D s_z=0 .
\]
Thus $P\alpha_z=-1$ whereas $P$ vanishes on $\mathcal G$ by
$\widehat\delta 1=0$. If $z\ne w$, write $r_{z,w}\in(0,2\pi)$
for the positive length from $q_z$ to $q_w$. By the arc formula
in Proposition~\ref{advm:grid}, $r_{z,w}=2\pi U_1(q_z,q_w)$ is
in $\Dom\widehat D$ and
\[
 D_v r_{z,w}=v(q_z)-v(q_w)=(\alpha_w-\alpha_z)(v)
\]
on every real Fourier direction. Thus the cohomology classes agree.
\end{proof}

Let $Y_*$ be the harmonic projection of $\alpha_z$, independent
of $z$ by \eqref{hod:split}. Since $PY_*=-1$, the period maps
$\mathcal H^1_{\rm full}$ onto the constants and gives the splitting
\[
 Y=-(PY)Y_*+\{Y+(PY)Y_*\},\qquad
 Y+(PY)Y_*\in\mathcal H^1_{\rm full}\cap\ker P,\quad Y\in\mathcal H^1_{\rm full} .
\]
The dimension of $\mathcal H^1_{\rm full}\cap\ker P$ remains open.

\passage{sub:15-4-2}
\label{hor:ch}

For $u(x)=\cos(2x)$ and $v(x)=\sin(2x)$ one has $[u,v]=-2$.
With only the horizontal bracket, the exterior derivative of $Df$
on this pair would be $-2D_{l_0}f$. We remove exactly the component
created by a low covector in the bracket term.

Let $L_{\rm low}$ be the real span of $1,\cos x,\sin x$ in
$\HH$. Define on finite exterior tensors
\[
 C(u\wedge v)=P_{\rm low}[u,v],\qquad u,v\in H
 \text{ finite Fourier fields}.
\]
The map extends boundedly to $\Lambda^2H$. In the normalized
complex basis a coefficient can be nonzero only if
$m+n=0,\pm1$. On those diagonals its absolute value is at most
$C_0(1+|m|)^{-2}$ by the bracket formula
$\ii(m-n)l_{m+n}/\sqrt{d_{|m|}d_{|n|}}$. Each row is therefore
square summable. The pairs $(2,-2),(3,-2),(2,-3)$ span the three
outputs after complexification, so the real map is onto.
Identify the quotient by $\operatorname{Ran}C^*$ with $\ker C$
and denote orthogonal projection onto the latter by $P_C$.
On finite cylinder fields $V$ with values in $H$ put
\[
 d_H^{(1)}V=P_C\big((d_1 V)|_{\Lambda^2 H}\big),
\]
where $V$ is extended by zero on the low space. In fact changing
the extension by a low covector $Y$ adds $-C^*Y$ to the restricted
two-form, which $P_C$ annihilates.

\begin{theorem}\label{hor:complex}
The operator $d_H^{(1)}$ is closable. Its closure satisfies
\begin{align*}
 d_H^{(1)}P_HY&=P_C\big((d_1Y)|_{\Lambda^2H}\big)
                                  &&(Y\in\Dom d_1),\\
 \overline{\operatorname{Ran}D}&\subset\ker d_H^{(1)},\\
 L^2(\nu;H)&=\overline{\operatorname{Ran}D}
 \oplus(\ker d_H^{(1)}\cap\ker\delta)
 \oplus\overline{\operatorname{Ran}(d_H^{(1)})^*}.
\end{align*}
\end{theorem}
\begin{proof}
Choose a right inverse $J_C$ of $C$ with finite Fourier range.
For $\xi\in\ker C$ and its Fourier truncations $\xi_N$,
\[
  \xi_N-J_CC\xi_N\in\ker C,\qquad
  \xi_N-J_CC\xi_N\longrightarrow \xi .
\]
Thus finite tensors in the kernel are dense. For a cylinder $a$
and such a tensor $\sum_\ell u_\ell\wedge v_\ell$, transposition
with $T_v=\rho_v-D_v$ gives
\begin{align*}
 \Big\langle d_H^{(1)}V,a\sum_\ell u_\ell\wedge v_\ell\Big\rangle_2
 &=\sum_\ell\langle V,(T_{u_\ell}a)v_\ell-(T_{v_\ell}a)u_\ell
                      -aP_H[u_\ell,v_\ell]\rangle_2 .
\end{align*}
Every field on the right is square integrable. These tensor tests
are total, which proves closability.
On finite full forms the discarded term of $(d_1Y)|_{\Lambda^2 H}$
is $-C^*P_{\rm low}Y$. This proves the first formula by closure.
First apply it to $Y=\widehat D f$ for cylinders $f$, then
approximate every $f\in\Dom D$ in the horizontal graph.
Orthogonal complements give the last assertion.
\end{proof}

\passage{sub:15-4-3}

The period used the rotation direction, now absent from $H$.
To detect the remaining class we test it against divergence-free
fields built from pairs of horizontal modes.
Write $\Pi$ for the projection onto $\overline{\operatorname{Ran}D}$
from Section~\ref{sec:10-1}. Set $V_z=P_H\alpha_z=-k_{q_z}$,
$b_z(h)=B(h,q_z(h))$ and $g_n=\alpha_\kappa+2/(n^2-1)$.
Here $b_z$ denotes the angular drift in the state filtration.
The conditional mean $\E_\nu[b_z\mid q_z]$ at a single time
will vanish, although $\|b_z\|_{-1}$ is positive.
Recall $d_n=n^3-n$ and put $Y_H=(I-\Pi)V_z$.

For $n\ge2$ let $v(x)=\cos(nx)$, $w(x)=\sin(nx)$, and put
$Z_n=\rho_v w-\rho_w v$.

\begin{lemma}\label{hor:tests}
The $Z_n$ are orthogonal elements of $\ker\delta$ and
\[
 \|Z_n\|_2^2=d_n^2 g_n/2,\qquad \langle V_z,Z_n\rangle_2=n.
\]
\end{lemma}
\begin{proof}
For a cylinder $f$ the pairing with $Df$ is
$\E_\nu[D_v,D_w]f=-n\E_\nu D_{l_0} f=0$. Pass to the graph of $D$.
Orthogonality holds pointwise across frequencies, and the two
squared lengths at $n$ are $d_n/2$. By Theorem~\ref{fd:response},
\[
 \|Z_n\|_2^2=\tfrac12 d_n(\|\rho_v\|_2^2+\|\rho_w\|_2^2)
             =\tfrac12 d_n^2 g_n .
\]
Finally, by transposition on smooth functions of $q_z$,
\[
 \E_\nu[-\rho_v w(q_z)+\rho_w v(q_z)]
 =\E_\nu[(vw'-wv')(q_z)]=n .
\]
\end{proof}

The fields $Z_n$ provide a lower bound for the harmonic
component of every inverse angle differential.

\begin{theorem}\label{hor:period}
The field $Y_H$ is independent of $z$ in $L^2(\nu;H)$,
$Y_H\in\ker d_H^{(1)}\cap\ker\delta$, and
\begin{equation}\label{hor:bounds}
 0<\sum_{n\ge2}\frac{4n^2}{d_n^2g_n}
 \le 2\|Y_H\|_2^2=1-2\|b_z\|_{-1}^2<1 .
\end{equation}
\end{theorem}
\begin{proof}
Theorems~\ref{hod:main} and~\ref{hor:complex} give
$d_H^{(1)}V_z=0$ and $V_w-V_z=D r_{z,w}$. Thus $Y_H$ is independent
of $z$, closed and orthogonal to $\operatorname{Ran}D$.
By Lemma~\ref{hor:tests} and Bessel's inequality,
\[
 \|Y_H\|_2^2\ge\sum_{n\ge2}
  \frac{|\langle V_z,Z_n\rangle_2|^2}{\|Z_n\|_2^2}
 =\sum_{n\ge2}\frac{2n^2}{d_n^2g_n}.
\]
Since $V_z=c_zDs_z-s_zDc_z$, the generator formulas in
Section~\ref{sub:12-1-1} yield
\[
 \delta V_z=c_z A s_z-s_z A c_z=-b_z .
\]
In particular, for smooth periodic $\phi$,
\[
 \E_\nu[b_z\phi(q_z)]
   =-\langle V_z,D\phi(q_z)\rangle_2
   =-\tfrac12\int_\T \phi'\,\dd\lambda=0 .
\]
Theorem~\ref{op:pot} gives $\|\Pi V_z\|_2=\|b_z\|_{-1}$.
Use $\|V_z\|_2^2=1/2$. If $2\|Y_H\|_2^2=1$ then $V_z=Y_H$
for every fixed $z$. Two distinct labels would give identical
evaluation vectors almost surely, contradicting
Proposition~\ref{fd:kerneldiff}.
\end{proof}

\begin{remark}\label{hor:distinction}
The kernel of $D\delta$ contains every divergence-free field.
In \eqref{hor:bounds} we have also imposed closedness under
$d_H^{(1)}$. The estimate gives a nonzero harmonic field and
leaves open the dimension of the horizontal harmonic space.
Its norm will enter the asymptotic variance of the winding in
Chapter~\ref{pt:VII}.
\end{remark}

\subsection{Transport of the response differential}\label{sec:15-5}
We now represent the semigroup $T_t$ in \eqref{ht:inter} along
a path. In the parallel frame the term $B_\nabla$ cancels with
the It\^o drift. The zeroth-order term $N$ calls for a drift
correction. To cancel $\sum_j M_j\nabla_j$ we need a martingale
whose bracket with the transported field produces this derivative.

\passage{sub:15-5-1}

\label{ch:damp}\label{bk:31}

Let $M_j$ and $N$ be the operators in \eqref{ht:M} and \eqref{ht:N}.
For $r\ge s$ let
\[
 m_j(r)=U_{s,r}M_jU_{s,r}^*,\qquad
 n(r)=U_{s,r}N(X_r)U_{s,r}^* .
\]
The starting time $s$ is suppressed on these coefficients. Define
$K_{s,r}$ and $V_{s,r}$ by
\begin{align}
 K_{s,t}
 &=I-\frac1{\sqrt2}\sum_j\int_s^t K_{s,r}m_j(r)\,\dd W_r^j
                    -\int_s^t K_{s,r}n(r)\,\dd r,\label{dp:K}\\
 V_{s,t}&=K_{s,t}U_{s,t}.\label{dp:V}
\end{align}
The martingale is Hilbert--Schmidt valued. The last integral in
\eqref{dp:K} is taken strongly on each vector. All operator norms
below are on $\HH$. For fixed $s$, solutions of \eqref{dp:K} are
adapted, locally bounded and continuous in operator norm. We
identify indistinguishable solutions.

We shall estimate $\|V_{s,t}\|_{\rm op}$ conditionally at both
endpoints. The estimate given $X_s$ controls the conditional mean
of the transported field. The estimate given $X_t$ controls
$V_{s,t}\widehat Df(X_t)$ in $L^2$ for $f\in\Dom\widehat D$,
as will be required for a path derivative.

We use predictable versions of the state coefficients. They are
obtained on a countable dense set of vectors by approximation as
in Lemma~\ref{tf:back}. The uniform bounds give simultaneous
extensions to the fibre. For an operator process $Z$ put
\[
 \|Z\|_{p,[s,t]}^p=\E\sup_{s\le r\le t}\|Z_r\|_{\rm op}^p .
\]
Operator norms are measurable by separability. A process is
strongly measurable here if it is measurable on each vector.

\begin{lemma}\label{dp:solve}
Equation \eqref{dp:K} has an invertible solution continuous in
operator norm. For every $p\ge2$,
\[
 \E\left[\sup_{s\le r\le T}
 (\|K_{s,r}\|_{\rm op}^p+\|K_{s,r}^{-1}\|_{\rm op}^p)
       \,\middle|\,\mathcal F_s\right]\le C_{p,T,\kappa}.
\]
\end{lemma}
\begin{proof}
Let $\mathcal L Z$ denote the two integral terms in
\eqref{dp:K} with $K$ replaced by $Z$, including their signs.
By the Hilbert space maximal inequality and the pathwise drift bound,
\[
 \|\mathcal L Z\|_{p,[s,t]}
 \le C_p\left(\sqrt{t-s}\Big(\sum_j\|M_j\|_{\rm HS}^2\Big)^{1/2}
       +(t-s)\|N\|_\infty\right)\|Z\|_{p,[s,t]} .
\]
Indeed $\|Z_rm_j(r)\|_{\rm HS}\le\|Z_r\|_{\rm op}\|M_j\|_{\rm HS}$.
The drift increments have norm at most the integral of
$\|Z_r\|_{\rm op}\|N\|_\infty$. Picard iteration on short intervals
converges in the indicated norm and along a subsequence uniformly
almost surely. The limit is operator norm continuous and measurable
on each vector. For $A_0\in\mathcal F_s$ the same contraction
applies to $\mathbf1_{A_0}K$, with initial value
$\mathbf1_{A_0}I$. Iterating over a fixed subdivision
gives $\E[\mathbf1_{A_0}\sup_{s\le r\le T}\|K_{s,r}\|_{\rm op}^p]
\le C_{p,T,\kappa}\Prob(A_0)$, hence the conditional bound.
Stopping at norm levels gives local uniqueness.

For the inverse solve by the same estimates
\[
 \dd R_r=\frac1{\sqrt2}\sum_jm_j(r)R_r\,\dd W_r^j+
   \left(n(r)+\tfrac12\sum_j m_j(r)^2\right)R_r\,\dd r,\qquad R_s=I .
\]
The series of squares converges absolutely in operator norm.
The product rule gives $K_{s,r}R_r=I$. For $Z_r=R_rK_{s,r}-I$,
\[
 \dd Z_r=\tfrac1{\sqrt2}\sum_j[m_j(r),Z_r]\dd W_r^j+
  \left([n(r),Z_r]+\tfrac12\sum_j m_j(r)[m_j(r),Z_r]\right)\dd r .
\]
The preceding short interval estimate gives $Z=0$. For the product $K_{s,r}R_r$, for example, the mixed bracket
equals $-\tfrac12\sum_j K_{s,r}m_j(r)^2R_r\,\dd r$ and cancels
the correction to the drift. To justify the products pair against
two fixed vectors and apply the Hilbert space product rule to the
adjoint of the left factor and the right factor on the respective
vectors. The adjoints of the drift
integrals are the corresponding strong integrals by separability.
The square sum bound justifies the bracket. A countable dense set
and continuity yield both operator identities.
\end{proof}

For $s\le r\le t$ the equation after $r$, conjugated by $U_{s,r}$,
gives by uniqueness
\[
 K_{s,t}=K_{s,r}U_{s,r}K_{r,t}U_{s,r}^* .
\]
Thus $V_{0,s}^{-1}V_{0,t}$ gives a jointly strongly continuous
version with the cocycle property, also strongly continuous for
the adjoints. Each transport depends measurably on its segment.
Indeed the increments of $W^j$ are recovered there from $\xi^j$
and $\rho_j(X)$ as in Section~\ref{sec:15-2}. For the stochastic
integral use predictable approximations in the filtration generated
by the segment. Brownian increments remain Brownian in that
filtration. Picard iteration proves the assertion. The construction
commutes with deterministic time shifts by these approximations
and stationarity.

\passage{sub:15-5-2}

To estimate the transport given its endpoint we identify the
equation seen from reversed time. Transposing the first-order
term also differentiates its coefficient in the parallel frame.
On finite Fourier vectors put
\begin{equation}\label{dp:adj}
 M'_j=-M_j^*,\qquad
 N'=N^*+\sum_j\{\rho_j M_j^*-[\Xi_j,M_j^*]\}.
\end{equation}
After extending these operators as in the next lemma, write $V'$
for \eqref{dp:K}--\eqref{dp:V} with coefficients $M'_j,N'$.

\begin{lemma}\label{dp:reverse}
The series in \eqref{dp:adj} converges absolutely in
$L^\infty$ operator norm, and
\[
 \Dom B_{\rm cov}^*=\Dom B_\nabla,\qquad
 B_{\rm cov}^*Y=B_\nabla Y+\sum_j M'_j\nabla_jY+N'Y .
\]
\end{lemma}
\begin{proof}
At frequency $n\ge4$, $M_j$ maps the low space into the blocks
$n-1,n,n+1$ and vanishes on $H$. Its norm is $O(n^{-2})$ by
Lemma~\ref{ht:tails}. On the low inputs $\Xi_j$ has norm
$O(n^{-2})$. On those three neighboring blocks its norm is
bounded independently of $n$. In fact for $|p|=n$ and
$||q|-n|\le1$, formula \eqref{tr6:matrix} gives
\[
 \|\Xi_{l_p/\sqrt{\omega_p}}(l_q/\sqrt{\omega_q})\|
 \le C n^{-1/2}.
\]
For equal signs the coefficient on unnormalized inputs is
$O(n)$, while for opposite signs $q=-p+\epsilon$,
$\epsilon\in\{0,\pm1\}$, the identity
\[
 (p+2q)\omega_p+(2p+q)\omega_q
 =(-p+2\epsilon)\omega_p+(p+\epsilon)\omega_{p-\epsilon}=0
\]
leaves only $p-q$ in the parentheses in \eqref{tr6:matrix}. In particular, with $P_{[n-1,n+1]}$ the projection onto those
three frequency blocks,
\[
 \|\Xi_j M_j^*\|\le\|\Xi_jP_{\rm low}\|\|M_j\|,\qquad
 \|M_j^*\Xi_j\|\le\|M_j\|\|\Xi_j P_{[n-1,n+1]}\| .
\]
The second bound uses skew symmetry. Both are summable, as are
the score terms, bounded by $C_\kappa n^{-3/2}$. On finite
covectors the identity $\nabla_j^*=\rho_j-\nabla_j$ gives
\[
 \nabla_j^* M_j^*Y
   =-M_j^*\nabla_jY+\{\rho_j M_j^*-[\Xi_j,M_j^*]\}Y .
\]
Summing and extending by form continuity gives \eqref{dp:adj}.
The lower-order terms of the adjoint form are represented by
$L^2$ fields on the form domain. Subtracting them leaves the form
of $B_\nabla$, which gives the domain equality.
\end{proof}

The two equations give complementary conditional estimates.
We can now represent the semigroup in Theorem~\ref{ht:main}
and, in particular, its action on exact differentials.

\begin{theorem}\label{dp:main}
Equation \eqref{dp:K} has a unique solution. The family $V_{s,t}$
is measurable with respect to the segment $[s,t]$, is strongly
continuous, and satisfies
\[
 V_{s,s}=I,\qquad V_{s,r}V_{r,t}=V_{s,t}.
\]
For $0\le s\le t\le T$ and $2\le p<\infty$,
\begin{equation}\label{dp:bound}
 \E[\|V_{s,t}\|_{\rm op}^p\mid X_s]+
 \E[\|V_{s,t}\|_{\rm op}^p\mid X_t]\le C_{p,T,\kappa}.
\end{equation}
For $Y\in L^2(\nu;\HH)$ and $f\in\Dom\widehat D$,
\begin{align}
 (T_{t-s}Y)(X_s)
   &=\E[V_{s,t}Y(X_t)\mid\mathcal F_s],\label{dp:fk}\\
 (\widehat D P_{t-s}f)(X_s)
   &=\E[V_{s,t}\widehat D f(X_t)\mid\mathcal F_s].\label{dp:grad}
\end{align}
\end{theorem}
\begin{proof}
\emph{Representation of the semigroup.}
Lemma~\ref{dp:solve} gives uniqueness and the forward bound.
For $Y\in\Dom B_{\rm cov}$
and $s\le r\le t$ set $Z_r=T_{t-r}Y$. The graph norms of $B_{\rm cov}$
and $B_\nabla$ are equivalent, since
\[
 \|\nabla_H Y\|_2^2=\langle B_\nabla Y,Y\rangle_2,\qquad
 \left\|\sum_jM_j\nabla_jY\right\|_2\le C\|\nabla_H Y\|_2 .
\]
Hence $Z$ is continuous in the $B_\nabla$ graph and continuously
differentiable in $L^2$. Apply the product rule to $K_{s,r}$
and $U_{s,r} Z_r(X_r)$ using the time dependent version of
\eqref{tr6:itoeq}. The drift inside $V_{s,r}$ is
\[
  (\partial_r-B_\nabla)Z_r-N Z_r-\sum_j M_j\nabla_j Z_r=0 .
\]
Indeed the mixed bracket is
\[
 -\sum_j K_{s,r}m_j(r)U_{s,r}(\nabla_j Z_r)(X_r)\,\dd r
 =-V_{s,r}\sum_j M_j(\nabla_j Z_r)(X_r)\,\dd r ,
\]
where the sum converges in norm by Cauchy--Schwarz. Thus
\begin{equation}\label{dp:mart}
 \dd\big(V_{s,r} Z_r(X_r)\big)
   =\sqrt2\sum_j V_{s,r}
     \left(\nabla_j Z_r-\tfrac12 M_j Z_r\right)(X_r)\,\dd W_r^j .
\end{equation}
The scalar product with a fixed vector follows from the Hilbert
space rule using $K_{s,r}^*$ on the test. The stochastic terms
have integrable maxima, since the maximal inequality at exponent
one and Cauchy--Schwarz bound their expected suprema by
\[
 C\left(\E\sup_{s\le r\le t}\|K_{s,r}\|_{\rm op}^2\right)^{1/2}
 \left(\int_s^t(\|\nabla_H Z_r\|_2^2+\|Z_r\|_2^2)\,\dd r\right)^{1/2}.
\]
Conditional expectation gives \eqref{dp:fk}. For general $Y$,
Lemma~\ref{dp:solve} and conditional Cauchy--Schwarz yield
\[
 \big|\E[V_{s,t}Y(X_t)\mid\mathcal F_s]\big|^2
 \le C_{T,\kappa}(P_{t-s}|Y|^2)(X_s).
\]
Integration and stationarity give the extension by density.
The same proof for $V'$ gives the adjoint semigroup.

\emph{Conditioning at the later time.}
Let $s=t_0<\dots<t_d=t$, take bounded scalar functions $f_i$
and let $M_{f_i}$ denote multiplication by $f_i$. For constant
vectors $a,b\in\HH$, iteration of \eqref{dp:fk} gives
\begin{align*}
 \E\left[\prod_i f_i(X_{t_i})\langle a,V_{s,t} b\rangle\right]
 &=\left\langle a,M_{f_0}T_{t_1-t_0} M_{f_1}\cdots
              T_{t_d-t_{d-1}}M_{f_d}b\right\rangle_2.
\end{align*}
For $V'$ the same product contains the adjoints $T_a^*$ in
place of $T_a$. Take the adjoint of the displayed product and
reverse the order of the observations. By reversibility the
pairings of $V_{s,t}\circ\mathfrak r_T$ and $(V'_{T-t,T-s})^*$
against all time cylinders of the reversed segment agree.
Both fields are measurable on that segment. Density and a
countable dense set of vectors give
\begin{equation}\label{dp:rev}
 V_{s,t}\circ\mathfrak r_T=(V'_{T-t,T-s})^* .
\end{equation}
Use continuity for simultaneous times. Applying the forward
bound to $V'$ proves the other half of \eqref{dp:bound}.
Finally \eqref{ht:inter} gives \eqref{dp:grad}.
\end{proof}

Multiplying the estimate given $X_t$ by $|Y(X_t)|^p$ and using
conditional Jensen for $p<2$ gives, for $1\le p<\infty$,
\begin{equation}\label{dp:pull}
 \|V_{s,t}Y(X_t)\|_{L^p(\Prob)}\le C_{p,T,\kappa}\|Y\|_{L^p(\nu)} .
\end{equation}
There is also a pointwise estimate for the averaged field.
For $1<q<\infty$, conditional H\"older in \eqref{dp:fk} gives
$|T_tY|\le C_{q,T,\kappa}(P_t|Y|^q)^{1/q}$ for $0\le t\le T$
and bounded fields $Y$.

\passage{sub:15-5-3}

The terminal bound now makes the local martingale in
\eqref{dp:mart} square integrable for $L^2$ data.
For $Y\in L^2(\nu;\HH)$ put
\[
 G_j(a)=\nabla_j T_aY-\tfrac12 M_j T_aY,\qquad a>0 .
\]

\begin{corollary}\label{dp:iso}
For $0\le s<t\le T$,
\begin{align*}
 V_{s,t}Y(X_t)-(T_{t-s}Y)(X_s)
 &=\sqrt2\sum_j\int_s^t V_{s,r} G_j(t-r)(X_r)\,\dd W_r^j ,\\
 2\int_s^t\E\sum_j|V_{s,r}G_j(t-r)(X_r)|^2\,\dd r
 &=\E|V_{s,t}Y(X_t)|^2-\|T_{t-s}Y\|_2^2 .
\end{align*}
\end{corollary}
\begin{proof}
By the weighted energy calculation of Corollary~\ref{ht:energy},
now with initial vector $Y$,
\[
 \int_0^T\sum_j\|G_j(a)\|_2^2\,\dd a\le C_{T,\kappa}\|Y\|_2^2 .
\]
For $Y\in\Dom B_{\rm cov}$ integrate \eqref{dp:mart}. The right hand side
is now square integrable by \eqref{dp:pull} applied at $r$ and
summed over $j$. Approximate $Y$ in $L^2$ by such vectors.
The same bounds on differences give convergence of the integrals,
and \eqref{dp:pull} gives convergence of the left side. Orthogonality
to the starting value and the isometry yield the second identity.
\end{proof}

For $Y=\widehat D f$ the integrand contains the horizontal
covariant derivative of $\widehat D P_{t-r}f$ together with the
explicit first order correction from the three low modes.\par

\subsection{The horizontal square root and fractional capacities}\label{sec:15-6}
A commutator of two horizontal derivatives can produce a low
direction. Accordingly the heat equation will control a horizontal
derivative at scale $\sqrt t$ and a low derivative at scale $t$.
The distinction is essential when we identify the domain of the
horizontal square root. We then compare the fractional capacities
of sets defined by prescribing finitely many inverse marks.

\passage{sub:15-6-1}

Fix $1<p<\infty$. In this subsection the subscript in $D_p$ or $A_p$
refers to the $L^p(\nu)$ realization of the closed horizontal
gradient or the nonnegative generator. Directional derivatives
will be indexed by frame indices $i,j$. We retain $\Xi_j,M_j,N$
from \eqref{tr6:matrix} and \eqref{ht:M}--\eqref{ht:N}.

Let $D_\ell$ be the closure in $L^p$ of $P_{\rm low}\widehat D$
on cylinders. Each of the three components is closable by
transposition against cylinders, since the low scores are bounded.
Consequently
\[
 \Dom\widehat D_p\subset\Dom D_\ell,\qquad
 D_\ell f=P_{\rm low}\widehat D_p f\quad(f\in\Dom\widehat D_p).
\]
The inclusion is strict, as the following example shows.

\begin{example}\label{low:cross}
Take four distinct cyclically ordered labels $z_i$ and write
$x=Q_z(h)$. On the open chamber $\Omega_z$ put
\[
 d_{ij}=|e^{\ii x_i}-e^{\ii x_j}|,\qquad
 r(x)=\frac{d_{12}d_{34}}{d_{13}d_{24}},\qquad
 \partial_1\log r=\tfrac12\left(
 \cot\frac{x_1-x_2}{2}-\cot\frac{x_1-x_3}{2}\right)\ne0 .
\]
Choose $x^0\in\Omega_z$, $c=r(x^0)$ and
$\chi\in C_c^\infty(\Omega_z)$ equal to one near $x^0$.
Let $\psi_n$ be smooth functions taking values in $[0,1]$
converging pointwise to $\mathbf1_{(c,\infty)}$. By
\eqref{cap:ext}, $F_n=(\chi\,\psi_n(r))(Q_z)\in\Dom\widehat D_p$.
The three low flows are disc automorphisms and preserve the
cross ratio. Hence
\[
 D_\ell F_n=\psi_n(r(Q_z))D_\ell(\chi(Q_z)).
\]
Dominated convergence in both components of the graph gives
$F=\chi(Q_z)\mathbf1_{\{r(Q_z)>c\}}\in\Dom D_\ell$.

If $F$ belonged to $\Dom\widehat D_p=W^{1,p}$, the local trace
estimate \eqref{cap:trace} and the positivity in
Theorem~\ref{an:main} would give
$\mathbf1_{\{r>c\}}\in W^{1,p}$ near $x^0$. In the local coordinates
$(r,x_2,x_3,x_4)$ its first derivative is the nonzero measure
$\delta_c\otimes\dd x_2\,\dd x_3\,\dd x_4$, a contradiction.
Thus $P_{\rm low}\widehat D_p$ on the full gradient domain
is not closed.
\end{example}

Put $B=B_\nabla$. We use the shifted semigroups $P_t^+=e^{-t}P_t$ and
$S_t=e^{-t(1+B)}$. For a scalar function or Hilbert field $Z_t$
write
\[
 \|Z\|_{p,*}=\left\|\left(\int_0^\infty|Z_t|^2\,
                            \frac{\dd t}{t}\right)^{1/2}\right\|_p .
\]
Frequency estimates in a real
sine and cosine frame use the absolute frequency in $\wt j$.
The potentials of $1+A_p$ are defined by \eqref{mey:pot}
with the horizontal heat flow and $b=1$.

To compare the domains of $D_p$ and $(1+A_p)^{1/2}$ we shall
use two kinds of square estimates, one for arbitrary finite lists
of times and one integrated over all times for a single input. For a family $(J_t)$ on Hilbert-valued functions,
its square bound at $p$ is the least $C$ such that
\[
 \left\|\left(\sum_i|J_{t_i}f_i|^2\right)^{1/2}\right\|_p
   \le C\left\|\left(\sum_i|f_i|^2\right)^{1/2}\right\|_p
\]
for arbitrary finite lists. This permits repetitions. In particular products multiply
the bounds and averages with bounded total mass preserve them.
A bound for an operator family on finite lists extends to integrals
by taking simple functions of the parameter and using strong
continuity on compact positive time intervals. The scalar heat family has a square bound by the reversible
chain argument of Lemma~\ref{mey:vec}. Its Hilbert-valued version
follows by positivity.

\begin{lemma}\label{mey:hheat}
For $1<p<\infty$ the families
$\sqrt t\,D P_t^+$ and $t D_\ell P_t^+$ have finite square bounds.
Here and below the derivatives at exponent $p$ are closed in $L^p$.
Moreover
\begin{equation}\label{mey:hsquare}
 \|\sqrt t\,D P_t^+ f\|_{p,*}
       +\|tD_\ell P_t^+ f\|_{p,*}\le C_{p,\kappa}\|f\|_p .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Equations for the two components.}
For $u=P_t f$ with $f\in\cC$ put $Y=Du$ and $Z=D_\ell u$.
Use the block diagonal metric connection $\nabla^d$ obtained
from $\nabla_H$ by deleting its two off-diagonal blocks.
Let $L^d=(\nabla^d)^*\nabla^d$. The difference matrices
$K_j=\nabla_j-\nabla_j^d$ satisfy
\[
 \|K_j\|\le C\wt j^{-2},\qquad
 \sum_j\big(\|\rho_j K_j\|_\infty+
               \|[\Xi_j,K_j]\|+\|K_j\|^2\big)<\infty .
\]
Indeed Lemma~\ref{ht:tails} bounds the low columns,
skew symmetry gives the rows and the neighboring frequency
blocks have bounded $\Xi_j$ norm for $j$ of that frequency.
The score bound costs at most $C_\kappa\wt j^{1/2}$.
On the common form domain $\Dom\nabla^d=\Dom\nabla_H$,
\[
 B-L^d=\sum_j\{-2K_j\nabla_j^d+\rho_j K_j
                   -[\Xi_j,K_j]-K_j^2\}.
\]
Indeed $(\nabla_j^d)^*=\rho_j-\nabla_j^d$ and $K_j^*=-K_j$.
Each first order term interchanges the blocks, and the remaining
series converges in bounded operator norm. Testing the form
identity shows that the two operators have the same operator
domain since their difference is represented by an $L^2$ vector
on the form domain. Expanding \eqref{ht:op} gives in the two blocks
\[
 \begin{split}
 |(\partial_t+L^d)Y|&\le C(|\nabla^d Z|+|Y|+|Z|),\\
 |(\partial_t+L^d)Z|&\le C(|\nabla^d Y|+|\nabla^d Z|+|Y|+|Z|).
 \end{split}
\]
Here $M_j$ acts only on low inputs. The estimates hold almost
everywhere at each positive time by Corollary~\ref{ht:energy}
and the common operator domain. The missing low derivative can
also be estimated in terms of $Y$ alone,
\begin{equation}\label{mey:bracket}
 |Z|\le C(|\nabla^d Y|+|Y|).
\end{equation}
Indeed in the unnormalized complex modes \eqref{eq:witt} gives
\[
 4\ii\,\partial_0=[\partial_2,\partial_{-2}],\qquad
 5\ii\,\partial_1=[\partial_3,\partial_{-2}],\qquad
 5\ii\,\partial_{-1}=[\partial_2,\partial_{-3}].
\]
For fixed real horizontal directions the second derivative is
$D_iD_j u=(\nabla_i^dY)_j+\langle Y,P_H\Xi_i v_j\rangle$.
To verify the bracket identity weakly, take cylinders $u_n\to u$
in the full gradient graph.
For $\varphi\in\cC$ use the real frame and
$T_i=\rho_i-D_i$ to obtain
\[
 \E_\nu[\varphi D_i D_j u_n]
   =\E_\nu[T_i\varphi\,D_j u_n]
   \longrightarrow\E_\nu[T_i\varphi\,D_j u]
   =\E_\nu[\varphi D_i D_j u].
\]
For the last equality approximate $Y$ by finite horizontal
covectors $Y_m$ in the $\nabla^d$ graph. For fixed $j$,
\[
 \big(D_i (Y_m)_j\big)_i
 =\big((\nabla_i^dY_m)_j+\langle Y_m,P_H\Xi_i v_j\rangle\big)_i
 \longrightarrow
 \big((\nabla_i^dY)_j+\langle Y,P_H\Xi_i v_j\rangle\big)_i
\]
in $L^2(\nu;\ell^2)$ since the fixed column $(\Xi_i v_j)_i$ is
square summable. Thus $D_j u=Y_j\in\Dom D$ by closedness. Apply this in both orders and
use convergence of the three low derivatives.

\emph{A scalar subsolution.}
Fix $1<r<2$ and $\epsilon>0$. With $\eta,\theta>0$ write
\[
 R=\epsilon^2+|u|^2+\eta t |Y|^2+\theta t^2 |Z|^2 ,
\quad
 E=|Y|^2+\eta t|\nabla^d Y|^2+\theta t^2|\nabla^d Z|^2 .
\]
We choose the ratio $\theta/\eta>0$ first and then $\eta>0$. For $0<t\le1$, differentiating the three squares with
$L=-A$ and applying the scalar chain rule gives
\begin{align*}
 (\partial_t-L)R^{r/2}
 &\le \tfrac r2 R^{r/2-1}
 \big[-2(r-1)E+\eta |Y|^2+2\theta t|Z|^2\\
 &\qquad+C\eta t|Y|(|\nabla^d Z|+|Y|+|Z|)\\
 &\qquad+C\theta t^2|Z|(|\nabla^d Y|+|\nabla^d Z|+|Y|+|Z|)\big].
\end{align*}
In this inequality $D$ on a scalar is horizontal. Indeed
\[
 |DR|^2
 =4\big|uY+\eta t\langle Y,\nabla^d Y\rangle+
                   \theta t^2\langle Z,\nabla^d Z\rangle\big|^2
 \le4RE ,
\]
so the power correction inside the bracket is at most
$2(2-r)E$.
Set $\theta=c_r\eta$. Young's inequality bounds the two terms
involving $|\nabla^d Z|$ by
\[
 \tfrac12(r-1)\theta t^2|\nabla^d Z|^2
    +C_r\big(\theta t^2|Z|^2+\eta^2\theta^{-1}|Y|^2\big).
\]
The term with $|\nabla^d Y|$ costs
$C\theta t^2(|Z|^2+|\nabla^d Y|^2)$. By \eqref{mey:bracket},
all terms with $\theta t |Z|^2$ or $\theta t^2|Z|^2$ are bounded
by $C_r c_r\eta t(|Y|^2+|\nabla^d Y|^2)$. Choose $c_r$ small
to absorb these terms. Use \eqref{mey:bracket} once more to bound
$C\eta t|Y||Z|$ by
$\tfrac14(r-1)\eta t|\nabla^dY|^2+C_r\eta|Y|^2$.
Since $\eta^2/\theta=\eta/c_r$, taking $\eta$ sufficiently small
makes the bracket nonpositive.

All inequalities are in the weak form against bounded
nonnegative form tests. Indeed on compact positive time
intervals the functions $u,Y,Z$ are bounded by \eqref{dp:grad}
and \eqref{dp:bound} for cylinder input. The equivariant
chain rule used in Proposition~\ref{mey:bil} applies on the
two blocks with $\epsilon>0$. Explicitly, for a bounded nonnegative
form test $\varphi$ the three tests in the respective equations
are the components of
\[
 r\varphi R^{r/2-1}(u,\eta tY,\theta t^2 Z).
\]
On the bounded range in question this map has bounded first
derivatives. Its scalar factor is invariant under the two
orthogonal actions, so the ordinary chain rule in the scalar
slot and the covariant rules in the other slots give the stated
weak inequality. For $0<T\le1$ and $g$ bounded and
nonnegative, test against $P_{T-t}g$. We get
\[
 \frac{\dd}{\dd t}\langle R(t)^{r/2},P_{T-t}g\rangle_2\le0 .
\]
Use $L^2$ continuity at zero and strong continuity of the test at
$T$. Integrate and let $\epsilon\downarrow0$ to obtain
\[
 \sqrt t |DP_t f|+t|D_\ell P_t f|
          \le C_{r,\kappa} (P_t |f|^r)^{1/r}\qquad(0<t\le1).
\]
At each fixed $0<t\le1$ the estimate extends by density,
first to bounded functions by bounded cylinder approximation
and passage in the closed $L^2$ graphs, and then at any
$p>r$ by continuity in $L^p$. More explicitly, the two weak
derivatives of the limit are identified componentwise by
transposition and Theorem~\ref{mey:domain} identifies the full
graph. For $t>1$ apply the estimate at one to $P_{t-1} f$
and use Jensen, including the shift in the two families.

\emph{The two square estimates.}
For $1<a,s<\infty$ the diagonal action
$(f_i)_i\mapsto(P_{t_i}f_i)_i$ is bounded on $L^a(\nu;\ell^s)$,
uniformly in all finite lists of times. For $a>s$ and nonnegative
$g$ with $\|g\|_{a/(a-s)}\le1$, Jensen and the heat maximal
inequality give
\[
 \E_\nu\!\left[g\sum_i |P_{t_i}f_i|^s\right]
 \le \E_\nu\!\left[\sup_i P_{t_i}g\sum_i|f_i|^s\right]
 \le C_{a,s}\left\|\sum_i |f_i|^s\right\|_{a/s}.
\]
If $a=s$ use contractivity term by term. If $a<s$, dualize
both exponents and use symmetry. Choose
$r<\min(p,2)$ and apply this assertion at $(a,s)=(p/r,2/r)$
to $|f_i|^r$. This proves the square bounds.
For $(J,\gamma)=(D,1/2),(D_\ell,1)$ write
\[
 t^\gamma J P_t^+f=
 \int_1^\infty u^{-\gamma}
      [(ut)^\gamma J P_{ut/2}^+]\,[ut(1+A)P_{ut/2}^+ f]\,
                      \frac{\dd u}{u}.
\]
For truncated integration at $u=M$ the right side is
$t^\gamma J(P_t^+-P_{Mt}^+)f$ by differentiation in $u$.
The second term vanishes for fixed $t$ by the shift and
smoothing at time one. The proof of Lemma~\ref{mey:sq} uses only the symmetric
contraction property of the heat flow, so it applies to $1+A$.
With $a=ut/2$ the measure $\dd t/t$ becomes $\dd a/a$, and
the square bound for $a^\gamma J P_a^+$ gives
\[
 \|t^\gamma J P_t^+ f\|_{p,*}
 \le C_{p,\kappa}\int_1^\infty
     \|a(1+A)P_a^+ f\|_{p,*}\,\frac{\dd u}{u^{1+\gamma}}
 \le C'_{p,\kappa}\|f\|_p .
\]
This also justifies passage to the improper integral.
\end{proof}

\passage{sub:15-6-2}

To dualize the gradient estimate we need two bounds for $S_t$.
The first controls its time derivative directly. For the second
we localize the fibre frequency before taking an ordinary
derivative in the fixed frame.
For a dyadic $n_0\ge1$ let $\Pi_{n_0}$ project onto $n_0\le\wt n<2n_0$
in the full fibre. In the next lemma $D$ differentiates
coefficients in the fixed frame. At exponent $q$ the expression
$(1+B)S_t V$ denotes $-\partial_t S_t V$ in the distributional
sense in time. On $L^2$ this agrees with the operator expression.

\begin{lemma}\label{mey:dy}
For $1<q<\infty$,
\begin{equation}\label{mey:vecdy}
 \|t(1+B) S_t V\|_{q,*}\le C_q\|V\|_q,\qquad
 \|\sqrt t\,D \Pi_{n_0} S_t V\|_{q,*}
        \le C_{q,\kappa} n_0 \|V\|_q .
\end{equation}
\end{lemma}
\begin{proof}
Start with $V\in L^2(\nu;\HH)\cap L^q(\nu;\HH)$ and work in
the finite fibres of Lemma~\ref{tr6:finiteheat}. Use a cutoff $L$,
project the input orthogonally, and denote the unshifted finite
heat by $S_t^0=e^{-t B_L}$.
None of the following bounds depends on $L$.

\emph{Time derivative.}
Take a standard Gaussian vector $\xi$ in that fibre,
independent of the stationary path.
The transition from $(X_0,\xi)$ to
$(X_t,U_{0,t}^{L*}\xi)$ defines a symmetric Markov semigroup
on the product law. Indeed the cocycle and Markov property give
composition. To see the symmetry take bounded measurable
test functions $\phi,\psi$, put $O=U^L_{0,t}$ and let $\gamma$
be the fibre Gaussian law. Then
\begin{align*}
 \E\int \phi(X_0,x)\psi(X_t,O^*x)\,\dd\gamma(x)
 &=\E\int \phi(X_0,Oy)\psi(X_t,y)\,\dd\gamma(y)\\
 &=\E\int \phi(X_t,O^*y)\psi(X_0,y)\,\dd\gamma(y).
\end{align*}
The first step uses orthogonality for the given path and
the second uses reversal from Lemma~\ref{tr6:finiteheat}. Strong continuity
follows on bounded continuous products and then by density.
On functions $\langle \xi,V(X_0)\rangle$ the semigroup acts by
$S_t^0 V$. Apply the scalar shifted square function of
Lemma~\ref{mey:sq} with $\gamma=1$ to these functions.
For a Gaussian linear functional with values in a time Hilbert
space, its $L^q$ norm is comparable to its $L^2$ norm by the
Gaussian moment inequalities. More precisely, if $(h_\ell)$
is an orthonormal basis of the finite fibre and $Z_t$ is a
deterministic vector function, then
\[
 \left\|\sum_\ell \langle\xi,h_\ell\rangle
       \langle Z_t,h_\ell\rangle\right\|_{L^q(\gamma;L^2(\dd t/t))}
 \asymp_q \left(\int |Z_t|^2\,\frac{\dd t}{t}\right)^{1/2}.
\]
Use this with $Z_t=t(1+B_L)e^{-t}S_t^0 V$ at each state and
integrate in the state variable. The resulting constant is
independent of the dimension.

\emph{Frequency estimates.}
Write the finite equation in the fixed frame as
\[
 (\partial_t+A) S_t^0 V=
   \left(2\sum_j\Xi_j^L D_j+R_L\right) S_t^0 V,\qquad
 R_L=\sum_j\big((\Xi_j^L)^2-\rho_j\Xi_j^L\big).
\]
We use the row estimates
\begin{align}
 \|\Pi_{n_0} R_L\|_{\infty,\mathrm{op}}&\le C_\kappa n_0^2,\notag\\
 \left|\Pi_{n_0}\sum_j\Xi_j^L \Pi_{K} W_j\right|
 &\le C d_{n_0,K}|W|,\qquad
 d_{n_0,K}=
 \begin{cases}
 K,& K<n_0/4,\\
 n_0,& n_0/4\le K\le4n_0,\\
 (n_0/K)^{3/2},&K>4n_0 ,
 \end{cases}\label{mey:row}
\end{align}
where $W$ has a horizontal index $j$ and a fibre index.
In the complex unit frame write $g(j,k)$ for the absolute
connection coefficient of \eqref{mey:g}. Since the pairs
$(j,k)$ with $j+k=m$ are disjoint for different outputs $m$,
the norm in the second row is bounded by
\[
 \sup_{n_0\le\wt m<2n_0}
 \left(\sum_{\substack{j+k=m\\ K\le\wt k<2K}}g(j,k)^2\right)^{1/2}.
\]
The estimate $g(j,k)\le CK\wt j^{-3/2}$ gives the first two cases. In the third case use metricity to
get $g(j,k)\le C n_0^{3/2}/K^2$ when $K>8n_0$, and the same
bound by comparability for $4n_0<K\le8n_0$. There are at most $4K$
summands, giving $C(n_0/K)^{3/2}$ in the last case.
For $R_L$ the sum of squares is diagonal and bounded by $Cn_0^2$
on these rows by $\sum_jg(j,k)^2\le C\wt k^2$. The score sum
is the adjoint, up to sign, of the same sum on inputs in the
band. The score matrix divided by $\wt k^2$ in input column $k$
has entries bounded at output $m$ by $C_\kappa/(\wt{m-k}\wt k)$
by \eqref{mey:g}. Indeed, the noise frequency is $m-k$, and
its score costs at most $C_\kappa\wt{m-k}^{1/2}$. Since
\[
 \sum_{k,m\in\Z}\wt k^{-2}\wt{m-k}^{-2}
       =\Big(\sum_{k\in\Z}\wt k^{-2}\Big)^2<\infty ,
\]
the Hilbert--Schmidt bound is uniform in the projections. In particular
\[
 \sum_K d_{n_0,K}\le C n_0,\qquad \sum_K K d_{n_0,K}\le C n_0^2 .
\]

\emph{An estimate at short times.}
Let $a_L$ be the supremum over $n_0$ of the square bounds of
\[
       \sqrt t\,D \Pi_{n_0} S_t^0,\qquad 0<t\le\delta^2/n_0^2,
\]
at $q$, with $0<\delta<1$ to be chosen. We first prove finiteness
for each $L$, so that a term proportional to $a_L$ can be
absorbed later. Consider the integral equation
\[
 U_t=P_t+\int_0^t P_{t-s}
            \Big(2\sum_j\Xi_j^L D_j+R_L\Big)U_s\,\dd s .
\]
On $0<t\le h\le1$ denote by $b_h(U)$ the sum of the square
bounds for $U_t$ and $\sqrt t\,D U_t$. For the integral term
$\mathcal T U$, set $s=ut$ and apply Lemma~\ref{mey:hheat}
to the horizontal scalar heat acting on the coefficient slots.
The first order coefficient and the potential have finite
operator norms for fixed $L$, so
\[
 b_h(\mathcal T U)\le C_{q,L} b_h(U)\int_0^1
     \big(1+(1-u)^{-1/2}\big)(\sqrt{h/u}+h)\,\dd u .
\]
The bound applies to a list of distinct times by using
the same $u$ for all entries. The series with terms
$\mathcal T^n P$ therefore converges for small $h$.
Integrability of the majorant and closedness justify
differentiation of each integral. Choose $h$ so that the series
contracts at both $q$ and $2$.
At exponent two variation of constants holds first on
$\Dom B_L=\Dom A$ in the finite coefficient space, by boundedness
of the lower order terms from the form graph to $L^2$.
Moreover
\[
 \|D e^{-tB_L}V\|_2\le
 \|B_L^{1/2}e^{-tB_L}V\|_2+
       \|(\Xi_j^L)_j\|_{\rm op}\|V\|_2
 \le ((2et)^{-1/2}+C_L)\|V\|_2 .
\]
This gives variation of constants by density on $L^2$, and the
finite square bounds at two there are precisely the uniform
operator bounds. Uniqueness for the contraction thus identifies
the sum with the finite heat at two, and at $q$ on common inputs
by convergence of the same partial sums.
Extend to $t\le1$ by the semigroup property and
$|S_t^0 V|\le P_t|V|$.

\emph{Uniformity in the cutoff.}
For fixed $K$ put $h_K=\delta^2/K^2$. Then
\[
 \frac{D\Pi_K S_s^0}{s^{-1/2}+K/\delta}
 =\frac{(s\wedge h_K)^{-1/2}}{s^{-1/2}+K/\delta}
    \left(\sqrt{s\wedge h_K}\,D\Pi_K S_{s\wedge h_K}^0\right)
                  S_{(s-h_K)_+}^0 .
\]
The scalar factor is at most one. Domination of the last family
by the scalar heat flow gives the square bound $C_q a_L$ for
the left hand side, uniformly in $K$.
In Duhamel's formula the projected first-order term now costs
at most $C_q a_L\sum_K d_{n_0,K}(s^{-1/2}+K/\delta)$ by
\eqref{mey:row}. Hence $a_L$ is bounded by
\[
 C_q+C_{q,\kappa}
 \sup_{n_0,\ t\le\delta^2/n_0^2}
 \sqrt t\int_0^t(t-s)^{-1/2}
    \{a_L(n_0 s^{-1/2}+n_0^2/\delta)+n_0^2\}\,\dd s
 \le C'_q+C'_{q,\kappa}(\delta a_L+\delta^2).
\]
For lists with different times use $s=ut$ inside every
integral. After taking the supremum inside, the part with $a_L$
is bounded by
\[
 C_{q,\kappa}a_L\int_0^1(1-u)^{-1/2}
       \sup_{n_0\sqrt t\le\delta}
       (n_0\sqrt{t/u}+tn_0^2/\delta)\,\dd u\le C'_{q,\kappa}\delta a_L .
\]
Choose $\delta$ so that $C'_{q,\kappa}\delta<1/2$. This gives
$\sup_L a_L<\infty$. For $0<t\le\delta^2/n_0^2$ the same calculation without
the factor $\sqrt t$ gives a square bound $C_q n_0$ for
$D \Pi_{n_0}(S_t^0-P_t)$. Indeed, before multiplying by
$\sqrt t$, the three terms have bounds proportional to
$a_L n_0$, $a_L n_0^2\sqrt t/\delta$ and $n_0^2\sqrt t$,
respectively. For larger times apply the semigroup property at
$h_{n_0}$ to get a square bound $C_{q,\kappa}n_0$ for
$D \Pi_{n_0} S_t^0$ itself. Apply these families to the input
$e^{-t}V$ in $L^q(\nu;L^2(\dd t))$, using the small interval
scalar square estimate \eqref{mey:hsquare} for the term with
$P_t$. For finitely many fibre coefficients apply this estimate
to their random signed sums and use Khintchine's inequalities in
the time Hilbert space. This proves the second assertion uniformly
in $L$.

\emph{Removal of the cutoff.}
By Lemma~\ref{tr6:graphs} the finite heat on projected inputs
converges to $e^{-tB}$ in $L^2$ at each $t$ and in integrated
$L^2$ on compact positive time intervals. Weak compactness in
the two square function spaces gives subsequential limits. After
restoring the shift, integration against smooth time tests with
finite cylinder coefficients identifies the first limit with
$-t\partial_t S_tV$.

For the second limit the preceding bounds also give, at each
fixed $t>0$,
\[
 \|D\Pi_{n_0} S_t^0 V\|_q
 \le C_{q,\kappa}(t^{-1/2}+n_0)\|V\|_q .
\]
Indeed for short times add the estimate for $DP_t$ to the
difference estimate. For the remaining times use the bound for
$D\Pi_{n_0} S_t^0$. For $V\in L^2\cap L^q$, the projected
heat fields converge weakly in $L^q$ by $L^2$ convergence
and uniform $L^q$ bounds. After multiplication by $e^{-t}$,
weak closedness of the coefficient graph identifies the derivative
limit as $D\Pi_{n_0} S_t V$. The same estimate and
$|S_t V|\le e^{-t}P_t|V|$ extend this to all $V\in L^q$.
On compact positive time intervals, pairing with smooth time
functions and cylinder coefficients identifies this derivative
with the limit in the square function estimate. Density in
$L^q$ extends both estimates in \eqref{mey:vecdy}.
\end{proof}

\passage{sub:15-6-3}

We apply the two square estimates to a pairing of the horizontal
differential with a covector. The time parameter in this pairing
will be divided between the two heat semigroups.

\begin{theorem}\label{mey:horiz}
For the horizontal generator,
\[
 \Dom(1+A_p)^{1/2}=\Dom D_p,\qquad
 \|(1+A_p)^{1/2} f\|_p\asymp_{p,\kappa}\|f\|_p+\|D_p f\|_p .
\]
\end{theorem}
\begin{proof}
\emph{The error in the projected heat equation.}
The horizontal part of the scalar differential need not satisfy
the covector heat equation. For a cylinder $f$ set
$F_t=\widehat D P_t^+f$, $G_t=P_H F_t$ and put
\[
 R_t=-(\partial_t+1+B)G_t
   =[P_H,B]F_t+P_H\Big(\sum_j M_j\nabla_j F_t+N F_t\Big),
\]
where $N$ is the bounded operator of \eqref{ht:N}. In sums below
$m$ ranges over dyadic frequencies. The identity follows from
Corollary~\ref{ht:energy}. The bounded off-diagonal estimates in
Lemma~\ref{mey:hheat} justify the projection on the operator
domain. More precisely with $C_j=[\Xi_j,P_H]$,
\[
 [P_H,B]=\sum_j(C_j\nabla_j-\nabla_j^* C_j)
       =\sum_j(2 C_j\nabla_j+[\Xi_j,C_j]-\rho_j C_j)
\]
as forms. Put
\[
 R_0'=P_H N+\sum_j([\Xi_j,C_j]-\rho_j C_j),\qquad
 R_j'=2C_j+P_H M_j .
\]
Thus $R_t=R_0'F_t+\sum_j R_j'\nabla_j F_t$ with bounded $R_0'$. Each $R_j'$ is supported in the
low block and the three blocks neighboring frequency $|j|$,
with norm $O(\wt j^{-2})$. It follows as in Lemma~\ref{dp:reverse}
that $\sum_j(\|\rho_jR_j'\|_\infty+\|[\Xi_j,R_j']\|)<\infty$.
For a finite cylinder field $W$, transposition gives
\[
 \langle R_j'\nabla_j F_t,W\rangle_2
 =\langle F_t,\rho_j (R_j')^*W-\Xi_j(R_j')^*W-(R_j')^*D_jW\rangle_2 .
\]
For $W\in\Dom\nabla_H$ we obtain
\begin{equation}\label{mey:defect}
 |\langle R_t,W\rangle_2|
 \le C_\kappa\E_\nu\left[|F_t|
       \left(|W|+\sum_m m^{-3/2}|D \Pi_{m} W|\right)\right].
\end{equation}
Indeed $\sum_j\|\Xi_j (R_j')^*\|<\infty$ by the same support and
size bounds. For the remaining sum use
\[
 \sum_{m/4\le\wt j\le4m}\wt j^{-2}|D_j\Pi_mW|
 \le \Big(\sum_{m/4\le\wt j\le4m}\wt j^{-4}\Big)^{1/2}|D\Pi_mW|
 \le C m^{-3/2}|D\Pi_m W|.
\] Writing $W_{\rm low}=P_{\rm low}W$, the low output in the derivative
pairing costs only $\sum_j\wt j^{-2}|D W_{\rm low}|$,
which is covered by the first two bands. To pass from finite form approximations, note that
\[
 |D \Pi_{m} W|\le|\nabla_H W|+Cm|W| .
\]
Indeed $\sum_j|\Pi_{m}\Xi_j W|^2\le Cm^2 |W|^2$.
For inputs of frequency $\wt k\le 8m$ sum the squares
of \eqref{mey:g} in $j$. For $\wt k>8m$, the output restriction
$\wt{j+k}<2m$ gives $\wt j\asymp\wt k$ and
$g(j,k)\le C m^{3/2}/\wt k^2$ by metricity. Each fixed complex
input direction $j$ shifts frequencies injectively. Summing
the two conjugate directions proves the asserted array bound.
Thus the weighted right side of \eqref{mey:defect} is continuous
in the form norm of $W$.

\emph{Square estimates for the pairing.}
Let $q=p/(p-1)$. Lemmas~\ref{mey:hheat} and~\ref{mey:dy} imply
\begin{align}
 \|tF_t\|_{p,*}+\|\sqrt t\,G_t\|_{p,*}&\le C_p\|f\|_p,\notag\\
 \left\|\sqrt t\left(|S_tV|+
         \sum_m m^{-3/2}|D \Pi_{m} S_tV|\right)\right\|_{q,*}
       &\le C_q\|V\|_q . \label{mey:pair}
\end{align}
For the horizontal part of $tF_t$ above time one use
the exponential shift and smoothing at time one.
For $\sqrt t S_tV$ use domination by $e^{-t}P_t|V|$
and the heat maximal inequality. The band sum converges since
$\sum_{m\ {\rm dyadic}}m^{-1/2}<\infty$.
Constants in the rest of the proof may depend on $\kappa$.

\emph{The Riesz transform.}
We divide the heat time between the scalar function and the
test field. For a bounded finite Fourier field $V$ and
$0\le u\le1/2$ put
$J(t,u)=\langle G_{(1-u)t},S_{ut}V\rangle_2$.
For $t>0$ and $0<u\le1/2$, differentiation and
self-adjointness of $B$ give
\begin{align*}
 \partial_u J(t,u)&=t\langle R_{(1-u)t},S_{ut}V\rangle_2 ,\\
 -\partial_t J(t,1/2)
 &=\tfrac12\langle R_{t/2},S_{t/2}V\rangle_2+
                   \langle G_{t/2},(1+B)S_{t/2}V\rangle_2 .
\end{align*}
In particular \eqref{mey:defect}--\eqref{mey:pair} give
\[
 \int_0^\infty\sqrt t\,|\langle R_{(1-u)t},S_{ut}V\rangle_2|\,\dd t
 \le \frac{C_p}{(1-u)\sqrt u}\|f\|_p\|V\|_q
                 \qquad (0<u\le1/2).
\]
Here we used Cauchy--Schwarz in the dilation-invariant measure
$\dd t/t$. For the second term in $-\partial_tJ(t,1/2)$ use
\eqref{mey:vecdy} with $\|\sqrt t G_t\|_{p,*}$. Now
\[
 J(t,0)=J(t,1/2)-\int_0^{1/2}\partial_uJ(t,u)\,\dd u .
\]
The boundary term $\sqrt t J(t,1/2)$ vanishes at zero and infinity
by the shifted scalar form estimate for $f\in\Dom D$.
Integrating against $t^{-1/2}\dd t$ and integrating the first
term by parts gives
\begin{align*}
 \sqrt\pi\,|\langle D(1+A)^{-1/2} f,V\rangle_2|
 &\le\int_0^{1/2}\int_0^\infty t^{-1/2}
                         |\partial_u J(t,u)|\,\dd t\,\dd u\\
 &\quad+2\int_0^\infty\sqrt t\,|\partial_t J(t,1/2)|\,\dd t
 \le C_p\|f\|_p\|V\|_q .
\end{align*}
The identification at $u=0$ uses the scalar potential integral
on the first $L^2$ graph. Strong continuity allows $u\downarrow0$.
For a cylinder $f$ the $L^2$ derivative of
$v=(1+A)^{-1/2}f$ thus belongs to $L^p$. The potential also
belongs to $L^p$, so Theorem~\ref{mey:domain} gives
$v\in\Dom D_p$ by weak transposition. Approximate an arbitrary
$f\in L^p$ by cylinders. Consistency of the potentials and
closedness of $D_p$ give
\[
 \|(1+A_p)^{-1/2}f\|_p+\|D_p(1+A_p)^{-1/2}f\|_p
   \le C_{p,\kappa}\|f\|_p .
\]
This proves $\Dom(1+A_p)^{1/2}\subset\Dom D_p$.

\emph{The reverse inclusion.}
For cylinders $f,g$ set $v=(1+A)^{-1/2}g$.
The bound just obtained at exponent $q$ gives
\[
 |\langle (1+A)^{1/2} f,g\rangle_2|
 =|\langle f,v\rangle_2+\langle Df,Dv\rangle_2|
 \le C_{p,\kappa}(\|f\|_p+\|Df\|_p)\|g\|_q .
\]
Consequently $(1+A)^{1/2}f\in L^p$. Applying the consistent
potentials on $L^2\cap L^p$ gives
$f=(1+A_p)^{-1/2}(1+A)^{1/2}f$. Approximation of $f$ in the
minimal graph proves the converse inclusion and the norm estimates.
\end{proof}

\passage{sub:15-6-4}

We apply the square root identities to the cost of prescribing
a tuple of inverse marks. Fix $1<p<\infty$ and $0<s\le1$.
For the horizontal and full
generators take $(L_0,a)=(A,1)$ and $(\widehat A,b)$,
respectively, with $b$ as in \eqref{mey:pot}. Put
\[
 H_{L_0}^{s,p}=(a+L_0)^{-s/2}L^p(\nu),\qquad
 |u|_{s,p;L_0}=\|(a+L_0)^{s/2}u\|_p .
\]
For a set $E$ of weldings define
\[
 c_{s,p;L_0}(E)=\inf_u |u|_{s,p;L_0},\qquad
 \operatorname{Cap}_{s,p;L_0}(E)=c_{s,p;L_0}(E)^p .
\]
Here $u$ ranges over the nonnegative elements of $H_{L_0}^{s,p}$
which are at least one $\nu$-almost everywhere on an open
neighborhood of $E$.
Fix an ordered list $z$ of $m$ distinct labels. Write $Q=Q_z$
for their inverse marks and $\Omega_z$ for the corresponding
chamber. Let $K_0\Subset\Omega_z$ be compact, $y\in K_0$, and
$B_\epsilon(y)$ a ball in the angular torus.
Use $\operatorname{Cap}^{\T^m}_{s,p}$ for the same definition with the
torus potential space $H^{s,p}=(1-\Delta)^{-s/2}L^p$ and ordinary volume.

\begin{theorem}\label{cap:frac}
Each $u\in H_{L_0}^{s,p}$ has a quasi-continuous representative
$\widetilde u$, unique up to a set of zero capacity. For $d>0$,
\begin{equation}\label{cap:linear}
 c_{s,p;L_0}(|\widetilde u|>d)\le d^{-1}|u|_{s,p;L_0}.
\end{equation}
For compact $E\subset K_0$,
\[
 \operatorname{Cap}_{s,p;L_0}(Q^{-1}E)
    \asymp_{K_0,z,s,p,\kappa}\operatorname{Cap}^{\T^m}_{s,p}(E).
\]
Uniformly on $K_0$ for small $\epsilon>0$,
\begin{equation}\label{cap:balls}
 \operatorname{Cap}_{s,p;L_0}(Q^{-1}B_\epsilon(y))\asymp
 \begin{cases}
 \epsilon^{m-sp},&sp<m,\\
 (\log(1/\epsilon))^{1-p},&sp=m,\\
 1,&sp>m .
 \end{cases}
\end{equation}
Consequently,
\[
  \operatorname{Cap}_{s,p;L_0}(Q^{-1}\{y\})>0\iff sp>m.
\]
\end{theorem}
\begin{proof}
\emph{Quasi-continuity.}
The argument of \eqref{mey:scale} applies to both shifted Markov
generators. In particular these spaces are the complex interpolation
spaces between $L^p$ and the corresponding first graph by
Theorems~\ref{mey:domain} and \ref{mey:horiz}. Cylinders are dense,
since the first graph is dense in the intermediate spaces.
For a continuous cylinder $u=(a+L_0)^{-s/2}v$ the open set
$\{|u|>d\}$ has admissible majorant $d^{-1}(a+L_0)^{-s/2}|v|$
by positivity. Its norm is $d^{-1}\|v\|_p$. Summation of
nonnegative admissible functions with summable norms gives
countable subadditivity of $c_{s,p;L_0}$. Moreover
$\nu^*(E)^{1/p}\le a^{-s/2}c_{s,p;L_0}(E)$ by contractivity of
the unshifted heat flow, where $\nu^*$ is outer probability.
For completeness choose cylinders $u_n$ converging to $u$ in
the potential norm with $|u_{n+1}-u_n|_{s,p;L_0}\le 2^{-2n}$.
Put
\[
 O_N=\bigcup_{n\ge N}\{|u_{n+1}-u_n|>2^{-n}\}.
\]
Then $c_{s,p;L_0}(O_N)\le2^{1-N}$ and $u_n$ converges uniformly
off $O_N$. The limit represents $u$ by the outer probability
bound. Off $O_N$ its distance from $u_N$ is at most $2^{1-N}$.
For $d>2^{1-N}$,
\[
 c_{s,p;L_0}(|\widetilde u|>d)
 \le 2^{1-N}+(d-2^{1-N})^{-1}|u_N|_{s,p;L_0}.
\]
Let $N\to\infty$. If two representatives agree almost everywhere
and are continuous off an open set $O$, their disagreement set
adjoined to $O$ is open and differs from $O$ by a null set.
Every admissible majorant of $O$ is admissible on this union.
Take $O$ of arbitrarily small capacity to obtain uniqueness.

\emph{Reduction to the chamber.}
Write $R_zG$ for a version of the conditional mean of $G$
given $Q_z$, as a function on the chamber.
For smooth $\chi$ supported in the chamber, the maps
\[
 G\longmapsto\chi R_zG,\qquad f\longmapsto(\chi f)(Q)
\]
are bounded between the corresponding potential spaces in
the indicated directions. At $s=0$ use the local upper and
lower bounds for $p_z$. At $s=1$ use Proposition~\ref{cap:map}.
For the horizontal restriction the transfer of one derivative
uses only the finite horizontal right inverse. For every $m$, projecting the full gradient in \eqref{cap:ext} onto
the horizontal frame gives the extension estimate there as well.
Interpolate, using the ordinary Sobolev norm on the torus
at $s=1$ by the periodic Riesz transform theorem.
Choose $\chi\ge0$ equal to one near $K_0$.
If $u\ge0$ and $u\ge1$ almost everywhere on an open
$O\supset Q^{-1}E$, then $\chi R_z u\ge\chi R_z{\bf1}_O$.
For $0<\eta<1$,
Lemma~\ref{cap:open} and a finite cover of $E$ make
$(1-\eta)^{-1}\chi R_z u$ admissible on the torus. Conversely
$(\chi f)(Q)$ is admissible whenever $f$ is admissible there.
This gives the capacity comparison, including singletons.
For open balls use concentric closed balls of half and twice
the radius in a slightly larger compact subset of the chamber.

\emph{Capacity of a torus ball.}
Write $J_s$ for
the positive convolution kernel of $(1-\Delta)^{-s/2}$ with
respect to ordinary volume. Its integral formula is
\[
 J_s(x)=\frac1{\Gamma(s/2)}\int_0^\infty
   e^{-t}t^{s/2-1}(4\pi t)^{-m/2}
       \sum_{k\in\Z^m}e^{-|x+2\pi k|^2/(4t)}\,\dd t .
\]
For $0<|x|<1/2$ it is comparable to $|x|^{s-m}$ if $s<m$
and to $\log(e/|x|)$ if $s=m$. Split at $|x|^2$ and $1$.
The translates other than zero contribute a bounded function
near zero. For $sp>m$, $J_s\in L^{p/(p-1)}$ so that the space
embeds in continuous functions by translation continuity. This
gives a positive lower bound even at a point. The constant function
supplies the upper bound.

For $sp\le m$ we have $s<m$. Let $\sigma_\epsilon$ be normalized
volume on $B_\epsilon(0)$, and $q=p/(p-1)$. Any admissible $J_s*v$
satisfies $1\le\|v\|_p\|J_s*\sigma_\epsilon\|_q$. For shortest
lifts,
\[
 J_s*\sigma_\epsilon(x)\le C (|x|\vee\epsilon)^{s-m}.
\]
Inside twice the radius integrate over the ball of radius
$3\epsilon$ and divide by the small ball volume.
Outside use the pointwise kernel bound. Radial integration gives
$\|J_s*\sigma_\epsilon\|_q\le C\epsilon^{s-m/p}$ if $sp<m$ and
at most $C(\log(1/\epsilon))^{1/q}$ at equality.
For the reverse bound when $sp<m$ use
$v=C\epsilon^{-s}{\bf1}_{B_{2\epsilon}(0)}$.
At equality take
\[
 v(x)=\frac{C}{\log(1/\epsilon)}|x|^{-s}
                     {\bf1}_{\{3\epsilon<|x|<1/4\}}.
\]
For the annular test and $|y|<2\epsilon$,
\[
 (J_s*v)(y)\ge\frac{c C}{\log(1/\epsilon)}
                 \int_{3\epsilon}^{1/4}\frac{\dd r}{r}.
\]
In the subcritical test, for $|y|<3\epsilon/2$ integrate on
the ball centered at $y$ of radius $\epsilon/2$.
Increasing $C$ makes the potentials admissible. Their costs are
\[
 \|v\|_p^p\le C'
 \begin{cases}
 \epsilon^{m-sp},&sp<m,\\
 (\log(1/\epsilon))^{-p}\displaystyle\int_{3\epsilon}^{1/4}
      \frac{\dd r}{r},&sp=m .
 \end{cases}
\]
Translation gives uniformity. In both cases the bound tends to
zero and hence the point capacity vanishes.
\end{proof}

\begin{example}\label{cap:dimtwo}
For the energy norm, $s=1$ and $p=2$. Prescribing the inverse
image of one label gives a set of positive capacity. For two distinct
labels, the capacity of a ball of radius $\epsilon$ about an interior
configuration is of order $1/\log(1/\epsilon)$. In particular,
the corresponding two-point fibre has zero capacity.
\end{example}

In Section~\ref{sec:18-5} we shall compare these capacities with
the probability that the path visits a prescribed set of
configurations. We now use the transport constructed above to
differentiate observations made at several times.
\section{Path and noise derivatives}\label{ch:16}

A single observation $f(X_t)$ has a state differential
$\widehat Df(X_t)$. We may transport it to the initial welding
or to an intermediate time $s<t$. In the first case we retain
all directions. In the second we project onto the horizontal
directions of the driving noise.

We extend these two operations to products and close them in
$L^p$. The predictable projection of the time derivative gives
the integrand in the martingale representation. Iterating the
representation leads to a second question. How much of a path
variable can be recovered from the initial welding and the
Brownian coordinates alone?

\subsection{The derivative on path space}\label{sec:16-1}
Fix $T>0$. On the stationary path space with law $\Prob$ and
completed natural filtration $(\mathcal F_t)_{0\le t\le T}$,
write $\E_s=\E[\,\cdot\mid\mathcal F_s]$. Recall the transport
$V_{s,t}$ of Section~\ref{sec:15-5} and the projection
$P_H:\HH\to H$. Put $\mathfrak H_T=L^2(0,T;H)$. The space of
directions is
\[
 E_T=\HH\oplus\mathfrak H_T.
\]
The initial direction may have components in the three low modes.
The time-dependent direction takes its values in $H$.

\passage{sub:16-1-1}

\label{ch:path6}\label{bk:32}

We call path cylinders the elements of the linear span of
\[
 F=\prod_{i=0}^d f_i(X_{t_i}),\qquad
 0=t_0<t_1<\cdots<t_d\le T,\qquad f_i\in\cC .
\]
We allow $f_0=1$. Write $F_i'$ for the differential in the $i$th
argument,
\[
 F_i'=\left(\prod_{k\ne i} f_k(X_{t_k})\right)(\widehat D f_i)(X_{t_i}).
\]

\begin{definition}\label{pa6:pathdef}
On expressions for path cylinders define the initial and time
derivatives by linear extension of
\begin{equation}\label{pa6:def}
 D_{\rm in}F=\sum_{i=0}^d V_{0,t_i}F_i',\qquad
 D_s^{\rm p}F=\sqrt2\,P_H\sum_{t_i>s}V_{s,t_i}F_i',
 \qquad {\bf D}F=(D_{\rm in}F,D^{\rm p}F).
\end{equation}
\end{definition}

For $0<a<b\le T$ and $F=f(X_a)g(X_b)$ this gives
\[
 \frac1{\sqrt2}D_s^{\rm p}F
 =P_H\left\{
 \mathbf1_{s<a}g(X_b)V_{s,a}\widehat Df(X_a)
 +\mathbf1_{s<b}f(X_a)V_{s,b}\widehat Dg(X_b)\right\},
\]
where a term is omitted outside the indicated interval. In
particular the first observation remains as a scalar multiplier
after time $a$. We must show that different cylinder expressions
for the same variable give the same derivative.

Let $\Pi_{\rm pred}$ denote orthogonal projection from
$L^2(\Prob;\mathfrak H_T)$ onto $\mathcal P_T^2(H)$. Recall the
integrand map $R$ of Theorem~\ref{mr:rep} and the state projection
$j_0^*$, normalized by
\[
 F=\E_0 F+\sqrt2 I_T(RF),\qquad (j_0^*F)(X_0)=\E_0 F .
\]
The time derivative can involve future observations. We first
compute its predictable projection on products and compare it with
the integrand in the representation of Theorem~\ref{mr:rep}.

\passage{sub:16-1-2}

The cylinder span is dense in $L^p(\mathcal F_T)$ for $1\le p<\infty$.
Indeed a countable collection of the averages $J_{a,b}$ with
trigonometric $a,b$ determines each continuous welding, by Fourier
uniqueness applied to $\cos h$ and $\sin h$. The corresponding
point evaluations are limits of Fej\'er sums. Smooth approximation
in finitely many coordinates and path continuity give density.
State cylinder functions and their full gradients are bounded by
the chain rule and
\[
 |D_v J_{a,b}|\le\|b\|_\infty
       (\|a'\|_\infty\|v\|_2+\|a\|_\infty\|v'\|_2)
       \le C_{a,b}|v|_{\HH}
\]
with scalar norms here on the circle. Thus \eqref{dp:bound} gives, for every $p\ge2$,
\[
 \|D_{\rm in}F\|_p+\|D^{\rm p}F\|_{L^p(\Prob;\mathfrak H_T)}
 \le C_{p,T,\kappa}\sum_{i=0}^d\|\widehat D f_i\|_\infty
                          \prod_{k\ne i}\|f_k\|_\infty .
\]
For the time component use Minkowski's inequality in $L^{p/2}$.
The same integrability follows for $1<p<2$ by inclusion.

For a fixed product in \eqref{pa6:def}, separate the observed
factors from the conditional mean of the remaining factors. Set
\[
 C_i=\prod_{k<i}f_k(X_{t_k}),\qquad
 g_d=f_d,\qquad g_i=f_iP_{a_i}g_{i+1},\quad
 a_i=t_{i+1}-t_i\quad(i<d).
\]
Thus $\E_{t_i}F=C_i g_i(X_{t_i})$. Multiplication by a cylinder
is continuous in the full gradient graph by the preceding bound.
Induction using \eqref{ht:inter} gives
$g_i\in\Dom\widehat D\cap L^\infty$ and
\[
 \widehat D g_i=(P_{a_i}g_{i+1})\widehat D f_i
                  +f_i T_{a_i}\widehat D g_{i+1}.
\]

\begin{lemma}\label{pa6:step}
For a cylinder product,
\[
 \E_0 D_{\rm in}F=(\widehat D g_0)(X_0),\qquad
 \E_s D_s^{\rm p}F=\sqrt2 C_i (DP_{t_i-s}g_i)(X_s)
              \quad(t_{i-1}<s<t_i).
\]
\end{lemma}
\begin{proof}
Let $Z_i$ be the sum of the differentials of the product from
$i$ through $d$, transported to $t_i$. It satisfies
\begin{align*}
 Z_d&=\widehat Df_d(X_{t_d}),\\
 Z_i&=\widehat D f_i(X_{t_i})\prod_{k>i} f_k(X_{t_k})
       +f_i(X_{t_i})V_{t_i,t_{i+1}}Z_{i+1}.
\end{align*}
If $\E_{t_{i+1}}Z_{i+1}=\widehat Dg_{i+1}(X_{t_{i+1}})$,
the Markov property and \eqref{dp:fk} give
\[
 \E_{t_i}Z_i
   =\big[(P_{a_i}g_{i+1})\widehat D f_i
            +f_i T_{a_i}\widehat Dg_{i+1}\big](X_{t_i})
   =\widehat Dg_i(X_{t_i}).
\]
Since $Z_0=D_{\rm in}F$, backward induction proves the first
assertion. For $t_{i-1}<s<t_i$ the cocycle gives
$D_s^{\rm p}F=\sqrt2\,C_iP_H V_{s,t_i}Z_i$. Condition first at
$t_i$ and use \eqref{dp:grad} from $s$ to $t_i$. These conditional
means have predictable versions by Lemma~\ref{tf:back}, and the
time derivative vanishes after $t_d$.
\end{proof}

The conditional means give the pairing of a cylinder derivative
with an initial field and a predictable process. To prove
closability we shall multiply these tests by arbitrary path
cylinders. The three target spaces are the Bochner $L^p$ spaces
with fibres $\HH$, $\mathfrak H_T$ and $E_T$, respectively.
We retain the symbols for the closures and write $\delta_X$
for the adjoint of $\mathbf D$ in $L^2$.

\begin{theorem}\label{pa6:main}
The operators $D_{\rm in}$, $D^{\rm p}$ and $\mathbf D$ are well
defined and closable in $L^p$ for $1<p<\infty$. If $F$ belongs
to the joint domain in $L^2$, then
\begin{equation}\label{pa6:cond}
 j_0^*F\in\Dom\widehat D,\qquad
 \widehat D j_0^*F=j_0^*D_{\rm in}F,\qquad
 \Pi_{\rm pred}D^{\rm p}F=\sqrt2 RF .
\end{equation}
For $v\in L^2(\nu;\HH)$ and $u\in\mathcal P_T^2(H)$,
\begin{align}
 (j_0v,u)\in\Dom\delta_X&\iff v\in\Dom\widehat\delta,\notag\\
 \delta_X(j_0v,u)&=j_0\widehat\delta v+I_T(u).
 \label{pa6:unify}
\end{align}
For horizontal $v$ one may replace $\widehat\delta$ by $\delta$.
\end{theorem}
\begin{proof}
Since $g_0=j_0^*F$, Lemma~\ref{pa6:step} gives the initial
identity in \eqref{pa6:cond}. On each interval Lemma~\ref{tf:back}
gives
\[
 \E_{t_i}F-\E_{t_{i-1}}F
 =\sqrt2\int_{t_{i-1}}^{t_i}
      C_i\langle(DP_{t_i-s}g_i)(X_s),\dd W_s\rangle_H .
\]
The right side is the integral of the conditional mean in
Lemma~\ref{pa6:step}. To identify that mean with the predictable
projection, pair with any bounded predictable step process $u$.
Fubini and conditioning at $s$ give
\[
 \E\int_0^T\langle D_s^{\rm p}F,u_s\rangle_H\,\dd s
 =\E\int_0^T\langle \E_s D_s^{\rm p}F,u_s\rangle_H\,\dd s .
\]
These steps are dense. Summing the martingale increments and
using uniqueness of the integrand proves \eqref{pa6:cond} on
products. In particular
\begin{equation}\label{pa6:duality}
 \E\langle{\bf D}F,(v(X_0),u)\rangle_{E_T}
 =\E[F((\widehat\delta v)(X_0)+I_T(u))]
\end{equation}
whenever $v\in\Dom\widehat\delta$ and $u$ is predictable and
square integrable.

Take a finite deterministic Fourier vector $v$, a deterministic
$H$-valued time step $u$, and a path cylinder $G$.
Applying \eqref{pa6:duality} to $FG$ gives, for $h=(v,u)$,
\begin{equation}\label{pa6:core}
 \E[G\langle{\bf D}F,h\rangle_{E_T}]
 =\E\!\left[F\left(G\{\rho_v(X_0)+I_T(u)\}
                     -\langle{\bf D}G,h\rangle_{E_T}\right)\right],
 \qquad \rho_v=\widehat\delta v .
\end{equation}
The variable in parentheses belongs to every finite $L^q$ by
the cylinder estimates and Gaussian moments. The formal product rule used here follows by merging the two
time lists and applying the state rule at coincident times.
Products $Gh$ span a dense subspace of
$L^q(\mathcal F_T;E_T)$ for $1\le q<\infty$. Thus if a cylinder
expression represents zero almost surely, \eqref{pa6:core} forces
its derivative to vanish as well.
Suppose $F_n\to0$ in $L^p$ and $\mathbf DF_n\to Z$ in $L^p(\Prob;E_T)$.
With $q=p/(p-1)$, \eqref{pa6:core} gives
\[
 |\E\langle Z,Gh\rangle_{E_T}|
 \le\limsup_n\|F_n\|_p
   \|G\{\rho_v(X_0)+I_T(u)\}-\langle{\bf D}G,h\rangle_{E_T}\|_q=0.
\]
Hence $Z=0$. The same estimate with $v=0$ uses only convergence
of the time derivatives. With $u=0$ it uses only convergence
of the initial derivatives. This gives both separate closures.

For the closed graph in $L^2$ use closedness of $\widehat D$,
boundedness of $R$ and the two conditional projections to pass
\eqref{pa6:cond} to the limit. Equation \eqref{pa6:duality}
proves sufficiency in \eqref{pa6:unify}. Necessity follows by
testing against $j_0 f$ for $f\in\cC$, since then
$\mathbf D j_0 f=(j_0\widehat D f,0)$. For $v$ horizontal we have
$\langle v,\widehat Df\rangle=\langle v,Df\rangle$ on the common
scalar core, giving the last assertion.
\end{proof}

\passage{sub:16-1-3}

\begin{definition}\label{pa6:sob}
For $1<p<\infty$, $\mathbb D_X^{1,p}$ is the completion of the
path cylinders under the norm
\[
 \|F\|_{1,p;X}=(\|F\|_p^p+\|{\bf D}F\|_{L^p(\Prob;E_T)}^p)^{1/p}.
\]
\end{definition}

By Theorem~\ref{pa6:main}, this space is the domain of the joint
closure. If $1<p\le q<\infty$, then
$\mathbb D_X^{1,q}\subset\mathbb D_X^{1,p}$ and the two derivatives
agree on $\mathbb D_X^{1,q}$ by the inclusion of the graph norms.
Each component of the joint closure is a restriction of the
corresponding separate closure. The predictable representation
requires only the time component.

\begin{corollary}\label{pa6:clark}
For $F$ in the separate $L^2$ domain of $D^{\rm p}$,
\begin{equation}\label{pa6:CO}
 F=\E_0F+I_T(\Pi_{\rm pred}D^{\rm p}F).
\end{equation}
\end{corollary}
\begin{proof}
Choose cylinders $F_n$ converging in the graph of $D^{\rm p}$.
In $L^2(\dd s\,\dd\Prob;H)$,
\[
 \Pi_{\rm pred}D^{\rm p}F=\lim_n\Pi_{\rm pred}D^{\rm p}F_n
                =\lim_n\sqrt2 RF_n=\sqrt2 RF .
\]
The Clark--Ocone formula \eqref{pa6:CO} follows from the
representation theorem.
\end{proof}

For a calculus obtained by differentiating an It\^o map on
manifold paths see \cite{EL}. Here \eqref{ht:inter} and the
endpoint bounds \eqref{dp:bound} give the derivative of a single
observation. The chain rule then covers smooth functions of
several observations.

Let $F=(F_1,\ldots,F_d)$ with $F_i\in\mathbb D_X^{1,p}$ and
$\phi\in C^1(\R^d)$ with bounded first derivatives.

\begin{proposition}\label{pa6:chain}
We have $\phi(F)\in\mathbb D_X^{1,p}$ and
\[
 {\bf D}\phi(F)=\sum_{i=1}^d\partial_i\phi(F){\bf D}F_i .
\]
If $f\in\Dom\widehat D$ and $0\le t\le T$, then
$j_tf\in\mathbb D_X^{1,2}$ and
\begin{equation}\label{pa6:slice}
 {\bf D}j_t f=\left(V_{0,t}\widehat Df(X_t),\
        \sqrt2\,{\bf1}_{s<t}P_H V_{s,t}\widehat Df(X_t)\right)
        \quad\text{in }L^2(\Prob;E_T).
\end{equation}
\end{proposition}
\begin{proof}
On the bounded ranges of core approximants use polynomial
approximation of $\phi$ and its first derivatives on a box.
For example, mollify on a slightly larger box and use the
Bernstein polynomials, whose derivatives are Bernstein averages
of difference quotients. The product rule and closedness yield
the formula on cylinders. For graph approximants $F^n$ to $F$,
the derivative error is a sum of terms of the form
\[
 \partial_i\phi(F^n){\bf D}(F_i^n-F_i)
    +\big(\partial_i\phi(F^n)-\partial_i\phi(F)\big){\bf D}F_i .
\]
The first tends to zero in $L^p$ by boundedness, the second by
dominated convergence on an almost surely convergent subsequence.
For \eqref{pa6:slice}, the estimate \eqref{dp:pull} gives on
state cylinders
\[
 \E|{\bf D}j_t f|_{E_T}^2
 \le C_{T,\kappa}(1+2t)\|\widehat D f\|_2^2 .
\]
By stationarity $j_t$ is an isometry in $L^2$. Approximation in
the full state graph therefore gives the asserted formula.
The chain rule uses only convergence of the component being
differentiated, so it holds for each separate $L^p$ closure as well.
\end{proof}

By duality the product rule differentiates a random multiplier
inside the divergence.

\begin{proposition}\label{pa6:mul}
Let $Z\in\Dom\delta_X$ and $G\in\mathbb D_X^{1,2}\cap L^\infty$.
If $\langle{\bf D}G,Z\rangle_{E_T}\in L^2$, then $GZ\in\Dom\delta_X$
and
\begin{equation}\label{pa6:prod}
 \delta_X(GZ)=G\delta_X Z-\langle{\bf D}G,Z\rangle_{E_T}.
\end{equation}
\end{proposition}
\begin{proof}
For a cylinder $F$ apply Proposition~\ref{pa6:chain} to a smooth
cutoff of the product on the bounded ranges of $F,G$. Then
\[
 \E\langle{\bf D}F,GZ\rangle
 =\E\langle{\bf D}(FG),Z\rangle-\E[F\langle{\bf D}G,Z\rangle]
 =\E[F(G\delta_XZ-\langle{\bf D}G,Z\rangle)] .
\]
The last expression is bounded by a constant times $\|F\|_2$.
For $Z=(0,u)$ the same proof uses only the separate graph of
$D^{\rm p}$, since its adjoint is determined on the same cylinder
core.
\end{proof}

\begin{example}\label{pa6:anticip}
Take a bounded $G$ in the separate time domain and a deterministic
step function $u\in L^2(0,T;H)$. Then
\[
 \delta_X(0,Gu)=G I_T(u)-\int_0^T\langle D_s^{\rm p}G,u_s\rangle_H\,\dd s .
\]
For bounded $f\in\Dom\widehat D$ and $G=f(X_t)$ the correction uses the transported state differential
in \eqref{pa6:slice}, and vanishes when $u$ is supported after $t$.
\end{example}

We next show that the cylinder derivatives detect every
direction. Pairing with a fixed $(v,u)\in E_T$ amounts to
testing the partial
differentials against the path
\[
 z_t=V_{0,t}^*\left(v+\sqrt2\int_0^t
                         (V_{0,s}^{-1})^*u_s\,\dd s\right).
\]
Here $u_s$ is included in $\HH$. This path is continuous and
\[
 \langle{\bf D}F,(v,u)\rangle_{E_T}
       =\sum_i\langle F_i',z_{t_i}\rangle_{\HH}.
\]
Indeed the cocycle gives
$V_{s,t}^*=V_{0,t}^*(V_{0,s}^{-1})^*$, and the operator norms and
inverse norms are bounded on each compact time interval almost surely.

\begin{proposition}\label{pa6:total}
There exist path cylinders $(F_n)_{n\ge1}$ such that
\[
 \overline{\Span\{{\bf D}F_n(\omega):n\ge1\}}=E_T
                       \quad\text{for }\Prob\text{-almost every }\omega .
\]
\end{proposition}
\begin{proof}
At each welding $h$, let $w\in\HH$ annihilate the gradients of
$J_{a,b}$ for $a=1,\sin x$ and real trigonometric basis elements
$b$. By the embedding $\HH\subset H^1(\T)$ and Fourier approximation,
\[
 \int (aw)'(x)b(h(x))\,\lambda(\dd x)=0,\qquad b\in C(\T).
\]
Composition by $h$ maps $C(\T)$ onto itself. Thus both $w$ and
$w\sin x$ are constant, so $w=0$. Take these functions at a
countable dense set of times containing zero. For any annihilator
$(v,u)$ of their path derivatives the preceding formula gives
$z_t=0$ at those times, hence everywhere. Invertibility first
gives $v=0$ and then differentiation of the Bochner integral
gives $(V_{0,s}^{-1})^*u_s=0$ almost everywhere. Thus $u=0$.
\end{proof}

\passage{sub:16-1-4}

Conditioning on the initial welding separates the fluctuations
generated during $[0,T]$ from those of the initial law. To control
their entropy we use the martingale argument of \cite{Hsu}.
For a sigma-field $\mathcal G$
write $\E_{\mathcal G}$ for conditional expectation and put
\[
 \operatorname{Var}_{\mathcal G} F
 =\E_{\mathcal G}F^2-(\E_{\mathcal G}F)^2,\qquad
 \operatorname{Ent}_{\mathcal G}Y
 =\E_{\mathcal G}(Y\log Y)-(\E_{\mathcal G}Y)\log(\E_{\mathcal G}Y)
\]
for $F\in L^2$ and $0\le Y\in L^1$, with $0\log0=0$.
Subscript $0$ refers to $\mathcal F_0$.
Use $\|\cdot\|_{[0,T]}$ for the norm of $\mathfrak H_T$.

\begin{theorem}\label{pa6:ls}
For $F\in\Dom D^{\rm p}$ in $L^2$, almost surely,
\begin{align}
 \E_0\|D^{\rm p}F\|_{[0,T]}^2-\operatorname{Var}_0 F
 &=\E_0\|(I-\Pi_{\rm pred})D^{\rm p}F\|_{[0,T]}^2,\label{pa6:var}\\
 \operatorname{Ent}_0(F^2)
 &\le 2\E_0\|D^{\rm p}F\|_{[0,T]}^2.\label{pa6:lsineq}
\end{align}
The constants in the conditional variance and entropy inequalities
are respectively $1$ and $2$, both optimal for every $T>0$.
\end{theorem}
\begin{proof}
Multiplication by a bounded initial variable commutes with
$\Pi_{\rm pred}$. The conditional isometry in \eqref{pa6:CO} gives
\[
 \operatorname{Var}_0F=\E_0\|\Pi_{\rm pred}D^{\rm p}F\|_{[0,T]}^2,
 \quad
 \E_0\langle\Pi_{\rm pred}D^{\rm p}F,
           (I-\Pi_{\rm pred})D^{\rm p}F\rangle_{[0,T]}=0 .
\]
Subtracting proves \eqref{pa6:var}.

For a cylinder $F$ and $\epsilon>0$ put
$M_s=\E_s(F^2+\epsilon)$ and $h=\Pi_{\rm pred}(2F D^{\rm p}F)$.
Then $\dd M_s=\langle h_s,\dd W_s\rangle_H$. The projection is
conditional expectation on the predictable sigma-field under
$\dd s\,\dd\Prob$, where the projection of $F^2+\epsilon$ equals
$M_s$ by testing predictable steps. Thus
\[
 |h_s|^2\le4 M_s\,\Pi_{\rm pred}(|D^{\rm p}F|^2)_s .
\]
The scalar projection is taken in $L^1$. It\^o's formula for
$x\log x$ on $[\epsilon,\|F\|_\infty^2+\epsilon]$ gives
\[
 \operatorname{Ent}_0(F^2+\epsilon)=
       \tfrac12\E_0\int_0^T |h_s|^2/M_s\,\dd s
       \le 2\E_0\|D^{\rm p}F\|_{[0,T]}^2 .
\]
Let $\epsilon$ decrease to zero. For graph approximants take a
subsequence on which the functions, their conditional second
moments and conditional energies converge almost surely, using
$L^1$ convergence for both conditional quantities. Conditional
Fatou applied to $x\log x+1/e$ proves \eqref{pa6:lsineq}.

To see sharpness, choose a real $f\in\cC$ with $\|Df\|_2>0$ and
put $F=j_t f$ for $0<t\le T$.
Spectral calculus and \eqref{pa6:slice} give
\[
 \E\operatorname{Var}_0 F=\|f\|_2^2-\|P_t f\|_2^2
       \sim 2t\|Df\|_2^2,\qquad
 \E\|D^{\rm p}F\|_{[0,T]}^2\sim2t\|Df\|_2^2
                    \quad(t\downarrow0).
\]
Indeed $V_{s,t}\widehat Df(X_t)\to\widehat Df(X_0)$ in $L^2$
uniformly over $0\le s\le t$ as $t\downarrow0$. To see this,
put $Y=\widehat D f$ and take a bounded simple approximation
$Y_m$ in $L^2(\nu;\HH)$. By \eqref{dp:pull} the error at the
terminal end is bounded by $C_{T,\kappa}\|Y-Y_m\|_2$. For each
fixed $m$ we have
\[
 \E|Y_m(X_t)-Y_m(X_0)|^2=
 2\langle Y_m,(I-P_t)Y_m\rangle_2\longrightarrow0.
\]
For the finitely many values $w$ of $Y_m$, strong continuity gives
$(V_{s,t}-I)w\to0$ along any sequence $0\le s\le t\downarrow0$.
The fourth moment bound \eqref{dp:bound} gives convergence in
$L^2$. Let $m\to\infty$. The ratio of the
integrated variance to the integrated energy therefore tends to
one. For bounded $F$, Taylor expansion gives
\[
 \operatorname{Ent}_0((1+aF)^2)
     =2a^2\operatorname{Var}_0F+O(|a|^3)
 \qquad(a\to0).
\]
Divide the entropy inequality for $1+aF$ by $a^2$ and let first
$a\to0$ and then $t\downarrow0$. The constant must be at least two.
\end{proof}

\subsection{Conditioning at an intermediate time}\label{sec:16-2}
There are two ways to use an observation inside the time
interval. We may project an existing path integral onto this
observation and measure the loss of variance. We may also start
both path segments at the observed welding and differentiate in
a common horizontal direction there. In the second construction
the state generator occurs as a restriction of the path generator.

\passage{sub:16-2-1}

For $Z=(Z_0,Z_{\rm p})\in L^2(\Prob;E_T)$ and a fixed time $t$ put
\[
 z_t(Z)=V_{0,t}^*Z_0+
          \sqrt2\int_0^t V_{s,t}^*Z_{\rm p}(s)\,\dd s,\qquad
 H_t Z=j_t^*z_t(Z).
\]
Here $j_t^*$ acts by conditional expectation also on integrable
variables. To justify both expressions put
\[
 C_t=\|V_{0,t}\|_{\rm op}^2+
        2\int_0^t\|V_{s,t}\|_{\rm op}^2\,\dd s .
\]
By \eqref{dp:bound}, $C_t$ is integrable. Since
$|z_t(Z)|\le\sqrt{C_t}|Z|_{E_T}$, we have $z_t(Z)\in L^1$ and
\[
 |H_tZ|^2(X_t)\le \E[C_t\mid X_t]\,\E[|Z|_{E_T}^2\mid X_t].
\]
Thus the terminal estimate of \eqref{dp:bound} gives
\[
 \|H_t Z\|_2^2\le C_{2,T,\kappa}(1+2t)\E|Z|_{E_T}^2 .
\]
For a predictable input $u$ let $\bar u_s=j_s^*u_s$ as in
Section~\ref{sec:15-1}. We regard a horizontal field as a field
in $\HH$ by the canonical inclusion. At $t=0$ put $K_0u=0$.

\begin{proposition}\label{pa6:push}
If $Z\in\Dom\delta_X$, then for $0\le t\le T$,
\begin{equation}\label{pa6:pushid}
 H_t Z\in\Dom\widehat\delta,\qquad
        j_t^*\delta_X Z=\widehat\delta H_t Z .
\end{equation}
If $Z=(j_0v,u)$ with $v\in\Dom\widehat\delta$ and
$u\in\mathcal P_T^2(H)$, then
\begin{align}
 H_t Z&=T_t^*v+\sqrt2\int_0^t T_{t-s}^*\bar u_s\,\dd s,
 \label{pa6:vector}\\
 j_t^*\delta_X Z&=P_t\widehat\delta v+\delta K_t u .
 \label{pa6:scalar}
\end{align}
\end{proposition}
\begin{proof}
For $f\in\Dom\widehat D$, duality and \eqref{pa6:slice} give
\[
 \langle f,j_t^*\delta_X Z\rangle_2
 =\E\langle{\bf D}j_t f,Z\rangle
 =\E\langle\widehat D f(X_t),z_t(Z)\rangle
 =\langle\widehat D f,H_t Z\rangle_2 .
\]
For example, the time component satisfies
\[
 \E\int_0^t
     |V_{s,t}\widehat D f(X_t)|\,|Z_{\rm p}(s)|\,\dd s
 \le C_{T,\kappa}\sqrt t\,\|\widehat D f\|_2
        \|Z_{\rm p}\|_{L^2(\Prob;\mathfrak H_T)}
\]
by \eqref{dp:pull}. This and the corresponding initial bound
justify the conditional pairing even for $z_t(Z)\in L^1$.
For predictable inputs test $H_t Z$ against $Y\in L^2(\nu;\HH)$.
Condition at the starting time of each transport and use
\eqref{dp:fk} to obtain
\[
 \langle Y,H_t Z\rangle_2
 =\langle T_tY,v\rangle_2+
       \sqrt2\int_0^t\langle T_{t-s}Y,\bar u_s\rangle_2\,\dd s .
\]
This proves \eqref{pa6:vector}. In \eqref{pa6:unify} the part
of the integral after $t$ has zero conditional mean at $t$.
Reversibility and \eqref{tf:adj} give \eqref{pa6:scalar}.
\end{proof}

For $v=0$ the vector semigroups $T_t^*$ and $Q_t$ thus give
the same scalar projection,
\[
 H_t(0,u)-K_tu\in\ker\widehat\delta .
\]
How much variance does the projection discard? For the predictable
inputs of Proposition~\ref{pa6:push} put
\[
 M_t=j_0\widehat\delta v+I_t(u),\qquad b_t=j_t^*M_t .
\]
We seek a solution in $C([0,T];L^2(\nu))\cap L^2(0,T;\Dom D)$,
where $\Dom D$ carries the graph norm.

\begin{theorem}\label{pa6:loss}
The function $b$ is the unique solution of
\begin{equation}\label{pa6:weak}
 \langle b_t-b_0,f\rangle_2=
 \int_0^t\langle\sqrt2\,\bar u_s-Db_s,Df\rangle_2\,\dd s,\qquad
 b_0=\widehat\delta v,\quad f\in\Dom D .
\end{equation}
For every $t\le T$,
\begin{equation}\label{pa6:lossid}
 \E|M_t-b_t(X_t)|^2
       =\int_0^t\E|u_s-\sqrt2\,Db_s(X_s)|_H^2\,\dd s .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{pa6:scalar} and the proof of \eqref{tf:adj},
\[
 \langle b_t,f\rangle_2
 =\langle b_0,P_t f\rangle_2+
   \sqrt2\int_0^t\langle\bar u_s,DP_{t-s}f\rangle_2\,\dd s .
\]
Put $E_n=E_A([0,n])$ and $b_t^n=E_n b_t$. Since $DE_n$ is
bounded, the projected convolution is absolutely continuous with
derivative $-A b_t^n+\sqrt2(DE_n)^*\bar u_t$. Consequently
\[
 \|b_t^n\|_2^2+2\int_0^t\|Db_s^n\|_2^2\,\dd s
 =\|E_nb_0\|_2^2+2\sqrt2\int_0^t\langle\bar u_s,Db_s^n\rangle_2\,\dd s .
\]
For $m<n$ the same identity holds for the band $E_n-E_m$.
In its last term replace $\bar u_s$ by $U_A(E_n-E_m)U_A^*\bar u_s$
using the polar factor of $D$. Young's inequality bounds the
supremum of the squared norm and the integrated energy of the
difference by
\[
 C\|(I-E_m)b_0\|_2^2+
 C\int_0^T\|(I-E_m)U_A^*\bar u_s\|_2^2\,\dd s\longrightarrow0 .
\]
Thus $b^n\to b$ in both solution norms. Pass to the limit in
the weak equation and the norm identity. Projecting any other
solution gives the same bounded linear equation on every band,
which proves uniqueness.

Since $b_t(X_t)=\E[M_t\mid X_t]$, the loss is
$\E M_t^2-\|b_t\|_2^2$. Subtract the limiting norm identity from
\[
 \E M_t^2=\|b_0\|_2^2+\int_0^t\E|u_s|^2\,\dd s .
\]
Using $\langle\bar u_s,Db_s\rangle_2
=\E\langle u_s,(Db_s)(X_s)\rangle_H$, we obtain
\[
 \int_0^t\E\left[|u_s|^2+2|(Db_s)(X_s)|^2
            -2\sqrt2\langle u_s,(Db_s)(X_s)\rangle_H\right]\dd s ,
\]
which gives \eqref{pa6:lossid}.
\end{proof}

For the given $v,u$ and $g\in L^2(\nu)$,
Lemma~\ref{tf:back} and uniqueness of the integrand give
\[
 M_T=g(X_T)
 \quad\Longleftrightarrow\quad
 \begin{cases}
  \widehat\delta v=P_T g &\text{in }L^2(\nu),\\
  u_s=\sqrt2\,(DP_{T-s}g)(X_s)&\text{in }\mathcal P_T^2(H).
 \end{cases}
\]
In that case $M_s=(P_{T-s}g)(X_s)$ at each fixed $s\le T$.
For $v=0$, spectral calculus gives $\ker P_T=\{0\}$.
Thus every nonzero It\^o integral starting at zero loses positive
variance under terminal conditioning, even though these projections
exhaust $\operatorname{Ran}\delta$.

\passage{sub:16-2-2}

\label{ch:cut}\label{bk:33}

Now hold the observation time $r\in[0,T]$ fixed and run both
segments away from $r$. To recover the state generator we take
the common direction at $r$ in $H$ and transport in the full
fibre. Put $\ell_-=r$, $\ell_+=T-r$ and
\[
 X_s^-=X_{r-s}\quad(0\le s\le\ell_-),\qquad
 X_s^+=X_{r+s}\quad(0\le s\le\ell_+).
\]
Write $\mathcal F_s^\pm$ for their completed natural filtrations,
$\mathcal G^\pm=\mathcal F_{\ell_\pm}^\pm$ and
$\mathcal G_r=\sigma(X_r)$ with completion. By stationarity,
reversibility and the Markov property, the conditional law
given $X_r=x$ is the product of the two forward path laws from
$x$ for $\nu$-almost every $x$. Indeed for bounded segment functions
$F_\pm$ the Markov property at $r$ gives
\begin{equation}\label{ct:split}
 \E_{\mathcal G_r}(F_-F_+)=
   (\E_{\mathcal G_r}F_-)(\E_{\mathcal G_r}F_+),
\end{equation}
and reversibility identifies the first factor. Conditional laws
can be taken on the uncompleted continuous path spaces before
passing to equivalence classes.

On each segment construct $W^\pm$ and the derivatives
$D_{\rm in}^\pm,D^{{\rm p},\pm}$ in that orientation, using
\eqref{tf:state} and \eqref{pa6:def}.
In particular the transport for $X^-$ is computed on the reversed
segment as in \eqref{dp:rev}. For products $F=F_-F_+$ of segment
cylinders put
\begin{align}
 D_0^r F&=P_H\big(F_+D_{\rm in}^-F_-+F_-D_{\rm in}^+F_+\big),\notag\\
 D_-^r F&=F_+D^{{\rm p},-}F_-,\qquad
 D_+^r F=F_-D^{{\rm p},+}F_+,\label{ct:grad}\\
 \cD^r F&=(D_0^rF,D_-^rF,D_+^rF)
 \in E^r=H\oplus L^2(0,\ell_-;H)\oplus L^2(0,\ell_+;H).\notag
\end{align}
A segment of length zero contributes only its initial variable.
For square integrable processes $u^\pm$ predictable in
$\mathcal F_s^\pm\vee\mathcal G^\mp$ put
\[
 I^\pm(u^\pm)=\int_0^{\ell_\pm}
                         \langle u_s^\pm,\dd W_s^\pm\rangle_H .
\]
These enlargements preserve Brownian increments. For example,
let $A_+$ be a bounded $\mathcal F_s^+$ variable, $A_-$ a bounded
$\mathcal G^-$ variable, and $B$ a bounded function of the
increments of $W^+$ after $s$. By \eqref{ct:split},
\[
 \E[A_+A_-B]
   =\E[A_+\E_{\mathcal G_r}(A_-)B]
   =\E[A_+A_-]\,\E B .
\]
A monotone class argument gives independence from the enlarged
past. The same calculation applies on the negative segment.

Use the same symbol for the closure of $\cD^r$ and put
$\delta_r=(\cD^r)^*$ and $A_r=\delta_r\cD^r$ in $L^2(\Prob)$.
The index $r$ in $\delta_r$ and $A_r$ denotes the observation time
throughout this subsection. Write $J_r=j_r j_r^*$ for conditional
expectation given $X_r$, also acting on $L^1$ variables.
Fix $v\in L^2(\nu;H)$ and $u^\pm$ as above.

\begin{theorem}\label{ct:main}
The derivative \eqref{ct:grad} is well defined and closable. Its
adjoint satisfies
\begin{align}
 (j_r v,u^-,u^+)\in\Dom\delta_r&\iff v\in\Dom\delta,\notag\\
 \delta_r(j_r v,u^-,u^+)&=j_r\delta v+I^-(u^-)+I^+(u^+).
 \label{ct:dual}
\end{align}
For $F\in\Dom\cD^r$ and $f\in L^2(\nu)$,
\begin{align}
 j_r^*F&\in\Dom D,\qquad D j_r^*F=j_r^* D_0^r F,\label{ct:mean}\\
 j_r f\in\Dom\cD^r&\iff f\in\Dom D,\qquad
 \cD^r j_r f=(j_r Df,0,0)\quad(f\in\Dom D).\label{ct:slice}
\end{align}
The form $F\mapsto\E|\cD^rF|^2$ is a conservative Dirichlet
form. The projection $J_r$ reduces $A_r$ and
\begin{align}
 j_r f\in\Dom A_r&\iff f\in\Dom A,\qquad A_r j_r f=j_r A f
                                      \quad(f\in\Dom A),\label{ct:op}\\
 e^{-a A_r} j_r&=j_r P_a\qquad(a\ge0).\label{ct:heat}
\end{align}
\end{theorem}
\begin{proof}
\emph{Duality on the two segments.}
On products, \eqref{ct:split} and \eqref{pa6:cond} give
\[
 j_r^*D_0^rF=(j_r^*F_+)D(j_r^*F_-)
                   +(j_r^*F_-)D(j_r^*F_+)=D j_r^*F.
\]
The state product rule applies to these bounded graph functions
by smooth truncation. Let $u^+=G_-a$ with $G_-$ bounded and $\mathcal G^-$-measurable
and $a$ a bounded predictable step in the positive filtration.
Put $c=J_r(F_-G_-)$. By \eqref{ct:split} and \eqref{pa6:duality},
\begin{align*}
 \E\langle D_+^r F,u^+\rangle_{[0,\ell_+]}
 &=\E\langle D^{{\rm p},+}F_+,ca\rangle_{[0,\ell_+]}\\
 &=\E[F_+cI^+(a)]=\E[F I^+(u^+)] .
\end{align*}
Here $c$ is known at the start of the positive segment.
Products of this kind span a dense set of enlarged predictable
processes, by a monotone class argument on the generating time
rectangles. Apply the isometry and repeat on the negative side.
Together these identities prove the duality in \eqref{ct:dual}
on cylinders for $v\in\Dom\delta$.

\emph{Closure and the state domain.}
Take deterministic finite Fourier $v$ and deterministic steps
$u^\pm$, and write $h=(v,u^-,u^+)$. For each path cylinder $G$,
the product rule gives
\[
 \E[G\langle\cD^rF,h\rangle]=
 \E\!\left[F\{G(j_r\rho_v+I^-(u^-)+I^+(u^+))
                      -\langle\cD^r G,h\rangle\}\right].
\]
The test on the right is square integrable, and $Gh$ span a
dense set. As in \eqref{pa6:core} this proves independence of
the expression, including the allocation of factors at $r$, and
closability. Pass to the closure by contraction of conditional
expectation and closedness of $D$. We obtain \eqref{ct:mean}
with $j_r^*F\in\Dom D$. Testing the adjoint on state cylinders
$j_r f$ proves necessity in \eqref{ct:dual} since each integral
has conditional mean zero given $X_r$. On these cylinders
$\cD^r j_r f=(j_r Df,0,0)$ since neither open time interval
contains an observation. Approximate in the state graph and use
the isometry of $j_r$. Conversely, apply \eqref{ct:mean} to
$F=j_r f$ and use $j_r^*j_r f=f$.

\emph{Reduction to the state form.}
The proof of Proposition~\ref{pa6:chain} gives the chain rule.
Smooth approximations of the unit contraction with derivatives
bounded by one and weak lower semicontinuity of the graph energy
give the Markov property. Constants have zero energy. Furthermore,
\[
 \cD^r J_r F=(J_r D_0^r F,0,0),\qquad
 \E\langle\cD^r J_r F,\cD^r(I-J_r)G\rangle=0
\]
on the form domain. The orthogonal splitting of both the form and
the Hilbert norm splits the variational equation for
$(b+A_r)^{-1}$, $b>0$. On the first summand the equation is
exactly that for $(b+A)^{-1}$ by \eqref{ct:slice}. Hence
\[
 (b+A_r)^{-1}j_r=j_r(b+A)^{-1}.
\]
Taking ranges on this reducing subspace gives \eqref{ct:op},
and spectral calculus gives \eqref{ct:heat}.
\end{proof}

In \eqref{ct:heat} the parameter $a$ evolves a function of the
entire path. The physical observation time $r$ stays fixed.

\passage{sub:16-2-3}

In \eqref{ct:dual} each integrand may use the opposite segment.
To obtain orthogonal terms, reveal $X_r$ first, the negative
segment next, and the positive segment last. Let
$\Pi_-$ project onto processes predictable in $\mathcal F_s^-$,
and $\Pi_+$ onto those predictable in
$\mathcal F_s^+\vee\mathcal G^-$. These are projections in
$L^2(\dd s\,\dd\Prob;H)$ on the corresponding intervals.

\begin{proposition}\label{ct:range}
For $F\in\Dom\cD^r$,
\begin{equation}\label{ct:CO}
 F=J_rF+I^-(\Pi_-D_-^r F)+I^+(\Pi_+ D_+^r F).
\end{equation}
The map $(u^-,u^+)\mapsto I^-(u^-)+I^+(u^+)$ is an isometry
of $\operatorname{Ran}\Pi_-\oplus\operatorname{Ran}\Pi_+$
onto $\ker j_r^*$. Furthermore,
\[
 \operatorname{Ran}\delta_r
       =j_r\operatorname{Ran}\delta\ \oplus\ \ker j_r^* .
\]
\end{proposition}
\begin{proof}
For a bounded product of segment variables $F=F_-F_+$,
\[
 F-J_rF=(F_--J_r F_-)J_r F_+ + F_-(F_+-J_r F_+).
\]
Apply the representation in Section~\ref{sec:13-1} on each
segment. The two multipliers are initially known in their
respective filtrations. The first term is measurable in
$\mathcal G^-$ and the second has zero mean given $\mathcal G^-$.
By orthogonality and isometry the two integrals map the direct
sum of the predictable spaces isometrically onto a closed
subspace. Product density proves surjectivity onto $\ker j_r^*$.
For $F$ in the graph, duality against each predictable space in
\eqref{ct:dual} identifies the integrands as in \eqref{ct:CO}.
Equation \eqref{ct:dual} gives one range inclusion. Conversely,
if $Z=(Z_0,Z_-,Z_+)\in\Dom\delta_r$, test against $j_r f$ to get
\[
 \langle j_r^*\delta_r Z,f\rangle_2
       =\langle j_r^* Z_0,D f\rangle_2,\qquad f\in\Dom D .
\]
Thus $j_r^* Z_0\in\Dom\delta$ and
$j_r^*\delta_r Z=\delta j_r^*Z_0$.
\end{proof}

For $F$ in this range the minimum squared norm among the
representations in \eqref{ct:dual} in the indicated observation
order is
\[
 \|A^{-1/2}j_r^*F\|_2^2+\|F-J_r F\|_2^2 .
\]
Indeed the time inputs are unique, and polar decomposition
$D=U_A A^{1/2}$ gives the minimum state input
$U_A A^{-1/2}j_r^*F$, orthogonal to $\ker\delta$. The inverse
power here and below is taken on the orthogonal complement of
the kernel. With unrestricted inputs the minimum is
$\|A_r^{-1/2}F\|_2^2$ by the same argument applied to $\cD^r$.

We next quantify how far the spectrum on $\ker j_r^*$ lies
above zero. Write
\[
 e_r(F)=\|D_-^r F\|_{[0,\ell_-]}^2+
              \|D_+^r F\|_{[0,\ell_+]}^2 .
\]
For a nonnegative self-adjoint operator $S$ on a probability
space annihilating constants let $E_S$ be its spectral resolution
and $\Lambda(S)$ the infimum of the spectrum on the orthogonal
complement of the constants.

\begin{theorem}\label{ct:spec}
For $F\in\Dom\cD^r$, almost surely,
\[
 \operatorname{Var}_{\mathcal G_r}F\le J_r e_r(F),\qquad
 \operatorname{Ent}_{\mathcal G_r}(F^2)\le 2J_r e_r(F).
\]
Both constants are optimal. For $B\in\mathcal B([0,1))$,
\begin{align}
 E_{A_r}(B)&=j_r E_A(B) j_r^*,&
 \Lambda(A_r)&=\Lambda(A),\label{ct:low}\\
 \|e^{-a A_r}-j_r P_a j_r^*\|_{2\to2}&\le e^{-a}
                                    &&(a\ge0).\label{ct:decay}
\end{align}
\end{theorem}
\begin{proof}
Since both predictable projections commute with bounded
$\mathcal G_r$-measurable multipliers, \eqref{ct:CO} gives
\[
 \operatorname{Var}_{\mathcal G_r} F
 =J_r\big(\|\Pi_-D_-^r F\|_{[0,\ell_-]}^2+
          \|\Pi_+D_+^r F\|_{[0,\ell_+]}^2\big)\le J_r e_r(F).
\]
For entropy let $\mu_-,\mu_+$ be the segment laws conditional on
a fixed $X_r$. For bounded $Y\ge0$, writing $\mu Y$ for integration,
\[
 \operatorname{Ent}_{\mu_-\otimes\mu_+}Y
 =\mu_-\operatorname{Ent}_{\mu_+}Y+
          \operatorname{Ent}_{\mu_-}(\mu_+Y)
 \le\mu_-\operatorname{Ent}_{\mu_+}Y+
          \mu_+\operatorname{Ent}_{\mu_-}Y .
\]
The inequality follows from convexity, for instance by the
variational formula
$\operatorname{Ent}_{\mu}Y=\sup_{\mu e^g\le1}\mu(Yg)$
over bounded $g$, obtained by Jensen and truncation of
$\log(Y/\mu Y)$ when $\mu Y>0$. For a finite sum of products,
apply \eqref{pa6:lsineq} in each segment with the other one
fixed. Take a common set of initial states of full measure for
all rational linear combinations of the finitely many factors
on each side. Boundedness of the factors and conditional square
integrability of their gradients extend these inequalities to
all real combinations by continuity. This proves the claim for
$Y=F^2$ on the core. The conditional Fatou argument in
Theorem~\ref{pa6:ls} gives the closure. One segment has positive
length, so the tests of that theorem still prove optimality.

If $F\in\Dom\cD^r\cap\ker j_r^*$, the variance bound gives
\[
 \|F\|_2^2\le\E e_r(F)\le\E|\cD^r F|^2 .
\]
Thus the spectrum on this reducing subspace lies in $[1,\infty)$.
The spectral theorem and \eqref{ct:op} give the projection identity
and \eqref{ct:decay}. By Section~\ref{sec:11-4},
$\Lambda(A)<1/2$, including the value zero at $\kappa=4$.
Consequently
\[
 \Lambda(A_r)=
 \min\{\Lambda(A),\inf\sigma(A_r|_{\ker j_r^*})\}=\Lambda(A)
\]
since the second entry is at least one.
\end{proof}

The unconditional logarithmic Sobolev inequality fails for the
path form. Otherwise \eqref{ct:slice} would give that inequality
for $\nu$, contrary to Section~\ref{sec:11-4}. Similarly
\eqref{ct:heat} transfers the failure of $L^p$ to $L^q$ boundedness
for $1<p<q<\infty$ at every positive time. The conditional
estimates separate these obstructions in the initial law from
the variation on either side of the observed state.\par

\subsection{The chronological expansion}\label{sec:16-3}
For almost every time the integrand in \eqref{pa6:CO} is a
square integrable random vector. Iterating its martingale
representation produces integrals over ordered simplexes.
We keep the remainder at each order and identify its limiting
squared norm with the mean squared error of conditioning on the
initial welding and the driving noise.

\passage{sub:16-3-1}

\label{ch:iterated}\label{bk:34}

We use the Krylov--Veretennikov expansion \cite{VK,LR}. Let
\[
 \mathcal H_t=\sigma\{X_0,W_s(v):0\le s\le t,\ v\in H\}
             \subset\mathcal F_t
\]
with both sigma-fields completed. We work over the reals unless a
Fourier calculation calls for complexification. On the simplex
\[
 \Delta_m(T)=\{0<s_1<\cdots<s_m<T\}
\]
write $I^\uparrow_m(b)$ for the repeated It\^o integral of a tensor
$b(s_1,\ldots,s_m)$ in $H^{\otimes m}$, pairing the slots with
$\dd W_{s_1},\ldots,\dd W_{s_m}$ in that order, earliest first.
For $m\ge1$ the kernel, extended by zero off the simplex, is
measurable for the product of the predictable sigma-field in
$(s_1,\omega)$ and the Lebesgue sigma-field in the remaining
times. We use the squared norm
\[
 \|b\|_{\Delta_m}^2
    =\E\int_{\Delta_m(T)}\|b(s)\|^2\,\dd s .
\]
Set $I^\uparrow_0(b)=b$ and $\|b\|_{\Delta_0}^2=\E |b|^2$.
We begin with square integrable kernels on ordered predictable
rectangles and extend the integral by isometry below.

Recall that for $F\in L^2(\mathcal F_T)$,
\[
 F=\E_0 F+\sqrt2\,I_T(RF).
\]
For a separable Hilbert-valued variable apply $R$ componentwise,
inserting the new $H$ slot first. By \eqref{pa6:cond} the map
$\sqrt2\,R$ extends $\Pi_{\rm pred}D^{\rm p}$ continuously to
$L^2(\mathcal F_T)$, since
\[
 \|\sqrt2\,RF\|_{\mathcal P_T^2}^2
   =\|F\|_2^2-\|\E_0F\|_2^2 .
\]
This identity allows iteration without a higher path derivative.
Starting with $\beta_0=F$,
define for $m\ge0$
\begin{equation}\label{it6:rec}
 b_m=\E_0 \beta_m,\qquad
 \beta_{m+1}(r,s_1,\ldots,s_m)=\sqrt2\,R_r(\beta_m(s_1,\ldots,s_m)),
 \quad 0<r<s_1 .
\end{equation}
When $m=0$ the upper end is $T$. The random kernels $b_m$
depend only on the initial state and the time variables.

We justify the iteration with random kernels. Extend a kernel
by zero outside its simplex. First restrict the times to distinct
cells of a dyadic partition. As the mesh decreases, the discarded
sets shrink to the diagonals. On each remaining rectangle use
finite tensors, predictable steps in the first time and interval
indicators in the later times. These functions are dense in the
product of the predictable and Lebesgue spaces. Successive
conditional It\^o isometries on such rectangles give
\begin{equation}\label{it6:iso}
 \E_0|I_m^\uparrow(b)|^2
 =\E_0\int_{\Delta_m(T)}\|b(s)\|^2\,\dd s .
\end{equation}
Completion gives the integral and preserves the identity in
$L^1$. In particular the result of integrating out the first
variable has a version predictable in the next variable. On the
steps it is measurable at the left end of the next interval, and
the predictable subspace is closed.

For a square integrable field of random variables depending on
time parameters, apply $R$ on finite sums of elementary tensors
and pass to the limit by $\|\sqrt2 R\|\le1$. This gives the
jointly measurable version used in \eqref{it6:rec}. In particular
$\beta_{m+1}$ is predictable in its first argument. For almost
every $s$, $\beta_m(s)$ is $\mathcal F_{s_1}$-measurable, so
\[
 2\E\int_{s_1}^T |R_r(\beta_m(s))|^2\,\dd r
   =\E|\beta_m(s)-\E_{s_1}\beta_m(s)|^2=0 .
\] In particular
\begin{align}
 \beta_m(s)&=b_m(s)+\int_0^{s_1}
                    \beta_{m+1}(r,s)\,\dd W_r,\label{it6:cut}\\
 \|\beta_m\|_{\Delta_m}^2
     &=\|b_m\|_{\Delta_m}^2+\|\beta_{m+1}\|_{\Delta_{m+1}}^2 .
       \label{it6:one}
\end{align}
The integral in \eqref{it6:cut} contracts the first slot.
The same equations hold at $m=0$ with upper end $T$.

We can now separate the successive orders of the initial state
and noise from the part of $F$ which they do not determine.

\begin{theorem}\label{it6:exp}
For $F\in L^2(\mathcal F_T)$ and $m\ge1$,
\begin{align}
 F&=\sum_{j=0}^{m-1} I_j^\uparrow(b_j)+I_m^\uparrow(\beta_m),
       \label{it6:finite}\\
 \E |F|^2&=\sum_{j=0}^{m-1}\|b_j\|_{\Delta_j}^2+
                                \|\beta_m\|_{\Delta_m}^2 .\label{it6:en}
\end{align}
The summands in \eqref{it6:finite} are conditionally orthogonal
given $X_0$. In $L^2(\Prob)$,
\begin{align}
 \E[F\mid\mathcal H_T]&=\sum_{j\ge0} I_j^\uparrow(b_j),\label{it6:chaos}\\
 \E|F-\E[F\mid\mathcal H_T]|^2
      &=\lim_{m\to\infty}\|\beta_m\|_{\Delta_m}^2 .\label{it6:defect}
\end{align}
\end{theorem}
\begin{proof}
Substitute \eqref{it6:cut} into the earliest slot. By \eqref{it6:iso},
\[
 I_m^\uparrow(\beta_m)
    =I_m^\uparrow(b_m)+I_{m+1}^\uparrow(\beta_{m+1}).
\]
Iteration and \eqref{it6:one} give \eqref{it6:finite}--\eqref{it6:en}.
For $j<m$ pair $I_m^\uparrow(\beta_m)$ with $I_j^\uparrow(a)$
for any square integrable $\mathcal F_0$-measurable kernel $a$. On ordered rectangles, the
conditional cross isometry removes successively the $j$ latest
slots. A positive order integral remains, with conditional mean
zero given $X_0$. Approximation gives the orthogonality in $L^1$
of the conditional pairings.

For $u\in L^2([0,T];H)$ put $W(u)=I_T(u)$. Iterating the stochastic
exponential equation gives
\[
 \exp\{W(u)-\tfrac12\|u\|^2\}
    =\sum_{j\ge0}I_j^\uparrow(u^{\otimes j}|_{\Delta_j(T)}).
\]
Indeed the squared norms are $\|u\|^{2j}/j!$ and the remainder
after $j-1$ steps has squared norm bounded by
$e^{\|u\|^2}\|u\|^{2j}/j!$ by \eqref{it6:iso}. These exponentials
times bounded functions of $X_0$ are total in $L^2(\mathcal H_T)$
by the conditional Gaussian density argument in the proof of
Proposition~\ref{mr:sub}.
The initial kernels therefore generate exactly $L^2(\mathcal H_T)$.
By the orthogonality just proved, the sum up to $m-1$ projects $F$
onto the first $m$ orders. Taking the limit gives \eqref{it6:chaos}
and Pythagoras gives \eqref{it6:defect}.
\end{proof}

\passage{sub:16-3-2}

For a terminal observation every kernel in \eqref{it6:rec} can
be calculated on the state space. On $H^{\otimes j}$-valued
functions let $P_t$ act on
the state argument and $D$ act by components with a new first
slot. Spectral calculus for $A=D^*D$ gives
\begin{equation}\label{it6:smoothing}
 \|DP_t\|_{2\to2}\le(2et)^{-1/2},\qquad
 2\int_0^t\|DP_r f\|_2^2\,\dd r=\|f\|_2^2-\|P_t f\|_2^2 .
\end{equation}
For $s\in\Delta_m(T)$ write $r_0=s_1$, $r_i=s_{i+1}-s_i$
for $1\le i<m$, and $r_m=T-s_m$. Define
\[
 G_m(r)f=2^{m/2}DP_{r_1}DP_{r_2}\cdots DP_{r_m} f,\qquad
 G_0 f=f .
\]
Every derivative is preceded by a positive interval of heat
evolution. Write $a_m(f,T)=\|\beta_m\|_{\Delta_m}^2$ for the
squared remainder associated with $F=j_Tf$.

\begin{proposition}\label{it6:kernels}
If $f\in L^2(\nu)$ and $F=j_T f$, then
\begin{align}
 \beta_m(s)&=(G_m(r)f)(X_{s_1}),&
 b_m(s)&=(P_{r_0} G_m(r) f)(X_0)\qquad(m\ge1),\label{it6:state}\\
 b_0&=P_T f(X_0).\notag
\end{align}
For $m\ge1$,
\begin{equation}\label{it6:tail}
 a_m(f,T)
   =\int_{\substack{r_i>0,\ 1\le i\le m\\r_1+\cdots+r_m<T}}
                     \|G_m(r)f\|_2^2\,\dd r_1\cdots\dd r_m .
\end{equation}
\end{proposition}
\begin{proof}
For $m=1$ apply Lemma~\ref{tf:back}. For fixed later times apply it with
terminal time $s_1$ and tensor observation $G_m(r)f$.
The first equality of \eqref{it6:state} follows by induction,
and the second by conditioning on $X_0$. These substitutions
hold in the integrated norms by \eqref{it6:one} and
\eqref{it6:smoothing}. Measurability follows by strong continuity
of $DP_t$ for $t>0$ and approximation by simple state tensors.
Stationarity and the unit Jacobian of the change of variables
give \eqref{it6:tail}.
\end{proof}

For a time cylinder $F=\prod_{i=0}^l f_i(X_{t_i})$, with $t_0=0$,
$t_l=T$ and bounded measurable factors, merge the $t_i$ with the
$s_j$ in increasing order. Starting with $f_l$, move backwards
by applying $P_d$ across each gap of length $d$. At $t_i$ multiply
by $f_i$. At $s_j$ apply $\sqrt2 D$. The final value at $X_0$
is $b_m(s)$. Stopping just after the derivative at $s_1$ and
evaluating at $X_{s_1}$, multiplied by
$\prod_{t_i<s_1}f_i(X_{t_i})$, gives $\beta_m(s)$.
For example, if $F=f(X_a)g(X_T)$ with $0<a<T$, then
\[
 b_1(s)=\sqrt2
 \begin{cases}
   [P_sDP_{a-s}(fP_{T-a}g)](X_0),&0<s<a,\\
   [P_a(fP_{s-a}DP_{T-s}g)](X_0),&a<s<T .
 \end{cases}
\]
The formula at the latest inserted time is the conditional
derivative of Section~\ref{sec:13-1}. At the next step the past
factors remain bounded and the terminal tensor is in $L^2$ by
\eqref{it6:smoothing}. Truncate that tensor and pass to the limit
by the contraction in \eqref{it6:rec}. Induction gives the rule
outside the null set of coincidences of times.

\passage{sub:16-3-3}

By \eqref{it6:defect}, recovery is a question about the limit
of $a_m(f,T)$. A Laplace transform in $T$ converts the simplex
integral into powers of a single positive map.
Denote the identity operator on $L^2(\nu)$ by $I$.
For $\alpha>0$ and a bounded operator $C$ on $L^2(\nu)$ define
$\mathcal Q_\alpha(C)$ by the weak integral
\begin{equation}\label{it6:Q}
 \langle \mathcal Q_\alpha(C)f,g\rangle_2
   =2\int_0^\infty e^{-\alpha r}
       \langle(C\otimes I_H)DP_r f,DP_r g\rangle_2\,\dd r .
\end{equation}
This is a positive map of norm at most one by
\eqref{it6:smoothing}. Let $q_z(h)=h^{-1}(z)$ for $z\in\T$ and
$f_*(h)=\cos q_0(h)$. Fix $\alpha>0$ and denote by $C_\alpha$
the limit of the decreasing iterates below. We order self-adjoint
operators by their quadratic forms and complete both filtrations.

\begin{theorem}\label{it6:fixed}
The iterates of $\mathcal Q_\alpha$ satisfy
\[
 \mathcal Q_\alpha(I)=2A(\alpha+2A)^{-1},\qquad
 \mathcal Q_\alpha^m(I)\downarrow C_\alpha
               \quad\text{strongly on }L^2(\nu) .
\]
Here $C_\alpha$ is the largest positive contraction fixed by
$\mathcal Q_\alpha$. For all $f\in L^2(\nu)$,
\begin{equation}\label{it6:lap}
 \langle C_\alpha f,f\rangle_2
 =\alpha\int_0^\infty e^{-\alpha T}
     \E|f(X_T)-\E[f(X_T)\mid\mathcal H_T]|^2\,\dd T .
\end{equation}
In particular,
\[
 \bigl(\mathcal F_t=\mathcal H_t\ \text{for all }t\ge0\bigr)
 \iff C_\alpha=0
 \iff\lim_{m\to\infty}\langle\mathcal Q_\alpha^m(I)f_*,f_*\rangle_2=0 .
\]
\end{theorem}
\begin{proof}
Integrating $2xe^{-(\alpha+2x)r}$ gives the first identity.
Since $0\le \mathcal Q_\alpha(I)\le I$, positivity gives a decreasing
sequence of positive contractions. Its quadratic forms have a
limit, defining $C_\alpha$ by polarization. Strong convergence
follows from $0\le S^2\le S$ for $S=\mathcal Q_\alpha^m(I)-C_\alpha$.
In \eqref{it6:Q} use strong convergence on elementary tensors,
uniform boundedness and \eqref{it6:smoothing} to pass to the
limit. Thus $\mathcal Q_\alpha(C_\alpha)=C_\alpha$. Any positive fixed
contraction is dominated by each iterate of $I$.

Set $a_0(f,T)=\|f\|_2^2$. Integrating \eqref{it6:tail} first in
$T$ and then in $r_1,\ldots,r_m$ gives
\begin{equation}\label{it6:layers}
 \alpha\int_0^\infty e^{-\alpha T}a_m(f,T)\,\dd T
 =\int_{(0,\infty)^m}e^{-\alpha\sum_{i=1}^m r_i}
            \|G_m(r)f\|_2^2\,\dd r
 =\langle \mathcal Q_\alpha^m(I)f,f\rangle_2 .
\end{equation}
Each application of \eqref{it6:Q} acts on the state variable of
the remaining tensor. By \eqref{it6:defect}, $a_m(f,T)$ decreases
to the mean squared error in \eqref{it6:lap}. The bound
$a_m(f,T)\le\|f\|_2^2$ permits dominated convergence.

For fixed $f$ the limiting error is nondecreasing in $T$, since
every $a_m(f,T)$ has this property by \eqref{it6:tail}. A zero
Laplace integral therefore implies zero error at every $T$.
It remains to pass from $f_*$ to the paths. Write
$R_\theta(x)=x+\theta$ on $\T$. Left and right composition by
$R_\theta$ preserve $\nu$. Their pullbacks on $L^2(\nu)$ commute with
$P_t$, since they preserve the gradient norm. More explicitly,
for either pullback $U$ one has $D U=(U\otimes O)D$ with
$O=I_H$ for left composition and $O$ an orthogonal shift of the
Fourier frame for right composition. This follows by conjugating
flows on the form core and then closing the derivative.
Thus $\|G_m(r)Uf\|_2=\|G_m(r)f\|_2$. The orbit of $f_*$ contains
$\cos q_z$ and $\sin q_z$ for every $z\in\T$, since
\[
 q_0(R_{-z}\circ h\circ R_\theta)=q_z(h)-\theta\pmod{2\pi}.
\]
The scalar condition makes all these observations at time $T$
measurable with respect to $\mathcal H_T$. A countable dense
set of labels determines $X_T$ by continuity and inversion.
Taking a countable dense set of times up to $t$ and using path
continuity gives $\mathcal F_t\subset\mathcal H_t$ by
Lemma~\ref{mr:raw}. The reverse inclusion holds by construction.
Equality of the filtrations gives $C_\alpha=0$ by
\eqref{it6:lap}, which implies the scalar condition.
\end{proof}

\subsection{Differentiation with respect to the noise}\label{sec:16-4}
Conditional on $X_0$ the Brownian coordinates have the usual
Wiener chaos and Gaussian derivative \cite[Sections 1.1--1.3]{N}.
This derivative acts on $L^2(\mathcal H_T)$, whereas the path
derivative was closed in $L^2(\mathcal F_T)$. We compare their
predictable projections and then examine their domains for one
inverse mark.

\passage{sub:16-4-1}

Use the noise space $\mathfrak H_T$ of Section~\ref{sec:16-1}.
Let $\Sym$ be the average
over permutations of the indicated tensor slots, permuting the
time and $H$ arguments together. For a symmetric kernel
$a\in L^2(\mathcal F_0;\mathfrak H_T^{\odot j})$ set
\[
 I_j^W(a)=j!\,I_j^\uparrow(a|_{\Delta_j(T)}),\qquad
 \E|I_j^W(a)|^2=j!\,\E\|a\|^2.
\]
For $j=0$ use the identity. For a simplex kernel $b$ write
$\widetilde b$ for extension by zero to the cube. Then
$I_j^\uparrow(b)=I_j^W(\Sym\widetilde b)$ for initial measurable
$b$. Equations \eqref{it6:chaos} and \eqref{it6:iso} give unique
expansions $\sum_{j\ge0}I_j^W(a_j)$ in $L^2(\mathcal H_T)$,
also with values in a separable Hilbert space by components.

\begin{definition}\label{it6:gauss}
For a bounded $\mathcal F_0$-measurable $G$, a polynomial $p$
and deterministic $u_i\in\mathfrak H_T$, define by linear extension
\[
 D^W[Gp(W(u_1),\ldots,W(u_n))]
    =G\sum_{i=1}^n(\partial_i p)(W(u_1),\ldots,W(u_n))u_i .
\]
\end{definition}

For $k\ge1$ denote the closed $k$th polynomial derivative by
$D^{W,k}$ and its adjoint by $\delta_W^k$. Thus $D^{W,1}=D^W$
after closure. Write $(j)_k=j!/(j-k)!$ for $j\ge k$ and $(j)_k=0$
otherwise. Consider the expansions
\[
 F=\sum_{j\ge0}I_j^W(a_j),\qquad U=\sum_{j\ge0}I_j^W(u_j)
\]
in $L^2(\mathcal H_T)$ with scalar and $\mathfrak H_T^{\otimes k}$
values, respectively. The first $j$ slots of $u_j$ are symmetric
noise slots, followed by the $k$ output slots. We assign infinite
derivative norm off the domain.

\begin{proposition}\label{it6:sk}
The polynomial derivatives are closable and
\begin{align}
 \E\|D^{W,k}F\|^2&=\sum_{j\ge k}(j)_k\,j!\,\E\|a_j\|^2,\label{it6:sob}\\
 U\in\Dom\delta_W^k&\iff
 \sum_{j\ge0}(j+k)!\,\E\|\Sym u_j\|^2<\infty,\notag\\
 \delta_W^k U&=\sum_{j\ge0} I_{j+k}^W(\Sym u_j).
 \label{it6:sknorm}
\end{align}
For every square integrable simplex kernel $b$ predictable in
its earliest time for $(\mathcal H_t)$,
\begin{equation}\label{it6:skito}
 \delta_W^k(\widetilde b)=
 \delta_W^k(\Sym\widetilde b)=I_k^\uparrow(b).
\end{equation}
\end{proposition}
\begin{proof}
The expansion in the proof of Theorem~\ref{it6:exp} gives
\[
 e^{zW(u)-z^2\|u\|^2/2}=
 \sum_{j=0}^\infty \frac{z^j}{j!}\, I_j^W(u^{\otimes j}).
\]
The series converges in $L^2$ locally uniformly in $z$. Its
coefficients are Hermite polynomials. Each formal Gaussian
derivative multiplies the generating function by $zu$. Comparing
coefficients and polarizing gives, on finite tensors,
\[
 D^{W,k} I_j^W(a)=(j)_k I_{j-k}^W(a)
 \quad (j\ge k),
\]
leaving $k$ free slots. Lower orders give zero. Distinct input
orders have orthogonal images. For a fixed order the isometry gives
\[
 \E\|D^{W,k} I_j^W(a)\|^2=(j)_k^2(j-k)!\,\E\|a\|^2
                         =(j)_k\,\E|I_j^W(a)|^2 .
\]
This proves independence of the polynomial representation. If
the input tends to zero and the derivatives converge, the
component of the limit at order $i$ is zero by this bound with
$j=i+k$. Completeness of the expansion proves closability. Truncation of the series and
approximation by finite tensors with bounded initial coefficients
give \eqref{it6:sob}. This closure also agrees at order one with
the closure on smooth noise tests in Definition~\ref{new:noise}. Indeed smooth
cutoffs approximate polynomials in the derivative graph, by Gaussian
tails. In the reverse direction, for a smooth bounded test with
bounded derivatives, Gaussian integration by parts against each
Hermite polynomial identifies every coefficient of its derivative
with the displayed formula. Parseval and truncation give graph
approximation by polynomials.

Pairing the derivative of $I_{j+k}^W(a)$ with $I_j^W(u_j)$ gives
\[
 \E\langle D^{W,k}I_{j+k}^W(a),I_j^W(u_j)\rangle
      =(j+k)!\,\E\langle a,\Sym u_j\rangle .
\]
Testing finite sums of orders and taking the norm gives both
directions of \eqref{it6:sknorm}. For \eqref{it6:skito} test against a
noise polynomial on ordered rectangles with a bounded
$\mathcal H$-measurable coefficient at the left end of the
earliest interval. Conditional on that past, the future increments
are Gaussian and the increments on the distinct intervals are
independent. Gaussian integration by parts in each increment gives
\[
 \E[F I_k^\uparrow(b)]
    =\E\langle D^{W,k} F,\widetilde b\rangle
    =\E\langle D^{W,k} F,\Sym\widetilde b\rangle .
\]
There are no covariance terms between different increments.
Approximation in \eqref{it6:iso} and closure in the test graph
give the assertions. The predictability here refers specifically
to the initial state and the driving noise.
\end{proof}

For terminal observations we can read differentiability from
the same remainders that detect recovery. For $f\in L^2(\nu)$
and $k\ge1$ put
$\mathcal N_k(f,T)=\E\|D^{W,k}f(X_T)\|^2$, taking value
$+\infty$ whenever $f(X_T)$ is outside the domain, including
failure of $\mathcal H_T$-measurability.

\begin{proposition}\label{it6:regular}
For $k\ge1$ and $\alpha>0$,
\begin{equation}\label{it6:fullnorm}
 \alpha\int_0^\infty e^{-\alpha T}\mathcal N_k(f,T)\,\dd T
 = k\sum_{m\ge k}(m-1)_{k-1}
             \langle \mathcal Q_\alpha^m(I)f,f\rangle_2 ,
\end{equation}
where $(m-1)_0=1$. Finiteness implies $f(X_T)\in\Dom D^{W,k}$
for every $T>0$.
\end{proposition}
\begin{proof}
For a fixed $T$ put $a_\infty=\lim_m a_m(f,T)$. If $a_\infty=0$,
\eqref{it6:one} gives
$a_m(f,T)=\sum_{j\ge m}\|b_j\|_{\Delta_j}^2$. Hence
\[
 k\sum_{m\ge k}(m-1)_{k-1}a_m(f,T)
   =\sum_{j\ge k}(j)_k\|b_j\|_{\Delta_j}^2=\mathcal N_k(f,T)
\]
by the identity $(m)_k-(m-1)_k=k(m-1)_{k-1}$ and
\eqref{it6:sob}. If $a_\infty>0$, the first sum diverges and
$\mathcal N_k(f,T)=\infty$ by \eqref{it6:defect}. Integrate the
first sum using Tonelli and \eqref{it6:layers}. By \eqref{it6:tail} each summand is nondecreasing in $T$.
In particular, writing $L$ for the left side of
\eqref{it6:fullnorm}, we have
$e^{-\alpha T}\mathcal N_k(f,T)\le L$ for every $T>0$.
\end{proof}

\passage{sub:16-4-2}

Let $\Pi_{\mathcal H}$ be projection in
$L^2(\dd s\,\dd\Prob;H)$ onto processes predictable for
$(\mathcal H_s)$, so
$\Pi_{\mathcal H}\Pi_{\rm pred}=\Pi_{\mathcal H}$.
Projecting the Clark--Ocone integrand onto this smaller space
gives the part of the observation accessible through $X_0$ and $W$.
The orthogonal difference gives the exact remainder.

\begin{proposition}\label{it6:two}
For $F$ in the separate $L^2$ graph of $D^{\rm p}$,
\begin{align*}
 \E[F\mid\mathcal H_T]&=\E_0 F+I_T(\Pi_{\mathcal H}D^{\rm p}F),\\
 \lim_{m\to\infty}\|\beta_m\|_{\Delta_m}^2
   &=\E\|(\Pi_{\rm pred}-\Pi_{\mathcal H})D^{\rm p}F\|_{\mathfrak H_T}^2 .
\end{align*}
On $\Dom D^{\rm p}\cap\Dom D^{W,1}$,
\[
 \Pi_{\rm pred}D^{\rm p}F=\Pi_{\mathcal H}D^{\rm p}F
                         =\Pi_{\mathcal H}D^W F .
\]
\end{proposition}
\begin{proof}
Equation \eqref{it6:chaos} shows that the space of
$\mathcal H_T$ variables with zero conditional mean at zero
is the range of $I_T$ on $\mathcal H$-predictable inputs.
Indeed each positive order is such an integral by taking the
last integration time, and the range is closed. Project
\eqref{pa6:CO} onto this range and the initial variables.
The isometry gives the first identity, then subtraction and
\eqref{it6:defect} give the second. For $F\in\Dom D^{W,1}$ the
residual vanishes. Against every $\mathcal H$-predictable input
$u$, \eqref{it6:skito} at $k=1$ gives
\[
 \E\langle D^W F,u\rangle_{\mathfrak H_T}
   =\E[F I_T(u)]=\E\langle D^{\rm p}F,u\rangle_{\mathfrak H_T}
\]
when $F$ is also in the path graph. This gives the assertion.
\end{proof}

\passage{sub:16-4-3}

\label{ch:mark6}\label{bk:35}

For one inverse mark we can calculate the energy of each fixed
order as the observation time goes to zero. The first two orders
have different scales. From order three onward the powers of time
agree, but the coefficients still depend on the order.
Fix $z\in\T$, put $q=q_z$ and take a nonconstant smooth real
periodic function $\phi$. Set
\[
 f=\phi(q),\qquad
 \sigma^2=\int_\T |\phi'(x)|^2\,\frac{\dd x}{2\pi},\qquad
 v_m(f,T)=\|b_m\|_{\Delta_m}^2
          =a_m(f,T)-a_{m+1}(f,T)
\]
for $F=f(X_T)$ in \eqref{it6:rec}.
Write $a_\infty(f,T)=\lim_m a_m(f,T)$ for the squared error
in \eqref{it6:defect}.

The frequencies of size $T^{-1/2}$ will determine the leading
term from order three onwards. We first compute the order
distribution at a single large frequency, allowing an amplitude
with values in any separable Hilbert space.

Extend $a_j(g,t)$ by summation over components to Hilbert space
valued functions, and to complex functions by their real and
imaginary parts. By \eqref{it6:tail} and \eqref{it6:one},
\begin{align}
 a_{j+1}(g,t)&=2\int_0^t a_j(DP_r g,t-r)\,\dd r,\label{it6:recurse}\\
 |a_j(g,t)^{1/2}-a_j(g',t)^{1/2}|&\le\|g-g'\|_2 .\label{it6:lip}
\end{align}
Here $a_0(g,t)=\|g\|_2^2$ and $a_j(g,0)=0$ for $j\ge1$.
To obtain the first identity keep $r_m=T-s_m$ fixed and first
integrate over the earlier times in \eqref{it6:tail}, with $m=j+1$.
For the second use the triangle inequality on the simplex.
Write $k_x$ for the evaluation vector in $H$, with
$\|k_x\|^2=1/2$. By rotations $q$ has uniform distribution.
For smooth $b$ the mark equation \eqref{time:sde} gives
\begin{equation}\label{it6:mark}
 D(b(q))=-k_q\otimes b'(q),\qquad
 L(b(q))=\tfrac12 b''(q)+B(\cdot,q)b'(q),
\end{equation}
where the angular drift $B$ is the bounded version of the angular field $\sum_j\rho_j e_j$ evaluated at the mark. These identities apply
componentwise to finite dimensional $b$.

For $x\ge0$ let $p_j(x)$ be the probability that a Poisson
variable of mean $x$ is at least $j$, so
\[
 p_0(x)=1,\qquad p_j(x)=1-e^{-x}\sum_{i=0}^{j-1}x^i/i!,
       \qquad j\ge1 .
\]
For an amplitude $b$ square integrable under the uniform law on
the circle, put $g_n=e^{\ii nq}b(q)$.

\begin{lemma}\label{it6:poisson}
For $j\ge0$ and $0<M<\infty$,
\[
 \lim_{n\to\infty}\ \sup_{0\le x\le M}
 \left|a_j(g_n,x/n^2)-\|b\|_2^2p_j(x)\right|=0 .
\]
\end{lemma}
\begin{proof}
At $j=0$ the equality is exact. Suppose the assertion holds at
$j$ for every amplitude. For the next step it suffices by
\eqref{it6:lip} to take $b$ smooth and finite dimensional.
By \eqref{it6:mark}, $\|(A-n^2/2)g_n\|_2\le C_b n$ for $n\ge1$.
The semigroup identity
\[
 P_r g_n-e^{-rn^2/2}g_n
 =\int_0^r e^{-sn^2/2}P_{r-s}(n^2/2-A)g_n\,\dd s
\]
holds in the form domain by \eqref{it6:smoothing} and closedness.
Its gradient norm is bounded by $C_b n\sqrt r$. Thus, uniformly
for $0\le s\le M$,
\[
 n^{-1}DP_{s/n^2}g_n
 = e^{-s/2}e^{\ii n q}\widetilde b(q)+O_{L^2}(n^{-1}),
 \qquad \widetilde b(x)=-\ii k_x\otimes b(x).
\]
The new amplitude is square integrable, with
$2\|\widetilde b\|_2^2=\|b\|_2^2$. Put $r=s/n^2$ in
\eqref{it6:recurse}. By homogeneity and \eqref{it6:lip},
\[
 a_{j+1}(g_n,x/n^2)
 =2\int_0^x e^{-s}
      a_j(e^{\ii n q}\widetilde b(q),(x-s)/n^2)\,\dd s
      +O_{b,M}(n^{-1}).
\]
Indeed the sum of the two square roots in the difference of
squares is uniformly bounded by \eqref{it6:lip} with $g'=0$.
By the induction hypothesis the limit, uniformly on $[0,M]$, is
\[
 2\|\widetilde b\|_2^2\int_0^x e^{-s}p_j(x-s)\,\dd s
       =\|b\|_2^2 p_{j+1}(x).
\]
This proves the induction without differentiating $x\mapsto k_x$.
\end{proof}

Take $b=\phi'$ and write $g_n=e^{\ii n q} b(q)$ as above.
For $h>0$ the real sine and cosine coordinates give
\begin{equation}\label{it6:sum}
 a_j(Df,h)=2\sum_{n\ge2}(n^3-n)^{-1}a_j(g_n,h).
\end{equation}

\begin{lemma}\label{it6:asum}
For each fixed $j\ge2$, as $h\downarrow0$,
\[
 a_1(Df,h)=\sigma^2 h\log(1/h)+O(h),\qquad
 a_j(Df,h)\sim \frac{\sigma^2 h}{j-1}
                        .
\]
\end{lemma}
\begin{proof}
For $g\in\Dom A$,
\begin{equation}\label{it6:first}
 a_1(g,h)=\langle (I-P_{2h})g,g\rangle_2,\qquad
 0\le2h\|Dg\|_2^2-a_1(g,h)\le2h^2\|Ag\|_2^2 .
\end{equation}
This follows by integration of $1-e^{-2hx}$ in the spectral
measure. Here $\|Ag_n\|_2\le C n^2$ and
$2\|Dg_n\|_2^2=\|b'\|_2^2+n^2\sigma^2$ by \eqref{it6:mark}.
Sum up to $N=\lfloor h^{-1/2}\rfloor$. Since
$a_1(g_n,h)\le\sigma^2$, the remaining frequencies cost $O(N^{-2})$.
Thus
\[
 a_1(Df,h)
  =2h\sigma^2\sum_{n=2}^N\frac{n^2}{n^3-n}
       +O(h+h^2N^2+N^{-2})
  =\sigma^2 h\log(1/h)+O(h).
\]

For the higher orders we need a uniform bound below the scale
$N$. For any $g\in\Dom A$, \eqref{it6:recurse} and
$\|D(P_r-I)g\|_2^2\le r\|Ag\|_2^2$ give
\[
 a_2(g,h)\le 4h\,a_1(Dg,h)+2h^2\|Ag\|_2^2 .
\]
At frequency $l\ge2$, $\tau\in\{c,s\}$, the component
$D_{e_{l,\tau}}g_n$ is
$-e_{l,\tau}(q)e^{\ii n q}(b'+\ii nb)(q)$.
Its squared norm and twice its energy are bounded respectively by
\[
 Cn^2/l^3,\qquad C(n^4+n^2l^2)/l^3.
\]
Apply \eqref{it6:first} for $l\le N$ and the squared norm
bound above $N$. For $0<h<1/4$ this yields
\begin{align*}
 a_1(Dg_n,h)&\le Ch(n^4+n^2\log(e/h)),\\
 a_j(g_n,h)&\le a_2(g_n,h)
       \le Ch^2(n^4+n^2\log(e/h))\quad(j\ge2).
\end{align*}
Thus in $h^{-1}$ times \eqref{it6:sum} the two tails satisfy,
for $0<\delta<1<M$,
\begin{align*}
 \frac2h\sum_{n\ge2,\,n\sqrt h<\delta}\frac{a_j(g_n,h)}{n^3-n}
  &\le Ch\sum_{2\le n<\delta/\sqrt h}
      \big(n+n^{-1}\log(e/h)\big)
   \le C(\delta^2+h\log^2(e/h)),\\
 \frac2h\sum_{n\sqrt h>M}\frac{a_j(g_n,h)}{n^3-n}
  &\le \frac Ch\sum_{n>M/\sqrt h} n^{-3}\le C/M^2 .
\end{align*}

On $\delta\le n\sqrt h\le M$ apply Lemma~\ref{it6:poisson}
at $x=n^2h$. The error is uniform there. Riemann summation
in $u=n\sqrt h$ and removal of the two cutoffs give
\[
 \lim_{h\downarrow0} h^{-1}a_j(Df,h)
 =2\sigma^2\int_0^\infty u^{-3}p_j(u^2)\,\dd u
 =\sigma^2\int_0^\infty x^{-2}p_j(x)\,\dd x
 =\frac{\sigma^2}{j-1}.
\]
Here $p_j(x)/x$ vanishes at zero and infinity since $j\ge2$.
Integration by parts gives
\[
 \int_0^\infty x^{-2}p_j(x)\,\dd x
 =\frac{1}{(j-1)!}\int_0^\infty x^{j-2}e^{-x}\,\dd x
 =\frac{1}{j-1}.
\]
\end{proof}

We return to $f=\phi(q)$ and the notation $v_m(f,T)$ for the
squared norm of its projection onto the $m$th order.

\begin{theorem}\label{it6:profile}
For each fixed $m\ge3$, as $T\downarrow0$,
\begin{align}
 a_1(f,T)&=\sigma^2 T+O(T^2),&
 a_2(f,T)&\sim \sigma^2 T^2\log(1/T),\label{it6:firsttwo}\\
 a_m(f,T)&\sim\frac{\sigma^2 T^2}{m-2},&
 v_m(f,T)&\sim\frac{\sigma^2 T^2}{(m-2)(m-1)}
                     .\label{it6:higher}
\end{align}
Moreover,
\begin{equation}\label{it6:small}
 a_\infty(f,T)=o(T^2),\qquad
 \lim_{T\downarrow0}T^{-2}\sum_{m\ge3} m\,v_m(f,T)=+\infty .
\end{equation}
\end{theorem}
\begin{proof}
Since $2\|Df\|_2^2=\sigma^2$, \eqref{it6:first} gives the
estimate for $a_1$. For $m\ge2$ replace $DP_r f$ by $Df$ in
\eqref{it6:recurse}. Minkowski's inequality and \eqref{it6:lip}
give
\[
 \left|a_m(f,T)^{1/2}-
       \left(2\int_0^T a_{m-1}(Df,h)\,\dd h\right)^{1/2}\right|^2
 \le2\int_0^T\|D(P_r-I)f\|_2^2\,\dd r=o(T^2).
\]
Indeed $r^{-1}x(1-e^{-rx})^2\le x^2$ tends to zero pointwise
and $f\in\Dom A$. By Lemma~\ref{it6:asum},
\[
 2\int_0^T a_{m-1}(Df,h)\,\dd h\sim
 \begin{cases}
 \sigma^2 T^2\log(1/T),&m=2,\\
 \sigma^2 T^2/(m-2),&m\ge3 .
 \end{cases}
\]
Thus the $o(T)$ error in the square roots preserves both
equivalences. Subtract the consecutive estimates at
$m,m+1$ to obtain $v_m$. Finally for every fixed $m\ge3$,
\[
 \limsup_{T\downarrow0}T^{-2}a_\infty(f,T)
 \le \frac{\sigma^2}{m-2}.
\]
Let $m$ increase. Fatou's lemma applied to
$T^{-2}m v_m(f,T)$ and divergence of
$\sum_{m\ge3}m/((m-2)(m-1))$ give the remaining limit.
\end{proof}

\passage{sub:16-4-4}

The preceding asymptotics take $m$ fixed while $T$ decreases.
For a domain test at a fixed $T$ we need a sum over all orders.
We obtain it by projecting the state It\^o formula and estimating
the energy of each component.

Let $\Pi_j^W$ denote the orthogonal projection in
$L^2(\mathcal F_T)$ onto order $j$ over $X_0$ and $W$, acting
componentwise on Hilbert-valued variables. For an
$\mathcal F_s$-measurable input the projection agrees with the
one at horizon $s$, by independence of future noise increments.

We use the joint path derivative $\mathbf D$ and the separate
closure of $D^{\rm p}$, also componentwise. Keep
$f=\phi(q_z)$ as in Theorem~\ref{it6:profile}.

A second noise derivative of a terminal observation would impose
the following integrated first-order bound on its state gradient.

\begin{lemma}\label{it6:gain}
If $g\in\Dom A$ and $g(X_T)\in\Dom D^{W,2}$, then
\[
 \int_0^T\sum_{j\ge0}(j+1)\E\|\Pi_j^W Dg(X_s)\|_H^2\,\dd s<\infty.
\]
\end{lemma}
\begin{proof}
Write $Y_s=g(X_s)$. By the proof of Proposition~\ref{it6:regular}
for $k=1,2$, the two extended derivative norms are nondecreasing
in $s$. In particular $Y_s\in L^2(\mathcal H_s)$ for every $s\le T$,
and
\[
 C=\sup_{s\le T}\sum_{j\ge1}j^2\E|\Pi_j^W Y_s|^2
 \le\mathcal N_1(g,T)+\mathcal N_2(g,T)<\infty .
\]
For $j\ge1$ project the state It\^o formula on order $j$,
\[
 \Pi_j^W Y_t=-\int_0^t \Pi_j^W((Ag)(X_s))\,\dd s+
     \sqrt2\int_0^t\langle\Pi_{j-1}^W Dg(X_s),\dd W_s\rangle_H .
\]
To see the integral identity for a predictable step, write it as
a past coefficient times a future increment. The part of that
coefficient orthogonal to $L^2(\mathcal H_s)$ at the start $s$
of the step stays orthogonal to $L^2(\mathcal H_T)$ after
multiplication, by independence of future increments from
$\mathcal F_s$. On the other part, the increment appends the
last slot and raises the order by one.
Approximation in the predictable norm gives the formula and the
predictable representatives, using contraction of projections.
The drift integral commutes with projection by continuity in
$L^2$. For $\mathcal F_s$-measurable inputs the projection onto the
$j$th order at horizon $T$ equals that at $s$. In particular
the projected drift is adapted, with a predictable version by
approximation in time. The right side gives a continuous version
to which the squared norm formula applies.

Apply that formula and sum with weights $j$ up to $M$. The
martingale terms have mean zero by the Burkholder--Davis--Gundy
inequality and Cauchy--Schwarz, since for each $j$ the drift
is square integrable in time and probability and the martingale
is square integrable. Consequently
\begin{align*}
 2\int_0^T\sum_{j=1}^M j\E\|\Pi_{j-1}^W Dg(X_s)\|_H^2\,\dd s
 &=\sum_{j=1}^M j\E|\Pi_j^W Y_T|^2\\
 &\quad+2\int_0^T\sum_{j=1}^M j\E[(\Pi_j^W Y_s)
                  \Pi_j^W((Ag)(X_s))]\,\dd s\\
 &\le C+2T\sqrt C\,\|Ag\|_2 .
\end{align*}
Let $M$ increase.
\end{proof}

We apply Lemma~\ref{it6:gain} to the nonconstant smooth periodic
observation $f=\phi(q_z)$. Domains of derivatives of vector fields
are understood in the Hilbert space sense, with the sum of the
squared component graph norms finite.

\begin{theorem}\label{it6:notsecond}
At every $T>0$,
\begin{align*}
 f(X_T)&\in\Dom\mathbf D,\qquad f(X_T)\notin\Dom D^{W,2},\\
 (Df)(X_T)&\notin\Dom D^{\rm p}\cup\Dom D^{W,1}.
\end{align*}
\end{theorem}
\begin{proof}
By Proposition~\ref{advm:grid}, $f\in\Dom\widehat D$ and
\[
 \langle\widehat Df,w\rangle_{\HH}
       =-w(q_z)\phi'(q_z)\qquad(w\in\HH).
\]
The formula follows first by differentiating the inverse flow on
finite modes and then by continuity of evaluation. In particular
\eqref{pa6:slice} gives $f(X_T)\in\Dom\mathbf D$.

\emph{The state gradient.}
Fix $0<s\le T$ and write $\theta_s=q_z(X_s)$. We give the same
argument for $\partial=D^{W,1}$ and $\partial=D^{\rm p}$.
Both closed derivatives obey the bounded smooth chain rule, by
Gaussian graph approximation and Proposition~\ref{pa6:chain},
respectively. Both are local. Indeed, take a smooth compactly
supported $\chi$ equal to the identity near zero. For real
$G\in\Dom\partial$,
\[
 \epsilon\chi(G/\epsilon)\longrightarrow0,\qquad
 \chi'(G/\epsilon)\partial G
   \longrightarrow\mathbf1_{\{G=0\}}\partial G
   \quad\text{in }L^2 .
\]
Closedness forces the last limit to vanish. Apply this argument
to real and imaginary parts of differences.

Suppose $(Df)(X_s)\in\Dom\partial$. In complex notation put
\[
 Z_n=-\sqrt{(n^3-n)/2}
           \big(D_{e_{n,c}}f(X_s)+\ii D_{e_{n,s}}f(X_s)\big)
     =\phi'(\theta_s)e^{\ii n\theta_s},\qquad n\ge2.
\]
The assumed domain membership gives
\[
 \sum_{n\ge2}(n^3-n)^{-1}\|\partial Z_n\|_{\mathfrak H_T}^2
   <\infty \quad\text{almost surely}.
\]
On $\{|Z_2|>0\}$ put $U=Z_3/Z_2=e^{\ii\theta_s}$. To differentiate
this ratio, replace division by a smooth cutoff agreeing with it
on the bounded range where $|Z_2|>1/l$. Locality makes these
derivatives consistent as $l$ increases. Since $|U|=1$ and
$Z_n=Z_2 U^{n-2}$ there, the product rule gives
\[
 \|\partial Z_n\|_{\mathfrak H_T}
 \ge(n-2)|Z_2|\,\|\partial U\|_{\mathfrak H_T}
              -\|\partial Z_2\|_{\mathfrak H_T}.
\]
All these inequalities hold on a common set of full measure.
Since $\sum_{n\ge2}n^2/(n^3-n)=\infty$, square summability forces
$\partial U=0$ on $\{|Z_2|>0\}$.

Take a nonzero smooth periodic $\psi$ supported in a proper open
arc on which $|\phi'|$ is bounded below by a positive constant.
There is a $\delta>0$ such that $\psi(\theta_s)=0$ on
$\{|Z_2|\le2\delta\}$. Represent $\psi(\theta_s)$ by a smooth
function of $Z_2,Z_3$ using the ratio $U$ on $\{|Z_2|>\delta\}$,
a smooth extension of $\psi$ from the unit circle, and a cutoff
zero when $|Z_2|\le\delta$ and one when $|Z_2|\ge2\delta$.
All arguments are bounded, so one may cut off outside a compact
set. The chain rule and locality give
$\psi(\theta_s)\in\Dom\partial$ and $\partial\psi(\theta_s)=0$.
For the noise derivative, \eqref{it6:sob} implies that
$\psi(\theta_s)$ is measurable with respect to $X_0$. For the
time derivative the same conclusion follows from \eqref{pa6:CO}.
In either case $g=\psi(q_z)$ satisfies
\[
 \|g\|_2^2=\|P_s g\|_2^2,\qquad
 \|Dg\|_2^2=\tfrac12\|\psi'\|_2^2>0 ,
\]
contradicting \eqref{it6:smoothing} and spectral calculus.

\emph{The scalar observation.}
Suppose $f(X_T)\in\Dom D^{W,2}$ and set $Y_s=f(X_s)$.
As in Lemma~\ref{it6:gain}, $Y_s$ is $\mathcal H_s$-measurable
at all earlier times. For each
coordinate $j$, quadratic covariation gives
\[
 [Y,W^j]_s=\sqrt2\int_0^s (D_jf)(X_r)\,\dd r .
\]
The partition sums on $[0,s]$ are $\mathcal H_s$-measurable
and converge in probability, so the bracket is
$\mathcal H_s$-measurable. For $s>0$, the integrand is continuous
by \eqref{it6:mark}, whence
\[
 D_j f(X_s)=\lim_{h\downarrow0}
   \frac{[Y,W^j]_s-[Y,W^j]_{s-h}}{\sqrt2\,h}
   \quad\text{almost surely}.
\]
Taking a deterministic sequence of $h$ and the countable frame
gives $Df(X_s)\in L^2(\mathcal H_s;H)$. Lemma~\ref{it6:gain} and \eqref{it6:sob} give
$Df(X_s)\in\Dom D^{W,1}$ as an $H$-valued variable for almost
every $s\in(0,T)$.
This contradicts the second assertion.
\end{proof}

The two obstructions in Theorem~\ref{it6:notsecond} have different
orders. For the scalar observation itself, membership in
$\Dom D^{W,1}$ requires summability of
$\sum_{m\ge1}a_m(f,T)$ by the proof of
Proposition~\ref{it6:regular}. The estimates at fixed $m$ in
Theorem~\ref{it6:profile} do not decide this sum at fixed $T$.

\subsection{State integrals as limits of path observations}\label{sec:16-5}
The noise expansion also recovers multiple integrals on the
state space. We shrink the gaps between integration times while
retaining their order, then condition on the terminal welding.
An ordered word of adjoints appears first. The connection terms
convert these words into a covariant multiple divergence.

\passage{sub:16-5-1}

\label{ch:corner}\label{bk:36}

Recall that $j_tj_t^*Y=\E[Y\mid X_t]$. For a real finite horizontal Fourier
field $v$ put $D_v f=\langle Df,v\rangle_H$ and $\rho_v=\delta v$.
We work with real elements of the invariant algebra $\cA$ of
Section~\ref{sec:3-1}. It contains the cylinders, the finite
horizontal scores and their derivatives along finite horizontal
words. By Lemma~\ref{lem:test} its elements are bounded and
\[
 T_v G=\rho_vG-D_vG\in\cA,\qquad
 \E_\nu[G D_v f]=\E_\nu[f T_vG]\quad(f\in\cC).
\]
The last identity extends to $\Dom D$ in the variable $f$.
For $m\ge1$ and an ordered list $v=(v_1,\ldots,v_m)$ of such
fields write
\[
 v_\otimes=v_1\otimes\cdots\otimes v_m,\quad
 D(v)=D_{v_1}\cdots D_{v_m},\qquad
 \cJ_m(Gv_\otimes)=T_{v_m}\cdots T_{v_1}G .
\]

Let $B\subset\Delta_m(T)$ be measurable with Lebesgue measure
$|B|>0$. For $G\in L^2(\nu)$ define
\begin{equation}\label{it6:box}
 Y_{T,B}(G,v)=
 \frac{2^{-m/2}}{|B|}
   I_m^\uparrow\big(G(X_0){\bf1}_B v_\otimes\big),
 \qquad L_{T,B}(G,v)=j_T^*Y_{T,B}(G,v).
\end{equation}
We use two choices of $B$. In the first, successive gaps collapse
towards the initial time, leaving the last gap positive. Recall
the gaps $r_i$ of Proposition~\ref{it6:kernels}. For fixed $T>0$
and $\eta_0,\ldots,\eta_{m-1}>0$ with $2\sum_{i=0}^{m-1}\eta_i<T$ put
\[
 B^0_T(\eta)=\{s\in\Delta_m(T):\eta_i<r_i<2\eta_i,\ 0\le i<m\}.
\]
Read successive limits from right to left. In the second choice
we let the entire time interval shrink, with the shortest gap
at the terminal end. For $0<\epsilon<1/4$ put
\[
 T_\epsilon=4\epsilon,\qquad
 \gamma_i=2^{i-1},\qquad
 B^1_\epsilon=
 \{s\in\Delta_m(T_\epsilon):
          \epsilon^{\gamma_i}<r_i<2\epsilon^{\gamma_i},\ 1\le i\le m\}.
\]
These are boxes in independent gap coordinates, since
$2\sum_{i=1}^m\epsilon^{\gamma_i}\le2\epsilon/(1-\epsilon)<T_\epsilon$.

For either family of boxes the unconditioned variance can be
large. By \eqref{it6:iso},
\[
 \E|Y_{T,B}(G,v)|^2
     =2^{-m}|B|^{-1}\|G\|_2^2\prod_i\|v_i\|_H^2 .
\]
The first choice of gaps will apply a prescribed word of
adjoints to $G$. The second will transfer all derivatives to
the scalar test, and will require only $G\in L^2(\nu)$. Both
limits follow from the same projection formula.

For $r>0$ put $B_v(r)=D_vP_r$. By \eqref{it6:smoothing} and
transposition,
\begin{equation}\label{it6:block}
 \|B_v(r)\|\le(2er)^{-1/2}\|v\|_H,\qquad
 B_v(r)^*G=P_r T_vG\quad(G\in\cA).
\end{equation}
Write $M(r)=P_{r_0} B_{v_1}(r_1)\cdots B_{v_m}(r_m)$.

\begin{lemma}\label{it6:project}
For $G\in L^2(\nu)$ and $|B|>0$,
\begin{equation}\label{it6:projection}
 L_{T,B}(G,v)
 =\frac{1}{|B|}\int_B
      B_{v_m}(r_m)^*\cdots B_{v_1}(r_1)^*P_{r_0}G\,\dd s .
\end{equation}
\end{lemma}
\begin{proof}
For $f\in L^2(\nu)$ pair $f(X_T)$ with \eqref{it6:box}.
Only its coefficient of order $m$ in \eqref{it6:chaos}
contributes. By \eqref{it6:state} and \eqref{it6:iso} the
pairing is $|B|^{-1}\int_B\langle M(r)f,G\rangle_2\,\dd s$.
The operator integrand is strongly measurable, since
$r\mapsto B_v(r)$ is norm continuous away from zero by spectral
calculus. The norm is bounded by $C_v\prod_{i=1}^m r_i^{-1/2}$,
integrable on the gap simplex. Transposition proves the formula.
\end{proof}

For $B_T^0$ we can now collapse the gaps one at a time,
starting from $\eta_0$. For $B_\epsilon^1$ we shall estimate
the error by moving in the opposite direction.

\begin{theorem}\label{it6:corners}
If $G\in\cA$, then for fixed $T>0$,
\begin{equation}\label{it6:forwardlimit}
 \lim_{\eta_{m-1}\downarrow0}\cdots\lim_{\eta_0\downarrow0}
    L_{T,B^0_T(\eta)}(G,v)=P_T\cJ_m(Gv_\otimes)
       \quad\text{in }L^2(\nu).
\end{equation}
For $G\in L^2(\nu)$ and $f\in\cC$,
\begin{equation}\label{it6:backlimit}
 \left|\langle f,L_{T_\epsilon,B^1_\epsilon}(G,v)\rangle_2
          -\langle D(v)f,G\rangle_2\right|
     \le C_{f,v}\sqrt\epsilon\,\|G\|_2 .
\end{equation}
\end{theorem}
\begin{proof}
\emph{A fixed terminal time.}
In \eqref{it6:projection} for $B^0_T(\eta)$ set
$r_i=\eta_i u_i$ for $i<m$, $1<u_i<2$, and
$r_m=T-\sum_{i<m}r_i$. The normalized integral is now over a
fixed cube of volume one. Hold $\eta_1,\ldots,\eta_{m-1}$ fixed
so that $r_m$ stays away from zero. As $\eta_0\downarrow0$,
$P_{r_0}G\to G$ in $L^2$ and the remaining factors are uniformly
bounded and norm continuous in their positive gaps.
By \eqref{it6:block} the rightmost factor then becomes
$P_{r_1}T_{v_1}G$. Inductively, after $j$ limits the integrand is
\[
 B_{v_m}(r_m)^*\cdots B_{v_{j+1}}(r_{j+1})^*
          P_{r_j} T_{v_j}\cdots T_{v_1}G,
 \qquad r_m=T-\sum_{i=j}^{m-1}r_i .
\]
At $j=m$ only the semigroup at $T$ and the static word remain.
Every step uses dominated convergence with the remaining positive
gaps fixed and the invariance of $\cA$. This proves
\eqref{it6:forwardlimit}.

\emph{A shrinking terminal time.}
Each $D_v$ preserves the cylinder algebra, which is contained
in $\Dom A$ by Section~\ref{sub:2-4-2}. For $g\in\Dom A$,
spectral calculus gives
\[
 \|(P_r-I)g\|_2\le r\|Ag\|_2,\qquad
 \|D_v(P_r-I)g\|_2\le\|v\|_H\sqrt r\,\|Ag\|_2 .
\]
Indeed $1-e^{-x}\le\min(x,\sqrt x)$ for $x\ge0$.
In $M(r)f$ remove the semigroups starting at the right. At step
$i$ the term to the right of $P_{r_i}$ is the cylinder
$D_{v_{i+1}}\cdots D_{v_m}f$, with the empty product equal to
the identity. Thus
\[
 \|M(r)f-D(v)f\|_2
 \le C_{f,v}\left(
       r_0+\sum_{i=1}^m
                  \sqrt{r_i}\prod_{j=1}^{i-1} r_j^{-1/2}\right).
\]
On $B^1_\epsilon$ we have $r_0\le4\epsilon$ and
\[
 \sqrt{r_i}\prod_{j<i,\ j\ge1} r_j^{-1/2}
 \le\sqrt2\,\epsilon^{(\gamma_i-\sum_{j=1}^{i-1}\gamma_j)/2}
 =\sqrt{2\epsilon}.
\]
The uniform bound $C_{f,v}\sqrt\epsilon$ followed by integration
in Lemma~\ref{it6:project} proves \eqref{it6:backlimit}.
\end{proof}

Letting $T\downarrow0$ after the limits in
\eqref{it6:forwardlimit} recovers the ordered state integral in
$L^2(\nu)$ by strong continuity of $P_T$.

\passage{sub:16-5-2}

A covariant derivative mixes different word lengths. To recover
its adjoint from horizontal integrals we must also express every
low direction by horizontal brackets. Recall the full space $\HH$
and the connection
$\nabla_v w=\Xi_v w$ on constant fields from
\eqref{tr6:matrix}. In particular the connection of two finite
Fourier fields is a finite Fourier field. For any such real
field $v$, including the low modes, write
$D_vf=\langle\widehat D f,v\rangle_{\HH}$. In the next calculation
we use complex modes $l_n(x)=e^{\ii nx}$ only in finite algebraic
identities. All adjoints are taken over the reals.
For $f\in\cC$ let $\cD_1 f=\widehat D f$ be the full derivative
and $\cD_{k+1}f=\nabla\cD_k f$, inserting the new slot first.
The individual operator $\cD_k$ is closable from $L^2(\nu)$ to
$L^2(\nu;\HH^{\otimes k})$ by Section~\ref{sec:3-2}. Write
$I_k^{\rm cov}=I_{k,2}$ for its adjoint in Definition~\ref{def:int},
to distinguish the static multiple integral from the time
integral $I_t$.

For a constant real finite Fourier tensor $K$ of order $k$ put
$P_K f=\langle\cD_k f,K\rangle$. On constant fields the
covariant rule gives
\begin{equation}\label{it6:connection}
 P_{v\otimes K}f=D_v P_K f-P_{\nabla_v K} f ,
\end{equation}
where $\nabla_v$ acts on each factor of $K$ and the terms are
summed. For one slot use $P_v f=D_v f$. Thus $P_K$ is a finite
linear combination of derivative words on finite Fourier fields.
To eliminate the three low modes write $\partial_n=D_{l_n}$ on
$\cC$. The right-composition identity gives
\[
 \partial_{p+q}=\frac{[\partial_p,\partial_q]}{\ii(p-q)}
 \qquad(p\ne q).
\]
The pairs $(2,-2),(3,-2),(2,-3)$ produce $0,1,-1$.
Taking real and imaginary parts yields a finite expansion
\begin{equation}\label{it6:expand}
 P_K f=\sum_\ell c_{K,\ell}\,D(v^{K,\ell})f ,
\end{equation}
with real coefficients and real horizontal lists $v^{K,\ell}$
of lengths $1\le m_\ell\le2k$. Thus the order of a time
integral in this representation can differ from the order of
the state tensor.

\begin{proposition}\label{it6:recoverfinite}
For $G\in\cA$,
\[
 I_k^{\rm cov}(GK)=\sum_\ell c_{K,\ell}\,
       \cJ_{m_\ell}\big(G(v^{K,\ell})_\otimes\big).
\]
The projected sums in \eqref{it6:forwardlimit} converge to this
variable in $L^2(\nu)$ after the successive gap limits and then
$T\downarrow0$.
\end{proposition}
\begin{proof}
Pair \eqref{it6:expand} with $G$. Transposing the words in
reverse order on $\cA$ gives the displayed sum as the
representative of $f\mapsto\langle \cD_k f,GK\rangle_2$
on the core. Strong continuity of $P_T$ and
Theorem~\ref{it6:corners} give convergence.
\end{proof}

For instance let $u,v$ be horizontal finite Fourier fields for
which $[u,v]=u'v-uv'$ is horizontal. Exchanging the two slots
in the projected ordered integrals changes their static limit by
\[
 T_vT_uG-T_uT_vG=T_{[u,v]}G .
\]
Indeed pairing the left side with a cylinder gives its derivative
in direction $[u,v]$ paired with $G$. The covariant correction
in \eqref{it6:connection} cancels this difference at order two
since $\nabla_u v-\nabla_v u=[u,v]$. For $G=1$, $u=e_{2,c}$,
$v=e_{4,c}$, the uncorrected difference is nonzero. Indeed
\[
 [e_{2,c},e_{4,c}](x)=\frac{2}{\sqrt{d_2d_4}}
                  \big(3\sin(2x)+\sin(6x)\big),
\]
and the two scores are orthogonal with positive norms by
Theorem~\ref{fd:response}.

For a general random kernel a Fourier truncation need only
converge in tensor $L^2$. We therefore keep finitely many scalar
tests fixed while passing to the limit in that kernel.
Take an orthonormal basis $(K_i)_{i\ge1}$ of $\HH^{\otimes k}$
of real finite Fourier tensors and fix one expansion
\eqref{it6:expand} for each. For
$U\in L^2(\nu;\HH^{\otimes k})$ let
\[
 G_i=\langle U,K_i\rangle,\qquad U_N=\sum_{i=1}^N G_iK_i .
\]
Use $B^1_\epsilon$ in the simplex of the appropriate word length
in each term of
\[
 Z_{\epsilon,N}(U)
 =j_{T_\epsilon}^*
     \sum_{i=1}^N\sum_\ell c_{K_i,\ell}\,
            Y_{T_\epsilon,B^1_\epsilon}(G_i,v^{K_i,\ell}).
\]
Choose a real orthonormal basis $(\varphi_j)_{j\ge1}$ of
$L^2(\nu)$ in $\cC$ whose span is a core for $\cD_k$.
Indeed the graph is separable, so we can apply Gram--Schmidt
in $L^2(\nu)$ to a graph-dense sequence of cylinders. Closability
ensures that every discarded linear dependence holds also for the
derivatives. Let $\Pi_d^{\rm test}$ project onto the first $d$
vectors.

\begin{theorem}\label{it6:maximal}
For every $d$, the iterated limit
\[
 Z_d(U)=\lim_{N\to\infty}\lim_{\epsilon\downarrow0}
                          \Pi_d^{\rm test} Z_{\epsilon,N}(U)
\]
exists in $L^2(\nu)$. Moreover,
\begin{align}
 U\in\Dom I_k^{\rm cov}&\iff\sup_d\|Z_d(U)\|_2<\infty,\label{it6:test}\\
 I_k^{\rm cov}(U)&=\lim_{d\to\infty} Z_d(U)\quad\text{in }L^2(\nu),
 &\|I_k^{\rm cov}(U)\|_2&=\sup_d\|Z_d(U)\|_2 \qquad(U\in\Dom I_k^{\rm cov}).
 \label{it6:realize}
\end{align}
\end{theorem}
\begin{proof}
For $f\in\cC$ the finite bound in \eqref{it6:backlimit} gives
\[
 \left|\langle f,Z_{\epsilon,N}(U)\rangle_2-
           \langle\cD_k f,U_N\rangle_2\right|
 \le C_{f,N}\sqrt\epsilon\,\|U\|_2 .
\]
Indeed apply that bound to each term of \eqref{it6:expand} and
use $\sum_{i\le N}\|G_i\|_2^2\le\|U\|_2^2$.
For fixed $d$ the error after the test projection is at most
$\sqrt\epsilon\,\|U\|_2(\sum_{j\le d} C_{\varphi_j,N}^2)^{1/2}$.
Take $\epsilon\downarrow0$ first. Since $U_N\to U$ in tensor
$L^2$, the subsequent limit gives
\[
 Z_d(U)=\sum_{j=1}^d
             \langle\cD_k\varphi_j,U\rangle_2\,\varphi_j .
\]
On the adjoint domain the right side equals $\Pi_d^{\rm test} I_k^{\rm cov}(U)$.
Conversely the boundedness in \eqref{it6:test} implies convergence
of the orthogonal series to some $g\in L^2(\nu)$. On the finite
span one has $\langle \cD_k f,U\rangle_2=\langle f,g\rangle_2$.
Approximation in the graph norm extends this equality to the
closed derivative domain. By definition $I_k^{\rm cov}(U)=g$.
This proves \eqref{it6:test}--\eqref{it6:realize} and independence
of the resulting integral from all choices of expansions and
bases.
\end{proof}

\subsection{Pointwise transformations of a welding path}\label{sec:16-6}
A smooth deterministic flow on the state space admits a
likelihood. Does applying a deterministic change of coordinates
at each time also preserve the measure class of a path? The
quadratic variation of a single inverse mark detects spatial
distortion. A time-dependent rotation preserves that variation,
so we shall also use angular averages over increasingly many
marks.

\passage{sub:16-6-1}

\label{rig:ch}\label{bk:37}

We continue to use the stationary law $\Prob$ with
$0<\kappa\le4$ and $T>0$. For $z\in\T=\R/(2\pi\Z)$ write $Y_t^z=q_z(X_t)=X_t^{-1}(z)$
and let $\Theta^z$ be its continuous real lift starting in $[0,2\pi)$.
With $\lambda(\dd x)=\dd x/(2\pi)$ put
\[
 K(x)=2\sum_{n\ge2}\frac{\cos(nx)}{n^3-n},\qquad
 k_x=K(\cdot-x),\qquad K(0)=\tfrac12 .
\]
In the horizontal response space $H$, evaluation at $x$ is given
by the inner product with $k_x$. We use the Brownian motion $W$
of Theorem~\ref{ito:noise} in the completed natural filtration $(\mathcal F_t)$,
with the convention
\begin{align}
 \dd\Theta_t^z
 &=B(X_t,Y_t^z)\,\dd t-\sqrt2\langle k_{Y_t^z},\dd W_t\rangle_H,
       \label{rig:mark}\\
 \dd\langle\Theta^z,\Theta^w\rangle_t
 &=2K(Y_t^z-Y_t^w)\,\dd t .\label{rig:cov}
\end{align}
The angular drift $B$ is bounded and continuous in its angular
argument for $\nu$-almost every state. Its Fourier expansion
and that of $K$ give
\begin{equation}\label{rig:mean}
 \int_\T B(h,x)\,\lambda(\dd x)=0,\qquad
 \int_\T k_x\,\lambda(\dd x)=0 .
\end{equation}
Here the first equality holds for $\nu$-almost every $h$ and
the second holds in $H$.

Let $\psi=(\psi_t)_{0\le t\le T}$ be a deterministic continuous
path in the orientation preserving $C^1$ diffeomorphisms of
$\T$, with the $C^1$ topology. Denote the law of
$(X_t\circ\psi_t)_{0\le t\le T}$ by $\Prob^\psi$ and write
$R_a(x)=x+a$ on $\T$. For a deterministic real
$v\in C([0,T];C^1(\T))$ consider the pointwise derivative
on smooth mark cylinders
\begin{align}
 F&=f(Y_{t_1}^{z_1},\ldots,Y_{t_l}^{z_l}),\qquad f\in C^\infty(\T^l),
 \notag\\
 \partial_v F
   &=-\sum_{i=1}^l (\partial_i f)(Y_{t_1}^{z_1},\ldots,Y_{t_l}^{z_l})
                 v_{t_i}(Y_{t_i}^{z_i}).\label{rig:der}
\end{align}
The times and labels are deterministic. The sign follows by
differentiating the inverse of the flow of $v_t$ at each fixed
$t$. We take the adjoint in real $L^2(\Prob)$.

To distinguish the laws we shall observe the quadratic
variation of each inverse mark and the average motion of all
the marks. To study the adjoint at the identity we also need
smooth cylinder approximations to these observations and limits
for their derivatives.

We first verify that \eqref{rig:der} respects equality almost
surely. For distinct labels $z_1,\ldots,z_m$ denote their open
chamber of cyclically ordered configurations by $\Omega_z$ and
put $Y_t=(Y_t^{z_1},\ldots,Y_t^{z_m})$.

\begin{lemma}\label{rig:support}
If $0\le s_1<\cdots<s_d\le T$ and $O$ is a nonempty open subset
of $\Omega_z^d$, then
\[
 \Prob\{(Y_{s_1},\ldots,Y_{s_d})\in O\}>0.
\]
\end{lemma}
\begin{proof}
Fix $(y_1,\ldots,y_d)\in O$ and choose a smooth curve $\gamma$
in the chamber satisfying $\gamma_{s_i}=y_i$. Interpolate the
first angle in a lift and the positive cyclic gaps in their open
simplex, taking the interpolations flat at the endpoints. Extend
constantly before $s_1$ and after $s_d$. Choose $r>0$ so the
closed tube of radius $r$ stays inside the chamber and every path
in the tube has its observed tuple in $O$. Take a continuous lift
of the curve and lifts of the marks initially nearest to it.
Write $Z_t=\Theta_t-\gamma_t$ for the vector of differences,
and stop at $\tau=\inf\{t:|Z_t|\ge r\}$.

Write $b_t$ for the drift vector and $C_t:H\to\R^m$ for the
noise coefficient in \eqref{rig:mark}. The matrix
$C_tC_t^*=(2K(Y_t^{z_i}-Y_t^{z_j}))_{ij}$ has a bounded inverse
on the tube, by compactness and the strict positivity of the Gram matrix in
Proposition~\ref{fd:kerneldiff}.
Take a uniform grid $a_j=jh$ with $h=T/N$. On $[a_j,a_{j+1})$
before stopping, put
\[
 u_t=C_t^*(C_tC_t^*)^{-1}
       (\dot\gamma_t-b_t-Z_{a_j}/h)
\]
and put $u_t=0$ after stopping. We use predictable versions,
changing the values at the grid points and at the exit time if
necessary. On $\{t<\tau\}$ we have $|Z_{a_j}|<r$, so
\[
 |u_t|_H\le C_{\gamma,r,m}
     \big(\|\dot\gamma\|_\infty+\sqrt m\|B\|_\infty+r/h\big).
\]
For fixed $N$ the exponential change of measure with integrand
$u$ gives an equivalent law under which $W^u=W-\int u\,\dd t$
is cylindrical Brownian motion.
Indeed the density
\[
 Z_T^u=\exp\left\{\int_0^T\langle u_s,\dd W_s\rangle_H
                      -\tfrac12\int_0^T|u_s|_H^2\,\dd s\right\}
\]
has $\E[Z_T^u\mid\mathcal F_0]=1$ by boundedness of $u$, so the
initial distribution is unchanged. Up to the exit, on
each interval started before $\tau$,
\[
 Z_t=(1-(t-a_j)/h)Z_{a_j}+
                  \int_{a_j}^t C_s\,\dd W_s^u .
\]
Under the changed law $\Prob^u$, $\operatorname{tr}(C_sC_s^*)=m$
and the fourth-moment maximal inequality gives
\[
 \Prob^u\!\left(
 \max_{j<N}\sup_{a_j\le t\le a_{j+1}}
      \left|\int_{a_j}^t C_s\,\dd W_s^u\right|>r/4
 \right)\le C_mNh^2/r^4\longrightarrow0 .
\]
By Theorem~\ref{an:main},
$\Prob^u(|Z_0|<r/4)=\Prob(|Z_0|<r/4)>0$ independently of $N$.
Choose $N$ so that the preceding error probability is smaller
than this number. Then with positive probability $|Z_0|<r/4$
and every martingale oscillation is at most $r/4$.
The recursion keeps the grid errors within $r/4$ and the
intervening errors within $r/2$, so no exit occurs.
Equivalence proves the claim.
\end{proof}

Two cylinder expressions can be written with the same distinct
labels at each of the same distinct times, adding unused arguments.
If their difference vanishes almost surely, it vanishes on the
open product of chambers by Lemma~\ref{rig:support}. All its
first derivatives vanish there. Thus \eqref{rig:der} respects
equality almost surely. This remains true for random continuous
$v$. The value of \eqref{rig:der} belongs to $L^p$ if
$\sup_t\|v_t\|_\infty\in L^p$, for every $1\le p<\infty$. The cylinders form a dense algebra
in $L^2(\Prob)$ since a countable dense family of times and inverse
labels determines a continuous path and smooth periodic functions
approximate continuous functions on each finite torus.

For the adjoint we use the following consequence of the product
rule. Suppose $G\in\Dom(\partial_v^*)$ and smooth cylinders
$F_n$ satisfy
\begin{equation}\label{rig:witness}
 F_n\longrightarrow0\ \text{in }L^4(\Prob),\qquad
 \partial_v F_n\longrightarrow D_0\ \text{in }L^2(\Prob).
\end{equation}
If $\E\sup_t\|v_t\|_\infty^4<\infty$, then for every smooth
cylinder $J$,
\[
 \E[GJD_0]
 =\lim_n\big\{\E[(\partial_v^*G)JF_n]-\E[GF_n\partial_v J]\big\}=0 .
\]
Here the two terms tend to zero by the bounds
\[
 \|\partial_v^*G\|_2\|J\|_\infty\|F_n\|_2,\qquad
 \|G\|_2\|F_n\|_4\|\partial_vJ\|_4 .
\]
Since $GD_0\in L^1$, the monotone class theorem on the bounded
cylinder algebra gives $G D_0=0$ almost surely. In particular every countable
collection of such limits vanishes simultaneously on $\{G\ne0\}$.

\emph{Quadratic variation at one mark.}
Fix a label $z$ and an interval $I=[a,b]$. Write $\Theta=\Theta^z$
and $\Delta F=F_s-F_r$ for increments over consecutive grid
points $r,s$ in a partition $\pi$ of $I$. We let $|\pi|\to0$.
Bounded drift and \eqref{rig:cov} give
$\|\Delta\Theta\|_p\le C_{p,T}\sqrt{s-r}$ for finite $p\ge2$.
If $c$ is bounded, continuous and adapted, then
\begin{equation}\label{rig:squares}
 \sum_\pi c_r(\Delta\Theta)^2\longrightarrow\int_I c_t\,\dd t
                     \quad\text{in }L^p(\Prob),\quad 2\le p<\infty .
\end{equation}
Indeed, the martingale part $M$ of $\Theta$ is Brownian by
\eqref{rig:cov}. The drift bound and the conditional Gaussian
moments of $\Delta M$ give
\begin{align*}
 \left\|\sum_\pi c_r\big[(\Delta\Theta)^2-(\Delta M)^2\big]\right\|_p
 &\le C_{p,T,c}\sum_\pi(s-r)^{3/2}\le C'_{p,T,c}|\pi|^{1/2},\\
 \E\left|\sum_\pi c_r\big[(\Delta M)^2-(s-r)\big]\right|^2
 &=2\sum_\pi \E[c_r^2](s-r)^2 .
\end{align*}
H\"older interpolation with the uniform $L^{2p}$ bound and
convergence of the Riemann sums give
\eqref{rig:squares}.

For $g_t=\psi_t^{-1}$ take a continuous lift of degree one.
For $x=\Theta_r$ write
\[
 \Delta(g(\Theta))=g'_r(x)\Delta\Theta
                       +g_s(x)-g_r(x)+\epsilon_{r,s}.
\]
With $\omega$ a joint modulus of continuity of the periodic
derivative $g'$, the remainder satisfies
$|\epsilon_{r,s}|\le|\Delta\Theta|\,\omega(|\pi|+|\Delta\Theta|)$.
Consequently
\begin{equation}\label{rig:lower}
 \sum_\pi(\Delta(g(\Theta)))^2
 \ \ge\ \int_I g'_t(\Theta_t)^2\,\dd t+o_{\Prob}(1).
\end{equation}
Indeed, apply $(u+w)^2\ge u^2+2uw$ with $u=g'_r(x)\Delta\Theta$.
The cross term involving $\epsilon_{r,s}$ tends to zero by uniform
path continuity and \eqref{rig:squares}. To treat the time increment
we use, for any bounded
$\mathcal F_r$-measurable coefficients $d_{r,s}$,
\[
 \left\|\sum_\pi d_{r,s}\Delta\Theta\right\|_2
 \le (\sqrt T+T\|B\|_\infty)\max_\pi\|d_{r,s}\|_\infty .
\]
Apply this to $d_{r,s}=g'_r(x)(g_s(x)-g_r(x))$.

For the infinitesimal test put
\[
 F_\pi=\sum_\pi 2(1-\cos(\Delta\Theta))-(b-a).
\]
These are smooth cylinders since the increments occur inside
periodic functions. By \eqref{rig:squares} and the fourth order
cosine remainder, $F_\pi\to0$ in $L^4$. For deterministic $v$,
\begin{equation}\label{rig:dist}
 \partial_v F_\pi
 =-2\sum_\pi\sin(\Delta\Theta)\Delta(v(\Theta))
 \longrightarrow -2\int_I v'_t(\Theta_t)\,\dd t
                      \quad\text{in }L^2(\Prob).
\end{equation}
Replacing the sine by its argument costs
$O(\sum_\pi(s-r)^{3/2})$ in $L^2$ by boundedness of $v$.
Expand $\Delta(v(\Theta))$ as above with $v$ in place of $g$.
The time increment contributes $o_{L^2}(1)$ by the preceding
estimate. The remainder is bounded after summation by the modulus
of $v'$ at $|\pi|+\max_\pi|\Delta\Theta|$ times
$\sum_\pi(\Delta\Theta)^2$. The first factor tends to zero in
$L^4$ and the second is bounded there. This proves \eqref{rig:dist}.

\emph{Angular averaging.}
The preceding test vanishes when $v_t$ is spatially constant.
To detect the time dependence of a rotation we approximate the
two zero means in \eqref{rig:mean} by smooth quadrature weights.
For $m\ge2$ take $z_i=2\pi(i-1)/m$, $1\le i\le m$, and use
cyclic subscripts. For $y\in\T^m$ put
\[
 c_i(y)=\frac{\sin(y_{i+1}-y_i)}{2\pi},\qquad
 w_i(y)=c_i(y)+{\bf1}_{\{i=1\}}
                \Big(1-\sum_{j=1}^m c_j(y)\Big).
\]
The weights are smooth, unchanged by a common rotation, and
sum to one. On the chamber let $\ell_i$ denote the positive
oriented gaps and let $\ell_*=\max_i\ell_i$. Then
\begin{equation}\label{rig:quad}
 \sum_i |w_i-\ell_i/(2\pi)|\le C\ell_*^2,\qquad
 \sum_i|w_i|\le 3.
\end{equation}
Indeed $|\sin u-u|\le u^3/6$, $\sum_i\ell_i=2\pi$ and
$\sum_i|c_i|\le1$. For $y=Y_t$, $\ell_*\to0$ uniformly in time
almost surely by uniform continuity of the lifted inverse maps
on the compact time and angle rectangle. For $I=[a,b]\subset[0,T]$
put
\[
 J_m(I)=\sum_i\int_a^b w_i(Y_t)\,\dd\Theta_t^{z_i}.
\]

\begin{lemma}\label{rig:average}
For each interval $I$,
\[
 J_m(I)\longrightarrow0\quad\text{in }L^2(\Prob).
\]
\end{lemma}
\begin{proof}
For a continuous function $f$ with values in $\R$ or $H$,
\eqref{rig:quad} bounds the quadrature error by
$C\ell_*^2\|f\|_\infty+\sup_{d(x,y)\le\ell_*}\|f(x)-f(y)\|$,
where $d$ is angular distance. For almost every $(t,\omega)$
apply this to $B(X_t,\cdot)$ and to $x\mapsto k_x$.
By \eqref{rig:mean}, both sums
\[
 \sum_i w_i(Y_t)B(X_t,Y_t^{z_i}),\qquad
 \sum_i w_i(Y_t)k_{Y_t^{z_i}}
\]
converge to zero. Boundedness in \eqref{rig:quad}, dominated
convergence, \eqref{rig:mark} and the It\^o isometry give the limit.
\end{proof}

For fixed $m$ the left sums
\[
 J_{m,\pi}(I)=\sum_\pi\sum_i w_i(Y_r)\Delta\Theta^{z_i}
\]
converge to $J_m(I)$ in $L^4$ by continuity and boundedness of
the weights and the fourth moment martingale inequality.
The same holds for the smooth cylinders $J_{m,\pi}^{\sin}(I)$
obtained by replacing the increments by their sines, since
the $L^4$ error for fixed $m$ is bounded by
$C_m\sum_\pi(s-r)^{3/2}$ using $|\sin x-x|\le |x|^3/6$. The variables $J_m(I)$ are bounded
in $L^8$ uniformly in $m$ by \eqref{rig:quad} and
\eqref{rig:mark}. Interpolation upgrades the convergence in
Lemma~\ref{rig:average} to $L^4$.

For $\psi_t=R_{\alpha_t}$, where $\alpha$ is a continuous real
lift, the unwrapped increments give the pointwise identity
\begin{equation}\label{rig:rot}
 J_{m,\pi}(I)(X\circ\psi)=J_{m,\pi}(I)(X)-(\alpha_b-\alpha_a).
\end{equation}
The increments of lifts are measurable functions of the paths,
obtained for example by summing principal angle differences
on successively finer grids. For $v_t(x)=c_t$, spatially constant,
the derivative of the smooth sums is
\[
 \partial_v J_{m,\pi}^{\sin}(I)
 =-\sum_\pi(c_s-c_r)\sum_iw_i(Y_r)\cos(\Delta\Theta^{z_i}).
\]
Its $L^2$ distance to $-(c_b-c_a)$ is bounded by
$C_{m,T}\max_\pi |c_s-c_r|$ by the second order cosine bound
and the fourth moment increment estimate.

\passage{sub:16-6-2}

We collect the conclusions for a deterministic path of
diffeomorphisms $\psi$ and a deterministic continuous family of
$C^1$ vector fields $v$.

\begin{theorem}\label{rig:det}
For a deterministic deformation $\psi$,
\[
 \begin{cases}
  \Prob^\psi=\Prob,&\psi_t=R_a\text{ for all }t\text{ and one }a,\\
  \Prob^\psi\perp\Prob,&\text{otherwise}.
 \end{cases}
\]
Formula \eqref{rig:der} defines a densely defined operator.
If $v_t(x)=c$ for a fixed constant $c$, its closure is the
skew-adjoint generator of the rotations by $sc$, $s\in\R$.
For every other $v$,
\begin{equation}\label{rig:trivial}
 \Dom(\partial_v^*)=\{0\},\qquad
 \overline{\operatorname{graph}(\partial_v)}
             =L^2(\Prob)\times L^2(\Prob).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Separation of path laws.}
Take a countable dense set of labels and intervals with endpoints
in a countable dense set containing $0,T$. On each interval use
uniform partitions with $2^n$ pieces. By \eqref{rig:squares}
and \eqref{rig:lower} a common deterministic subsequence can be
chosen so that almost surely the original sums converge to the
interval lengths and the lower bounds hold in the limit inferior
for the transformed sums, simultaneously for all tests.
If the transformed path also satisfies the original limits then
\[
 \int_I g'_t(Y_t^z)^2\,\dd t\le |I|
                \quad\text{for all these }I,z .
\]
For a fixed label the integrand is continuous. Shrinking
intervals to each time gives $g'_t(Y_t^z)^2\le1$ at every time
for every label in the countable family. At each time the
inverse points are dense, hence $0<g'_t(x)\le1$ everywhere. As
$\int_\T g'_t\,\dd\lambda=1$, each $g_t$ must be a rotation.
Thus for a family containing any nonrotation the original
full-measure event has transformed probability zero.

For a nonconstant family of rotations choose $I$ with
$\alpha_b\ne\alpha_a$. Along a deterministic diagonal sequence
$m\to\infty$, $|\pi|\to0$, the sums $J_{m,\pi}(I)$ tend to
zero in $L^2(\Prob)$, and almost surely along a subsequence.
Equation \eqref{rig:rot} separates the two laws on this subsequence.
For a constant rotation the action preserves $\nu$ and commutes
with $P_t$ by form invariance in Section~\ref{sec:10-2}.
Successive conditioning gives equality of all finite-dimensional
distributions and hence equality of path laws.

\emph{The adjoint domain.}
Let $G\in\Dom(\partial_v^*)$. Apply \eqref{rig:witness} to
\eqref{rig:dist} on the same countable set of labels and intervals.
Outside one null set, on $\{G\ne0\}$ we obtain
\[
 \int_I v'_t(Y_t^z)\,\dd t=0\quad\text{for all these }I,z .
\]
Continuity in time and density of the inverse marks give
$v'_t(x)=0$ for all $t,x$ there. Since $v$ is deterministic,
any spatial variation forces $G=0$ almost surely.
If $v_t(x)=c_t$ and $c_b\ne c_a$, choose for each $m$ a fine
enough partition that both
$\|J_{m,\pi}^{\sin}(I)-J_m(I)\|_4$ and
$\|\partial_v J_{m,\pi}^{\sin}(I)+c_b-c_a\|_2$ are below $1/m$.
Now \eqref{rig:witness} forces $G=0$. The orthogonal complement
of the graph consists of $(-\partial_v^*G,G)$ for adjoint-domain
elements, proving \eqref{rig:trivial}.

\emph{Constant rotations.}
The simultaneous rotations act as a strongly continuous unitary
group $T_a^{\rm rot} F(X)=F(X\circ R_a)$ by cylinder density.
For its generator the smooth cylinders are a core. In fact the
Fourier projections
\[
 P_k^{\rm rot}F=\int_\T e^{-\ii ka}T_a^{\rm rot} F\,\lambda(\dd a),
                  \qquad k\in\Z ,
\]
on the complexification preserve smooth cylinders. The Fej\'er
means converge in the graph norm by strong continuity applied
both to $F$ and to its generator. For each fixed mean approximate
$F$ in $L^2$ by smooth cylinders before taking that mean.
This gives graph convergence at fixed cutoff, since the
generator on the $k$th component is multiplication by $\ii k$.
Differentiation on cylinders gives \eqref{rig:der} for $c=1$.
Rescaling proves the claim for any constant $c$, including zero.
\end{proof}

\passage{sub:16-6-3}

For a field driven by the same Brownian motion as the welding,
the variation of the field contributes a second bracket. A test
using two inverse marks identifies this bracket at every pair
of positions.
Let $v$ be adapted with continuous paths in $C^1(\T)$ and
$\E\sup_{t\le T}\|v_t\|_{C^1}^8<\infty$. Suppose for each
$x\in\T$,
\begin{equation}\label{rig:field}
 v_t(x)=v_0(x)+\int_0^t a_s(x)\,\dd s
                   +\int_0^t\langle U_s(x),\dd W_s\rangle_H ,
\end{equation}
with bounded predictable coefficients $a_s(x)\in\R$ and
$U_s(x)\in H$, continuous in $x$ for almost every $(s,\omega)$.
We use jointly measurable versions for the predictable and spatial
sigma-fields. Such versions follow by taking limits along
deterministic grids in $x$, assigning zero where a limit fails.
The cylinder operator $\partial_v$ is still given by
\eqref{rig:der}. Put $u_t(x,y)=\langle U_t(x),k_y\rangle_H$,
$E_v=\{\sup_{t\le T}\|v_t\|_\infty=0\}$ and
\begin{align}
 R_t(x,y)&=\frac{u_t(x,y)+u_t(y,x)}{\sqrt2}
       -(v'_t(x)+v'_t(y))K(x-y)\notag\\
 &\qquad +(v_t(x)-v_t(y))K'(x-y).\label{rig:R}
\end{align}
The kernel $K$ is continuously differentiable by absolute convergence
of its differentiated Fourier series.

The term involving $u$ comes from the bracket between the noise
of the field and that of a mark. To recover it, we differentiate
both the observed covariation and its compensator.

For labels $z,w$ put $x_t=Y_t^z$, $y_t=Y_t^w$ and
$A_t^z=v_t(x_t)$. On $I=[a,b]$ take partitions $\pi$ as before.
For $N\ge2$ let $K_N$ be the partial sum of $K$ through frequency
$N$ and put
\[
 F_{\pi,N}=\sum_\pi\sin(\Delta\Theta^z)\sin(\Delta\Theta^w)
       -2\sum_\pi K_N(x_r-y_r)(s-r).
\]

\begin{lemma}\label{rig:cross}
As $|\pi|\to0$ and $N\to\infty$ independently,
\[
 F_{\pi,N}\to0\ \text{in }L^4(\Prob),\qquad
 \partial_v F_{\pi,N}\longrightarrow
       2\int_I R_t(x_t,y_t)\,\dd t\ \text{in }L^2(\Prob).
\]
\end{lemma}
\begin{proof}
\emph{Expansion at the left endpoint.}
For $h=s-r$ we claim
\begin{equation}\label{rig:expand}
 \Delta A^z=v'_r(x_r)\Delta\Theta^z+
       \int_r^s\langle U_t(x_r),\dd W_t\rangle_H+\eta_{r,s},
 \qquad
 \sup_{s-r\le d}\frac{\|\eta_{r,s}\|_4}{\sqrt{s-r}}\to0
                    \quad(d\downarrow0).
\end{equation}
For the time increment at $x_r$, first use finite-valued
$\mathcal F_r$-measurable approximations of $x_r$ in
\eqref{rig:field}. The coefficients converge in the stochastic
integral by bounded convergence and the fourth moment inequality.
The drift is $O(h)$. For the remaining spatial increment use
\[
 |v_s(x_s)-v_s(x_r)-v'_r(x_r)\Delta\Theta^z|
 \le |\Delta\Theta^z|
   \sup_{\substack{|p-q|\le d\\
             \operatorname{dist}_{\T}(x,y)\le m_z(d)}}
               |v'_p(x)-v'_q(y)|,
\]
where $m_z(d)=\sup_{|p-q|\le d}|\Theta_p^z-\Theta_q^z|$.
The supremum on the right tends to zero in $L^8$ by path
continuity and domination. The $L^8$ increment bound for
$\Theta^z$ proves \eqref{rig:expand}.

\emph{Covariation with random weights.}
Let $M,N'$ be scalar Brownian integrals with
bounded predictable coefficients $p_t,q_t$ in $H$. On $[r,s]$
the product rule gives
\[
 \Delta M\Delta N'-\int_r^s\langle p_t,q_t\rangle_H\,\dd t
 =\int_r^s(M_t-M_r)\,\dd N'_t
       +\int_r^s(N'_t-N'_r)\,\dd M_t .
\]
The right side has conditional mean zero given $\mathcal F_r$
and conditional second moment bounded by
\[
 C\E_r\int_r^s\big(|M_t-M_r|^2+|N'_t-N'_r|^2\big)\,\dd t
 \le C'\int_r^s(t-r)\,\dd t\le C''h^2
\]
by the conditional isometry. This holds also for
coefficients chosen separately on the grid intervals, with one
uniform bound. Thus the sum of the errors with left weights
$\xi_r$ bounded in $L^2$ and measurable at $r$ tends to zero in
$L^2$, since its squared norm is at most
$C\sum_\pi h^2\E|\xi_r|^2$.

With unit weights this proves convergence of the cross increments
of the two lifts to the integral in \eqref{rig:cov}. The
bounded drifts cost $O(\sqrt{|\pi|})$ in $L^2$. The uniform $L^8$
bound for the sums follows by summing the $L^8$ norms of the
products, so the convergence holds in $L^4$ as well. The error
from replacing the increments by sines is $O(\sum_\pi h^2)$
in $L^4$. Uniform convergence of $K_N$ gives the first assertion.

\emph{Differentiation of the compensator and the increments.}
The derivative of the cylinder is
\begin{align*}
 \partial_v F_{\pi,N}
 &=-\sum_\pi\cos(\Delta\Theta^z)\sin(\Delta\Theta^w)\Delta A^z
   -\sum_\pi\sin(\Delta\Theta^z)\cos(\Delta\Theta^w)\Delta A^w\\
 &\quad+2\sum_\pi K'_N(x_r-y_r)(A_r^z-A_r^w)(s-r).
\end{align*}
Using \eqref{rig:expand} and the product estimate, we obtain
in $L^2$
\begin{align*}
 \sum_\pi\Delta A^z\Delta\Theta^w
   \longrightarrow
   \int_I\left(2v'_t(x_t)K(x_t-y_t)
                         -\sqrt2\,u_t(x_t,y_t)\right)\dd t .
\end{align*}
Indeed the remainder costs $\sum_\pi o(\sqrt h)O(\sqrt h)=o(1)$
by H\"older. Drift products cost $O(\sum_\pi h^{3/2})$ by the
eighth moment bounds. For the brackets use $v'_r(x_r)\to v'_t(x_t)$
and $U_t(x_r)\to U_t(x_t)$ for almost every $(t,\omega)$, where
$r$ is the grid point to the left of $t$, and apply dominated
convergence. Since $\|\Delta A^z\|_4=O(\sqrt h)$, replacing
$\Delta\Theta^w$ in this sum by
$\cos(\Delta\Theta^z)\sin(\Delta\Theta^w)$ costs $O(\sum_\pi h^2)$
in $L^2$. The same argument with $z,w$ exchanged treats the second
derivative term. Finally, the derivative of the subtracted term,
including its sign, tends in $L^2$ to
\[
 2\int_I K'(x_t-y_t)(v_t(x_t)-v_t(y_t))\,\dd t
\]
by uniform convergence of $K'_N$. The three terms give
\eqref{rig:R}.
\end{proof}

We record two implications of the deterministic spatial equation
$R_t=0$. Suppress $t,\omega$ and use Fourier coefficients with
respect to $\lambda$ in each variable. Write
$d_j=j^3-j$ for $j\ge2$. Let $K'*v$ denote convolution with
respect to $\lambda$.

\begin{proposition}\label{rig:constraints}
If $R=0$, then
\begin{equation}\label{rig:meannoise}
 \int_\T u(y,x)\,\lambda(\dd y)=2\sqrt2\,(K'*v)(x).
\end{equation}
Under the same hypothesis,
\[
 \sum_{k\in\Z,\,|\ell|\ge2}(1+|k|^6)d_{|\ell|}
              |\widehat u(k,\ell)|^2<\infty
 \ \Longrightarrow\ \widehat v(j)=0\quad(|j|\ge2).
\]
\end{proposition}
\begin{proof}
The integral of $u(x,y)$ in $y$ vanishes by \eqref{rig:mean}.
Integrate \eqref{rig:R} in $y$, use $\int K\,\dd\lambda=0$ and
integrate the term with $v'(y)$ by parts. In fact
\[
 \int_\T v'(y)K(x-y)\,\lambda(\dd y)=(K'*v)(x),\qquad
 \int_\T (v(x)-v(y))K'(x-y)\,\lambda(\dd y)=-(K'*v)(x),
\]
which gives \eqref{rig:meannoise}.

For $k,\ell\in\Z$ with $|k|,|\ell|\ge2$, the contributions of
$v'(x)K(x-y)$ and $-v(x)K'(x-y)$ at $(k,\ell)$ add up to
$\ii(k+2\ell)\widehat v(k+\ell)/d_{|\ell|}$, since the frequency
of $K$ must be $-\ell$. Interchanging the variables gives the
second term, so \eqref{rig:R} yields
\[
 \frac{\widehat u(k,\ell)+\widehat u(\ell,k)}{\sqrt2}
 =\ii\,\widehat v(k+\ell)
    \left(\frac{k+2\ell}{d_{|\ell|}}+
                     \frac{2k+\ell}{d_{|k|}}\right).
\]
Fix $j\ge2$ and take $k>j+1$, $\ell=j-k$. The parenthesis is
\[
 \frac{(2j-k)d_k+(k+j)d_{k-j}}{d_{k-j}d_k}
       =\frac{(2k-j)d_j}{d_{k-j}d_k}\asymp_j k^{-5}.
\]
By the assumed summability,
\[
 \sum_{k>2j} k^9|\widehat u(k,j-k)+\widehat u(j-k,k)|^2<\infty .
\]
The two identities bound this sum from below by
$c_j|\widehat v(j)|^2\sum_{k>2j}k^{-1}$. Hence $\widehat v(j)=0$.
The negative frequencies follow by conjugation.
\end{proof}

We return to the adapted field in \eqref{rig:field}. The first
conclusion uses only the two-point covariation. For horizontal
fields the spatial average will determine the entire adjoint
domain.

\begin{theorem}\label{rig:random}
If $G\in\Dom(\partial_v^*)$, then almost surely on $\{G\ne0\}$,
\begin{equation}\label{rig:necessary}
 R_t(x,y)=0\qquad\text{for almost every }t
                      \text{ and all }x,y\in\T .
\end{equation}
If $v_t\in H$ for $\dd t\,\dd\Prob$-almost every $(t,\omega)$, then
\[
 \Dom(\partial_v^*)={\bf1}_{E_v}L^2(\Prob),\qquad
 \partial_v^*G=0\quad(G\in\Dom(\partial_v^*)).
\]
In the horizontal case,
\[
  \partial_v\ \text{is closable}\iff\Prob(E_v)=1.
\]
\end{theorem}
\begin{proof}
Apply \eqref{rig:witness} and Lemma~\ref{rig:cross} to every
pair in a countable dense family and every interval with endpoints
in a countable dense set. On $\{G\ne0\}$, outside one null set,
each integral of $R_t(Y_t^z,Y_t^w)$ vanishes. For almost every
time all the integrands vanish simultaneously. The inverse map
takes the labels to a dense family, and $R_t$ is continuous in
both positions for almost every time. This proves
\eqref{rig:necessary}.

If $v$ is horizontal, its three low Fourier coefficients vanish simultaneously for all times almost surely, by continuity. Averaging
\eqref{rig:field} in space gives the identity of continuous
semimartingales
\[
 0=\int_0^t\int_\T a_s(x)\,\lambda(\dd x)\,\dd s
  +\int_0^t\left\langle\int_\T U_s(x)\,\lambda(\dd x),
                                           \dd W_s\right\rangle_H .
\]
Indeed the spatial Riemann sums converge in both integrals by
bounded convergence and the It\^o isometry. Quadratic variation
therefore gives
\[
 \int_0^T\left\|\int_\T U_s(x)\,\lambda(\dd x)\right\|_H^2\dd s=0 .
\]
By \eqref{rig:meannoise}, $K'*v_s=0$ almost everywhere on
$\{G\ne0\}$. The multiplier $\ii j/d_{|j|}$ is nonzero for
$|j|\ge2$, and $v_s$ has no modes $0,\pm1$. Thus $v_s=0$
there for almost every $s$, hence for all $s$ by continuity.
Conversely any square integrable $G$ supported
on $E_v$ annihilates \eqref{rig:der}. This gives the adjoint
domain and its action. Density of that domain is equivalent to
closability.
\end{proof}

Pairing \eqref{pa6:def} with a direction produces a random
field transported from earlier times. To understand how this
field acts on inverse marks, we compute its quadratic variation
in the next section.
\section{Differentiation of stochastic integrals}\label{ch:17}

We work on $[0,T]$ with $T>0$. Unless an exponent is indicated,
domains are taken in $L^2$ under the stationary path law.

Consider first a single Brownian coordinate $W_b(e)$, with $e$
a finite horizontal Fourier vector. Its Wiener derivative at $r$
is $\mathbf1_{r<b}e$. For the path derivative $D^{\rm p}$ this
vector gives only the predictable projection. What is the remaining
term?

We shall calculate it for an arbitrary It\^o integral by representing
the derivative at $r$ as a martingale on $[r,T]$. Its integrand
contains a connection term. To understand the role of this term
we first study transported directions. We then iterate the formula,
first in chronological order and afterwards on the whole time
cube.

\subsection{Transported directions}\label{sec:17-1}
At the end of Section~\ref{ch:16} we saw an obstruction to
pointwise differentiation along a deterministic deformation.
A transported direction has its own martingale part. We calculate
its quadratic variation and use its covariations with the noise
to recover the three low components.

\passage{sub:17-1-1}

For a smooth function of inverse marks, pairing the path
derivative with a direction gives the pointwise formula
\eqref{rig:der} with a random field. Fix
$Z=(Z_0,u)\in L^2(\Prob;E_T)$ with $Z_0$ measurable at time
zero and $u$ predictable. Put
\[
 z_t=V_{0,t}^*Z_0+\sqrt2\int_0^t V_{s,t}^*u_s\,\dd s .
\]
The cocycle gives the adapted continuous version
\[
 z_t=V_{0,t}^*\left(Z_0+\sqrt2\int_0^t (V_{0,s}^{-1})^*u_s\,\dd s\right).
\]
The adjoints are strongly continuous since $V_{0,t}=K_{0,t}U_{0,t}$,
$K_{0,t}^{\pm1}$ are norm continuous and $U_{0,t}$ is unitary.
Lemma~\ref{dp:solve} and Cauchy--Schwarz give
\[
 \E\sup_{t\le T}|z_t|_{\HH}\le C_{T,\kappa}\|Z\|_{L^2(\Prob;E_T)} .
\]
Evaluation on $\HH$ is bounded uniformly in angle since
$\sum_q\omega_q^{-1}<\infty$. Thus $z_t(x)$ has a jointly
continuous version. Write $\partial_z F$ for \eqref{rig:der}
with $v_t=z_t$. For smooth $F$ this belongs to $L^1$. Two
representations of $F$ agree throughout the common open chamber
by Lemma~\ref{rig:support}, so their derivatives there agree.
Write $[S]$ for the quadratic variation of a continuous real
semimartingale $S$.

\begin{theorem}\label{rig:transport}
For every smooth cylinder $F$ of inverse marks,
\[
 F\in\Dom{\bf D},\qquad
 \langle{\bf D}F,Z\rangle_{E_T}=\partial_z F\quad\text{in }L^1 .
\]
For every real finite horizontal Fourier vector $y$,
$\langle z_t,y\rangle$ is a continuous semimartingale with
\begin{equation}\label{rig:qvt}
 [\langle z,y\rangle]_t
 =2\int_0^t\sum_j|\langle z_s,\Xi_j y\rangle|^2\,\dd s .
\end{equation}
If the law of $z$ is a point mass, then $Z=0$ almost surely.
\end{theorem}
\begin{proof}
For a label $\zeta$ and a smooth periodic $\phi$, the proof of
Theorem~\ref{it6:notsecond} and \eqref{pa6:slice} give
\[
 \langle{\bf D}\phi(q_\zeta(X_t)),Z\rangle_{E_T}
   =-\phi'(q_\zeta(X_t))\,z_t(q_\zeta(X_t)).
\]
For several observations use the sine and cosine of each mark.
A smooth function on the product of circles extends to a smooth
function with bounded derivatives in these coordinates by
radial projection and a cutoff in each annulus. Proposition~\ref{pa6:chain} gives the
claim. Integrability follows by Cauchy--Schwarz.

To compute the bracket we first show that each constant finite
Fourier field $y$ belongs to $\Dom B_\nabla$. For fixed $q\in\Z$
and $p>2|q|+2$ we have
\begin{equation}\label{rig:factor}
 (p-q)\omega_{p+q}-(p+2q)\omega_p-(2p+q)\omega_q
       =-(2p+q)(q^3-q+\omega_q).
\end{equation}
Thus \eqref{tr6:matrix} and conjugation give
$\|\Xi_j y\|\le C_y n^{-2}$ for large $n$ at frequency $n$.
For a unit mode $e_j$ of frequency $n$, the estimate in
the proof of Proposition~\ref{prop:lp-score} gives
$\|\rho_j\|_\infty\le C_\kappa\sqrt n$. Consequently
\[
 \sum_j\|\rho_j\Xi_j y\|_\infty
 \le C_{y,\kappa}\sum_{n\ge2} n^{-3/2}<\infty .
\]
The paired sum $K_\infty y=\sum_j\Xi_j^2 y$ converges by the
diagonal calculation preceding \eqref{tr6:error}. Testing the
form against finite cylinder fields now gives
\[
 B_\nabla y=-K_\infty y+\sum_j\rho_j\Xi_j y .
\]

Put $a_t=Z_0+\sqrt2\int_0^t(V_{0,s}^{-1})^*u_s\,\dd s$, so
$\langle z_t,y\rangle=\langle a_t,V_{0,t}y\rangle$.
The process $a$ has absolutely continuous paths and
$V_{0,t}^*\dot a_t=\sqrt2\,u_t$ almost everywhere. By \eqref{tr6:itoeq}
and the product calculation of \eqref{dp:mart} for a fixed
field, localization gives
\begin{align*}
 \dd\langle z_t,y\rangle
 &=\sqrt2\sum_j\langle z_t,(\Xi_j-\tfrac12M_j)y\rangle\,\dd W_t^j\\
 &\quad+\big(\sqrt2\langle u_t,y\rangle
                  -\langle z_t,(B_{\rm cov} y)(X_t)\rangle\big)\,\dd t .
\end{align*}
Here $B_{\rm cov}$ is the covector operator \eqref{ht:op}.
For horizontal $y$, $M_jy=0$ by \eqref{ht:M}, proving
\eqref{rig:qvt}.

Suppose now that $z$ is deterministic. For a deterministic
continuous semimartingale $S$, integrating the deterministic signs
of its increments over a partition $\pi$ gives
$\sum_\pi|\Delta S|$. These integrals are bounded in probability
uniformly in $\pi$ by localization of the drift variation and
martingale bracket. Since the sums are deterministic they are
bounded, so $S$ has finite variation. Apply this to each horizontal
coordinate of $z$. Equation \eqref{rig:qvt} and continuity give
$\langle z_t,\Xi_j y\rangle=0$ for all such $y,j,t$
simultaneously. By skew symmetry this says that the horizontal
coefficients of $\Xi_j z_t$ vanish weakly. Each coefficient
involves only finitely many frequencies. Complexify, fix
$q\ge0$, and take input $l_p$ for $p>2q+2$. The output frequency
$p+q$ of $\Xi_{l_p}z_t$ comes solely from frequency $q$ of $z_t$.
Its multiplier is nonzero by \eqref{rig:factor}, since
$q^3-q+\omega_q>0$. Conjugation gives the negative frequencies.
Consequently $z_t=0$ for every $t$. Invertibility gives $a_t=0$,
and hence $Z_0=0$ and $u=0$ almost everywhere.
\end{proof}

\passage{sub:17-1-2}

Equation \eqref{rig:qvt} uses only horizontal test vectors.
Taking cross variations with just two Brownian coordinates
recovers the missing low modes, and in fact every coefficient
of the transported vector.
Extend the real metric and covariation bilinearly, and use
$W(l_2)=W(\cos 2x)+\ii W(\sin 2x)$. Write
$\widehat z_t(q)=\int_\T z_t(x)e^{-\ii qx}\,\lambda(\dd x)$.
For $q\ge0$ define
\[
 C_t(q)=[\langle z,l_{-q-2}\rangle,W(l_2)]_t,\qquad
 c_q=-\frac{(4+q)(q^3-q+\omega_q)}{2\omega_{q+2}} .
\]

\begin{corollary}\label{rig:read}
Almost surely, for all integers $q\ge0$ and $0\le t\le T$,
\[
 \widehat z_t(q)=-\frac{C_t'(q)}
                {\sqrt2\,\ii c_q\omega_{q+2}} .
\]
The derivative is one-sided at the endpoints.
\end{corollary}
\begin{proof}
The stochastic differential in the proof of
Theorem~\ref{rig:transport} gives
\[
 C_t(q)=\sqrt2\int_0^t
            \langle z_s,\Xi_{l_2}l_{-q-2}\rangle\,\dd s .
\]
The integrand is continuous. Substitution of
$\omega_2=6$ and $\omega_{q+2}=(q+2)^3-(q+2)$ into
\eqref{tr6:matrix} gives
$\Xi_{l_2}l_q=\ii c_q l_{q+2}$ for all $q\ge0$.
Skew symmetry in the last two slots gives
\[
 \langle z_s,\Xi_{l_2}l_{-q-2}\rangle
 =\widehat z_s(q)\langle l_q,\Xi_{l_2}l_{-q-2}\rangle
 =-\ii c_q\omega_{q+2}\widehat z_s(q).
\]
For $q=0,1$ the factor $q^3-q+\omega_q$ is respectively
$1,2$, and for $q\ge2$ it equals $2\omega_q$. Thus each $c_q$
is nonzero. Take the countable intersection of the
full probability events of the integral identities.
\end{proof}

Conjugation supplies the negative coefficients. In particular
the modes $0,1$ are recovered from horizontal observations at
frequencies $2,3$. With the welding path known, the data of
the direction are then recovered by
\[
 Z_0=z_0,\qquad
 u_t=\frac1{\sqrt2}\,V_{0,t}^*
      \frac{\dd}{\dd t}\big((V_{0,t}^{-1})^*z_t\big)
         \quad\text{for almost every }t .
\]
Indeed the quantity being differentiated is the absolutely
continuous path $a$ in the preceding proof.

These identities take place under the stationary path law.
Recovering the welding path itself from just the initial state
and the driving Brownian motion is the separate question
characterized by Theorem~\ref{it6:fixed}.\par

\subsection{The derivative of a martingale integrand}\label{sec:17-2}
A variation at time $r$ changes both the scalar coefficients of
an integrand at $t>r$ and the frame in which we express them.
We first separate the two contributions on predictable steps.

\passage{sub:17-2-1}
\label{hx:higher}

Given $F\in L^2(\mathcal F_T)$ write
\[
 F=\E_0F+I_T(u),\qquad u=\sqrt2 RF .
\]
If $F\in\Dom D^{\rm p}$, Corollary~\ref{pa6:clark} identifies $u$
with $\Pi_{\rm pred}D^{\rm p}F$. We shall determine the remaining
component $(I-\Pi_{\rm pred})D^{\rm p}F$.

Use the separate closure of $D^{\rm p}$ in real $L^2(\mathcal F_T)$,
and write $\delta^{\rm p}=(D^{\rm p})^*$. Its value on $u$ is
$\delta_X(0,u)$, with equality of the two domains by testing on
the common core. A tensor $a\otimes b$ paired with $\dd W_t$
in its last slot means $a\langle b,\dd W_t\rangle_H$.
Use $\mathcal P_T^2(H)$ for the predictable integrands and
$L^2$ on time simplexes with Lebesgue measure and $\Prob$.
Let $v_p$ run through the full frame of Section~\ref{sec:15-3}
and put $\Xi_p=\Xi_{v_p}$. For each finite horizontal Fourier
vector $e$ set
\begin{equation}\label{hx:connection}
 \Lambda e=\sum_p v_p\otimes P_H\Xi_p e,\qquad
 \Lambda_{r,t} e=\sqrt2(P_H V_{r,t}\otimes I)\Lambda e,\qquad 0<r<t<T .
\end{equation}
The first series converges since
$\sum_p\|\Xi_p e\|^2<\infty$ by \eqref{rig:factor} and conjugation.
Let $\xi$ be a path cylinder up to time $a$, where
$0\le a<b\le T$, and put $u_t=\mathbf1_{(a,b]}(t)\xi e$.
The target below consists of square integrable $H^{\otimes2}$-valued
fields on $0<r<t<T$, predictable in $t$ with parameter $r$.

\begin{definition}\label{hx:preddef}
The covariant derivative of a predictable step process is given by
linear extension of
\begin{equation}\label{hx:grad}
 \nabla^{\rm p}_{r;t}u_t=
 {\bf1}_{(a,b]}(t)\big(D^{\rm p}_r\xi\otimes e+\xi \Lambda_{r,t}e\big).
\end{equation}
\end{definition}

Write $\mathfrak H_T=L^2(0,T;H)$ and use $\|\cdot\|_{[0,T]}$
for its norm. For a predictable step $u$ the derivative of the
scalar coefficient is supported on $r<a$. The connection term
can contribute throughout $0<r<t$. This distinction persists
when the coefficient is constant.

To identify the integrand of the derivative we shall
differentiate the heat equation and pass to the predictable graph. For the role of a
damped connection on manifold path spaces see \cite{EL}.

The projection $P_H$ discards the three low directions. The next
estimate shows exactly how much of a low component reappears after
transport over a short interval. Put $y_H=P_Hy$, $y_0=P_{\rm low}y$
for $y\in\HH$, and take $0<h\le t\le T$.

\begin{proposition}\label{hx:gram}
There are $h_0>0$ and $0<c<C<\infty$ such that, for $h\le h_0$,
\begin{equation}\label{hx:g}
 c\big(|y_H|^2+h|y_0|^2\big)
 \le \E[|P_H V_{t-h,t}y|^2\mid X_t]
 \le C\big(|y_H|^2+h|y_0|^2\big).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Expansion in reversed time.}
Reverse the segment by \eqref{dp:rev}. Write $S_b=V'_{0,b}$ in
the reversed orientation and $\E_0$ for conditioning on its
starting state. The quantity in the middle is then
$\E_0|P_H S_h^*y|^2$. For every fixed finite Fourier vector $v$,
the product calculation of \eqref{dp:mart} gives
\[
 \dd(S_bv)=\sqrt2\sum_j S_b A_j'v\,\dd W_b^j
                  -S_b(B_{\rm cov}^*v)(X_b)\,\dd b,\qquad
 A_j'=\Xi_j+\tfrac12 M_j^* .
\]
Indeed $B_\nabla v$ is bounded by the calculation in the proof of
Theorem~\ref{rig:transport}, and the lower terms of $B_{\rm cov}^*v$
are bounded by \eqref{dp:adj} and Cauchy--Schwarz. Thus
\begin{equation}\label{hx:exp}
 \E_0|(S_b-I)v|^2\le C_v b,\quad
 \E_0\left|S_hv-v-\sqrt2\sum_j A_j'v W_h^j\right|^2=o_v(h)
\end{equation}
uniformly in the starting state outside null sets. Indeed the
drift costs $O_v(h^2)$ in squared mean. By the isometry and
\eqref{dp:bound} for $V'$, the remaining error divided by $h$ is
\[
 \frac2h\int_0^h\sum_j \E_0|(S_b-I)A'_jv|^2\,\dd b
 \le C_{v,J}h+C\sum_{j>J}|A'_jv|^2 .
\]
Here the first estimate in \eqref{hx:exp} applies to the finite
vectors $A'_jv$ for $j\le J$. Let $h\downarrow0$ and then
$J\to\infty$.

\emph{Horizontal and low components.}
We have $S_b=K'_{0,b}U_{0,b}$ with
$\E_0\|K'_{0,b}-I\|_{\rm op}^2\le Cb$ by \eqref{dp:K}
and Lemma~\ref{dp:solve}. Expanding the square about $y$
in $|K_{0,h}^{\prime *}y|^2$, the conditional expectation of
the linear term costs at most $Ch|y|^2$ by the drift bound.
Hence
\[
 \left|\E_0|S_h^*y|^2-|y|^2\right|\le Ch|y|^2,\qquad
 |\E_0 P_{\rm low} S_h^*y_0-y_0|\le Ch|y_0| .
\]
For the second estimate, if $v_a$ is a low basis vector, then
\[
 \big|\E_0\langle y_0,(S_h-I)v_a\rangle\big|
 \le |y_0|\,\|B_{\rm cov}^*v_a\|_\infty
        \int_0^h\E_0\|S_b\|_{\rm op}\,\dd b\le Ch|y_0| .
\]
Consequently
\[
 \E_0|P_H S_h^*y_0|^2\le Ch|y_0|^2,\qquad
 \E_0|P_H S_h^*y_H|^2\ge (1-Ch)|y_H|^2 .
\]
Indeed \eqref{hx:exp} gives
$\E_0|P_{\rm low}S_h^*y_H|^2
  =\sum_a\E_0|\langle y_H,(S_h-I)v_a\rangle|^2\le Ch|y_H|^2$.
This proves the upper bound and the first lower estimate
$\E_0|P_HS_h^*y|^2\ge c_1|y_H|^2-C_1h|y_0|^2$.

For horizontal basis elements $e_i,e_j$, \eqref{ht:M} and
torsion freeness give
\[
 \langle y_0,A'_j e_i\rangle
 =\sum_a (c_{ia}^j-c_{ja}^i)\langle y_0,v_a\rangle
 =\langle y_0,[e_j,e_i]\rangle .
\]
Indeed $c_{ji}^a=-c_{ja}^i$ by skew symmetry and
$\langle M_j^*e_i,v_a\rangle=2c_{ia}^j$ by \eqref{ht:M}.
The three brackets in the complex frame are
\[
 [l_2,l_{-2}]=4\ii l_0,\qquad
 [l_3,l_{-2}]=5\ii l_1,\qquad
 [l_2,l_{-3}]=5\ii l_{-1}.
\]
Let $J$ consist of the real indices of frequencies $2,3$.
The real and imaginary parts of the brackets span the low space,
so finite dimensionality gives
\[
 \sum_{i,j\in J}|\langle y_0,A'_j e_i\rangle|^2\ge c|y_0|^2 .
\]
Apply \eqref{hx:exp} to $e_i$, subtract conditional means, and use
the isometry and $|x+z|^2\ge |x|^2/2-|z|^2$. We obtain
\begin{align*}
 \E_0|P_H S_h^*y|^2
 &\ge\sum_{i\in J}\operatorname{Var}_0\langle y,S_he_i\rangle\\
 &\ge c_2h|y_0|^2-C_2h|y_H|^2-o(h)|y|^2 .
\end{align*}
Add $\delta$ times the first lower estimate, with
$0<\delta<c_2/(2C_1)$. Then
\[
 (1+\delta)\E_0|P_H S_h^*y|^2
 \ge\big(\delta c_1-C_2h-o(h)\big)|y_H|^2
       +h\big(c_2-\delta C_1-o(1)\big)|y_0|^2 .
\]
Now decrease $h_0$.
The bounds extend to random vectors measurable at the conditioning
state by simple approximation using the conditional operator
norm estimates.
\end{proof}

\passage{sub:17-2-2}

The state derivative needed for \eqref{hx:grad} has a full
direction slot and a horizontal value slot. For horizontal fields
$Y$ let $\nabla^{h}$ be the closure on finite cylinder fields of
\[
 (\nabla^{h}_pY)_j=D_pY_j+\langle \Xi_pY,e_j\rangle ,
\]
with $p$ full and $j$ horizontal. We also use the full connection
$\nabla$ of \eqref{eq:intro-conn}. Both are closable by testing
against scalar cylinders in individual frame coordinates.

For either connection a field lies in the closed domain if all
its coordinates belong to $\Dom\widehat D$ and its formal array
is square integrable. Indeed let $Q=Q_R^{\rm f}$ from
Lemma~\ref{tr6:comm}.
For the full array $Z_p=D_pY+\Xi_pY$ we have
\[
 (D_p+\Xi_p)QY-QZ_p=[\Xi_p,Q]Y,\qquad
 \sum_p\|[\Xi_p,Q]Y\|_2^2\le CR^{-2}\|Y\|_2^2 .
\]
The lemma gives the bound for the horizontal indices. The low
indices act in bands of width one with blocks of size $O(1+|n|)$,
and the multiplier changes by at most $C/(R(1+|n|))$ in one
step. For horizontal $Y$, use the same identity after applying
$P_H$ to each component, with $Z_p$ computed coordinatewise.
The projection commutes with $Q$. Since $Q$ is finite rank,
one can approximate the remaining coefficients in the
$\widehat D$ graph and then let $R\to\infty$. This criterion
lets us interchange the two slots of a Hessian before removing
the low components of its value.

\begin{lemma}\label{hx:hess}
If $g\in\Dom\widehat D$ and $Y=\widehat Dg\in\Dom\nabla_H$,
then $Dg\in\Dom\nabla^{h}$ and
\begin{equation}\label{hx:correct}
 (\nabla^{h}_p Dg)_j
   =(\nabla_jY)_p-\tfrac12(M_jY)_p .
\end{equation}
\end{lemma}
\begin{proof}
For fixed $p,j$ use the commutator of the two scalar derivatives
and $c_{pj}^k-c_{jp}^k=\langle[v_p,e_j],v_k\rangle$. On scalar
cylinders this gives
\[
 D_pY_j-\sum_k c_{pj}^kY_k=D_jY_p-\sum_k c_{jp}^kY_k .
\]
Approximate $g$ in the full gradient graph and transpose the
derivatives against the invariant tests of Section~\ref{sec:3-1}.
For a scalar test $\psi$ in that algebra this gives the weak identity
\[
 \langle Y_j,(\rho_p-D_p)\psi\rangle_2
 =\left\langle(\nabla_jY)_p+\sum_k c_{pj}^kY_k,\psi\right\rangle_2 .
\]
Indeed the horizontal graph gives $(\nabla_jY)_p$ by testing
its cylinder approximations, since $c_{jp}^k$ has finite
support in $k$. The restored column satisfies
\[
 \sum_p\Big\|\sum_k c_{pj}^k Y_k\Big\|_2^2
 \le \|Y\|_2^2\sum_p\|\Xi_p e_j\|^2<\infty
\]
by \eqref{tr6:matrix}.
The maximal characterization of $\widehat D$ in
Theorem~\ref{mey:domain} therefore puts
$Y_j$ in its domain. Projecting the input field adds
$\sum_a c_{pj}^aY_a=-\sum_a c_{pa}^jY_a$ to the left connection.
This gives \eqref{hx:correct} by \eqref{ht:M}. The right side is
square integrable over both indices by the square sum bound on
$M_j$, so the cutoff criterion applies.
\end{proof}

\begin{lemma}\label{hx:lift}
The operator \eqref{hx:grad} is closable. If
$Y\in L^2(0,T;\Dom\nabla^{h})$, then $u_t=Y_t(X_t)$
belongs to its closed domain and
\begin{equation}\label{hx:lifted}
 \nabla^{\rm p}_{r;t}u_t
  =\sqrt2(P_H V_{r,t}\otimes I)(\nabla^{h}Y_t)(X_t).
\end{equation}
If this lifted field $u$ is bounded and $\xi$ is a bounded variable in the time graph
on $[0,a]$, then $\mathbf1_{(a,T]}\xi u\in\Dom\nabla^{\rm p}$ and,
for $t>a$,
\[
 \nabla^{\rm p}_{r;t}(\xi u_t)
     = D_r^{\rm p}\xi\otimes u_t+\xi\nabla^{\rm p}_{r;t}u_t .
\]
\end{lemma}
\begin{proof}
\emph{Transposition.}
The terms of \eqref{hx:grad} are predictable in $t$ with parameter
$r$, by strong continuity for $\Lambda_{r,t}e$ on $t>r$.
Test against $a(r,t)Fh\otimes e$ with $a$ bounded deterministic,
$F$ a path cylinder, and $h,e$ finite horizontal Fourier vectors.
At fixed $t$, transpose the derivative by \eqref{pa6:core}
on $[0,T]$, extending the deterministic direction by zero
after $t$. The identity extends from steps to all deterministic
directions in $\mathfrak H_T$ by the It\^o isometry.
Indeed, with $w_t(r)=\mathbf1_{r<t}a(r,t)h$ the transposed scalar
coefficient is $F I_T(w_t)-\langle D^{\rm p}F,w_t\rangle_{\mathfrak H_T}$,
of $L^2$ norm bounded by
$(\|F\|_\infty+\|D^{\rm p}F\|_2)\|w_t\|_{\mathfrak H_T}$
uniformly in $t$.
In the connection term use
\[
 \langle e,\Lambda_{r,t}w[h]\rangle
 =-\langle w,\Lambda_{r,t}e[h]\rangle ,
 \qquad \Lambda_{r,t}e[h]=\langle h,\Lambda_{r,t}e\rangle_{\text{first slot}},
\]
and \eqref{dp:bound}. For example the adjoint contribution paired with $u_t$ is
bounded in $L^2(\dd t\,\dd\Prob;H)$ by
\[
 \left\|\int_0^t a(r,t)F\Lambda_{r,t}e[h]\,\dd r\right\|_{L^2(\dd t\,\dd\Prob)}
 \le C_{T,\kappa}\|a\|_\infty\|F\|_\infty |h|\|\Lambda e\|.
\]
The tests are total in the ambient product space. Thus the
formula is independent of the step representation and defines
a closable operator.

\emph{Lifting a state field.}
First take $Y_t=g e$ on a deterministic interval with $g\in\cC$.
Approximate $g(X_t)$ by $g(X_c)$ at the left endpoints $c$ of
partitions including the interval ends. In \eqref{pa6:slice},
as $c\uparrow t$, the derivatives converge in $L^2(\Prob;\mathfrak H_T)$. This follows by the cocycle,
strong continuity, the moment bounds of Lemma~\ref{dp:solve},
and $L^2$ continuity of $j_t\widehat Dg$ with bounded values.
For example, approximate the limiting random vector by simple
vectors, using the integrable supremum of the transport norms.
Boundedness and \eqref{dp:bound} give convergence of the
connection term. Formula \eqref{hx:lifted} follows on finite
sums and then on the stated space by \eqref{dp:pull}.

\emph{Multiplication by a past variable.}
First use a bounded past cylinder. For bounded fields in
\eqref{hx:lifted} one may use bounded
approximations in the state graph. In fact a smooth radial
truncation equal to the identity on the given ball commutes
with orthogonal maps, so its covariant derivative is its
ordinary differential applied to the covariant array. Applying
it to finite graph approximants and taking a pointwise convergent
subsequence proves the assertion by dominated convergence on
the limiting array. Approximate $\xi$ by uniformly bounded past
cylinders by the scalar version of the same argument. The
product rule passes first with the past cylinder fixed and then
with the bounded field fixed.
\end{proof}

\passage{sub:17-2-3}

We can now compute the future martingale integrand of
$D_r^{\rm p}F$. In this calculation we place the integrand slot
of $R$ last for vector-valued variables.

\begin{proposition}\label{hx:forward}
If $F$ is a path cylinder and $u=\sqrt2 RF$, then
\[
 u\in\Dom\nabla^{\rm p},\qquad
 \sqrt2 R_t(D_r^{\rm p}F)=\nabla^{\rm p}_{r;t}u_t,\qquad r<t .
\]
\end{proposition}
\begin{proof}
Take a product of cylinders as in \eqref{pa6:def}. Between
successive times $a=t_{i-1}$ and $b=t_i$ put
\[
 C=\prod_{k<i}f_k(X_{t_k}),\qquad g_t=P_{b-t}g_i,\qquad
 Y_t=\widehat Dg_t .
\]
Here $g_i$ is the backward recursion of Lemma~\ref{pa6:step}.
Each $g_i$ and its full gradient are bounded by backward induction,
the cylinder estimate and the conditional bound following
\eqref{dp:pull}. We have $Y_t=T_{b-t}\widehat Dg_i$ and
\[
 \E_t F=Cg_t(X_t),\qquad u_t=\sqrt2 C Dg_t(X_t).
\]
By Corollary~\ref{ht:energy} and Lemma~\ref{hx:hess},
$Dg_t$ belongs to $L^2(a,b;\Dom\nabla^{h})$. By
Lemma~\ref{hx:lift} the $j$th output component of the
predictable derivative of $u$ is
\begin{equation}\label{hx:two}
 \sqrt2 D^{\rm p}_r C\, (D_jg_t)(X_t)
 +2C P_H V_{r,t}\big(\nabla_jY_t-\tfrac12M_jY_t\big)(X_t),
 \qquad r<t.
\end{equation}

Work at almost every $r$ away from the observation times. On
$t>\max(a,r)$
the cocycle and \eqref{dp:grad} give
\begin{equation}\label{hx:cond}
 \E_t D^{\rm p}_r F=
   (D^{\rm p}_r C)\,g_t(X_t)+\sqrt2 C P_H V_{r,t}Y_t(X_t).
\end{equation}
If $r>a$, the first term vanishes. Otherwise $D^{\rm p}_r C$
is known at $a$, so Lemma~\ref{tf:back} gives the first term of
\eqref{hx:two} as its integrand. In the second term of
\eqref{hx:cond} factor $V_{r,t}$ at $\max(a,r)$ and apply
Corollary~\ref{dp:iso}. This gives the second term of
\eqref{hx:two}. Truncating the fixed past factors at norm levels
is legitimate by the integrated square bound of
Lemma~\ref{hx:lift}.

The conditional martingale is continuous by
Section~\ref{sec:13-1}. Its value at $r$ is $u_r$ by
Lemma~\ref{pa6:step} and it is constant beyond the last
observation. Thus the interval formulas identify its entire
integrand by uniqueness.
\end{proof}

We have differentiated the integrand of a path cylinder.
To reverse this argument for a prescribed predictable step,
we need to approximate a constant field in the graph norm by
sums of scalar multiples of gradients. Pointwise totality alone controls only the
undifferentiated norm.

For $x\in\T$ write $\widehat k_x$ for full evaluation on $\HH$,
so $k_x=P_H\widehat k_x$. We use functions of a finite family
of inverse points, smooth in their open cyclic chamber with
bounded values and first partial derivatives. Such functions
belong to $\Dom\widehat D$ with the ordinary chain rule.
For nearby angles $x,y$, the evaluation series gives
\begin{equation}\label{hx:eval}
 \|\widehat k_x-\widehat k_y\|^2
 \le C\sum_{n\ge1}n^{-3}\min(1,n^2|x-y|^2)
 \le C|x-y|^2\log(e/|x-y|),\quad |x-y|\le1 .
\end{equation}
For each cyclic gap $d<1$ take the cutoff
$\chi(\log\log(e/d)-R)$, extending it by one for $d\ge1$.
Here $R>1$ and $\chi$ is smooth, one on $(-\infty,0]$ and zero
on $[1,\infty)$. For adjacent inverse angles $x,y$ with
$d=y-x<1$ in increasing lifts, differentiation in the chamber gives
\[
 \widehat Dd=\widehat k_x-\widehat k_y,\qquad
 \left\|\widehat D\chi(\log\log(e/d)-R)\right\|
 \le C\,{\bf1}_{\{\log\log(e/d)\ge R\}}(\log(e/d))^{-1/2}.
\]
Multiply by these cutoffs over all adjacent pairs. The resulting functions
extend smoothly by zero across the walls. The chain rule for
smooth mark functions from Section~\ref{sec:16-6}, followed by
graph convergence, proves the assertion. For one label use
smooth periodic functions.

\begin{lemma}\label{hx:marks}
Each finite horizontal Fourier vector $e$ admits approximants
\[
 Y_n=\sum_i a_{ni} Dv_{ni},\qquad
 v_{ni}\in\{\sin q_z,\cos q_z:z\in\T\},
\]
with bounded coefficients of the preceding class, such that
\[
 \sup_n\big(\|Y_n\|_\infty+\|\nabla^hY_n\|_\infty\big)<\infty,
 \qquad Y_n\longrightarrow e\quad\text{in }\Dom\nabla^h .
\]
Moreover $\widehat Dv_{ni}\in\Dom\nabla$.
\end{lemma}
\begin{proof}
For $v=\phi(q_z)$ smooth, the full covariant second derivative
on inputs $l_p,l_q$ is
\[
 \{\phi''(x)+\ii b(p,q)\phi'(x)\}e^{\ii(p+q)x},\qquad x=q_z ,
\]
by $D_wq_z=-w(q_z)$ and \eqref{eq:cov-b}. The coefficient is
bounded by $C_\phi\min(\wt p,\wt q)$ by Lemma~\ref{lem:cov-symbol}.
The square sum with weights $\omega_p^{-1}\omega_q^{-1}$
converges uniformly, since
$\sum_{m\ge1}(1+\log m)m^{-3}<\infty$. Each scalar coordinate
of $\widehat Dv$ is a smooth mark function. The cutoff criterion
therefore applies and the array depends continuously on $x$.
By
\[
 k_{q_z}=\sin(q_z)D(\cos q_z)-\cos(q_z)D(\sin q_z)
\]
and Lemma~\ref{hx:hess}, the array $\nabla^h k_{q_z}$ also
equals a bounded continuous function of $q_z$ alone.

Choose the real trigonometric polynomial $w$ with
$\widehat w(p)=\omega_p\widehat e(p)$. Fourier inversion gives
\[
 e=\int_\T w(x)k_x\,\lambda(\dd x).
\]
At a welding $h$ take the cyclic grid $x_i=q_{2\pi i/n}(h)$
in increasing lifts, $x_n=x_0+2\pi$, and $d_i=x_{i+1}-x_i$.
Approximate this integral by
\[
 Y_n=\frac1{2\pi}\sum_{i=0}^{n-1}d_i w(x_i) k_{x_i}.
\]
The mesh tends to zero for each $h$. In the derivative, the
terms where $w(x_i)k_{x_i}$ is differentiated form ordinary
Riemann sums of a continuous tensor. The remaining term is
\begin{equation}\label{hx:young}
 \frac1{2\pi}\sum_i(\widehat k_{x_i}-\widehat k_{x_{i+1}})
                                    \otimes w(x_i)k_{x_i}.
\end{equation}
Both factors as functions of angle are H\"older of exponent
$\gamma$ for every $1/2<\gamma<1$ by \eqref{hx:eval}.
In a partition of an interval of length $d$ into $m\ge2$
pieces, some interior point has adjacent lengths with sum at most
$2d/(m-1)$. Deleting it changes \eqref{hx:young} by at most
$C(2d/(m-1))^{2\gamma}$. Successive deletions cost at most
\[
 C(2d)^{2\gamma}\sum_{j\ge1}j^{-2\gamma}\le C_\gamma d^{2\gamma}.
\]
Comparison with a common refinement now gives convergence with
error bounded by $C_\gamma\sum_i d_i^{2\gamma}
\le 2\pi C_\gamma(\max_i d_i)^{2\gamma-1}$. Periodicity permits
a cut at a fixed origin. The uniform bounds give $L^2$ convergence
of the fields and their derivatives by dominated convergence.
Closedness identifies the latter limit with $\nabla^h e=\Lambda e$.
\end{proof}

For $v$ as in Lemma~\ref{hx:marks} we shall use
\begin{equation}\label{hx:small}
 DP_s v\longrightarrow Dv\quad\text{in }\Dom\nabla^h,\qquad
 \sup_{0<s\le T}\|DP_s v\|_\infty<\infty .
\end{equation}
The second assertion follows from \eqref{dp:grad}. To see the
first let $B=B_\nabla$ and $J=B_{\rm cov}-B$, bounded from
$\Dom\nabla_H$ to $L^2$. For $Z\in\Dom B$,
\[
 T_s Z=e^{-sB}Z-\int_0^s e^{-(s-b)B}JT_b Z\,\dd b .
\]
This follows by differentiation on the operator domain.
Since $\|e^{-aB}\|_{L^2\to\Dom\nabla_H}\le C(1+a^{-1/2})$,
the quantity $M(s_0)=\sup_{s\le s_0}\|T_s Z\|_{\Dom\nabla_H}$ obeys
\[
 M(s_0)\le\|Z\|_{\Dom\nabla_H}+C(s_0+\sqrt{s_0})M(s_0).
\]
Choose $s_0$ with $C(s_0+\sqrt{s_0})<1/2$. The uniform bound
extends by spectral approximation, as does strong continuity on $\Dom\nabla_H$. Indeed the
integral in the formula for $T_s$ is bounded in this graph by
$C(s+\sqrt s)\|Z\|_{\Dom\nabla_H}$ for small $s$, and
$e^{-sB}$ is strongly continuous there by spectral calculus.
Take $Z=\widehat Dv$, use \eqref{ht:inter} and
apply \eqref{hx:correct} to the difference.

\passage{sub:17-2-4}

Let $F\in L^2(\mathcal F_T)$ and $u=\sqrt2 RF$. The
following formula for $D^{\rm p}F$ holds in
$L^2(\Prob;\mathfrak H_T)$. Compare the Wiener derivative of a
divergence in \cite[Proposition 1.3.8]{N}.

\begin{theorem}\label{hx:comm}
For the closure of $\nabla^{\rm p}$ on $\mathcal P_T^2(H)$,
\begin{align}
 F\in\Dom D^{\rm p}
 &\quad\Longleftrightarrow\quad u\in\Dom\nabla^{\rm p},
 \label{hx:dom}\\
 D^{\rm p}_r F
 &=u_r+\int_r^T(\nabla^{\rm p}_{r;t}u_t)\,\dd W_t,
 \label{hx:commute}\\
 \E\|D^{\rm p}F\|_{[0,T]}^2
 &=\E\|u\|_{[0,T]}^2+
       \E\int_{r<t}\|\nabla^{\rm p}_{r;t}u_t\|^2\,\dd r\,\dd t .
 \label{hx:iso}
\end{align}
\end{theorem}
\begin{proof}
\emph{From the derivative to the integrand.}
For a cylinder $F$, represent the martingale with terminal
value $D_r^{\rm p}F$ on $[r,T]$. At $r$ its value is
$u_r$ by Lemma~\ref{pa6:step}. Proposition~\ref{hx:forward}
gives the integral in \eqref{hx:commute}. The conditional
isometry and integration in $r$ give \eqref{hx:iso}.
Approximation in the separate graph of $D^{\rm p}$ now gives
$u\in\Dom\nabla^{\rm p}$ and both formulas for every
$F\in\Dom D^{\rm p}$, by closedness and the isometry.

\emph{Approximation of a predictable step.}
By \eqref{hx:iso} and closedness of $D^{\rm p}$, the set
\[
 \{u\in\Dom\nabla^{\rm p}: I_T(u)\in\Dom D^{\rm p}\}
\]
is closed in the predictable graph. Fix an interval $(a,b]$ and
a past cylinder $\xi$ at $a$. For a term $A Dv$ in
Lemma~\ref{hx:marks} take a partition $\pi$ of $(a,b]$ into
intervals $(c,d]$. The variable
\[
 F_\pi=2^{-1/2}\sum_{(c,d]}\xi A(X_c)
                    \{v(X_d)-(P_{d-c}v)(X_c)\}
\]
belongs to $\Dom D^{\rm p}$ by \eqref{pa6:slice},
\eqref{ht:inter} and the bounded product rule. Its integrand
is zero off $(a,b]$, and on each $(c,d]$ equals
$\xi A(X_c)DP_{d-t}v(X_t)$ by Lemma~\ref{tf:back}.

These integrands converge to
$\mathbf1_{(a,b]}(t)\xi A(X_t)Dv(X_t)$ in the predictable
graph. If $d_\pi(t)$ denotes the right endpoint of the cell
containing $t$, put $Y^\pi_t=DP_{d_\pi(t)-t}v-Dv$ on $(a,b]$
and zero elsewhere. By \eqref{hx:lifted} and \eqref{dp:pull},
\[
 \int_a^b\!\int_0^t \E\big|
 \nabla^{\rm p}_{r;t}[Y^\pi_t(X_t)]\big|^2\,\dd r\,\dd t
 \le C_T\sup_{0\le s\le|\pi|}\|\nabla^h(DP_s v-Dv)\|_2^2
 \longrightarrow0 .
\]
Also $A(X_c)\to A(X_t)$ in the scalar path graph
as $c\uparrow t$ by \eqref{pa6:slice}, boundedness of
$\widehat DA$ and the continuity argument of Lemma~\ref{hx:lift}.
The convergence of the undifferentiated heat factor in $L^2$
follows directly from \eqref{hx:small} by stationarity. Both factors are
uniformly bounded. For each product of a derivative $B_n$ and
an undifferentiated factor $C_n$ use
\[
 \|B_nC_n-BC\|_2
 \le \|B_n-B\|_2\sup_n\|C_n\|_\infty+\|B(C_n-C)\|_2 .
\]
The second term tends to zero by bounded convergence in measure
against the fixed squared derivative. This also treats $\xi$.

Sum over the terms of $Y_n$, then let $n$ tend to infinity
using Lemmas~\ref{hx:marks} and \ref{hx:lift}. Indeed \eqref{hx:lifted} gives
\[
 \|Y_n(X_\cdot)-e\|_{\Dom\nabla^{\rm p}}^2
 \le T\|Y_n-e\|_2^2+C_{T,\kappa}\|\nabla^h(Y_n-e)\|_2^2.
\]
The term containing $D^{\rm p}\xi$ tends to zero by the
uniform bound on $Y_n$ and convergence in product measure.
The closed set contains every defining step \eqref{hx:grad}, hence the entire
domain. All square integrable initial variables are in the
kernel of $D^{\rm p}$ by approximation on the initial state.
Adding the initial variable proves the converse in \eqref{hx:dom}.
\end{proof}

\begin{example}\label{hx:constant}
For a finite horizontal Fourier vector $e$ and $0<b\le T$,
\begin{equation}\label{hx:dW}
 D^{\rm p}_r W_b(e)
   ={\bf1}_{r<b}\left(e+\int_r^b \Lambda_{r,t}e\,\dd W_t\right).
\end{equation}
The noise derivative $D^W$ sends the same variable to
$\mathbf1_{r<b}e$. The extra integral has conditional mean zero
given $\mathcal F_r$ for almost every $r$.
\end{example}

The It\^o isometry gives the squared norm of the correction in
\eqref{hx:dW} as
\[
 2\int_0^b\int_0^t
 \E\|(P_H V_{r,t}\otimes I)\Lambda e\|^2\,\dd r\,\dd t.
\]
By \eqref{hx:g} this is positive for $\Lambda e\ne0$ and, for
small $b$, is comparable to
\[
 b^2\|(P_H\otimes I)\Lambda e\|^2+b^3\|(P_{\rm low}\otimes I)\Lambda e\|^2 .
\]

For $f\in\Dom\widehat D$, Theorem~\ref{hx:comm} with
$F=f(X_T)$ gives
\begin{align}
 &\E\int_{r<t}
   \|\nabla^{\rm p}_{r;t}(\sqrt2 DP_{T-t}f(X_t))\|^2\,\dd r\,\dd t
       \notag\\
 &\qquad=2\int_0^T\E |P_H V_{r,T}\widehat Df(X_T)|^2\,\dd r
              -\|f\|_2^2+\|P_T f\|_2^2 .
 \label{hx:endpoint}
\end{align}
This holds for the inverse point of Theorem~\ref{it6:notsecond}.
It involves the covariant derivative of the martingale integrand
at positive heat times, even when the terminal state gradient
has no ordinary path derivative.

As on Wiener space, conditioning at a deterministic time cuts
off the derivative at that time.

\begin{corollary}\label{hx:stop}
If $F\in\Dom D^{\rm p}$ and $b\in[0,T]$ is deterministic, then
$\E_bF\in\Dom D^{\rm p}$ and
\[
 D^{\rm p}_r\E_bF=\mathbf1_{r<b}\E_b D^{\rm p}_rF .
\]
The graph on $[0,b]$ is the part of the graph on $[0,T]$
measurable at $b$, with derivative extended by zero.
\end{corollary}
\begin{proof}
Restrict $u$ to $(0,b]$. By \eqref{hx:grad} and closure its
covariant derivative restricts to $r<t\le b$. Hence
\[
 D_r^{\rm p}\E_bF
   =\mathbf1_{r<b}\left(u_r+\int_r^b
        \nabla^{\rm p}_{r;t}u_t\,\dd W_t\right).
\]
Conditioning \eqref{hx:commute} gives the same expression on
$r<b$. Extension by zero and restriction preserve the predictable
graph by approximation by steps. Apply \eqref{hx:dom} on the
two horizons.
\end{proof}

The random term in \eqref{hx:dW} changes the domain even in
the first Gaussian chaos. Use the complex orthonormal modes $u_n=l_n/\sqrt{\omega_n}$
and the Hermitian norm. For $u\in\mathfrak H_T$ write
$u_t=\sum_{|n|\ge2}\widehat u_n(t)u_n$ with
$\widehat u_n(t)=\langle u_t,u_n\rangle_H$, linear in the first variable.

\begin{proposition}\label{hx:noise}
For a deterministic $u\in\mathfrak H_T$,
\begin{align}
 I_T(u)\in\Dom D^{\rm p}
 &\quad\Longleftrightarrow\quad
   \int_0^T t\sum_{|n|\ge2} n^2|\widehat u_n(t)|^2\,\dd t<\infty ,
 \label{hx:firstchaos}\\
 \|D^{\rm p}I_T(u)\|_2^2-\|u\|_{\mathfrak H_T}^2
 &\asymp_{T,\kappa}\int_0^T t\sum_{|n|\ge2}n^2|\widehat u_n(t)|^2\,\dd t .
\end{align}
\end{proposition}
\begin{proof}
For a horizontal vector $v=\sum_{|n|\ge2}\widehat v_n u_n$ put
$y_j(v)=-\sum_p\langle v,\Xi_p e_j\rangle v_p$ in the real
frame. This is bounded in $v$ for each fixed $j$. For a finite
vector it is the $j$th output of $\Lambda v$. In extended
norms,
\begin{equation}\label{hx:frequency}
 c\sum_n n^2|\widehat v_n|^2\le\sum_j|P_H y_j(v)|^2
 \le\sum_j|y_j(v)|^2\le C\sum_n n^2|\widehat v_n|^2 .
\end{equation}
Indeed pass to orthonormal complex modes in the two summed
slots. For fixed input index $p$ of the connection, distinct
frequencies $n$ of $v$ have distinct outputs $p+n$.
The coefficient of $|\widehat v_n|^2$ in the full sum is therefore
\[
 \sum_{p:\,|p+n|\ge2}
        \frac{\omega_{p+n}|c(p,n)|^2}{\omega_p\omega_n},
 \qquad \Xi_{l_p}l_n=\ii c(p,n)l_{p+n}.
\]
This identity also follows coordinate by coordinate for infinite
$v$ by continuity at fixed $p,j$. For $|p|\le2|n|$,
\eqref{eq:cov-b} and Lemma~\ref{lem:cov-symbol} give
$|c(p,n)|\le C|n|$. These terms sum to at most $C n^2$.
For $|p|>2|n|$, substitution in \eqref{tr6:matrix} gives
$|c(p,n)|\le C|n|^3/|p|^2$, at cost
$C|n|^3\sum_{|p|>2|n|}|p|^{-4}\le C$.
For the horizontal lower bound retain $p=2$ for $n>0$ and
$p=-2$ for $n<0$. The explicit coefficient in
Corollary~\ref{rig:read} is nonzero and has magnitude
comparable to $|n|$. This proves \eqref{hx:frequency}.

For finite mode $u$ formula \eqref{hx:grad} extends from time
steps by \eqref{dp:bound}. Its squared norm is
\[
 2\int_0^T\int_0^t\sum_j
     \E |P_H V_{r,t}y_j(u_t)|^2\,\dd r\,\dd t .
\]
For the upper bound apply \eqref{dp:bound} on the whole triangle.
For the lower bound apply \eqref{hx:g} on the final
$\min(t,h_0)$ units of each interval. Since
$\min(t,h_0)\ge \min(1,h_0/T)t$, \eqref{hx:frequency} gives
the two estimates on finite modes. Truncation proves sufficiency.

For necessity suppose a deterministic $u$ belongs to the closed
predictable graph. Test against the functions of
Lemma~\ref{hx:lift} with $e=e_j$.
The transposed scalar derivative term vanishes for deterministic
$u$ by \eqref{pa6:duality}. Transposition of the connection
term then gives the $j$th coordinate of the graph derivative
as $\sqrt2 P_H V_{r,t}y_j(u_t)$, which belongs to $L^2$
for each fixed $j$. Sum and use the same lower bound. Apply
Theorem~\ref{hx:comm}.
\end{proof}

Thus $W_b(e)$ for $b>0$ belongs to $\Dom D^{\rm p}$ exactly
for $e\in H^{5/2}_{\hor}$, whereas every $e\in H$ gives an
element of $\Dom D^{W,1}$. The criterion is independent of
whether the two filtrations of Section~\ref{sec:16-3}
coincide.

\begin{example}\label{hx:nonsmooth}
Let $(e_n^c)_{n\ge2}$ be the normalized cosine vectors and put
$u_t=\sum_{n\ge2}n^{-1}e_n^c$. Then $I_T(u)\in\Dom D^W$ and
$D^WI_T(u)=u$. On the other hand,
\[
 \int_0^T t\sum_{n\ge2}n^2|\langle u_t,e_n^c\rangle|^2\,\dd t
     =\infty .
\]
Thus $I_T(u)\notin\Dom D^{\rm p}$. The distinction between the
two derivatives already occurs on the first Wiener chaos.
\end{example}

\subsection{Chronological derivatives and the time generator}\label{sec:17-3}
We now iterate martingale representation, holding the later
times fixed. At every step except the last we take the predictable
projection. At the last step we retain the entire covariant
derivative. This choice gives a closed derivative on a time
simplex and an explicit formula for its adjoint. The same first-order isometry also identifies the generator
of the time energy.

\passage{sub:17-3-1}

Two predictability conditions occur. On $\Delta_n(T)$ let
$\mathcal P_{n,T}$ consist of square integrable $H^{\otimes n}$
kernels predictable in the earliest time with the others as
parameters. In particular $\mathcal P_{1,T}=\mathcal P_T^2(H)$.
Write $(r,t,\mathbf s)\in\Delta_{n+1}(T)$, where $\mathbf s$
lists the $n-1$ later times, and put $b=\min\mathbf s$ or $b=T$
for the empty list. Let $\mathcal Q_{n+1,T}$ consist of square
integrable $H^{\otimes(n+1)}$ kernels predictable in $t$ with
parameters $(r,\mathbf s)$. Here the derivative at $r$ may
depend on the path up to $t$.

Let $\nabla_n^{\rm p}:\mathcal P_{n,T}\to\mathcal Q_{n+1,T}$ be the closed operator
acting for almost every $\mathbf s$ by \eqref{hx:grad} up to
$b$, componentwise in the last $n-1$ tensor factors. Its domain
requires membership in the corresponding graph and integrability
of the squared graph norm over the parameters. Equivalently,
extend by zero to $T$ and use the fixed graph with parameters.
Indeed multiplication by $\mathbf1_{t<b}$ preserves the graph
and restricts the derivative to $r<t<b$. Finite expansions in
a countable graph basis, followed by this restriction, give
density. For the adjoint, test against each basis member times
an arbitrary bounded function of $\mathbf s$. Outside one null
set this gives the adjoint identity on a graph-dense span in
each fibre. Conversely the fibre identities integrate by
Cauchy--Schwarz when the squared adjoint graph norm is integrable.

Recall the remainder kernels $\beta_n(F)$ from \eqref{it6:rec}.

\begin{definition}\label{hx:orddef}
The chronological derivatives and their divergences are
\[
 C_1 F=D^{\rm p}F,\qquad
 C_m F=\nabla^{\rm p}_{m-1}\beta_{m-1}(F),\qquad m\ge2,
 \qquad \delta_m^{\rm p}=C_m^* .
\]
For $m\ge2$ the domain of $C_m$ is
$\{F\in L^2(\mathcal F_T):\beta_{m-1}(F)\in\Dom\nabla^{\rm p}_{m-1}\}$.
\end{definition}

Thus $C_m$ has ordered slots. In its adjoint the most recent
covariant differentiation will be reversed by a divergence on
$[0,b]$. To express its argument, for $K\in\mathcal Q_{m,T}$ put
\begin{equation}\label{hx:future}
 (J K)(r,\mathbf s)=\int_r^b K(r,t,\mathbf s)\,\dd W_t
\end{equation}
contracting the $t$ slot. In formulas with $\mathbf s$ the
operators $D^{\rm p},\delta^{\rm p}$ act up to $b$ and by
components. In particular, for $m=2$ the list $\mathbf s$ is
empty, $b=T$ and $I_0^\uparrow$ denotes the identity. The
adjoint criterion will then say that $K$ can be integrated twice
exactly when its future integral $JK$ can be integrated once.

\begin{theorem}\label{hx:order}
For every $m\ge2$, $C_m$ is closed and densely defined. Moreover,
\begin{align}
 \|C_m F\|_2^2
 &=\|D^{\rm p}\beta_{m-2}(F)\|_2^2-\|\beta_{m-1}(F)\|_2^2,
 \label{hx:energy}\\
 \Dom\delta_m^{\rm p}&=\Dom(\nabla^{\rm p}_{m-1})^*,
 &
 \delta_m^{\rm p}K
 &=I_{m-1}^\uparrow\big((\nabla^{\rm p}_{m-1})^*K\big).
 \label{hx:orderdual}
\end{align}
In \eqref{hx:energy} both derivative norms may take $+\infty$.
Equivalently,
\begin{align}
 K\in\Dom\delta_m^{\rm p}
 &\quad\Longleftrightarrow\quad JK\in\Dom\delta^{\rm p}
       \quad\text{with square integrable graph over }\mathbf s ,
 \label{hx:orderdom}\\
 \delta_m^{\rm p}K&=I_{m-2}^\uparrow(\delta^{\rm p}JK),\qquad
 \|\delta_m^{\rm p}K\|_2=\|\delta^{\rm p}JK\|_2 .
 \label{hx:orderrep}
\end{align}
\end{theorem}
\begin{proof}
\emph{The adjoint of the remainder map.}
Put $n=m-1$. By \eqref{it6:iso},
$I_n^\uparrow:\mathcal P_{n,T}\to L^2(\mathcal F_T)$ is isometric.
Pair \eqref{it6:finite} at order $n$ with $I_n^\uparrow(u)$.
For $j<n$ the cross isometry removes the $j$ latest slots.
The remaining integral has conditional mean zero given $X_0$,
whereas $b_j$ is initially measurable. Hence
\[
 \langle F,I_n^\uparrow(u)\rangle_2
     =\langle\beta_n(F),u\rangle_2,\qquad
 \beta_n I_n^\uparrow=I .
\]
In particular
\[
 \Dom C_m=\ker\beta_n\oplus I_n^\uparrow(\Dom\nabla_n^{\rm p})
\]
is dense. Continuity of $\beta_n$ and closedness of
$\nabla_n^{\rm p}$ give closedness. Testing $C_m^*$ on
$I_n^\uparrow(u)$ gives necessity in \eqref{hx:orderdual}.
Transposition gives sufficiency and the formula for the adjoint.

\emph{The divergence on the earlier interval.}
Apply Theorem~\ref{hx:comm} to $\beta_{m-2}(F)(\mathbf s)$ on
$[0,b]$. Its martingale integrand is $\beta_{m-1}(F)(t,\mathbf s)$.
Integration over $\mathbf s$ gives \eqref{hx:energy}, including
the domain assertion, and
\[
 D_r^{\rm p}\beta_{m-2}(F)(\mathbf s)
  =\beta_{m-1}(F)(r,\mathbf s)+(JC_mF)(r,\mathbf s).
\]
For each $b$, the isometry $J$ has range the orthogonal
complement of the predictable processes in
$L^2(\mathcal F_b;\mathfrak H_b)$, by representation with $r$
as a parameter and conditioning at $r$. In particular, for
$G\in\Dom D^{\rm p}$ on this interval, with integrand $u$,
\[
 \E\langle D^{\rm p}G,JK\rangle
     =\E\langle\nabla^{\rm p}u,K\rangle .
\]
In particular, for any $u\in\Dom\nabla^{\rm p}$ take
$G=I_b(u)$, of norm $\|u\|_2$. Conversely the integrand of a
general $G$ has norm at most $\|G\|_2$. Thus the suprema
\[
 \sup_{\|G\|_2\le1}|\E\langle D^{\rm p}G,JK\rangle|
 =\sup_{\|u\|_2\le1}|\E\langle\nabla^{\rm p}u,K\rangle|
\]
over the respective domains agree. This proves equivalence of
adjoint domains and
$\delta^{\rm p}JK=I_b((\nabla^{\rm p})^*K)$ with equality
of squared norms. Integrate in the parameters. The inner
It\^o integral is predictable in the next time by the
approximation in Section~\ref{sec:16-3}. Inserting it in
\eqref{hx:orderdual} proves \eqref{hx:orderrep}.
\end{proof}

\begin{example}\label{hx:kernel}
Let $K$ be a finite sum of
\[
 K(r,t,\mathbf s)=a(r,t,\mathbf s)\,h\otimes e\otimes w,
\]
where $h,e$ are finite horizontal Fourier vectors, $w$ is
a fixed tensor and $a$ is square integrable and predictable
in $r$ with later parameters. Define
\[
 B_K(t,\mathbf s)=
       \int_0^t a(r,t,\mathbf s)\Lambda_{r,t} e[h]\otimes w\,\dd r
\]
by linearity. The forward conditional transport estimate gives
$\|B_K\|_2\le C_T|h|\|\Lambda e\|\|w\|\|a\|_2$ on single
terms. The field is predictable in $t$ by step approximation.
Testing \eqref{hx:grad} against $K$, use the scalar path duality
on $(0,t)$ and skew symmetry in the integrand fibre. This gives
\[
 (\nabla^{\rm p}_{m-1})^*K=
    \int_0^t K(r,t,\mathbf s)\,\dd W_r-B_K(t,\mathbf s),
\]
where the $r$ slot is contracted. In particular
\begin{equation}\label{hx:correction}
 \delta_m^{\rm p}K=I_m^\uparrow(K)-I_{m-1}^\uparrow(B_K).
\end{equation}
Take in particular $m=2$, $K=h\otimes e$ deterministic with
$P_H\Xi_h e\ne0$. Such a pair exists by \eqref{tr6:matrix} at
two distinct positive frequencies, taking real or imaginary
parts. Strong continuity, \eqref{dp:bound} and truncation in
the first slot of $\Lambda e$ give
\[
 t^{-1} B_K(t)\longrightarrow\sqrt2 P_H\Xi_h e
 \quad\text{in }L^2,\qquad t\downarrow0.
\]
Thus the last integral in \eqref{hx:correction} has strictly
positive variance even for this deterministic input.
\end{example}

The correction in \eqref{hx:correction} distinguishes this
divergence from $\delta_W^m$. Its form reflects the predictable
projection between differentiations. We shall later retain all
slots before projecting.

\passage{sub:17-3-2}
\label{ts:ch}

At order one the identity \eqref{hx:iso} compares two closed
forms. Let their operators be
\[
 N_T=\delta^{\rm p}D^{\rm p},\qquad
 B_T^{\rm p}=(\nabla^{\rm p})^*\nabla^{\rm p}.
\]
The first acts on $L^2(\mathcal F_T)$ and the second on
$\mathcal P_T^2(H)$. Write $\E_0$ for projection onto
$L^2(\mathcal F_0)$ and $\sigma_{\rm ess}$ for the spectrum
with isolated eigenvalues of finite multiplicity removed.
By Theorem~\ref{mr:rep} we have a unitary identification
\[
 L^2(\mathcal F_0)\oplus\mathcal P_T^2(H)\longrightarrow
     L^2(\mathcal F_T),\qquad (g,u)\longmapsto g+I_T(u).
\]

\begin{theorem}\label{ts:spec}
Under this identification,
\begin{align}
 N_T&=0\oplus(I+B_T^{\rm p}),\qquad \ker N_T=L^2(\mathcal F_0),
                              \label{ts:red}\\
 \{1,2,3,\ldots\}&\subset\sigma_{\rm ess}(N_T|_{\ker \E_0})
                                   \subset[1,\infty).
                              \label{ts:ess}
\end{align}
In particular, $\|e^{-aN_T}-\E_0\|_{2\to2}=e^{-a}$ for all $a\ge0$.
\end{theorem}
\begin{proof}
Equation \eqref{hx:iso} identifies the forms, including their
domains, giving \eqref{ts:red} and the second inclusion in
\eqref{ts:ess}.

To locate essential spectrum we concentrate deterministic unit
integrands near zero, where the connection correction is small.
Fix a finite real horizontal Fourier unit vector $e$.
Take pairwise disjoint intervals $(a_j,b_j]\subset(0,T]$
with $b_j\to0$. Write
\[
 u_j=(b_j-a_j)^{-1/2}{\bf1}_{(a_j,b_j]} e,\qquad
 Z_j=I_T(u_j),\qquad L_j=D^{\rm p}Z_j-u_j .
\]
For every $2\le p<\infty$,
\begin{align}
 \|L_j\|_{L^p(\mathfrak H_T)}^2
 &\le C_p(b_j-a_j)^{-1}\int_{a_j}^{b_j}\int_0^t
         \|\Lambda_{r,t} e\|_{L^p}^2\,\dd r\,\dd t
 \le C_{p,e,T} b_j . \label{ts:approx}
\end{align}
Indeed use \eqref{hx:commute} as a Hilbert space valued
stochastic integral in $t$, the martingale square function
inequality, Minkowski and \eqref{dp:bound}.

Let $h_n$ be the probabilists' Hermite polynomial of degree $n$
divided by $\sqrt{n!}$. For fixed $n\ge1$ put $F_j=h_n(Z_j)$.
The variables $Z_j$ are independent standard normals independent
of $\mathcal F_0$, so $F_j$ form an orthonormal sequence in
$\ker \E_0$. The chain and product rules give
\begin{align*}
 D^{\rm p}F_j &= h_n'(Z_j)(u_j+L_j),\\
 \delta^{\rm p}(h_n'(Z_j)u_j)
    &= Z_j h_n'(Z_j)-h_n''(Z_j)(1+\langle L_j,u_j\rangle)
     = n F_j-h_n''(Z_j)\langle L_j,u_j\rangle .
\end{align*}
To justify both rules, use smooth cutoffs of the polynomial
and its derivative, apply the closed chain rule and test
against bounded cylinders. Then use \eqref{ts:approx}, Gaussian
moments and closedness in $L^2$. It follows that
\[
 |\langle D^{\rm p} F_j,D^{\rm p} G\rangle-n\langle F_j,G\rangle|
   \le C_n\sqrt{b_j}\,\|(I+N_T)^{1/2}G\|_2 .
\]
Let $\mu_j$ be the spectral measure of $F_j$ for $N_T$.
Taking the dual norm on the form domain gives
\[
 \int\frac{(x-n)^2}{1+x}\,\mu_j(\dd x)\le C_n^2 b_j\longrightarrow0 .
\]
The weight has positive infimum off every neighborhood of $n$,
so the mass of each such neighborhood tends to one. A finite
rank spectral projection would send this orthonormal sequence
to zero in norm. This proves the first inclusion in
\eqref{ts:ess}. Spectral calculus now gives the norm formula.
\end{proof}

At $n=1$ this argument recovers the optimal variance constant
in Theorem~\ref{pa6:ls}. We shall also use the approximate
eigenvectors of higher orders to test conditional hypercontractivity.

\passage{sub:17-3-3}

How much spatial regularity does a fractional power of $N_T$
require of a deterministic integrand? In the notation of
Proposition~\ref{hx:noise} set $w_n(t)=1+tn^2$. For
$-1\le s\le1$ let $L^2_s$ be the completion of finite step
arrays under
\[
 \|u\|_{L^2_s}^2=\int_0^T\sum_n w_n(t)^s|\widehat u_n(t)|^2\,\dd t .
\]

Interpolation of Proposition~\ref{hx:noise} gives the upper bound.
For the converse we need a test on the entire predictable space
that detects the cost of each deterministic frequency. Rotations
make it possible to isolate a single coefficient.

Extend $u_k=l_k/\sqrt{\omega_k}$ to the three low modes.
For every $p\in\Z$ the expected transport satisfies
\begin{equation}\label{ts:mean}
 \E V_{r,t} u_{-p}=\gamma_p(t-r) u_{-p},
 \qquad \gamma_p(h)\longrightarrow1\quad(h\downarrow0).
\end{equation}
Indeed by \eqref{dp:fk} the expectation is the state mean of
$T_{t-r}u_{-p}$ with $u_{-p}$ regarded as a constant covector.
For $S_\theta v(x)=v(x+\theta)$ and $U_\theta F(h)=F(h\circ R_\theta)$
one has $D_v U_\theta F=U_\theta D_{S_\theta v}F$ and
$\widehat D U_\theta F=S_{-\theta} U_\theta\widehat D F$.
The operator in \eqref{ht:op} commutes with $S_{-\theta}U_\theta$.
On finite tests this follows by changing the
orthonormal frame by a rotation in each sine and cosine pair.
The bracket, metric and splitting are invariant, the score
transforms by transposition against the rotation invariant
law, and every summed pair of slots in \eqref{ht:M}--\eqref{ht:N}
is contracted with that metric. The closed form of $B_\nabla$
is invariant by core approximation, so the covariance passes
to the operator and to $T_h$. Integration over the state
therefore gives a fibre map commuting with all rotations.
The characters on the fibre are simple. Strong continuity gives
the stated limit.

Choose $h_*>0$ so that $\operatorname{Re}\gamma_p(h)\ge1/2$
for $h\le h_*$ and $p=2,-2$. Write $d(t)=\min(t,h_*)$,
$p_n=2\operatorname{sgn}(n)$ and $q_n=n+p_n$. For finite time
step arrays $a=(a_n)$ with finitely many modes put
\[
 K_a(r,t)=\frac{{\bf1}_{\{t-d(t)<r<t\}}}{\sqrt{d(t)}}
             \sum_n a_n(t) u_{-p_n}\otimes u_{q_n}.
\]
Then $\|K_a\|_2=\|a\|_{L^2_0}$.

\begin{lemma}\label{ts:test}
For every finite step array $a$ as above,
\[
 K_a\in\Dom(\nabla^{\rm p})^*,\qquad
 \|(\nabla^{\rm p})^*K_a\|_2\le C_{T,\kappa}\|a\|_{L^2_1}.
\]
\end{lemma}
\begin{proof}
Use the formula preceding \eqref{hx:correction} with $m=2$,
complexifying the real identity. The stochastic term has norm
$\|K_a\|_2$. In the other term group modes with equal $p_n=p$
and write $v_p(t)=\sum_{p_n=p}a_n(t) u_{q_n}$. By
Cauchy--Schwarz on $[t-d(t),t]$ the squared $L^2(\Prob)$ norm of
the correction at $t$ is bounded by
\[
 C\sum_{p=\pm2}\int_{t-d(t)}^t
       \E\|V_{r,t}\|_{\rm op}^2\,|\Lambda v_p(t)|^2\,\dd r
 \le C_{T,\kappa}\,t\sum_n n^2 |a_n(t)|^2.
\]
Apply \eqref{dp:bound}, \eqref{hx:frequency} and
$|q_n|\le2|n|$. Integration gives the assertion.
\end{proof}

Recall the weights $w_n(t)=1+tn^2$ and the corresponding
spaces $L^2_s$ of deterministic integrands.

\begin{theorem}\label{ts:frac}
For deterministic $u\in\mathfrak H_T$ and $0\le s\le1$,
\[
 I_T(u)\in\Dom N_T^{s/2}\ \Longleftrightarrow\
 u\in L^2_s,\qquad
 \|N_T^{s/2}I_T(u)\|_2\asymp_{s,T,\kappa}\|u\|_{L^2_s}.
\]
\end{theorem}
\begin{proof}
On the predictable space put
$\mathcal V_s=\Dom(I+B_T^{\rm p})^{s/2}$ with the norm of this power.
By \eqref{ts:red} the desired norm equals $\|u\|_{\mathcal V_s}$.
The map sending a deterministic array to its predictable process
is bounded from $L^2_s$ to $\mathcal V_s$ at $s=0,1$ by
Proposition~\ref{hx:noise} and hence throughout the interval
by the weighted $L^2$ interpolation formula and the spectral
theorem.

To recover the frequency weight, for $u\in\mathcal V_1$ define
$J_{\rm det}u$ by the Hermitian pairing
\[
 \langle J_{\rm det} u,a\rangle=\langle\nabla^{\rm p}u,K_a\rangle .
\]
The isometry for $K_a$ gives $\|J_{\rm det} u\|_{L^2_0}\le\|u\|_{\mathcal V_1}$,
and Lemma~\ref{ts:test} gives
$\|J_{\rm det} u\|_{L^2_{-1}}\le C\|u\|_{\mathcal V_0}$.
Use density of $\mathcal V_1$ in $\mathcal V_0$ to extend the
second map. By interpolation
\begin{equation}\label{ts:bound}
 \|J_{\rm det} u\|_{L^2_{s-1}}\le C\|u\|_{\mathcal V_s}.
\end{equation}
On deterministic finite arrays define $\xi_n$ by
$\Xi_{u_{p_n}} u_n=\xi_n u_{q_n}$.
Equation \eqref{tr6:matrix} gives
\[
 \xi_n=-\ii\,\operatorname{sgn}(n)(|n|+4)
            \sqrt{\frac{\omega_n}{\omega_2\omega_{q_n}}},
 \qquad |\xi_n|\asymp |n| .
\]
In the complex frame
$\Lambda v=\sum_k \overline{u_k}\otimes P_H\Xi_{u_k}v$
with all $k\in\Z$ in the sum. Hence by
\eqref{ts:mean} and \eqref{hx:grad},
\[
 (J_{\rm det} u)_n(t)=
 \frac{\sqrt2\,\xi_n}{\sqrt{d(t)}}\int_0^{d(t)}
           \gamma_{p_n}(h)\,\dd h\ \widehat u_n(t).
\]
The pairing here is linear in the first variable. This identity
passes to all deterministic $u\in L^2_0$ in $L^2_{-1}$.
Since $\operatorname{Re}\gamma_{p_n}(h)\ge1/2$ on the interval
of integration and $d(t)\ge\min(1,h_*/T)t$, the multiplier
has modulus at least $c_{T,\kappa}\sqrt t\,|n|$.
For $0\le s\le1$ we have
$w_n(t)^s=w_n(t)^{s-1}(1+tn^2)\le1+tn^2w_n(t)^{s-1}$.
Thus for deterministic $u\in\mathcal V_s$,
\[
 \|u\|_{L^2_s}^2\le \|u\|_{L^2_0}^2+C_{T,\kappa}\|J_{\rm det} u\|_{L^2_{s-1}}^2
      \le C_{T,\kappa}'\|u\|_{\mathcal V_s}^2 .
\]
Together with \eqref{ts:bound} this proves the reverse inclusion.
\end{proof}

\subsection{Conditional hypercontractivity}\label{sec:17-4}
The time semigroup fixes every function of the initial welding
by \eqref{ts:red}. Its gain of integrability is therefore a
conditional question. We show that the sharp exponents are those
of the Gaussian semigroup.

\passage{sub:17-4-1}
\label{gross:ch}

We use the conditional norm associated with the stationary path
law. Put $Q_s^{\rm p}=e^{-sN_T}$,
$\E_0=\E[\,\cdot\mid\mathcal F_0]$ and
$|F|_{p,0}=(\E_0|F|^p)^{1/p}$. For $s\ge0$ and
$1<p\le q<\infty$ denote by $C_{p,q}(s)$ the least deterministic
constant in
\[
 |Q_s^{\rm p} F|_{q,0}\le C_{p,q}(s)|F|_{p,0}\quad\text{almost surely}
\]
for all bounded $\mathcal F_T$-measurable $F$. Use $+\infty$ if none exists.

Write $D^{\rm p}$ for the separately closed time component.
The graph chain rule, first on path cylinders and then by closure,
makes its squared norm a Dirichlet form. Thus $Q_s^{\rm p}$ is Markov,
fixes constants and acts contractively on every $L^p$.
For $b$ bounded and $\mathcal F_0$-measurable,
\begin{equation}\label{gross:module}
 D^{\rm p}(bF)=bD^{\rm p}F,\qquad Q_s^{\rm p}(bF)=bQ_s^{\rm p} F .
\end{equation}
Indeed approximate $b$ by uniformly bounded initial cylinders
converging almost surely along a subsequence. This is possible by
$L^2$ density and smooth truncation. Their time derivative vanishes.
Approximate first $F$ in its graph for a fixed initial cylinder,
then pass to the limit by dominated convergence. The form identity
gives commutation with the resolvent and hence the semigroup.
Real multipliers suffice by linearity.

\passage{sub:17-4-2}

The upper estimate follows from conditional entropy. To prove
optimality we use the disjoint unit integrands $u_j$ of
Theorem~\ref{ts:spec}. Their integrals $Z_j=I_T(u_j)$ are
standard normal and independent of $\mathcal F_0$.

\begin{lemma}\label{gross:test}
For each $s\ge0$ and $\lambda,\mu\in\R$,
\[
 \lim_{j\to\infty}\E[e^{\mu Z_j}Q_s^{\rm p} e^{\lambda Z_j}]
 =\exp\big((\lambda^2+\mu^2)/2+e^{-s}\lambda\mu\big).
\]
\end{lemma}
\begin{proof}
For each normalized Hermite polynomial $h_n$ the spectral
concentration proved using \eqref{ts:approx} gives
$\|Q_s^{\rm p} h_n(Z_j)-e^{-ns}h_n(Z_j)\|_2\to0$.
In the basis $h_n(Z_j)$ the coefficients of $e^{\lambda Z_j}$
are $e^{\lambda^2/2}\lambda^n/\sqrt{n!}$. The squared tails tend
to zero uniformly in $j$. By $L^2$ contraction we may truncate
both exponentials, take the limit and then sum. The result is
\[
 e^{(\lambda^2+\mu^2)/2}
    \sum_{n\ge0}\frac{(e^{-s}\lambda\mu)^n}{n!}.
\]
\end{proof}

We now determine the optimal conditional constant.

\begin{theorem}\label{gross:main}
For $1<p\le q<\infty$ and $s\ge0$,
\[
 C_{p,q}(s)=
 \begin{cases}
  1,&q-1\le (p-1)e^{2s},\\
  +\infty,&q-1>(p-1)e^{2s}.
 \end{cases}
\]
In the first case the estimate extends to $F\in L^p(\mathcal F_T)$.
\end{theorem}
\begin{proof}
We use Gross's differential argument as presented in \cite{gross:GZ}.
Let $0<c\le F\le C$, $f_s=Q_s^{\rm p}F$, $r=r(s)=1+(p-1)e^{2s}$
and $m_s=\E_0 f_s^r$. On compact subintervals of $s>0$ the
map $s\mapsto f_s$ is continuously differentiable in $L^2$,
$f'_s=-N_T f_s$ and $c\le f_s\le C$. Differentiation in $L^1$
gives
\[
 m'_s=r'\E_0(f_s^r\log f_s)-r\E_0(f_s^{r-1}N_T f_s).
\]
In particular there are versions absolutely continuous in $s$
on such intervals, by integrating the $L^1$ derivative and using
Fubini. Testing the form against $b f_s^{r-1}$ in
\eqref{gross:module} gives
\[
 \E_0(f_s^{r-1}N_Tf_s)
   =\frac{4(r-1)}{r^2}\E_0\|D^{\rm p}(f_s^{r/2})\|_{[0,T]}^2 .
\]
Since $r'=2(r-1)$, the two identities and \eqref{pa6:lsineq}
give for almost every $(s,\omega)$
\[
 r^2m_s\frac{\dd}{\dd s}\log m_s^{1/r}
 =r'\operatorname{Ent}_0(f_s^r)
     -4(r-1)\E_0\|D^{\rm p}(f_s^{r/2})\|_{[0,T]}^2\le0 .
\]
Integrate from a positive time decreasing to zero. Since $F$ is
bounded above and below, strong continuity gives
$m_s\to\E_0F^p$ in $L^1$ as $s\downarrow0$. For each fixed
positive terminal time, choose a decreasing sequence of starting
times tending to zero along which this convergence holds almost
surely. The integrated inequality gives
$|Q_s^{\rm p}F|_{r(s),0}\le |F|_{p,0}$ almost surely.
For $q\le r(s)$ apply conditional Jensen. Positivity lets us
replace a general input by its absolute value. Approximate it by
$(|F|\wedge n)+1/n$ and use conditional Fatou along an almost
surely converging subsequence. Constants give equality.

Conversely let $q'=q/(q-1)$ and suppose the constant is finite.
Conditional H\"older and independence of $Z_j$ from $\mathcal F_0$
give, by positive truncation,
\[
 \E[e^{\mu Z_j}Q_s^{\rm p} e^{\lambda Z_j}]
 \le C_{p,q}(s)\exp\big((p\lambda^2+q'\mu^2)/2\big).
\]
Let $j\to\infty$ in Lemma~\ref{gross:test} and take
$\mu=(q-1)e^{-s}\lambda$. Then
\[
 2\log C_{p,q}(s)\ge
 \lambda^2\{(q-1)e^{-2s}-(p-1)\}.
\]
Let $|\lambda|\to\infty$.
\end{proof}

\subsection{Higher derivatives on the time cube}\label{sec:17-5}
Chronological differentiation projects after each scalar
derivative. We now retain all variables of the kernel, including
the part depending on future observations. The natural domain is
a full time cube. Conditioning at its latest time will separate
the part already observed from a future stochastic integral.

\passage{sub:17-5-1}
\label{allp:ch}

Put $H_{T,m}=\mathfrak H_T^{\otimes m}$, $H_{T,0}=\R$.
Work on the whole time cube with
Lebesgue measure, without symmetrization. Write $\|\cdot\|_p$
for the norm in $L^p(\Prob;H_{T,m})$ according to rank.
To differentiate a tensor we must also differentiate the frame
in each existing slot. On products of path cylinders and
deterministic time steps with finite spatial frequencies define
\begin{equation}\label{allp:conn}
 (G_{m,T} U)(r,\mathbf t)
 =D^{\rm p}_r U(\mathbf t)
 +\sum_{i=1}^m {\bf1}_{r<t_i}
              \Lambda_{r,t_i}^{(i)}U(\mathbf t).
\end{equation}
In $\Lambda_{r,t_i}^{(i)}$ the connection acts on fibre $i$ and
places the new direction first. Thus $G_{0,T}=D^{\rm p}$. We write
$D^{\rm p}_p$ for the separate scalar closure in $L^p$.

\begin{proposition}\label{allp:closed}
For $1<p<\infty$, $G_{m,T}$ is closable from $L^p(\Prob;H_{T,m})$
to $L^p(\Prob;H_{T,m+1})$. The closure commutes with simultaneous permutations of the old
slots and their times, and with bounded deterministic multipliers
of the old time variables. For $U$ in the
closed domain,
\[
 |U|_{H_{T,m}}\in\Dom D^{\rm p}_p,\qquad
 |D^{\rm p}_p |U|_{H_{T,m}}|_{\mathfrak H_T}\le |G_{m,T} U|_{H_{T,m+1}}
 \quad\Prob\text{-a.s.}
\]

\end{proposition}
\begin{proof}
Test the first term against a path cylinder times a deterministic
tensor step. Formula \eqref{pa6:core} gives an $L^{p/(p-1)}$
adjoint value. In each connection term move the action to the
test by skew symmetry, as in Lemma~\ref{hx:lift}. The bound for
the transposed term follows from Cauchy--Schwarz in $r$, finiteness
of $\Lambda e$ on fixed Fourier vectors and
\begin{equation}\label{allp:star}
 V_*=\sup_{0\le r\le t\le T}\|V_{r,t}\|_{\rm op}
 \ \in\bigcap_{1\le q<\infty} L^q(\Prob).
\end{equation}
Indeed $V_{r,t}=V_{0,r}^{-1}V_{0,t}$ and Lemma~\ref{dp:solve}
bounds both factors. Density proves closability.
Approximate bounded multipliers by uniformly bounded step
functions converging almost everywhere and use dominated
convergence in both graph components. Permutations follow
directly from \eqref{allp:conn}.

For a core tensor the contraction of each connection term with
$U$ vanishes by skew symmetry. For $\epsilon>0$ the chain rule gives
\[
 D^{\rm p}_p\big((|U|_{H_{T,m}}^2+\epsilon^2)^{1/2}-\epsilon\big)
   =\frac{\langle G_{m,T}U,U\rangle_{H_{T,m}}}
                {(|U|_{H_{T,m}}^2+\epsilon^2)^{1/2}},
\]
where the new slot is left free. The contracting factor has norm
at most one. Approximate in the graph and then let $\epsilon$
decrease to zero, using dominated convergence along almost
surely convergent subsequences.
\end{proof}

In what follows the operators $G_{m,T}$ are closed in $L^2$.

\begin{definition}\label{allp:successive}
Put $G_{m,T}^{[0]}=I$ and $G_{m,T}^{[k]}=G_{m+k-1,T}\cdots G_{m,T}$ on their
successive domains. For $k\ge1$ let
\[
 W_m^k=\Dom G_{m,T}^{[k]},\qquad
 \|U\|_{W_m^k}^2=\sum_{i=0}^k\|G_{m,T}^{[i]}U\|_2^2 .
\]
\end{definition}

Closedness at each step gives completeness, also with $L^p$
graph norms. This successive domain is defined without requiring
one sequence of cylinders to approximate every derivative at once.

\passage{sub:17-5-2}

Write $b=b(\mathbf t)=\max_i t_i$ with $b=0$ for $m=0$.
Stochastic integration in $s$ contracts the fibre indexed by $s$,
the first fibre of the integrand in $J_m$.
For $U\in L^2(\Prob;H_{T,m})$ put
\begin{align}
 U^{\circ}(\mathbf t)&=\E_b U(\mathbf t),&
 K(s,\mathbf t)&={\bf1}_{s>b}\sqrt2 R_s(U(\mathbf t)),
 \label{allp:AK}\\
 (J_mK)(\mathbf t)&=\int_b^T K(s,\mathbf t)\,\dd W_s,&
 U&=U^{\circ}+J_mK .\label{allp:split}
\end{align}
Here the latest integration slot comes first in the tensor.
As in Section~\ref{sec:16-3} we choose a predictable version
in $s$ with the other variables as parameters. The isometry
gives $\|U\|_2^2=\|U^{\circ}\|_2^2+\|K\|_2^2$.
We first check that this projection preserves one derivative.
The higher orders will follow from repeated differentiation
of the future integral.

Call a field $Y$ adapted at its latest time if $Y(\mathbf t)$ is
$\mathcal F_b$-measurable for almost every $\mathbf t$. On each
region where a particular time is latest, its version predictable
in that variable is obtained by conditional expectation at the
left ends of refining partitions. This follows first for a
fixed terminal variable by continuity of its conditional
martingale and then for fields by the contraction estimate.

\begin{lemma}\label{allp:cut}
The projection $U\mapsto U^{\circ}$ is contractive on $W_m^1$, and
\[
 (G_{m,T} U^{\circ})(r,\mathbf t)={\bf1}_{r<b}\E_b (G_{m,T} U)(r,\mathbf t).
\]
\end{lemma}
\begin{proof}
For a scalar core coefficient $F$ replace $\E_bF$ by
$\E_{b_n}F$ for simple lower dyadic approximations $b_n$ of $b$.
By Corollary~\ref{hx:stop} the scalar derivative of the approximant
is $\mathbf1_{r<b_n}\E_{b_n}D^{\rm p}_r F$. Convergence in the scalar
graph with parameters follows by martingale continuity and
dominated convergence in the time variables. For each fixed
$b_n$ value, approximate the bounded scalar graph variable
by uniformly bounded path cylinders in that graph. Compose
core approximations with a smooth bounded function fixing its range,
using polynomial approximation with first derivatives on compact
intervals. The connection terms then converge by \eqref{allp:star}.
Each $\Lambda_{r,t_i}$ used is measurable at $b$ and is absent
for $r>b$. Thus conditioning gives the stated formula.
Conditional Jensen and graph closure finish the proof.
\end{proof}

The connection in the integration slot $s$ is initially defined
only on predictable fields. To add the other connection terms,
use the graph of $\nabla^{\rm p}$ in $s$ with parameters
$\mathbf t$, extending its derivative by zero after $s$.
Let $K$ be predictable in $s$, supported on $s>b$, with finitely
many spatial frequencies in the old slots indexed by $\mathbf t$.
Assume its squared predictable graph norm is integrable over
$\mathbf t$.

\begin{lemma}\label{allp:pass}
If $K\in L^4(\Prob;H_{T,m+1})$, then $K\in W_{m+1}^1$ and
\begin{equation}\label{allp:k}
 G_{m+1,T}K=\nabla^{\rm p}_{r;s}K+
       \sum_i{\bf1}_{r<t_i}\Lambda_{r,t_i}^{(i)}K .
\end{equation}
\end{lemma}
\begin{proof}
Approximate in the predictable graph by finite sums of its
defining steps with simple deterministic parameter factors.
Project the old slots first onto the fixed finite span containing
the values of $K$ there. This projection commutes with the
predictable derivative in the $s$ slot and contracts both norms.
The support condition is preserved by bounded multiplication
by $\mathbf1_{s>b}$, first for rectangle approximations, then by
dominated convergence.

We also need convergence in $L^4(\Prob;H_{T,m+1})$ to multiply
by the transport. At each $(s,\mathbf t)$ use the radial cutoff
$\Phi_R(y)=\chi(|y|^2/R^2)y$ with $\chi$ smooth, one on $[0,1]$
and zero on $[4,\infty)$. Its differential is uniformly bounded and
\[
 \nabla^{\rm p}_{r;s}\Phi_R(K)
     =\Phi_R'(K)\nabla^{\rm p}_{r;s}K
\]
by skew symmetry in the $s$ slot. For steps this follows by
the ordinary chain rule on a common refinement with finitely
many coefficients. Smooth functions of bounded past cylinders
are admissible by polynomial approximation with first derivatives.
For fixed $R$ the bounded differential gives graph convergence.
For any two truncated approximants $A_1,A_2$,
\[
 \E\|A_1-A_2\|_{H_{T,m+1}}^4
 \le16R^2\|\chi\|_\infty^2 T^{m+1}
      \E\|A_1-A_2\|_{H_{T,m+1}}^2 .
\]
Thus convergence holds in $L^4(\Prob;H_{T,m+1})$.
Remove the cutoff by dominated convergence in both norms and
take a diagonal sequence.

On these steps the identity is \eqref{allp:conn}, since the
coefficient derivative vanishes after the starting time of the
step. Each old-slot term is bounded in $L^2$ by
$C\|V_*\|_4\|K\|_4$ with $C$ depending on the
fixed old frequencies. Closedness gives \eqref{allp:k}.
\end{proof}

\passage{sub:17-5-3}

Differentiation of the integral in \eqref{allp:split} produces
a boundary term and another future integral. Write
$K^\flat(r,\mathbf t)=K(r,\mathbf t)$ with the integration slot
now the derivative slot. Let $\sigma$ interchange the first two
slots of $G_{m+1,T}K$, including their times.

\begin{proposition}\label{allp:one}
If $U\in W_m^1$, then $U^{\circ}\in W_m^1$, $K\in W_{m+1}^1$ and
\begin{equation}\label{allp:oneform}
 G_{m,T} U=G_{m,T} U^{\circ}+K^\flat+J_{m+1}(\sigma G_{m+1,T}K).
\end{equation}
Conversely, $K\in W_{m+1}^1$ predictable in $s$ and supported
on $s>b$ implies $J_mK\in W_m^1$ with \eqref{allp:oneform}
and $U^{\circ}=0$.
\end{proposition}
\begin{proof}
\emph{Differentiation.}
On core fields apply Theorem~\ref{hx:comm} to the scalar
coefficients, with $\mathbf t$ as parameter. The representing
integrand restricted to $s>b$ lies in the predictable graph.
It is in $L^4(\Prob;H_{T,m+1})$ by the Hilbert space martingale
inequalities. Lemma~\ref{allp:pass} therefore applies.
Subtract the derivative of the conditional expectation in
Corollary~\ref{hx:stop}. For the scalar derivative this leaves
\[
 D^{\rm p}_r(U-U^{\circ})(\mathbf t)
    =K(r,\mathbf t)
      +\int_{b\vee r}^T\nabla^{\rm p}_{r;s}K(s,\mathbf t)\,\dd W_s .
\]
For $r<t_i$ the corresponding connection multiplier is
$\mathcal F_b$-measurable, so it passes inside the future
integral, first with its norm truncated and then in $L^2$
by \eqref{allp:star}. This proves \eqref{allp:oneform}.

\emph{Orthogonality.}
The first two terms are adapted at the latest of $(r,\mathbf t)$
and have disjoint supports $r<b$ and $r>b$. The last term has
conditional mean zero there. Lemma~\ref{allp:cut} applied to $K$
ensures that $G_{m+1,T}K$ vanishes for $r>s$ and remains
predictable in $s$ with parameters. The isometry gives
\[
 \|G_{m,T}U\|_2^2=\|G_{m,T} U^{\circ}\|_2^2+\|K\|_2^2+\|G_{m+1,T}K\|_2^2 .
\]
Apply this also to differences and pass to the full graph.

\emph{The converse.}
Approximate $K$ in $W_{m+1}^1$ by core
fields conditioned at their latest time and restricted to $s>b$,
using Lemma~\ref{allp:cut}. These are sums of fields
$a(s,\mathbf t)\E_s F$ times fixed finite tensors, with bounded
deterministic $a$ supported on $s>b$ and bounded core $F$.
To put them in the predictable graph in $s$, approximate
$\E_s F$ on a time cell $(c,d]$ by $\E_c F$. By
Corollary~\ref{hx:stop} the latter has bounded cylinder approximants
in the time graph on $[0,c]$, using a smooth truncation fixing
its range. The scalar derivatives converge as in
Lemma~\ref{allp:cut}, and the connection in the $s$ slot converges
by \eqref{allp:star}. The bounded deterministic multiplier passes
by rectangle approximation.
Their integrals $J_mK$ have finite old modes and scalar
coefficients in the time derivative graph with parameters by
Theorem~\ref{hx:comm}. They also belong to $L^4(\Prob;H_{T,m})$ by the
martingale inequalities. The radial approximation in the proof
of Lemma~\ref{allp:pass}, now with the scalar graph acting
componentwise, puts them in $W_m^1$. The preceding computation
gives \eqref{allp:oneform} for the integrals of the approximants
$K_n$. For $L=K_n-K_j$, orthogonality gives
\[
 \|G_{m,T}J_m L\|_2^2=\|L\|_2^2+\|G_{m+1,T}L\|_2^2 .
\]
Thus $(J_mK_n)$ is Cauchy in $W_m^1$. The isometry identifies
its limit with $J_mK$ and gives the asserted formula.
\end{proof}

For a field $U$ of rank $m$, let $U^\circ,K$ be the
conditional field and the integrand of \eqref{allp:AK}.
We keep the order of all tensor factors.

\begin{theorem}\label{allp:main}
For $U\in L^2(\Prob;H_{T,m})$, $m\ge0$ and $k\ge1$,
\begin{align}
 U\in W_m^k
 &\quad\Longleftrightarrow\quad U^{\circ}\in W_m^k,\quad K\in W_{m+1}^k ,
 \label{allp:equiv}\\
 \|G_{m,T}^{[k]}U\|_2^2
 &=\|G_{m,T}^{[k]}U^{\circ}\|_2^2
   +k\|G_{m+1,T}^{[k-1]}K\|_2^2+\|G_{m+1,T}^{[k]}K\|_2^2 .
 \label{allp:norm}
\end{align}
\end{theorem}
\begin{proof}
Proposition~\ref{allp:one} proves the assertions at $k=1$.
Assume them at order $k$ for all ranks. For $U\in W_m^1$,
in the decomposition \eqref{allp:oneform} the conditional
field is $G_{m,T} U^{\circ}+K^\flat$, and the integrand is
$\sigma G_{m+1,T}K$. The indicators of $r<b$ and $r>b$
and the permutation preserve each graph, since their actions
commute with every subsequent differentiation. Thus
\begin{align*}
 G_{m,T}U\in W_{m+1}^k
 &\iff G_{m,T}U^{\circ},\ K^\flat\in W_{m+1}^k,\quad
               G_{m+1,T}K\in W_{m+2}^k\\
 &\iff U^{\circ}\in W_m^{k+1},\quad K\in W_{m+1}^{k+1}.
\end{align*}
For general $U$ the reverse implication first uses the converse
at order one. By disjointness of the first two supports and the
induction hypothesis,
\begin{align*}
 \|G_{m,T}^{[k+1]}U\|_2^2
 &=\|G_{m,T}^{[k+1]}U^{\circ}\|_2^2+\|G_{m+1,T}^{[k]}K\|_2^2\\
 &\quad+k\|G_{m+1,T}^{[k]}K\|_2^2+\|G_{m+1,T}^{[k+1]}K\|_2^2 .
\end{align*}
This proves both assertions.
\end{proof}

For $F\in\Dom D^{\rm p}$ put $u=\sqrt2 RF$ and extend
$C_2F$ by zero outside $r<t$. Then $u$ is predictable and
$G_{1,T}u=\nabla^{\rm p}u=C_2F$ by step approximation. All initial variables in
$L^2$ have zero time derivative.
Consequently
\begin{align}
 F\in W_0^2&\iff C_2F\in W_2^1,\notag\\
 \|G_{1,T}D^{\rm p}F\|_2^2&=2\|C_2F\|_2^2+\|G_{2,T} C_2F\|_2^2 .
 \label{allp:hess}
\end{align}
The last term differentiates both slots of the chronological
tensor. In particular, on a linear noise integral its tensor
contains $V_{r,t}$ by \eqref{hx:connection}. Higher scalar
regularity therefore calls for estimates on derivatives of the
transport itself.

\subsection{Fractional regularity on higher noise chaoses}\label{sec:17-6}
For one deterministic integrand Theorem~\ref{ts:frac} gives
the weight $1+tn^2$. For several variables we can add the costs
$t_i n_i^2$. This gives the exact fractional domain on separated
time intervals. When two adjacent times approach each other, the
connection terms can cancel, and the same weight gives only a
sufficient condition.

\passage{sub:17-6-1}
\label{allp:chaos}

Let $m\ge1$ and take deterministic kernels $f$ on $\Delta_m(T)$
in the convention of Section~\ref{sec:16-3}. Work in the
complexification with Hermitian pairings linear in the first
variable. For the normalized modes $u_n=l_n/\sqrt{\omega_n}$
of Section~\ref{sec:17-3}, write $\widehat f_{\mathbf n}(\mathbf t)$ for
the tensor coefficients, $|n_i|\ge2$. The proof will estimate
the last frequency first and then proceed backwards. For
$1\le j\le m$ put
\[
 w_j=1+\sum_{i=j}^m t_i n_i^2,\qquad
 \|f\|_{j,a}^2=\int_{\Delta_m(T)}\sum_{\mathbf n}
                 w_j^a |\widehat f_{\mathbf n}(\mathbf t)|^2\,\dd\mathbf t .
\]
Write $L^2_{j,a}$ for the weighted array space and set $w_{m+1}=1$.
For $0<\eta<1$ let
\[
 S_\eta=\{\mathbf t\in\Delta_m(T):t_{i-1}\le(1-\eta)t_i,\
                        1\le i\le m\},\qquad t_0=0 .
\]
Let $f$ be square integrable and put $F=I_m^\uparrow(f)$. In
the following estimates a graph norm is infinite off its domain.

Testing a single frequency shifts it by an index of the
connection. We need control of this shift also for negative
weights, because the tests will act by duality.
Let $A_H$ denote the spatial multiplier $A_Hu_n=|n|u_n$.
For a full input index $p$ and horizontal $n,p+n$ let
$\Xi_{u_p}u_n=\xi(p,n)u_{p+n}$. Extend the normalized
modes to the low indices in the $p$ slot.
The image under $\Lambda$ is the sum over $p$ with first factor
$\overline{u_p}$ and second factor $\xi(p,n)u_{p+n}$.

\begin{lemma}\label{allp:weighted}
For $A\ge1$, $t>0$ and $-1\le a\le0$,
\[
 \sum_{p:\,|p+n|\ge2}(A+t(p+n)^2)^a|\xi(p,n)|^2
       \le C n^2(A+tn^2)^a .
\]
\end{lemma}
\begin{proof}
For $|p+n|\ge |n|/4$ use \eqref{hx:frequency}.
Otherwise put $q=p+n$. Skew symmetry in the real frame yields
$|\xi(p,n)|=|\xi(-p,q)|$. Since $|p|>2|q|$,
the large input estimate in the proof of
Proposition~\ref{hx:noise} gives
$|\xi(-p,q)|\le C |q|^{3/2}/|n|^2$ after normalization.
Since $|q|<|n|/4$ and $-1\le a\le0$,
\[
 \frac{(A+tq^2)^a}{(A+tn^2)^a}\le\frac{n^2}{q^2}.
\]
Thus after division by $(A+tn^2)^a$ this part of the sum costs
at most $C|n|^{-2}\sum_{|q|<|n|/4}|q|\le C$.
\end{proof}

\passage{sub:17-6-2}

We first isolate the correction contributed by each time slot.
For $1\le j\le m$ integrate $f$ in $t_1,\ldots,t_{j-1}$ and
write $Y_j$ for the resulting tensor with parameters
$t_j,\ldots,t_m$. Apply $\mathbf1_{r<t_j}\Lambda_{r,t_j}$ in
slot $j$ of $Y_j$ and integrate the remaining $m-j+1$ slots in
increasing time order against $W$. Denote the result by $L_j f(r)$.
The direction at $r$ is left free. For finite spatial modes,
\begin{equation}\label{allp:diff}
 D^{\rm p}I_m^\uparrow(f)=D^W I_m^\uparrow(f)+\sum_{j=1}^m L_jf .
\end{equation}
Indeed on strictly ordered rectangles the integral is a product
of Gaussian increments on simple tensors. Use \eqref{hx:dW} and the product rule
by polynomial truncation, justified by \eqref{allp:star} and the
martingale inequalities at all finite exponents. For
a deterministic rectangle with disjoint ordered intervals
$I_i=(a_i,b_i]$ and finite vectors $v_i$, put
$Z_i=W_{b_i}(v_i)-W_{a_i}(v_i)$. Directly,
\[
 D^{\rm p}_r\prod_i Z_i
 =\sum_{j=1}^m\Big(\prod_{i\ne j}Z_i\Big)
   \left(\mathbf1_{I_j}(r)v_j+
     \int_{I_j}\mathbf1_{r<t}\Lambda_{r,t}v_j\,\dd W_t\right).
\]
The terms using
the first summand of \eqref{hx:dW} give $D^W$. In the correction
at $t_j$ pull the earlier increments inside and integrate the later
ones in order. The isometry and Cauchy--Schwarz give
\begin{equation}\label{allp:Lj}
 \|L_j f\|_2^2\le C_{m,T,\kappa}
 \int_{\Delta_m(T)}\sum_{\mathbf n} t_j n_j^2
                              |\widehat f_{\mathbf n}|^2\,\dd\mathbf t .
\end{equation}
Indeed for fixed $t_j,\ldots,t_m$,
\[
 \E\|V_*\Lambda Y_j\|^2
 \le\|V_*\|_4^2\|\Lambda Y_j\|_4^2
 \le C_m\|V_*\|_4^2\|\Lambda Y_j\|_2^2 .
\]
Here the scalar $V_*$ multiplies the tensor. The last inequality
follows by successive Hilbert space martingale inequalities and
Minkowski for deterministic kernels. In fact each integration
of a Hilbert-valued process $Z$ satisfies
$\|\int Z_t\,\dd W_t\|_4^2\le C\int\|Z_t\|_4^2\,\dd t$.
Iteration through the $j-1$ integrations leaves the squared
deterministic kernel norm, equal by isometry to
$\|\Lambda Y_j\|_2^2$. Apply \eqref{hx:frequency}
and integrate over $r<t_j$. Since $\|D^W I_m^\uparrow(f)\|_2^2
=m\|f\|_2^2$ by the isometry on the $m$ disjoint positions
of $r$, approximation proves \eqref{allp:diff}.

To detect slot $i$ place a test time $r$ just before $t_i$.
Separation ensures that $r$ lies after every preceding time.
Fix $0<\epsilon\le\eta$ to be chosen small, and put
$h_i=\epsilon t_i$, $p_n=2\operatorname{sgn}(n)$ and
$q_n=n+p_n$. For a finite array $g$ supported on $S_\eta$,
define $B_i g(r,\mathbf t)$ by replacing $u_{n_i}$ in each
basis tensor by $u_{q_{n_i}}$, adjoining the free factor
$u_{-p_{n_i}}$ at $r$ and multiplying by
\[
 h_i^{-1/2}\mathbf1_{\{t_i-h_i<r<t_i\}} .
\]
Thus $t_{i-1}<r<t_i$. Put $K_i g(r)=I_m^\uparrow(B_i g(r,\cdot))$.
This is an isometry on the unweighted space.

\begin{lemma}\label{allp:dual}
For each of the test kernels $g$ just defined,
\[
 K_i g\in\Dom\delta^{\rm p},\qquad
 \|\delta^{\rm p}K_i g\|_2\le C_{m,T,\kappa}\|g\|_{i,1}.
\]
\end{lemma}
\begin{proof}
\emph{Polynomial multipliers.}
Consider a finite spatial array $B(r,\mathbf t)$ supported on
$t_{i-1}<r<t_i$, with free direction in the complexification
of the real frequency-two plane. Approximate by strictly ordered
rectangles including $r$. We first extend \eqref{pa6:prod} to
the products of increments that occur on these rectangles.
For a deterministic step $u$ and a product $G$ of finitely many
normalized or unnormalized noise increments on finite modes, let
$G_R$ be a smooth cutoff of the polynomial in those increments.
Use the separate chain rule of Proposition~\ref{pa6:chain}. By \eqref{hx:dW},
\eqref{allp:star} and the martingale moment inequalities,
$G_R\to G$ in $L^4$ and
$D^{\rm p}G_R\to D^{\rm p}G$ in $L^2(\Prob;\mathfrak H_T)$.
For a bounded path cylinder $F$ test $D^{\rm p}(F G_R)$ against
$u$ and use $\delta^{\rm p}u=I_T(u)$. Passing to the limit gives
\[
 \delta^{\rm p}(Gu)=G I_T(u)-\langle D^{\rm p}G,u\rangle_{\mathfrak H_T}
\]
by the defining core, first for real inputs and then by complex
linearity with the bilinear extension of this contraction.

\emph{The cost of insertion.}
Apply this identity and \eqref{allp:diff} on a rectangle to the
product of the $m$ increments times the free step. The noise derivative paired
with that step vanishes by disjoint time supports. The product
with the new increment gives the ordered integral with $r$
inserted at position $i$, of norm $\|B\|_2$. In the remaining
terms $j\ge i$ the correction is the integral in $r$ of
$L_j$ applied to the coefficients of $B(r,\cdot)$ with the
free direction contracted against its derivative slot.
After stochastic Fubini the integral in $r$ is inside the last
$m-j+1$ stochastic integrals. The free slot is in a fixed
two-dimensional space, so contraction against the derivative
slot has norm at most $\sqrt2$ by Cauchy--Schwarz on its two
coordinates. Cauchy--Schwarz on $r<t_j$ costs
$t_j$ in squared norm. As in \eqref{allp:Lj}, the isometry
and the fourth moment estimate bound each resulting squared norm by
\[
 C_{m,T,\kappa}\int\sum_{\mathbf n} t_j n_j^2
             |B_{\mathbf n}(r,\mathbf t)|^2\,\dd r\,\dd\mathbf t ,
\]
with the free slot norm included. These bounds justify Fubini
by step approximation and extend the divergence identity by
closedness. Apply it to $B_i g$, using $|q_n|\le2|n|$.
\end{proof}

Let $P_\eta$ denote restriction to $S_\eta$.
Define $J_i^{\rm test}$ by $\langle J_i^{\rm test} F,g\rangle=\langle D^{\rm p} F,K_i g\rangle$
on the form domain, with range on $S_\eta$. By the isometry and
Lemma~\ref{allp:dual}, $J_i^{\rm test}$ maps the form domain into unweighted
$L^2$ and extends from scalar $L^2$ into $P_\eta L^2_{i,-1}$.
Interpolating these two bounds by the spectral theorem and
the weighted $L^2$ formula gives
\begin{equation}\label{allp:interp}
 \|J_i^{\rm test} F\|_{i,s-1}\le C\|(I+N_T)^{s/2}F\|_2 .
\end{equation}

We now compute the action of $J_i^{\rm test}$ on order $m$. For finite
arrays supported on $S_\eta$ define
\[
 \langle M_{ij}f,g\rangle=\langle L_j f,K_i g\rangle .
\]
The $D^W$ term in \eqref{allp:diff} has order $m-1$ and is
orthogonal to $K_i g$. For $j<i$, pairing the last $m-j+1$
integrals by isometry would require both $r<t_j$ and $r>t_{i-1}$.
Both time requirements concern the same $t_j$ after the
isometry, and on the test simplex $t_j\le t_{i-1}$ for $j<i$.
Consequently
\[
 M_{ij}=0\quad(j<i),\qquad J_i^{\rm test}F=\sum_{j=i}^m M_{ij}f .
\]
It remains to estimate this triangular system and invert its
diagonal terms.

Define the diagonal multiplier $D_i^0$ by
$(D_i^0 f)_{\mathbf n}=\sqrt{2h_i}\,\xi(p_{n_i},n_i)\widehat f_{\mathbf n}$.

\begin{lemma}\label{allp:tri}
For $-1\le a\le0$ and $i\le j$,
\[
 \|M_{ij}f\|_{i,a}\le C\|\sqrt{t_j}\,|n_j|f\|_{j,a}.
\]
There is a function $\alpha(\epsilon)\to0$ as $\epsilon\downarrow0$
such that
\begin{equation}\label{allp:diag}
 \|(M_{ii}-D_i^0)f\|_{i,a}
 \le \sqrt\epsilon\,\alpha(\epsilon)
       \|\sqrt{t_i}\,|n_i|f\|_{i,a}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Weighted bound.}
After the isometry in the last $m-j+1$ variables, the remaining
pairing integrates
\[
 \E\langle\sqrt2\mathbf1_{r<t_j}
      (P_H V_{r,t_j}\otimes I)\Lambda Y_j,\,
       I_{j-1}^\uparrow(B_i g(r,\cdot))\rangle
\]
in $r,t_j,\ldots,t_m$, keeping the last variables as parameters
in the earlier integral. Distribute weights $w_j^{a/2}$ and
$w_j^{-a/2}$ between the two factors in these last variables.
In the second factor $q_n$ is comparable to $n$, so its
weighted norm is bounded by $C\|g\|_{j,-a}\le C\|g\|_{i,-a}$
by isometry. In the first factor the weight commutes with the
transport on the free slot. The fourth moment argument in
\eqref{allp:Lj}, now with Lemma~\ref{allp:weighted} at
$A=w_{j+1}$, applies to the first factor. For any finite
$v=\sum_n\widehat v_n u_n$, orthogonality of the free modes and
of the distinct outputs at each fixed $p$ gives
\[
 \begin{aligned}
 \|(I\otimes(A+t_j A_H^2)^{a/2})\Lambda v\|^2
 &=\sum_n|\widehat v_n|^2
     \sum_{p:\,|p+n|\ge2}(A+t_j(p+n)^2)^a|\xi(p,n)|^2\\
 &\le C\sum_n n^2(A+t_j n^2)^a|\widehat v_n|^2 .
 \end{aligned}
\]
Apply this at fixed later frequencies.
The $r$ integral contributes $t_j$. In particular
\[
 |\langle M_{ij}f,g\rangle|
 \le C\|\sqrt{t_j}\,|n_j|f\|_{j,a}\,\|g\|_{i,-a},
\]
which is the first bound by duality.

\emph{Diagonal approximation.}
For $j=i$, replacing $V_{r,t_i}$ by $I$ gives precisely
$D_i^0$ after the earlier isometry. The free frequency fixes
$p=p_{n_i}$ on each test coefficient, and matching the shifted
output fixes the input frequency. Integrating $h_i^{-1/2}$
over the testing interval gives $\sqrt{h_i}$. For the error
the transport in the first factor can be projected onto the
frequency-two plane in the free slot. Denote the projection by
$P_2$. Then
\[
 \left\|\sup_{0\le r\le t\le T,\ t-r\le\epsilon T}
       \|P_2(V_{r,t}-I)\|_{\rm op}\right\|_4\longrightarrow0 .
\]
Indeed $V_{r,t}=V_{0,r}^{-1}V_{0,t}$ and
$V_{0,t}=K_{0,t}U_{0,t}$, with $K_{0,t}^{\pm1}$ norm continuous
and $U_{0,t}$ and its adjoint strongly continuous. Thus the
adjoints of $V_{r,t}$ are jointly strongly continuous. Since
$P_2$ has finite rank this gives operator norm convergence for
the projection, and \eqref{allp:star} gives $L^4$ convergence.
The interval for $r$ now has length $h_i=\epsilon t_i$ at each
fixed $t_i$. Repeating the preceding bound with $h_i$ in place
of $t_i$ in the squared norm proves \eqref{allp:diag}.
\end{proof}

Return to $F=I_m^\uparrow(f)$ with deterministic square
integrable $f$ on $\Delta_m(T)$. The weight of interest is
$w_1=1+\sum_{i=1}^m t_i n_i^2$.

\begin{theorem}\label{allp:frac}
For $0\le s\le1$,
\begin{align}
 \|(I+N_T)^{s/2}F\|_2&\le C_{m,s,T,\kappa}\|f\|_{1,s},
                                                    \label{allp:upper}\\
 \|(I+N_T)^{s/2}F\|_2&\asymp_{m,s,T,\kappa,\eta}\|f\|_{1,s}
                       \quad(f=0\text{ off }S_\eta). \label{allp:both}
\end{align}

\end{theorem}
\begin{proof}
For general kernels, \eqref{allp:diff}--\eqref{allp:Lj} and
closure prove \eqref{allp:upper} at $s=1$. Interpolate with the
isometry at $s=0$.

For the reverse estimate assume $f=0$ off $S_\eta$.
Write $x_i$ for the array with coefficients
$\sqrt{t_i}|n_i|\widehat f_{\mathbf n}(\mathbf t)$.
By \eqref{tr6:matrix},
\[
 |\xi(p_n,n)|=(|n|+4)\sqrt{\omega_n/(\omega_2\omega_{q_n})}
      \asymp |n|.
\]
Thus $M_{ii} f=\sqrt\epsilon\, B_i^0 x_i$ where, by
\eqref{allp:diag}, $B_i^0$ differs from multiplication by
$\sqrt2\,\xi(p_{n_i},n_i)/|n_i|$ by at most
$\alpha(\epsilon)$ in operator norm on $P_\eta L^2_{i,a}$.
For $j>i$, Lemma~\ref{allp:tri} likewise factors $M_{ij}f$
through $x_j$ as a bounded map from $P_\eta L^2_{j,a}$ to
$P_\eta L^2_{i,a}$. These factorizations first hold on arrays away
from $t_1=0$, for which the ranges of the maps $f\mapsto x_j$
are dense. Since the diagonal multipliers are uniformly bounded
away from zero, choose $\epsilon\le\eta$ small enough for the
Neumann series for $(B_i^0)^{-1}$ to converge at $a=-1$ and
$a=s-1$ for every $i$. The two inverses agree on the smaller
space by convergence of the same partial sums. Explicitly, if
$A_i^0$ is the indicated multiplication operator, then
\[
 (B_i^0)^{-1}
 =\sum_{l\ge0}\big[-(A_i^0)^{-1}(B_i^0-A_i^0)\big]^l (A_i^0)^{-1}.
\]
Both realizations of $B_i^0$ agree on the smaller space by
approximation with finite arrays away from $t_1=0$.

For arbitrary $f\in L^2$ supported on $S_\eta$,
\[
 J_i^{\rm test} F=\sqrt\epsilon\, B_i^0 x_i+\sum_{j>i} M_{ij} f
                 \quad\text{in }P_\eta L^2_{i,-1}
\]
by approximation, since $\|x_i\|_{i,-1}\le\|f\|_2$.
If $F\in\Dom (I+N_T)^{s/2}$, \eqref{allp:interp} places
$J_m^{\rm test}F$ in $P_\eta L^2_{m,s-1}$. Invert the last equation and
proceed in descending order. This gives
\[
 \|x_i\|_{i,s-1}\le C\left(\|(I+N_T)^{s/2}F\|_2+
                      \sum_{j>i}\|x_j\|_{j,s-1}\right).
\]
Since $w_i\le w_1$ and $s\le1$,
\[
 w_1^s=w_1^{s-1}\Big(1+\sum_i t_i n_i^2\Big)
 \le 1+\sum_i t_i n_i^2 w_i^{s-1}.
\]
Hence $\|f\|_{1,s}^2\le\|f\|_2^2+\sum_i\|x_i\|_{i,s-1}^2$,
which proves \eqref{allp:both}.
\end{proof}

\passage{sub:17-6-3}

Why is time separation needed? For two nearby integration times
the two connection terms use almost the same transport. On a
suitable rank-two tensor their sum becomes a commutator with a
frequency projection. Only frequencies crossing the boundary
of the band contribute.

Let $P_N$ project onto frequencies $N\le|n|<2N$ in $H$, $N\ge4$.
In the real orthonormal frame put
\[
 b_N=(2N)^{-1/2}\sum_{e_j\in\operatorname{Ran}P_N} e_j\otimes e_j,
 \qquad
 B_N=\Lambda^{(1)}b_N+\Lambda^{(2)}b_N ,
\]
where both new full slots are placed first.

\begin{lemma}\label{allp:diagcancel}
For $N\ge4$, $\|b_N\|=1$ and $\|B_N\|^2\le C N$.
\end{lemma}
\begin{proof}
In the original two slots identify $b_N$ with $P_N/\sqrt{2N}$.
By skew symmetry, for the full real frame $v_p$,
\[
 2N\|B_N\|^2=\sum_p\|[P_H\Xi_{v_p}|_H,P_N]\|_{\rm HS}^2
   =2\sum_{N\le|n|<2N}\ \sum_{\substack{|p+n|\ge2\\
                           |p+n|\notin[N,2N)}}|\xi(p,n)|^2 .
\]
In the complex sum, for $|p|\le N/2$ at most $4|p|$ indices
$n$ cross a band boundary, and
$|\xi(p,n)|^2\le C N^2/\omega_p$ by \eqref{tr6:matrix}.
Their total contribution is at most
$C N^2\sum_p |p|/\omega_p\le C' N^2$. For
$N/2<|p|\le 2|n|$, Proposition~\ref{hx:noise} gives
$|\xi(p,n)|^2\le C/N$. For $|p|>2|n|$ the sum in $p$ is
bounded uniformly in $n$ by the same proposition.
The intermediate region contains $O(N^2)$ pairs, and the
last region contributes $O(1)$ for each of the $2N$ choices of
$n$. These two regions therefore contribute $O(N)$ together.
Dividing by
$2N$ proves the bound. The normalization gives $\|b_N\|=1$.
\end{proof}

The preceding bound is one power of $N$ smaller than the
separate squared norms of the two terms, by \eqref{hx:frequency}.
We use this difference to test the necessity of the weight $w_1$.

\begin{theorem}\label{allp:near}
On the full simplex, for $m\ge2$ and $0<s\le1$,
\[
 \{f:\|f\|_{1,s}<\infty\}\ \subsetneq\
 \{f\in L^2(\Delta_m(T);H^{\otimes m}):
            I_m^\uparrow(f)\in\Dom N_T^{s/2}\}.
\]
\end{theorem}
\begin{proof}
\emph{Two adjacent intervals.}
Fix $0<a<T/2$ and take $I=(a,a+h]$, $J=(a+h,a+2h]$
inside $(0,T/2)$. Let
\[
 g_{N,h}(t_1,t_2)=h^{-1}\mathbf1_I(t_1)\mathbf1_J(t_2)b_N,
 \qquad F_{N,h}=I_2^\uparrow(g_{N,h}).
\]
For fixed $N$, in the two corrections of \eqref{allp:diff}
replace $\mathbf1_{r<t_j}P_H V_{r,t_j}$ by
$\mathbf1_{r<a}P_H V_{r,a}$. The resulting error tends to zero
in $L^2(\Prob;\mathfrak H_T)$ as $h\downarrow0$.
Indeed on each fixed mode $e$ of the band the normalized
increment over $L=I,J$ has correction
\[
 h^{-1/2}\int_L\mathbf1_{r<t}\Lambda_{r,t}e\,\dd W_t .
\]
For $r<a$ the change costs $o(1)$ in $L^4(\Prob;\mathfrak H_T)$
by the Hilbert space martingale inequality and
\[
 \sup_{r\le a,\ a\le t\le a+2h}
 \|((V_{r,t}-V_{r,a})\otimes I)\Lambda e\|\longrightarrow0
 \quad\text{in }L^4
\]
by strong continuity, finite tensor approximation and
\eqref{allp:star}. For $r\ge a$ the support has length at most
$2h$, at cost $O_e(\sqrt h)$ in the same norm. Multiply by
the other standardized increment using H\"older and sum over
the fixed band.

For $r<a$ both modified terms now use the same transport.
Conditioning on $\mathcal F_a$, the standardized increments
are independent standard Gaussian families. The squared norm of
the sum of the modified terms is therefore
\[
 2\E\int_0^a\|(P_HV_{r,a}\otimes I\otimes I)B_N\|^2\,\dd r
 \le C_{T,\kappa}N .
\]
For each fixed $N$, choose $0<h_N<1/N$ sufficiently small
that the error before the replacement has norm at most one
and $a+2h_N<T/2$. The choice may be made decreasing. No
continuity estimate uniform in the spatial band is needed. Since $\|F_{N,h}\|_2=1$ and
$\|D^W F_{N,h}\|_2^2=2$, the squared form norm is $O(N)$.

\emph{Extension to higher orders.}
For $m>2$ append $m-2$ fixed unit modes on disjoint ordered
intervals in $(T/2,T)$, with normalized indicator functions.
The product $Z$ of these later increments is independent of
$\mathcal F_{T/2}$. The derivative of $F_{N,h_N}$ is measurable
there by Corollary~\ref{hx:stop}. Thus
$\|Z D^{\rm p}F_{N,h_N}\|_2=\|D^{\rm p}F_{N,h_N}\|_2$ and
$\|F_{N,h_N}D^{\rm p}Z\|_2\le C_m\|D^{\rm p}Z\|_4$ by the
fourth moment estimate. The product rule follows by truncation
as in \eqref{allp:diff}.

Denote the resulting kernels at any fixed order by $g_N$.
Spectral H\"older and the frequency supports give
\[
 \|(I+N_T)^{s/2} I_m^\uparrow(g_N)\|_2\le C N^{s/2},
 \qquad \|g_N\|_{1,s}\ge c N^s .
\]
For $N=2^l$, $l\ge2$, put $f=\sum_N N^{-3s/4}g_N$. Then
\[
 \sum_N N^{-3s/4}\|(I+N_T)^{s/2}I_m^\uparrow(g_N)\|_2
       \le C\sum_N N^{-s/4}<\infty ,
 \qquad
 \|f\|_{1,s}^2\ge c^2\sum_N N^{s/2}=\infty .
\]
The first series gives absolute convergence in the fractional
graph. In the second estimate the bands are disjoint in the
first two slots. Thus $f$ gives the strict inclusion.
\end{proof}

The cancellation above concerns the domain of a derivative.
For the adjoint, the useful decomposition separates what is
known at time $t$ from the stochastic integral over $(t,T]$.
We use it next to integrate processes that depend on the future.
\section{Anticipating integrals}\label{ch:18}

Let $e$ be a fixed vector of $H$ and $G$ a bounded path
cylinder. The process $U_r=G e$ need not be predictable. Testing
the derivative of a product against $\mathbf1_{[0,t]}e$ in
\eqref{pa6:core} gives
\[
 \delta^{\rm p}({\bf1}_{[0,t]}U)
 =G W_t(e)-\int_0^t\langle D_r^{\rm p}G,e\rangle_H\,\dd r.
\]
Thus multiplication by $G$ and integration against $W$ give
different answers in general. We shall first determine the
domain of this integral. We then study the correction when a
parameter in a predictable process is replaced by a terminal
observation.

\subsection{The divergence on the time interval}\label{sec:18-1}
On predictable processes the adjoint of $D^{\rm p}$ agrees with
the It\^o integral. For an arbitrary process we first decompose
each value into a predictable part and an integral over the
future. The commutation formula of Theorem~\ref{hx:comm} then
determines the adjoint domain.

\passage{sub:18-1-1}
\label{hx:anticipating}

Write $\mathfrak H_T=L^2(0,T;H)$ and use the separate
$L^2$ closure of $D^{\rm p}$.

\begin{definition}\label{hx:anticipdef}
A process $U\in L^2(\mathcal F_T;\mathfrak H_T)$ belongs to
$\Dom\delta^{\rm p}$ if there exists a constant $C$ such that,
for every path cylinder $F$,
\[
 \big|\E\langle D^{\rm p}F,U\rangle_{\mathfrak H_T}\big|
 \le C\|F\|_2 .
\]
Its divergence is the unique $\delta^{\rm p}U\in L^2(\mathcal F_T)$ satisfying
\[
 \E[F\delta^{\rm p}U]=\E\langle D^{\rm p}F,U\rangle_{\mathfrak H_T}
 \qquad (F\in\Dom D^{\rm p}).
\]
\end{definition}

For $U\in L^2(\mathcal F_T;\mathfrak H_T)$ put
\[
 \bar U=\Pi_{\rm pred}U,\qquad
 K(r,t)=\sqrt2 R_t(U_r),\qquad r<t ,
\]
ordering the $U$ slot before the noise slot. Thus $K$ belongs to
$\mathcal Q_{2,T}$ of Section~\ref{sec:17-3}. For the future
integral of \eqref{hx:future} and the predictable derivative
$\nabla^{\rm p}$ of \eqref{hx:grad}, we use the decomposition
\begin{equation}\label{hx:split}
 U=\bar U+JK,\qquad \|U\|_2^2=\|\bar U\|_2^2+\|K\|_2^2 .
\end{equation}

\begin{theorem}\label{hx:adj}
The decomposition \eqref{hx:split} satisfies
\[
 U\in\Dom\delta^{\rm p}
 \quad\Longleftrightarrow\quad K\in\Dom(\nabla^{\rm p})^* .
\]
On this domain
\begin{equation}\label{hx:adjrep}
 \delta^{\rm p}U=I_T\big(\bar U+(\nabla^{\rm p})^*K\big),\qquad
 \|\delta^{\rm p}U\|_2=\|\bar U+(\nabla^{\rm p})^*K\|_2 .
\end{equation}
\end{theorem}
\begin{proof}
Martingale representation with parameter $r$ gives
\[
 U_r=\E_r U_r+\int_r^T K(r,t)\,\dd W_t .
\]
The conditional mean admits a predictable version in product
measure by the approximation in Lemma~\ref{allp:cut}. Testing
against predictable steps identifies it with $\bar U_r$.
Conditional expectation at $r$ makes the two terms orthogonal,
so the It\^o isometry gives \eqref{hx:split}.
For $F\in\Dom D^{\rm p}$ put $u=\sqrt2 RF$. The two orthogonal
decompositions \eqref{hx:commute} and \eqref{hx:split} yield
\[
 \E\langle D^{\rm p}F,U\rangle
   =\E\langle u,\bar U\rangle+\E\langle\nabla^{\rm p}u,K\rangle .
\]
If $U\in\Dom\delta^{\rm p}$, take $F=I_T(u)$, $u\in\Dom\nabla^{\rm p}$.
The commutation theorem and the It\^o isometry give
\[
 |\E\langle\nabla^{\rm p}u,K\rangle|
 \le(\|\delta^{\rm p}U\|_2+\|\bar U\|_2)\|u\|_2.
\]
Conversely, put $w=\bar U+(\nabla^{\rm p})^*K$ whenever the adjoint
exists. Then
\[
 \E\langle D^{\rm p}F,U\rangle=\E\langle u,w\rangle
 =\E[F I_T(w)] ,
\]
since $F=\E_0 F+I_T(u)$ and $\E_0 I_T(w)=0$.
The isometry gives \eqref{hx:adjrep}.
\end{proof}

Thus an anticipating process can have zero divergence by
cancellation between its two parts,
\[
 \delta^{\rm p}U=0\quad\Longleftrightarrow\quad
 K\in\Dom(\nabla^{\rm p})^*,\quad\bar U=-(\nabla^{\rm p})^*K .
\]
For an integral up to a deterministic $b<T$ apply the criterion
to $\mathbf1_{[0,b]}U$. The future integral still extends to $T$.

\passage{sub:18-1-2}

A Fourier expansion gives a second description of the divergence.
Here the ordinary product with a noise coefficient carries a
correction that contracts the spatial indices. For a finite
time expansion this correction integrates the time kernel
$(r,t)\mapsto D_r^{\rm p}U_t$ along $r=t$. Even one spatial direction requires
regularity for this diagonal evaluation.

Let $(p_k)_{k\in\Z}$ be the real orthonormal trigonometric basis
of $L^2(0,T)$, indexing the constant by $0$ and the sine and cosine
at frequency $j>0$ by $-j,j$. First take a finite sum with bounded
path cylinder coefficients $U_k$ in a fixed finite-dimensional
subspace of $H$. Define $W(p_k)$ in that subspace by its coordinates
$I_T(p_ke_j)$ in an orthonormal basis $(e_j)$. Put
\[
 U_t=\sum_k p_k(t)U_k,\qquad
 \mathcal S(U)=\sum_k \langle U_k,W(p_k)\rangle,\qquad
 \mathcal T(U)=\sum_k\int_0^T p_k(r)
                         \operatorname{tr}(D_r^{\rm p}U_k)\,\dd r .
\]
The trace pairs the derivative slot with the output slot,
whereas $\mathcal S$ uses ordinary products with the noise
coefficients.

For a version uniform in the spatial dimension, take a
separable real Hilbert space $E$, a Hilbert--Schmidt operator
$B:H\to E$ and $U_k=B^* Z_k$, where
\[
 Z_k\in L^4(\Prob;E)\cap\Dom D^{\rm p},\qquad
 d_k=\|Z_k\|_{L^4(\Prob;E)}+
                \|D^{\rm p}Z_k\|_{L^2(\Prob;\mathfrak H_T\otimes E)} .
\]
The derivative on Hilbert valued variables acts by components.
In $\mathcal S$ use $\langle Z_k,BW(p_k)\rangle_E$ with
$BW(p_k)=\sum_j B e_j I_T(p_k e_j)$. In $\mathcal T$ use the
trace class product $B^*D_r^{\rm p} Z_k$, viewing the derivative
as a map from $H$ to $E$. Put $A_0=\{0\}$,
$A_n=\{k:2^{n-1}\le |k|<2^n\}$ for $n\ge1$, and
\[
 d(U;B,Z)=\sum_{n\ge0}2^{n/2}
                       \left(\sum_{k\in A_n}d_k^2\right)^{1/2}.
\]

\begin{proposition}\label{hx:series}
If $d(U;B,Z)<\infty$, then $\mathcal S(U)$ and $\mathcal T(U)$
converge absolutely in $L^2(\Prob)$, and
\begin{align}
 U&\in\Dom\delta^{\rm p},\qquad
 \mathcal S(U)=\delta^{\rm p}U+\mathcal T(U),\label{hx:seriesid}\\
 \|\mathcal S(U)\|_2+\|\mathcal T(U)\|_2
 &\le C\|B\|_{\rm HS}\,d(U;B,Z).
\end{align}
\end{proposition}
\begin{proof}
First take a finite dimensional range and bounded cylinder
coefficients. By \eqref{pa6:core}, for every path cylinder $F$,
\begin{align*}
 \E[F\langle U_k,W(p_k)\rangle]
 &=\E\langle D^{\rm p}F,p_k U_k\rangle_{\mathfrak H_T}\\
 &\quad+\E\!\left[F\int_0^T p_k(r)
       \operatorname{tr}(D_r^{\rm p}U_k)\,\dd r\right].
\end{align*}
The identity extends to each coefficient in
$L^4\cap\Dom D^{\rm p}$. Indeed, for a scalar coefficient $Z$
use the smooth cutoffs $Z\chi(Z/R)$, where $\chi$ has compact
support and is one near zero. Their derivatives have the form
$(\chi(Z/R)+(Z/R)\chi'(Z/R))D^{\rm p}Z$.
Approximation first at fixed $R$ by uniformly bounded graph
approximants and then $R\uparrow\infty$ gives convergence both
in $L^4$ and in the graph. Use H\"older for the ordinary product.
In the general case approximate $B$ in Hilbert--Schmidt norm by
finite rank maps and use
\[
 \|BW(p_k)\|_4\le 3^{1/4}\|B\|_{\rm HS},\qquad
 |\operatorname{tr}(B^*D_r^{\rm p}Z_k)|
      \le\|B\|_{\rm HS}\|D_r^{\rm p} Z_k\|_{\rm HS}.
\]
Indeed diagonalization gives
$\E\|BW(p_k)\|^4=\|B\|_{\rm HS}^4+2\|B^*B\|_{\rm HS}^2$.
In particular $\|p_k\|_2=1$ and Cauchy--Schwarz give
\[
 \left\|\int_0^T p_k(r)\operatorname{tr}(B^*D_r^{\rm p} Z_k)
                                    \,\dd r\right\|_2
 \le\|B\|_{\rm HS}\|D^{\rm p}Z_k\|_2 .
\] Thus each pair of summands costs at most
$C\|B\|_{\rm HS}d_k$. By Cauchy--Schwarz,
\[
 \sum_k d_k\le\sum_{n\ge0}|A_n|^{1/2}
                  \Big(\sum_{k\in A_n}d_k^2\Big)^{1/2}
 \le d(U;B,Z).
\]
The series therefore converge absolutely in $L^2$. Since
the partial fields converge to $U$ in $L^2(\Prob;\mathfrak H_T)$,
closedness of $\delta^{\rm p}$ proves \eqref{hx:seriesid}.
\end{proof}

\begin{example}\label{hx:tracer}
The summation exponent one over the blocks cannot be increased
for this trace assertion, even for a single spatial coordinate.
Fix a unit finite Fourier vector $e\in H$. For $k\ge2$ set
$\zeta_k=I_T(p_k e)$,
$a_k=(k\log k)^{-1}$ and
\[
 U_t=\sum_{k\ge2}a_k p_k(t)\zeta_k e .
\]
Take $E=\R$, $Bh=\langle e,h\rangle$ and $Z_k=a_k\zeta_k$,
setting other coefficients to zero. Theorem~\ref{hx:comm} gives
\begin{equation}\label{hx:dz}
 D_r^{\rm p}\zeta_k=p_k(r)e+
              \int_r^T p_k(t)\Lambda_{r,t}e\,\dd W_t .
\end{equation}
Indeed deterministic time steps converge in the predictable
graph by \eqref{dp:bound}. Thus $d_k\le C_e a_k$ and
$2^{n/2}(\sum_{k\in A_n}d_k^2)^{1/2}\le C_e/n$ for $n\ge2$.
The blocks are summable to every power $q>1$. If $U^{(N)}$
denotes the partial sum through $N$, the martingale term in
\eqref{hx:dz} has zero mean, so
\[
 \E\mathcal T(U^{(N)})=\sum_{k=2}^N a_k\longrightarrow\infty .
\]
Thus the traces have no $L^1$ limit.

The divergences themselves converge in $L^2$. Indeed
$\delta^{\rm p}U^{(N)}$ equals
\[
 \sum_{2\le k\le N}a_k(\zeta_k^2-1)
 -\int_0^T\left\langle
    \int_0^t \sum_{2\le k\le N}a_k p_k(r)p_k(t)
                        \Lambda_{r,t}e[e]\,\dd r,\dd W_t\right\rangle_H .
\]
Use \eqref{hx:dz} and stochastic Fubini, first for time steps and
then by the isometry. The tail variances of the first sums equal
$2\sum a_k^2$ over the tail. For the integrals write
$A(r,t)=\sum_{k=M+1}^Na_k p_k(r)p_k(t)$. By Cauchy--Schwarz
in $r$, \eqref{dp:bound} and orthogonality on the whole square,
\begin{align*}
 \E\int_0^T\left|\int_0^t A(r,t)\Lambda_{r,t}e[e]\,\dd r\right|_H^2\dd t
 &\le C_{T,e}\int_{[0,T]^2}|A(r,t)|^2\,\dd r\,\dd t\\
 &=C_{T,e}\sum_{k=M+1}^Na_k^2 .
\end{align*}
The It\^o isometry thus gives convergence. Closedness
gives $U\in\Dom\delta^{\rm p}$.
\end{example}

\subsection{Substitution of future observations}\label{sec:18-2}
Substitution of a random parameter is a basic example of
anticipating integration \cite{hx:NP,N}. We derive the correction
on welding paths, compare it with the correction from symmetric
sums and then use both the parameter derivative and the time
derivative in a change of variables.

\passage{sub:18-2-1}

For a separable Hilbert space $E$ denote by $H^k(\T^d;E)$ the
periodic Sobolev space with squared Fourier weights
$(1+|n|^2)^k$. Fix an integer $k>d/2+1$. Put
\[
 \|v\|_{q,k}=
 \left\|\left(\int_0^T\|v_s\|_{H^k(\T^d;H)}^2\,\dd s
                                     \right)^{1/2}\right\|_{L^q(\Prob)} .
\]
Fix $2<p,q<\infty$ with $1/\ell=1/p+1/q\le1/2$.
Let $Z=(Z_1,\ldots,Z_d)$ belong componentwise to the separate
$L^p$ domain of $D^{\rm p}$. Let $v$ be predictable with values
in $H^k(\T^d;H)$ and $\|v\|_{q,k}<\infty$. The Fourier
Cauchy--Schwarz inequality gives $H^k\subset C^1$ for all
the fibres used here. We evaluate at $Z$ using the periodic
representative. Define
\begin{align}
 M_t(z)&=\int_0^t\langle v_s(z),\dd W_s\rangle_H,\notag\\
 \tau_s(v,Z)&=\sum_{i=1}^d
          \langle D_s^{\rm p}Z_i,\partial_i v_s(Z)\rangle_H,
 & \delta^{\rm p}_{[0,t]} U&=\delta^{\rm p}(\mathbf1_{[0,t]}U).
 \label{hx:tau}
\end{align}
The first integral is a martingale in $H^k(\T^d;\R)$ before
substitution. Thus $M_t(Z)$ is defined simultaneously for all $t$.

\begin{theorem}\label{hx:sub}
For $0\le t\le T$, $\mathbf1_{[0,t]}v(Z)\in\Dom\delta^{\rm p}$.
The integral has a continuous version satisfying
\begin{align}
 M_t(Z)&=\delta^{\rm p}_{[0,t]}(v(Z))+\int_0^t\tau_s(v,Z)\,\dd s,
 \label{hx:substitution}\\
 \left\|\sup_{t\le T}|\delta^{\rm p}_{[0,t]}(v(Z))|\right\|_\ell
 &\le C_{d,k,q}\|v\|_{q,k}
             \left(1+\|D^{\rm p}Z\|_{L^p(\Prob;\mathfrak H_T\otimes\R^d)}
             \right).\label{hx:maximal}
\end{align}
\end{theorem}
\begin{proof}
Take first $v_s(z)=g(z)u_s$ with $g$ a smooth periodic
function. The proof of \eqref{pa6:prod}, applied to the separate time
derivative, gives
\[
 \delta^{\rm p}_{[0,t]}(g(Z)u)
 =g(Z)I_t(u)-\int_0^t\langle D_s^{\rm p}g(Z),u_s\rangle_H\,\dd s.
\]
Indeed the chain rule passes from cylinders by graph approximation
and the pairing is in $L^\ell$ by H\"older. Testing with a bounded
path cylinder proves the formula for every predictable $u$ of
finite $L^q(\Prob;\mathfrak H_T)$ norm. It follows by linearity
for parameter Fourier polynomials. For the limit use
\[
 \left\|\sup_{t\le T}\|M_t\|_{C^1}\right\|_q
       \le C_{d,k,q}\|v\|_{q,k},\qquad
 \left\|\int_0^T|\tau_s(v,Z)|\,\dd s\right\|_\ell
       \le C_{d,k}\|v\|_{q,k}\|D^{\rm p}Z\|_p .
\]
The first bound follows from the Hilbert space martingale
maximal inequality and Sobolev embedding. The second uses the same
embedding and Cauchy--Schwarz in time. For the Fourier projections
$v^{(n)}$, dominated convergence gives $\|v^{(n)}-v\|_{q,k}\to0$.
In particular
\[
 \|v^{(n)}(Z)-v(Z)\|_{L^q(\Prob;\mathfrak H_T)}
       \le C_{d,k}\|v^{(n)}-v\|_{q,k}\longrightarrow0 .
\]
The two preceding bounds give convergence of the substituted
martingales and traces in $L^\ell(\Prob;C[0,T])$.
Closedness of $\delta^{\rm p}$ at each $t$ identifies the limit
and proves the maximal estimate.
\end{proof}

\passage{sub:18-2-2}

A second trace appears if the sums use both ends of each
interval. Suppose in addition that $v$ is a continuous
$H^k(\T^d;H)$-valued semimartingale
\[
 v_t=v_0+\int_0^t c_s\,\dd s+\int_0^t B_s\,\dd W_s .
\]
Here $c$ is predictable and integrable in time with values in
that space, $B$ is predictable and square integrable in time
as a Hilbert--Schmidt operator into that space, almost surely.
Suppose also
\[
 \int_0^T\|B_s\|_{C(\T^d;\mathcal S_1(H))}\,\dd s<\infty
 \quad\text{almost surely},
\]
where $\mathcal S_1$ denotes the trace class with its trace norm.
Take an increasing sequence of finite rank orthogonal projections
$P_N$ converging strongly to $I$ on $H$. For $0\le\theta\le1$
and a deterministic partition $\pi$ of $[0,T]$ put
\[
 S^{N,\theta}_{\pi,t}=
 \sum_{(a,b]\in\pi}\left\langle
 (1-\theta)v_{a\wedge t}(Z)+\theta v_{b\wedge t}(Z),
                    P_N(W_{b\wedge t}-W_{a\wedge t})\right\rangle_H .
\]
The projected increments are finite dimensional.

\begin{proposition}\label{hx:symmetric}
The iterated limit exists uniformly on $[0,T]$ in probability and
\[
 \lim_{N\to\infty}\lim_{|\pi|\to0} S^{N,\theta}_{\pi,t}
   =\delta^{\rm p}_{[0,t]}(v(Z))+
     \int_0^t\{\tau_s(v,Z)+\theta\operatorname{tr}B_s(Z)\}\,\dd s .
\]
\end{proposition}
\begin{proof}
At fixed $N$ keep the parameter free. The left sums converge
in probability uniformly in time in $H^k(\T^d;\R)$ by continuity
and localization of the Hilbert space It\^o integral. For
an orthonormal basis vector $e$ of the projection range write
$V_t=\langle v_t,e\rangle$. On each interval the product
of its increment and that of $W(e)$, stopped at $t$, equals
\begin{align*}
 &\int_{a\wedge t}^{b\wedge t}(V_s-V_a)\,\dd W_s(e)
 +\int_{a\wedge t}^{b\wedge t}(W_s(e)-W_a(e))\,\dd V_s\\
 &\hspace{40mm}+\int_{a\wedge t}^{b\wedge t}
                  \langle B_s e,e\rangle\,\dd s .
\end{align*}
The first two sums vanish in probability uniformly in time.
For the finite variation terms use the modulus of continuity
of $W(e)$ times the total variation. For the stochastic terms
use the corresponding moduli of $V$ and $W(e)$ in the square
functions, localize and apply the maximal inequality.
This leaves the integral of $\theta\operatorname{tr}(P_NB_sP_N)$.

Evaluation at $Z$ is continuous by Sobolev embedding. As $N$
increases, the martingale converges by the estimate of
Theorem~\ref{hx:sub} applied to $(I-P_N)v$. For almost every $s$
the range of the continuous map
$z\mapsto B_s(z)$ is compact in trace norm. Thus
$\sup_z\|P_NB_s(z)P_N-B_s(z)\|_{\mathcal S_1}\to0$ by finite
nets and the trace norm contraction. The assumed integrable
bound gives convergence of the trace integrals uniformly in time. Apply
\eqref{hx:substitution}.
\end{proof}

Thus the endpoint average adds half the integrated trace of
$B_s(Z)$ to the substituted field $M_t(Z)$. The coefficient of
$\tau_s(v,Z)$ remains one for every $\theta$.

We now verify the parameter regularity required by
Theorem~\ref{hx:sub} for observations of inverse marks.
Fix a label $z\in\T$ and $\phi\in C^\infty(\T;\R)$.

\begin{proposition}\label{hx:allp}
For $1<p<\infty$ and $0\le t\le T$,
\[
 \phi(q_z(X_t))\in\mathbb D_X^{1,p},\qquad
 D_s^{\rm p}\phi(q_z(X_t))=-\sqrt2\,{\bf1}_{s<t}\phi'(q_z(X_t))
             P_HV_{s,t}\widehat k_{q_z(X_t)} .
\]
The joint derivative of a smooth function of finitely many inverse
points at fixed times is given by \eqref{pa6:slice} and the chain rule.
\end{proposition}
\begin{proof}
Proposition~\ref{advm:grid} puts $f=\phi(q_z)$ in every
$W^{1,p}$, with $\widehat Df=-\phi'(q_z)\widehat k_{q_z}$
by the inverse flow. For $p\ge2$ and a state cylinder $g$,
\eqref{pa6:slice}, \eqref{dp:pull} and Minkowski's inequality give
\[
 \big\|{\bf D}j_tg\big\|_{L^p(\Prob;E_T)}
 \le C_{p,T,\kappa}(1+2t)^{1/2}\|\widehat Dg\|_{L^p(\nu;\HH)} .
\]
Pass to the graph limit and use inclusion
for smaller $p$. The joint assertion follows by the chain rule.
\end{proof}

\passage{sub:18-2-3}

To change variables after substitution, apply the scalar It\^o
formula while the parameter is fixed. The trace of the resulting
martingale integrand will contribute to both derivative terms.
Let $Y$ be a real-valued field on $[0,T]\times\T^d$ of the form
\[
 Y_t(z)=Y_0(z)+\int_0^t a_s(z)\,\dd s+M_t(z),\qquad
 y_t=Y_t(Z),\qquad u_t=v_t(Z).
\]
The initial field is $\mathcal F_0$-measurable, the coefficients
are predictable, and for each finite $q\ge2$ assume
\[
 \|Y_0\|_{L^q(H^k)}+
 \left\|\int_0^T\|a_s\|_{H^k}\,\dd s\right\|_q+\|v\|_{q,k}<\infty .
\]
Take $Z$ as before for some $p>2$. Let $f(t,x)$ be real on
$[0,T]\times\R$. Assume that $f,f_t$ and their spatial derivatives
through order $k+2$ are continuous and bounded. Put
\[
 b_s=a_s(Z)+\tau_s(v,Z),\qquad
 c_s=\tfrac12|u_s|^2+
     \sum_i(\partial_iY_s)(Z)\langle D_s^{\rm p} Z_i,u_s\rangle_H .
\]
In particular $y_t=y_0+\int_0^t b_s\,\dd s+\delta^{\rm p}_{[0,t]}u$.

\begin{theorem}\label{hx:ito}
With continuous versions, almost surely for all $0\le t\le T$,
\begin{align}
 f(t,y_t)-f(0,y_0)
  &=\delta^{\rm p}_{[0,t]}\big(f_x(\cdot,y_\cdot)u\big)\notag\\
  &\quad+\int_0^t
     \left(f_t(s,y_s)+b_s f_x(s,y_s)+c_s f_{xx}(s,y_s)\right)\dd s .
 \label{hx:itoformula}
\end{align}
\end{theorem}
\begin{proof}
The Hilbert space maximal inequality gives
$\|\sup_{t\le T}\|Y_t\|_{H^k}\|_q<\infty$ for every finite $q$.
For scalar $h\in H^k(\T^d)$ and an $H$-valued $w$ in the
same Sobolev class,
\[
 \|f_x(t,h)w\|_{H^k(\T^d;H)}
  \le C_f(1+\|h\|_{H^k})^k\|w\|_{H^k(\T^d;H)} .
\]
Indeed in a differentiated product use exponent $2k/j$
on each factor with $j$ derivatives, and infinity at $j=0$.
The embeddings follow from $k>d/2$ and
$k-j\ge d(1/2-j/(2k))$, strictly for $j<k$.
For a Hilbert fibre apply the scalar embeddings to components
and Minkowski's inequality for exponents at least two. Smooth
approximation proves the estimate and continuity, using the
integrated first difference for the coefficient. Consequently
$w_s(z)=f_x(s,Y_s(z))v_s(z)$ satisfies the hypotheses of
Theorem~\ref{hx:sub} for arbitrarily large finite $q$. In particular, fix
$q\ge 2p/(p-2)$, so $1/p+1/q\le1/2$. The drift coefficients
and their products in \eqref{hx:itoformula} are integrable in
time almost surely. For example,
\[
 \int_0^T\left|\sum_i(\partial_i Y_s)(Z)
                  \langle D_s^{\rm p} Z_i,u_s\rangle_H\right|\dd s
 \le C_{d,k}\sup_{s\le T}\|Y_s\|_{H^k}
 \|D^{\rm p}Z\|_{\mathfrak H_T\otimes\R^d}\|u\|_{\mathfrak H_T}.
\]

For fixed $z$ the scalar It\^o formula gives
\begin{align*}
 f(t,Y_t(z))-f(0,Y_0(z))
   &=\int_0^t\langle w_s(z),\dd W_s\rangle_H\\
   &\quad+\int_0^t\big\{f_t(s,Y_s(z))+f_x(s,Y_s(z))a_s(z)\\
   &\hspace{35mm}+\tfrac12 f_{xx}(s,Y_s(z))|v_s(z)|^2\big\}\,\dd s .
\end{align*}
Take a countable dense set of parameters. All
terms have continuous versions jointly in $(t,z)$ by the
Sobolev embedding and the integrable uniform bounds for the
drifts. Thus the identity holds at $Z$ simultaneously for
all times. By \eqref{hx:substitution} the additional drift
from the martingale is
\[
 \tau_s(w,Z)
 = f_x(s,y_s)\tau_s(v,Z)+f_{xx}(s,y_s)
       \sum_i(\partial_i Y_s)(Z)\langle D_s^{\rm p}Z_i,u_s\rangle_H .
\]
Collecting terms proves \eqref{hx:itoformula}.
\end{proof}

\begin{example}\label{hx:subexample}
Take a smooth nonconstant periodic $\phi$, a label
$z_0$, and $Z=\phi(q_{z_0}(X_T))$. By Proposition~\ref{hx:allp}
this parameter is admissible for every finite $p>2$.
For a unit finite mode $e$ and smooth periodic $g$ we obtain
\begin{align*}
 \delta^{\rm p}_{[0,t]}(g(Z)e)
 &=g(Z)W_t(e)\\
 &\quad-\sqrt2 g'(Z)\int_0^t
       \langle e,P_H V_{s,T}\widehat D(\phi(q_{z_0}))(X_T)\rangle_H
       \,\dd s .
\end{align*}
For $Y_t(z)=W_t(e)+\sin z$ and $y_t=Y_t(Z)$ the two drift
coefficients in \eqref{hx:itoformula} become
\[
 b_s=0,\qquad
 c_s=\tfrac12+\cos Z\langle D_s^{\rm p}Z,e\rangle_H .
\]
The two correction terms in this example use only the first
path derivative of $Z$.
\end{example}

\subsection{Moment inequalities for anticipating integrals}\label{sec:18-3}
The preceding estimates used smoothness in a parameter.
For an arbitrary integrand the decomposition \eqref{hx:split}
reduces the $L^p$ question to a bound on a linear functional.
If $K(r,t)$ is already known at $r$, we can estimate this
functional explicitly and determine the optimal spatial order.

\passage{sub:18-3-1}
\label{allp:mom}

Keep the order of the two slots in \eqref{hx:split}, so that
\[
 U_r=\bar U_r+\int_r^T K(r,t)\,\dd W_t,\qquad
 \bar U=\Pi_{\rm pred}U,\qquad K(r,t)=\sqrt2 R_t(U_r)\quad(r<t).
\]
For $1<p<\infty$ write $p'=p/(p-1)$. For a field $Y$ on a
time interval or simplex $S$ with Hilbert fibre $E$ put
\[
 |Y|^2=\int_S |Y(\mathbf t)|_E^2\,\dd\mathbf t,\qquad
 \|Y\|_p=(\E |Y|^p)^{1/p}.
\]
Let $u$ range over finite sums of the predictable steps of
\eqref{hx:grad}. For $K$ in \eqref{hx:split} put
\[
 b_p(K)=\sup_{\|u\|_{p'}\le1}
    \left|\E\int_{r<t}\langle K(r,t),\nabla^{\rm p}_{r;t}u_t
                 \rangle_{H^{\otimes2}}\,\dd r\,\dd t\right| .
\]

The predictable projection must be controlled in the norm with
the time integral inside the probability norm.

\begin{lemma}\label{allp:proj}
For $1<q<\infty$, $\|\Pi_{\rm pred}U\|_q\le C_q\|U\|_q$. The
steps in the definition of $b_p$ are dense in the predictable
subspace for this norm.
\end{lemma}
\begin{proof}
For $q>2$ take $B\ge0$ with $\|B\|_{(q/2)'}\le1$.
By conditional Jensen,
\[
 \E[B|\bar U|^2]
 \le\E\int_0^T(\E_t B)|U_t|_H^2\,\dd t
 \le\|\sup_t \E_t B\|_{(q/2)'}\|U\|_q^2 .
\]
Doob's inequality gives the bound for $q>2$. For $q=2$ use
orthogonal projection, and for $q<2$ use duality and symmetry.
The conditional expectation versions are obtained as in
Lemma~\ref{allp:cut}.

For density first truncate pointwise and restrict to finitely
many spatial modes. Predictable
rectangles approximate the resulting bounded fields in product
$L^{2\vee q}$ and past cylinders approximate the rectangular
coefficients in that exponent. These bounds control the required
norm by H\"older on the finite interval.
\end{proof}

We can now express the moment condition directly in terms of
the pairing with $\nabla^{\rm p}$.

\begin{theorem}\label{allp:dualcriterion}
If $2\le p<\infty$ and $\|U\|_p<\infty$, then
\[
 U\in\Dom\delta^{\rm p}\ \text{and}\ \delta^{\rm p}U\in L^p
 \quad\Longleftrightarrow\quad b_p(K)<\infty .
\]
In this case
\[
 \|\delta^{\rm p}U\|_p+\|U\|_p\asymp_p b_p(K)+\|U\|_p .
\]
\end{theorem}
\begin{proof}
Suppose $b_p(K)<\infty$. Since $p'\le2$ we have
$\|u\|_{p'}\le\|u\|_2$, so graph density gives
$K\in\Dom(\nabla^{\rm p})^*$. Put $Z=(\nabla^{\rm p})^*K$.
By Hahn--Banach the functional on steps is represented by a field
$Y\in L^p(\Prob;\mathfrak H_T)$ of norm at most $b_p(K)$.
Testing predictable steps in $L^2$ gives
$Z=\Pi_{\rm pred}Y$. Lemma~\ref{allp:proj} therefore yields
\[
 b_p(K)\le\|Z\|_p\le C_p b_p(K).
\]
Theorem~\ref{hx:adj} and the two martingale square function
inequalities give $\|\delta^{\rm p}U\|_p\asymp_p\|\bar U+Z\|_p$.
Conversely, if $\delta^{\rm p}U\in L^p$ on its $L^2$ domain,
the same inequalities give $\|\bar U+Z\|_p<\infty$.
Since $\|\bar U\|_p\le C_p\|U\|_p$ by Lemma~\ref{allp:proj},
testing the adjoint against steps gives
\[
 b_p(K)\le \|Z\|_p\le C_p(\|\delta^{\rm p}U\|_p+\|U\|_p).
\]
\end{proof}

\passage{sub:18-3-2}

Suppose $K(r,t)$ is predictable in $r$ with $t$ as a parameter
on $r<t$. Ordered rectangle approximation also gives a predictable
version in $t$ with parameter $r$. This extra adaptedness lets us
compute the adjoint term in \eqref{hx:adjrep}.
Recall the multiplier
$A_H u_n=|n|u_n$ from Section~\ref{sec:17-6}. For
$t>0$ put $L_t=(I+tA_H^2)^{1/2}$ acting in the $t$ slot.
Initially take $K$ a bounded finite sum on ordered rectangles
with coefficients measurable at the left endpoint of the earlier
interval and with finite spatial modes. Let $\Lambda_{r,t}^*$ be
the adjoint of the densely defined map in \eqref{hx:connection}.
For finite $h,e$, skew symmetry gives
$\Lambda_{r,t}^*(h\otimes e)=-\Lambda_{r,t}e[h]$. Put
\[
 H_K(t)=\int_0^t K(r,t)\,\dd W_r,\qquad
 Z_K(t)=\int_0^t\Lambda_{r,t}^*K(r,t)\,\dd r .
\]
In particular $Z_K=-B_K$ in \eqref{hx:correction}.
Take $U=\bar U+JK$ with $J$ as in \eqref{hx:future}
and $\bar U$ a bounded predictable step. For $1<p<\infty$ introduce
the norm
\[
 \|(\bar U,K)\|_{p,1}=\|\bar U\|_p+\|(I\otimes L_t)K\|_p .
\]
Below $I\otimes L_t$ acts only on the later noise slot.

Lemma~\ref{allp:weighted} with $a=-1$, $A=t=1$ and
$|n|\ge2$ gives $\|(I\otimes A_H^{-1})\Lambda v\|\le C\|v\|_H$
on finite modes, since $|j|^{-2}\le(5/4)(1+j^2)^{-1}$
for $|j|\ge2$. Consequently,
\[
 |\langle K(r,t),\Lambda_{r,t}v\rangle|
 \le C \|(I\otimes A_H)K(r,t)\|\,\|V_{r,t}\|_{\rm op}\,|v|_H .
\]
Duality and Cauchy--Schwarz in $r$ give
\begin{equation}\label{allp:B}
 |Z_K(t)|_H^2\le C t\int_0^t
        \|V_{r,t}\|_{\rm op}^2 |(I\otimes A_H)K(r,t)|_{H^{\otimes2}}^2
           \,\dd r .
\end{equation}

To remove the random weight from \eqref{allp:B} we use
predictability in the earlier variable. Exponents below one are
needed when $p<2$.

\begin{lemma}\label{allp:weightburk}
Let $Z(r,t)\ge0$ be predictable in $r$ with parameter $t$. For
every $q>0$,
\[
 \E\left(\int_{r<t}\|V_{r,t}\|_{\rm op}^2 Z(r,t)\,\dd r\,\dd t\right)^q
 \le C_{q,T,\kappa}\E\left(\int_{r<t} Z(r,t)\,\dd r\,\dd t\right)^q .
\]
\end{lemma}
\begin{proof}
Write $X_*$ and $Y$ for the two integrals inside parentheses
in the order displayed, and $Y_s$ for the latter integral
restricted to $r\le s$. We can assume $\E Y^q<\infty$.
The forward bound \eqref{dp:bound} holds conditionally on
$\mathcal F_r$ by segment measurability and the Markov property.
This gives the assertion for $q=1$. For $q>1$ put $q'=q/(q-1)$ and take $1<a<q'$,
$B\ge0$ of unit $L^{q'}$ norm. With $a'=a/(a-1)$,
\[
 \E_r[B\|V_{r,t}\|_{\rm op}^2]
 \le(\E_r B^a)^{1/a}(\E_r\|V_{r,t}\|_{\rm op}^{2a'})^{1/a'}
 \le C(\E_r B^a)^{1/a}.
\]
Since $Z(r,t)$ is known at $r$, integration gives
\[
 \E[B X_*]\le C\E\left[Y\sup_r(\E_r B^a)^{1/a}\right]
          \le C_{a,q}\|Y\|_q
\]
by Doob's inequality at exponent $q'/a>1$.

For $0<q<1$ and $x>0$ let $X_x$ denote the first integral
restricted to $Y_r\le x$. Since $Y_r$ is adapted and absolutely
continuous in $r$, conditioning at $r$ gives
\[
 \E X_x\le C\E\int_0^T\mathbf1_{\{Y_r\le x\}}\dd Y_r
        =C\E(Y\wedge x).
\]
On $\{Y\le x\}$ we have $X_x=X_*$. Thus
\[
 \Prob(X_*>x)\le\Prob(Y>x)+C x^{-1}\E(Y\wedge x).
\]
Integrate against $q x^{q-1}\dd x$ and use
$\int_0^\infty q x^{q-2}(y\wedge x)\,\dd x=y^q/(1-q)$.
\end{proof}

We return to the pair $(\bar U,K)$ and the later-slot
multiplier $L_t=(I+tA_H^2)^{1/2}$. We first take the bounded
steps specified above.

\begin{theorem}\label{allp:estimate}
For $1<p<\infty$,
\begin{align}
 \delta^{\rm p}U&=I_T(\bar U+H_K+Z_K),\label{allp:rep}\\
 \|\delta^{\rm p}U\|_p
 &\le C_{p,T,\kappa}\|(\bar U,K)\|_{p,1}.\label{allp:moment}
\end{align}
The integral extends to the completion in $\|\cdot\|_{p,1}$
with values in $L^p$. Replacing $L_t$ by $L_t^\theta$ for any
$\theta<1$ makes
\eqref{allp:moment} false even for deterministic $K$ and $\bar U=0$.
\end{theorem}
\begin{proof}
\emph{Representation and estimate.}
Test \eqref{hx:grad} against $K$. The scalar derivative gives
$H_K$ by predictable duality in $r$, and the other term gives
$Z_K$ by the fibre adjoint. Theorem~\ref{hx:adj} proves
\eqref{allp:rep}. By \eqref{allp:B} and
Lemma~\ref{allp:weightburk} with $q=p/2$,
\[
 \|Z_K\|_p\le C_{p,T,\kappa}\|\sqrt t(I\otimes A_H)K\|_p .
\]
Hilbert space martingale inequalities in $r$ with $t$ as
parameter give $\|H_K\|_p\le C_p\|K\|_p$. Apply the scalar
inequality in $t$ to obtain \eqref{allp:moment}.

\emph{Completion.}
The parameter version in $t$ gives $\|JK\|_p\le C_p\|K\|_p$.
Thus limits give $U$ and its integral in their respective $L^p$
spaces. Ordered rectangles are dense in the weighted norm by
spatial truncation, removal of shrinking diagonal strips and
predictable approximation on each remaining rectangle.
For $p\ge2$ apply closedness in $L^2$. For $1<p<2$, let
$U_n\to U$ and $\delta^{\rm p}U_n\to Y$ in their respective
$L^p$ spaces. Since cylinder derivatives have all finite moments,
\[
 \E[FY]=\E\langle D^{\rm p}F,U\rangle_{\mathfrak H_T}
   \qquad\text{for every path cylinder }F .
\]
By graph approximation $Y=(D^{\rm p}_{p'})^*U$ under the
$L^{p'},L^p$ pairing. This determines the limit uniquely.
If $U,Y$ are also square integrable, the same tests give
$U\in\Dom\delta^{\rm p}$ and $Y=\delta^{\rm p}U$.

\emph{Sharpness.}
Set $\bar U=0$, complexify and choose $0<d<T/2$ so
small that $\operatorname{Re}\gamma_2(h)\ge1/2$ for $0\le h\le d$
in \eqref{ts:mean}. Write
\[
 K_n(r,t)=d^{-1/2}\mathbf1_{\{T/2<t<T,\ t-d<r<t\}}
                  u_{-2}\otimes u_{n+2},\qquad n\ge2 .
\]
In the complexification all adjoints here extend the real
identities. Pair $\E Z_{K_n}(t)$ with $u_n$. By \eqref{ts:mean}
and the coefficient $\xi(2,n)$ used in \eqref{allp:diag},
\[
 |\langle\E Z_{K_n}(t),u_n\rangle|
 \ge \sqrt{d/2}\,|\xi(2,n)|\ge c\sqrt d\, n
             \qquad(T/2<t<T).
\]
Since $\E H_{K_n}=0$, the reverse square function inequality
and Jensen give
\[
 \|\delta^{\rm p}JK_n\|_p
 \ge c_p\|H_{K_n}+Z_{K_n}\|_p
 \ge c_p\|\E Z_{K_n}\|_{\mathfrak H_T}\ge c_{p,T,d}n .
\]
Also $\|(I\otimes L_t^\theta)K_n\|_p\asymp_{T,\theta}n^\theta$.
Approximation by ordered rectangles at each fixed $n$ transfers
the obstruction to the initial class. A uniform bound for real
kernels would apply to the complex kernels by summing the two
bounds for their real and imaginary parts.
\end{proof}

We have used transposition on the whole interval $[0,T]$.
To study conditional laws, we shall pair the derivative only
with predictable directions supported after the conditioning
time.
\section{Conditional densities and recovery}\label{unit:6.5}

To study the law of an observation given the past up to a stopping
time, we use only the derivative on the remaining interval. We
first give a rank criterion for absolute continuity. For inverse
angles and their time integrals we then estimate the densities by
varying the length of the last interval. Finally we return to the
question of recovery from the noise and reduce it to prediction
of a single coefficient of the conformal map.

\subsection{Conditional absolute continuity}\label{sec:18-4}
A function of $X_0$ can have positive state energy while its
conditional law given $\mathcal F_0$ is a point mass. For a law
given the past up to a stopping time, we use only derivatives
after that time. Predictable duality on the remaining random
interval gives the integration by parts formula we need.

\passage{sub:18-4-1}
\label{pc:ch}

Fix a stopping time $0\le\tau\le T$. Let $F=(F_1,\ldots,F_m)$
with entries in the separate $L^2$ domain of $D^{\rm p}$.
Set
\[
 G_\tau(F)_{ij}
 =\int_\tau^T\langle D_s^{\rm p}F_i,D_s^{\rm p}F_j\rangle_H\,\dd s,
 \qquad \overline G_\tau(F)=
 \E[G_\tau(F)\mid\mathcal F_\tau\vee\sigma(F)] .
\]
Choose an $\mathcal F_\tau\otimes\mathcal B(\R^m)$-measurable
version $g_\omega(y)$ with $\overline G_\tau(F)=g_\omega(F)$
almost surely. Write $\mu_\omega$ for a regular conditional
distribution of $F$ given $\mathcal F_\tau$.

For example, if $F=W_T(e)$ for a finite unit Fourier vector
$e$, its conditional law is Gaussian with mean $W_\tau(e)$ and
variance $T-\tau$, with a point mass at $\tau=T$. For general
observations we shall impose full rank on the random Gram matrix
or on its conditional mean at the observed value. No differentiability
of $\tau$ is required.

\begin{theorem}\label{pc:rank}
Almost surely, as measures on $\R^m$,
\[
 \Prob(F\in\dd y,\ \det G_\tau(F)>0\mid\mathcal F_\tau)
 \ll {\bf1}_{\{\det g_\omega(y)>0\}}\mu_\omega(\dd y)
 \ll\mathcal L^m(\dd y).
\]
\end{theorem}
\begin{proof}
\emph{Conditional integration by parts.}
Take a countable orthonormal basis $(u_j)$ of $L^2(0,T;H)$
of deterministic step functions. Put $v_j={\bf1}_{(\tau,T]}u_j$
and $Z_j=(\langle D^{\rm p}F_i,v_j\rangle)_{i\le m}$,
where the pairing integrates over time. Parseval gives
$G_\tau=\sum_j Z_j Z_j^\top$ pathwise. For any bounded
$\mathcal F_\tau$-measurable scalar $B$, $B v_j$ is predictable
and $I_T(Bv_j)=B I_T(v_j)$. Take a bounded smooth path cylinder
$H_0$ and $\varphi\in C_c^\infty(\R^m)$. The separate chain rule gives
\[
 D^{\rm p}(H_0\varphi(F))
 =\varphi(F)D^{\rm p}H_0+
     H_0\sum_i\partial_i\varphi(F)D^{\rm p}F_i .
\]
Pair this with $Bv_j$ using Theorem~\ref{hx:adj}, then vary $B$.
This gives
\begin{align}
 \E[H_0\,\nabla\varphi(F)\cdot Z_j\mid\mathcal F_\tau]
  =\E[\varphi(F)(H_0 I_T(v_j)-
       \langle D^{\rm p}H_0,v_j\rangle)\mid\mathcal F_\tau].
 \label{pc:ibp}
\end{align}
The stopping time enters only through the predictable factor
$\mathbf1_{(\tau,T]}$.

\emph{Fixing the past.}
Disintegrate the canonical path law given $\mathcal F_\tau$.
Use measurable versions of the path variables
before completion. In \eqref{pc:ibp} take a countable rational
algebra of bounded smooth time cylinders generating the path
sigma-field before completion. Such an algebra is obtained
from the rational times, the endpoints and countable
smooth test families in $J_{a,b}$. Take also a countable dense
family of $\varphi$ in the $C^1$ norm on successive compact
boxes. On one set of full probability all conditional first
moments on the two sides are finite and $\E[\operatorname{tr}
G_\tau\mid\mathcal F_\tau]<\infty$. At each such past write
$\E^\omega$ for conditional integration. The cylinder algebra
is dense in $L^2$ of this conditional probability by the monotone
class theorem. After deleting one further null set,
$g_\omega(F)=\E^\omega[G_\tau\mid F]$. Indeed for every member
$\psi$ of a countable determining family, the tower property gives
\[
 \int \psi(y)g_\omega(y)\,\mu_\omega(\dd y)
     =\E^\omega[\psi(F)G_\tau] .
\]
This uses the conditional kernel integration rule with the past
held fixed on the left. Positivity and integrability hold
$\mu_\omega$-almost everywhere, using the same rule.

\emph{Identification of the range.}
For this fixed past enumerate the cylinder algebra by $H_k$.
Define vector measures with densities $b_{jk}^\omega$ by
\[
 T_{jk}^\omega(B')=\E^\omega[{\bf1}_{\{F\in B'\}}H_k Z_j]
       =\int_{B'}b_{jk}^\omega(y)\,\mu_\omega(\dd y).
\]
Equation \eqref{pc:ibp} and $C^1$ approximation give finite
distributional divergences.
For a bounded measurable column $d(y)$ orthogonal to the countable
span of $b_{jk}^\omega(y)$, density gives
\[
 \E^\omega[H_k\,d(F)^\top Z_j]=0\quad(j,k\ge1)
 \quad\Longrightarrow\quad
 d(F)^\top G_\tau d(F)=0 .
\]
Conversely, if $d(y)\in\ker g_\omega(y)$, then
$\sum_j\E^\omega|d(F)^\top Z_j|^2=0$. Apply the two arguments
to columns of the measurable orthogonal projections as in
Lemma~\ref{ac:span}. Since $g_\omega(F)=\E^\omega[G_\tau\mid F]$,
we obtain
\begin{align*}
 \Span\{b_{jk}^\omega(y):j,k\ge1\}
   &=\operatorname{Ran}g_\omega(y)
      \quad\mu_\omega\text{-a.e.},\\
 \operatorname{Ran}G_\tau
   &\subset\operatorname{Ran}g_\omega(F)
      \quad\text{almost surely under the conditional law}.
\end{align*}
For any $m$-tuple of these currents let $A$ be the set where their
densities are linearly independent. Then $\mathbf1_A\mu_\omega$
is absolutely continuous with respect to the variation of each
current in the tuple. As in Theorem~\ref{ac:main},
\cite[Corollary 1.12]{DPR} gives
$\mathbf1_A\mu_\omega\ll\mathcal L^m$. The countable union of
these sets is the full-rank set of $g_\omega$ up to a
$\mu_\omega$-null set. This proves the second absolute continuity.
The range inclusion proves the first.
\end{proof}

In particular, if $\det G_\tau(F)>0$ almost surely, the whole
conditional law is absolutely continuous. To apply the criterion
it suffices to test linear independence on arbitrarily short
intervals before the observation times.

\passage{sub:18-4-2}

Let $0<t_1<\cdots<t_l\le T$ and let $f_i$ be a vector of
functions in $\Dom\widehat D$. Write $\Gamma_{f_i}$ for its
horizontal state Gram matrix. Put $F=(f_i(X_{t_i}))_{i\le l}$.

\begin{proposition}\label{pc:several}
Up to a set of probability zero,
\[
 \{\tau<t_1\}\cap\bigcap_{i=1}^l
 \{\det\Gamma_{f_i}(X_{t_i})>0\}
 \ \subset\ \{\det G_\tau(F)>0\}
 .
\]
\end{proposition}
\begin{proof}
By \eqref{pa6:slice}, any dependence with coefficients
$a=(a_1,\ldots,a_l)$, restricted to
$(t_{l-1}\vee\tau,t_l)$ with $t_0=0$, gives
$P_HV_{s,t_l}\widehat D(a_l\cdot f_l)(X_{t_l})=0$ for almost
every $s$ there. Strong continuity at $t_l$ gives
\[
 0=|D(a_l\cdot f_l)(X_{t_l})|^2
   =a_l^\top\Gamma_{f_l}(X_{t_l})a_l ,
\]
hence $a_l=0$. Apply the same argument successively on
$(t_{i-1}\vee\tau,t_i)$ for $i=l-1,\ldots,1$.
\end{proof}

A countable family of smooth cutoffs gives the same conclusion
in angular charts. The conditioning includes the entire stopped
past. The observed process itself need not be Markov.

\passage{sub:18-4-3}

What if all observations involve the same terminal interval?
For polynomially weighted time integrals, rescaling that interval
separates the derivative columns by distinct powers of its length.

Fix a deterministic $0\le a<T$ and $z\in\T$. Put $Y_t=q_z(X_t)$,
$f(h)=\cos q_z(h)$ and for an integer $r\ge1$ define
\[
 J_j=\int_a^T (T-t)^j f(X_t)\,\dd t\quad(0\le j<r),\qquad
 F=(f(X_T),J_0,\ldots,J_{r-1}).
\]
Write $\lambda_{\min}$ for the smallest eigenvalue.

The rescaling uses a uniform estimate of the error made in
replacing each transported field on the last interval by the
terminal horizontal gradient.
Put $g_t=\widehat D f(X_t)$ and $H_{s,t}=P_H V_{s,t}g_t$.
Take $0<h\le1\wedge T$.
\begin{lemma}\label{pc:segment}
For $p\ge2$ and $T-h\le s\le t\le T$,
\begin{equation}\label{pc:short}
 \|H_{s,t}-Df(X_T)\|_{L^p(H)}\le C_{p,T,\kappa} h^{1/4}.
\end{equation}
\end{lemma}
\begin{proof}
On any real full basis vector $e$ of frequency $n\ge0$
the estimate following \eqref{hi4:der}, and the low mode formulas
of Section~\ref{sec:15-3}, give
$\sum_j|\Xi_j e|^2\le C(1+n)^2$. Apply \eqref{tr6:finiteenergy}
and \eqref{tr6:both} to the constant covector $e$ on $[s,t]$.
On this segment the two identities give
\[
 (U_{s,t}-I)e=\tfrac12\{J^U_{s,t}(\nabla_H e)
                        -U_{s,t}J^{U,-}_{s,t}(\nabla_H e)\}.
\]
Both martingale terms have integrands of deterministic square
norm bounded by $C(1+n)^2$. Since the transport outside the reversed
integral is orthogonal, the martingale inequalities give
\[
 \|(U_{s,t}-I)e\|_p\le C_p\min\{1,(1+n)\sqrt h\}.
\]
The equation \eqref{dp:K} and Lemma~\ref{dp:solve} give
$\|\|K_{s,t}-I\|_{\rm op}\|_p\le C_p\sqrt h$ by the Hilbert
space maximal inequality. The full components of $g_t$ are
$\sin(Y_t)e(Y_t)$ by the proof of Theorem~\ref{it6:notsecond}.
They are bounded by $C(1+n)^{-3/2}$ and have angular Lipschitz
constants at most $C(1+n)^{-1/2}$. By \eqref{time:sde} the $L^p$
increment of the lift is bounded by $C_p\sqrt h$. Use $V=KU$
and the bounded norm of $g_t$ to conclude
\[
 \|H_{s,t}-Df(X_T)\|_p
 \le C_p\left(\sqrt h+
        \sum_{n\ge0}(1+n)^{-3/2}\min\{1,(1+n)\sqrt h\}\right)
 \le C'_p h^{1/4}.
\]
Indeed, writing $j=1+n$ and splitting at $h^{-1/2}$ gives
\[
 \sqrt h\sum_{j\le h^{-1/2}}j^{-1/2}
       +\sum_{j>h^{-1/2}}j^{-3/2}\le C h^{1/4}.
\]
The coefficient bounds are deterministic and apply jointly
at the two endpoints.
\end{proof}

We return to $F=(\cos Y_T,J_0,\ldots,J_{r-1})$ and the Gram
matrix on $(a,T]$.

\begin{theorem}\label{pc:gram}
For $0<\epsilon<1$ and $p>0$,
\begin{align}
 \E\left[{\bf1}_{\{|\sin Y_T|\ge\epsilon\}}
              \lambda_{\min}(G_a(F))^{-p}\right]&<\infty,\\
 \Prob(F\in\dd y\mid\mathcal F_a)&\ll\mathcal L^{r+1}(\dd y)
                        \quad\text{almost surely}.
\end{align}
\end{theorem}
\begin{proof}
The joint graph norm of $f(X_t)$ is uniformly bounded by
\eqref{pa6:slice} and \eqref{dp:bound}. The same formulas give
strong measurability of its graph in $t$, so Bochner integration
in the closed graph gives
\[
 D_s^{\rm p}f(X_T)=\sqrt2 H_{s,T},\qquad
 D_s^{\rm p}J_{j-1}=\sqrt2\int_s^T (T-t)^{j-1}H_{s,t}\,\dd t
 \quad(a<s<T,\ 1\le j\le r).
\]
For $0<h<1\wedge(T-a)$ put $s=T-hx$, $0<x<1$. Divide the
columns in this display by $\sqrt2,\sqrt2 h,\ldots,\sqrt2 h^r$,
respectively, and denote the resulting map from $\R^{r+1}$
to $L^2(0,1;H)$ by $B_h$. Put $p_0(x)=1$ and
$p_j(x)=x^j/j$ for $1\le j\le r$. By Minkowski and \eqref{pc:short},
\[
 B_0 d=\sum_{j=0}^r d_j p_j(\cdot) Df(X_T),\qquad
 \|\|B_h-B_0\|_{\rm op}\|_p\le C_{p,r}h^{1/4}.
\]
The smallest singular value of $B_0$ is at least
$c_r|\sin Y_T|$ by positivity of the polynomial Gram matrix
and $|k_x|^2=1/2$. Write $S_h=\operatorname{diag}(1,h,\ldots,h^r)$.
For a unit vector $d$ restrict the energy integral to $[T-h,T]$.
Then
\[
 d^\top G_a(F)d\ge 2h\|B_hS_hd\|^2
    \ge 2h^{2r+1}\big(c_r|\sin Y_T|-\|B_h-B_0\|_{\rm op}\big)_+^2 .
\]
Consequently
\[
 \Prob\{|\sin Y_T|\ge\epsilon,\
       \lambda_{\min}(G_a(F))<c_r^2\epsilon^2 h^{2r+1}/2\}
 \le\Prob\{\|B_h-B_0\|_{\rm op}>c_r\epsilon/2\}
 \le C_{p,r}\epsilon^{-p}h^{p/4}.
\]
Set $x=c_r^2\epsilon^2 h^{2r+1}/2$. For small $x$ the
probability on the left is bounded by
$C_{\epsilon,p,r}x^{p/(4(2r+1))}$. For an inverse moment of
order $q>0$, take $p>4q(2r+1)$ and integrate the last bound
against $qx^{-q-1}\dd x$ at zero. The uniform
angular marginal gives $\Prob(\sin Y_T=0)=0$, so
Theorem~\ref{pc:rank} applies.
\end{proof}

For the angular terminal variable itself, use the local differential
$-k_{Y_T}$ in the first column and keep the other columns unchanged.
In a local angular chart the limiting map is
\[
 d\longmapsto
 \left(-d_0+\sin(Y_T)\sum_{j=1}^r d_j x^j/j\right) k_{Y_T}.
\]
The polynomial coefficients give full rank for $\sin(Y_T)\ne0$.
To estimate densities near the zeros of the sine we shall need
a different argument. We start with several terminal angles,
whose joint bracket depends only on the angles themselves.

\subsection{Conditional densities of inverse points}\label{sec:18-5}
Fix a bounded stopping time $\tau$ on the stationary process
indexed by $t\ge0$. To estimate a tuple of inverse angles a time
$t$ later, freeze its covariance at the terminal space variable.
The drift may depend on the entire welding. Only its bounded
conditional mean enters the ensuing integral equation.

\passage{sub:18-5-1}
\label{tk:ch}

For a fixed list of distinct labels $z=(z_1,\ldots,z_m)$ write
$Y_t=Q_z(X_t)$, with chamber $\Omega_z$ and covariance matrix
$G$ as in Section~\ref{sec:10-4}. In angular coordinates
\begin{equation}\label{tk:sde}
 \dd Y_s^i=\dd M_s^i+b_s^i\,\dd s,\qquad
 \dd\langle M^i,M^j\rangle_s=2G_{ij}(Y_s)\,\dd s,\qquad
 b_s^i=B(X_s,Y_s^i).
\end{equation}
Here $B$ is the bounded angular drift field of \eqref{rig:mark}.
In particular the martingale covariance is determined by the
current tuple. All conditional distributions below are given
$\mathcal F_\tau$.

Use ordinary angular Lebesgue measure $\dd y=(2\pi)^m\dd\lambda^{\otimes m}(y)$
and the flat torus distance $d$. For a positive definite matrix
$A_0$ define the periodic Gaussian
\[
 H_t^{A_0}(x,y)=\sum_{k\in\Z^m}
  \frac{\exp\{-\langle A_0^{-1}(x-y+2\pi k),x-y+2\pi k\rangle/(4t)\}}
       {(4\pi t)^{m/2}\sqrt{\det A_0}} .
\]
Write $g_t(x,y)=H_t^{I_m}(x,y)$, and $H_t(x,y)=H_t^{G(y)}(x,y)$
for $y\in\Omega_z$. Write $x=Y_\tau$ and denote the conditional
density of $Y_{\tau+t}$, when it exists, by $p_{\tau,t}$.
Fix a compact set $K_0\Subset\Omega_z$. Positive constants
$c,C,C_0,a_0$ may depend on $K_0,m,\kappa$ and the stated
regularity exponent.

To derive the equation for the density, choose an open $U$ with
$K_0\Subset U\Subset\Omega_z$, with $U=\T$ when $m=1$.
Let $\mu_s$ be the marginals of a conditional law of the
continuous path $(Y_{\tau+s})_{0\le s\le1}$ given $\mathcal F_\tau$.
Use a bounded measurable version of the drift. By stationarity
a change on a $\nu$-null set affects the drift only on a set of
times of zero length almost surely, also after translation by
$\tau$. On the product of $\mathcal F_\tau$
with the time and angle sigma-fields set
$\dd\eta=\Prob(\dd\omega)\,\dd s\,\mu_s(\omega,\dd w)$.
Take the bounded Radon--Nikodym derivative $\bar b$ specified by
\[
 \int F(\omega,s,w)\bar b_s(w)\,\dd\eta
 =\E\int_0^1 F(\omega,s,Y_{\tau+s}) b_{\tau+s}\,\dd s
\]
for bounded measurable $F$. In particular $|\bar b|\le C$.
For $0<s<t\le1$, $0\le\epsilon\le1$ and $l=t-s+\epsilon$ put
\[
 R^\epsilon_{s,t}(w,y)=(G(w)-G(y)):\nabla_w^2 H_l(w,y)
                       +\bar b_s(w)\cdot\nabla_w H_l(w,y),
\]
where $A:D=\sum_{i,j}A_{ij}D_{ij}$. Write $R_{s,t}=R^0_{s,t}$.
On $U$ the eigenvalues of $G(y)$ are bounded away from zero.
On the whole torus $G$ is continuously differentiable by
absolute convergence of the differentiated Fourier series.
For some $a\ge1$, uniformly in $w\in\T^m$, $y\in U$ and $l$ as above,
\begin{align}
 |H_l(w,y)|&\le C g_{al}(w,y),&
 |R^\epsilon_{s,t}(w,y)|&\le C l^{-1/2}g_{al}(w,y),\label{tk:kernel}\\
 |\nabla_y H_l(w,y)|&\le C l^{-1/2}g_{al}(w,y),&
 |\nabla_y R^\epsilon_{s,t}(w,y)|&\le C l^{-1}g_{al}(w,y).\label{tk:diff}
\end{align}
Indeed differentiation in a spatial argument costs $l^{-1/2}$,
and differentiation in the covariance costs a bounded factor
after widening the Gaussian. In the second-order term we also use
\[
 |G(w)-G(y)|\,g_{al}(w,y)\le C\sqrt l\,g_{2al}(w,y) .
\]
Differentiation in $y$ leaves the conditional drift unchanged.
In particular the constants do not involve any modulus of
continuity of $\bar b$.

\begin{lemma}\label{tk:int}
Almost surely, for every $0<t\le1$, the restriction of $\mu_t$
to $U$ has density
\begin{equation}\label{tk:vol}
 H_t(x,y)+\int_0^t\int_{\T^m}R_{s,t}(w,y)\,\mu_s(\dd w)\,\dd s .
\end{equation}
\end{lemma}
\begin{proof}
For $\epsilon>0$ apply It\^o's formula between $\tau$ and
$\tau+t$ to $H_{t-s+\epsilon}(Y_{\tau+s},y)$ and integrate
against $\phi(y)\,\dd y$ for $\phi\in C_c^\infty(U)$. Since
$\partial_l H_l(w,y)=G(y):\nabla_w^2H_l(w,y)$, the time
derivative leaves precisely the covariance difference in
$R^\epsilon_{s,t}$. At fixed $\epsilon$ the integrands are bounded,
so we can condition and integrate in either order. This gives
\[
 \begin{aligned}
 \int_U\phi(y)\!\int H_\epsilon(w,y)\,\mu_t(\dd w)\,\dd y
 &=\int_U\phi(y) H_{t+\epsilon}(x,y)\,\dd y\\
 &\quad+\int_0^t\!\int\!\int_U \phi(y) R^\epsilon_{s,t}(w,y)
                         \,\dd y\,\mu_s(\dd w)\,\dd s .
 \end{aligned}
\]
The terminal kernel is an approximate identity on the support
of $\phi$. In a compact neighborhood of the support, replacing
$G(y)$ by $G(w)$ costs at most
$C\int d(w,y)g_{a\epsilon}(w,y)\,\dd y\le C'\sqrt\epsilon$.
Off that neighborhood the Gaussian tail tends uniformly to zero.
Thus the integral against $\phi$ converges to $\phi(w)$ uniformly
in $w$. On the right, \eqref{tk:kernel} gives the integrable
majorant $C_\phi(t-s)^{-1/2}$. Pass to the limit and take a
countable determining family of tests.
For each fixed test, both sides are continuous in $t>0$.
On the left use continuity of the conditional paths. For the
integral on the right, the portion with $t-s<\delta$ is bounded
by $C_\phi\sqrt\delta$ by \eqref{tk:kernel}, and the remaining
portion converges by dominated convergence as $t$ varies.
Thus a common full set for rational $t$ and the countable tests
suffices for all $0<t\le1$.
\end{proof}

For the conditional density we now compare the law at $t$ with
the Gaussian whose covariance is frozen at the terminal point $y$.

\begin{theorem}\label{tk:main}
For each bounded stopping time $\tau$, almost surely for all
$0<t\le1$,
\[
 \Prob(Y_{\tau+t}\in\dd y\mid\mathcal F_\tau)
    =p_{\tau,t}(y)\,\dd y,\qquad p_{\tau,t}\in C(\Omega_z).
\]
For $y\in K_0$,
\begin{align}
 |p_{\tau,t}(y)-H_t(x,y)|
    &\le C_0\sqrt t\,g_{a_0 t}(x,y),\label{tk:freeze}\\
 p_{\tau,t}(y)&\ge c\,t^{-m/2}e^{-C d(x,y)^2/t}
                                    \qquad(x\in K_0).\label{tk:lower}
\end{align}
For $0<\alpha<1$ and $y,y'\in K_0$,
\begin{equation}\label{tk:holder}
 |p_{\tau,t}(y)-p_{\tau,t}(y')|
 \le C_\alpha\,d(y,y')^\alpha\,t^{-(m+\alpha)/2}.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Iteration on an interior set.}
Separate the integral in \eqref{tk:vol} according to whether
the intermediate point lies in $U$. For $y\in U$ set
\[
 \begin{aligned}
 (R f)_t(y)&=\int_0^t\int_U R_{s,t}(w,y)f_s(w)\,\dd w\,\dd s,\\
 e_t(y)&=\int_0^t\int_{U^c}R_{s,t}(w,y)\,\mu_s(\dd w)\,\dd s .
 \end{aligned}
\]
Use \eqref{tk:vol} as a jointly measurable density $p_t$ on $U$,
setting the expression to zero wherever it is not absolutely
convergent. It converges in $L^1(U)$ at each $t$ by
\eqref{tk:kernel}. With $H_t=H_t(x,\cdot)$, iteration in
$L^1(U)$ gives
\[
 p_t=\sum_{j=0}^{n-1}(R^jH)_t+
          \sum_{j=0}^{n-1}(R^j e)_t+(R^n p)_t .
\]
Write $\Gamma_{\rm E}$ for Euler's gamma function.
For every $j\ge0$, $|(R^jH)_t(y)|$ is bounded by
\begin{equation}\label{tk:j}
 C^{j+1} g_{at}(x,y)
       \frac{\Gamma_{\rm E}(1/2)^j t^{j/2}}{\Gamma_{\rm E}(1+j/2)} .
\end{equation}
In fact the spatial convolutions are bounded by the convolution
on the torus, and integrating the time factors $l_i^{-1/2}$
over $\sum_{i=1}^j l_i<t$ gives the displayed quotient.
For $(R^np)_t$ use $\|p_s\|_{L^1(U)}\le1$ at the earliest time.
Integrating each Gaussian in its terminal variable gives
\[
 \|(R^np)_t\|_{L^1(U)}
 \le\frac{(C\sqrt{\pi t})^n}{\Gamma_{\rm E}(1+n/2)}\longrightarrow0 .
\]

\emph{Contribution from outside $U$.}
For $(R^{j-1}e)_t(y)$ with $j\ge1$ and $y\in K_0$, the first
point is in $U^c$. Bound the spatial convolutions over the entire
torus. In \eqref{tk:j} the Gaussian is then replaced by
\[
 \sup_{\substack{0<u\le t\\ w\notin U}}g_{au}(w,y)
      \le C t^{-m/2}\exp(-c/t)\le C' g_{a't}(x,y).
\]
Use the positive separation of $K_0$ from $U^c$ for the first
inequality and the bounded diameter of the torus for the second.
There is no such term if $U$ is the whole torus. Since
\[
 \sum_{j\ge1}\frac{C^{j+1}(\pi t)^{j/2}}{\Gamma_{\rm E}(1+j/2)}
      \le C'\sqrt t\qquad(0<t\le1),
\]
the two series give \eqref{tk:freeze} for their sum on $K_0$.

\emph{Continuity in the terminal variable.}
Put $l=t-s$. For $d(y,y')$ smaller than half the distance of
$K_0$ from $U^c$, \eqref{tk:kernel}--\eqref{tk:diff} give
\[
 |R_{s,t}(w,y)-R_{s,t}(w,y')|
 \le C_\alpha d(y,y')^\alpha l^{-(1+\alpha)/2}
              (g_{a'l}(w,y)+g_{a'l}(w,y')) .
\]
When $d(y,y')\le\sqrt l$, integrate the derivative along the
short arc and use a wider Gaussian at its endpoints. Otherwise
use the two absolute bounds. Apply this estimate at the last
factor. In \eqref{tk:j} replace one $1/2$ in the time integral by
$(1-\alpha)/2>0$. The resulting factor is
\[
 \frac{\Gamma_{\rm E}(1/2)^{j-1}\Gamma_{\rm E}((1-\alpha)/2)t^{(j-\alpha)/2}}
      {\Gamma_{\rm E}(1+(j-\alpha)/2)} .
\]
The same replacement works for terms starting outside $U$.
The initial Gaussian satisfies \eqref{tk:holder} by
\eqref{tk:diff}, and for large separations the absolute bounds
suffice. Summing proves \eqref{tk:holder}.

On a compact neighborhood of $K_0$ in $U$ this series defines a
continuous function of $y$ equal almost everywhere to
\eqref{tk:vol}. Exhaustion by compact neighborhoods gives
consistent continuous representatives, measurable in
$(\omega,t,y)$ by the series.
The conditional paths stay in the chamber almost surely since
each welding along a path is an orientation-preserving homeomorphism.
The representative is also continuous in $(t,y)$ for $t>0$.
Indeed on a compact subset of the chamber and for $t\ge t_0>0$
the preceding estimates give local uniform boundedness and
equicontinuity in $y$. For any sequence $t_j\to t$ the measures
$\mu_{t_j}$ converge weakly to $\mu_t$ by continuity of the
conditional paths. Every locally uniform subsequential limit of
the densities therefore equals $p_{\tau,t}$ by testing against
smooth functions. Compactness gives the asserted continuity.

\emph{Lower bound by subdivision.}
There exist a larger compact $K_1\Subset\Omega_z$ and $C_1$ such
that $x,y\in K_0$ can be joined in its interior by a path of
length $\le C_1d(x,y)$ with a common positive clearance from
$K_1^c$. For close points use short segments. For separated
points take a finite ball cover and a fixed collection of paths
joining the centers inside the connected chamber.
By \eqref{tk:freeze} on $K_1$, there is $l_0>0$ such that
for $0<l\le l_0$, $w,y'\in K_1$, $d(w,y')\le\sqrt l$,
\[
 p_{\sigma,l}(y')\ge c l^{-m/2}
                \quad (w=Y_\sigma),
\]
almost surely at every fixed bounded stopping time $\sigma$.

For a fixed rational $t$, first take any deterministic integer $n$ with
$l=t/n\le l_0$. Apply the conditional bound at the successive
stopping times $\tau+jl$, $0\le j<n$. By the tower property
the conditional law at time $\tau+t$ dominates the $n$-fold
composition of the deterministic kernel
\[
 c l^{-m/2}{\bf1}_{K_1}(w){\bf1}_{K_1}(y')
               {\bf1}_{\{d(w,y')\le\sqrt l\}}\,\dd y'.
\]
We may impose these measure inequalities simultaneously for all
rational $t$ and integers $n$ under consideration, using a countable
determining family of nonnegative tests. For each such $t$ they
give simultaneous density bounds for all these $n$ outside one
null set of terminal points. For the given endpoints choose
$n=\lceil C_2(1+d(x,y)^2/t)\rceil$ and subdivide the joining
path into $n$ equal lengths. With $C_2$ sufficiently large the
balls of radius $\sqrt l/8$ about the intermediate points lie in
$K_1$, and successive points chosen in the balls have distance at
most $\sqrt l$. Each integration contributes a volume at least
$c_4 l^{m/2}$. Hence for some $0<c_3<1$ the lower bound is
\[
 (c l^{-m/2})^n(c_4 l^{m/2})^{n-1}
 \ge c_3^n l^{-m/2}
 \ge c'\,t^{-m/2}\exp\{-C'd(x,y)^2/t\}.
\]
The argument gives this bound almost everywhere on a compact
neighborhood of $K_0$ inside the chamber. Continuity first in
$y$ and then in $t$ gives \eqref{tk:lower} throughout $K_0$
at every $t\in(0,1]$.
\end{proof}

Taking $\tau=0$ and conditioning once more on $Y_0$ gives the
kernel of the compressed operator $R_t^z=J_z^*P_tJ_z$. Relative to
the stationary distribution $\mu_z=p_z\,\lambda^{\otimes m}$,
its density at $y$ is
\[
 (2\pi)^m p_z(y)^{-1}\E[p_{0,t}(y)\mid Y_0].
\]

\passage{sub:18-5-2}

The estimate was conditional on the entire past. We can therefore
iterate it even when the observed angles alone do not form a
Markov process. Let $0=t_0<t_1<\cdots<t_k$ with
$l_j=t_j-t_{j-1}\le1$ and put $x_0=Y_\tau$.

\begin{corollary}\label{tk:joint}
The conditional law of $(Y_{\tau+t_j})_{1\le j\le k}$ given
$\mathcal F_\tau$ has a density. Almost surely on $\{x_0\in K_0\}$,
it lies, for almost every $(x_1,\ldots,x_k)\in K_0^k$, between
\[
 c^k\prod_{j=1}^k l_j^{-m/2} e^{-C d(x_{j-1},x_j)^2/l_j}
 \quad\text{and}\quad
 C^k\prod_{j=1}^k l_j^{-m/2} e^{-c d(x_{j-1},x_j)^2/l_j}.
\]
\end{corollary}
\begin{proof}
Put $\mathcal G_{j-1}=\mathcal F_\tau\vee
\sigma(Y_{\tau+t_i}:1\le i<j)$. By the tower property a
conditional density at step $j$ is
\[
 \E[p_{\tau+t_{j-1},l_j}(y)\mid\mathcal G_{j-1}].
\]
Its starting point $Y_{\tau+t_{j-1}}$ is $\mathcal G_{j-1}$-measurable.
Thus both bounds survive averaging. Multiplication of the
successive conditional densities gives the result.
\end{proof}

For a single increment let $[y-x]$ denote the coordinate
differences in $[-\pi,\pi)^m$.

\begin{corollary}\label{tk:gaussian}
For $0<t\le1$, uniformly on
$\{x=Y_\tau\in K_0\}$,
\begin{equation}\label{tk:tv}
 \left\|\operatorname{Law}\left(t^{-1/2}[Y_{\tau+t}-x]
       \mid\mathcal F_\tau\right)-N(0,2G(x))\right\|_{\rm TV}
       \le C\sqrt t .
\end{equation}
\end{corollary}
\begin{proof}
Choose a compact neighborhood of $K_0$ inside the chamber.
Integrate \eqref{tk:freeze} and replace $G(y)$ by $G(x)$ at
cost $C\sqrt t$ as in Lemma~\ref{tk:int}. Both the Gaussian mass
outside the neighborhood and the contribution from wrapping
around the torus are $O(e^{-c/t})$. Since the two probability
measures have equal mass, the true law on the complement costs
at most this tail plus the integrated error. Rescale by $t^{-1/2}$
to obtain \eqref{tk:tv}.
\end{proof}

\passage{sub:18-5-3}

Integrating the density estimates in time connects hitting
probabilities with the capacities of Section~\ref{sec:15-6}. We
return to the stationary law. Constants may now also depend on
the fixed labels $z$ through the stationary density bounds.
For compact $E\subset K_0$ put
$\tau_E=\inf\{t\ge0:Y_t\in E\}$ with $\inf\varnothing=\infty$.
Write $J_2(w)=\int_0^\infty e^{-t}g_t(w,0)\,\dd t$ and let
\[
 \mathcal I(\sigma)=\iint J_2(x-y)\,\sigma(\dd x)\sigma(\dd y),
 \qquad
 C(E)=\left(\inf_{\sigma\in\mathcal P(E)}\mathcal I(\sigma)\right)^{-1},
\]
where $\mathcal P(E)$ denotes the probabilities supported on $E$
and $1/\infty=0$. Put $C(\varnothing)=0$. The horizontal
capacity $\operatorname{Cap}_{1,2;A}$ is the one in
Theorem~\ref{cap:frac}.

\begin{theorem}\label{tk:hit}
For every compact $E\subset K_0$, with constants independent
of $E$,
\begin{equation}\label{tk:cap}
 \Prob\{\tau_E\le1\}\asymp C(E)
        \asymp\operatorname{Cap}_{1,2;A}(Q_z^{-1}E).
\end{equation}
For $y\in K_0$ and $0<\epsilon$ sufficiently small,
\begin{equation}\label{tk:ball}
 \Prob\left\{\min_{0\le t\le1}d(Y_t,y)\le\epsilon\right\}\asymp
 \begin{cases}
 1,&m=1,\\
 (\log(1/\epsilon))^{-1},&m=2,\\
 \epsilon^{m-2},&m\ge3.
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
For fixed $a>0$ the function
$\int_0^1 t^{-m/2}\exp(-a d(x,y)^2/t)\,\dd t$ is comparable to
$J_2(x-y)$. Indeed near zero use $1$, $\log(e/d)$ or $d^{2-m}$
according as $m=1$, $m=2$ or $m>2$, by the change of variable
$t=d^2/u$, with $d=d(x,y)$. Off any neighborhood of zero both kernels have
strictly positive lower bounds and finite upper bounds.

\emph{Lower bound from occupation time.}
Take a nonnegative smooth approximate identity $\phi_\epsilon$
of integral one supported in the radius $\epsilon$ ball.
Let $\sigma\in\mathcal P(E)$ have finite energy, put
$f_\epsilon=\phi_\epsilon*\sigma$ and
$Z_\epsilon=\int_0^1 f_\epsilon(Y_s)\,\dd s$.
For small $\epsilon$ the functions are supported in a common
compact subset of the chamber with stationary density between
two positive constants. Thus $\E Z_\epsilon\ge c$. Conditioning
at the earlier time in the square and using \eqref{tk:freeze},
\[
 \E Z_\epsilon^2\le C\iint f_\epsilon(x)J_2(x-y)f_\epsilon(y)\,\dd x\,\dd y
             \le C\mathcal I(\sigma).
\]
The last inequality follows by integrating
$\|g_{t/2}*\sigma*\phi_\epsilon\|_2^2
\le\|g_{t/2}*\sigma\|_2^2$ against $e^{-t}\dd t$.
Cauchy--Schwarz now gives
\[
 \Prob\{\min_{s\le1}d(Y_s,E)\le\epsilon\}
 \ge\Prob\{Z_\epsilon>0\}
 \ge\frac{(\E Z_\epsilon)^2}{\E Z_\epsilon^2}
 \ge c'/\mathcal I(\sigma).
\]
Compactness of the path range and continuity from above allow
$\epsilon\downarrow0$. Take the supremum over $\sigma$.

\emph{Upper bound from the hitting distribution.}
Let $p=\Prob(\tau_E\le1)>0$,
$\tau=\tau_E\wedge1$ and let $\sigma$ be the law of $Y_\tau$
conditional on $\tau_E\le1$. Continuity and adaptedness give the stopping time property,
and $\{\tau_E\le1\}=\{Y_\tau\in E\}\in\mathcal F_\tau$. For $f_\epsilon=\phi_\epsilon*\sigma$,
stationarity and \eqref{tk:lower} give
\begin{align*}
 C&\ge \E\int_0^2 f_\epsilon(Y_t)\,\dd t
   \ge \E\left[{\bf1}_{\{\tau_E\le1\}}
                \int_0^1 f_\epsilon(Y_{\tau+s})\,\dd s\right]\\
  &\ge c p\iint J_2(x-y)\,\sigma(\dd x) f_\epsilon(y)\,\dd y .
\end{align*}
One can integrate the conditional bound after taking expectations
at each fixed $s$. Lower semicontinuity of the positive kernel
and weak convergence $\sigma\otimes(f_\epsilon\,\dd y)
\Rightarrow\sigma\otimes\sigma$ give
$\mathcal I(\sigma)\le C'/p$. Hence $p\le C'C(E)$.

\emph{Capacity duality.}
We identify $C(E)$ with the torus capacity in the proof of
Theorem~\ref{cap:frac} at $(s,p)=(1,2)$, using ordinary volume
and the squared norm $\int(u^2+|\nabla u|^2)\,\dd x$.
For nonempty compact $E$ one may minimize first on smooth functions
$\ge1$ near $E$. Indeed convolution of a nonnegative admissible
function with a sufficiently narrow positive mollifier preserves
the inequality on a smaller neighborhood. Conversely the positive
part contracts the $H^1$ norm. A smooth function $\ge1$ on $E$
itself may first be multiplied by $1+\epsilon$.
By Parseval, with both sides allowed to be infinite,
\[
 \mathcal I(\sigma)=\int_0^\infty e^{-t}\|g_{t/2}*\sigma\|_2^2\,\dd t
 =\frac1{(2\pi)^m}\sum_{k\in\Z^m}
        \frac{|\int e^{-\ii k\cdot x}\,\sigma(\dd x)|^2}{1+|k|^2}
 =\|\sigma\|_{H^{-1}}^2 .
\]
Let $c_0$ be the infimum of the norms of the smooth tests.
For every smooth admissible test $u$ and every probability $\sigma$ on
$E$, $1\le\int u\,\dd\sigma\le\|u\|_{H^1}\mathcal I(\sigma)^{1/2}$.
Thus $C(E)\le c_0^2$.

For $0<d<c_0$ separate in the Banach
space of continuous functions on $E$ the restrictions of smooth
functions of $H^1$ norm less than $d$ from the open convex set
$\{v:\min_E v>1\}$. The separating functional is positive since
arbitrary nonnegative increments preserve the second set.
Normalize its representing measure to be a probability.
The supremum over the first set is at most one, hence
$d\mathcal I(\sigma)^{1/2}\le1$ and $d^2\le C(E)$. Let $d\uparrow c_0$.
This proves the duality, including the case $c_0=0$ by the
previous lower bound. Use the two localized maps in
Theorem~\ref{cap:frac} to pass to the horizontal capacity.
Equation \eqref{cap:balls} now gives \eqref{tk:ball}, by
sandwiching closed balls between open balls of comparable radii.
\end{proof}

\begin{corollary}\label{tk:points}
For $y\in\Omega_z$,
\[
 \Prob\{\tau_{\{y\}}<\infty\}=
 \begin{cases}1,&m=1,\\ 0,&m\ge2.\end{cases}
\]
\end{corollary}
\begin{proof}
For $m\ge2$, let $\epsilon\downarrow0$ in \eqref{tk:ball} and
use stationarity on successive unit intervals. For $m=1$ the
lifted martingale is Brownian in the original filtration by
L\'evy's characterization. On each unit interval its increment
exceeds $2\pi+\|B\|_\infty$ with a fixed conditional probability
$p_*>0$. On this event the angle crosses every point of the
circle. Iterated conditioning gives
$\Prob\{\tau_{\{y\}}>n\}\le(1-p_*)^n$.
\end{proof}

\subsection{Densities of time integrals}\label{sec:18-6}
We return to $J_j$ of Section~\ref{sub:18-4-3}. On a Brownian
segment of length $h$ started at angle $y$, the linear term in
the cosine increment has size $\sqrt h\,|\sin y|$ and the
quadratic term has size $h$. Near a zero of the sine we must
retain both scales. This gives estimates uniform in the starting
angle, even where the first variation vanishes.

\passage{sub:18-6-1}
\label{sm:ch}

Fix $0\le a<T$, a label $z\in\T$ and an integer $r\ge1$. Recall that
$Y_t=q_z(X_t)$ and $J_j=\int_a^T(T-t)^j\cos Y_t\,\dd t$. Put
$E_{\rm ang}=\T\times\R^r$ with measure $\dd x=\dd\lambda\,\dd\mathcal L^r$,
and set
\[
 Z=(Y_T,J_0,\ldots,J_{r-1}),\quad h_0=\min(1,T-a),\qquad
 d_r=\tfrac12+\sum_{j=0}^{r-1}(j+2).
\]
The length of a shift $v\in E_{\rm ang}$ uses the shortest angular lift.
Write $\Delta_v p(x)=p(x+v)-p(x)$.

For $0<s<1$ use the Besov norm
\[
 \|p\|_{B^s_{1,\infty}(E_{\rm ang})}
 =\|p\|_1+\sup_{0<|v|\le1}|v|^{-s}\|\Delta_v p\|_1.
\]
Put $Z^c=(\cos Y_T,J_0,\ldots,J_{r-1})$. Denote the conditional
densities of $Z,Z^c$ given $\mathcal F_a$, when they exist, by
$p_a,p_a^c$ relative to $\dd x$ and Lebesgue measure on $\R^{r+1}$,
respectively.

We first analyze the Brownian model obtained by removing the
drift on the final segment. Let $B$ be standard real Brownian
motion on $[0,1]$, $0<h\le1$, $y\in\R$, and
$d=|\sin y|+\sqrt h$. Define
\[
 U_0=B_1,\qquad
 U_{j+1}=\int_0^1(1-t)^j
       \frac{\cos(y+\sqrt h B_t)-\cos y}{\sqrt h\,d}\,\dd t
       \qquad(0\le j<r).
\]
On this auxiliary Wiener space use $\Prob_B,\E_B$ for probability
and expectation, $D^B$ for the Gaussian derivative and $\gamma$
for the Gram matrix of $D^B U$.
With $g(t)=\sin(y+\sqrt h B_t)/d$,
\[
 D_s^B U_0=1,\qquad
 D_s^B U_{j+1}=-\int_s^1(1-t)^j g(t)\,\dd t .
\]
Write $b(x)=(\cos(y+\sqrt h\,x)-\cos y)/(\sqrt h\,d)$.
Taylor's formula gives, uniformly in $h,y$,
\[
 |b(x)|\le |x|+x^2/2,\qquad |b'(x)|\le1+|x|,\qquad
 |b^{(l)}(x)|\le h^{(l-1)/2}/d\le1\quad(l\ge2).
\]
In fact for $l\ge1$ the derivative of the integral is
\[
 (D^B)^l_{s_1,\ldots,s_l}U_{j+1}
   =\int_{\max_i s_i}^1(1-t)^j b^{(l)}(B_t)\,\dd t .
\]
Apply the formula first to Riemann sums, where
$D_s^B B_t=\mathbf1_{s<t}$. The sums and all displayed
derivatives converge by dominated convergence, with majorant
$C(1+\sup_{t\le1}|B_t|^2)$ in each case. This bounds all
Gaussian Sobolev norms of fixed order and finite exponent
uniformly in $h,y$. We next need the same uniformity for the inverse matrix.

\begin{lemma}\label{sm:neg}
For every $p>0$,
\[
 \sup_{0<h\le1,\,y\in\R}\E_B[\lambda_{\min}(\gamma)^{-p}]<\infty .
\]
\end{lemma}
\begin{proof}
For a unit vector $c=(c_0,\ldots,c_r)$ put
\[
 P_c(x)=\sum_{j<r}c_{j+1}(1-x)^j,\qquad
 L_c(s)=c_0-\int_s^1P_c(t)g(t)\,\dd t .
\]
Then $c^\top\gamma c=\|L_c\|_2^2$ and $L'_c=P_c g$. For
$K=1+\|B\|_{C^{1/4}}$,
\[
 \sup_{|c|=1}\|L_c\|_{C^{1,1/4}}\le C_r K,\qquad
 \E_B K^p<\infty\quad(0<p<\infty)
\]
by Gaussian increment bounds, or by summing the dyadic maxima.
If $\lambda_{\min}(\gamma)\le\epsilon^2$, some $c$ has
$\|L_c\|_2\le\epsilon$. Off $\{K>\epsilon^{-1/64}\}$, averaging
over a one-sided interval of length $\epsilon^{1/2}$ at each point
gives
\[
 \|L_c\|_\infty\le\epsilon^{3/4}+C_r\epsilon^{1/2-1/64}.
\]
Take a forward or backward quotient of length $\epsilon^{1/4}$
to obtain
\[
 |c_0|\le\|L_c\|_\infty,\qquad
 \|P_c g\|_\infty\le
 2\epsilon^{-1/4}\|L_c\|_\infty+C_r\epsilon^{1/16-1/64}
 \le C'_r\epsilon^{3/64}.
\]
For small $\epsilon$ the other coefficients have Euclidean norm
at least $1/2$. Norm equivalence gives $\|P_c\|_\infty\ge c_r>0$,
and $\|P_c'\|_\infty$ is uniformly bounded. On some interval
in a fixed finite grid we thus have $|P_c|\ge c_r/2$ and
$|g|\le\delta=C_r''\epsilon^{3/64}$ throughout.

If $|\sin y|/\sqrt h>\delta^{-1/2}$, the inequality
$|\sin y|\le\sqrt h\,|B_t|+\delta d$ forces
$\sup_t|B_t|\ge\delta^{-1/2}/2$ for small $\delta$. Otherwise
$|\sin(y+\sqrt h B_t)|\le2\sqrt{h\delta}$ throughout the interval.
By continuity the argument stays within $C\sqrt{h\delta}$ of a
single multiple of $\pi$. Thus the oscillation of $B$ is at most
$C'\sqrt\delta$ there. Subdivide the interval into $n$ equal parts.
Independence and the Gaussian density give, after a union over
the finite grid,
\[
 \Prob_B\{\lambda_{\min}(\gamma)\le\epsilon^2\}
 \le\Prob_B\{K>\epsilon^{-1/64}\}
    +\Prob_B\{\|B\|_\infty\ge\tfrac12\delta^{-1/2}\}
    +C_r(C_{n,r}\sqrt\delta)^n .
\]
For fixed $N$ choose $3n/128>N$ and a moment order greater
than $64N$ for $K$. The Gaussian supremum has moments of all
orders, so the right side is bounded by $C_{N,r}\epsilon^N$.
For $N>2p$ the integral
$2p\int_0^1\epsilon^{-2p-1}\Prob_B\{\lambda_{\min}(\gamma)
\le\epsilon^2\}\,\dd\epsilon$ is finite uniformly in $h,y$.
This proves the lemma.
\end{proof}

Undoing the centering and scaling gives the reference vector
\[
 \left(y+\sqrt h B_1\bmod 2\pi,\
   \left(h^{j+1}\int_0^1(1-t)^j\cos(y+\sqrt h B_t)\,\dd t
                   \right)_{0\le j<r}\right).
\]
\begin{proposition}\label{sm:ref}
This vector has a density $p_{h,y}^0$ on $E_{\rm ang}$ satisfying
\[
 \sup_y\|p_{h,y}^0\|_\infty\le C_r h^{-d_r},\qquad
 \sup_y\|\nabla p_{h,y}^0\|_1\le C_r h^{-(r+1)}.
\]
\end{proposition}
\begin{proof}
Let $\delta_B$ be Gaussian divergence on the auxiliary space.
For a smooth Gaussian weight $V$ with all derivatives in every
finite $L^p$, use
\[
 H_i(V)=\delta_B\left(V\sum_j(\gamma^{-1})_{ij}D^B U_j\right),
 \qquad
 \E_B[V\,\partial_i\phi(U)]=\E_B[H_i(V)\phi(U)].
\]
With $\|F\|_{k,p;B}=\sum_{j=0}^k\|(D^B)^jF\|_{L^p}$, the Gaussian
norm equivalence and \cite[Proposition 1.5.7]{N} give, for $p>1$,
\[
 \|\delta_B u\|_{k,p;B}\le C_{k,p}\|u\|_{k+1,p;B},\qquad k\ge0.
\]
Here $u$ takes values in $L^2(0,1)$. To apply
\cite[Lemma 2.1.6 and Proposition 2.1.4]{N} uniformly in $h,y$,
put $R_\eta=(\gamma+\eta I)^{-1}$ for $\eta>0$. Then
\[
 D^B R_\eta=-R_\eta(D^B\gamma)R_\eta,\qquad
 \|R_\eta\|_{\rm op}\le\lambda_{\min}(\gamma)^{-1}.
\]
Repeated derivatives are sums of products alternating derivatives
of $\gamma$ with inverse factors. H\"older and Lemma~\ref{sm:neg}
bound the products in each Sobolev norm and give convergence as
$\eta\downarrow0$. The product rule now gives
\[
 \|H_i(V)\|_{k,p;B}\le C_{r,k,p}\|V\|_{k+1,2p;B}.
\]
Thus each iteration costs one derivative. Choose $i$ with
$|\xi_i|=\max_j|\xi_j|$ and denote $N$ iterations by $H_i^N$.
For $V=1$ and $V=1+U_0^2$, we obtain
\[
 |\xi_i|^N\big|\E_B[V e^{\ii\xi\cdot U}]\big|
 =\big|\E_B[H_i^N(V)e^{\ii\xi\cdot U}]\big|\le C_{N,r} .
\]
Fourier inversion for $V=1$ gives a smooth density $p$ of $U$.
For $V=1+U_0^2$ it gives $\sup_x(1+x_0^2)p(x)\le C_r$.
The first integration by parts with $V=1$ yields
$\|\partial_i p\|_1\le\E_B|H_i(1)|\le C_r$.

The affine rescaling of the coordinates has factors $\sqrt h$
and $h^{j+3/2}d\ge h^{j+2}$. Its determinant is at least
$h^{d_r}$, and the inverse norm at most $h^{-(r+1)}$.
Periodization contracts the $L^1$ derivative norms. In the first
coordinate the translates in the original scaled variable are
spaced by $2\pi/\sqrt h$, so their weights $(1+x_0^2)^{-1}$ sum
uniformly. Normalizing angular measure contributes a fixed factor.
\end{proof}

\passage{sub:18-6-2}

We return to $Z=(Y_T,J_0,\ldots,J_{r-1})$ and its image
$Z^c$ obtained by replacing $Y_T$ by $\cos Y_T$. The angular
density is taken relative to normalized length in the first
coordinate. Recall $h_0=1\wedge(T-a)$ and
$d_r=\tfrac12+\sum_{j=0}^{r-1}(j+2)$.

\begin{theorem}\label{sm:main}
The conditional densities $p_a,p_a^c$ exist. Almost surely,
for $1<q<\infty$,
\begin{align}
 \|p_a\|_{L^q(E_{\rm ang})} &\le C_{r,q,\kappa}h_0^{-d_r(1-1/q)},\label{sm:lq}\\
 \|\Delta_v p_a\|_1 &\le C_{r,\kappa}
       \inf_{0<h\le h_0}(\sqrt h+|v|h^{-(r+1)}).
 \label{sm:mod}
\end{align}
In particular $p_a\in B^{1/(2r+3)}_{1,\infty}(E_{\rm ang})$ almost surely.
For $1\le q\le\infty$, almost surely,
\[
 p_a^c\in L^q(\R^{r+1})\quad\Longleftrightarrow\quad q<2.
\]
\end{theorem}
\begin{proof}
\emph{Comparison with the Brownian segment.}
Write $\theta$ for the lift of $Y$ and
$\dd\theta_s=\dd M_s+b_s\,\dd s$ as in \eqref{time:sde}.
Let $M_\kappa$ bound the angular drift. For $0<h\le h_0$
change probability on $[T-h,T]$ by
\[
 L_h=\exp\left(-\int_{T-h}^T b_s\,\dd M_s
                       -\tfrac12\int_{T-h}^T b_s^2\,\dd s\right),
 \qquad \dd Q_h=L_h\,\dd\Prob .
\]
The law of the past up to $T-h$ is unchanged. Under $Q_h$,
the lifted increments are Brownian and independent of that past.
Hence the conditional law of $Z$ given $\mathcal F_{T-h}$ under
$Q_h$ has density $p_{h,Y_{T-h}}^0$ translated by the past
contributions to $J_j$. For $q>1$, boundedness of the drift and
the exponential martingale identity give
\[
 \E^{Q_h}[L_h^{-q}\mid\mathcal F_{T-h}]
   \le e^{q(q-1)hM_\kappa^2/2},
 \qquad
 \E[|L_h-1|\mid\mathcal F_{T-h}]
   \le (e^{hM_\kappa^2}-1)^{1/2}.
\]
Let $\rho$ denote the translated reference density. The
conditional density under $\Prob$ given $\mathcal F_{T-h}$ is
\[
 \rho(x)\,\E^{Q_h}[L_h^{-1}\mid\mathcal F_{T-h},Z=x] .
\]
By conditional Jensen its $q$-th power integral is at most
$\|\rho\|_\infty^{q-1}e^{q(q-1)hM_\kappa^2/2}$.
Average down to $\mathcal F_a$ and take $h=h_0$ to obtain
\[
 \|p_a\|_q\le (C_r h_0^{-d_r})^{1-1/q}
                 e^{(q-1)h_0 M_\kappa^2/2}.
\]
First impose this bound for the countable set of rational
$q>1$. Fatou's lemma as these exponents approach any real $q>1$
gives \eqref{sm:lq} on the same set of full probability.

For any $0<h\le h_0$ let $\rho_a=\E[\rho\mid\mathcal F_a]$.
For bounded measurable $\phi$ of norm at most one,
\[
 \left|\int\phi(x)(p_a-\rho_a)(x)\,\dd x\right|
 =\left|\E[(1-L_h)\phi(Z)\mid\mathcal F_a]\right|
 \le C_\kappa\sqrt h.
\]
Taking a countable norming set of continuous tests gives
$\|p_a-\rho_a\|_1\le C_\kappa\sqrt h$.
Hence by Proposition~\ref{sm:ref},
\[
 \|\Delta_v p_a\|_1
 \le2\|p_a-\rho_a\|_1+|v|\,\|\nabla\rho_a\|_1
 \le C_{r,\kappa}\big(\sqrt h+|v|h^{-(r+1)}\big).
\]
Take countable dense choices of shifts and lengths and use
translation continuity to obtain \eqref{sm:mod}. For small $v$
choose $h=|v|^{2/(2r+3)}$ to get the Besov exponent.

\emph{The cosine observation.}
For $-1<x<1$ and $w\in\R^r$ the two inverse branches give
\[
 p_a^c(x,w)=
 \frac{p_a(\arccos x,w)+p_a(-\arccos x,w)}
      {2\pi\sqrt{1-x^2}} .
\]
Its $q$-th power integral is bounded by
$C_q\int |p_a(y,w)|^q|\sin y|^{1-q}\,\dd\lambda(y)\,\dd w$.
The coordinates $w$ lie in a deterministic bounded box.
For $1\le q<2$ choose $s>1$ with $s(q-1)<1$ and use H\"older
and \eqref{sm:lq}.

For necessity we need a positive lower bound for the angular
density. Theorem~\ref{tk:main} gives one for $m=1$. We derive
an explicit bound using only $M_\kappa$. Fix $h=h_0$ and put
$u=T-h$. Under $Q_h$ write
$V_s=\theta_{u+s}-\theta_u$, $0\le s\le h$. Write $\E_x$ for
conditional expectation under $Q_h$ given $\mathcal F_u,V_h=x$.
For $Q_h$-almost every past and almost every $x$,
\[
 \E_x\int_0^h b_{u+s}\,\dd V_s
   =\int_0^h\E_x\left[b_{u+s}\frac{x-V_s}{h-s}\right]\dd s .
\]
Indeed, pair the stochastic integral with $U\phi(V_h)$ for
$\phi\in C_c^\infty(\R)$ and any bounded $\mathcal F_u$-measurable $U$.
The martingale integrand of $\phi(V_h)$
is the spatial derivative of its Gaussian convolution at $V_s$
with variance $h-s$. Differentiating the kernel gives the
right side, before conditioning on $V_h$. Fubini applies since
$\E^{Q_h}|V_h-V_s|/(h-s)\le (h-s)^{-1/2}$. The conditional
Gaussian bridge has mean $sx/h$ and variance $s(h-s)/h$ at $s$.
Thus
\[
 \int_0^h\frac{\E_x|x-V_s|}{h-s}\,\dd s\le |x|+\tfrac\pi2\sqrt h,
 \qquad
 \log L_h^{-1}=\int_0^h b_{u+s}\,\dd V_s-\tfrac12\int_0^h b_{u+s}^2\,\dd s .
\]
Consequently
\[
 \E_x L_h^{-1}\ge \exp(\E_x\log L_h^{-1})
 \ge\exp\{-M_\kappa(|x|+2\sqrt h)-hM_\kappa^2/2\}.
\]
Taking a lift with $|x|\le\pi$ gives a positive deterministic
lower bound for the conditional angular density under $\Prob$,
namely
\[
 \frac{2\pi}{\sqrt{2\pi h}}
 \exp\{-\pi^2/(2h)-M_\kappa(\pi+2\sqrt h)-hM_\kappa^2/2\}.
\]
The bound persists after conditioning on $\mathcal F_a$.
The marginal density of the cosine is therefore bounded below by
$c_{\kappa,h}(1-u'^2)^{-1/2}$ for almost every $-1<u'<1$.
A joint $L^2$ density on the bounded box would have an $L^2$
marginal by Cauchy--Schwarz. This excludes every $q\ge2$.
\end{proof}

\subsection{Recovery of the welding path from the noise}\label{sec:18-7}
The preceding laws are conditional on the full past
$\mathcal F_t$. How much would change if we observed only $X_0$
and the Brownian coordinates up to $t$? Equation \eqref{it6:defect}
expresses the mean square error as a limit of explicit remainders.
We shall show that recovery of a single nonzero linear combination
of scores, at a single positive time, is equivalent to recovery of
the whole path.

\passage{sub:18-7-1}
\label{ni:ch}

Recall that $\mathcal H_t$ is the completion of
$\sigma(X_0,W_s(v):0\le s\le t,\,v\in H)$.

\begin{definition}\label{ni:rec}
For $f\in L^2(\nu;\mathbb C)$ put
\[
 d_t(f)=\E|f(X_t)-\E[f(X_t)\mid\mathcal H_t]|^2,\qquad
 L^{\rm rec}_t=\{f:d_t(f)=0\}.
\]
We call $f$ recoverable at time $t$ if $f\in L^{\rm rec}_t$.
\end{definition}

Let $I=\{n\in\Z:|n|\ge2\}$, $u_n=l_n/\sqrt{\omega_n}$ and
$S_n=\rho_{u_n}$ as in Sections~\ref{sec:10-2} and~\ref{sec:10-3}.
Write $a_j$ for the coefficients of the normalized interior map
$f_h(w)=w(1+\sum_{j\ge1}a_jw^j)$ in \eqref{fd:normal}.
For $T>0$ and $0\ne b\in\ell^2(I)$ consider
$F_b=\sum_{n\in I}b_nS_n$. The series converges in $L^2(\nu)$
by the orthogonality and uniform norm bounds of
Section~\ref{sec:10-3}.

There are two steps from a score to the path. We first recover
all coefficients of the normalized map and then use the angular
drift to recover the inverse marks.

The closed spaces $L^{\rm rec}_t$ are stable under conjugation
and measurable functions of finitely many members whenever the
result is square integrable. By \eqref{it6:defect} and
\eqref{it6:tail}, $d_t(f)$ is nondecreasing in $t$, so the
spaces decrease. For a square integrable tensor $Y$ define
$d_t(Y)=\sum_j d_t(Y_j)$ using its components in an orthonormal
basis. Parseval's identity makes this independent of the basis.
We can differentiate a recoverable function if we shorten the
time interval by an arbitrarily small amount.

\begin{lemma}\label{ni:inv}
For $0<s<T$ and $v\in H$,
\[
 D_v(L^{\rm rec}_T\cap\Dom D)\subset L^{\rm rec}_s .
\]
\end{lemma}
\begin{proof}
Fix $f\in L^{\rm rec}_T\cap\Dom D$. Let the order of the
remainder tend to infinity in \eqref{it6:recurse}. The majorant
$2\|DP_r f\|_2^2$ has integral $\|f\|_2^2-\|P_Tf\|_2^2$
by \eqref{it6:smoothing}. Thus
\[
 0=d_T(f)=2\int_0^T d_{T-r}(DP_r f)\,\dd r
       \ge2\int_0^{T-s}d_s(DP_r f)\,\dd r .
\]
Choose $r_i\downarrow0$ with $d_s(DP_{r_i}f)=0$.
By spectral calculus,
\[
 \|DP_{r_i}f-Df\|_2=\|(P_{r_i}-I)A^{1/2}f\|_2\longrightarrow0 .
\]
Closedness of $L^{\rm rec}_s$ and contraction with $v$ give the
claim.
\end{proof}

Write $\ell_n$ and $L_n^{(0)}$ for the coefficient operators of
Section~\ref{sub:3-5-2}. Recall that the holomorphic score polynomial
is $t_k=L_{-k}^{(0)}1$ for $k\ge1$.

\begin{lemma}\label{ni:coeff}
For $k\ge1$,
\[
 t_k\in L^{\rm rec}_T\ \Longrightarrow\ a_j\in L^{\rm rec}_s
       \quad (j\ge1,\ 0<s<T).
\]
\end{lemma}
\begin{proof}
Every finite word of Fourier derivatives of a coefficient polynomial
is again a polynomial, by Lemma~\ref{lem:mark-action}. Each belongs
to $\Dom D$ by Proposition~\ref{mey:sc}. On holomorphic polynomials
the action is $\partial_n=\ii\ell_n$ for $|n|\ge2$. Taking
the first-order terms of the Virasoro relations gives
\[
 \ell_1=\tfrac15[\ell_3,\ell_{-2}],\qquad
 \ell_{-1}=\tfrac15[\ell_2,\ell_{-3}].
\]
Hence any fixed word in the nonzero $\ell_n$
applied to $t_k$ belongs to $L^{\rm rec}_s$, by Lemma~\ref{ni:inv} on a
finite subdivision of $[s,T]$.

For $k\ge2$ the commutator in \cite[(8.14)]{D} gives, since
$(k-1)-k=-1$ and $L_{k-1}^{(0)}1=0$,
\[
 \ell_{k-1}t_k=[L_{k-1}^{(0)},L_{-k}^{(0)}]1
        =(2k-1)t_1,\qquad t_1=2a_1 .
\]
The coefficient formula \cite[(8.5)]{D} at index $-1$ gives
\[
 \sum_{j\ge1}(\ell_{-1}a_j)w^{j+1}
     =(f_h)'(w)-1-2a_1 f_h(w),\qquad
 (j+2)a_{j+1}=\ell_{-1}a_j+2a_1a_j .
\]
Indeed $f'_h(v)^2/f_h(v)^2=v^{-2}+2a_1v^{-1}+O(1)$, so
\[
 \underset{v=0}{\operatorname{Res}}\,
 \frac{f_h(w)^2 f'_h(v)^2}{f_h(v)^2(f_h(v)-f_h(w))}
 =-1-2a_1f_h(w).
\]
For $0<|w|$ sufficiently small, univalence shows that the only
other pole inside the contour of \cite[(8.5)]{D} is $v=w$.
Its residue is $f'_h(w)$.
Thus $a_1=t_1/2$ is recoverable at every earlier time. If the
same holds for $a_j$, choose $s<s'<T$ and apply the derivative
argument to $a_j$ from $s'$ down to $s$. The recursion gives
$a_{j+1}\in L^{\rm rec}_s$, completing the induction.
\end{proof}

We pass from the coefficients of the normalized map to the
inverse angles by means of the drift in \eqref{rig:mark}. For
fixed $z$ let $Z_t=\exp(\ii Y_t^z)$, and for
$\zeta=e^{\ii y}$ set
\[
 c_t(\zeta)=\ii\zeta B(X_t,y)-\tfrac12\zeta,\qquad
 \sigma(\zeta)=-\ii\sqrt2\,\zeta k_y .
\]
The latter is a vector in the complexification of $H$. Contraction
with the real noise is componentwise. Equation \eqref{rig:mark}
gives $\dd Z_t=c_t(Z_t)\,\dd t+\sigma(Z_t)\,\dd W_t$.

\begin{proposition}\label{ni:predict}
If $B(X_t,\cdot)$ is $\mathcal H_t$-measurable with values in
$C(\T)$ for each $0<t<T$, then
\[
 \E|Z_t-\E[Z_t\mid\mathcal H_t]|^2=0\qquad(0\le t<T).
\]
\end{proposition}
\begin{proof}
Write $\widehat V_s=\E[V_s\mid\mathcal H_s]$ for the projection
of a bounded predictable process, using the predictable version
for $\dd s\,\dd\Prob$-almost every $(s,\omega)$. With $c_s^Z=c_s(Z_s)$ and
$\sigma_s^Z=\sigma(Z_s)$,
\[
 \widehat Z_t=Z_0+\int_0^t\widehat{c_s^Z}\,\dd s+
                         \int_0^t\widehat{\sigma_s^Z}\,\dd W_s .
\]
We use the continuous version on the right.
Indeed for a step starting at $u$, the future noise increments
are independent of $\mathcal F_u$. Conditioning replaces the step
coefficient by its projection at $u$ in both integrals. Approximation
in the predictable $L^2$ norm gives the formula.

Set $v(t)=\E|Z_t-\widehat Z_t|^2
=\E|Z_t|^2-\E|\widehat Z_t|^2$. It\^o's formula for the two
squared norms gives, for almost every $t<T$,
\[
 v'(t)=2\operatorname{Re}\E\big[\overline{Z_t-\widehat Z_t}
                  (c_t^Z-\widehat{c_t^Z})\big]
           +\E\|\sigma_t^Z-\widehat{\sigma_t^Z}\|^2.
\]
Let $\mu_t$ be the conditional distribution of $Z_t$ given
$\mathcal H_t$. On the product $\mu_t\otimes\mu_t$ write
$d=|\zeta-\eta|$. The field $c_t$ is the same for both arguments.
By the estimate following \eqref{fi:stieltjes} and
$\|k_x-k_y\|^2=2(K(0)-K(x-y))$,
\[
 |c_t(\zeta)-c_t(\eta)|\le C_\kappa d\log(e^2/d),\qquad
 \|\sigma(\zeta)-\sigma(\eta)\|^2\le C d^2\log(e^2/d).
\]
For the latter bound split the Fourier series at $1/d$ when $d<1$.
For $A=a(Z_t)$, $C=b(Z_t)$ with bounded
$\mathcal H_t$-measurable continuous functions $a,b$,
\[
 \E[\overline{A-\widehat A}(C-\widehat C)\mid\mathcal H_t]
 =\tfrac12\iint\overline{a(\zeta)-a(\eta)}
       (b(\zeta)-b(\eta))\,\mu_t(\dd\zeta)\mu_t(\dd\eta).
\]
Apply this with $a(\zeta)=\zeta$, $b=c_t$, and componentwise
with $a=b$ a coordinate of $\sigma$. Concavity gives
\[
 v'(t)\le C_\kappa\E\iint d^2\log(e^4/d^2)\,\dd\mu_t\,\dd\mu_t
       \le C_\kappa' v(t)\log(e^4/v(t)),
 \qquad \E\iint d^2\,\dd\mu_t\,\dd\mu_t=2v(t).
\]
Since $0\le v\le1$, the function $u\mapsto u\log(e^4/u)$
is increasing on the required range. Starting from $v(0)=0$,
for $0<\epsilon<1$ we obtain
\[
 \int_\epsilon^{v(t)+\epsilon}
   \frac{\dd u}{u\log(e^4/u)}\le C_\kappa't .
\]
The integral diverges as $\epsilon\downarrow0$ if $v(t)>0$.
Hence $v(t)=0$ for all $t<T$.
\end{proof}

\passage{sub:18-7-2}

We now compare a single observation at time $T>0$ with
recovery of the entire path. Recall that $F_b=\sum_{n\in I}b_n S_n$
for $0\ne b\in\ell^2(I)$.

\begin{theorem}\label{ni:one}
The error of $F_b$ is
\begin{equation}\label{ni:scores}
 d_T(F_b)=\sum_{n\in I}|b_n|^2d_T(S_n).
\end{equation}
Moreover,
\begin{equation}\label{ni:equiv}
 d_T(F_b)=0\ \Longleftrightarrow\ d_T(a_1)=0
 \ \Longleftrightarrow\
 \mathcal F_t=\mathcal H_t\ \text{for every }t\ge0 .
\end{equation}
\end{theorem}
\begin{proof}
\emph{Separating the scores.}
Write $U_\theta f(h)=f(h\circ R_\theta)$. The right rotation
commutes with $P_t$ by invariance of the horizontal form.
As in the proof of \eqref{ts:mean}, each horizontal derivative
adds a unitary rotation in its tensor slot. Thus the norm in
\eqref{it6:tail} is invariant, and passage to the limit gives
$d_T(U_\theta f)=d_T(f)$. The normalized interior map transforms
as $f_{h\circ R_\theta}(w)=e^{-\ii\theta}f_h(e^{\ii\theta}w)$.
Consequently \eqref{fd:stress} and \eqref{fd:rho} give
$U_\theta S_n=e^{-\ii n\theta}S_n$. Denote the Hermitian form
associated with $d_T$ by $d_T(f,g)$. For $n\ne l$,
\[
 d_T(S_n,S_l)
 =\int_\T e^{\ii(l-n)\theta}d_T(S_n,S_l)\,\lambda(\dd\theta)=0 .
\]
This proves \eqref{ni:scores} on finite sums. Pass to $F_b$ using
$d_T(g)\le\|g\|_2^2$.

If the error vanishes, choose $k=|n|$ with $b_n\ne0$.
By \eqref{fd:rho} and conjugation $t_k\in L^{\rm rec}_T$. Starting instead
from $a_1\in L^{\rm rec}_T$ gives the same conclusion with $k=1$.
Lemma~\ref{ni:coeff} puts every coefficient in $L^{\rm rec}_s$ for $0<s<T$.
For each fixed $s$, all coefficients $a_j(X_s)$ are therefore
$\mathcal H_s$-measurable simultaneously. By \eqref{fd:stress}
and \eqref{fd:rho} the same holds for the Fourier coefficients
of $B(X_s,\cdot)$ in Section~\ref{sec:10-4}. The Fej\'er sums converge in $C(\T)$
almost surely. Proposition~\ref{ni:predict} now applies.

For a countable dense set of labels all the inverse angles at
any fixed $s<T$ are recovered. The evaluations of the inverse
homeomorphism on that set generate the state sigma-field. Thus
$d_s(g)=0$ for every $g\in L^2(\nu)$ and every $0<s<T$.

\emph{Extension to arbitrary horizons.}
For every $l>0$ and deterministic $a\ge0$, stationarity gives
\[
 (X_{a+t},W_{a+t}-W_a)_{0\le t\le l}
     \ \stackrel{\rm law}{=}\ (X_t,W_t)_{0\le t\le l}
\]
in the coordinates of a countable orthonormal basis. Indeed the
construction of $W$ in Theorem~\ref{ito:noise} uses the same
state coefficients against the increments in \eqref{rig:mark}
on each such interval. For finite projections this follows by
predictable sums, and the isometry gives the limit.
Choose $l<T$. At every $0\le t\le l$ the
state $X_{jl+t}$ is consequently measurable with respect to
$X_{jl}$ and the noise increments from $jl$ to $jl+t$.
Indeed the measurable factorization of each $X_t$ through
$(X_0,W|_{[0,t]})$ holds for the shifted variables by equality
of the joint laws. Induction recovers every state at deterministic
times.
Continuity then gives the completed natural filtration from
countably many such observations. If one takes the right-continuous
augmentation, use $\bigcap_{u>t}\mathcal H_u=\mathcal H_t$, since
$\mathcal H$ is a Brownian filtration initially enlarged by the
independent $X_0$. Hence $\mathcal F_t=\mathcal H_t$ for all $t$.
This equality implies both zero errors.
\end{proof}

\passage{sub:18-7-3}

If recovery fails, the error in \eqref{it6:lap} is positive
for each nonzero linear combination of scores. Where in the
spectrum of $A$ does this energy lie? To answer this question we
pass from $\mathcal Q_\alpha$ to its action on trace class
operators. Work on $L^2(\nu;\mathbb C)$ with the
complexifications of $\mathcal Q_\alpha$ and $C_\alpha$.
Fix $\alpha>0$, let $(e_i)$ be an orthonormal basis of $H$ and
put $V_{i,r}=\sqrt2 D_{e_i}P_r$. For a positive trace class
operator $J$ define
\[
 \mathcal T_\alpha J
  =\sum_i\int_0^\infty e^{-\alpha r} V_{i,r}J V_{i,r}^*\,\dd r .
\]
The integral and sum converge in trace norm by spectral
decomposition of $J$ and \eqref{it6:smoothing}. For $f\in L^2(\nu;\mathbb C)$
start with $J_0$ the rank at most one operator $ff^*$ and set
$J_{m+1}=\mathcal T_\alpha J_m$. Let $E_A$ be the spectral
resolution of $A$. Write $\mathcal K_{0,1}$ for the first
horizontal layer, the closed linear span of the scores $S_n$ in
$L^2$, and
$\sigma_{\rm ess}$ for the essential spectrum.

\begin{proposition}\label{ni:trace}
For $0\le R<\infty$,
\begin{align}
 \sum_{m\ge0}\operatorname{tr}(E_A([0,R])J_m)
       &\le(1+2R/\alpha)\|f\|_2^2,\label{ni:escape}\\
 \lim_m\operatorname{tr}J_m
       &=\alpha\int_0^\infty e^{-\alpha t}d_t(f)\,\dd t .
 \label{ni:lim}
\end{align}
If $\mathcal H_t\ne\mathcal F_t$ for some $t$, the limit in
\eqref{ni:lim} is positive for every nonzero $f\in\mathcal K_{0,1}$
and
\[
 \|C_\alpha\|=1,\qquad
 1\in\sigma_{\rm ess}(C_\alpha),\qquad
 \ker(\operatorname{Id}-C_\alpha)=\{0\}.
\]
\end{proposition}
\begin{proof}
For bounded $C$ the trace pairing gives
$\operatorname{tr}(C\mathcal T_\alpha J)=
\operatorname{tr}(\mathcal Q_\alpha(C)J)$ by \eqref{it6:Q}.
Use Theorem~\ref{it6:fixed} to get
\[
 \operatorname{tr}J_m=\langle\mathcal Q_\alpha^m(\operatorname{Id})f,f\rangle_2,
 \qquad
 \operatorname{tr}J_m-\operatorname{tr}J_{m+1}
  =\operatorname{tr}\big(\alpha(\alpha+2A)^{-1}J_m\big).
\]
The first identity gives \eqref{ni:lim}. For the second, use
\[
 \alpha(\alpha+2A)^{-1}\ge
      \frac{\alpha}{\alpha+2R}E_A([0,R])
\]
and sum the trace differences to obtain \eqref{ni:escape}.
Theorem~\ref{ni:one} gives strict positivity in the stated case.
If $0<\|C_\alpha\|<1$, then $C_\alpha/\|C_\alpha\|$ is a larger
positive fixed contraction, contrary to maximality. Finally
$\operatorname{Id}-C_\alpha\ge\alpha(\alpha+2A)^{-1}$ has zero kernel.
Thus $1$ belongs to the spectrum but is not an eigenvalue.
For a self-adjoint operator each isolated spectral point is an
eigenvalue, so $1\in\sigma_{\rm ess}(C_\alpha)$.
\end{proof}

Thus any positive limiting trace must leave every bounded
spectral interval. Whether $d_T(a_1)$ vanishes remains open.
In Chapter~\ref{pt:VII} we study the fluctuations of time integrals
of the scores. The martingale approximation uses the full path
filtration and applies in either case.

\EndHeading{Notes and comments}
For differentiation on manifold path spaces and the role of
parallel transport see Elworthy and Li \cite{EL}. The martingale
proof of the logarithmic Sobolev inequality follows the method of
Hsu \cite{Hsu}. In the present setting the differential at the
initial time takes values in the full frame, whereas the noise
acts only in the horizontal directions. This distinction accounts
for the correction in the differentiated heat equation.

For the classical identification of the martingale integrand
by the Wiener derivative see Nualart \cite[Proposition 1.3.14]{N}.
In Corollary~\ref{pa6:clark} the derivative is defined on
the welding path space. Proposition~\ref{it6:two} compares
its predictable projection with that for the noise filtration.

The chronological expansion goes back to Veretennikov and Krylov
\cite{VK}. Its relation to the information carried by a noise is
discussed by Le Jan and Raimond \cite{LR}. Theorem~\ref{ni:one}
reduces equality of the two filtrations to the vanishing of
$d_T(a_1)$. Whether this error vanishes remains open.

For the substitution formula on Wiener space see Nualart and
Pardoux \cite{hx:NP} and Nualart \cite{N}. Here the adjoint formula
\eqref{hx:adjrep} involves the covariant derivative of a predictable
integrand. The connection term in \eqref{hx:commute} affects even
the domain of deterministic first integrals.
\chapter{Limit theorems and large deviations}\label{pt:VII}

We shall consider the response diffusion on three scales.
Over a long interval the variance of a time integral is governed
by the inverse of the generator. Over a short interval the cost
of moving the welding is given by the energy of a horizontal
control. Finally, as the welding parameter tends to zero, loop
Loewner energy governs the shape of a single observation. The
limiting welding is a random disc automorphism constant in time.
On a shorter time scale the scores have a nonconstant Gaussian
limit.

\section{Long time fluctuations}\label{ch:19}

Let $E$ be the space of orientation preserving homeomorphisms of $\T$
with the uniform topology. Let $X=X^\kappa$ be the stationary diffusion of
Section~\ref{sec:2-5} with marginal law $\nu=\nu_\kappa$,
$0<\kappa\le4$. We use the unit clock. Thus $P_t=e^{-tA}$,
$A=\delta D$ and $\mathcal E(u)=\|Du\|_2^2$. Write $\lambda$
for normalized angular length on $\T=\R/(2\pi\Z)$ and
$\rho_j=\delta e_j$ for the scores in the real frame
\eqref{fd:real}. For a centered $f\in L^2(\nu)$ put
\[
 F_t=\int_0^t f(X_s)\,\dd s .
\]
The ergodic theorem gives $F_t/t\to0$ almost surely. To decide
whether $\E F_t^2=O(t)$ it will suffice to consider the average
of $f$ under right rotations. We then compare integration of
a field along the path with integration of its divergence against
time. The two Brownian limits are independent, but the iterated
integrals retain a term depending on the order of integration.

\subsection{Ergodic theorems on the space of paths}\label{sec:19-1}
We first prove an ergodic theorem uniform in the upper
limit of integration. For inverse arcs we can also take the
supremum over the endpoints. This permits the arc to be chosen
after the path has been observed.

\passage{sub:19-1-1}
\label{limits:70}

Denote the stationary path law of $X$ by $\Prob$. Unless we use
Fourier coordinates, functions and pairings are real.

For the uniform statements equip $E$ with the complete metric
\[
 d_E(h,g)=d_\infty(h,g)+d_\infty(h^{-1},g^{-1}),
\]
where $d_\infty$ uses angular distance. The space is Polish.
Indeed, pairs of mutually inverse
continuous maps form a closed subset of the product, and the
orientation is locally constant there. This metric induces the
original topology. For $T>0$ and $0\le t\le1$ put
\[
 L_T(t)=\frac1T\int_0^{Tt}\delta_{X_s}\,\dd s,
 \qquad L_T(t)f=\frac1T\int_0^{Tt} f(X_s)\,\dd s .
\]
Here $\delta_h$ is unit mass at $h$. For finite positive measures
$\eta,\xi$ of mass at most one use the bounded Lipschitz distance
\[
 d_{\rm BL}(\eta,\xi)
   =\sup_{\|f\|_\infty\le1,\ \operatorname{Lip}_{d_E}(f)\le1}
                   |\eta f-\xi f|.
\]

For a positively oriented arc $I$ set $p_I(h)=\lambda(h^{-1}(I))$. Parametrize $I$ by
its first endpoint and its length in $[0,2\pi]$. The two endpoint
lengths denote the empty arc and the entire circle. Write $\mathcal B_m$ for the functions of
the form
\[
 h\longmapsto \phi(p_{I_1}(h),\ldots,p_{I_m}(h)),
 \qquad \phi:[0,1]^m\to[-1,1],\quad \operatorname{Lip}(\phi)\le1
\]
with the sum distance on the cube. Take the supremum over arcs and
functions using countable dense families. Continuity in these arc
parameters and uniform approximation on the cube give the same supremum.

Let $\vartheta_s$ be the forward time shift, $(\mathcal F_t)$
the completed natural filtration and $\mathcal F_\infty$ the
completed path sigma-field. Mixing of $P_t=e^{-tA}$ passes to
the shifts as follows.
\begin{lemma}\label{lim65:mix}
For $U,V\in L^2(\mathcal F_\infty,\Prob)$, as $s\to\infty$,
\[
 \E[U(V\circ\vartheta_s)]\longrightarrow \E U\,\E V .
\]
\end{lemma}
\begin{proof}
First take $U$ measurable up to time $r$ and $s>r$. For
$u(X_r)=\E[U\mid X_r]$ and $v(X_0)=\E[V\mid X_0]$, the Markov
property gives
\[
 \E[U(V\circ\vartheta_s)]=\langle u,P_{s-r}v\rangle_2
          \longrightarrow \E U\,\E V
\]
by the spectral theorem and $\ker A=\R1$. For general $U$ replace
it by its conditional expectation up to $r$. The resulting error
is bounded uniformly in $s$ by
$\|U-\E[U\mid\mathcal F_r]\|_2\|V\|_2$.
\end{proof}

\passage{sub:19-1-2}

\begin{theorem}\label{lim65:averages}
For each $f\in L^1(\nu)$, almost surely as $T\to\infty$,
\begin{align}
 \sup_{0\le t\le1}|L_T(t)f-t\E_\nu f|&\longrightarrow0,
                       \label{lim65:strong}\\
 \sup_{0\le t\le1}d_{\rm BL}(L_T(t),t\nu)&\longrightarrow0,
                       \label{lim65:weak}\\
 \sup_{0\le t\le1}\sup_{g\in\mathcal B_m}
              |L_T(t)g-t\E_\nu g|&\longrightarrow0\qquad(m\ge1).
                       \label{lim65:arc}
\end{align}
\end{theorem}
\begin{proof}
Apply the pointwise ergodic theorem \cite{lim65:B} for $\vartheta_1$
to $\int_0^1 f(X_s)\,\dd s$. The shift is ergodic by
Lemma~\ref{lim65:mix}. With $Y_j=\int_j^{j+1}|f(X_s)|\,\dd s$,
\[
 \sum_{j\ge1}\Prob\{Y_j>\epsilon j\}
     \le\epsilon^{-1}\E_\nu |f|.
\]
Thus $Y_j/j\to0$ almost surely. Filling the last unit interval
gives $H_u/u\to0$ for $H_u=\int_0^u(f(X_s)-\E_\nu f)\,\dd s$.
For every $a>0$ and $T>a$,
\[
 T^{-1}\sup_{u\le T}|H_u|\le
 T^{-1}\sup_{u\le a}|H_u|+\sup_{u\ge a}|H_u|/u.
\]
Let $T\to\infty$ and then $a\to\infty$ to obtain \eqref{lim65:strong}.

Choose compact $K_j\subset E$ with $\nu(K_j^c)<1/j$. On $K_j$
the restricted Lipschitz class has a finite $1/j$-net for the
uniform distance, with representatives in the class on $E$.
Use \eqref{lim65:strong} on these representatives and
$\mathbf1_{K_j^c}$ simultaneously for all $j$. The approximation
error for the difference of integrals is bounded by
\[
 2/j+2L_T(1)\mathbf1_{K_j^c}+2\nu(K_j^c).
\]
Taking the upper limit in $T$ and then letting $j\to\infty$
gives \eqref{lim65:weak}.

For \eqref{lim65:arc} let $r=d_\infty(h^{-1},(h')^{-1})$.
If $r<\pi$, choose lifts of the inverse maps differing by at most
$r$. Subtraction at the two endpoints gives
$|p_I(h)-p_I(h')|\le2r/(2\pi)$ for every $I$. For $r=\pi$
this follows from $0\le p_I\le1$. Hence for $g\in\mathcal B_m$,
\[
 |g(h)-g(h')|\le \frac m\pi d_\infty(h^{-1},(h')^{-1}),
 \qquad
 \sup_{g\in\mathcal B_m}|L_T(t)g-t\E_\nu g|
 \le(1\vee(m/\pi))d_{\rm BL}(L_T(t),t\nu).
\]
Finally, by left rotation invariance,
\[
 \E_\nu p_I=\int_\T\Prob\{X_0(x)\in I\}\lambda(\dd x)=\lambda(I).
\]
\end{proof}

Taking $m=1$ and $\phi(x)=x$ yields
\[
 \sup_{I,\,0\le t\le1}|L_T(t)p_I-t\lambda(I)|\longrightarrow0
 \quad\text{almost surely}.
\]

\subsection{Variance of an additive functional}\label{sec:19-2}
To estimate the variance we use the commutator of two horizontal
directions. It differentiates along the right rotation orbit.
The resulting bound controls every component except the orbit
average.

\passage{sub:19-2-1}

Write $U_\alpha f(h)=f(h\circ R_\alpha)$ for right rotation,
$R_\alpha(x)=x+\alpha$. On the complexified $L^2(\nu)$ put
\[
 f_k=\int_\T e^{-\ii k\alpha}U_\alpha f\,\lambda(\dd\alpha)
       \quad(k\in\Z).
\]
In particular $f_0$ is the average over the right rotation orbit.
These projections reduce $A$ by Section~\ref{sec:10-2}. For
$f\in L^2_0(\nu)$, real or complex, set
\[
 v_f(T)=\frac{1}{2T}\E\left|\int_0^T f(X_s)\,\dd s\right|^2,
 \qquad \mu_f(B)=\|E_A(B)f\|_2^2 ,
\]
where $E_A$ is the spectral resolution of $A$.
We use the convention $\|f\|_{-1}^2=\int_{(0,\infty)}
x^{-1}\mu_f(\dd x)$, allowing the value $+\infty$. We extend
$\mathcal E$ to complex functions by adding the energies of the
real and imaginary parts.

\begin{lemma}\label{lim65:br}
For $w\in\Dom D$ of right rotation weight $k\ne0$,
\[
 |k|\|w\|_2^2\le C_\kappa\mathcal E(w).
\]
\end{lemma}
\begin{proof}
For a smooth cylinder $v$ write $\partial_j=D_{l_j}$ as in
Section~\ref{sec:3-1}. Transpose one derivative in each
product in \eqref{eq:witt}. With the Hermitian scalar product,
\begin{align*}
 4|\langle v,\partial_0v\rangle_2|
 &=|\langle v,[\partial_2,\partial_{-2}]v\rangle_2|\\
 &\le\sum_{j=2,-2}
   \big(\|\partial_{-j}v\|_2+
       \|\rho_{l_j}\|_\infty\|v\|_2\big)\|\partial_{-j}v\|_2\\
 &\le C_\kappa\big(\mathcal E(v)+\|v\|_2\sqrt{\mathcal E(v)}\big).
\end{align*}
The scores at these two frequencies are bounded by
\eqref{fd:rho} and Lemma~\ref{fd:ward}. Apply the inequality to
finite Riemann sums for the $k$-th projection of $v$. Rotation of
a cylinder is again a cylinder, with continuous dependence in
the form graph and in the graph of $\partial_0$, by the smooth
weight formula of Section~\ref{sec:1-1}. The sums and their
$\partial_0$ derivatives converge to $v_k$ and $\ii k v_k$,
respectively, by integration by parts in $\alpha$. The projections
are contractions in the form graph. Approximation of $w$ by
cylinders followed by projection now gives
\[
 4|k|\|w\|_2^2
 \le C_\kappa\big(\mathcal E(w)+\|w\|_2\sqrt{\mathcal E(w)}\big).
\]
Absorb $2\|w\|_2^2$ using Young's inequality and $|k|\ge1$.
\end{proof}

\passage{sub:19-2-2}

Let $f\in L^2_0(\nu)$ be real and put $g=f-f_0$.

\begin{theorem}\label{lim65:variance}
There exists $c_\kappa>0$ such that for $t\ge0$ and $T>0$,
\begin{align}
 \|P_t f_k\|_2&\le e^{-c_\kappa |k|t}\|f_k\|_2
                         \quad(k\ne0),\label{lim65:rot}\\
 v_f(T)&\uparrow\|f\|_{-1}^2\quad(T\to\infty),\label{lim65:var}\\
 0\le v_f(T)-v_{f_0}(T)
 &\le c_\kappa^{-1}\sum_{k\ne0}\frac{\|f_k\|_2^2}{|k|}.
                         \label{lim65:orbit}
\end{align}
There is a unique $u\in\Dom A$ with $\E_\nu u=0$ and $Au=g$. It satisfies
\[
 \|u\|_2^2\le c_\kappa^{-2}\sum_{k\ne0}|k|^{-2}\|f_k\|_2^2,
 \qquad
 0\le\|g\|_{-1}^2-v_g(T)\le T^{-1}\|u\|_2^2 .
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lim65:br} to the reducing subspace of weight $k$.
The spectrum of the restriction of $A$ lies in
$[c_\kappa |k|,\infty)$, giving
\eqref{lim65:rot}. By stationarity and symmetry,
\begin{align*}
 v_f(T)&=\int_0^T (1-s/T)\langle f,P_s f\rangle_2\,\dd s\\
 &=\int_{(0,\infty)}\left(1-\frac{1-e^{-Tx}}{Tx}\right)
                            \frac{\mu_f(\dd x)}x .
\end{align*}
Monotone convergence gives \eqref{lim65:var}, allowing infinity.
The spectral lower bound and orthogonality give
\[
 v_f(T)-v_{f_0}(T)=\sum_{k\ne0}v_{f_k}(T)
 \le\sum_{k\ne0}\frac{\|f_k\|_2^2}{c_\kappa |k|},\qquad
 \|A^{-1}f_k\|_2\le\frac{\|f_k\|_2}{c_\kappa |k|}.
\]
Consequently
$u=\sum_{k\ne0}A^{-1}f_k$ converges in the graph of $A$, has the
asserted norm bound and satisfies $Au=g$. Uniqueness follows from $\ker A=\R1$. Finally
\[
 \|g\|_{-1}^2-v_g(T)
 =T^{-1}\int_{(0,\infty)}(1-e^{-Tx})x^{-2}\mu_g(\dd x)
 \le T^{-1}\|u\|_2^2 .
\]
\end{proof}

Thus $\E F_T^2=O(T)$ if and only if $\|f_0\|_{-1}<\infty$.
This holds in particular for $f$ of mean zero on almost every
rotation orbit. For $f=p_I-\lambda(I)$, however, $f_0=f$.
The inverse arc therefore requires a separate analysis.

\subsection{Joint limits of integrals and their iterates}\label{sec:19-3}
Let $\Pi$ denote orthogonal projection in $L^2(\nu;H)$ onto the
closure of the gradients. In the martingale approximations of
Section~\ref{sec:14-4} the integrated divergence uses $\Pi V$ and
the line integral uses $(I-\Pi)V$. Orthogonality accounts for
the independence in the limit. To detect the dependence at
finite times we integrate one process against the other.

\passage{sub:19-3-1}
\label{limits:71}

Fix $d$ real fields $V_i\in L^2(\nu;H)$, $1\le i\le d$. In the
notation of Sections~\ref{sec:12-4} and \ref{sec:14-3}, put
\[
 Z^i(t)=\mathcal I_t(\partial^* V_i),\qquad
 S^i(t)=S_t(V_i),\qquad M^i(t)=J_t(V_i)=Z^i(t)+S^i(t).
\]
Write $Y=(Z,S)$, $Y_T(t)=T^{-1/2}Y(Tt)$ and similarly for each
component and for $M$. For a partition of $[0,1]$ with consecutive
points $u,v$ put $\Delta_{uv}F(t)=F(v\wedge t)-F(u\wedge t)$.
We denote by $A_T^{ij}$ the limit, when it exists, of the
symmetric sums
\begin{equation}\label{lim66:sum}
 \sum_{[u,v]}
 \frac{Y_T^i(u\wedge t)+Y_T^i(v\wedge t)}2
              \Delta_{uv}Y_T^j(t),\qquad 1\le i,j\le2d .
\end{equation}
The limit is taken in probability in $C[0,1]$ as the mesh of
the deterministic partitions tends to zero. Define two $d$ by $d$ matrices
\[
 Q_{ij}=\langle\Pi V_i,\Pi V_j\rangle_2,\qquad
 R_{ij}=\langle(I-\Pi)V_i,(I-\Pi)V_j\rangle_2.
\]
Let $B,C$ be independent Brownian vectors with covariance matrices
$2Q,2R$ at time one on an independent probability space. Put
\[
 Y_\infty=(B,C),\qquad
 A_\infty^{ij}(t)=\int_0^t Y_\infty^i(s)\circ\dd Y_\infty^j(s),
 \qquad
 K=\begin{pmatrix}0&-Q\\ Q&0\end{pmatrix}.
\]

We use the convergence of \eqref{fl:mix} throughout this subsection.
For each bounded $\mathcal F_\infty$-measurable weight and each
bounded continuous test $\varphi$, the expectation of the weighted test converges to
the mean weight times the limiting expectation.

\passage{sub:19-3-2}

Fix $T$. Write $\widehat M_T^i(s)=T^{-1/2}\widehat J_{Ts}(V_i)$
for the reversed martingale on this horizon. Set
$\widehat Z_T^i(s)=Z_T^i(1)-Z_T^i(1-s)$. This is the
rescaled additive integral on the reversed path. Indeed for
$G\in L^2(\nu)\cap\dot H^{-1}$ we have
\[
 \mathcal I_{Ts}(G)\circ\mathfrak r_T
       =\mathcal I_T(G)-\mathcal I_{T(1-s)}(G).
\]
Reversibility and \eqref{en:max} extend this identity to
$G=\partial^* V_i$ in $L^2(\Prob;C[0,1])$. In particular
$\widehat Z_T^i$ is adapted to the reversed filtration.
The forward and backward decomposition \eqref{en:fbid} gives
\begin{equation}\label{lim66:pair}
 \widehat M_T^i(s)=2\widehat Z_T^i(s)
                       -M_T^i(1)+M_T^i(1-s).
\end{equation}
For continuous semimartingales use $\circ\,\dd$ in the
Stratonovich sense. For the pairs involving $Z_T$, use the
symmetric sums of \eqref{lim66:sum}.

\begin{proposition}\label{lim66:zz}
For $1\le i,j\le d$ the integrals on the left exist and satisfy
\begin{align}
 \int_0^t Z_T^i\circ\dd M_T^j&=\int_0^t Z_T^i\,\dd M_T^j,
                                          \label{lim66:zm}\\
 2\int_0^t Z_T^i\circ\dd Z_T^j
 &=\int_0^t Z_T^i\,\dd M_T^j
 + Z_T^i(1)\big(\widehat M_T^j(1)-\widehat M_T^j(1-t)\big)
 \notag\\
 &\hspace{12mm}-\int_{1-t}^1\widehat Z_T^i\,\dd\widehat M_T^j .
                                          \label{lim66:rev}
\end{align}
The right sides use ordinary It\^o integrals in the respective
filtrations.
\end{proposition}
\begin{proof}
Theorem~\ref{en:fb} implies
$\sum_{[u,v]}|Z_T^i(v)-Z_T^i(u)|^2\to0$ in probability.
For sums stopped at $t$, one more term is bounded by the squared
modulus of continuity at the mesh. If $\pi$ is the partition, the difference between symmetric
and left sums is bounded in absolute value by
\[
 \frac12
 \left(\sum_{\pi}|\Delta_{uv}Z_T^i(t)|^2\right)^{1/2}
 \left(\sum_{\pi}|\Delta_{uv}M_T^j(t)|^2\right)^{1/2}.
\]
The first factor tends to zero uniformly in probability and
the second is bounded in probability uniformly in $t$ by
convergence of the bracket sums. Localization gives convergence
of the left sums.

For \eqref{lim66:rev} split the increments of $2Z_T^j$ into the
forward and reversed martingale increments by \eqref{en:fbid}.
Use \eqref{lim66:zm} on the forward half. Reflect the partition
and write $Z_T^i(u)=Z_T^i(1)-\widehat Z_T^i(1-u)$ on the
reversed half. The constant term telescopes. The other sum is
the reversed symmetric sum on $[1-t,1]$. Cutting an interval in
two changes a symmetric sum by at most the product of the two
moduli of continuity at the mesh, up to a universal factor. Thus
the reversed sum converges uniformly in probability by subtraction
of two initial segments and the reversed version of
\eqref{lim66:zm}.
\end{proof}

For a pair of coordinates $U,V$ starting at zero write
$\Sigma_\pi(U,V)$ for the sum in \eqref{lim66:sum}. Then
\[
 \Sigma_\pi(U,V)(t)+\Sigma_\pi(V,U)(t)=U(t)V(t)
\]
for every partition $\pi$. This determines the integrals in the
opposite order. The
martingale pairs have ordinary Stratonovich integrals, so
bilinearity and $S=M-Z$ give existence for all the pairs of
\eqref{lim66:sum}.

\passage{sub:19-3-3}

The two It\^o integrals in \eqref{lim66:rev} use opposite time
directions. The following approximation permits a different
filtration for each pair. Let $h_T,h$ be continuous adapted
integrands, and $N_T,N$ continuous local martingales in the
respective filtrations. Write $[N]$ for the matrix of quadratic
covariations and use the uniform topology on $[0,1]$.

\begin{lemma}\label{lim66:ito}
If $(h_T,N_T)\Rightarrow(h,N)$ and
$\{\operatorname{tr}[N_T]_1\}_T$ is tight, then
\[
 \left(h_T,N_T,\int_0^\cdot h_T\,\dd N_T\right)
 \Longrightarrow \left(h,N,\int_0^\cdot h\,\dd N\right).
\]
The same holds for joint convergence of finitely many input
pairs, and for convergence in the sense of \eqref{fl:mix}.
\end{lemma}
\begin{proof}
For each fixed partition the left sums are continuous functions
of the pair. The bracket at time one of the error, for a scalar
integral, is bounded by
\[
 \omega(h_T,\delta)^2\,\operatorname{tr}[N_T]_1,
 \qquad
 \omega(h,\delta)=\sup_{|s-t|\le\delta}|h(s)-h(t)|
\]
when the mesh is at most $\delta$. For any $b,\epsilon>0$ the
probability of a uniform error larger than $\epsilon$ is bounded
by the probability that this product exceeds $b$, plus
$b/\epsilon^2$, by stopping at bracket $b$. Take first the
limit superior in $T$, then $\delta\downarrow0$ and $b\downarrow0$.
The limiting It\^o integral is approximated by the same sums.
This proves convergence with any jointly converging coordinates.
The error probabilities can also be multiplied by the norm of
any bounded path weight in \eqref{fl:mix}. Apply the argument to
bounded Lipschitz tests under normalized nonnegative weights,
then decompose a signed weight.
\end{proof}

\begin{theorem}\label{lim66:lift}
For each $T>0$ the limits in \eqref{lim66:sum} exist. As
$T\to\infty$, in the uniform path topology and in the sense of
\eqref{fl:mix},
\[
 (Y_T,A_T)\ \Longrightarrow\
 (Y_\infty,A_\infty+(\,tK\,)_{0\le t\le1}).
\]
\end{theorem}
\begin{proof}
For any finite family of fields $U_i\in L^2(\nu;H)$, the martingales
$T^{-1/2}J_{T\cdot}(U_i)$ have a joint Brownian limit with covariance
$2\langle U_i,U_j\rangle_2$ at time one in the sense of
\eqref{fl:mix}. Indeed the bracket convergence is
\eqref{lim65:strong} applied to $2\langle U_i,U_j\rangle_H$.
The stopped exponential argument in the proof of
Theorem~\ref{fl:general} uses precisely this bracket convergence
and the following bound for each fixed $r>0$,
\[
 T^{-1}\E\sup_{s\le r}|J_s(U_i)|^2\le8r\|U_i\|_2^2/T .
\]

Take the family $\Pi V_i,(I-\Pi)V_i$. By \eqref{fl:approx},
\[
 (Z_T,S_T,M_T)\Longrightarrow(B,C,B+C).
\]
The zero cross block follows from orthogonality of the two
projections. Write $\check F(t)=F(1)-F(1-t)$. Equation
\eqref{lim66:pair} adds
$(\widehat Z_T,\widehat M_T)\Rightarrow
 (\check B,\check B-\check C)$ jointly. These last two limits
use the natural filtration of the reversed Brownian increments.
Forward and reversed brackets of $M_T$ converge to
$2t(Q+R)$, by \eqref{lim65:strong} and subtraction of initial
segments. Thus Lemma~\ref{lim66:ito} applies in both time directions.

Denote right endpoint integration along the Brownian paths by
$\dd^+$. Put $L=B-C$. In the last two terms of \eqref{lim66:rev},
a reversed left sum on a reflected interval $[1-v,1-u]$ gives
\[
 B_i(1)(L_j(v)-L_j(u))-\check B_i(1-v)(L_j(v)-L_j(u))
 =B_i(v)(L_j(v)-L_j(u)).
\]
Thus their combined limit is
\[
 \int_0^t B_i\,\dd^+(B_j-C_j)
   =\int_0^t B_i\,\dd(B_j-C_j)+2tQ_{ij}.
\]
Hence the limiting integrals for the ordered pairs $(Z,Z)$,
$(Z,M)$, $(M,M)$ are respectively
\[
 \int_0^t B_i\circ\dd B_j,\qquad
 \int_0^t B_i\circ\dd(B_j+C_j)-tQ_{ij},\qquad
 \int_0^t(B_i+C_i)\circ\dd(B_j+C_j).
\]
For the first integral we averaged the forward and right endpoint
integrals. For the second we used \eqref{lim66:zm}. By the product
rule the transposed block has correction $+tQ_{ij}$. The change
of coordinates from $(Z,M)$ to $(Z,S)$ gives the correction
\[
 t\begin{pmatrix} I&0\\-I&I\end{pmatrix}
 \begin{pmatrix}0&-Q\\ Q&0\end{pmatrix}
 \begin{pmatrix} I&-I\\0&I\end{pmatrix}=tK .
\]
\end{proof}

For a single field the drift in the integral of $Z_T$ against
$S_T$ is $-\|\Pi V\|_2^2$, and reversing the order changes its
sign. Both diagonal blocks have zero correction. For ordinary
additive functionals of stationary Markov processes see
\cite{lim66:DOP}.

\passage{sub:19-3-4}

\begin{example}
Take a real $u\in\Dom A$ with $\mathcal E(u)>0$. The field $Du$
gives $Z(t)=\int_0^t Au(X_s)\,\dd s$ and
$S(t)=u(X_t)-u(X_0)$, using the continuous version. The limiting
$C$ is identically zero. The mixed integral therefore has a
deterministic limit, uniformly in probability,
\[
 \frac1T\int_0^{Tt}(u(X_s)-u(X_0))Au(X_s)\,\dd s
          \longrightarrow t\mathcal E(u).
\]
The sign here also follows directly from \eqref{lim65:strong}
applied to $uAu$ and $Au$. For the constant field $V=e_{n,c}$ put $\theta_n=\|\Pi e_{n,c}\|_2^2$. Then
the variances of $B(1)$ and $C(1)$ are $2\theta_n$ and
$2(1-\theta_n)$, while the correction to
$\int Z_T\circ\dd S_T$ is $-t\theta_n$.
Both variances are strictly positive by Lemma~\ref{fl:gain}.
\end{example}

\subsection{Winding of the inverse boundary}\label{sec:19-4}
Follow two inverse marks along the same path. The cyclic order
of the marks bounds the difference of their angular increments
by one turn. It therefore suffices to compute the variance of a
single increment. Its linear growth rate is determined by the
harmonic component of the angular differential.

\passage{sub:19-4-1}
\label{wind:ch}

Lift $(t,x)\mapsto X_t^{-1}(x\bmod 2\pi)$ continuously to the
real line, with the value at $(0,0)$ in $[0,2\pi)$, and denote
the lift by $\Theta_t(x)$. For $z\in\T$ let $q_z(h)=h^{-1}(z)$.
Recall from Theorem~\ref{hor:period} the angular differential
$V_z=-k_{q_z}$, its drift $b_z=-\delta V_z$ and the field
$Y_H=(I-\Pi)V_z$, independent of $z$. Put
\[
 \Delta_t(x)=\Theta_t(x)-\Theta_0(x),\qquad
 H_t^z=\int_0^t b_z(X_s)\,\dd s,\qquad
 \sigma_\kappa^2=2\|Y_H\|_2^2 ,
\]
with $d_n=n^3-n$ and $g_n=\alpha_\kappa+2/(n^2-1)$ as in
\eqref{hor:bounds}. The function $\Delta_t$ is periodic. Write $B_1,B_2$ for independent standard
Brownian motions on an independent probability space.
We use \eqref{fl:mix} on $C([0,1]\times\T)\times C[0,1]$,
each space being equipped with its uniform norm.

The lift exists by the lifting theorem applied to the continuous map on the simply
connected strip. Equivalently lift the trajectory at zero,
then take the increasing spatial lift with this origin.
Measurability follows by local inverse branches on rational
subdivisions, recovering first all rational values and using
continuity. Since each lift increases by $2\pi$ over a period,
\begin{equation}\label{wind:unif}
 \sup_{t\ge0}\sup_{x\in\T}|\Delta_t(x)-\Delta_t(z)|\le2\pi .
\end{equation}
The increment of the lift is independent of its initial branch.
Write $c_z=\cos q_z$, $s_z=\sin q_z$. These bounded functions belong
to $\Dom A$ by Section~\ref{sec:12-2}. Since
$V_z=c_zDs_z-s_zDc_z=-k_{q_z}$, \eqref{law:strat}
and the differential of the argument give
\[
 \Delta_t(z)=\int_0^t\big[c_z(X_s)\circ\dd s_z(X_s)
             -s_z(X_s)\circ\dd c_z(X_s)\big]=S_t(V_z).
\]
Stop inside a chart and sum over successive exits from overlapping
charts with a fixed positive angular margin. Uniform continuity gives
only finitely many exits on compact time intervals.
Since $\delta V_z=-b_z$, $\mathcal I_t(\partial^*V_z)=-H_t^z$.

\passage{sub:19-4-2}

\begin{theorem}\label{wind:main}
For each $z\in\T$, as $T\to\infty$,
\[
 \left(\frac{\Delta_{Tt}(x)}{\sqrt T},\frac{H_{Tt}^z}{\sqrt T}\right)
 \ \Longrightarrow\
 \left(\sigma_\kappa B_1(t),\sqrt{1-\sigma_\kappa^2}\,B_2(t)\right).
\]
Moreover,
\[
 \lim_{T\to\infty}\frac{\E \Delta_T(z)^2}{T}=\sigma_\kappa^2,\qquad
 0<\sum_{n\ge2}\frac{4n^2}{d_n^2g_n}\le\sigma_\kappa^2<1 .
\]
\end{theorem}
\begin{proof}
Apply Theorem~\ref{lim66:lift} to the one field $V_z$ and reverse
the sign of the additive block. The two covariance rates are
$2\|(I-\Pi)V_z\|_2^2$ and $2\|\Pi V_z\|_2^2$, whose sum is
$2\|V_z\|_2^2=1$. The bound \eqref{wind:unif} upgrades the first
component to uniform convergence in law over time and labels.
With $U_A$ the partial isometry in the polar decomposition of $D$,
\eqref{law:var} gives
\[
 \frac{\E\Delta_T(z)^2}{T}-\sigma_\kappa^2
 =2\int_{(0,\infty)}\frac{1-e^{-Tx}}{Tx}\,\mu_{U_A^*V_z}(\dd x)
 \longrightarrow0.
\]
The integrand is bounded by one and the measure is finite.
The two bounds on $\sigma_\kappa^2$ follow from \eqref{hor:bounds}.
\end{proof}

In units of complete turns the limiting variance rate is
$\sigma_\kappa^2/(2\pi)^2$. Rounding the number of turns changes
the scaled path by at most $T^{-1/2}$ in the uniform norm.

\subsection{Critical regularity of the integrated scores}\label{sec:19-5}
Proposition~\ref{fl:ren} removes a logarithmic divergence from
the critical energy of the Gaussian limit in \eqref{fl:sjoint}.
Does the same subtraction work at a fixed observation time? All
the scores now come from one welding. Two estimates replace the
independence of the limiting coordinates. Integration by parts
controls the fluctuations of the bracket trace, and reversal
bounds the martingale left after subtracting this trace.

\passage{sub:19-5-1}
\label{limits:73}

Retain $\alpha_\kappa$, $\theta_n$, $\rho_j=\delta e_j$,
$j=(n,\tau)$, $\tau\in\{c,s\}$, and the paths
\[
 Z_T^j(t)=\frac{1}{\sqrt T}\int_0^{Tt}\rho_j(X_u)\,\dd u
 \qquad(0\le t\le1)
\]
from Section~\ref{sec:14-5}. Write $Z$ for the Gaussian field
of \eqref{fl:sjoint}. For $N\ge2$ set
\[
 H_{T,N}(t)=\sum_{2\le n\le N,\tau} n |Z_T^{n,\tau}(t)|^2
                         -8\alpha_\kappa t\log N.
\]
Denote the same expression on $Z$ by $H_{\infty,N}$, with
uniform limit $H_\infty$ as in Proposition~\ref{fl:ren}.
Write $\|\cdot\|_\infty$ for the uniform norm on $[0,1]$ and
$\ell_s^2$ for the sequence space with weights $n^{2s}$.

To pass to the limit in the quadratic expression we need a
bound uniform in the frequency cutoff. We begin with the
fluctuations of the squared scores at one time. In the notation
of Section~\ref{sec:10-2}, for $n\ge2$ write
$S_n=(\rho_{n,c}+\ii\rho_{n,s})/\sqrt2$ and $S_{-n}=\overline S_n$.
For all $n\in\Z$ put $u_n=l_n/\sqrt{\omega_n}$, so that
$S_n=\rho_{u_n}$ for $|n|\ge2$. Use the same formula with
the full score for $|n|\le1$, in particular $S_0=0$.
The $S_n$ here are scalar scores on the state space. From
Proposition~\ref{prop:lp-score} we have
$\sup_n\|S_n\|_p\le C_\kappa\sqrt p$ for $p\ge2$.
In this subsection constants may depend on $\kappa$.
For a state function $Y$ put $Y^\circ=Y-\E_\nu Y$.

\begin{lemma}\label{lim67:ward}
For $M\ge N\ge2$,
\[
 \left\|\sum_{n=N}^M\frac{(|S_n|^2)^\circ}{n}\right\|_2
     \le C N^{-1/4}.
\]
\end{lemma}
\begin{proof}
For $n>m\ge2$, \eqref{fd:positive} and Lemma~\ref{fd:ward} give
$D_{u_n}S_{-m}=0$ and $D_{u_n}S_{-n}=g_n=\E_\nu|S_n|^2$.
The scores are bounded at each fixed frequency and belong to
$\Dom D$ by \eqref{hi4:der}. Thus their product is in $\Dom D$ by the
chain rule with cutoff. Transposing $D_{u_n}$ against
$S_{-n}S_mS_{-m}$ by the bilinear extension of \eqref{fd:ibp} yields
\[
 \operatorname{Cov}_\nu(|S_n|^2,|S_m|^2)
       =\E_\nu[S_{-n}S_{-m}D_{u_n}S_m].
\]
By \eqref{hi4:der} the derivative on the right has the form
\[
 D_{u_n}S_m=H^\rho(u_n,u_m)
       -\ii(2n+m)\frac{\sqrt{d_m}}{\sqrt{d_n d_{n+m}}} S_{n+m}.
\]
For each $m$, the operator bound on $H^\rho$ and Parseval give
\[
 \sum_{n>m}\|D_{u_n}S_m\|_2^2
 \le 2\sum_{n>m}\|H^\rho(u_n,u_m)\|_2^2
       +C m^3\sum_{n>m}n^{-4}\le C.
\]
H\"older's inequality with exponents $4,4,2$ now gives
\[
 \sup_m\sum_{n>m}
       |\operatorname{Cov}_\nu(|S_n|^2,|S_m|^2)|^2\le C .
\]
The diagonal variances are bounded. For the square of the norm
in the lemma, Cauchy--Schwarz gives the bound
\[
 C\sum_{m\ge N}m^{-2}
    +C\sum_{m\ge N}m^{-1}
               \left(\sum_{n>m}n^{-2}\right)^{1/2}\le C N^{-1/2}.
\]
\end{proof}

For $j=(n,\tau)$ put
\[
 f_j=2\rho_j/n^2,\qquad V_j=Df_j,\qquad
 B_{N,M}=2\sum_{N\le n\le M,\tau}n\|V_j\|_H^2 .
\]
The field $V_j$ approximates $\Pi e_j$. The weighted trace
of the bracket of the martingales $J(V_j)$ has density
$B_{N,M}(X_t)$. In complex coordinates all squared norms are
Hermitian.

\begin{proposition}\label{lim67:trace}
For $M\ge N\ge2$ and $j=(n,\tau)$,
\begin{align}
 \|f_j\|_4&\le C n^{-2},\qquad
 \|\|V_j\|_H\|_4\le C n^{-1},\label{lim67:four}\\
 \left\|B_{N,M}-8\alpha_\kappa\sum_{n=N}^M n^{-1}\right\|_2
     &\le C N^{-1/4} .\label{lim67:B}
\end{align}
\end{proposition}
\begin{proof}
Write $I=\{m\in\Z:|m|\ge2\}$ and use the coefficients $a_{m,n}$
of Section~\ref{sec:10-2}. The formula \eqref{hi4:der} reads
\[
 n^{-1}D_{u_m}S_n=n^{-1}H^\rho(u_m,u_n)
                    +\ii a_{m,n}S_{m+n}/\sqrt{\omega_m}.
\]
The first term has $\ell^2(I)$ norm bounded pointwise by $C/n$.
For the second use $\sup_{m,n}|a_{m,n}|\le C$ and
\[
 \left\|\sum_{m\in I}\frac{|S_{n+m}|^2}{\omega_m}\right\|_2
 \le\sum_{m\in I}\frac{\|S_{n+m}\|_4^2}{\omega_m}\le C .
\]
Since $\rho_{n,c}=\sqrt2\,\operatorname{Re} S_n$ and
$\rho_{n,s}=\sqrt2\,\operatorname{Im} S_n$, these estimates give
\eqref{lim67:four}. By Cauchy--Schwarz
the error in the squared norm on dropping the Hessian is at most
$C/n$ in $L^2(\nu)$. For $|m|\le n/2$ and $n\ge8$ we have
$||a_{m,n}|^2-1|\le C |m|/n$. Since
$\sum_{m\in I}|m|/\omega_m<\infty$, the contribution of
$|m|>n/2$ is also bounded by $C/n$. Hence
\begin{equation}\label{lim67:conv}
 \left\|\frac{\|DS_n\|^2}{n^2}
          -\sum_{m\in I}\omega_m^{-1}|S_{n+m}|^2\right\|_2
 \le C/n .
\end{equation}

Put $b_k=k^{-1}$ on $[N,M]\cap\Z$ and zero elsewhere.
The total variation of this sequence on $\Z$ is $2/N$, so
\[
 \sum_{k\in\Z}|b_{k-m}-b_k|\le2|m|/N .
\]
Multiplying \eqref{lim67:conv} by $b_n$ and summing, the
error in replacing translated coefficients by $b_k$ is bounded by
\[
 \left\|\sum_{m\in I}\omega_m^{-1}
   \sum_{k\in\Z}(b_{k-m}-b_k)|S_k|^2\right\|_2
 \le\frac2N \sup_k\|S_k\|_4^2\sum_{m\in I}\frac{|m|}{\omega_m}
 \le C/N .
\]
The equality
$\sum_{m\in I}\omega_m^{-1}=1/2$ and the two real modes give
\[
 B_{N,M}=16\sum_{n=N}^M\frac{\|DS_n\|^2}{n^3}
        =8\sum_{n=N}^M\frac{|S_n|^2}{n}+O_{L^2}(N^{-1}).
\]
Apply Lemma~\ref{lim67:ward} and $g_n=\alpha_\kappa+O(n^{-2})$.
\end{proof}

\passage{sub:19-5-2}

Let $M_j(u)=J_u(V_j)$ and
$G_{ij}=\langle V_i,V_j\rangle_H$. In a sum over $j$ we write
$n_j$ for its positive frequency. Define
\[
 D_{N,M}(u)=
   \sum_{N\le n_j\le M} n_j
       \left(M_j(u)^2-2\int_0^u\|V_j(X_s)\|_H^2\,\dd s\right).
\]
Each bracket has a finite second moment on finite time intervals
by \eqref{lim67:four}. The martingale moment inequality therefore
gives $\E\sup_{u\le T}|M_j(u)|^4\le C T^2 n_j^{-4}$.

\begin{proposition}\label{lim67:mart}
For $M\ge N\ge2$ and $T>0$,
\[
 \E\sup_{u\le T}|D_{N,M}(u)|^2
       \le C T(1+T)\frac{\log N}{N}.
\]
\end{proposition}
\begin{proof}
Sum over the displayed frequency band throughout the proof.
It\^o's formula and Doob's inequality give
\begin{equation}\label{lim67:bdg}
 \E\sup_{u\le T}|D_{N,M}(u)|^2
 \le 32\int_0^T
 \E\left\|\sum_j n_j M_j(u)V_j(X_u)\right\|_H^2\,\dd u .
\end{equation}
Fix $u$ and reverse on $[0,u]$. Write $\widehat M_j(u)$ for
the reversed stochastic integral of $V_j$ on this interval. By
Theorem~\ref{en:fb},
\[
 M_j(u)=\widehat M_j(u)+2\{f_j(X_u)-f_j(X_0)\}.
\]
Replacing $M_j$ by $\widehat M_j$ in the vector sum in
\eqref{lim67:bdg} costs at most
$4\sum_j n_j\|f_j\|_4\,\|\|V_j\|_H\|_4\le C/N$
in $L^2(\Prob;H)$. The coefficients $V_j(X_u)$ are measurable at time zero
in the reversed filtration $(\widehat{\mathcal F}_s)_{s\le u}$.
The conditional isometry gives
\[
 \E[\widehat M_i(u)\widehat M_j(u)\mid\widehat{\mathcal F}_0]
 = 2\int_0^u P_sG_{ij}(X_u)\,\dd s .
\]
Multiplying by $n_i n_jG_{ij}(X_u)$, summing and using
stationarity we obtain
\[
 \E\left\|\sum_j n_j\widehat M_j(u)V_j(X_u)\right\|_H^2
 =2\sum_{i,j}n_i n_j\int_0^u
                 \langle G_{ij},P_s G_{ij}\rangle_2\,\dd s .
\]
For unbounded initial coefficients first truncate, then use
\eqref{lim67:four} and the fourth moment bounds to take limits.

The only possible right rotation weights of $G_{ij}$ are
$\pm n_i\pm n_j$. Indeed $\Gamma(U_\alpha f,U_\alpha g)
=U_\alpha\Gamma(f,g)$ by the rotation of the horizontal frame.
Expand both real scores in their two complex characters and
use bilinearity. Put $m=n_i$ and $n=n_j$. By
\eqref{lim65:rot} and \eqref{lim67:four},
\[
 \int_0^u\langle G_{ij},P_sG_{ij}\rangle_2\,\dd s
 \le \frac{C(1+u)}{1+|n-m|}\|G_{ij}\|_2^2
 \le \frac{C(1+u)}{(1+|n-m|)m^2n^2}.
\]
For $m=n$ this uses only contraction. Splitting the inner sum
at $m=2n$ gives
\[
 \sum_{n\ge N}\frac1n\sum_{m\ge n}\frac1{m(1+m-n)}
 \le C\sum_{n\ge N}\frac{\log n}{n^2}
 \le C\frac{\log N}{N}.
\]
Integrate in \eqref{lim67:bdg} to conclude.
\end{proof}

\passage{sub:19-5-3}

\begin{theorem}\label{lim67:critical}
For each $T>0$ there exists $H_T\in L^1(\Prob;C[0,1])$ such that
\begin{align}
 H_{T,N}&\longrightarrow H_T\quad\text{uniformly almost surely
                 and in }L^1(\Prob;C[0,1]),\label{lim67:fixed}\\
 \sup_{T\ge T_0}\E\|H_{T,N}-H_T\|_\infty
        &\le C_{\kappa,T_0}N^{-1/4}\qquad(T_0>0).
                                                \label{lim67:tail}
\end{align}
For $s<1/2$ and deterministic $N(T)\to\infty$, as $T\to\infty$,
\[
 (Z_T,H_{T,N(T)})\Longrightarrow (Z,H_\infty)
       \quad\text{in } C([0,1];\ell_s^2\times\R).
\]
The limit holds in the sense of \eqref{fl:mix}, also with
$H_T$ in the second coordinate.
\end{theorem}
\begin{proof}
For $T\ge T_0>0$ put $\widetilde M_T^j(t)=T^{-1/2}M_j(Tt)$.
Since $\langle\Pi e_j,Df_j\rangle_2=\E_\nu[\rho_j f_j]$, the
estimates \eqref{fl:proj}--\eqref{fl:bounds} give
\[
 \|\Pi e_j-V_j\|_2^2
 =\theta_{n_j}-4g_{n_j}/n_j^2+4\mathcal E(\rho_j)/n_j^4
 \le C n_j^{-3}\log n_j .
\]
Doob's inequality
and \eqref{fl:precise} give
\[
 \E\|Z_T^j-\widetilde M_T^j\|_\infty^2
       \le C_{T_0} n_j^{-3}\log n_j,\qquad
 \E\big(\|Z_T^j\|_\infty^2+\|\widetilde M_T^j\|_\infty^2\big)
       \le C n_j^{-2}.
\]
In the second estimate use \eqref{en:max} and \eqref{lim67:four}.
It follows that
\[
 \sum_{n_j\ge N} n_j
 \E\left\|(Z_T^j)^2-(\widetilde M_T^j)^2\right\|_\infty
 \le C_{T_0}\sum_{n\ge N}\frac{\sqrt{\log n}}{n^{3/2}}
 \le C_{T_0}\sqrt{\frac{\log N}{N}} .
\]
On a band the sum of the squared martingales with weights $n_j$
equals
\[
 T^{-1}D_{N,M}(Tt)+T^{-1}\int_0^{Tt}B_{N,M}(X_s)\,\dd s .
\]
With $\beta_{N,M}=8\alpha_\kappa\sum_{n=N}^M n^{-1}$,
stationarity and Proposition~\ref{lim67:mart} give
\begin{align*}
 \E\sup_{t\le1}\left|T^{-1}\int_0^{Tt}
     (B_{N,M}(X_s)-\beta_{N,M})\,\dd s\right|
 &\le\|B_{N,M}-\beta_{N,M}\|_2\le C N^{-1/4},\\
 T^{-1}\E\sup_{u\le T}|D_{N,M}(u)|
 &\le C_{T_0}\sqrt{\frac{\log N}{N}}.
\end{align*}
Since
$\sum_{n=N+1}^M n^{-1}=\log(M/N)+O(1/N)$, we obtain
\[
 \sup_{T\ge T_0}\E\|H_{T,M}-H_{T,N}\|_\infty
       \le C_{T_0} N^{-1/4},\qquad M>N .
\]
Completeness gives $H_T$ and \eqref{lim67:tail}. For fixed $T$
choose $N_k=\lceil k^8\rceil$, $k\ge2$. The errors along this
sequence have summable expectations. Between consecutive $N_k$
the uncentered sums increase, while the two centerings differ by
at most $8\alpha_\kappa\log(N_{k+1}/N_k)\to0$. This proves
\eqref{lim67:fixed}.

For each fixed $m$, Theorem~\ref{fl:scores} and continuity of
the truncated energy yield joint convergence of $(Z_T,H_{T,m})$.
By \eqref{lim67:tail} the difference between $H_{T,m}$ and
$H_{T,N(T)}$ has expected uniform norm bounded by
$2C_1m^{-1/4}$ as soon as $T\ge1$ and $N(T)\ge m$. The bound
persists up to a constant under bounded changes of density.
Let $m\to\infty$ using Proposition~\ref{fl:ren} on the limit
space. The same approximation works for $H_T$.
\end{proof}

The frequency cutoff may thus tend to infinity at any rate.
For fixed $T>0$, almost surely for every
$t\in(0,1]$,
\[
 Z_T(t)\in\bigcap_{s<1/2}\ell_s^2,\qquad
 Z_T(t)\notin\ell^2_{1/2}.
\]
The first assertion follows from the maximal bound of
Theorem~\ref{en:fb} and $\theta_n=O_\kappa(n^{-2})$, taking a
countable sequence $s\uparrow1/2$. For the second, \eqref{lim67:fixed} gives
$\sum_{2\le n\le N,\tau}n|Z_T^{n,\tau}(t)|^2
 =8\alpha_\kappa t\log N+O(1)$ uniformly in $t$.

\begin{remark}
Set $I_j(u)=\int_0^u\rho_j(X_s)\,\dd s$. There is a single
continuous process $H_*(u)$ such that almost surely, locally
uniformly on $[0,\infty)$,
\[
 \sum_{2\le n\le N,\tau} n |I_{n,\tau}(u)|^2-8\alpha_\kappa u\log N
      \longrightarrow H_*(u).
\]
Indeed on $[0,m]$ the expression equals $mH_{m,N}(u/m)$.
Intersect the probability one events of \eqref{lim67:fixed} over
positive integers $m$. Uniqueness of uniform limits identifies
the restrictions on common intervals. We can therefore take
$H_T(t)=H_*(Tt)/T$ simultaneously for every $T>0$. In particular,
the almost sure failure of critical square summability holds at
all positive elapsed times on this one event.
\end{remark}

\subsection{Functional laws of the iterated logarithm}\label{sec:19-6}
We now fix a single path and vary the observation interval.
Following Strassen \cite{lim68:S} and Wu \cite{lim68:Wu} we divide
by $\sqrt{2T\log\log T}$ and determine all uniform subsequential
limits. We allow countably many weak divergences and line integrals.

\passage{sub:19-6-1}
\label{limits:74}

Let $V_i\in L^2(\nu;H)$ be a finite or countable family with
\begin{equation}\label{lim68:sum}
 \sum_i\|\Pi V_i\|_2^2<\infty .
\end{equation}
For line integrals take a second family $V'_j\in L^2(\nu;H)$
with $\sum_j\|V'_j\|_2^2<\infty$. This sum controls both the
exact differentials and the remaining fields.
Either family may be empty. Write $K$ for the orthogonal sum
of their two real coordinate spaces with the ordinary square
norm. Define the $K$-valued process $Y$ by
\[
 Y(t)=\left(
     (\mathcal I_t(\partial^*V_i))_i,\ (S_t(V'_j))_j
        \right).
\]
The maximal estimates \eqref{en:max} and \eqref{law:orient}
give a continuous version by summation in $L^2$ on each compact
time interval. Write $(U_k)_k$ for the combined list of
$\Pi V_i$ and $(I-\Pi)V'_j$, in that order. Define the nonnegative
trace class operator $Q$ on $K$ by
\[
 Q_{kl}=2\langle U_k,U_l\rangle_2 .
\]
Its two off-diagonal blocks vanish. For $T\ge e^e$ put
$d_T=\sqrt{2T\log\log T}$ and set
\[
 \mathcal K_Q=\left\{t\longmapsto
  \int_0^t Q^{1/2}v(s)\,\dd s:
  v\in L^2([0,1];K),\ \int_0^1\|v(s)\|_K^2\,\dd s\le1\right\}.
\]
These integrals are Bochner integrals. For a family of paths
$x_T$, let $\operatorname{Cl}_\infty(x_T)$ denote the set of
limits of $x_{T_j}$ along sequences $T_j\to\infty$.

The mean square estimate in \eqref{fl:approx} does not give
the almost sure bound needed here. We obtain it first for the two
martingales in the time reversal formula.

For a continuous Hilbert space martingale $N$ starting at zero
write $C_t(N)=\sum_i[N^i]_t$ in an orthonormal basis. Only
martingales with finite trace on compact time intervals are used.

\begin{lemma}\label{lim68:exp}
For $x,b>0$ and $t>0$,
\[
 \Prob\{\sup_{s\le t}\|N_s\|\ge x,\ C_t(N)\le b\}
               \le 2\exp(-x^2/(2b)).
\]
\end{lemma}
\begin{proof}
In finite dimension the Hessian of $p(y)=\cosh(\alpha\|y\|)$
is bounded above by $\alpha^2p(y)I$. The tangential eigenvalue
uses $\sinh r\le r\cosh r$, and the value at zero follows by
continuity. Thus $p(N_s)e^{-\alpha^2 C_s(N)/2}$ is a nonnegative
local supermartingale. Stop at level $x$ or time $t$, use
$\cosh(\alpha x)\ge e^{\alpha x}/2$, and take $\alpha=x/b$.
For increasing finite-dimensional projections the norms increase
to the full norm and the clocks are bounded by $C_t(N)$. Apply
the finite bound first at any smaller threshold and let it
increase to $x$.
\end{proof}

For fields $F=(F_k)$ put $\|F\|_2^2=\sum_k\|F_k\|_2^2$ and
$J(F)=(J(F_k))_k$, $S(F)=(S(F_k))_k$. For the following bound
one may use any fixed countable collection of such families.

\begin{lemma}\label{lim68:upper}
For $\|F\|_2<\infty$, almost surely,
\[
 \limsup_{T\to\infty}\frac{\sup_{t\le T}
    (\|J_t(F)\|+\|S_t(F)\|)}{d_T}\le C\|F\|_2
\]
with a numerical constant $C$.
\end{lemma}
\begin{proof}
The zero family gives zero by the maximal inequalities.
Take $T_n=2^n$. Both the forward martingale and the reversed
martingale up to $T_n$ have terminal clock
\[
 2\int_0^{T_n}\sum_k\|F_k(X_s)\|_H^2\,\dd s
       \le 4T_n\|F\|_2^2
\]
eventually almost surely by \eqref{lim65:strong}. For each of
the two martingales, the probability of exceeding
$4 d_{T_n}\|F\|_2$ while this bound holds is at most
$2(\log T_n)^{-4}$ by Lemma~\ref{lim68:exp}.
In \eqref{law:line} the backward increment is bounded by twice
the maximum of the reversed martingale on this horizon. Apply
Borel--Cantelli and use $d_{T_{n+1}}/d_{T_n}\to\sqrt2$ to fill
the intervals between the $T_n$.
\end{proof}

\begin{proposition}\label{lim68:correct}
Under \eqref{lim68:sum} and $\sum_j\|V'_j\|_2^2<\infty$,
\[
 d_T^{-1}\sup_{t\le T}\|Y(t)-J_t(U)\|_K\longrightarrow0
                      \quad\text{almost surely}.
\]
\end{proposition}
\begin{proof}
For each $V_i$, \eqref{law:line} gives
$\mathcal I(\partial^*V_i)-J(\Pi V_i)=-S(\Pi V_i)$.
For each $V'_j$ the corresponding difference is $S(\Pi V'_j)$.
The combined family of signed gradients has finite squared
norm by the assumptions. Approximate it in this norm by a
sequence of finite lists of cylinder gradients. For such a
list the oriented integral is the difference of two bounded
vectors by \eqref{law:exact}. Apply Lemma~\ref{lim68:upper}
to the countably many errors, and then pass to the limit in
the field norm.
\end{proof}

\passage{sub:19-6-2}

Put $M=J(U)$ and $M_T(t)=M(Tt)/d_T$. For a finite-coordinate
step function $a:[0,1]\to K$, constant with value $a_j$ on
$(t_{j-1},t_j]$, define
\[
 \ell_a(h)=\sum_j\langle a_j,h(t_j)-h(t_{j-1})\rangle_K,
 \qquad \sigma_a^2=\int_0^1\|Q^{1/2}a(s)\|_K^2\,\dd s .
\]
Let $\mathcal D$ be the countable family with rational partition
and rational coefficients. We work on one event of probability
one for all the tests below.

\begin{lemma}\label{lim68:compact}
The family of $M_T$ is almost surely relatively compact in
$C([0,1];K)$. For $a\in\mathcal D$,
\[
 \limsup_{T\to\infty}\ell_a(M_T)\le\sigma_a .
\]
\end{lemma}
\begin{proof}
\emph{Equicontinuity and tails.}
Let $c=\operatorname{tr}Q$. By \eqref{lim65:strong},
$C_{Tt}(M)/T\to ct$ almost surely uniformly in $t\in[0,1]$.
If $c=0$ the martingale vanishes. For $T_n=2^n$ divide
$[0,T_n]$ into $m$ equal intervals, with $m$ fixed.
Eventually the clock on each interval increases by at most
$2cT_n/m$. By Lemma~\ref{lim68:exp} on each fixed
interval the joint probability of this bound and a displacement
from the left endpoint larger than $3\sqrt{c/m}\,d_{T_n}$ is at most
$2(\log T_n)^{-9/2}$. Sum over the $m$ intervals and use
Borel--Cantelli. Any interval of length at most $T_n/m$
meets at most two adjacent cells up to endpoints. Comparing
$2^{n-1}\le T\le 2^n$ with $2^n$ gives
\[
 \limsup_{T\to\infty}\omega(M_T,1/m)\le C\sqrt{c/m},
 \qquad
 \omega(h,\delta)=\sup_{|t-s|\le\delta}\|h(t)-h(s)\|_K.
\]
Lemma~\ref{lim68:upper} bounds the uniform norms. Applied to
the tails of the family $U$ it gives a bound tending to zero
for the limit superior of the uniform norms of the coordinate
tails. Finite-dimensional Arzel\`a--Ascoli and diagonal
extraction give relative compactness at infinity. Closed bounded
intervals of $T$ give compact sets by continuity.

\emph{Bounds for step functions.}
Fix a rational $q>1$ and put $T_n=q^n$. We have
\[
 \int_0^{T_n}\langle a(s/T_n),\dd M(s)\rangle_K
       =d_{T_n}\ell_a(M_{T_n}).
\]
The bracket of this scalar integral divided
by $T_n$ tends almost surely to $\sigma_a^2$ by
\eqref{lim65:strong} on each of the finitely many increments.
Apply Lemma~\ref{lim68:exp} at threshold
$(\sigma_a+\epsilon)d_{T_n}$ and bracket cap
$(\sigma_a+\epsilon/2)^2 T_n$. The resulting probabilities are
bounded by
\[
 2(\log T_n)^{-\left((\sigma_a+\epsilon)/
                       (\sigma_a+\epsilon/2)\right)^2}.
\]
The exponent in the denominator exceeds one, so the sum over $n$
is finite. Borel--Cantelli and $\epsilon\downarrow0$ give the
bound along $q^n$.
For $T_n\le T\le T_{n+1}$ use
\[
 M_T(t)=\frac{d_{T_{n+1}}}{d_T}M_{T_{n+1}}(tT/T_{n+1}).
\]
The ratio is bounded by $\sqrt q+o(1)$ and the argument
changes by at most $1-1/q$. Relative compactness and
$q\downarrow1$ through rationals give the assertion.
\end{proof}

\begin{lemma}\label{lim68:lower}
Almost surely,
\[
 \limsup_{T\to\infty}\ell_a(M_T)\ge\sigma_a
 \qquad(a\in\mathcal D).
\]
\end{lemma}
\begin{proof}
If $\sigma_a=0$ apply the preceding lemma to $-a$.
Otherwise take an integer $q$ large enough that
\[
 v_q=\int_{1/q}^1\|Q^{1/2}a(s)\|_K^2\,\dd s>0,\qquad
 1/q<t_1 .
\]
Again write $T_n=q^n$, $T_0=1$. On each block $(T_{n-1},T_n]$
integrate $a(s/T_n)$ against $M$ to form a single continuous
scalar martingale $N$, starting at zero at time one. Its
bracket increments divided by $T_n$ tend to $v_q$ by
\eqref{lim65:strong}. Summing the geometric weights gives
\[
 [N]_{T_n}/T_n\longrightarrow c_q=v_q/(1-1/q)
                \quad\text{almost surely}.
\]
By the martingale time change \cite[Chapter V]{RY},
$N(T_n)=B([N]_{T_n})$ for a standard Brownian motion $B$.

For fixed $0<\delta<c_q$ and $x>0$ the Brownian maximal
inequality on either side of the deterministic time $c_qT_n$
gives
\[
 \Prob\left\{\sup_{|s-c_qT_n|\le\delta T_n}
      |B(s)-B(c_qT_n)|>x d_{T_n}\right\}
 \le4(\log T_n)^{-x^2/\delta}.
\]
Choose $\delta<x^2$ and then let $x$ decrease to zero through
a sequence. It follows that
$N(T_n)-B(c_qT_n)=o(d_{T_n})$ almost surely. The deterministic
Brownian increments from $c_q T_{n-1}$ to $c_qT_n$ are independent
with variances $v_q T_n$. For $0<x<\sqrt{v_q}$ their probabilities
of exceeding $x d_{T_n}$ are bounded below, for large $n$, by
\[
 c_{x,q}(\log n)^{-1/2} n^{-x^2/v_q}.
\]
Integrate the standard normal density from
$z$ to $z+1/z$ with $z=x\sqrt{2\log\log T_n/v_q}$.
The sum diverges. By independence and Borel--Cantelli, almost
surely for each rational $0<x<\sqrt{v_q}$,
\[
 \limsup_n\frac{N(T_n)-N(T_{n-1})}{d_{T_n}}
 =\limsup_n\frac{B(c_q T_n)-B(c_q T_{n-1})}{d_{T_n}}
 \ge x .
\]
Let $x\uparrow\sqrt{v_q}$.

Since $1/q<t_1$, we have
\[
 d_{T_n}\ell_a(M_{T_n})
 =N(T_n)-N(T_{n-1})+\langle a_1,M(T_{n-1})\rangle_K .
\]
By Lemma~\ref{lim68:upper} and $d_{T_{n-1}}/d_{T_n}\to q^{-1/2}$,
\[
 \limsup_{T\to\infty}\ell_a(M_T)
 \ge\sqrt{v_q}-C\|a_1\|_K\|U\|_2/\sqrt q .
\]
Let $q\to\infty$ through integers and use $v_q\uparrow\sigma_a^2$.
\end{proof}

\begin{theorem}\label{lim68:main}
Almost surely the family $Y(T\cdot)/d_T$, $T\ge e^e$, is
relatively compact in $C([0,1];K)$ and
\[
 \operatorname{Cl}_\infty\big(Y(T\cdot)/d_T\big)=\mathcal K_Q .
\]
On the same event, for all $v\in K$,
\[
 \limsup_{T\to\infty}\frac{\langle v,Y(T)\rangle_K}{d_T}
   =-\liminf_{T\to\infty}\frac{\langle v,Y(T)\rangle_K}{d_T}
   =\|Q^{1/2}v\|_K .
\]
\end{theorem}
\begin{proof}
Write $J_Q v(t)=\int_0^t Q^{1/2}v(s)\,\dd s$ and
$K_0=(\ker Q)^\perp$. The cluster set of $M_T$ is compact by
Lemma~\ref{lim68:compact}. Every member $h$ starts at zero and
satisfies $|\ell_a(h)|\le\|Q^{1/2}a\|_{L^2([0,1];K)}$ for
$a\in\mathcal D$. Thus the rational linear map
$Q^{1/2}a\mapsto\ell_a(h)$ is well defined and extends by
continuity to a real linear functional of norm at most one on
$L^2([0,1];K_0)$. Here we used the density of the tests after
projection, since the range of $Q^{1/2}$ is dense in $K_0$.
Indeed first approximate a step function by one with values
in the range, then approximate the finitely many preimages by
rational finite-coordinate vectors and the intervals by rational
intervals.
By the Riesz theorem there is a vector $v$ in its unit ball with
$\ell_a(h)=\int_0^1\langle Q^{1/2}a,v\rangle_K\,\dd s$.
Testing rational endpoints and individual coordinates gives
$h=J_Qv$ by continuity.

Conversely, for $\sigma_a>0$ Lemma~\ref{lim68:lower} and
compactness yield a cluster member with $\ell_a(h)=\sigma_a$.
Equality in Cauchy--Schwarz forces $h=J_Q(Q^{1/2}a/\sigma_a)$.
These normalized test vectors are dense in the unit sphere of
$L^2([0,1];K_0)$. Since $J_Q$ is continuous to the uniform
norm, all images of the sphere belong to the cluster set.
When $K_0\ne\{0\}$ the images of interior points are also in its
closure. Indeed for $\|v\|_{L^2}<1$ take unit vectors $w_n$
supported in $[0,1/n]$ in $L^2([0,1];K_0)$ orthogonal to $v$.
The vectors $v+(1-\|v\|_{L^2}^2)^{1/2}w_n$ have norm one and
$\|J_Qw_n\|_\infty\le\|Q^{1/2}\|/\sqrt n$.
For $K_0=\{0\}$ the cluster set is $\{0\}$. This proves equality
with $\mathcal K_Q$ in every case.

Proposition~\ref{lim68:correct} transfers the assertion to $Y$.
For each $v\in K$ the endpoint functional is continuous and
\[
 \sup_{h\in\mathcal K_Q}\langle v,h(1)\rangle_K
   =\sup_{\|u\|_{L^2}\le1}
      \int_0^1\langle Q^{1/2}v,u(s)\rangle_K\,\dd s
   =\|Q^{1/2}v\|_K .
\]
Symmetry gives the corresponding lower limit on the same event.
\end{proof}

\passage{sub:19-6-3}

For positive weights $w_n$ satisfying $\sum_n w_n/n^2<\infty$,
retain the weighted space $\ell^2(w)$ from
Section~\ref{sec:14-5}. Consider the field
\[
 F_T(t)=\left(\frac1{d_T}\int_0^{Tt}
                  \rho_{n,\tau}(X_s)\,\dd s\right)_{n,\tau}.
\]
\begin{corollary}\label{lim68:score}
Almost surely $\{F_T:T\ge e^e\}$ is relatively compact in
$C([0,1];\ell^2(w))$. Its cluster set consists of the paths $h$
with $h(0)=0$, absolutely continuous coordinates and
\[
 \sum_{n,\tau}\frac{1}{2\theta_n}\int_0^1
                       |\dot h_{n,\tau}(s)|^2\,\dd s\le1 .
\]
\end{corollary}
\begin{proof}
Use the isometry $x\mapsto(\sqrt{w_n}x_{n,\tau})$ to the ordinary
square space. For $V_{n,\tau}=\sqrt{w_n}e_{n,\tau}$,
\eqref{fl:proj} and \eqref{fl:bounds} give
$\sum_{n,\tau}\|\Pi V_{n,\tau}\|_2^2=2\sum_n w_n\theta_n<\infty$.
The diagonal covariance entries in these coordinates are
$2w_n\theta_n>0$. Undoing the isometry gives the displayed
condition, which in turn gives a continuous weighted path by the
integral representation in Theorem~\ref{lim68:main}.
\end{proof}

Thus the limit shape uses a derivative in time and weights of order
$n^2$ in space. At the critical weights $w_n=n$, Theorem~\ref{lim67:critical}
shows that the unrenormalized trajectories leave the space
at every positive time.

The iterated logarithm describes the size of fluctuations along
a typical path. To estimate the probability of larger deviations
we return to the forward and backward martingales.
\section{Deviations of time averages}\label{ch:20}

Let $G\in\dot H^{-1}$ be a continuous linear functional on the
homogeneous energy space. How likely is its additive functional
$\mathcal I_T(G)$ to exceed a prescribed level? If $G=\partial^*V$
with $V$ bounded, time reversal gives an exponential upper bound.
A change of stationary density to a smooth $h^2$ gives a lower
bound with cost $\mathcal E(h)$ per unit time. We compare
these bounds first on intermediate scales and then for time
averages. At $\kappa=4$ the time average of an inverse arc has
a unique almost sure limit, although every value in $[0,1]$ has
zero cost at speed $T$. Throughout, a speed $v$ means that the
logarithm of the probability is divided by $v$.

\subsection{Exponential estimates and stationary changes of measure}\label{sec:20-1}
We use the stationary process at unit speed. The construction
of $\mathcal I(G)$ in Theorem~\ref{en:fb} applies even when $G$
has no density with respect to $\nu$.

\passage{sub:20-1-1}
\label{limits:75}

\begin{definition}\label{lim69:costdef}
The cost of a bounded divergence representation of $G\in\dot H^{-1}$ is
\[
 c(G)=\inf\big\{\|\,|V|_H\,\|_\infty:
             V\in L^\infty(\nu;H),\ \partial^*V=G\big\},
 \qquad\inf\varnothing=+\infty .
\]
\end{definition}

The asymptotic variance in \eqref{lim65:var} uses a representative
of smallest $L^2$ norm. To obtain $c(G)$ one changes only the
norm on the test gradients.

\begin{proposition}\label{lim69:dual}
For every $G\in\dot H^{-1}$,
\[
 c(G)=\sup\{|G(f)|:f\in\cC,\ \E_\nu |Df|_H\le1\}
 \ \ge\ \|G\|_{-1}.
\]
If finite, the infimum defining $c(G)$ is attained.
\end{proposition}
\begin{proof}
Any representative bounds the supremum by H\"older's inequality.
Conversely, if the supremum is $c<\infty$, the linear functional
$Df\mapsto G(f)$ is well defined on cylinder gradients and
has norm at most $c$ for the $L^1(\nu;H)$ norm.
Hahn--Banach and duality give a field $V$ of essential bound
at most $c$. Graph approximation gives $G(f)=\langle V,Df\rangle_2$
on $\Dom D$. Now use $\|G\|_{-1}=\|\Pi V\|_2\le\|V\|_2$.
\end{proof}

\passage{sub:20-1-2}

For example, $c(\rho_v)\le |v|_H$ for the score $\rho_v=\delta v$
of a deterministic $v\in H$. Fix $0=t_0<\dots<t_m=T$ and write
$l_i=t_i-t_{i-1}$, $\Delta_i Z=Z_{t_i}-Z_{t_{i-1}}$.
In the increment estimate let $G_i\in\dot H^{-1}$ with
$c(G_i)<\infty$.

\begin{theorem}\label{lim69:exp}
For $\alpha\in\R^m$,
\begin{equation}\label{lim69:joint}
 \log\E\exp\left(\sum_{i=1}^m\alpha_i\Delta_i\mathcal I(G_i)\right)
 \le\sum_{i=1}^m l_i\alpha_i^2 c(G_i)^2 .
\end{equation}
For $G\in\dot H^{-1}$ with $0<c(G)<\infty$ and $r>0$,
\begin{align}
 \Prob\{|\mathcal I_T(G)|\ge rT\}
 &\le2e^{-Tr^2/(4c(G)^2)},\label{lim69:tail}\\
 \Prob\{\sup_{t\le T}|\mathcal I_t(G)|\ge r\}
 &\le4e^{-r^2/(16Tc(G)^2)}.\label{lim69:max}
\end{align}
\end{theorem}
\begin{proof}
Choose minimizing representatives $V_i$. By \eqref{en:fbid}, the
sum in \eqref{lim69:joint} is $(M+\widehat M)/2$ where
\[
 M=\sum_i\alpha_i J_{t_{i-1},t_i}(V_i),\qquad
 \widehat M=\sum_i\alpha_i J^-_{t_{i-1},t_i}(V_i).
\]
In their own time directions these are terminal values of continuous
martingales with brackets bounded by $2\sum_i l_i\alpha_i^2 c(G_i)^2$.
Apply the exponential martingale inequality separately and use
$\E e^{(M+\widehat M)/2}\le(\E e^M\,\E e^{\widehat M})^{1/2}$.
For $\alpha>0$ this gives
\[
 \Prob\{\pm\mathcal I_T(G)\ge rT\}
 \le \exp\{T(\alpha^2c(G)^2-\alpha r)\}.
\]
Taking $\alpha=r/(2c(G)^2)$ proves \eqref{lim69:tail}.
For one $V$ the backward increment $\widehat J_T-\widehat J_{T-t}$
has absolute value at most $2\sup_{s\le T}|\widehat J_s|$.
If both martingale suprema are below $r/2$, then the supremum of
$|\mathcal I_t(G)|$ is below $r$. The exponential maximal inequality
in each direction gives \eqref{lim69:max}.
\end{proof}

\passage{sub:20-1-3}

We now ask what change of the path law can produce a given mean
of $\mathcal I_T(G)$. Put
\[
 \mathcal H_+=\{h\in\cC:\inf h>0,\ \|h\|_2=1\},\qquad
 \nu_h=h^2\nu,\qquad U_h=D\log h\quad(h\in\mathcal H_+).
\]
On the canonical sigma-field $\sigma(X_s:0\le s\le T)$
define the finite-horizon law by
\begin{equation}\label{lim69:tilt}
 \frac{\dd\Prob^h}{\dd\Prob}
 =h(X_0)^2 Z_T^h,\qquad
 Z_T^h=\exp\left\{J_T(U_h)-\int_0^T|U_h(X_t)|_H^2\,\dd t\right\}.
\end{equation}
On each fixed horizon the same density defines an equivalent
law on $\mathcal F_T$ by Lemma~\ref{mr:raw}. We use the extension for stochastic integrals and form the
projective limit on the uncompleted canonical sigma-fields.
Write $\E^h$ for expectation under $\Prob^h$. The entropy below
is computed on the indicated time interval.

\begin{theorem}\label{lim69:stationary}
For $h\in\mathcal H_+$ the law $\Prob^h$ is stationary, reversible and ergodic with
marginal $\nu_h$. On $[0,T]$,
\begin{align}
 \operatorname{Ent}(\Prob^h\mid\Prob)
 &=\operatorname{Ent}(\nu_h\mid\nu)+T\mathcal E(h),\label{lim69:cost}\\
 \E^h\mathcal I_T(\partial^* V)
 &=2T\int h\langle V,Dh\rangle_H\,\dd\nu
       \qquad(V\in L^2(\nu;H)).\label{lim69:mean}
\end{align}
If $|V|_H\le b$ $\nu$-almost everywhere, then
\begin{equation}\label{lim69:moment}
 \|\mathcal I_T(\partial^*V)\|_{L^2(\Prob^h)}
 \le b\sqrt{2T}+2bT\|\,|U_h|_H\,\|_\infty .
\end{equation}
\end{theorem}

\passage{sub:20-1-4}

\begin{proof}
Since $U_h$ is bounded, $Z^h$ is a true exponential martingale.
With $L=-A$, apply \eqref{ito:state} to $\log h$ to obtain
\[
 Z_T^h=\frac{h(X_T)}{h(X_0)}
   \exp\left(-\int_0^T \frac{Lh}{h}(X_s)\,\dd s\right).
\]
The martingale property gives consistent restrictions on integer
time intervals. Extend them to the canonical path space and then
complete under $\Prob^h$. The displayed factor is multiplicative
under time shifts, so conditioning on each initial segment gives
the Markov property. Multiplication by $h(X_0)^2$ gives a reversal
invariant density. Hence the terminal law on every interval is
$\nu_h$, and the process is stationary with symmetric semigroup
$P_t^h$. If $P_t^h f=f$ for all $t$, then
$\E^h|f(X_t)-f(X_0)|^2=0$. Finite-interval equivalence and
equivalence of the two $L^2$ norms transfer this identity to
$\Prob$. The kernel of $A$ consists of constants. Strong continuity
of $P_t^h$ follows first for bounded continuous functions by path
continuity and then by density. The spectral theorem now gives
$P_t^h f\to\nu_h(f)$ in $L^2(\nu_h)$. By the Markov property
this implies mixing of bounded path cylinders on separated
time intervals, hence ergodicity by approximation.

Under $\Prob^h$ the shift in the driving Brownian motion is
$\sqrt2\,U_h(X_t)\,\dd t$. Formula \eqref{law:cost} gives
\eqref{lim69:cost}. For $J_T(V)$ the new drift integral is
$2\int_0^T\langle V,U_h\rangle_H(X_s)\,\dd s$.
Since $\int|V|_H^2\,\dd\nu_h\le\|h\|_\infty^2\|V\|_2^2$, the
martingale part is square integrable. By reversibility,
\[
 \E^h\widehat J_T(V)=\E^h J_T(V)
 =2T\int \langle V,U_h\rangle_H h^2\,\dd\nu .
\]
Average the two integrals as in \eqref{en:fbid} and use
$hU_h=Dh$ to get \eqref{lim69:mean}. If $|V|_H\le b$, each
martingale part has $L^2(\Prob^h)$ norm at most $b\sqrt{2T}$ and
each drift is bounded by $2bT\|\,|U_h|_H\,\|_\infty$, proving
\eqref{lim69:moment}.
\end{proof}

To prescribe simultaneously a mean for an ordinary integral and
a weak divergence, take a bounded state function $f$ and a bounded
field $V$. Their combined mean per unit time in \eqref{lim69:mean}
extends to every $h\in\mathcal H_0=\{h\in\Dom D:h\ge0,\ \|h\|_2=1\}$
by the formula
\[
 m_{f,V}(h)=\int(f h^2+2h\langle V,Dh\rangle_H)\,\dd\nu .
\]

For $h_i\in\mathcal H_0$ and $p_i\ge0$ with $\sum_{i=1}^k p_i=1$,
set $h=(\sum_i p_i h_i^2)^{1/2}$.

\begin{lemma}\label{lim69:approx}
In the graph norm of $D$, $\mathcal H_+$ is dense in
$\mathcal H_0$ and $m_{f,V}$ is continuous on $\mathcal H_0$.
Moreover,
\[
 h\in\mathcal H_0,\qquad
 \mathcal E(h)\le\sum_i p_i\mathcal E(h_i),\qquad
 m_{f,V}(h)=\sum_i p_i m_{f,V}(h_i).
\]
\end{lemma}
\begin{proof}
Approximate a given $h$ by cylinders $u_n$ in graph norm.
For $\epsilon>0$ the functions $(u_n^2+\epsilon^2)^{1/2}$ are
cylinders after a smooth outer cutoff beyond the range. Their gradients
converge in $L^2$ to $hDh/(h^2+\epsilon^2)^{1/2}$ by boundedness of
the multipliers and convergence in probability.
As $\epsilon\downarrow0$ this last vector tends to $Dh$ since
$Dh=0$ on $\{h=0\}$. Indeed $\epsilon\arctan(h/\epsilon)\to0$
uniformly and its gradient converges to $\mathbf1_{\{h=0\}}Dh$
in $L^2$ by dominated convergence. Closedness gives the assertion. A diagonal choice and normalization prove density.

For the mixture use $(\epsilon^2+\sum_i p_i h_i^2)^{1/2}$.
Writing $b=\sum_i p_i h_i Dh_i$, we have
\[
 D(\epsilon^2+h^2)^{1/2}=\frac b{\sqrt{\epsilon^2+h^2}},
 \qquad |b|_H^2\le h^2\sum_i p_i |Dh_i|_H^2 .
\]
Dominated convergence and closedness give $Dh=\mathbf1_{\{h>0\}}b/h$
with the quotient set equal to zero on $\{h=0\}$. Thus $hDh=b$ in $L^1$. This proves the energy
and mean formulas. Graph continuity follows from
$\|uv\|_1\le\|u\|_2\|v\|_2$.
\end{proof}

\subsection{Moderate deviations on path space}\label{sec:20-2}
Fix $b_T>0$ such that
\[
 b_T\longrightarrow\infty,\qquad b_T/\sqrt T\longrightarrow0 .
\]
We consider deviations on the scale $b_T\sqrt T$. The quadratic
form governing these deviations will be determined by a pointwise
Gram matrix.

\passage{sub:20-2-1}
\label{limits:76}

Let $Y_T$ be random elements of a metric space, $v_T>0$ with
$v_T\to\infty$, and $I$ a lower semicontinuous function with
values in $[0,\infty]$.
\Needspace{7\baselineskip}
\begin{definition}\label{lim70:ldpdef}
The laws of $Y_T$ satisfy the large deviation
principle with speed $v_T$ and rate $I$ if, for each open set
$O$ and each closed set $C$,
\begin{equation}\label{lim70:ldp}
 \liminf_T v_T^{-1}\log\Prob(Y_T\in O)\ge-\inf_O I,\qquad
 \limsup_T v_T^{-1}\log\Prob(Y_T\in C)\le-\inf_C I .
\end{equation}
We put $\log0=-\infty$. A good rate has compact sublevels.
The weak principle requires the upper bound only for compact sets.
The laws are exponentially tight at speed $v_T$ if for each
$b>0$ there is a compact set $K_b$ such that
\[
 \limsup_T v_T^{-1}\log\Prob(Y_T\notin K_b)\le-b.
\]
\end{definition}

We use the uniform topology on path spaces unless indicated
otherwise.

Take $V_1,\ldots,V_d$ in the closure of $\operatorname{Ran}D$
in $L^2(\nu;H)$ with constant pointwise Gram matrix
\[
 \langle V_i,V_j\rangle_H=C_{ij}\quad\nu\text{-almost surely}.
\]
The matrix $C$ may be singular. Write $C^+$ for its inverse on its
range extended by zero on the kernel. Set
$G_j=\partial^*V_j$ and
\[
 Y_T(t)=\frac{(\mathcal I_{Tt}(G_j))_{j=1}^d}{b_T\sqrt T},
 \qquad 0\le t\le1 .
\]
For an absolutely continuous path $y$ starting at zero with
$\dot y\in L^2([0,1];\operatorname{Ran}C)$ put
\[
 I_C(y)=\tfrac14\int_0^1\dot y(t)^\top C^+\dot y(t)\,\dd t .
\]
Set $I_C(y)=\infty$ on all other paths.

The hypotheses on the fields have different roles.
Since $V(\alpha)=\sum_j\alpha_j V_j$ has constant length,
$c(\partial^*V(\alpha))^2=\alpha^\top C\alpha$ by
Proposition~\ref{lim69:dual} and $\Pi V(\alpha)=V(\alpha)$. Approximation by gradients gives the matching
lower bound by a change of density. A constant field can fail
the second condition by Lemma~\ref{fl:gain}.

Fix $0=t_0<\cdots<t_m=1$, $l_i=t_i-t_{i-1}$, and
$\alpha_i\in\R^d$. Put $\epsilon=b_T/\sqrt T$ and
\[
 H_T=\epsilon\sum_i
    \big(\mathcal I_{Tt_i}-\mathcal I_{Tt_{i-1}}\big)
                         (\partial^*V(\alpha_i)).
\]

\begin{lemma}\label{lim70:laplace}
\[
 \lim_{T\to\infty} b_T^{-2}\log\E e^{H_T}
       =\sum_i l_i\,\alpha_i^\top C\alpha_i .
\]
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{lim69:joint}. Choose real
$u_i\in\cC$ and set
$h_i=e^{\epsilon u_i}/\|e^{\epsilon u_i}\|_2$.
Let $K_i=(Tt_{i-1},Tt_i]$ and put
$u(s)=\epsilon\sum_i\mathbf1_{K_i}(s)Du_i(X_s)$. Define $Q_T$ by
\[
 \frac{\dd Q_T}{\dd\Prob}
 =\exp\left\{\sqrt2\int_0^T\langle u(s),\dd W_s\rangle_H
                          -\int_0^T |u(s)|_H^2\,\dd s\right\}.
\]
This stochastic exponential has mean one since $u$ is bounded.
Thus the initial law remains $\nu$ and the shift on $K_i$ is
$\sqrt2\epsilon Du_i(X_s)$. Write $q_i$ for the density of the law of $X_{Tt_{i-1}}$
under $Q_T$ relative to $\nu_{h_i}$. On $K_i$ the transitions
are those of $P^{h_i}$, so the density of the segment law relative
to its stationary version is $q_i(X_{Tt_{i-1}})$. By symmetry,
\[
 q_1=h_1^{-2},\qquad q_{i+1}
 =\frac{h_i^2}{h_{i+1}^2}P^{h_i}_{Tl_i}q_i .
\]
Since $|\log h_i^2|\le4\epsilon\|u_i\|_\infty$, induction gives
$e^{-K\epsilon}\le q_i\le e^{K\epsilon}$ for a constant $K$
independent of $T$.

Each increment of $\mathcal I(\partial^* V)$ has a version
measurable with respect to the corresponding segment. Indeed
approximate $V$ by finite cylinder fields in $L^2$, apply
\eqref{fd:prod} and \eqref{en:max}, and take a subsequence
converging almost surely. The same version works under the
equivalent finite-horizon laws.
For a block of length $Tl_i$, replacing its law by the stationary
version therefore changes the mean increment by at most
\[
 \|q_i-1\|_\infty
 \|\mathcal I_{Tl_i}(\partial^* V(\alpha_i))\|_{L^2(\Prob^{h_i})}
   \le C\epsilon(\sqrt T+T\epsilon)
\]
by \eqref{lim69:moment}. In \eqref{lim69:mean} substitute
$Dh_i=\epsilon h_i Du_i$ and $h_i^2=1+O(\epsilon)$ uniformly.
By \eqref{law:cost},
\[
 \frac{\operatorname{Ent}(Q_T\mid\Prob)}{b_T^2}
 =\frac1T\sum_i\int_{K_i}\E_{Q_T}|Du_i(X_s)|_H^2\,\dd s
 =\sum_i l_i\mathcal E(u_i)+O(\epsilon).
\]
The total error in the scaled expectation of $H_T$ is
$O(T^{-1/2}+\epsilon)$, since $b_T^2=T\epsilon^2$. Thus
\[
 b_T^{-2}\E_{Q_T} H_T
   \longrightarrow 2\sum_i l_i\langle V(\alpha_i),Du_i\rangle_2 .
\]
By Jensen's inequality,
\[
 \log\E e^{H_T}
 \ge \E_{Q_T}H_T-\operatorname{Ent}(Q_T\mid\Prob).
\]
Consequently the lower limit after division by $b_T^2$ is at least
\[
 \sum_i l_i\{\|V(\alpha_i)\|_2^2-
                   \|V(\alpha_i)-Du_i\|_2^2\}.
\]
Approximate each field in $L^2$ by cylinder gradients to conclude.
\end{proof}

\passage{sub:20-2-2}

Write $\pi_m$ for evaluation on the grid
$\{j2^{-m}:0\le j\le 2^m\}$. Let $Z_T$ be continuous $\R^d$-valued
processes on $[0,1]$ with $Z_T(0)=0$. Suppose the laws of
$\pi_m Z_T$ satisfy \eqref{lim70:ldp} with rates $I_m$ at a common
speed $v_T$.

\begin{lemma}\label{lim70:grid}
Under exponential tightness the laws of $Z_T$ satisfy
\eqref{lim70:ldp} with speed $v_T$ and good rate
\[
 I(z)=\sup_m I_m(\pi_m z).
\]
Exponential tightness holds if there are $c,C>0$ such that
for $0\le s<t\le1$ and $r>C(t-s)$,
\[
 \Prob(|Z_T(t)-Z_T(s)|>r)\le C\exp(-cv_T r^2/(t-s)).
\]
\end{lemma}
\begin{proof}
For the sufficient condition, bound all adjacent dyadic increments
at level $m$ by $L2^{-m/4}$, $L>C$. The exceptional probability
is at most
$\sum_{m\ge0} C2^m\exp(-cv_T L^2 2^{m/2})$.
Its logarithmic upper bound divided by $v_T$ tends to $-\infty$
as $L\to\infty$. Dyadic chaining gives a common $1/4$-H\"older
bound by summing the geometric tails from the first dyadic scale
below $t-s$. Together with $z(0)=0$, the closed constraints therefore
define a compact set.

For the upper bound on a compact set on which the proposed rate
exceeds $b$, choose at each of its points $z$ a grid with
$I_m(\pi_m z)>b$. By lower semicontinuity one can choose a ball
about $\pi_m z$ on whose closure $I_m$ is bounded below by a
constant strictly larger than $b$. Use a finite cover by the
inverse images and apply the grid upper bounds. Exponential tightness extends this bound to closed
sets. For an open set containing $z$ of finite proposed cost $a$,
choose $b>a$ and a compact $K$ with
$\limsup_T v_T^{-1}\log\Prob(Z_T\notin K)\le-b$.
On $K\cup\{z\}$ the grid topology and the uniform topology coincide
by compactness and separation. A grid neighborhood of $z$ meets $K$
only in the open set. The grid event has lower logarithmic bound at least $-a$,
so subtracting $\Prob(Z_T\notin K)$ preserves that bound.
Applying the lower bound to the open set $K^c$ now gives
$\inf_{K^c}I\ge b$. Each sublevel below $b$ is closed in $K$,
which proves goodness.
\end{proof}

\begin{theorem}\label{lim70:main}
For $0<\kappa\le4$, the laws of $Y_T$ on $C([0,1];\R^d)$
satisfy \eqref{lim70:ldp} with speed $b_T^2$ and good rate $I_C$.
\end{theorem}
\begin{proof}
The limiting logarithmic moment generating function in
Lemma~\ref{lim70:laplace} is finite and differentiable everywhere.
The finite-dimensional G\"artner--Ellis theorem \cite{lim:DZ}
gives grid costs
\[
 \sum_i \frac{(\Delta_i y)^\top C^+\Delta_i y}{4l_i}
\]
for paths starting at zero with increments in the range, and
infinite cost otherwise. Indeed a component normal to the range
pairs with a linear functional of zero quadratic cost.
Apply \eqref{lim69:tail} to each stationary increment and take
a union over coordinates to obtain the hypothesis of
Lemma~\ref{lim70:grid}. Coordinates with $C_{jj}=0$ vanish.
The supremum of the grid costs is $I_C$. For finite $I_C$,
the step averages of the derivative converge in $L^2$, and Jensen's inequality
bounds every grid cost by $I_C(y)$.
Conversely, a uniform grid cost bound gives weak compactness in
$L^2$ of the derivatives of the polygonal interpolants on the
range. Their primitives converge uniformly to $y$, so any weak
limit is its derivative. Lower semicontinuity proves the reverse
bound.
\end{proof}

\passage{sub:20-2-3}

Fix two distinct target labels. Let $U$ be their oriented inverse
gap as a state function and put $S=s(U)$, with $s$ as in
Section~\ref{sec:11-1}. In the open chamber let $V$ be its local
response gradient. Formula \eqref{pa:form} gives $|V|_H=1$.
Take smooth truncations $s_N(x)$ of the identity with derivative
one on $[-N,N]$, zero outside $[-2N,2N]$ and between zero and
one everywhere. The function $s_N(S)$ belongs to $\Dom D$
with gradient $s_N'(S)V$. Indeed the derivatives are supported
away from collision. Take $\chi\in C_c^\infty(\R)$ equal to one
on $[-1,1]$. Then $\chi(S/R)s_N(S)$ is a smooth observation
with compact support in the chamber. For $R>2N$, \eqref{fi:form}
and \eqref{pa:form} give
\[
 \|D(\chi(S/R)s_N(S))-s_N'(S)V\|_2
 \le R^{-1}\|\chi'\|_\infty\|s_N\|_\infty .
\]
Let $R\to\infty$ and use closedness. Dominated convergence then
gives $D s_N(S)\to V$ in $L^2$ as $N\to\infty$.

Set $G=\partial^*V$ and $B_t=J_t(V)/\sqrt2$.

\begin{corollary}\label{lim70:gap}
The process $B$ is a standard Brownian motion and
\[
 \mathcal I_t(G)=\sqrt2 B_t-S(X_t)+S(X_0).
\]
The laws of $\mathcal I_{T\cdot}(G)/(b_T\sqrt T)$ satisfy
\eqref{lim70:ldp} with speed $b_T^2$ and good rate
$\tfrac14\int_0^1|\dot y|^2\,\dd t$ with the conventions of
Theorem~\ref{lim70:main}.
\end{corollary}
\begin{proof}
The inverse pair stays off the diagonal, so $S(X_t)$ is bounded
on each compact time interval almost surely. For all large $N$
the increment of $s_N(S)$ there coincides with that of $S$.
In \eqref{en:dir} the stochastic integrals of $D s_N(S)$
converge uniformly in $L^2$ on the interval by Doob's inequality,
and \eqref{en:max} gives the same convergence for the additive
functionals. This proves the identity. Since
$[B]_t=\int_0^t|V(X_s)|_H^2\,\dd s=t$, L\'evy's characterization
applies. Use Theorem~\ref{lim70:main} with $C=1$.
\end{proof}

At $\kappa=4$, $\E_\nu|S|=\infty$ by Theorem~\ref{crit:main}.
The truncation argument uses only the finite energy of the
differential. In particular, it requires no moment estimate on
either endpoint in the representation of $\mathcal I_t(G)$.

\subsection{Large deviations for additive functionals}\label{sec:20-3}
For deviations of order $T$, the tilted densities need not
be close to one. We first compute the least cost of imposing a
mean on each of finitely many time intervals. Passing to smaller
intervals gives a rate expressed in terms of the velocity of the
path.

\passage{sub:20-3-1}
\label{limits:77}

Let $f_j:E\to\R$ and $V_j:E\to H$, $1\le j\le d$, be bounded
measurable functions. Put $B=(B_1,\ldots,B_d)$, where
\[
 B_j(t)=\int_0^t f_j(X_s)\,\dd s+\mathcal I_t(\partial^*V_j),
 \qquad Y_T(t)=T^{-1}B(Tt),\quad 0\le t\le1 .
\]
For $h\in\mathcal H_0$ of Section~\ref{sec:20-1} let
$m(h)=(m_{f_1,V_1}(h),\ldots,m_{f_d,V_d}(h))$. The constrained
energy need not attain its infimum. We take its lower
semicontinuous regularization
\[
 I(x)=\lim_{\epsilon\downarrow0}
    \inf\{\mathcal E(h):h\in\mathcal H_0,\ |m(h)-x|<\epsilon\}.
\]
For $y\in C([0,1];\R^d)$ define
\[
 J(y)=\begin{cases}
 \displaystyle\int_0^1 I(\dot y(t))\,\dd t,
       &y(0)=0,\quad y\ \text{absolutely continuous},\\
 +\infty,&\text{otherwise}.
 \end{cases}
\]

The limiting logarithmic moment generating function of $B(T)$,
after division by $T$, can have a corner at zero,
as we shall see for a critical arc. We therefore derive the upper
bound directly at finite time. Conditioning on a rare event will
produce a density square root whose energy is bounded by the
negative logarithm of the probability per unit time.

Let $Q$ have bounded density with respect to $\Prob$ on
$\mathcal F_T$. For a subinterval $K=[s,t]$ of length $l>0$
define the probability density $p_K$ by
\[
 \int g p_K\,\dd\nu=l^{-1}\E_Q\int_s^t g(X_r)\,\dd r
                        \qquad(g\text{ bounded}).
\]
By stationarity $0\le p_K\le\|\dd Q/\dd\Prob\|_\infty$.
Write $\Delta_K B=B(t)-B(s)$ and $h_K=\sqrt{p_K}$.

\begin{lemma}\label{lim71:cost}
For every finite partition into intervals $K$,
\begin{equation}\label{lim71:blocks}
 h_K\in\mathcal H_0,\qquad
 \E_Q\Delta_K B=|K|\,m(h_K),\qquad
 \sum_K |K|\mathcal E(h_K)\le\operatorname{Ent}(Q\mid\Prob).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{mr:raw} choose a version $q$ of $\dd Q/\dd\Prob$
measurable with respect to the raw path segment $[0,T]$.
By reversibility the reversed segment law has density
$q\circ\mathfrak r_T$ and the same relative entropy. Each density
defines the corresponding law on $\mathcal F_T$.
Apply Theorem~\ref{law:entropy} to the two laws.
Write $v_r$ for the forward
Brownian shift and $\tilde v_r$ for the reversed shift evaluated
at time $T-r$ on the reversed path. By \eqref{law:cost},
\begin{equation}\label{lim71:double}
 \E_Q\int_0^T (|v_r|_H^2+|\tilde v_r|_H^2)\,\dd r
 \le4\operatorname{Ent}(Q\mid\Prob).
\end{equation}
On $K$ equip the product of path space and time with probability
$\xi_K(\dd\omega,\dd r)=Q(\dd\omega)\,\dd r/l$. Then $X_r$ has
law $p_K\nu$ under $\xi_K$. Define
\[
 w_K(X_r)=\E_{\xi_K}\big[(v_r+\tilde v_r)/\sqrt2\mid X_r\big].
\]
Set $w_K=0$ on $\{p_K=0\}$.
By \eqref{en:fbid}, the forward integral on $[s,t]$ and the
reversed integral on $[T-t,T-s]$ enter with the same factor
$1/2$. Subtracting the two Brownian drifts separately gives,
for every bounded field $V$,
\begin{equation}\label{lim71:ibp}
 l^{-1}\E_Q\Delta_K\mathcal I(\partial^* V)
       =\int\langle V,w_K\rangle_H p_K\,\dd\nu.
\end{equation}
Indeed both compensated integrals have mean zero by boundedness. For $V=g e_j$, $g\in\cC$, the left side
is $\int p_K T_{e_j}g\,\dd\nu$ by \eqref{fd:prod}.
Conditional Jensen gives
\[
 \int |p_K w_K|_H^2\,\dd\nu
 \le\frac{\|p_K\|_\infty}{l}\,
  \E_Q\int_K(|v_r|_H^2+|\tilde v_r|_H^2)\,\dd r<\infty .
\]
Thus \eqref{fd:weak} gives $p_K\in\Dom D$ with $D p_K=p_Kw_K$.
Apply the chain rule to $\sqrt{p_K+\epsilon}$. Its gradient
$p_Kw_K/(2\sqrt{p_K+\epsilon})$ has norm bounded by
$\tfrac12\sqrt{p_K}|w_K|_H$, square integrable by conditional
Jensen. Dominated convergence and closedness yield
\[
 Dh_K=\tfrac12 h_K w_K,\qquad
 l\mathcal E(h_K)
 \le \tfrac14\E_Q\int_K(|v_r|_H^2+|\tilde v_r|_H^2)\,\dd r .
\]
Substitute into \eqref{lim71:ibp} and sum using
\eqref{lim71:double}.
\end{proof}

\passage{sub:20-3-2}

\begin{lemma}\label{lim71:law}
For each $h\in\mathcal H_+$, as $T\to\infty$,
\[
 T^{-1}B(T)\longrightarrow m(h)
       \quad\text{in }\Prob^h\text{-probability}.
\]
\end{lemma}
\begin{proof}
For a forward integral the martingale part under $\Prob^h$,
divided by $T$, has second moment at most
$2\|\,|V_j|_H\,\|_\infty^2/T$. The drift average converges by
ergodicity to $2\int\langle V_j,U_h\rangle_H h^2\,\dd\nu$.
Reversal gives the same convergence for the backward integral.
Use \eqref{en:fbid} and apply ergodicity to $f_j$.
\end{proof}

For a partition $0=t_0<\cdots<t_k=1$ set
$l_i=t_i-t_{i-1}$ and write $x_i$ for a desired mean on block
$[Tt_{i-1},Tt_i]$. Suppose temporarily that $x_i=m(h_i)$ with
$h_i\in\mathcal H_+$. Let $Q_T$ start at $\nu$ and use the
dynamic factors of \eqref{lim69:tilt} on the successive blocks.

\begin{proposition}\label{lim71:concat}
In $Q_T$-probability,
\[
 \left(\frac{\Delta_i Y_T}{l_i}\right)_{i=1}^k
   \longrightarrow (m(h_i))_{i=1}^k,\qquad
 \frac1T\log\frac{\dd Q_T}{\dd\Prob}
      \longrightarrow\sum_i l_i\mathcal E(h_i).
\]
\end{proposition}
\begin{proof}
The recursion for the densities $q_i$ in the proof of
Lemma~\ref{lim70:laplace} gives
$\max_i\|q_i\|_\infty\le C(h_1,\ldots,h_k)$ uniformly in $T$,
since each $h_i$ is bounded above and away from zero.
The same proof shows that the increments depend measurably
on their respective segments. Hence Lemma~\ref{lim71:law} gives
the first convergence on all $k$ blocks. Under $Q_T$ the log density is
\[
 \sqrt2\sum_i\int_{Tt_{i-1}}^{Tt_i}
       \langle U_{h_i}(X_s),\dd W_s^{Q_T}\rangle_H
 +\sum_i\int_{Tt_{i-1}}^{Tt_i}|U_{h_i}(X_s)|_H^2\,\dd s .
\]
Here $W^{Q_T}$ is the shifted Brownian motion in \eqref{law:girs}.
The first term has second moment $O(T)$. Apply blockwise ergodicity
to the second and use $\int |U_{h_i}|_H^2\,\dd\nu_{h_i}
=\mathcal E(h_i)$.
\end{proof}

\begin{theorem}\label{lim71:main}
The laws of $Y_T$ and $Y_T(1)$ satisfy the large deviation
principle at speed $T$ with good rates $J$ and $I$, respectively.
For every $\alpha\in\R^d$,
\begin{equation}\label{lim71:pressure}
 \lim_{T\to\infty}\frac1T\log\E e^{\alpha\cdot B(T)}
   =\sup_{h\in\mathcal H_0}
       \{\alpha\cdot m(h)-\mathcal E(h)\}.
\end{equation}
\end{theorem}
\begin{proof}
The relaxed rate $I$ is lower semicontinuous by its definition.
It is convex by the mixture calculation in
Lemma~\ref{lim69:approx}. Write
$K_f^2=\sum_j\|f_j\|_\infty^2$ and
$K_V^2=\sum_j\|\,|V_j|_H\,\|_\infty^2$. The bound
\begin{equation}\label{lim71:coerce}
 |m(h)|\le K_f+2 K_V\sqrt{\mathcal E(h)}
\end{equation}
gives compact rate sublevels, including when $K_V=0$.

\emph{Upper bound on time grids.}
For an open set $O$ of the product space put
$A_O=\{(\Delta_i Y_T/l_i)_i\in O\}$. Suppose first that $O$ is a
ball. If $\Prob(A_O)>0$, take $Q=\Prob(\cdot\mid A_O)$ in
Lemma~\ref{lim71:cost}. Its entropy is $-\log\Prob(A_O)$ and
the means under $Q$ belong to $\overline O$. Hence
\begin{equation}\label{lim71:local}
 \Prob(A_O)\le\exp\left(-T\inf_{x\in\overline O}
                        \sum_i l_i I(x_i)\right).
\end{equation}
For any compact set with cost above $b$, a finite cover by such
balls with closed-ball costs above $b$ proves the compact upper
bound. The ordinary time integrals have increment norms bounded
by $K_f(t-s)$ after scaling. For $r>2K_f(t-s)$ and $K_V>0$,
\eqref{lim69:tail} on each remaining coordinate gives
\[
 \Prob\{|Y_T(t)-Y_T(s)|>r\}
 \le 2d\exp\!\left(-\frac{Tr^2}{16d K_V^2(t-s)}\right).
\]
Coordinates with zero divergence contribute no tail, and
when $K_V=0$ this probability vanishes. This gives exponential
tightness of the grids and of the paths by Lemma~\ref{lim70:grid}.

\emph{Lower bound on time grids.}
Fix a vector $x$ of finite cost in an open set $O$. By the definition of $I$ and Lemma~\ref{lim69:approx}, choose
$h_i\in\mathcal H_+$ whose mean vector lies in the same open set
and with $\sum l_i\mathcal E(h_i)\le\sum l_i I(x_i)+\eta$.
Put $a=\sum_i l_i I(x_i)$ and
$D_T=\{\log(\dd Q_T/\dd\Prob)\le T(a+2\eta)\}$. Then
\[
 \Prob(A_O)\ge e^{-T(a+2\eta)}Q_T(A_O\cap D_T),\qquad
 Q_T(A_O\cap D_T)\longrightarrow1
\]
by Proposition~\ref{lim71:concat}. Let $\eta\downarrow0$.

\emph{Path rate and pressure.}
For the uniform topology, Lemma~\ref{lim70:grid} gives the
supremum of dyadic costs $\sum_i l_i I(\Delta_i y/l_i)$ for
$y(0)=0$. If finite, \eqref{lim71:coerce} gives a uniform $L^2$
bound on the interpolated velocities, hence absolute continuity
as in Section~\ref{sec:20-2}. For absolutely continuous $y$,
let $a_m(t)$ be the mean velocity on the dyadic cell of level
$m$ containing $t$. Differentiation gives $a_m\to\dot y$ almost
everywhere. Fatou's lemma and Jensen's inequality give
\[
 \int_0^1 I(\dot y)\,\dd t
 \le\liminf_m\int_0^1 I(a_m)\,\dd t
 \le\sup_m\int_0^1 I(a_m)\,\dd t
 \le\int_0^1 I(\dot y)\,\dd t .
\]
The one-block argument gives the terminal rate.

Finally, \eqref{lim69:joint} and boundedness of the $f_j$ give
$\E\exp(2\alpha\cdot B(T))\le e^{C_\alpha T}$. On
$\{\alpha\cdot B(T)>RT\}$ the expectation with exponent
$\alpha\cdot B(T)$ is thus at most $e^{(C_\alpha-R)T}$.
On $\{\alpha\cdot B(T)<-RT\}$ the contribution is at most $e^{-RT}$.
Apply the terminal bounds on a finite subdivision of
$[-R,R]$ for $\alpha\cdot Y_T(1)$ and then send the mesh to zero
and $R$ to infinity. The result is
$\sup_x\{\alpha\cdot x-I(x)\}$, unchanged by removing the
relaxation in the definition of $I$ because the linear term
is continuous. This proves \eqref{lim71:pressure}.
\end{proof}

\passage{sub:20-3-3}

Let $w_n>0$, $\sum_{n\ge2}w_n<\infty$, and
$Y_T^\rho(t)=T^{-1}(\mathcal I_{Tt}(\rho_j))_j$. Let $P_{\le N}$ denote projection onto frequencies
at most $N$, and $J_N$ the path rate just proved for the coordinates $n\le N$.

\begin{corollary}\label{lim71:scores}
The laws of $Y_T^\rho$ on $C([0,1];\ell^2(w))$ satisfy the large
deviation principle at speed $T$ with good rate
\[
 J_\rho(y)=\sup_N J_N(P_{\le N}y).
\]
For any path of finite rate,
\[
 J_\rho(y)\ge\tfrac14\int_0^1\sum_j|\dot y_j(t)|^2\,\dd t.
\]
\end{corollary}
\begin{proof}
For a finite set of scores,
$\sum_j|m_j(h)|^2\le4\mathcal E(h)$ by Bessel's inequality
applied to $h e_j$ in $L^2(\nu;H)$. Consequently $I(x)\ge |x|^2/4$ for each finite projection.
Monotone convergence gives the path bound. For a tail of weight $s_N=2\sum_{n>N}w_n$,
\eqref{lim69:max} and Jensen give, for an absolute $c>0$,
\[
 \E\exp\left(\frac{cT}{s_N}
       \sum_{n>N,\tau}w_n\sup_{t\le1}|Y^\rho_{T,n,\tau}(t)|^2\right)
       \le C.
\]
Indeed apply Jensen with weights $w_n/s_N$ and integrate the
scalar tail. This also constructs a continuous version.
For a given $L>0$ choose $N_k\uparrow\infty$ so
$c/(k^2s_{N_k})\ge L+k$. Require the tail suprema in norm to
be at most $1/k$. Require $y(0)=0$ and, for each projection through $N_k$, impose the
closed dyadic increment constraints in Lemma~\ref{lim70:grid}
with constants large enough that their failure probability is
at most $2^{-k}e^{-LT}$ for $T\ge1$, using its explicit sum.
The resulting closed set is compact by finite projection and
uniformly vanishing tails. Its exceptional probability has upper
logarithmic bound at most $-L$. Use the compact-set argument of
Lemma~\ref{lim70:grid} with the increasing projections in place of
time grids.
\end{proof}

The summability condition here is sufficient at speed $T$.
The variance summability threshold for Gaussian convergence in
Section~\ref{sec:14-5} concerns a different scaling.

\subsection{Occupation measures}\label{sec:20-4}
To pass from finitely many averages to the whole occupation
measure we record both forward and inverse marks on a countable
dense set. The closure of these coordinates is compact. On this
closure the full large deviation principle holds. On the space
of homeomorphisms itself, bounded energy still allows an arc of
vanishing length to have an inverse image of macroscopic size.
This will lead to a closed set violating the upper bound.

\passage{sub:20-4-1}
\label{limits:78}

Fix a countable dense sequence $(z_j)$ on $\T$. Let
\[
 \iota(h)=(h(z_j),h^{-1}(z_j))_{j\ge1},\qquad
 K=\overline{\iota(E)}\subset(\T^2)^{\mathbb N}
\]
with the product topology. The compact metric space $K$ can contain
configurations outside $\iota(E)$. In particular, colliding
coordinates can occur in the closure. For a metric space $S$ let
$\mathcal P(S)$ denote the probability measures with the weak
topology. Put
\[
 \mu_T=L_T(1),\qquad \bar\mu_T=\iota_*\mu_T,\qquad
 \bar\nu_u=\iota_*(u^2\nu)\quad (u\in\mathcal H_0).
\]
In $\bar\nu_u$ the index $u$ denotes a density square root.
For $\alpha\in\mathcal P(K)$ and $F\in C(K;\R)$ set
\begin{align}
 J_K(\alpha)
 &=\sup_{O\ni\alpha}\inf\{\mathcal E(u):u\in\mathcal H_0,\
                                      \bar\nu_u\in O\},\label{lim72:relax}\\
 \Lambda_K(F)&=\sup_{u\in\mathcal H_0}
                       \{\bar\nu_u(F)-\mathcal E(u)\}.\label{lim72:press}
\end{align}
The energy in this formula is the reversible variational cost
of Donsker and Varadhan \cite{lim:DV}. The neighborhoods $O$ in \eqref{lim72:relax} are open.
Write $J_E(\mu)=J_K(\iota_*\mu)$. For a bounded measurable
$f$ write $M_f g=fg$ on $L^2(\nu)$.

\begin{lemma}\label{lim72:embed}
Both $\iota:E\to K$ and $\iota_*:\mathcal P(E)\to\mathcal P(K)$
are homeomorphisms onto their images.
\end{lemma}
\begin{proof}
If the coordinates of $h_n$ converge to those of $h\in E$, take
a finite mesh from the labels so fine that the images of its arcs
by $h$ have lengths below $\epsilon<\pi/4$. For large $n$ each
endpoint image is within $\epsilon$ of the limiting one. The length of a positively oriented arc depends continuously
on its ordered pair of distinct endpoints. Since the mesh is
finite, for large $n$ all the image arcs have lengths below
$2\epsilon$. Monotonicity then bounds the distance inside each
arc by $4\epsilon$. Thus
$h_n\to h$ uniformly. The same argument applies to the inverses.
Continuity and injectivity follow from evaluation on a dense set.
For the second assertion, any open set of $E$ is $\iota^{-1}(O)$
with $O$ open in $K$ and $\iota$ injective. If
$\iota_*\mu_n\to\iota_*\mu$, the Portmanteau lower bound for
$O$ gives that for $\iota^{-1}(O)$. This proves convergence in
$\mathcal P(E)$, and the same open sets determine measures.
\end{proof}

\passage{sub:20-4-2}

\begin{theorem}\label{lim72:occ}
At speed $T$, the laws of $\bar\mu_T$ on $\mathcal P(K)$ satisfy
the large deviation principle with good rate $J_K$. The laws of
$\mu_T$ on $\mathcal P(E)$ satisfy the weak principle with rate $J_E$.
Moreover,
\begin{align}
 J_K(\alpha)&=\sup_{F\in C(K;\R)}
                       \{\alpha(F)-\Lambda_K(F)\},\label{lim72:dual}\\
 \Lambda_K(F)&=\sup\sigma(-A+M_{F\circ\iota})
  =\lim_{T\to\infty}T^{-1}\log\E\exp(T\bar\mu_T(F)).\label{lim72:spec}
\end{align}
\end{theorem}
\begin{proof}
If $O$ is open in $\mathcal P(K)$ and $\bar\nu_u\in O$ with
$u\in\mathcal H_0$, choose finitely many continuous tests and an
open ball about their means specifying a neighborhood inside $O$.
The terminal lower bound of Theorem~\ref{lim71:main} gives
\[
 \liminf_T T^{-1}\log\Prob(\bar\mu_T\in O)\ge-\mathcal E(u).
\]
Indeed the terminal rate at this vector of means is at most
$\mathcal E(u)$ by definition. Taking neighborhoods inside $O$
in \eqref{lim72:relax} gives
\[
 \inf_{\alpha\in O}J_K(\alpha)
     =\inf\{\mathcal E(u):u\in\mathcal H_0,\ \bar\nu_u\in O\}.
\]

For an upper bound fix $\alpha$ with $J_K(\alpha)>b$. There
is an open neighborhood $O$ of $\alpha$ with the infimum in
\eqref{lim72:relax} above $b$. Choose continuous tests and an
open ball in their values around those of $\alpha$ with the
closed ball still specifying a subset of $O$. Condition on the
open-ball event of positive probability. Lemma~\ref{lim71:cost}
on the entire block yields a root $u$ whose measure $\bar\nu_u$
belongs to $O$ and whose energy is at most the negative log
probability divided by $T$. Hence the probability is at most
$e^{-Tb}$. Cover any closed set of cost above $b$ by finitely
many such neighborhoods using compactness of $\mathcal P(K)$.
The rate is lower semicontinuous directly from its definition.
Lemma~\ref{lim72:embed} transfers the lower bound for relative
open sets and the upper bound for compact sets to $\mathcal P(E)$. Indeed if
$G=\iota_*^{-1}(V)$ with $V$ open, then
$\inf_V J_K\le\inf_G J_E$. On a compact set $C$ one has
$\inf_{\iota_*C}J_K=\inf_C J_E$.

By Lemma~\ref{lim69:approx}, the epigraph of $J_K$ is the
closure of the convex set
$\{(\bar\nu_u,c):u\in\mathcal H_0,\ c\ge\mathcal E(u)\}$.
Extend the rate by infinity to finite signed measures outside the
probabilities. Separation of the closed convex epigraph in the
weak topology induced by $C(K)$ gives \eqref{lim72:dual}.
Indeed the conjugate is unchanged on taking the closure. The
logarithmic limit follows from \eqref{lim71:pressure}. For the
spectral identity use the Rayleigh principle for the bounded
perturbation of $-A$. The form norm constraint is $u\in\Dom D$,
$\|u\|_2=1$, and replacing a real $u$ by $|u|$ does not increase
the energy. Real functions suffice by decomposing into real and
imaginary parts.
\end{proof}

\passage{sub:20-4-3}

For $0<r<1/4$ let $Y_r$ be the normalized length of the inverse
image of $[0,2\pi r]$. The variable $Y_r$ is continuous on $E$
and converges uniformly to zero on every compact subset as
$r\downarrow0$. This follows from equicontinuity of the inverses.
Set
\[
 C_r=\{h\in E:Y_r(h)\in[1/4,3/4]\}.
\]

We use two ways of leaving compact sets. The first uses the
shrinking arcs in $C_r$. At criticality a second construction,
with a fixed arc, has energy tending to zero. Fix distinct
endpoints and write $S=s(U)$ as in
Section~\ref{sec:20-2}. Take a nonzero smooth function $\psi$ with
compact support in $(1,2)$. For $R>1$ put
\[
 f_R=\psi(S/R),\qquad u_R=|f_R|/\|f_R\|_2 .
\]
Theorem~\ref{an4:sharp} and \eqref{pa:form} at $\kappa=4$ give
\begin{equation}\label{lim72:cheap}
 \|f_R\|_2^2\asymp R^{-1},\qquad
 \mathcal E(f_R)\le C R^{-3},\qquad
 \mathcal E(u_R)\le C R^{-2}.
\end{equation}
The same estimates hold for $-S$. By \eqref{fi:form} these are the energies of the lifted
functions on the welding space.

\passage{sub:20-4-4}

To test the upper bound on closed sets we shall separate
measures of finite cost from empirical measures by projecting
onto three marks. For a tuple $z$ of $m$ distinct labels let $Q_z$ be the inverse
point map and $\Omega_z$ its open chamber as in
Section~\ref{sec:10-4}. Write $\alpha_z=(Q_z)_*\alpha$ for
$\alpha\in\mathcal P(E)$.

\begin{lemma}\label{lim72:density}
For each finite family $z$ of distinct labels,
\[
 J_E(\alpha)<\infty\quad\Longrightarrow\quad
       \alpha_z\ll\lambda^{\otimes m}.
\]
For each $T>0$, $\Prob\{J_E(\mu_T)=+\infty\}=1$.
\end{lemma}
\begin{proof}
Suppose $J_E(\alpha)<\infty$. By \eqref{lim72:relax} and
Lemma~\ref{lim72:embed} there are $u_n\in\mathcal H_0$ with
\[
 u_n^2\nu\Longrightarrow\alpha,\qquad
 \sup_n\mathcal E(u_n)<\infty .
\]
By Lemma~\ref{lim69:approx} we can take $u_n\in\mathcal H_+$,
since changing a normalized root by $\delta$ in $L^2$ changes
its square by at most $2\delta$ in $L^1$.

\emph{A local integration by parts estimate.}
At any $x\in\Omega_z$ the Gram matrix $G(x)$ is positive
definite. The map $v\mapsto(v(x_j))_{j=1}^m$ from $H$ onto
$\R^m$ therefore remains onto when restricted to finite Fourier
fields, by density. Choose real finite horizontal fields
$v_1,\ldots,v_m$ for which $(v_\ell(x_j))_{j,\ell}$ is invertible.
It stays invertible on an angular chart $U$ about $x$.
Fix an open $W$ with $x\in W$ and $\overline W$ compact in $U$.
For each $i$ invert the matrix with a minus sign and use a
smooth cutoff equal to one on $\overline W$ to obtain
$a_\ell\in C_c^\infty(U)$ with
\[
 -\sum_{\ell=1}^m a_\ell(y)v_\ell(y_j)=\mathbf1_{\{i=j\}},
                     \qquad y\in W .
\]
For $\phi\in C_c^\infty(W)$ put $b_\ell=a_\ell(Q_z)$ and
$g=\phi(Q_z)$. By the angular chain rule of
Section~\ref{sec:10-4},
$(\partial_i\phi)(Q_z)=\sum_\ell b_\ell D_{v_\ell}g$.
The functions $b_\ell,g$ and their response gradients are bounded.
Applying the product rule and transposing each direction gives
\begin{align*}
 \int (\partial_i\phi)(Q_z)u_n^2\,\dd\nu
 &=\sum_\ell \E_\nu\!\left[g\left\{
 u_n^2(b_\ell\rho_{v_\ell}-D_{v_\ell}b_\ell)
       -2u_n b_\ell D_{v_\ell}u_n\right\}\right].
\end{align*}
Indeed $u_n^2b_\ell g$ is a bounded form function and
$\delta v_\ell=\rho_{v_\ell}$ is bounded. Cauchy--Schwarz
bounds the absolute value by
$C_W(1+\mathcal E(u_n)^{1/2})\|\phi\|_\infty$.
Pass to the weak limit to get
\[
 \left|\int\partial_i\phi\,\dd\alpha_z\right|
                         \le C_{W,\alpha}\|\phi\|_\infty .
\]

\emph{Absolute continuity.}
Choose $0\le\chi\in C_c^\infty(W)$ equal to one near $x$ and
extend $\beta=\chi\alpha_z$ by zero in $\R^m$. The last bound
applied to $\chi\phi$ gives
$|\beta(\partial_i\phi)|\le C\|\phi\|_\infty$ for all
$\phi\in C_c^\infty(\R^m)$. Integrating along a translation $u$,
\[
 |\beta(\phi(\cdot+u)-\phi)|
 \le\int_0^1|\beta(u\cdot\nabla\phi(\cdot+tu))|\,\dd t
 \le C'|u|\|\phi\|_\infty .
\]
For a smooth probability density $\eta_\delta$ supported in
the ball of radius $\delta$, this gives
$\|\beta*\eta_\delta-\beta\|_{\rm TV}\le C'\delta$ by uniform
density of smooth compactly supported tests in $C_0(\R^m)$.
Thus $\beta$ is absolutely continuous. A countable cover proves
the claim on $\Omega_z$, which has full $\alpha_z$-measure.

\emph{Singularity of the occupation measure.}
Take $m=3$. By \eqref{ito:mark} and \eqref{ito:br} the drift
of each lifted coordinate of $Q_z(X)$ is bounded, and its
martingale part has bracket $t$, since $2G_{ii}=1$. Thus each
martingale part is a standard Brownian motion by L\'evy's
characterization. For $1/3<\gamma<1/2$ the paths are almost surely
$\gamma$-H\"older on $[0,T]$. Subdivision into $n$ equal pieces
covers the range by $n$ balls of radii at most
$C(X,T)n^{-\gamma}$. Their total volume is
$O_{X,T}(n^{1-3\gamma})\to0$. The projected occupation law is
carried by this compact null set. The first assertion therefore
forces $J_E(\mu_T)=\infty$.
\end{proof}

\begin{theorem}\label{lim72:escape}
For $0<\kappa\le4$ there exists $c_\kappa\in[0,\infty)$, with
$c_4=0$, such that for every compact $\mathcal K\subset\mathcal P(E)$,
\begin{equation}\label{lim72:noet}
 \liminf_T T^{-1}\log\Prob(\mu_T\notin\mathcal K)\ge-c_\kappa .
\end{equation}
The rate $J_E$ has a noncompact sublevel. There exists a closed set
$F\subset\mathcal P(E)$ such that
\begin{equation}\label{lim72:closed}
 \inf_F J_E=\infty,\qquad
 \limsup_{T\to\infty}T^{-1}\log\Prob(\mu_T\in F)\ge-c_\kappa .
\end{equation}
No full large deviation principle holds on $\mathcal P(E)$ at
speed $T$ for any rate function.
\end{theorem}
\begin{proof}
Extend $\nu_u=u^2\nu$ from $\mathcal H_+$ to $\mathcal H_0$.
Take a nonnegative $\phi\in C_c^\infty((1/4,3/4))$ with
$\phi\not\equiv0$ and put $u_r=\phi(Y_r)/\|\phi(Y_r)\|_2$.
By \eqref{ra:cost}, for some $b_\kappa<\infty$,
\[
 \nu_{u_r}(C_r)=1,\qquad J_E(\nu_{u_r})\le\mathcal E(u_r)
                        \le b_\kappa .
\]
Every compact $\mathcal K$ is uniformly tight since $E$ is Polish.
Choose compact $K_0\subset E$ with $\inf_{\mu\in\mathcal K}
\mu(K_0)>1/2$. For small $r$, $C_r\cap K_0=\varnothing$.
Thus the sublevel at $b_\kappa$ is noncompact.

Choose $r_n\downarrow0$ and $R_n\uparrow\infty$ in the ranges
above. Define open subsets of $E$ and $\mathcal P(E)$ by
\[
 O_n=\begin{cases}
   \{1/4<Y_{r_n}<3/4\}, &0<\kappa<4,\\
   \{S>R_n\}, &\kappa=4,
 \end{cases}
 \qquad G_n=\{\mu:\mu(O_n)>1/2\}.
\]
Openness of $G_n$ follows from the Portmanteau theorem.
Every compact $\mathcal K$ misses $G_n$ eventually, since
$O_n$ misses $K_0$ eventually in both cases. The laws with
roots $u_{r_n}$ in the first case and $u_{R_n}$ from
\eqref{lim72:cheap} in the second give
\[
 \inf_{G_n}J_E\le c_\kappa+\epsilon_n,\qquad
 \epsilon_n\longrightarrow0 ,
\]
where $c_\kappa=b_\kappa$ below criticality and $c_4=0$.
The open lower bound of Theorem~\ref{lim72:occ} on each fixed
$G_n$ gives \eqref{lim72:noet} on letting $n\to\infty$.

\emph{A closed set of infinite cost.}
By the same lower bound choose $T_n\uparrow\infty$ so large that
\[
 \Prob(\mu_{T_n}\in G_n)\ge
   e^{-T_n(c_\kappa+\epsilon_n+1/n)} .
\]
The measurable set $\{J_E=\infty\}$ has full probability for
each of these occupation laws by Lemma~\ref{lim72:density}.
Inner regularity on the Polish space $\mathcal P(E)$ gives
compact sets $F_n\subset G_n\cap\{J_E=\infty\}$ carrying at least
half the displayed probability. Then $F=\bigcup_n F_n$ is closed.
Indeed a convergent sequence and its limit form a compact set,
so the sequence can meet only finitely many $F_n$. Taking the
limit superior along $T_n$ proves \eqref{lim72:closed}.

Finally suppose a full principle holds with rate $\widetilde J$.
For $\mu\in F$ and any $b>0$, lower semicontinuity of $J_K$
gives an open neighborhood $V$ of $\iota_*\mu$ with
$\inf_{\overline V}J_K\ge b$. Write $G=\iota_*^{-1}(V)$.
The proposed open lower bound and the compact space upper
bound imply
\[
 -\widetilde J(\mu)
 \le\liminf_T T^{-1}\log\Prob(\mu_T\in G)
 \le\limsup_T T^{-1}\log\Prob(\bar\mu_T\in\overline V)
 \le-b .
\]
Thus $\widetilde J$ is infinite on $F$. Its closed upper bound
contradicts \eqref{lim72:closed}.
\end{proof}

A fixed bounded observable still has a full terminal principle
by Theorem~\ref{lim71:main}. We examine its rate for one inverse
arc at the critical parameter.

\subsection{Trapping near a collision}\label{sec:20-5}
In the energy coordinate of a gap the two ends of the
chamber lie at infinite distance. An excursion of order $\sqrt T$
can keep the path close to one end for time $T$. We estimate
the probability of this event under the stationary law.

\passage{sub:20-5-1}
\label{limits:79}

For a fixed proper oriented arc $I$ with distinct endpoints put
\[
 R=p_I,\qquad U=2\pi R,\qquad S=s(U),\qquad
 S_t=S(X_t),\qquad M_T=T^{-1/2}\max_{0\le t\le T}|S_t|.
\]
Here $p_I$ is defined in Section~\ref{sec:19-1} and $s$ in
Section~\ref{sec:11-1}. The signed coordinate $S_t$ is continuous
and finite on each compact time interval. Let $b=\kappa/4$.
For $b<1$ recall that $D_b=1-2b$ if $b\le1/3$ and
$D_b=(1-b)^2/(4b)$ otherwise. For $T>1$ write
\[
 v_b(T)=\begin{cases}T,& b<1,\\ \log T,& b=1,\end{cases}
 \qquad
 H_b(x)=\begin{cases}D_b x^2/2,& b<1,\\
                \tfrac12\mathbf1_{\{x>0\}},& b=1
                \end{cases}
 \quad (x\ge0).
\]
To estimate the maximum we first bound the probability of
entering a tail. At criticality we also need a lower bound for
the probability of staying inside a band.

Put $p(L)=\nu\{|S|\ge L\}$ for $L>0$.
\begin{lemma}\label{lim73:upper}
For $T>0$ and $0<d<L$,
\[
 \Prob\{\max_{t\le T}|S_t|\ge L\}
          \le C(1+T/d^2)p(L-d).
\]
\end{lemma}
\begin{proof}
Take $g=\min\{1,(|S|-L+d)_+/d\}$. Truncation as in
Section~\ref{sec:20-2}, the chain rule and \eqref{pa:form} give
\[
 g\in\Dom D,\qquad \|g\|_2^2\le p(L-d),\qquad
 \mathcal E(g)\le d^{-2}p(L-d).
\]
At a hit the supremum of $g(X_t)$ is one. By
\eqref{law:exact} and \eqref{law:orient},
\[
 \E\sup_{t\le T}g(X_t)^2
 \le 2\|g\|_2^2+2\E\sup_{t\le T}|g(X_t)-g(X_0)|^2
 \le 2\|g\|_2^2+CT\mathcal E(g).
\]
\end{proof}

\begin{lemma}\label{lim73:stay}
Let $F\subset E$ be closed. For $f\in\Dom D$ with
$0\le f\le\mathbf1_F$ and $\|f\|_2>0$,
\[
 \Prob\{X_t\in F\ \text{for all }t\in[0,T]\}
 \ge\|f\|_2^2\exp\{-T\mathcal E(f)/\|f\|_2^2\}.
\]
\end{lemma}
\begin{proof}
For $r>0$ let $P_r=e^{-rA}$ and $B_r=\mathbf1_F P_r\mathbf1_F$
with the indicators acting by multiplication. The operator
$B_r$ preserves positivity and has spectrum in $[0,1]$.
For $n=2^k$, $r=T/n$, the Markov property and Jensen's inequality
for the spectral measures of $B_r$ and $A$ give
\begin{align*}
 \Prob\{X_{jr}\in F,\ 0\le j\le n\}
 &=\langle\mathbf1_F,B_r^n\mathbf1_F\rangle
 \ge\langle f,B_r^n f\rangle\\
 &\ge\|f\|_2^2\left(\frac{\langle f,P_r f\rangle}
                                   {\|f\|_2^2}\right)^n
 \ge\|f\|_2^2 e^{-T\mathcal E(f)/\|f\|_2^2}.
\end{align*}
Take the decreasing intersection over $k$ and use continuity.
\end{proof}

\begin{theorem}\label{lim73:extremes}
The laws of $M_T$ on $[0,\infty)$ satisfy the large deviation
principle with speed $v_b(T)$ and rate $H_b$. If $b=1$, then for
each sign and $0<u<v<\infty$,
\begin{equation}\label{lim73:band}
 \Prob\{u\sqrt T\le\pm S_t\le v\sqrt T
                  \text{ for all }0\le t\le T\}\asymp T^{-1/2}.
\end{equation}
\end{theorem}
\begin{proof}
Let $z$ be the ordered pair of endpoints and let $w_z$ denote
the density of $S$ in \eqref{pa:form}. For $b<1$ let $\ell$ be
the exponent in \eqref{pa:weight}, and
$c_0$ the constant of Lemma~\ref{pa:shift}. For large $L$,
substitution $r=L+u/L$ in the two tails gives
\[
 p(L)\asymp L^{-2\ell}\exp\{-D_b(L-c_0)^2/2\}.
\]
Indeed the remaining integrand is bounded by
$C(1+u)^{|1-2\ell|}e^{-D_bu/2}$ for $u\ge0$ and bounded below
by a positive constant on $[0,1]$. Thus
$\log p(L)=-D_b L^2/2+O(L+\log L)$ as $L\to\infty$.
For fixed $x>0$ put $L=x\sqrt T$. Lemma~\ref{lim73:upper}
with $d=1/L$ gives
\[
 p(L)\le\Prob(M_T\ge x)\le C(1+TL^2)p(L-1/L).
\]
The logarithms divided by $T$ converge to $-D_bx^2/2$.
For $0<u<v$ subtract the tail at $v$ from the one at $u$.
The tail at $u$ has the larger exponential order, giving the lower
bound on $[u,v)$ with exponent $-D_bu^2/2$.

For $b=1$, Theorem~\ref{an4:sharp} gives $p(L)\asymp L^{-1}$.
Now $d=L/2$ yields $\Prob(M_T\ge x)\le C_xT^{-1/2}$.
Take $0\le\psi\le1$ smooth, nonzero and supported in $(u,v)$.
For $f=\psi(\pm S/\sqrt T)$,
\begin{align*}
 \|f\|_2^2&=\sqrt T\int_u^v\psi(r)^2 w_z(\pm r\sqrt T)\,\dd r
 \asymp T^{-1/2},\\
 \mathcal E(f)&=T^{-1/2}\int_u^v|\psi'(r)|^2w_z(\pm r\sqrt T)\,\dd r
 \le C T^{-3/2}.
\end{align*}
Apply Lemma~\ref{lim73:stay} to the closed band. Its probability
is bounded above by the initial mass, proving \eqref{lim73:band}.

In both cases $M_T\to0$ in probability. A nonempty closed set
omitting zero is contained in the upper tail at its positive
minimum. For an open set omitting zero take compact intervals
of positive length inside it and let their left endpoints approach
its infimum. Sets containing zero have the asserted upper or lower
bound by the probability limit.
\end{proof}

The rate is good precisely for $b<1$. At $b=1$ the probability
of remaining in a band up to time $T$ has the same order as the
probability of starting there. This yields a lower bound for
the variance of the empirical arc length.

\passage{sub:20-5-2}

Let $m=\lambda(I)=\E_\nu R$ and put
\[
 A_T(t)=L_T(t)R,\qquad C_T=\int_0^T(R(X_s)-m)\,\dd s,
\]
\[
 \mathcal D=\{y\in C([0,1]):y(0)=0,\ 
                 0\le y(t)-y(s)\le t-s\ (s<t)\}.
\]
By Theorem~\ref{lim65:averages}, $A_T(t)\to mt$ almost surely
uniformly in $t$. At criticality the cost at speed $T$ cannot
distinguish this line from any other path in $\mathcal D$.

\begin{theorem}\label{lim73:flat}
If $\kappa=4$, the laws of $A_T$ on $C[0,1]$ satisfy the large
deviation principle at speed $T$ with good rate
\[
 J(y)=\begin{cases}0,&y\in\mathcal D,\\+\infty,&y\notin\mathcal D.\end{cases}
\]
For every $\theta\in\R$,
\[
 \lim_{T\to\infty}T^{-1}\log\E e^{\theta T A_T(1)}
       =\max(0,\theta).
\]
For all sufficiently large $T$ and a constant $c>0$,
\[
 \E C_T^2\ge cT^{3/2},\qquad
 T^{-2}\E C_T^2\longrightarrow0,\qquad
 \|R-m\|_{-1}=\infty .
\]
\end{theorem}
\begin{proof}
For the normalized roots $h_L^\pm$ obtained from
\eqref{lim72:cheap} with $\pm S$, we have
\[
 \int R\,(h_L^-)^2\,\dd\nu\longrightarrow0,\qquad
 \int R\,(h_L^+)^2\,\dd\nu\longrightarrow1,\qquad
 \mathcal E(h_L^\pm)\longrightarrow0 .
\]
Indeed $s^{-1}(-L)\to0$ and $s^{-1}(L)\to2\pi$.
For $0\le x\le1$ put
$h_L=((1-x)(h_L^-)^2+x(h_L^+)^2)^{1/2}$.
Lemma~\ref{lim69:approx} yields
\[
 h_L\in\mathcal H_0,\qquad
 \int R h_L^2\,\dd\nu\to x,\qquad
 \mathcal E(h_L)\le(1-x)\mathcal E(h_L^-)+x\mathcal E(h_L^+)\to0.
\]
For $f=R,V=0$ the terminal rate in Theorem~\ref{lim71:main}
is therefore zero on $[0,1]$ and infinite off it. Integrating
the rate on the derivative gives the asserted path cost.
The class $\mathcal D$ is compact by equicontinuity.
In \eqref{lim71:pressure} the supremum is thus
$\sup_{0\le x\le1}\theta x=\max(0,\theta)$.

On the negative band in \eqref{lim73:band} with $u=1,v=2$,
\[
 A_T(1)\le s^{-1}(-\sqrt T)/(2\pi)\le m/2
\]
for large $T$. Thus $\E C_T^2\ge(mT/2)^2 c' T^{-1/2}$.
Dominated convergence applied to $(A_T(1)-m)^2$ gives the
second limit. Finally \eqref{lim65:var} yields
$\|R-m\|_{-1}^2=\lim_T(2T)^{-1}\E C_T^2=\infty$.
\end{proof}

The same pair exhibits two behaviors. Its energy coordinate
has a unit gradient whose weak divergence obeys the quadratic
moderate deviation law of Corollary~\ref{lim70:gap}. The gap
itself records the time spent near either end and has a flat
rate at speed $T$. The second moment bound leaves open the size
of typical fluctuations of $C_T$.

\passage{sub:20-5-3}

For $h\in E$ write $\beta_h=h_*\lambda$. Thus $\beta_h(I)=p_I(h)$.
On $[0,1]\times\T$ consider the random probability measure
\[
 \eta_T(\dd t,\dd z)=\dd t\,\beta_{X_{Tt}}(\dd z).
\]
Denote by $\mathcal P_1$ the probabilities on this product with
Lebesgue first marginal. It is a closed subset of a compact space
in the weak topology.

\begin{corollary}\label{lim73:distribution}
If $\kappa=4$, the laws of $\eta_T$ satisfy the large deviation
principle at speed $T$ with good rate
\[
 I(\eta)=\begin{cases}0,&\eta\in\mathcal P_1,\\
              +\infty,&\eta\notin\mathcal P_1.\end{cases}
\]
\end{corollary}
\begin{proof}
For $\phi_1,\ldots,\phi_d\in C(\T;\R)$ set
$f_i(h)=\int\phi_i\,\dd\beta_h$. Write $f=(f_1,\ldots,f_d)$
and $\phi=(\phi_1,\ldots,\phi_d)$.
For fixed $z$ choose proper arcs $I$ shrinking to $z$. For each
arc let $u_L$ denote the root $h_L^+$ in the preceding proof.
Then
\[
 \left|\int f(h)u_L(h)^2\,\nu(\dd h)-\phi(z)\right|
 \le\sup_{u\in I}|\phi(u)-\phi(z)|
       +2\|\phi\|_\infty\int(1-p_I)u_L^2\,\dd\nu.
\]
Letting $L\to\infty$ first and then shrinking the arcs shows
that the terminal rate of Section~\ref{sec:20-3} vanishes on
$\phi(\T)$. By convexity it vanishes on its entire convex hull.

Given $\eta\in\mathcal P_1$, write
$y(t)=\int_{[0,t]\times\T}\phi(z)\,\eta(\dd s,\dd z)$.
This path starts at zero and is Lipschitz. Its derivative belongs
almost everywhere to the compact convex hull of $\phi(\T)$,
by taking limits of interval averages. Thus the path rate at
$y$ in Theorem~\ref{lim71:main} is zero. Every weak neighborhood
of $\eta$ contains, relative to $\mathcal P_1$, one specified by
finitely many such cumulative integrals at finitely many times.
Indeed approximate each continuous product-space test uniformly
by a function constant in time on successive intervals with
continuous spatial coefficients. Endpoints have zero mass.
The path lower bound gives lower exponent zero on the neighborhood.
The upper bound follows from $\eta_T\in\mathcal P_1$.
\end{proof}

For a finite partition into nonempty arcs of positive length
one can also take their indicators directly. The mean vector of
the inverse arc lengths ranges over the probability simplex after
relaxation at zero cost. Indeed the roots concentrated in
the interior of one cell give its vertex, and mixtures yield
the convex hull. Each mean vector belongs to the simplex, so
the relaxed cost is infinite outside it. By Theorem~\ref{lim71:main}
the cumulative paths of zero cost are precisely the absolutely
continuous paths starting at zero with derivative in the simplex
almost everywhere. Among them Theorem~\ref{lim65:averages}
identifies the almost sure limit, the line whose slopes are the
arc lengths.

Here we have prescribed the time spent in different configurations.
We next prescribe the motion between configurations and let the
time available for that motion tend to zero.
\section{Short time asymptotics}\label{ch:21}

We now fix the initial welding and shorten the observation
interval. An inverse mark moves under a horizontal field by
evaluation of the field at its current position, with a minus
sign. Thus prescribing the paths of finitely many marks gives
a family of linear constraints on the field at each time. We
shall pass from these constraints to the cost of a path of
weldings and identify the minimum cost between two endpoints
with one quarter of the squared intrinsic distance.

\subsection{Controlled motions of the boundary}\label{sec:21-1}
By Theorem~\ref{fi:memory} the drift of finitely many inverse
marks can depend on the unobserved part of the welding. Their
matrix of quadratic covariations depends only on their current
positions. The drift is bounded, so on a short interval the
matrix alone will determine the cost.

\passage{sub:21-1-1}
\label{limits:80}

We keep $0<\kappa\le4$ fixed. Use the state space $E$ of
Section~\ref{sec:19-1}, with its topology of uniform convergence
of maps and inverses.
Let $\Prob_h$ be a regular conditional law of the stationary path
$X$ given $X_0=h$ on the uncompleted path space, and $\E_h$
its expectation.
We take the unit clock of Section~\ref{sec:12-2}.
For $\epsilon>0$ and $0\le t\le1$ put
\[
 X^\epsilon_t=X_{\epsilon t},\qquad
 Y^\epsilon_t=X_{\epsilon t}^{-1}\circ X_0 .
\]
The relative motion $Y^\epsilon$ starts at the identity.
We use the uniform topology on $C([0,1];E)$.

For $v\in L^2(0,1;H)$ put $\|v\|^2=\int_0^1 |v_t|_H^2\,\dd t$.
Define $\Phi^v$ in angular lifts by
\begin{equation}\label{lim74:ode}
 \Phi_t^v(x)=x-\int_0^t v_s(\Phi_s^v(x))\,\dd s .
\end{equation}
Existence and uniqueness follow below. The sign agrees with
$D_vq_z=-v(q_z)$. With the convention $\inf\varnothing=\infty$ set
\[
 J(\phi)=\tfrac14\inf_{\Phi^v=\phi}\|v\|^2,\qquad
 I_h(\gamma)=\tfrac14\inf_{\gamma_t=h\circ(\Phi^v_t)^{-1},\,0\le t\le1}
                   \|v\|^2 .
\]

The candidate rate $J$ is independent of $\kappa$, although the initial
law and drift depend on it. For a Schilder theorem on the circle
diffeomorphism group see Ren and Zhang \cite{lim74:RZ}. Our
proof in Section~\ref{sec:21-2} starts with the martingales of
finitely many marks. We first show why their energies determine
a compact family of paths of homeomorphisms.

Recall the evaluation vector $k_x=K(\cdot-x)\in H$ of
Section~\ref{sub:1-2-1}. Write $a(u)=2(K(0)-K(u))$ and
$s(u)=\int_\pi^u a(r)^{-1/2}\,\dd r$
as in \eqref{col:intrinsic}. The map $s$ carries $(0,2\pi)$ onto
$\R$. For a pair $x<y<x+2\pi$ in a lift, denote the gap of its
images under \eqref{lim74:ode} by $u_t$.

\begin{lemma}\label{lim74:flow}
For each $v\in L^2(0,1;H)$ equation~\eqref{lim74:ode} has a
unique solution $\Phi^v\in C([0,1];E)$. On each closed ball
the map $v\mapsto\Phi^v$ is weakly continuous into this path
space. For $0\le r\le t\le1$,
\begin{align*}
 \sup_x|\Phi_t^v(x)-\Phi_r^v(x)|
   &\le 2^{-1/2}\sqrt{t-r}\,\|v\|,\\
 |s(u_t)-s(u_r)|&\le\int_r^t|v_b|_H\,\dd b .
\end{align*}
\end{lemma}
\begin{proof}
For step controls with finite Fourier values, the two estimates follow
from $\|k_x\|_H^2=1/2$ and
\[
 |\dot u_t|\le |v_t|_H\|k_{\Phi_t^v(y)}-k_{\Phi_t^v(x)}\|_H
                 =|v_t|_H\sqrt{a(u_t)} .
\]
On $\|v\|\le M$ every initial gap $u$ therefore gives an image gap in
$[s^{-1}(s(u)-M),s^{-1}(s(u)+M)]$. Interchanging $u$ and $u_t$ gives the same estimate. Thus
$\omega_M(u)=s^{-1}(s(u)+M)$ bounds small spatial increments
of both the maps and their inverses, with $\omega_M(u)\downarrow0$
as $u\downarrow0$. For the inverses at times $r,t$, apply this
modulus to the two images of $(\Phi_r^v)^{-1}(x)$ to get
equicontinuity in time. The lifted maps
are uniformly bounded on one period. Arzel\`a--Ascoli gives
subsequential uniform convergence to a path of homeomorphisms.

Suppose $v_n\rightharpoonup v$ and the corresponding paths converge to
$\phi$. For each $x,t$, the functions
${\bf1}_{[0,t]}(b) k_{\Phi_b^{v_n}(x)}$ converge strongly in
$L^2(0,1;H)$ to ${\bf1}_{[0,t]}(b) k_{\phi_b(x)}$. Pairing them
with $v_n$ passes \eqref{lim74:ode} to the limit. This proves
existence by approximation. For any two solutions and any interval
where their gap lies in $(0,2\pi)$, the chain rule again gives
$|(\dd/\dd t)s(u_t)|\le |v_t|_H$ almost everywhere. The gap cannot
approach either endpoint of $(0,2\pi)$ at the ends of the interval,
since $s$ diverges there. This rules out separation of two solutions
starting together.
The estimates therefore pass to arbitrary controls by strong
approximation. For a weakly convergent sequence the same
compactness and pairing argument identifies every limit with
$\Phi^v$. This proves weak continuity since the weak topology
on a closed ball is metrizable by separability.
\end{proof}

In particular, weak compactness of closed balls and
lower semicontinuity of the norm give, for $a\ge0$,
\[
 \{J\le a\}=\{\Phi^v:\|v\|\le2\sqrt a\},\qquad
 \{I_h\le a\}=\{h\circ(\Phi^v)^{-1}:\|v\|\le2\sqrt a\}.
\]
Both sets are compact and all finite infima are attained. A path $\Phi^v$ determines $v$ uniquely in
$L^2(0,1;H)$. Indeed, differentiate the equations for countably
many dense starting points on a common set of full time measure
and use continuity of the fields on the circle.

\passage{sub:21-1-2}

Choose a dense sequence of distinct $p_i\in\T$ and take representatives
in $[0,2\pi)$. For each $m$ let $p=(p_1,\ldots,p_m)$.
For a path $\phi$ starting at the identity let $\pi_m\phi$
be the real lifts of $\phi_t(p_i)$ starting at $p_i$.
Write $G(x)_{ij}=K(x_i-x_j)$, using periodic extension on $\R^m$.
Its entries are bounded and globally Lipschitz by
\eqref{col:kernel}. It is positive definite on each lift of
the open chamber $\Omega_p$ by Section~\ref{sec:8-1}.

For $y\in C([0,1];\R^m)$ starting at $p$ and a deterministic
vector step function $\xi$ put
\[
 F_\xi(y)=\int_0^1 \xi_t^\top\,\dd y_t
              -\int_0^1\xi_t^\top G(y_t)\xi_t\,\dd t,\qquad
 J_m(y)=\sup_\xi F_\xi(y).
\]
The first integral is the sum of increments with the successive
step values.

\begin{lemma}\label{lim74:finite}
For every $y\in C([0,1];\R^m)$ with $y_0=p$,
\begin{equation}\label{lim74:j}
 J_m(y)=\tfrac14\inf_{\pi_m\Phi^v=y}\|v\|^2
       =\tfrac14\int_0^1\dot y_t^\top G(y_t)^{-1}\dot y_t\,\dd t ,
\end{equation}
where the last term is infinite unless $y$ is absolutely continuous
and stays in the lifted chamber.
\end{lemma}
\begin{proof}
Write $U_\xi(t)=\sum_i \xi_t^i k_{y_t^i}$. Its squared norm in
$L^2(0,1;H)$ is the second integral in $F_\xi$. For any realizing
control, $\int \xi^\top\dd y=-\langle v,U_\xi\rangle$, whence
$F_\xi(y)\le\|v\|^2/4$. Conversely, if $J_m(y)<\infty$, optimization
over scalar multiples of $\xi$ yields
\[
 \left|\int \xi^\top\dd y\right|\le 2\sqrt{J_m(y)}\,\|U_\xi\|.
\]
Riesz representation on the closed span gives a vector $v$ of
norm at most $2\sqrt{J_m(y)}$ with
$\int\xi^\top\dd y=-\langle v,U_\xi\rangle$.
Indicator tests recover \eqref{lim74:ode} for the $m$ starting points.
Lemma~\ref{lim74:flow} excludes collisions.

For an absolutely continuous path in the chamber the least norm
solution of $v_t(y_t^i)=-\dot y_t^i$ is
\[
 v_t=-\sum_i (G(y_t)^{-1}\dot y_t)_i k_{y_t^i}.
\]
Indeed any other solution differs by a vector orthogonal to all
$k_{y_t^i}$. The squared norm of the displayed vector is
$\dot y_t^\top G(y_t)^{-1}\dot y_t$. If the integral is finite
the field realizes $y$ by uniqueness. If it is infinite the
pointwise minimum precludes every $L^2$ control.
\end{proof}

\subsection{Short-time probabilities from a given welding}\label{sec:21-2}
The starting angles of the relative motion correspond to the
target labels $h(p_i)$ when $X_0=h$. We therefore need a
conditional martingale identity whose exceptional set of
initial states is independent of the labels.

\passage{sub:21-2-1}

Choose a set of full $\nu$-measure on which $\Prob_h(X_0=h)=1$.
Under $\Prob_h$ put $Y_t=X_t^{-1}\circ h$. For a list of distinct
starting angles $p=(p_1,\ldots,p_m)$ let $\Theta^i$ be the lift of
$Y_t(p_i)$ starting at $p_i$. We work on $[0,1]$ with the completed
right continuous natural filtration under $\Prob_h$. Fix a bounded
measurable version of the
angular drift $B$ in \eqref{ito:mark}. By
\cite[Proposition 3.5]{D} we may take it to satisfy
\[
 |B(g,x)-B(g,y)|\le C_\kappa r(1+\log(2\pi/r)),\qquad
 r=d_\T(x,y)>0 ,
\]
for every $g\in E$. Indeed it suffices to impose the bound on
a countable dense set of angles and use the continuous version,
setting $B$ identically zero on the exceptional set of states.
By stationarity the modification does not change any drift
integral under $\Prob$.

\begin{lemma}\label{lim74:cond}
There exists $E_0\subset E$, $\nu(E_0)=1$, such that for
all $h\in E_0$ and all finite families of distinct starting angles,
\[
 \Theta_t=p+\int_0^t b_s\,\dd s+N_t,\qquad
 b_s^i=B(X_s,\Theta_s^i),\qquad
 \dd[N^i,N^j]_s=2G_{ij}(\Theta_s)\,\dd s
\]
with $N$ a continuous square integrable martingale under $\Prob_h$.
\end{lemma}
\begin{proof}
First disintegrate \eqref{ito:mark} and \eqref{ito:br} for a
countable dense set of deterministic target labels $z$, with the
lifts $\Theta^z$ of $q_z(X)$ from Section~\ref{sec:12-2}.
Choose the initial lift in $[0,2\pi)$ as a function of $X_0$.
For the martingale parts $N^z$ it suffices to test increments of
$N^z$ and $N^zN^w-2\int_0^\cdot K(\Theta^z_s-\Theta^w_s)\,\dd s$
at rational times against a countable generating algebra of the
raw past. Multiply each test by bounded functions of $X_0$ before
conditioning. The squared suprema of the martingale parts are
integrable by the bracket bound. Hence for almost every $h$ all
these tests hold, $X_0=h$ almost surely, and the integrability
persists. The monotone class theorem extends each test to the
raw past. For $s<t$ take rational $s_n\downarrow s$, $t_n\downarrow t$
in $[0,1]$. A bounded variable in the right continuous past at $s$
has a version measurable in each completed past at $s_n$.
Pass to the limit by continuity and the integrable maximal bounds.

For any other $z$, approximate by the chosen targets, choosing
initial lifts converging to the prescribed lift. Continuity of
the inverse path on the compact time interval gives uniform
convergence of the lifted trajectories. For nearby targets the
difference of lifts stays within $2\pi$ by order preservation.
Continuity of $B$ in the angle and bounded convergence give
uniform convergence of the drift integrals. For approximating
targets $z_n$ the bound
\[
 \sup_{t\le1}|N_t^{z_n}|
 \le \sup_{t\le1}|N_t^{z_1}|+4\pi+2\|B\|_\infty
\]
holds after choosing all initial lifts in a common period.
The square of the right side is integrable under $\Prob_h$.
Dominated convergence gives $N^{z_n}\to N^z$ in
$L^2(\Prob_h;C[0,1])$. Cauchy--Schwarz gives convergence of
products in $L^1$, and bounded convergence applies to the
bracket integrals. The same set of initial states works for all
targets. We may now use the labels $z_i=h(p_i)$.
\end{proof}

\passage{sub:21-2-2}

Fix $m$. Put $Z^{(m)}_t=\Theta_{\epsilon t}$ and $M_t=N_{\epsilon t}$.
With the rescaled filtration we have
\[
 \dd Z^{(m)}_t=\epsilon b_{\epsilon t}\,\dd t+\dd M_t,\qquad
 \dd[M]_t=2\epsilon G(Z^{(m)}_t)\,\dd t .
\]
The following argument uses only the indicated bracket and the
uniform bound on the drift.

\begin{proposition}\label{lim74:finitebounds}
For each $m\ge1$, $J_m$ is a good rate function on the space
of lifted paths starting at $p$. For $C$ closed and $O$ open
in this space,
\begin{align*}
 \limsup_{\epsilon\downarrow0}\epsilon\log
       \sup_{h\in E_0}\Prob_h(Z^{(m)}\in C)&\le-\inf_C J_m,\\
 \liminf_{\epsilon\downarrow0}\epsilon\log
       \inf_{h\in E_0}\Prob_h(Z^{(m)}\in O)&\ge-\inf_O J_m .
\end{align*}
\end{proposition}
\begin{proof}
\emph{Upper bound.}
The rate is good by Lemmas~\ref{lim74:flow} and \ref{lim74:finite}.
For deterministic $\xi\in L^2(0,1;\R^m)$ write $L_\xi$ for the
terminal stochastic exponential
\[
 L_\xi=\exp\left\{\frac{1}{\epsilon}\int_0^1\xi_t^\top\,\dd M_t
            -\frac{1}{\epsilon}\int_0^1\xi_t^\top G(Z^{(m)}_t)\xi_t\,\dd t\right\}.
\]
Its mean is one since $G$ is bounded. For step functions,
\[
 \sup_{h\in E_0}\E_h e^{F_\xi(Z^{(m)})/\epsilon}
 \le\exp\left(C_m\int_0^1|\xi_t|\,\dd t\right)
\]
with $C_m$ a uniform bound on $|b|$. On a compact set $K_0$ and
for $a_0<\inf_{K_0}J_m$, the open sets $\{F_\xi>a_0\}$ cover
$K_0$. A finite subcover and the last inequality give the upper
bound on $K_0$ by letting $a_0\uparrow\inf_{K_0}J_m$.

Each coordinate $M^i$ is a Brownian motion scaled by
$\sqrt\epsilon$ under every $\Prob_h$, since $2G_{ii}=1$.
For $A\ge1$ the probability that any successive increment of $M$
on a dyadic grid of level $j\ge0$ exceeds $A2^{-j/4}$ in maximum
norm is at most
\[
 2m\sum_{j\ge0}2^j
      \exp\left(-\frac{A^2 2^{j/2}}{2\epsilon}\right)
 \le c_m e^{-A^2/(4\epsilon)}\qquad (0<\epsilon\le1).
\]
On the complementary event, approximating the two endpoints of
each interval by dyadic points and summing the geometric tails
gives a $1/4$-H\"older bound $C A$ for $M$. The drift adds at most
$C_m$ to the bound. These closed H\"older balls are compact in
the uniform topology. Intersecting a closed set with such a ball
and letting $A\to\infty$ proves the full upper bound.

\emph{Change of drift.}
Choose $y$ of finite cost in the open set $O$. Its image lies in a compact subset of the lifted chamber.
Take $\xi_t=G(y_t)^{-1}\dot y_t/2$ in $L^2$ and put
$\dd Q_h=L_\xi\,\dd\Prob_h$. By Girsanov's theorem \cite[Chapter VIII]{RY},
\[
 \dd Z^{(m)}_t=\big(\epsilon b_{\epsilon t}+2G(Z^{(m)}_t)\xi_t\big)\,\dd t
                   +\dd\widetilde M_t,\qquad
 [\widetilde M]=[M].
\]
Here $\widetilde M$ is a $Q_h$-martingale. Since
$\dot y=2G(y)\xi$, the Lipschitz bound on $G$ gives
\[
 \|Z^{(m)}-y\|_\infty\le
 (\epsilon C_m+\|\widetilde M\|_\infty)
              \exp\left(2\operatorname{Lip}(G)\int_0^1|\xi_t|\,\dd t\right).
\]
Doob's inequality gives $\sup_{h\in E_0}\E_{Q_h}\|\widetilde M\|_\infty^2
\le4m\epsilon$. Hence $Q_h\{Z^{(m)}\in O\}\to1$ uniformly, and
\[
 \epsilon\operatorname{Ent}(Q_h\mid\Prob_h)
 =\E_{Q_h}\int_0^1\xi_t^\top G(Z^{(m)}_t)\xi_t\,\dd t
 \longrightarrow \int_0^1\xi_t^\top G(y_t)\xi_t\,\dd t=J_m(y)
\]
uniformly in $h\in E_0$. For any event $B_0$, Jensen's inequality
on $B_0$ and its complement gives
\[
 Q_h(B_0)\log(1/\Prob_h(B_0))\le
              \operatorname{Ent}(Q_h\mid\Prob_h)+\log 2.
\]
For $B_0=\{Z^{(m)}\in O\}$ we obtain
\[
 \liminf_{\epsilon\downarrow0}\epsilon\log
    \inf_{h\in E_0}\Prob_h(B_0)\ge-J_m(y).
\]
Take the infimum of $J_m(y)$ over $y\in O$.
\end{proof}

\passage{sub:21-2-3}

\begin{theorem}\label{lim74:path}
For $E_0$ as in Lemma~\ref{lim74:cond}, $C$ closed and $O$
open in $C([0,1];E)$,
\begin{align}
 \limsup_{\epsilon\downarrow0}\epsilon\log
    \sup_{h\in E_0}\Prob_h(Y^\epsilon\in C)&\le-\inf_C J,
      \label{lim74:upper}\\
 \liminf_{\epsilon\downarrow0}\epsilon\log
    \inf_{h\in E_0}\Prob_h(Y^\epsilon\in O)&\ge-\inf_O J .
      \label{lim74:lower}
\end{align}
At speed $\epsilon^{-1}$ the laws of $Y^\epsilon$ under $\Prob$
and of $X^\epsilon$ under $\Prob_h$, $h\in E_0$, satisfy the large
deviation principle with good rates $J$ and $I_h$, respectively.
\end{theorem}
\begin{proof}
On the closed subspace of paths starting at $\id$, the projections
$\pi_m$ are continuous. Indeed lifts with identical initial value
vary uniformly whenever the circle paths do. Conversely, convergence
of all the projected paths to those of a path $\phi$ implies
uniform convergence in path space. Choose a finite mesh among the
$p_i$ so fine that for every time each mesh arc has image of length
less than $\delta<\pi/4$ under $\phi$. This is possible by uniform
continuity and preservation of order. Once the mesh trajectories
are within $\delta$ in the lifts, intermediate images lie within
$2\delta$ of their limits by monotonicity. The inverse estimate
in Section~\ref{sec:1-1} applies with a common modulus for the inverses
of $\phi_t$. Thus open cylinders in finitely many trajectories give
a neighborhood basis, as can also be seen by taking a sequence of
shrinking tubes around the first $m$ paths.

For $\phi=\Phi^v\in O$ choose such a cylinder contained in $O$
relative to paths starting at $\id$. Its lower bound from
Proposition~\ref{lim74:finitebounds} is at least
$-J_m(\pi_m\phi)\ge-J(\phi)$. This proves \eqref{lim74:lower}.

For the upper bound, intersect $C$ with the closed subspace of
paths starting at $\id$ and keep the name $C$. If
$0<a_0<\inf_C J$, some $m$ satisfies
\[
 \inf_{\overline{\pi_m C}}J_m\ge a_0 .
\]
Otherwise, for every $m$ choose $\Phi^{v_m}$ with
$\|v_m\|^2<4a_0$ and $\pi_m\Phi^{v_m}\in\overline{\pi_m C}$
by \eqref{lim74:j}. Choose $\phi^m\in C$ with the projected paths
within $1/m$ of these. Along a weakly convergent subsequence of
$v_m$, Lemma~\ref{lim74:flow} gives convergence of $\Phi^{v_m}$
to $\Phi^v$ with $\|v\|^2\le4a_0$. Every fixed projection of
$\phi^m$ converges along this subsequence to the corresponding
projection of $\Phi^v$. Hence $\Phi^v\in C$, a contradiction.
Applying the finite upper bound and increasing $a_0$ proves
\eqref{lim74:upper}. If $\inf_C J=0$, use $\log p\le0$ for $0\le p\le1$.

The compact sublevels were identified after Lemma~\ref{lim74:flow}.
Integration over $h$ gives the bounds for $Y^\epsilon$ in
stationarity. For fixed $h\in E_0$, apply the continuous map
$\phi\mapsto h\circ\phi^{-1}$ pointwise in time. Under $\Prob_h$ this
takes $Y^\epsilon$ to $X^\epsilon$, giving rate $I_h$.
\end{proof}

\subsection{Intrinsic distance and approach to a collision}\label{sec:21-3}
We now prescribe the two endpoints of a path and minimize
its energy over the intermediate positions. The resulting
distance is determined by the closed gradient. Each finite
set of marks gives a lower bound for this distance.

\passage{sub:21-3-1}

For $h,k\in E$ define the control cost and the distance
from the closed differential by
\begin{align*}
 d_H(h,k)&=\inf\{\|v\|:\Phi^v_1=k^{-1}\circ h\},\\
 d_D(h,k)&=\sup\{|F(h)-F(k)|:
        F\in C_b(E;\R)\cap\Dom D,\ 
        \Gamma(F)\le1\ \nu\text{-almost surely}\}.
\end{align*}
For any dense sequence of distinct target labels $z_i$ put
$z^{(m)}=(z_1,\ldots,z_m)$ and $Q_m=Q_{z^{(m)}}$.
Write $d_{G,m}$ for the distance of $G^{-1}$ on
$\Omega_{z^{(m)}}$ from Proposition~\ref{col:distance}.
For a path $\gamma$ and a partition $\mathcal P$ of $[0,1]$ the
notation $[r,t]\in\mathcal P$ refers to consecutive partition
points. Write $B_\delta(k)$ for a uniform ball in $E$. The
continuity required in $d_D$ allows us to evaluate a test at
any pair of homeomorphisms. For the distance between measurable
sets see Hino and Ram\'irez \cite{lim74:HR}.

\begin{theorem}\label{lim74:distance}
For all $h,k\in E$,
\begin{equation}\label{lim74:metric}
 d_D(h,k)=d_H(h,k)
     =\lim_{m\to\infty}d_{G,m}(Q_m(h),Q_m(k)).
\end{equation}
The common value may be infinite. For $\gamma\in C([0,1];E)$
with $\gamma_0=h$,
\[
 I_h(\gamma)=\frac14\sup_{\mathcal P}
    \sum_{[r,t]\in\mathcal P}
           \frac{d_D(\gamma_r,\gamma_t)^2}{t-r}.
\]
For every $h\in E_0$ and every $k\in E$,
\begin{align*}
 \lim_{\delta\downarrow0}\liminf_{\epsilon\downarrow0}
   4\epsilon\log\Prob_h\{X_\epsilon\in B_\delta(k)\}
 &=\lim_{\delta\downarrow0}\limsup_{\epsilon\downarrow0}
   4\epsilon\log\Prob_h\{X_\epsilon\in B_\delta(k)\}\\
 &=-d_D(h,k)^2 .
\end{align*}
\end{theorem}
\begin{proof}
\emph{The distance on finite sets of marks.}
For $w_t=-v_{1-t}$, uniqueness in \eqref{lim74:ode} gives
$\Phi_t^w=\Phi_{1-t}^v\circ(\Phi_1^v)^{-1}$. Since
$\|w\|=\|v\|$, this gives symmetry of $d_H$.
The triangle inequality follows by concatenation. More precisely,
putting controls of norms $a_1,a_2>0$ on intervals of lengths
$a_i/(a_1+a_2)$ and rescaling their velocities gives squared norm
$(a_1+a_2)^2$. A zero control leaves the initial map fixed.
Lemma~\ref{lim74:flow} gives
$d_H(h,k)\ge\sqrt2\,d_\infty(h^{-1},k^{-1})$ and compactness of
its closed finite balls in the uniform topology. Indeed for fixed
$h$, the ball of radius $R$ is the image of $\{\|v\|\le R\}$
under $v\mapsto h\circ(\Phi_1^v)^{-1}$, by weak compactness.

On finitely many points, \eqref{lim74:j} with starting angles
$Q_m(h)$ and reparametrization by length give
\[
 d_{G,m}(Q_m(h),Q_m(k))
  =\inf\{\|v\|:\Phi_1^v(q_{z_i}(h))=q_{z_i}(k),\quad i\le m\}.
\]
Indeed length is at most the square root of the energy and
constant-speed parametrizations give equality. All terminal
windings are allowed. The right side increases to $d_H(h,k)$.
If the limit is finite, take a weakly convergent subsequence of
controls within $1/m$ of the infima. Lemma~\ref{lim74:flow} passes
every fixed constraint to the limit, and the labels are dense.

\emph{Distance functions as tests.}
Fix $m$ and $R>0$. On the chamber consider
\[
 f(x)=\big(R-d_{G,m}(x,Q_m(k))\big)_+ .
\]
It is bounded and locally Lipschitz in angular coordinates.
At a point of differentiability, comparison with the length
of a short line segment gives, for every $a\in\R^m$,
\[
 |\nabla f(x)^\top a|\le\sqrt{a^\top G(x)^{-1}a}.
\]
Taking $a=G(x)\nabla f(x)$ gives
$\nabla f^\top G\nabla f\le1$ almost everywhere.
By Proposition~\ref{fi:generator-th} we may approximate $f$ in
the form norm of $\mathcal E_{z^{(m)}}$ by smooth functions $f_n$
of compact support in the chamber. Put
\[
 Y(g)=-\sum_{i=1}^m(\partial_i g)(Q_m)k_{q_{z_i}} .
\]
The angular chain rule and \eqref{fi:form} give
\[
 \|D(f_n(Q_m))-Y(f)\|_2^2
 =\|Y(f_n-f)\|_2^2=\mathcal E_{z^{(m)}}(f_n-f)\longrightarrow0.
\]
Since $f_n(Q_m)\to f(Q_m)$ in $L^2(\nu)$, closedness gives
$D(f(Q_m))=Y(f)$ and hence
$\Gamma(f(Q_m))=(\nabla f^\top G\nabla f)(Q_m)$ almost surely.
This continuous test gives $d_D\ge\min(R,d_{G,m})$ at the two
points. Let $R,m$ tend to infinity.

\emph{Increments along controls.}
Conversely, take a test $F$ in $d_D$ and a finite horizontal
Fourier field $w$. With $R_t^w h=h\circ\psi_t^w$ as in
Section~\ref{sec:2-1},
\[
 F\circ R_t^w-F=\int_0^t \langle DF,w\rangle_H\circ R_s^w\,\dd s
             \qquad\text{in }L^2(\nu).
\]
This follows for cylinders by differentiation and then in the
closed graph since \eqref{fd:flowlaw} bounds the composition
operators locally uniformly on $L^2(\nu)$. Thus the absolute
increment is at most $|t||w|_H$ almost surely, by equivalence of each
translated law to $\nu$ and Fubini's theorem.
The measure $\nu$ has full support in $E$. Indeed the
mesh argument for the inverse maps reduces every neighborhood to
finitely many inverse point conditions, which have positive
probability by Theorem~\ref{an:main}. Continuity extends the bound
to all $h$. If $v=w_i$ on successive intervals of lengths
$l_i$, $1\le i\le m$, then
$(\Phi_1^v)^{-1}=\psi_{l_1}^{w_1}\circ\cdots\circ\psi_{l_m}^{w_m}$.
Concatenating the bounds for finite Fourier step controls gives
\[
 |F(h\circ(\Phi_1^v)^{-1})-F(h)|
       \le\int_0^1|v_t|_H\,\dd t\le\|v\| .
\]
Approximation in $L^2(0,1;H)$ and Lemma~\ref{lim74:flow} extend
this to all controls. Taking infima proves \eqref{lim74:metric}.

\emph{Paths and endpoints.}
For a controlled path rescale $[r,t]$ to $[0,1]$ with control
$(t-r)v_{r+u(t-r)}$, $0\le u\le1$. Then
\[
 d_H(\gamma_r,\gamma_t)^2\le(t-r)\int_r^t|v_s|_H^2\,\dd s .
\]
Conversely, if the supremum of the partition sums
is $M<\infty$, join the successive values on each dyadic partition
by minimizing controls. The minima exist by weak compactness.
Rescaling and joining gives a control of squared norm at most $M$.
Along a weakly converging subsequence the limiting path agrees
with $\gamma$ at all dyadic times. This proves the path identity.

Finally the evaluation at time one is continuous, with endpoint
rate $d_H(h,\cdot)^2/4$. Apply Theorem~\ref{lim74:path} to the
open ball for the lower bound and its closure for the upper bound.
Lower semicontinuity of the endpoint rate gives the asserted
limits as the radius tends to zero.
\end{proof}

\begin{example}
Suppose a lift of $k^{-1}\circ h$ fixes zero and
equals $x^\alpha$ for small positive $x$, where $\alpha>0$,
$\alpha\ne1$. The two-point lower bound of
Proposition~\ref{col:distance} gives
\[
 d_D(h,k)\ge |s(x^\alpha)-s(x)|
 = |\sqrt\alpha-1|\sqrt{2\log(1/x)}+O(1)\longrightarrow\infty.
\]
The interval on which the power occurs can be arbitrarily small.
\end{example}

\passage{sub:21-3-2}

Fix a pair $z=(z_1,z_2)$ of distinct target labels.
Write $w_z$ for the density in \eqref{pa:weight}, given at
criticality by Theorem~\ref{an4:sharp}. Let $U_t$ be the oriented
gap of their inverse images and put
\[
 Z_t=s(U_t),\qquad
 \Delta_t=\frac{\min(U_t,2\pi-U_t)}{2\pi},\qquad
 C_{T,r}=\left\{\min_{0\le t\le T}\Delta_t\le r\right\}.
\]
For $0<r<1/2$ let $L_r=-s(2\pi r)$ and
$p_r=\nu\{\Delta_0\le r\}$, interpreting $\Delta_0$ as a state
function. Thus $C_{T,r}=\{\sup_{t\le T}|Z_t|\ge L_r\}$.
For a deterministic initial point $h$ write $Z_0(h)$ and
$\Delta_0(h)$ for the initial values.

\begin{proposition}\label{lim74:hit}
For every $h\in E_0$, every fixed $0<r<\Delta_0(h)$ and every
sequence $r_\epsilon\downarrow0$,
\begin{align}
 \lim_{\epsilon\downarrow0}4\epsilon\log\Prob_h(C_{\epsilon,r})
       &=-(L_r-|Z_0(h)|)^2,\label{lim74:fixed}\\
 \lim_{\epsilon\downarrow0}
   \frac{\epsilon}{\log(1/r_\epsilon)}
       \log\Prob_h(C_{\epsilon,r_\epsilon})&=-\tfrac12 .
       \label{lim74:moving}
\end{align}
\end{proposition}
\begin{proof}
For fixed $r$, Proposition~\ref{col:distance} gives the least
distance to the nearer boundary $|Z|=L_r$. Its unit speed
curve lifts to a control by \eqref{lim74:j}. The minimum path cost
for hitting this boundary by time one is therefore
$(L_r-|Z_0(h)|)^2/4$. The same infimum holds for reaching
$|Z|>L_r$ by taking slightly larger levels.
Theorem~\ref{lim74:path} gives \eqref{lim74:fixed}.

The path principle controls fixed sets. For a moving level we
use the equation for $Z$ directly. Lemma~\ref{lim74:cond} and It\^o's formula
localized inside the chamber give
\[
 \dd Z_t=\sqrt{2}\,\dd\beta_t+b_t^*\,\dd t,\qquad
 b_t^*=\frac{B(X_t,x_{2,t})-B(X_t,x_{1,t})-a'(U_t)/2}{\sqrt{a(U_t)}} ,
\]
where $x_{i,t}$ are the inverse angles and $\beta$ is a Brownian
motion by the bracket identity. Indeed the gap has bracket
density $2a(U_t)$ and $a s''=-a'/(2\sqrt a)$. Put
$u=\min(U_t,2\pi-U_t)$ and $\ell(u)=1+\log(2\pi/u)$. By
\eqref{pa:kernel}, \eqref{col:intrinsic} and the drift estimate
in the proof of Proposition~\ref{fi:graph},
\[
 |b_t^*|\le \frac{C_\kappa u\ell(u)}{u\sqrt{\ell(u)}}
      \le C'_\kappa(1+|Z_t|).
\]

Put $L=L_{r_\epsilon}$, $d=L-|Z_0(h)|$ and
$e=C_\kappa(1+L)\epsilon$. The integrated drift before the first
hit of $|Z|=L$ and before $\epsilon$ is bounded in absolute
value by $e$. If $\sigma$ is the sign of $Z_0(h)$, with value
one at zero, then
\[
 \Prob_h\left\{\sup_{t\le\epsilon}\sigma\sqrt2\,\beta_t\ge d+e\right\}
 \le\Prob_h(C_{\epsilon,r_\epsilon})
 \le\Prob_h\left\{\sup_{t\le\epsilon}|\sqrt2\,\beta_t|\ge d-e\right\}.
\]
Let $\bar\Phi$ be the standard normal upper tail. Reflection
bounds the middle probability from below and above by
\[
 2\bar\Phi\big((d+e)/\sqrt{2\epsilon}\big),\qquad
 4\bar\Phi\big((d-e)/\sqrt{2\epsilon}\big)
\]
respectively, for small $\epsilon$. Now $d/L\to1$, $e/L\to0$ and
$\log\bar\Phi(x)\sim-x^2/2$ as $x\to\infty$. Hence the logarithm
is equivalent to $-L^2/(4\epsilon)$. Since $L^2\sim2\log(1/r_\epsilon)$
this proves \eqref{lim74:moving}.
\end{proof}

Under the stationary law the path can start in a thin layer
near the collision. The thickness relevant to an observation
interval of length $T$ is $\sqrt T$ in the energy coordinate.
Write $b=\kappa/4$ and let $D_b$ be as in \eqref{ma:critical}.

The constants in the next estimates depend only on $z$ and $\kappa$.

\begin{proposition}\label{lim74:stationary}
For $L=L_r$ sufficiently large and $0<T\le L^{-2}$,
\begin{equation}\label{lim74:layer}
 \frac{\Prob(C_{T,r})}{p_r}-1\asymp
 \begin{cases}
    L\sqrt T,&0<\kappa<4,\\
    \sqrt T/L,&\kappa=4 .
 \end{cases}
\end{equation}
Moreover,
\[
 0\le\frac{\Prob(C_{T,r})}{p_r}-1\le
 \begin{cases}
 C T L^2,&0<\kappa<4,\quad T\ge L^{-2},\\
 C\sqrt T/L,&\kappa=4,\quad 0<T\le L^2/4 .
 \end{cases}
\]
For any $r_\epsilon\downarrow0$,
\[
 \lim_{\epsilon\downarrow0}
  \frac{\log\Prob(C_{\epsilon,r_\epsilon})}{\log r_\epsilon}
      =D_b\quad(0<\kappa<4),\qquad
 \Prob(C_{\epsilon,r_\epsilon})\sim p_{r_\epsilon}
      \quad(\kappa=4).
\]
\end{proposition}
\begin{proof}
For $0<l\le L/2$ put $A_l=\{L-l<|Z_0|<L\}$.
Lemma~\ref{pa:shift}, \eqref{tail:sub} and
Theorems~\ref{an4:sharp} and \ref{crit:main} imply
\[
 \frac{\Prob(A_l)}{p_r}\asymp
 \begin{cases}
 lL,& 0<\kappa<4,\quad l\le L^{-1},\\
 l/L,&\kappa=4,\quad l\le L/2.
 \end{cases}
\]
Indeed in the first range the exponential in \eqref{pa:weight}
varies by a bounded factor throughout the layer, and integration
of the density beyond $L$ gives order $w_z(L)/L$.
In the second range the density on the layer has order $L^{-2}$.

Choose a smooth cutoff $f$ of $|Z_0|$ equal to zero up to
$L-l$ and one from $L$ on, with derivative bounded by $C/l$.
It extends smoothly as a function of the two angles since it
is constant near the diagonal. By \eqref{pa:form},
$\mathcal E(f)\le C l^{-2}\Prob(A_l)$. Using
\eqref{law:exact} and \eqref{law:orient} on the full path gives
\begin{align*}
 \Prob(C_{T,r})-p_r
 &\le \Prob(A_l)+\E\sup_{t\le T}|f(X_t)-f(X_0)|^2\\
 &\le (1+CT/l^2)\Prob(A_l).
\end{align*}
Take $l=\sqrt T$ at criticality and
$l=\min(\sqrt T,L^{-1})$ below criticality.

For $T\le L^{-2}$ start in $A_{\sqrt T}$. Until the first hit
and before $T$ the drift in the preceding proof contributes at
most $C_\kappa(1+L)T\le 2C_\kappa\sqrt T$. For an initial welding $h$ in this layer and in $E_0$, put
$\sigma=\operatorname{sign}Z_0(h)$. The one-sided bound gives
\[
 \Prob_h(C_{T,r})
 \ge\Prob_h\{\sigma\sqrt2\,\beta_T\ge(1+2C_\kappa)\sqrt T\}
 =:c_\kappa>0 .
\]
Thus $\Prob(C_{T,r})-p_r\ge c_\kappa\Prob(A_{\sqrt T})$,
which gives the lower bounds in \eqref{lim74:layer}.
For $0<\kappa<4$ these bounds give, uniformly in $0<\epsilon\le1$,
\[
 0\le\log\Prob(C_{\epsilon,r})-\log p_r
 \le\log(1+C(1+L_r^2))=o(\log(1/r)),
\]
since $L_r^2\sim2\log(1/r)$. Apply \eqref{tail:sub} with
$r=r_\epsilon$. At $\kappa=4$ the relative error is at most
$C\sqrt\epsilon/L_{r_\epsilon}$ for all sufficiently small $\epsilon$.
\end{proof}

Thus when the starting point has distribution $\nu$, excursions
to a small gap in a short time are governed by the distribution of
the initial gap. We next study the dependence of $\nu$ itself on
the parameter.
\section{Deviations of normalized shapes}\label{unit:7.4}

The cost found above refers to a displacement from a given
welding. We next consider the cost of the shape of a stationary
observation. Loop Loewner energy is constant on all boundary
parametrizations obtained by a change of conformal coordinates
in the disc. Compactness of its sublevels therefore depends on
the choice of the marks. This distinction affects the upper
bound for closed sets and the estimate for a visit to a prescribed
set of shapes.

\subsection{The law of a normalized shape}\label{sec:21-4}
We now keep the unit clock and let $\kappa\downarrow0$.
All large deviation bounds below have speed $1/\kappa$.
Precomposition by a disc automorphism changes the boundary
parametrization without changing the curve. We choose a
representative by fixing three marks.

\passage{sub:21-4-1}
\label{limits:81}

We write $\nu_\kappa$ for the welding law on $E$ and $\Prob_\kappa$
for the stationary path law of the corresponding diffusion
$X^\kappa$.
Denote by $\mathcal M$ the group of orientation preserving
boundary values of disc automorphisms. Take three distinct
points $z_1,z_2,z_3$ in cyclic order. For $h\in E$ let $B_h$
be the unique member of $\mathcal M$ taking $z_j$ to $h^{-1}(z_j)$
for $1\le j\le3$. Put
\[
 Nh=h\circ B_h,\qquad E_*=\{h\in E:h(z_j)=z_j,\ 1\le j\le3\}.
\]
The fractional linear map between two cyclic triples depends
continuously on their points. Hence $N:E\to E_*$ is continuous.
Also $B_{h\circ B}=B^{-1}\circ B_h$ and $N(h\circ B)=Nh$ for
each $B\in\mathcal M$.

Write $\dd A$ for planar area. For a real function $u$ on $\T$
with Fourier coefficients $\widehat u(n)$ and a real function
$v$ on a plane domain $\Omega$ use the notation
\[
 \bar u=\int u\,\dd\lambda,\qquad
 D_\T(u)=2\sum_{n\in\Z}|n|\,|\widehat u(n)|^2,\qquad
 D_\Omega(v)=\pi^{-1}\int_\Omega|\nabla v|^2\,\dd A .
\]
With these constants $D_\T(u)$ equals $D_\Omega(v)$ when $v$
is the harmonic extension of $u$ to the disc or its exterior. Call $h$ of finite energy if it is absolutely
continuous with $h'>0$ almost everywhere and $\log h'\in H^{1/2}(\T)$,
using angular derivatives. Such a map has a unique normalized
welding pair $f,g$ as in \eqref{fd:normal}. Its loop Loewner
energy is
\begin{equation}\label{lim75:IL}
 I(h)=D_{\mathbb D}(\log|f'|)
    +D_{\mathbb D^*}(\log|g'|)
    -4\log\frac{|g'(\infty)|}{|f'(0)|}.
\end{equation}
Put $I(h)=\infty$ otherwise. We use the finite-energy welding
criterion and energy formula in \cite[Section 2.3]{lim75:Hughes}
and \cite[Section 3]{lim75:VW}. In particular $I(h\circ B)=I(h)$
for $B\in\mathcal M$. Indeed, the same curve realizes $h\circ B$
by replacing $f$ by $f\circ B$ before affine normalization.

The normalization leaves the energy unchanged. Does it also
leave the large deviation bounds unchanged?

For two independent circle fields, Hughes
\cite[Theorems 1.3, 1.4 and 5.1]{lim75:Hughes}
derives large deviation principles for the two chaos measures
and for the resulting interface, with and without its quantum
parametrization. The unparametrized interface there has rate equal to
loop Loewner energy plus twice the electrical thickness. Here
the mass weight in \eqref{tail:untilt} supplies the two boundary
terms of the disc welding identity.

The difficulty is that the positive power in the weight approaches
the threshold for existence of moments. We first estimate it when
three source marks stay apart. Integrating over disc automorphisms
will remove this restriction for normalized weldings. Section~\ref{sec:21-5}
then identifies the minimum cost and explains why the original
markings can violate the closed-set bound.

\passage{sub:21-4-2}

Set $b=\kappa/4$, $q=(1-b)/b$, $Q=\sqrt b+1/\sqrt b$.
It suffices to take $0<b<1/2$. Denote by $Y$ the real field with
zero angular mean and covariance $-2\log|e^{\ii x}-e^{\ii y}|$.
Under its Gaussian law put
\[
 M_b(\dd x)=:\!e^{\sqrt b\,Y(x)}\!:\,\lambda(\dd x),\qquad
 T=M_b(\T),\qquad \mu=M_b/T.
\]
For Fourier cutoffs $Y^{(n)}$ of $Y$ the Wick exponential in
this formula is defined by the weak limit of
\[
 M_b^{(n)}(\dd x)=
 \exp\bigg(\sqrt b\,Y^{(n)}(x)-b\sum_{j=1}^n j^{-1}\bigg)
 \lambda(\dd x).
\]

For a finite positive diffuse measure $M$ of full support define
the homeomorphism $C_M:\T\to\R/\Z$ by
$C_M(x)=M([0,x])/M(\T)\pmod 1$ in angular coordinates.
Take independent copies $M_1,M_2$
of $M_b$ with masses $T_1,T_2$. Use independent uniform phases
$\theta_0,\theta_1$ in $\R/\Z$, also independent of the fields. Set
\begin{equation}\label{lim75:map}
 h=C_{M_2}^{-1}\circ(C_{M_1}+\theta_0),\qquad
 x_j=C_{M_1}^{-1}(\theta_1+j/3),\quad 1\le j\le3 .
\end{equation}
Write $\Prob_0,\E_0$ for this product probability and expectation.
By Theorem~\ref{ph:main} and \eqref{tail:untilt}, $h$ has law
$\nu_\kappa$ under the probability $P_b$ given by
\begin{equation}\label{lim75:weight}
 \dd P_b=Z_b^{-1}(T_1/T_2)^q\,\dd\Prob_0,\qquad
 Z_b=\Gamma(b)\Gamma(2-b),\qquad \kappa\log Z_b\to0 .
\end{equation}
In \eqref{ph:phase} the matching is written for $h^{-1}$, so
$\theta_0=-\Theta$ in \eqref{lim75:map}. The exponent $q$ is
$\theta$ of \eqref{tail:untilt}, and $Z_b=Z_{\beta_b}^{-1}$ in
that notation. To compute the normalizing
constant use R\'emy's identity \cite[Theorem 1.1]{Remy},
\begin{equation}\label{lim75:mass}
 \E_0 T^p=\Gamma(1-bp)\Gamma(1-b)^{-p},\qquad p<1/b .
\end{equation}
Since $bq=1-b$, independence gives
$\E_0(T_1/T_2)^q=\Gamma(1-bq)\Gamma(1+bq)=Z_b$.
The second phase in \eqref{lim75:map} chooses three source points
whose consecutive arcs each have mass $1/3$ under $\mu_1=M_1/T_1$.

Use the weak topology on finite positive measures. On the support
class just specified the maps \eqref{lim75:map} are continuous.
Indeed convergence to a diffuse measure gives uniform convergence
of the cumulative functions by subdivision into arcs of small
limiting mass. Strict increase gives uniform convergence of their
inverses. Denote the product of two copies of this class and the two
phase circles by $\mathcal S$. For a point of $\mathcal S$ put
\[
 I_{\rm in}=
 \begin{cases}
 D_\T(u_1)+D_\T(u_2),
     & M_i=e^{u_i}\lambda,\quad u_i\in H^{1/2}(\T),\quad\bar u_i=0,\\
 +\infty,&\text{otherwise}.
 \end{cases}
\]

\begin{lemma}\label{lim75:base}
Under $\Prob_0$ the joint laws of $(M_1,M_2,\theta_0,\theta_1)$
satisfy the large deviation principle on $\mathcal S$ with good
rate $I_{\rm in}$.
\end{lemma}
\begin{proof}
We give the Fourier approximation argument for the weak measure
topology, as in \cite[Theorem 5.1]{lim75:Hughes}.

\emph{Approximation of the random measures.}
For
$0<d<1/2$ and a bounded continuous test $\phi$,
$M_d^{(n)}(\phi)\to M_d(\phi)$ in $L^2$. In fact the mixed
second moment has kernel
$\exp(2d\sum_{j\le n\wedge m}\cos(j(x-y))/j)$, bounded by
$C_d|e^{\ii x}-e^{\ii y}|^{-2d}$ by summation by parts.

Apply Gaussian hypercontractivity \cite[Chapter 5]{lim75:Janson}
to the Ornstein--Uhlenbeck noise operator with correlation
$\sqrt{b/d}$, $b<d$. It changes the Wick exponential with
parameter $\sqrt d$ into that with parameter $\sqrt b$ by the
Gaussian integral. Passing from two finite cutoffs to the limit gives
\[
 \|M_b(\phi)-M_b^{(n)}(\phi)\|_{1+d/b}
 \le\|M_d(\phi)-M_d^{(n)}(\phi)\|_2 .
\]
For $\epsilon>0$ Markov's inequality therefore gives
\[
 \limsup_{\kappa\downarrow0}\kappa\log
 \Prob_0\{|M_b(\phi)-M_b^{(n)}(\phi)|>\epsilon\}
 \le 4d\log\frac{\|M_d(\phi)-M_d^{(n)}(\phi)\|_2}{\epsilon}
 \xrightarrow[n\to\infty]{}-\infty .
\]
The same holds for a metric of weak convergence obtained by summing the truncated
absolute differences against a countable uniformly dense family
in the continuous unit ball, including $1$, with weights $2^{-j}$.
Only finitely many tests are needed at any fixed tolerance.

\emph{Finite-dimensional costs.}
The sine and cosine coefficients of $\sqrt b\,Y^{(n)}$ at $j$
are independent with variance $2b/j$. Thus for
$u=\sum_{j=1}^n(a_j\cos(j\cdot)+b_j\sin(j\cdot))$ the Gaussian
rate at speed $1/\kappa$ is
\[
 \frac{\kappa}{4b}\sum_{j=1}^n j(a_j^2+b_j^2)=D_\T(u).
\]
The independent phases have zero cost on their compact circles. The variance subtraction
$b\sum_{j\le n}j^{-1}$ tends to zero for fixed $n$.
On bounded energy sets of zero mean the Fourier truncations
$u^{(n)}$ converge uniformly in $L^2$ to $u$, and
\[
 \|u\|_p\le C\sqrt p\,D_\T(u)^{1/2},\qquad p\ge2 .
\]
For $p>2$ this follows by Hausdorff--Young and H\"older with
$\sum_{j\ge1}j^{-p/(p-2)}\le p$.
The power series of the exponential bounds
$\int e^{2|u|}\,\dd\lambda$ uniformly on each such set. Hence
\[
 \|e^{u^{(n)}}-e^u\|_1
 \le\|u^{(n)}-u\|_2
       (\|e^{u^{(n)}}\|_2+\|e^u\|_2)=O(n^{-1/2})
\]
uniformly there.
Those energy sets are compact in $L^2$ by the Fourier tail bound.

\emph{Removal of the cutoff.}
Let $\zeta_b$ denote the input vector and $\zeta_b^{(n)}$ its
cutoff version. In the ambient product space with weak metric
$d$, write $F^\delta$ for the closed $\delta$-neighborhood of
a closed set $F$. Use
\[
 \Prob_0(\zeta_b\in F)
 \le\Prob_0(\zeta_b^{(n)}\in F^\delta)
    +\Prob_0(d(\zeta_b,\zeta_b^{(n)})>\delta).
\]
Let $I_n$ be the finite cutoff rate and $a<\inf_F I_{\rm in}$,
extending the input rate by infinity off $\mathcal S$. Then
$\inf_{F^\delta} I_n\ge a$ for some $\delta>0$ and all large $n$.
Otherwise choose $n_j\to\infty$ and inputs of cost at most $a$ in
$F^{1/j}$. There is a subsequence with $L^2$ limits of both fields
and convergent phases. The exponentials converge in $L^1$, giving
a point of $F$ of cost at most $a$ by lower semicontinuity, a
contradiction. Fix this $\delta$, then take $n$ large enough for
the approximation error to have upper exponent below $-a$.
This proves the upper bound. For an open set truncate a
finite-cost point inside it and take a ball whose double still
lies in the open set. For large $n$ the error at the ball radius
has strictly larger exponential cost than the point, so subtraction
from the finite cutoff lower bound proves the lower bound.
All finite-cost points and all random inputs lie in $\mathcal S$.
Taking relative open sets and ambient closures of relative closed
sets preserves the bounds, and the compact sublevels lie in
$\mathcal S$.
\end{proof}

\passage{sub:21-4-3}

Write $d_\T$ for angular distance. For $0<\delta<\pi/3$ define
\[
 K_\delta=\{\min_{i\ne j}d_\T(x_i,x_j)\ge\delta\},\qquad
 R=\log(T_1/T_2),\qquad J_{\rm in}=I_{\rm in}-4R .
\]
Both $K_\delta$ and $R$ are defined on $\mathcal S$.
We take $J_{\rm in}=\infty$ where $I_{\rm in}=\infty$.
The positive power $T_1^q$ has finite mean, but
$\E_0 T_1^{3q/2}=\infty$ for $b<1/3$. Indeed $3q/2>1/b$ in
this range and the moments in \eqref{lim75:mass} diverge as
$p\uparrow 1/b$.
On $K_\delta$ the mass splits between two sets a positive distance
apart. This restores the higher moment needed for compactness.

\begin{lemma}\label{lim75:sep}
There is $C_\delta<\infty$ such that
\begin{equation}\label{lim75:sepmoment}
 \limsup_{\kappa\downarrow0}\kappa\log
 \E_0[\mathbf1_{K_\delta}e^{3qR/2}]\le C_\delta .
\end{equation}
The restriction of $J_{\rm in}$ to $K_\delta$ has compact sublevels.
For open $G\subset\mathcal S$ and closed $F\subset K_\delta$,
\[
 \liminf_{\kappa\downarrow0}\kappa\log P_b(G)\ge-\inf_G J_{\rm in},\qquad
 \limsup_{\kappa\downarrow0}\kappa\log P_b(F)\le-\inf_F J_{\rm in} .
\]
\end{lemma}
\begin{proof}
\emph{Splitting the mass.}
Partition the circle into $L$ equal cells of length $<\delta/4$.
Some cell $U$ has $\mu_1(U)\ge1/L$. Its concentric triple
contains at most one of the $x_j$ on $K_\delta$. It therefore
meets at most two consecutive arcs between these marks and has
$\mu_1$-mass at most $2/3$. Write $V_U$ for the complement of that triple.
For $p=3q/4$,
\[
 \mathbf1_{K_\delta} T_1^{2p}
 \le (3L)^p\sum_U M_1(U)^p M_1(V_U)^p .
\]
For these separated sets and small $b$,
\begin{equation}\label{lim75:split}
 \E_0[M_1(U)^p M_1(V_U)^p]
 \le e^{C_\delta b p^2}(\E_0 T^p)^2 .
\end{equation}
Indeed, at finite Fourier cutoff take an independent copy $\widetilde Y^{(n)}$ and the pair
\[
 Y^{(n)},\qquad tY^{(n)}+\sqrt{1-t^2}\,\widetilde Y^{(n)}
       \qquad(0\le t\le1).
\]
Their cross covariance is $tK_n(x,y)$, where $K_n$ is the cutoff
covariance. Denote their Wick measures by $U_t',V_t'$ and their
masses on the respective sets by $A_t,B_t$.
Differentiating the finite Gaussian integral gives
\[
 \frac{\dd}{\dd t}\E_0 A_t^p B_t^p
 =bp^2\E_0\left[A_t^{p-1}B_t^{p-1}
   \int_{U\times V_U}K_n(x,y)\,U_t'(\dd x)V_t'(\dd y)\right]
 \le C_\delta bp^2 \E_0 A_t^p B_t^p .
\]
The covariance bound follows by summation by parts. At $t=0$
use independence and conditional Jensen for $p\ge1$, since the
cutoff measure is the conditional expectation given the first
$n$ frequencies. At $t=1$ pass to the limit by Fatou. This proves
\eqref{lim75:split}. Now $bp\to3/4$ and
$\E_0 T^p,\E_0 T^{-2p}$ remain bounded by \eqref{lim75:mass}.
Independence of $M_2$ proves \eqref{lim75:sepmoment}.

\emph{Exponential tilting.}
For any $x\in G$ with $I_{\rm in}(x)<\infty$, take a neighborhood
in $G$ where $R>R(x)-\epsilon$. Lemma~\ref{lim75:base} and
$\kappa q\to4$ give
\[
 \liminf_{\kappa\downarrow0}\kappa\log P_b(G)
 \ge 4(R(x)-\epsilon)-I_{\rm in}(x).
\]
This gives the open-set bound and, taking $G=\mathcal S$, shows that
$J_{\rm in}\ge0$. Each point of $K_\delta$ is interior to
$K_{\delta/2}$. Applying the same lower bound calculation with
exponent $3q/2$ to \eqref{lim75:sepmoment} at $\delta/2$ gives
on $K_\delta$
\[
 6R-I_{\rm in}\le C_{\delta/2},\qquad
 J_{\rm in}\ge I_{\rm in}/3-2C_{\delta/2}/3 .
\]
This proves the compactness assertion. For $A>0$,
\[
 \E_0[\mathbf1_{K_\delta\cap\{R>A\}}e^{qR}]
 \le e^{-qA/2}\E_0[\mathbf1_{K_\delta}e^{3qR/2}],\qquad
 \E_0[\mathbf1_{\{R<-A\}}e^{qR}]\le e^{-qA}.
\]
On $[-A,A]$ use finitely many closed intervals of length at
most $\epsilon$ for $R$ and apply the closed-set bound of
Lemma~\ref{lim75:base} on each intersection with $F$. The upper
exponent is at most $-\inf_F J_{\rm in}+4\epsilon$. Let $A\to\infty$
and $\epsilon\downarrow0$.
\end{proof}

\passage{sub:21-4-4}

Let $\E_b$ denote expectation under $P_b$. For
$\psi(z)=e^{\ii\alpha}(z-a)/(1-\bar a z)$, $a\in\mathbb D$,
write
\[
 P_a(z)=|\psi'(z)|=\frac{1-|a|^2}{|z-a|^2}\quad (|z|=1),
 \qquad \ell=\log P_a,\quad L=\bar\ell=\log(1-|a|^2).
\]
Use $Y$ for the first field and $Y(a)$ for its harmonic
extension at $a$. Define the following change of variable
on this field, with the other field fixed,
\[
 c=\overline{Y\circ\psi}+QL,\qquad
 Y'=Y\circ\psi+Q\ell-c .
\]
Here and below compositions with smooth circle maps of
distributions are pullbacks.

The average over automorphisms will involve the random variable
\[
 W_b=\int_{\mathbb D}(1-|a|^2)^{2b}
              e^{2\sqrt b\,Y(a)}\,\dd A(a).
\]

\begin{lemma}\label{lim75:mob}
The transformed source has density
\begin{equation}\label{lim75:RN}
 \frac{\dd\operatorname{Law}_{P_b}(Y')}
      {\dd\operatorname{Law}_{P_b}(Y)}(Y)
 =\exp\{2\sqrt b\,Y(a)+2(1+b)L\}.
\end{equation}
For some $0<c_\delta<\infty$ and any measurable $F\subset E_*$,
\begin{equation}\label{lim75:haar}
 c_\delta P_b(Nh\in F)
  =\E_b[\mathbf1_{K_\delta}\mathbf1_{\{Nh\in F\}} W_b].
\end{equation}
For every fixed $p\ge1$,
\[
 \limsup_{\kappa\downarrow0}\kappa\log
 \E_b[\mathbf1_{K_\delta}W_b^p]\le 2C_\delta/3 .
\]
\end{lemma}
\begin{proof}
\emph{Density under the change of coordinates.}
Under $\Prob_0$, $Y\circ\psi-\overline{Y\circ\psi}$ has
the law of $Y$. Indeed the change in covariance is
$-\ell(x)-\ell(y)$, which vanishes on centering in both variables.
The Cameron--Martin norm of a real zero mean function $u$ is
given by $\|u\|_{\rm CM}^2=\sum_{n\ne0}|n||\widehat u(n)|^2$.
For $\ell-L$ we have
\[
 \|\ell-L\|_{\rm CM}^2=-2L,\qquad
 \langle Y,\ell-L\rangle_{\rm CM}=Y(a).
\]
The second equality uses the Gaussian pairing, defined in
$L^2(\Prob_0)$ by Fourier cutoff. Indeed
$\widehat\ell(n)=\bar a^n/n$ for $n>0$ and
$Y(a)=2\operatorname{Re}\sum_{n>0}a^n\widehat Y(n)$.
Thus the density of the transformed Gaussian law relative to
the original one, evaluated at $Y'$, is
$\exp\{QY'(a)+Q^2L\}$. Also
$\int\ell P_a\,\dd\lambda=-L$ and
$\int(Y\circ\psi)P_a\,\dd\lambda=0$, so $c=-Y'(a)-QL$.
The unnormalized chaos transformation in the proof of
\eqref{ph:cov} gives
\[
 M_b(Y')=e^{-\sqrt b\,c}(\psi^{-1})_*M_b(Y).
\]
It applies to $\psi$ by composition of rotations and the real
one-parameter subgroup with real $a$. Thus the source weight
adds the factor $e^{q\sqrt b\,c}$ to the density relative to
the tilted source law. We obtain \eqref{lim75:RN} from
\[
 QY'(a)+Q^2L+q\sqrt b\,c
 =(Q-q\sqrt b)(Y'(a)+QL)
 =2\sqrt b\,Y'(a)+2(1+b)L .
\]

\emph{Integration over the group.}
Replace the phases by $\theta_0+s,\theta_1-s$, where
$s=C_{M_1}(\psi(1))$ and $1=e^{\ii 0}$ is the base point in complex
notation. Indeed $C_{M_b(Y')}(z)=C_{M_1}(\psi(z))-s$ modulo one.
Conditionally on the fields the shifted phases are still
independent and uniform. The new
data in \eqref{lim75:map} are $h\circ\psi$ and
$\psi^{-1}(x_j)$, with $Nh$ unchanged. Integrate
\eqref{lim75:RN} over
\[
 \dd H(\psi)=\frac{\dd\alpha}{2\pi}
                \frac{\dd A(a)}{(1-|a|^2)^2}.
\]
This measure is invariant on both sides. Right composition
by $\phi$ takes $a$ to $\phi^{-1}(a)$, preserving hyperbolic
area, and translates the angular coordinate. Inversion takes
$(\alpha,a)$ to $(-\alpha,-e^{\ii\alpha}a)$ and preserves $H$.
The integral of the separation indicator for $\psi^{-1}(x_j)$
is a constant $c_\delta$, independent of the triple by
transitivity. It is finite and positive since the separated
triples form a compact set with nonempty interior in the space
of cyclic triples, homeomorphic to $\mathcal M$.
Integrating the density by Tonelli's theorem gives
\[
 \int_{\mathcal M} e^{2\sqrt b Y(a)+2(1+b)L}\,\dd H(\psi)
 =\int_{\mathbb D}e^{2\sqrt b Y(a)}(1-|a|^2)^{2b}\,\dd A(a)
 =W_b .
\]
Applied to $\mathbf1_{K_\delta}\mathbf1_{\{Nh\in F\}}$, this
proves \eqref{lim75:haar}.

\emph{Moments of the averaged weight.}
Since $\E_0 Y(a)^2=-2L$, Jensen's inequality gives for $p\ge1$
\[
 \E_0 W_b^{3p}\le \pi^{3p-1}
 \int_{\mathbb D}(1-|a|^2)^{6bp-36bp^2}\,\dd A(a)=O_{p}(1)
 \quad(b\downarrow0).
\]
By H\"older,
\[
 Z_b\E_b[\mathbf1_{K_\delta} W_b^p]
 \le\big(\E_0[\mathbf1_{K_\delta}e^{3qR/2}]\big)^{2/3}
      (\E_0 W_b^{3p})^{1/3}.
\]
Use \eqref{lim75:sepmoment} and $\kappa\log Z_b\to0$.
\end{proof}

\subsection{The rate function for the shape}\label{sec:21-5}
The cost for a pair of measures is now known. We minimize
it under the constraint that their boundary length
correspondence be given.

\passage{sub:21-5-1}

\begin{theorem}\label{lim75:shape}
The measures $N_*\nu_\kappa$ satisfy the large deviation principle
on $E_*$ at speed $1/\kappa$ with good rate $I|_{E_*}$. On $E$,
\begin{align*}
 \liminf_{\kappa\downarrow0}\kappa\log\nu_\kappa(O)
 &\ge-\inf_{h\in O}I(h) &&(O\text{ open}),\\
 \limsup_{\kappa\downarrow0}\kappa\log\nu_\kappa(K)
 &\le-\inf_{h\in K}I(h) &&(K\text{ compact}).
\end{align*}
No rate function gives a full large deviation principle for
$\nu_\kappa$ on $E$ at speed $1/\kappa$.
\end{theorem}
\begin{proof}
For a point with finite $I_{\rm in}$ put $l_i=u_i-\log T_i$. The map
$h$ in \eqref{lim75:map} matches $e^{l_1}\lambda$ to
$e^{l_2}\lambda$. Apply the disc isometric welding identity of
Viklund and Wang \cite[Theorem 3.7]{lim75:VW} to the harmonic
extensions of $l_1,l_2$ on the disc and its exterior. A rotation
of the second coordinate aligns the initial points. With reference
length $\dd x$, the normalized logarithms are $l_i-\log(2\pi)$.
Their constants cancel in the sum of the two curvature terms,
which is $4(\bar l_1-\bar l_2)=-4R$. For some function $\varphi$
of finite Dirichlet energy on the plane the identity gives
\begin{equation}\label{lim75:minimum}
 J_{\rm in}=D_\T(l_1)+D_\T(l_2)+4(\bar l_1-\bar l_2)
   = I(h)+D_\C(\varphi)\ge I(h).
\end{equation}
Conversely, for finite $I(h)$ the common boundary is rectifiable
and the two logarithmic derivatives have $H^{1/2}$ traces.
Use its arclength divided by its length as matching measure.
Writing $c$ for length divided by $2\pi$, take
\[
 l_1=\log|f'|-\log c,\qquad
 l_2=\log|g'|-\log c,\qquad u_i=l_i-\bar l_i .
\]
The parameter $\theta_0$ is fixed by the image of the initial point.
The harmonic mean values at zero and infinity give
$4(\bar l_1-\bar l_2)=4\log(|f'(0)|/|g'(\infty)|)$,
so $J_{\rm in}=I(h)$ by \eqref{lim75:IL}.

\emph{Attainment with separated marks.}
For the shape $Nh$ we can realize this minimum inside $K_\delta$. Choose a phase $\theta_1$ and send three equally
spaced points to the resulting $x_j$ by an automorphism $\psi$.
Replace $f$ by $f\circ\psi$, pull back its arclength density,
and center both logarithms as above. Choose the two phases
to give $h\circ\psi$ and the equally spaced triple.
To restore \eqref{fd:normal}, postcompose both maps by
$w\mapsto (w-f(\psi(0)))/(f\circ\psi)'(0)$.
The common rescaling cancels in the two normalized arclength
densities. Thus the new input still attains $I(h\circ\psi)=I(h)$.
The shape $Nh$ is unchanged. Thus for every finite $s$,
\[
 \{k\in E_*:I(k)\le s\}
   =\{Nh:\ (M_1,M_2,\theta_0,\theta_1)\in K_\delta,\ J_{\rm in}\le s\}.
\]
This is a compact set by Lemma~\ref{lim75:sep}. In particular
$I=I\circ N$ is lower semicontinuous on $E$.

\emph{Probability bounds.}
For open $O\subset E$, applying Lemma~\ref{lim75:sep} on its
inverse image and using the arclength construction gives
the asserted lower bound. Preimages under $N$ give the lower
bound on $E_*$. For closed $F\subset E_*$ and $p>1$,
\eqref{lim75:haar} and H\"older give
\[
 c_\delta P_b(Nh\in F)
 \le \E_b[\mathbf1_{K_\delta} W_b^p]^{1/p}
      P_b(K_\delta\cap\{Nh\in F\})^{1-1/p}.
\]
By Lemmas~\ref{lim75:sep} and \ref{lim75:mob} the upper exponent
is at most $2C_\delta/(3p)-(1-1/p)\inf_F I$. Let $p\to\infty$.
For compact $K\subset E$ use $\nu_\kappa(K)\le P_b(Nh\in N K)$
and $\inf_{N K}I=\inf_K I$.

\passage{sub:21-5-2}

\emph{Failure of the closed-set bound.}
We construct a closed set of infinite pointwise cost with upper
exponent zero.
For each $0<b<1/2$ the measure $M_b$ is almost surely singular
with respect to $\lambda$. To see this, at
$n_j=\lfloor e^{j^2}\rfloor$ the ratio $Y^{(n_j)}(x)/\log n_j$
tends to $0$ under $\dd\Prob_0\,\dd\lambda$ and to $2\sqrt b$
under $\dd\Prob_0\,M_b(\dd x)$. Indeed the marginal at cutoff
$n$ under the second measure is tilted by the cutoff Wick
exponential by conditional expectation. Thus the variance in
both cases is $2\sum_{k\le n}1/k$ and the second mean is
$2\sqrt b\sum_{k\le n}1/k$. Gaussian tail bounds are summable on
this subsequence. By Fubini, for almost every field the set on which the limit is
$2\sqrt b$ carries $M_b$ and has zero $\lambda$-measure. This
property persists under the equivalent weight \eqref{lim75:weight}.

For fixed fields in this event, let $A$ be the complement of
the set where the first field satisfies
$Y^{(n_j)}(x)/\log n_j\to2\sqrt b$. Then $\lambda(A)=1$
and $M_1(A)=0$. Since $(C_{M_1})_*\mu_1$ is uniform,
$A'=C_{M_1}(A)$ has Lebesgue measure zero.
For $\eta=(C_{M_2})_*\lambda$, Fubini gives
\[
 \int_0^1\eta(A'+\theta)\,\dd\theta
 =\int_{\R/\Z}\int_0^1\mathbf1_{A'}(x-\theta)\,\dd\theta\,\eta(\dd x)
 =0 .
\]
For almost every phase, $\lambda(h(A))=\eta(A'+\theta_0)=0$.
Then $h$ sends the null set $A^c$ onto a set of full measure
and cannot be absolutely continuous. Thus for these fixed fields
the section of $\{I(h)<\infty\}$ has phase measure zero. This
event is measurable by the lower semicontinuity just proved.
Integration over the fields gives $\nu_\kappa(I=\infty)=1$.

Any rate for a full large deviation principle would have to be infinite at each $h$ with
$I(h)=\infty$. For every finite $s$ take a closed neighborhood
of $Nh$ disjoint from the compact sublevel $\{I\le s\}$ in
$E_*$. Its inverse image has upper exponent at most $-s$,
while its interior contains $h$. The putative open-set bound
then forces the rate at $h$ to be at least $s$.
For $m\ge1$ let
\[
 G_m=\{h:d_\T(h^{-1}(z_1),h^{-1}(z_2))<1/m\}.
\]
Each open set contains an automorphism and hence a point of
cost zero. Choose $\kappa_m\downarrow0$ with
$\nu_{\kappa_m}(G_m)\ge e^{-1/(m\kappa_m)}$ and, by inner
regularity, compact $K_m\subset G_m\cap\{I=\infty\}$ carrying
at least half this mass. The union $\bigcup_m K_m$ is closed
in $E$ since a convergent sequence cannot have its two distinct
inverse marks coalescing. For $K=\bigcup_m K_m$,
\[
 \limsup_{\kappa\downarrow0}\kappa\log\nu_\kappa(K)
 \ge\limsup_m(-1/m-\kappa_m\log 2)=0.
\]
Every point of $K$ would have infinite rate, contradicting the
closed-set bound.
\end{proof}

\subsection{Visits to atypical shapes}\label{sec:21-6}
At a single time the normalized welding has the rate
$I|_{E_*}$. We shall show that the same bounds hold for visits
to sets of shapes during intervals whose lengths grow
subexponentially in $1/\kappa$.

\passage{sub:21-6-1}

Fix deterministic $T_\kappa\ge1$ such that
$\kappa\log T_\kappa\to0$. For a subset $F$ of $E_*$ put
\[
 H_\kappa(F)=\{\exists\,t\in[0,T_\kappa]:NX^\kappa_t\in F\}.
\]
For open or closed sets measurability follows from continuity
and the minimum distance to a closed set on a compact interval.

To control the motion between observations we use coordinates
invariant under normalization. Take four cyclically ordered
target points $y_i$ and put
$w_i=h^{-1}(y_i)$, $d_{ij}=|w_i-w_j|$ in complex notation.
Define
\[
 r(h)=\frac{d_{12}d_{34}}{d_{13}d_{24}},\qquad
 1-r(h)=\frac{d_{14}d_{23}}{d_{13}d_{24}} .
\]
The second identity is Ptolemy's identity. The relation
$|\psi(w)-\psi(z)|^2=|\psi'(w)\psi'(z)|\,|w-z|^2$ for
$\psi\in\mathcal M$ gives $r(h)=r(Nh)$.

\begin{lemma}\label{lim75:cr}
The cross ratio $r$ belongs to $\Dom D$ and satisfies
\[
 \Gamma(r)=-2r(1-r)\{r\log r+(1-r)\log(1-r)\}.
\]
There are absolute constants $C,c>0$ such that for every
$\tau,\epsilon>0$,
\[
 \Prob_\kappa\left(\sup_{0\le t\le\tau}
 |r(X_t^\kappa)-r(X_0^\kappa)|>\epsilon\right)
 \le C e^{-c\epsilon^2/\tau}.
\]
\end{lemma}
\begin{proof}
Write $w_i=e^{\ii x_i}$ in cyclic order and let
$c_i=\partial_{x_i}r$.
Invariance under the three infinitesimal automorphisms gives
$\sum_i c_i=\sum_i c_i w_i=0$. Thus the local gradient formula
and \eqref{col:kernel} give
\[
 \Gamma(r)=2\sum_{i<j}c_ic_j d_{ij}^2\log d_{ij}.
\]
Subtracting the half-angle cotangents from the derivatives of
the logarithms gives
\[
 \frac1r(c_1,c_2,c_3,c_4)
 =\left(-\frac{d_{23}}{d_{12}d_{13}},
         \frac{d_{14}}{d_{12}d_{24}},
        -\frac{d_{14}}{d_{34}d_{13}},
         \frac{d_{23}}{d_{34}d_{24}}\right).
\]
For pairs $12,34$ the products $c_ic_j d_{ij}^2$ are
$-r^2(1-r)$, for $14,23$ they are $-r(1-r)^2$, and for
$13,24$ they are $r(1-r)$. Thus locally
\[
 \frac{\Gamma(r)}{2r(1-r)}
 =\log(d_{13}d_{24})-r\log(d_{12}d_{34})-(1-r)\log(d_{14}d_{23})
 =-r\log r-(1-r)\log(1-r).
\]

For a positive oriented gap $u$ put
$s(u)=\int_\pi^u[2(K(0)-K(v))]^{-1/2}\,\dd v$.
Then $\Gamma(s)=1$ locally and $|s|$ diverges at both endpoints
by \eqref{col:expansion}. Take a smooth compactly supported
$\chi:\R\to[0,1]$ equal to one near zero. Multiply $r$ by
the product of $\chi(s(u)/m)$ over all six gaps with $i<j$.
The resulting smooth functions extend by zero across collisions.
The product cutoff has gradient norm at most
$6\|\chi'\|_\infty/m$. Boundedness of the local energy and
dominated convergence give the domain and gradient assertions
by closedness.

By \eqref{en:fbid} and \eqref{en:dir}, twice the increment is
the difference of a forward martingale increment and a reversed
martingale increment on $[0,\tau]$. Each bracket is bounded by
$2\tau\sup\Gamma(r)$. The maximum of the increments of either
martingale is bounded by twice its absolute maximum from the
initial value. Applying the exponential martingale inequality
to both signs gives the claim.
\end{proof}

\passage{sub:21-6-2}

\begin{theorem}\label{lim75:visits}
For each open $O\subset E_*$ and each closed $F\subset E_*$,
\[
 \liminf_{\kappa\downarrow0}\kappa\log\Prob_\kappa(H_\kappa(O))
   \ge-\inf_O I,\qquad
 \limsup_{\kappa\downarrow0}\kappa\log\Prob_\kappa(H_\kappa(F))
   \le-\inf_F I .
\]
\end{theorem}
\begin{proof}
The lower bound uses time zero. For the upper bound suppose
$F\ne\varnothing$ and $0<s<\inf_F I$. The compact set
$L_s=\{k\in E_*:I(k)\le s\}$ can be separated from $F$ by
finitely many of the preceding coordinates. Indeed take the
three fixed points and one point from a countable dense set
in their complementary arcs, in cyclic order. On $E_*$ the
inverse image of the fourth point stays in its designated arc
and is a continuous function of the ratio there, by the strictly
monotone fractional linear formula. Convergence of all these
ratios to those of a member of $E_*$ implies convergence on a
dense set of inverse arguments, hence uniform convergence by
monotonicity. If no finite separation existed, we could therefore
take a converging subsequence in $L_s$ and a sequence in $F$
with the same limit.

Write $\mathbf r$ for a finite list giving separation $3\epsilon>0$
in maximum norm. Then
$U=\{k\in E_*:\operatorname{dist}_\infty(\mathbf r(k),
\mathbf r(L_s))<\epsilon\}$ contains $L_s$. Use a time grid of
mesh $\kappa^2$, with at most $m_\kappa=2+T_\kappa/\kappa^2$
points, including the final point. If $F$ is reached, at a
preceding grid point the normalized map is outside $U$, or
one of the coordinates moves by more than $\epsilon$ within
a grid interval. Stationarity and Lemma~\ref{lim75:cr} give
\[
 \Prob_\kappa(H_\kappa(F))
 \le m_\kappa\left(\nu_\kappa(Nh\notin U)
    +C_{\mathbf r}\,e^{-c\epsilon^2/\kappa^2}\right).
\]
Since $\kappa\log m_\kappa\to0$, Theorem~\ref{lim75:shape}
bounds the upper exponent by $-s$. Let $s$ increase to
$\inf_F I$. The upper bound at zero cost is automatic.
\end{proof}
\section{Score fluctuations and normal approximation}\label{ch:22}

A normalized shape concentrates at the identity. To determine
the limit of the original welding we must also find the law of
the discarded disc automorphism. Its distribution can be read
from the moments of the source measure. The resulting limit is
constant in time on every fixed interval. The scores, observed
on a shorter interval and divided by their natural scale, have
a nonconstant Gaussian limit. We shall finally use the state and
path divergences to estimate errors in Gaussian approximation.

\subsection{The limiting disc automorphism}\label{sec:22-1}
We retain the notation of Sections~\ref{sec:21-4}--\ref{sec:21-6}.
Thus $b=\kappa/4$, $P_b$ is the tilted law in \eqref{lim75:weight},
$h$ is given by \eqref{lim75:map}, and $Nh=h\circ B_h$ fixes
three prescribed points.

\passage{sub:22-1-1}

Let $\zeta$ be uniform for normalized
area measure on $\mathbb D$ and $\Theta$ uniform on $\T$,
independent of $\zeta$. Put
\[
 M(z)=e^{\ii\Theta}\frac{z-\zeta}{1-\overline{\zeta}z}.
\]
We also write $M$ for the constant path at this automorphism.
The law below is that of the stationary process $X^\kappa$ at
unit speed.

Let $\mu_i=M_i/T_i$, $i=1,2$, and
$p_j=\int z^j\,\mu_1(\dd z)$ for $j\ge1$. The unique zero of $I$
on $E_*$ is the identity, since zero loop Loewner energy
characterizes circles \cite[Section 2.3]{lim75:Hughes}.
Theorem~\ref{lim75:visits} and compactness of the sublevels give
\begin{equation}\label{lim75:id}
 \sup_{t\le T_\kappa}d_E(NX_t^\kappa,\id)
      \longrightarrow0\quad\text{in probability},
\end{equation}
whenever $T_\kappa\ge1$ and $\kappa\log T_\kappa\to0$.
At a single time $Nh\to\id$ in $P_b$-probability. Since
$h=(Nh)\circ B_h^{-1}$, we need the law of $B_h^{-1}$. Its
zero is $B_h(0)$, where we use the holomorphic extension to
the disc. We first recover this zero from $\mu_1$.

\begin{lemma}\label{lim75:moments}
For each fixed $j\ge1$,
\[
 p_j-B_h(0)^j\longrightarrow0\quad\text{in }L^1(P_b),
 \qquad B_h(0)\Longrightarrow \zeta .
\]
\end{lemma}
\begin{proof}
\emph{Approximation by the source moments.}
Under $\Prob_0$ each continuous integral against $M_2$ converges
in $L^2$ to its integral against $\lambda$ by the second moment
kernel in Lemma~\ref{lim75:base}. The density of the second
field under $P_b$ has bounded second moment, since
\[
 \frac{\E_0 T^{-2q}}{(\E_0 T^{-q})^2}
 =\frac{\Gamma(1+2bq)}{\Gamma(1+bq)^2}\longrightarrow2 .
\]
Thus $\mu_2\to\lambda$ weakly in probability. By
\eqref{lim75:map},
\[
 (B_h^{-1})_*\mu_1=((Nh)^{-1})_*\mu_2
      \longrightarrow\lambda
\]
in the same sense. The discrepancy on all arcs tends to zero
in probability by subdivision. Since $B_h(z)^j$ has total
variation $2\pi j$ on the circle, integration by parts and
the mean value property give
\[
 |p_j-B_h(0)^j|
 \le 2\pi j\sup_{U\ {\rm arc}}
   |(B_h^{-1})_*\mu_1(U)-\lambda(U)|.
\]
The left side is bounded by $2$, proving the first assertion.

\emph{An identity for the moments.}
Take a smooth test $F$ of $k$ angles $s_i$. For $v(s)=\cos s,\sin s$, differentiate
\eqref{lim75:RN} along the automorphism flow with angular
velocity $v$. Applied to $\int F\,\dd\mu_1^{\otimes k}$, the
derivative on the transformed side inserts $-\sum_i v(s_i)\partial_i$
by the inverse pushforward. On the density side it inserts
$2\sqrt b\,\langle Y,v'\rangle_{\rm CM}$, since
$\dot\ell=v'$ and $\dot L=0$ at the identity. To remove the Gaussian pairing, put
$A(Y)=T_1^{q-k}\int F\,\dd M_1^{\otimes k}$. Gaussian
integration by parts gives
\[
 \E_0[A(Y)\langle Y,v'\rangle_{\rm CM}]
   =\left.\frac{\dd}{\dd t}\E_0 A(Y+t v')\right|_{t=0}.
\]
The shift multiplies $M_1$ by $e^{t\sqrt b\,v'}$. Differentiating
the mass factor and the $k$ copies of $M_1$ gives the Ward identity
\begin{align}
 0=\E_b\int\bigg\{&
 \sum_i v(s_i)\partial_i F \notag\\
 &+2b F\Big[\sum_i v'(s_i)+(q-k)\mu_1(v')\Big]
 \bigg\}\,\dd\mu_1^{\otimes k}.
 \label{lim75:ward}
\end{align}
These differentiations hold for fixed $b$. The shifted integrals
and their first derivatives are bounded by $C_{b,k,F} T_1^q$
for small $|t|$. For the density derivative take $p>1$ with
$pq<1/b$ and apply H\"older and \eqref{lim75:mass}.
Indeed $Y(a_t)$ is differentiable in every finite Gaussian
$L^r$ by its Fourier series on compact subdiscs, with uniformly
bounded exponential moments there.

\emph{The radial distribution.}
Take $v(s)=e^{\ii s}$ by linearity and choose
$k=2l+1$, $l\ge0$, with
$F=\prod_{i\le l} e^{\ii s_i}\prod_{i>l}e^{-\ii s_i}$.
After division by $\ii$, \eqref{lim75:ward} reads
\begin{align*}
 0={}&l(1+2b)\E_b[p_2p_1^{l-1}\bar p_1^{\,l+1}]
 -(l+1)(1-2b)\E_b|p_1|^{2l}\\
 &+2b(q-2l-1)\E_b|p_1|^{2l+2},
\end{align*}
where the first term is omitted for $l=0$. In particular
$\E_b|p_1|^2=1/2$ for every $0<b<1/2$. Since $p_2-p_1^2\to0$
in $L^1$ and $bq\to1$, this gives
\[
 (l+2)\E_b|p_1|^{2l+2}-(l+1)\E_b|p_1|^{2l}\longrightarrow0 .
\]
Starting from the zeroth moment, induction gives
$\lim_{b\downarrow0}\E_b|p_1|^{2l}=1/(l+1)$.
These moments determine the uniform law on $[0,1]$ for the limiting squared radius,
by polynomial approximation. Rotation
invariance of the source law gives $p_1\Rightarrow\zeta$,
and $\E_b|p_1-B_h(0)|\to0$ completes the proof.
\end{proof}

\passage{sub:22-1-2}

Equation \eqref{lim75:id} still allows motion along $\mathcal M$.
To control it we extend a smooth function of the three automorphism
parameters to a state function whose energy tends to zero. At an
automorphism its horizontal derivative will vanish because the
three infinitesimal automorphisms have frequencies $0,\pm1$.

\begin{lemma}\label{lim75:flat}
Each $\phi\in C_c^\infty(\mathcal M)$ admits an extension
$F\in C_b(E)\cap\Dom D$ with
\[
 F|_{\mathcal M}=\phi,\qquad DF\in C_b(E;H),\qquad
 DF|_{\mathcal M}=0.
\]
The same versions of $F$ and $DF$ work for all $\kappa$.
\end{lemma}
\begin{proof}
Regard $V=L^2(\lambda;\C)$ as a real Hilbert space. Put
$\eta_h(y)=h^{-1}(e^{\ii y})$. For $B\in\mathcal M$ and
$e=1,\cos,\sin$ define
\[
 L_e(B,\eta)=\int\operatorname{Im}(\overline{\eta_B(y)}\,\eta(y))
         e(\arg\eta_B(y))|\eta_B'(y)|\,\lambda(\dd y).
\]
All three smooth functions vanish at $(B,\eta_B)$.
Vary the first argument by right composition with a flow of
velocity $v\in\Span\{1,\cos,\sin\}$. Then
$\dot\eta_B=-\ii\eta_B v(\arg\eta_B)$, so the partial derivative
is $\int v e\,\dd\lambda$ by change of variables. This matrix is
invertible. Near $\eta_{B_0}$ the implicit function theorem
gives a smooth solution $B=P(\eta)$ with bounded derivative
on a small ball. On this ball $P(\eta_B)=B$ after shrinking
the radius. Indeed disc parameters leaving compact sets have a
subsequence for which the inverse maps converge almost everywhere
to a constant by the fractional linear formula. They cannot
converge in $V$ to $\eta_{B_0}$. Compact parameter limits are
identified by their inverse maps.

The inverse mark formula of Section~\ref{sec:2-2} gives
\[
 D_v\eta_h(y)=-\ii\eta_h(y)v(\arg\eta_h(y)),\qquad v\in H .
\]
The pointwise formulas integrate in the graph norm. Indeed
\[
 \sum_j\|D_{e_j}\eta_h\|_V^2
 =\int_\T\sum_j|e_j(\arg\eta_h(y))|^2\,\lambda(\dd y)
 =K(0)=1/2.
\]
The derivative $H\to V$ is continuous in Hilbert--Schmidt norm
by uniform convergence of inverse maps and continuity of $K$. At $\eta_B$ its insertion into the second argument of
$L_e$ gives $-\int v e\,\dd\lambda=0$ since $v$ is horizontal.
Consequently $D_v(P\circ\eta)(B)=0$.

Decompose $\phi$ by a finite smooth partition on its support so
each piece is supported where $\eta_B$ belongs to a smaller ball
as above. Extend each piece by composing with $P$ and multiplying
by a smooth cutoff of $\|\eta-\eta_{B_0}\|_V^2$ equal to one on
the smaller ball and supported strictly inside the chart. The
cutoff derivative on $\mathcal M$ multiplies zero wherever it
varies. To apply the chain rule, project $\eta_h$ first onto
increasing finite dimensional subspaces with dense union in $V$.
The projected maps converge in the graph norm. The outer functions
have bounded continuous derivative, so their compositions and
derivatives converge in $L^2$ by dominated convergence and the
Hilbert--Schmidt bound. Closedness and summation give the result.
\end{proof}

\passage{sub:22-1-3}

\begin{theorem}\label{lim75:frozen}
For each $0<T_0<\infty$, as $\kappa\downarrow0$,
\[
 (X_t^\kappa)_{0\le t\le T_0}
 \ \Longrightarrow\ (M)_{0\le t\le T_0}
 \quad\text{in }C([0,T_0];E).
\]
\end{theorem}
\begin{proof}
Set $R_h=B_h^{-1}$ so $h=(Nh)\circ R_h$. The zero of $R_h$ is
$B_h(0)$. By Lemma~\ref{lim75:moments} this zero is tight in
the open disc, and the remaining angular parameter ranges over
the compact circle. Thus $R_h$ is tight in $\mathcal M$.
By \eqref{lim75:id} all limits of $(h,R_h)$ are diagonal.
They have uniform area distribution for the zero. The law of $h$ is invariant under left rotations. For a
limit with zero $z$ and angle $\theta$, invariance gives
\[
 \E[g(z)e^{\ii n\theta}]
  =e^{\ii n\beta}\E[g(z)e^{\ii n\theta}]
  \qquad(n\in\Z,\ \beta\in\T,\ g\in C_b(\mathbb D)).
\]
All nonzero conditional Fourier coefficients vanish. Hence the
angle is uniform and independent of the zero. This proves
$\nu_\kappa\Rightarrow\operatorname{Law}(M)$.

Take an extension $F$ from Lemma~\ref{lim75:flat}.
The function $\|DF\|_H^2$ is bounded, continuous and vanishes on
$\mathcal M$. By \eqref{law:exact} and \eqref{law:orient},
\begin{equation}\label{lim75:still}
 \E_{\Prob_\kappa}\sup_{t\le T_0}
 |F(X_t^\kappa)-F(X_0^\kappa)|^2
 \le C T_0\int\|DF\|_H^2\,\dd\nu_\kappa\longrightarrow0 .
\end{equation}
For $0<r<r'<1$ let $\mathcal M_r$ consist of the automorphisms
with zero of modulus at most $r$. Use the two real coordinates
of the zero and the sine and cosine of the angle, multiplied by
a smooth compactly supported cutoff equal to one on
$\mathcal M_{r'}$. Their joint restriction is a homeomorphism
of $\mathcal M_{r'}$ onto a compact subset of $\R^4$.
For each of the four extensions,
\[
 \sup_{B\in\mathcal M_{r'}}|F(k\circ B)-\phi(B)|
       \longrightarrow0 \qquad (k\to\id)
\]
by compactness. On $\{R_{X_0^\kappa}\in\mathcal M_r\}$ stop
when the modulus of the zero first reaches $r'$, or at $T_0$.
On the initial event put $\sigma$ equal to the indicated stopping
time and set $\omega(k)=\sup_{B\in\mathcal M_{r'}}|F(k\circ B)-\phi(B)|$.
Then
\[
 \sup_{t\le\sigma}|\phi(R_{X_t^\kappa})-\phi(R_{X_0^\kappa})|
 \le 2\sup_{t\le T_0}\omega(NX_t^\kappa)
   +\sup_{t\le T_0}|F(X_t^\kappa)-F(X_0^\kappa)|.
\]
By \eqref{lim75:id} and \eqref{lim75:still}, the maximum change
of each of the four coordinates up to this time tends to zero
in probability on this event. Reaching $r'$ requires a change of
at least $r'-r$ in the complex zero. Thus on the stated initial event the probability of exit tends
to zero. The inverse of the coordinate map is uniformly continuous
on its compact image. By \eqref{lim75:id} and continuity of
composition, for each $\delta>0$,
\[
 \limsup_{\kappa\downarrow0}\Prob_\kappa\left\{
   \sup_{t\le T_0}d_E(X_t^\kappa,X_0^\kappa)>\delta\right\}
 \le\lim_{\kappa\downarrow0}
   \Prob_\kappa\{R_{X_0^\kappa}\notin\mathcal M_r\}=1-r^2.
\]
Let $r\uparrow1$. The marginal limit
gives the asserted path convergence.
\end{proof}

\subsection{Fluctuations at a single time}\label{sec:22-2}
At a disc automorphism the interior map has vanishing Schwarzian
derivative. The Fourier scores contain the Taylor coefficients
of the Schwarzian. We first obtain their fluctuations and then use
the Schwarzian equation to recover the corresponding variation
of the reciprocal map.

\passage{sub:22-2-1}

At a single time let $h$ have law $\nu_\kappa$. Put
$a=\alpha_\kappa=(1+6(\sqrt\kappa/2+2/\sqrt\kappa)^2)/12$, so that
$a\sim2/\kappa$. For $n\ge2$ let $d_n=n^3-n$ and
$j=(n,\tau)$, $\tau\in\{c,s\}$. Fix $p>1/2$ and equip
$\ell^2_{-p}$ with squared norm
$\sum_{n\ge2,\tau}n^{-2p}|x_{n,\tau}|^2$. Put
\[
 \begin{aligned}
 Y^\kappa_j&=\rho_{e_j}/\sqrt a,\\
 (\mathcal B x)(z)&=
 \sum_{n\ge2}\sqrt{d_n/2}\,(x_{n,s}+\ii x_{n,c})z^{n-2},\\
 (\mathcal Q x)(z)&=-\sum_{n\ge2}
 \frac{x_{n,s}+\ii x_{n,c}}{\sqrt{2d_n}}z^{n-1}.
 \end{aligned}
\]
Both maps are continuous into the space of holomorphic functions on
$\mathbb D$ with the topology of uniform convergence on compact sets,
by Cauchy--Schwarz. For the normalized interior map $f=f_h$, with
$f(z)=z+a_1z^2+O(z^3)$ and Schwarzian derivative $Sf$, set
\[
 Q_f(z)=1/f(z)-1/z+a_1,\qquad
 \Phi(x)=(x,\mathcal Bx,\mathcal Qx).
\]
The singularity at zero is removable. Postcomposition by
$w\mapsto w/(1-cw)$ leaves $Q_f$ unchanged whenever the resulting
map is holomorphic. Let $\xi$ have independent real standard normal
coordinates, independent of the limiting automorphism $M$.
For $x\in\ell^2_{-p}$ set $I_0(x)=\tfrac12\sum_j x_j^2$,
allowing $+\infty$. With the above topologies set
\[
 I_\Phi(y)=\inf\{I_0(x):\Phi(x)=y\}.
\]

Write $S f(z)=\sum_{n\ge2} b_n z^{n-2}$ and put
$q_n=[z^{n-2}](f'/f)^2$, so $t_n=a b_n+q_n$. Here $[z^k]$
extracts a Laurent coefficient. Write $D_i=D_{e_i}$ and
$\rho_i=\rho_{e_i}$.

A bound on the diagonal derivatives gives tightness. For a fixed
finite collection of scores we shall need all entries of the
derivative matrix.
\begin{lemma}\label{lim75:stein}
Uniformly in $\kappa$ and the real mode $j$, for some absolute $C,c>0$,
\begin{equation}\label{lim75:tail}
 \|D_j\rho_j\|_\infty\le C a,\qquad
 \sup_{\kappa,j}\E_\nu e^{c|Y_j^\kappa|^2}<\infty .
\end{equation}
For each fixed pair $i,j$ there exist a finite set of indices $J$ and
a constant $C_{ij}$ independent of $\kappa$ such that
\[
 |a^{-1}D_i\rho_j-\mathbf1_{\{i=j\}}|
 \le C_{ij} a^{-1}\left(1+\sum_{k\in J}|\rho_k|\right).
\]
\end{lemma}
\begin{proof}
The proof of \eqref{eq:ordered-stress} gives
$|Sf(z)|+|(f'(z)/f(z))^2|\le C(1-|z|)^{-2}$ on $1/2\le|z|<1$.
Thus $\|b_n\|_{\mathcal U}+\|q_n\|_{\mathcal U}\le C n^2$
for $n\ge2$. The polynomial $t_n$ has weight $n$. By
\eqref{eq:ordered-derivation} and \eqref{fd:rho},
\[
 \|D_j\rho_j\|_\infty
 \le \frac{2}{d_n}\max_{\pm}\|\ell_{\pm n}t_n\|_{\mathcal U}
 \le C\frac{n}{d_n}(a+1)n^2\le C'a .
\]
For $Y=Y_j^\kappa$ and real $t$, integration by parts gives
\[
 \frac{\dd}{\dd t}\log\E_\nu e^{tY}
 =\frac{t}{a}\frac{\E_\nu e^{tY}D_j\rho_j}{\E_\nu e^{tY}}.
\]
Polynomial approximation with first derivatives on the bounded
range of each fixed score justifies the test. Thus
\[
 \E_\nu e^{tY}\le e^{Ct^2/2},\qquad
 \nu\{|Y|>x\}\le 2e^{-x^2/(2C)}\quad(x>0),
\]
which implies \eqref{lim75:tail} for $c<1/(2C)$.

At $f(z)=z/(1-\alpha z)$, $|\alpha|<1$, the positive variation $\ell_m f=z^{m+1}f'$
has Schwarzian variation $d_m z^{m-2}$ by the composition rule.
The negative variation is an infinitesimal postcomposition. Indeed
the contour formula in Lemma~\ref{lem:ordered-univalent} gives,
for $|z|<r<1$,
\[
 \frac{\ell_{-m} f(z)}{f(z)^2}
 =\frac{1}{2\pi\ii}\oint_{|w|=r}
 \frac{(1-\alpha z)w^{-m-1}}{(1-\alpha w)(w-z)}\,\dd w
 =\alpha^{m+1}.
\]
Thus $\ell_{-m} b_n=0$ there. Using \eqref{fd:positive} and
the real and imaginary components in \eqref{fd:rho}, the responses
of $b_n$ in the cosine and sine directions of frequency $m$
are respectively $\ii\sqrt{d_n/2}\,\mathbf1_{\{m=n\}}$ and
$\sqrt{d_n/2}\,\mathbf1_{\{m=n\}}$ at these maps.

For fixed $i,j$, the contribution of $q_n$ to $a^{-1}D_i\rho_j$
is $O_{ij}(a^{-1})$. The remaining difference from the identity is
a polynomial in a finite coefficient list and its conjugate,
vanishing at the linear fractional maps. Since
$b_n=d_n a_n+\text{a polynomial in }a_1,\ldots,a_{n-1}$, the
variables $a_1,b_2,\ldots,b_N$ give triangular polynomial
coordinates. At $b_2=\cdots=b_N=0$ the remaining polynomial
vanishes for $|a_1|<1$, hence identically in $a_1,\bar a_1$.
The coefficients of fixed orders are uniformly bounded on
$\mathcal U$. The difference is consequently bounded by
$C_{ij}\sum_{n=2}^N|b_n|$. Substituting $b_n=(t_n-q_n)/a$
proves the assertion.
\end{proof}

\passage{sub:22-2-2}

\begin{theorem}\label{lim75:score}
As $\kappa\downarrow0$ under $\nu_\kappa$,
\[
 (h,Y^\kappa,\sqrt a\,Sf,\sqrt a\,Q_f)
       \ \Longrightarrow\ (M,\Phi(\xi)).
\]
If $c_\kappa\to\infty$ and $c_\kappa/\sqrt a\to0$, the laws of
$c_\kappa^{-1}(Y^\kappa,\sqrt a\,Sf,\sqrt a\,Q_f)$ satisfy the
large deviation principle at speed $c_\kappa^2$ with good rate $I_\Phi$.
\end{theorem}
\begin{proof}
\emph{Independence of the limiting scores and the welding.}
For a finitely supported real sequence $v$ write
$Y_v=\sum_j v_jY_j^\kappa$, $D_v=\sum_j v_jD_j$ and
$H_v=a^{-1}D_v\sum_jv_j\rho_j$.
For $F\in\cC$, putting $\phi(t)=\E_\nu F e^{\ii tY_v}$, we obtain
\[
 \phi'(t)+t|v|_2^2\phi(t)
 =\frac{\ii}{\sqrt a}\E_\nu[(D_vF)e^{\ii tY_v}]
   -t\E_\nu[F e^{\ii tY_v}(H_v-|v|_2^2)] .
\]
The right side is $O_{F,v}((1+|t|)/\sqrt a)$ by the lemma.
Multiplication by $\exp(t^2|v|_2^2/2)$ and integration from
zero to $t$ yield, for every $L<\infty$,
\[
 \sup_{|t|\le L}\left|\phi(t)-\E_\nu[F]\,e^{-t^2|v|_2^2/2}\right|
     \le C_{F,v,L}a^{-1/2}.
\]
By Theorem~\ref{lim75:frozen} the law of $h$ converges to that of
$M$. This identity proves independence in every finite projection,
since $\cC$ consists of bounded continuous
tests and generates the state sigma-field. Indeed the integrals
$J_{a,b}$ recover $b(h(x))$ by approximation to a point mass.
For $1/2<q<p$ write $B_q=\sum_{n,\tau}n^{-2q}$. Jensen's
inequality gives
\[
 \sup_\kappa \E_\nu\exp\{c\|Y^\kappa\|_{-q}^2/B_q\}<\infty .
\]
The compact inclusion $\ell^2_{-q}\subset\ell^2_{-p}$ gives
tightness, and exponential tightness after division by $c_\kappa$
at speed $c_\kappa^2$.

\emph{Moderate deviations.}
Put $K_v(t)=\log\E_\nu e^{tY_v}$ and
$\dd\nu_t=e^{tY_v-K_v(t)}\dd\nu$. The lemma and H\"older's
inequality give $0\le K_v(t)\le C_vt^2$. By convexity,
$\operatorname{Ent}(\nu_t\mid\nu)=tK_v'(t)-K_v(t)
\le K_v(2t)-2K_v(t)\le 4C_v t^2$.
By the entropy inequality and \eqref{lim75:tail},
\[
 c\,\E_{\nu_t}|Y_j^\kappa|^2
 \le \operatorname{Ent}(\nu_t\mid\nu)
       +\log\E_\nu e^{c|Y_j^\kappa|^2}
 \le C_v(1+t^2).
\]
Thus $\E_{\nu_t}|Y_j^\kappa|\le C_v'(1+|t|)$, and
\[
 K_v'(t)=t\E_{\nu_t}H_v
     =t|v|_2^2+O_v\big(|t|(1+|t|)/\sqrt a\big),\qquad
 \frac{K_v(c_\kappa)}{c_\kappa^2}\longrightarrow \tfrac12|v|_2^2 .
\]
The finite-dimensional G\"artner--Ellis theorem \cite{lim:DZ}
gives the quadratic rate on each finite projection. The compact
set argument of Lemma~\ref{lim70:grid} applies with the first
$N$ coordinates in place of dyadic grids. They separate points,
and the coordinate topology agrees with the norm topology on
each compact set. Exponential tightness therefore gives the
rate $\sup_N\frac12\sum_{j\le N} x_j^2=I_0(x)$, where the sum
uses a fixed enumeration of the real modes.

\emph{The two holomorphic functions.}
For $|z|\le r<1$,
\[
 \sqrt a\,Sf=\mathcal B Y^\kappa
    -a^{-1/2}\sum_{n\ge2}q_n z^{n-2}
    =\mathcal B Y^\kappa+O_r(a^{-1/2}).
\]
For a holomorphic function $B$ let $u,v$ solve $y''=-By/2$
with $(u(0),u'(0))=(0,1)$ and $(v(0),v'(0))=(1,0)$.
When $B=S f$, $u=f/\sqrt{f'}$ and $v=(1+a_1 f)/\sqrt{f'}$,
using the branch equal to one at zero. Then $Q_f=v/u-1/z$.
Set $\|B\|_r=\max_{|z|\le r}|B(z)|$. For sufficiently small
$\|B\|_r$, the integral equation
\[
 y(z)=y(0)+zy'(0)-\tfrac12\int_0^z(z-w)B(w)y(w)\,\dd w
\]
has an iteration remainder $O_r(\|B\|_r^2)$ after the first
correction, since the integral operator norm is at most
$r^2\|B\|_r/4$. On $|z|=r$ one has $|u|\ge r/2$.
For $B(z)=\sum_{n\ge2}b_n z^{n-2}$ the first corrections to $u,v$
are $-\sum b_nz^{n+1}/(2n(n+1))$ and
$-\sum b_n z^n/(2n(n-1))$. Division on the circle and the
maximum principle give
\[
 \left\|Q_f+\sum_{n\ge2} b_n z^{n-1}/d_n\right\|_r
       \le C_r\|Sf\|_r^2 .
\]
With $d=1$ or $d=c_\kappa$, on $\{\|Y^\kappa/d\|_{-p}\le R\}$
the error between $\sqrt a\,Q_f/d$ and $\mathcal Q(Y^\kappa/d)$
is $O_{r,R}(d/\sqrt a+1/(d\sqrt a))$.
Use tightness for $d=1$. For $d=c_\kappa$, the complement has
upper logarithmic probability divided by $d^2$ at most
$-c R^2/B_q$ in the limit. Let $R\to\infty$ and exhaust the
disc by compact subdiscs. This gives exponential equivalence
and the claimed contraction.
\end{proof}

\subsection{Relaxation of the score field}\label{sec:22-3}
Since $\delta e_j=\rho_j$, the approximation $D\rho_j\simeq a e_j$
suggests a drift $-a\rho_j$. We therefore observe the scores at
time $t/a$. A bound on finitely many derivatives would leave open
the possibility that high frequencies contribute to the noise.

\passage{sub:22-3-1}

Fix $T_0>0$ and set
\[
 Y_j^\kappa(t)=a^{-1/2}\rho_j(X^\kappa_{t/a}),\qquad 0\le t\le T_0 .
\]
For these countably many scores take the continuous versions in
\eqref{en:dir} simultaneously. Write $Y^\kappa(t)$ for the
sequence of coordinates. Fix $p>1/2$. Let $(B_j)_j$ be
independent standard Brownian motions, independent of $(M,\xi)$
in Theorem~\ref{lim75:score}. Define $U=(U_j)_j$ by
\[
 U_j(t)=e^{-t}\xi_j+\sqrt2\int_0^t e^{s-t}\,\dd B_j(s).
\]

To identify the noise we will prove that $D\rho_j/a\to e_j$
in mean square in $H$. For high modes the contour formula of
Lemma~\ref{lem:ordered-univalent} gives a bound by a Dirichlet integral. To show
that this integral vanishes, we need a trace estimate for the two
random boundary measures.

For a probability $\mu$ on the circle put
\[
 C(\mu)=\sup_{I}\frac{\mu(I)}{\lambda(I)^{1/4}},
\]
over arcs of positive length. We use this quantity for diffuse
measures, for which rational endpoints suffice.
\begin{lemma}\label{lim75:frost}
\[
 \lim_{L\to\infty}\limsup_{b\downarrow0}
 P_b\{C(\mu_1)+C(\mu_2)>L\}=0 .
\]
\end{lemma}
\begin{proof}
First work under $\Prob_0$ with one copy. Take the integer
$m=\lfloor1/(2b)\rfloor$. For an arc $I$ of normalized length $r$, the integer moment
integral and a linear change of scale give
\[
 \E_0 M_b(I)^m
 =\int_{I^m}\prod_{i<j}|z_i-z_j|^{-2b}\prod_i\lambda(\dd z_i)
 \le r^{m-bm(m-1)}\E_0 T^m.
\]
Indeed $\sin(r x)\ge r\sin x$ for $0\le x\le\pi$.
The integral identity follows at finite cutoff with the cutoff
covariance in the exponential. Its integrands are bounded for
fixed $b,m$ by a constant times the displayed product by summation
by parts. Indeed the cutoff mass is the conditional expectation of $T$
on the full circle, so Fatou and Jensen give
\[
 \int_{\T^m}\prod_{i<j}|z_i-z_j|^{-2b}\prod_i\lambda(\dd z_i)
 \le\liminf_{n\to\infty}\E_0 M_b^{(n)}(\T)^m
 \le\E_0T^m<\infty .
\]
The same conditional expectation argument on $I$ gives
$L^m$ convergence of its cutoff masses. Dominated convergence
now yields the stated identity.

For $L>1$ exclude $T<L^{-1}$ and all dyadic cells $I$ with
$M_b(I)>L\lambda(I)^{1/4}$. By \eqref{lim75:mass} and the last
bound the exceptional probability is at most
\[
 L^{-m}\left(\E_0 T^{-m}+\E_0 T^m
   \sum_{k\ge0}2^{k(1-m/4)}\right)\le C L^{-m}
\]
for all sufficiently small $b$. Any arc meets at most two cells
of comparable length at the next coarser scale, up to endpoints.
Thus $C(\mu)\le 2^{5/4}L^2$ off this event. On $K_\delta$ apply
H\"older with exponents $3/2,3$ and \eqref{lim75:sepmoment} to
the union of the two exceptional events $A_L$. Since $\kappa m\to2$,
\[
 \limsup_{\kappa\downarrow0}\kappa\log P_b(K_\delta\cap A_L)
 \le 2C_\delta/3-(2/3)\log L.
\]
Finally $\mu_1=(h^{-1})_*\mu_2$, $\mu_2\to\lambda$ in probability
and $h\Rightarrow M$ by Theorem~\ref{lim75:frozen} and its proof.
Thus $\mu_1$ converges in law to $(M^{-1})_*\lambda$. The independent
phase $\theta_1$ remains uniform. The three quantiles in
\eqref{lim75:map} converge in law to three distinct points by
continuity at diffuse laws of full support. Consequently
$\lim_{\delta\downarrow0}\limsup_{b\downarrow0}P_b(K_\delta^c)=0$.
Choose $\delta$ first and then $L$.
\end{proof}

\passage{sub:22-3-2}

Let $F=1/f$ on the punctured disc and $G=1/g$ on the exterior,
where $f,g$ are the normalized welding maps. Write $\dd A$ for
area as above. Both maps have continuous boundary values and
$F=G\circ h$ there. Since $f(\mathbb D)$ contains the disc of
radius $1/4$ by the quarter theorem, $|G|\le4$.
For $F=z^{-1}-a_1+Q_f$ the area formula gives
\begin{equation}\label{lim75:area}
 \int_{\mathbb D^*}|G'|^2\,\dd A+
 \int_{\mathbb D}|Q_f'|^2\,\dd A\le\pi .
\end{equation}
Indeed $F(re^{\ii t})$ traverses its image clockwise and the
bounded component contains $G(\mathbb D^*)$. Hence for $0<r<1$,
\[
 \int_{\mathbb D^*}|G'|^2\,\dd A
 \le-\frac1{2\ii}\int_{|z|=r}\overline{F(z)}F'(z)\,\dd z
 =\frac{\pi}{r^2}-\int_{|z|<r}|Q_f'|^2\,\dd A,
\]
where the $z$-circle is traversed counterclockwise. Let $r\uparrow1$.

\begin{lemma}\label{lim75:vanish}
As $\kappa\downarrow0$,
\[
 \E_{\nu_\kappa}\int_{\mathbb D}|Q_f'|^2\,\dd A\longrightarrow0.
\]
\end{lemma}
\begin{proof}
\emph{A trace estimate.}
If $C(\mu)\le L$ and $P$ has frequencies of modulus at most
$N\ge1$, then
\[
 \int |P|^2\,\dd\mu\le C L N^{3/4}\int |P|^2\,\dd\lambda .
\]
To see this take a smooth Fourier multiplier equal to one on
$[-N,N]$ and zero off $[-2N,2N]$ by scaling a fixed cutoff.
Two summations by parts bound its kernel by
$C N(1+Nd_\T(x,0))^{-2}$. Its absolute integral is bounded
against $\lambda$ and at most $C L N^{3/4}$ against any translate
of $\mu$, by summing dyadic annuli about zero. Apply
Cauchy--Schwarz to the reproducing convolution and integrate.
Let $u^{(N)}$ be the Fourier sum over $|j|\le N$.
For a continuous $u$ with $D_\T(u)<\infty$, summing dyadic blocks
above $N$ now gives
\[
 \|u-u^{(N)}\|_{L^2(\mu)}
 \le C\sqrt L\sum_{k\ge0}(2^kN)^{-1/8}D_\T(u)^{1/2}
 \le C'\sqrt L N^{-1/8}D_\T(u)^{1/2}.
\]
This follows first for polynomials and then by uniform Fej\'er
approximation, which does not increase the energy. For complex
functions use the sum of the two real energies.

\emph{Passage to the boundary correspondence.}
Suppose the Dirichlet integral of $Q_f$ does not tend to zero in
probability. On a sequence it exceeds some $\eta>0$ with
probability bounded below. We can then select realizations with
this property and with
\[
 C(\mu_i)\le L,\qquad h\to M_0\in\mathcal M,\qquad
 \mu_2\Rightarrow\lambda,\qquad Q_f\to0
          \quad\text{locally uniformly in }\mathbb D .
\]
Indeed exclude the events of large trace constants by
Lemma~\ref{lim75:frost}. Choose a compact subset of $\mathcal M$
of arbitrarily large limiting probability and take successively
smaller neighborhoods of it, using Theorems~\ref{lim75:frozen}
and \ref{lim75:score} and the convergence of $\mu_2$.
More precisely, if the lower probability bound is $\epsilon$,
choose $L$ and the compact set so that the two discarded
probabilities are eventually below $\epsilon/4$ each for any
fixed neighborhood. At stage $n$ use a $1/n$-neighborhood and
require errors below $1/n$ for the weak and locally uniform
metrics of the last two convergences, with total exceptional
probability below $\epsilon/4$. A diagonal choice and compactness
give the stated subsequence. We also have $\mu_1\Rightarrow
(M_0^{-1})_*\lambda$.

Take a further subsequence with $a_1\to c$ and $G$ converging
locally uniformly on the exterior to $G_0$, by boundedness.
Boundary Fourier coefficients converge at each fixed order by
the Laurent formulas. The two boundary energies are uniformly
bounded by \eqref{lim75:area} after accounting for the single
pole term. For every continuous test $\phi$ the matching gives
\[
 \int\phi G\,\dd\mu_2
   =\int (\phi\circ h) F\,\dd\mu_1 .
\]
Truncate $G,F$ at $N$, with error bounded by
$C_L\|\phi\|_\infty N^{-1/8}$. Pass to the limit at fixed $N$,
then send $N$ to infinity using the $L^2(\lambda)$ boundary
trace of $G_0$. We obtain
\[
 \int\phi G_0\,\dd\lambda
  =\int_\T\phi(M_0(z))(z^{-1}-c)\,((M_0^{-1})_*\lambda)(\dd z),
 \qquad
 G_0(w)=\frac1{M_0^{-1}(w)}-c
\]
with the second identity holding for $\lambda$-almost every $w$.
The right side extends holomorphically to the exterior including
infinity. The equality holds there by the Fourier coefficients.
It maps the exterior onto a disc of radius one. Fatou's lemma
now gives $\liminf\int_{\mathbb D^*}|G'|^2\,\dd A\ge\pi$,
contradicting \eqref{lim75:area}. The area convergence in
probability implies convergence of the expectations by the same
bound.
\end{proof}

\passage{sub:22-3-3}

\begin{lemma}\label{lim75:row}
For every fixed real Fourier mode $j$,
\[
 \lim_{\kappa\downarrow0}
 \int |a^{-1}D\rho_j-e_j|_H^2\,\dd\nu_\kappa=0 .
\]
\end{lemma}
\begin{proof}
We estimate the derivatives of an individual Taylor coefficient
before passing to the score polynomial. For $m>n$ the positive
variation $\ell_m a_n$
vanishes. The contour formula of Lemma~\ref{lem:ordered-univalent}
expresses $\ell_{-m}a_n$ as a linear combination of
\[
 [w^{m-2}]\,F'(w)^2 F(w)^{k-1},\qquad 0\le k\le n-1 ,
\]
with uniformly bounded coefficients for fixed $n$. Indeed expand
the factor in the contour integral as
\[
 \frac{f'(w)^2 f(z)^2}{f(w)^2(f(w)-f(z))}
    = F'(w)^2\sum_{k\ge0}F(w)^{k-1}f(z)^{k+2}
\]
near $z=0$ and take $[z^{n+1}]$. Write $L_k=F'^2 F^{k-1}$.
For $1/2\le |w|<1$ we have $|F(w)|\le C$ by distortion and
$(1-|w|)|F'(w)|\le C |F(w)|$ by the quarter theorem on the disc
of radius $1-|w|$ about $w$, whose image misses zero. Thus
\[
 (1-|w|)^2|L_k(w)|^2\le C_k|F'(w)|^2 .
\]
For $N\ge4$ and $m>N$ the annulus
$1-1/m<|w|<1-1/(2m)$ lies in $1-1/N<|w|<1$. There the integral
of $(1-|w|)^2|w|^{2m-4}$ is at least $c m^{-3}$.
Angular Parseval, summing the nonnegative terms, gives
\begin{align*}
 \sum_{m>N}\frac{|[w^{m-2}]L_k|^2}{d_m}
 &\le C\int_{1-1/N<|w|<1}(1-|w|)^2|L_k(w)|^2\,\dd A(w)\\
 &\le C_k\left(N^{-1}+\int_{\mathbb D}|Q_f'|^2\,\dd A\right).
\end{align*}
Here $F'=-w^{-2}+Q_f'$ and the squared integral of the pole
term on the annulus is $O(N^{-1})$.
For fixed $j$ the function $\rho_j/a$ is a polynomial of fixed
order in finitely many coefficients and their conjugates with
uniformly bounded polynomial coefficients. For $N$ larger than the finitely many coefficient orders involved,
the polynomial rule and the real frame normalization give
\[
 \sum_{m>N,\tau}|D_{m,\tau}(\rho_j/a)|^2
 \le C_j\left(N^{-1}+\int_{\mathbb D}|Q_f'|^2\,\dd A\right).
\]
The right side is bounded by \eqref{lim75:area}.
Thus the polynomial transposition identity and \eqref{fd:weak}
identify these components with the closed gradient.
Taking expectations and applying Lemma~\ref{lim75:vanish}
gives an upper limit at most $C_j/N$.
For every fixed $N$
the finitely many remaining derivatives converge in $L^2$ to
the corresponding entries of $e_j$ by Lemma~\ref{lim75:stein}.
Let $N\to\infty$.
\end{proof}

\passage{sub:22-3-4}

Convergence of each row suffices for finitely many scores. To
sum over $j$ we use a polynomial bound on the gradient only to
choose the time mesh. The resulting maximal estimate grows
logarithmically in the frequency.

\begin{lemma}\label{lim75:uniform}
There exists $q_*>0$ such that, uniformly in $\kappa$ and $j=(n,\tau)$,
\[
 \|\,|D\rho_j/a|_H\,\|_\infty\le C n^{q_*},\qquad
 \E_{\Prob_\kappa}\sup_{0\le t\le T_0}|Y_j^\kappa(t)|^2
       \le C_{T_0}\log(2+n).
\]
\end{lemma}
\begin{proof}
\emph{A polynomial gradient bound.}
For $2\le m\le8n$, the bounds on $b_n,q_n$ used in
Lemma~\ref{lim75:stein} and \eqref{eq:ordered-derivation} give
$|\ell_{\pm m}(t_n/a)|\le Cn^3$. For $m>8n$ the positive variation
vanishes. We estimate the negative variations simultaneously.

Take $n\ge4$, $r=1-1/n$ and $||z|-r|\le1/(4n)$. As in the
preceding proof the contour giving $\ell_{-m}F(z)$ extracts the
coefficient of $w^{m-2}$ in the Laurent expansion for $|w|>|z|$ of
\[
 -F'(w)^2\left(\frac1{F(w)}+\frac1{F(z)-F(w)}\right).
\]
Here the contour first defines the variation near $z=0$ and
continues it inside every circle of integration by univalence.
For $1-1/(8n)<|w|<1$ the disc centered at $w$ of radius
$1-|w|$ misses $z$ and zero. Its image under $F$ misses $F(z)$
and zero. Hence the modulus of the displayed expression is at
most $C|F'(w)|/(1-|w|)$ by the quarter theorem. The same annulus
estimate as in Lemma~\ref{lim75:row} and \eqref{lim75:area} give
\[
 \sup_{||z|-r|\le1/(4n)}
       \sum_{m>8n}\frac{|\ell_{-m}F(z)|^2}{d_m}\le C .
\]
On $|z|=r$ the square root of this sum with $k$ derivatives in
$z$ is bounded by $C_k n^k$ by Cauchy's formula, for $0\le k\le3$.

On this circle $|F|\ge c n^{-2}$ and
$|F'|=|f'|/|f|^2\ge c n^{-5}$ by distortion, while
$|F^{(k)}|\le C_kn^k$ for $0\le k\le3$ by Cauchy's formula.
Differentiate
\[
 S F+a^{-1}(F'/F)^2
 =F'''/F'-\tfrac32(F''/F')^2+a^{-1}(F'/F)^2
\]
in the negative directions. For a scalar expression $g$ set
$\partial_*g=(d_m^{-1/2}\ell_{-m}g)_{m>8n}$ and take norms in
$\ell^2$. By the quotient rule,
\begin{align*}
 \|\partial_*(F'''/F')\|&\le C(n^3 n^5+n^3 n\,n^{10}),\\
 |F''/F'|\,\|\partial_*(F''/F')\|&\le C n^7(n^2 n^5+n^2 n\,n^{10}),\\
 |F'/F|\,\|\partial_*(F'/F)\|&\le C n^3(n\, n^2+n\,n^4).
\end{align*}
The three right hand sides are bounded by $Cn^{20}$. Since $SF=Sf$ and $F'/F=-f'/f$,
coefficient extraction at order $n-2$ costs at most the bounded
factor $r^{2-n}$. This proves the first assertion in the real
frame with $q_*=20$, since
$n^6\sum_{2\le m\le 8n}d_m^{-1}\le Cn^6$.
For $n=2,3$ use the proof of Lemma~\ref{lim75:row} and the
deterministic bound \eqref{lim75:area}.

\emph{The time mesh.}
On an interval of length $\delta$ in rescaled time, twice the
increment of $Y_j^\kappa$ is the difference of forward and backward
martingale increments by \eqref{en:dir} and \eqref{en:fbid}.
Their brackets are bounded by $C n^{2q_*}\delta$. The exponential
maximal inequality gives a bound $4e^{-cx^2/(n^{2q_*}\delta)}$
for the probability that the maximal displacement from the
left endpoint exceeds $x$. Use a grid of mesh at most $n^{-2q_*}$
with at most $2+T_0 n^{2q_*}$ points. Stationarity and
\eqref{lim75:tail} at the grid points give
\[
 \Prob_\kappa\left(\sup_{t\le T_0}|Y_j^\kappa(t)|>2x\right)
 \le \min(1,C_{T_0}n^{2q_*} e^{-c'x^2}).
\]
Integrate the tail, splitting at
$x^2=(c')^{-1}\log(1+C_{T_0}n^{2q_*})$, to obtain the second bound.
\end{proof}

\begin{theorem}\label{lim75:ou}
For $p>1/2$, as $\kappa\downarrow0$,
\[
 (X^\kappa_{\cdot/a},Y^\kappa)
    \Longrightarrow (M,U)
       \quad\text{in } C([0,T_0];E\times\ell^2_{-p}) .
\]
The limit satisfies
$\E[U_i(t)U_j(s)]=\mathbf1_{\{i=j\}}e^{-|t-s|}$.
\end{theorem}
\begin{proof}
Write $R_j=a^{-1}D\rho_j-e_j$. Apply \eqref{en:dir} to
$\rho_j/\sqrt a$ up to time $t/a$. Since $\partial^*e_j=\rho_j$,
\begin{align*}
 Y_j^\kappa(t)
 &=Y_j^\kappa(0)+\sqrt2 B_j^\kappa(t)
    -\int_0^t Y_j^\kappa(s)\,\dd s+E_j^\kappa(t),\\
 B_j^\kappa(t)&=\sqrt a\,W_{t/a}(e_j),\\
 E_j^\kappa(t)&=\sqrt a\left(J_{t/a}(R_j)
             -\mathcal I_{t/a}(\partial^*R_j)\right).
\end{align*}
The coordinates $B_j^\kappa$ are independent standard Brownian
motions independent of $X_0^\kappa$. Doob's inequality and
\eqref{en:max} give
\[
 \E_{\Prob_\kappa}\sup_{t\le T_0}|E_j^\kappa(t)|^2
      \le C T_0\|R_j\|_{L^2(\nu_\kappa;H)}^2\longrightarrow0 .
\]
Here the factor $a$ from the square cancels the time $T_0/a$,
since $\|\partial^*R_j\|_{-1}\le\|R_j\|_{L^2(\nu_\kappa;H)}$.
The integral equation $y(t)=x(t)-\int_0^t y(s)\,\dd s$ defines
a continuous map for the uniform norm by Gronwall's inequality.
Theorems~\ref{lim75:frozen} and \ref{lim75:score} now give joint
convergence on every finite list, since the maximal displacement
of the welding tends to zero in probability. The formula for
$U$ solves the limiting equation. For $s\le t$ its covariance is
\[
 \E[U_i(t)U_j(s)]
 =\mathbf1_{\{i=j\}} e^{-t-s}\left(1+2\int_0^s e^{2r}\,\dd r\right)
 =\mathbf1_{\{i=j\}}e^{-(t-s)} .
\]
By Lemma~\ref{lim75:uniform},
\[
 \sup_\kappa\E_{\Prob_\kappa}\sup_{t\le T_0}
  \sum_{n>N,\tau} n^{-2p}|Y_{n,\tau}^\kappa(t)|^2
 \le C_{T_0}\sum_{n>N}n^{-2p}\log(2+n)\longrightarrow0 .
\]
The same estimate holds in the limit by finite projection and
monotone convergence. The partial sums give continuous versions
and the uniform tail bound extends convergence to the stated
space by approximation with finite projections.
\end{proof}

\begin{remark}
The limit extends to both holomorphic observables of
Theorem~\ref{lim75:score}. Jointly with the preceding convergence,
\[
 \big(\sqrt a\,S f_{X^\kappa_{t/a}},
       \sqrt a\,Q_{f_{X^\kappa_{t/a}}}\big)_{t\le T_0}
 \Longrightarrow
 \big(\mathcal B U(t),\mathcal Q U(t)\big)_{t\le T_0}
\]
uniformly in time on compact subdiscs. Here we use continuous
versions. Indeed the coefficients $a_m$ have continuous versions
by the coefficient estimate in Lemma~\ref{lim75:row} and
\eqref{en:dir}. At rational times they belong simultaneously
to the normalized univalent class. The coefficient bounds and
local uniform compactness of this class extend the maps to all
times. The polynomial identities for the scores hold simultaneously
at rational times and hence at every time by continuity of the
finitely many coordinates in each identity. The deterministic estimates at the end of the proof of
Theorem~\ref{lim75:score} now apply uniformly on each event
$\{\sup_{t\le T_0}\|Y^\kappa(t)\|_{-p}\le R\}$. Let $R\to\infty$.
\end{remark}

\subsection{Gaussian approximation by the response divergence}\label{sec:22-4}
Theorem~\ref{lim75:score} gives independence in the limit. We now
estimate the cost of replacing finitely many scaled scores by an
independent Gaussian vector while retaining the observed welding.
We first give a bound for any vector of divergences.
For the corresponding method on Wiener space see \cite{stein:NPR}.

\passage{sub:22-4-1}
\label{stein:ch}

Let $\gamma_m$ be standard Gaussian measure on $\R^m$ and let
$W_1$ be Wasserstein distance for the Euclidean norm, equivalently
the supremum of differences of integrals over $1$-Lipschitz tests.
For a real matrix $B$ put $|B|_{\rm HS}^2=\sum_{ij}|B_{ij}|^2$.
Consider a real vector $F$ with components in $\Dom D$. Suppose
$U_i\in\Dom\delta$ and $\delta U_i=F_i$, $1\le i\le m$.
By Theorem~\ref{op:pot} such fields exist precisely for centered
components with $\|F_i\|_{-1}<\infty$. The minimum norm fields
are $V_{F_i}$ of \eqref{op:R}. Define
\[
 T_{ij}=\langle U_i,DF_j\rangle_H,\qquad
 \tau(F)=\E_\nu[T\mid F].
\]
Let $X$ denote an additional observation valued in
$(\R^d,|\cdot|_*)$, with coordinates in $\Dom D$, and put
$C_i=(\langle U_i,DX_l\rangle_H)_l$. Use the sum of the two
norms on the product. Write $I_m$ for the identity matrix and
$\mathcal L$ for distribution.

Use $G\sim\gamma_m$ and expectation $\E_G$ in that variable only.
For a smooth test $h(x,y)$ of Lipschitz constant at most one
with bounded derivatives of positive orders put
\begin{align*}
 P_t^G h(x,y)&=\E_G h(x,e^{-t}y+\sqrt{1-e^{-2t}}G),\\
 f(x,y)&=-\int_0^\infty (P_t^G h(x,y)-\E_G h(x,G))\,\dd t .
\end{align*}
The integral converges by coupling the Gaussian variables in
the two terms. We write $\partial_i$ for differentiation in
$y_i$ and $\partial_v^x$ for the directional derivative in $x$
along $v\in\R^d$.

\begin{lemma}\label{stein:bounds}
\begin{align*}
 \Delta_y f-y\cdot\nabla_y f&=h-\E_G h(\cdot,G),\\
 |\nabla_y f|&\le1,\qquad |\nabla_y^2 f|_{\rm HS}\le1,\qquad
 |\partial_v^x\partial_i f|\le\sqrt{\pi/2}\,|v|_* .
\end{align*}
\end{lemma}
\begin{proof}
Differentiate the Gaussian integral in $t$ and integrate by parts
in $G$ to obtain
$\partial_tP_t^G h=(\Delta_y-y\cdot\nabla_y)P_t^G h$.
Integration gives the equation. The gradient costs
$\int_0^\infty e^{-t}\dd t=1$. At $Y=e^{-t}y+\sqrt{1-e^{-2t}}G$
the Hessian of $P_t^G h$ has entries
\[
 \frac{e^{-2t}}{\sqrt{1-e^{-2t}}}\E_G[G_i\partial_j h(x,Y)] .
\]
The squared sum of the expectations is at most
$\E_G|\nabla_y h(x,Y)|^2\le1$ by Bessel's inequality. The
prefactor integrates to one. For a mixed derivative replace
$e^{-2t}$ by $e^{-t}$ and $\partial_j$ by $\partial_v^x$.
Indeed
\[
 |\partial_v^x\partial_i f|
 \le |v|_*\E_G|G_i|\int_0^\infty
         \frac{e^{-t}}{\sqrt{1-e^{-2t}}}\,\dd t
 =|v|_*\sqrt{2/\pi}\,\frac\pi2 .
\]
\end{proof}

\passage{sub:22-4-2}

\begin{theorem}\label{stein:matrix}
For every such representation of $F$,
\begin{align}
 W_1(\mathcal L(F),\gamma_m)
 &\le \E_\nu|\tau(F)-I_m|_{\rm HS},\label{stein:ordinary}\\
 W_1(\mathcal L(X,F),\mathcal L(X)\otimes\gamma_m)
 &\le \E_\nu|T-I_m|_{\rm HS}
   +\sqrt{\pi/2}\sum_i\E_\nu|C_i|_* .\label{stein:joint}
\end{align}
\end{theorem}
\begin{proof}
The gradient chain rule and transposition give
\[
 \E_\nu[F_i\partial_i f(X,F)]
 =\E_\nu\left[\sum_j T_{ij}\partial_{ji}f(X,F)
              +\partial^x_{C_i}\partial_i f(X,F)\right].
\]
Summing over $i$ and using Lemma~\ref{stein:bounds} gives
\begin{align*}
 \E_\nu h(X,F)-\E_\nu\E_G h(X,G)
  &=\E_\nu\sum_{i,j}(\mathbf1_{\{i=j\}}-T_{ij})
        \partial_{ji}f(X,F)\\
  &\quad-\E_\nu\sum_i\partial^x_{C_i}\partial_i f(X,F).
\end{align*}
The Hilbert--Schmidt inequality for the first sum and the
mixed derivative bound for the second give \eqref{stein:joint}.
For a test of $F$ alone the second sum vanishes and one can
replace $T$ by $\tau(F)$ in the first.
Convolving a general Lipschitz test with a smooth compactly
supported approximate identity preserves its Lipschitz constant
and gives uniform convergence. This proves both estimates.
\end{proof}

\begin{example}
Suppose $v\in H$, $\rho_v=\delta v\in\Dom D$ and
$\sigma_v^2=\E_\nu\rho_v^2>0$. With $F=\rho_v/\sigma_v$ and
$U=v/\sigma_v$, \eqref{stein:ordinary} yields
\[
 W_1(\mathcal L(F),\gamma_1)
 \le \sigma_v^{-2}\E_\nu|D_v\rho_v-\sigma_v^2|.
\]
The centering on the right is exact by duality.
\end{example}

\passage{sub:22-4-3}

Fix a set $J$ of $m$ distinct real unit Fourier modes in the
horizontal basis. Put $a=\alpha_\kappa$,
$Y_J^\kappa=(\rho_{e_j}/\sqrt a)_{j\in J}$ and
$Q(h)=(e^{\ii q_z(h)})_{z\in\T}$.
Regard $Q$ as a random element of $C(\T;\C)$ with the uniform
norm. On products use the sum of this norm and the Euclidean norm.

\begin{theorem}\label{stein:mixed}
For every fixed $J$ and all sufficiently small $\kappa>0$,
\[
 W_1\big(\mathcal L(Q,Y_J^\kappa),
             \mathcal L(Q)\otimes\gamma_m\big)
 \le C_J\sqrt\kappa .
\]
\end{theorem}
\begin{proof}
Take $U_i=e_i/\sqrt a$. The score gradients exist by
Section~\ref{sec:5-2}. Hence $T_{ij}=a^{-1}D_i\rho_{e_j}$.
For a finite set $J'$ depending only on $J$, Lemma~\ref{lim75:stein}
and Theorem~\ref{fd:response} give
\[
 \E_\nu|T-I_m|_{\rm HS}
 \le C_J a^{-1}\left(1+\sum_{l\in J'}\E_\nu|\rho_{e_l}|\right)
 \le C'_J a^{-1/2}.
\]
By Proposition~\ref{advm:grid} the real and imaginary parts of
each coordinate of $Q$ are in $\Dom D$. First observe $Q$ on a
finite mesh of labels. Use the maximum of
the planar norms on the mesh. By $D_i e^{\ii q_z}=
-\ii e^{\ii q_z}e_i(q_z)$ each $|C_i|_*$ is bounded by
$a^{-1/2}\|e_i\|_\infty$ independently of the mesh.
Apply \eqref{stein:joint} and interpolate the observations linearly
between successive labels in the plane. This interpolation has
operator norm one. As the mesh tends to zero the interpolants
converge uniformly for each welding and in mean by boundedness.
Use the triangle inequality on the two joint laws, then
$a\sim 2/\kappa$.
\end{proof}

Projection gives the same bound on the scores alone. The
comparison law retains the inverse welding at the current
$\kappa$. A comparison with the limiting automorphism also
requires a rate for this marginal.

\subsection{Conditional normal approximation on paths}\label{sec:22-5}
The state estimate used an additional observation through its
derivative. For an observation of the past we can condition
directly. The predictable representation in the full filtration
allows the past to end at a stopping time.

\passage{sub:22-5-1}
\label{stp:ch}

Fix $T>0$ and a stopping time $0\le\eta\le T$. In this subsection put
$\E_\eta=\E[\,\cdot\mid\mathcal F_\eta]$. In particular $\E_0$
denotes conditioning on the initial sigma-field. For an $m$-vector $F$
with components in $\Dom D^{\rm p}$ put
\[
 u_i=\Pi_{\rm pred}D^{\rm p}F_i,\qquad
 V_{ij}=\int_\eta^T\langle u_i(s),D_s^{\rm p}F_j\rangle_H\,\dd s .
\]
We use the separately closed time derivative throughout.
Write $I_m$ for the identity matrix of order $m$.
The matrix $V$ is integrable by Cauchy--Schwarz. We use regular
conditional laws of Euclidean random vectors given
$\mathcal F_\eta$, determined up to null sets by their values
on a countable generating algebra.

\begin{theorem}\label{stp:main}
If $\E_\eta F=0$, then almost surely
\begin{align}
 \E_\eta V_{ij}&=\E_\eta[F_i F_j],\\
 W_1(\mathcal L(F\mid\mathcal F_\eta),\gamma_m)
 &\le\E_\eta\left|
       \E[V\mid\mathcal F_\eta\vee\sigma(F)]-I_m\right|_{\rm HS}
 \le\E_\eta|V-I_m|_{\rm HS}.
\end{align}
\end{theorem}
\begin{proof}
By \eqref{pa6:CO} and stopping,
$F_i=\int_\eta^T\langle u_i(s),\dd W_s\rangle_H$.
For bounded $\mathcal F_\eta$-measurable $b$ the process
$b{\bf1}_{(\eta,T]}u_i$ is predictable and square integrable.
Transpose against $\varphi(F)$ using \eqref{pa6:duality} and
closure, for $\varphi$ smooth with bounded first derivatives.
The proof of Proposition~\ref{pa6:chain} applies to this time
graph by omitting the initial component in the approximation.
Only the test $\varphi(F)$ is differentiated. This gives
\[
 \E[b F_i\varphi(F)]=\sum_j\E[b V_{ij}\partial_j\varphi(F)] .
\]
Take $\varphi(y)=y_j$ for the first formula. For the second
take $\varphi=\partial_i f$ in Lemma~\ref{stein:bounds} with
no additional variable and use the defining property of
conditional expectation. In fact for a smooth Lipschitz test $h$
with Lipschitz constant at most one the resulting difference is
\[
 \E_\eta h(F)-\int h\,\dd\gamma_m
 =\E_\eta\sum_{i,j}
 \big(\mathbf1_{\{i=j\}}-\E[V_{ij}\mid\mathcal F_\eta\vee\sigma(F)]\big)
             \partial_{ji}f(F).
\]
Apply the Hessian bound. To obtain one exceptional set, use a
countable dense family of Lipschitz tests vanishing at zero for
local uniform convergence, smoothed at reciprocal integer scales.
Such a family exists by compactness on balls and a diagonal
argument. The conditional first moment is finite almost surely,
so truncation of the tails passes the estimates to all tests.
Conditional Jensen gives the final bound.
\end{proof}

\passage{sub:22-5-2}

Write $A_{ij}=\int_\eta^T\langle u_i,u_j\rangle_H\,\dd s$ and
define
\[
 d^2=\sum_i\int_\eta^T|D_s^{\rm p}F_i-u_i(s)|_H^2\,\dd s .
\]
\begin{corollary}\label{stp:criterion}
For conditionally centered $F$ as above,
\[
 W_1(\mathcal L(F\mid\mathcal F_\eta),\gamma_m)
 \le \E_\eta|A-I_m|_{\rm HS}
       +(\E_\eta|F|^2)^{1/2}(\E_\eta d^2)^{1/2}.
\]
\end{corollary}
\begin{proof}
By Cauchy--Schwarz and the conditional isometry,
\[
 |V-A|_{\rm HS}^2
 \le \sum_i\int_\eta^T|u_i(s)|_H^2\,\dd s\;d^2
 =(\operatorname{tr}A)d^2,\qquad
 \E_\eta\operatorname{tr} A=\E_\eta|F|^2.
\]
Apply Theorem~\ref{stp:main} and conditional Cauchy--Schwarz.
\end{proof}

Thus $A\to I_m$ in $L^1$ and $d\to0$ in $L^2$ imply convergence
of the conditional distances to zero in $L^1$. Indeed
$\E|F|^2=\E\operatorname{tr}A\to m$. For $\eta=0$, \eqref{pa6:var} gives
\[
 \E_0 d^2=\sum_i\left\{\E_0\|D^{\rm p}F_i\|_{[0,T]}^2
                                      -\operatorname{Var}_0 F_i\right\}.
\]

\passage{sub:22-5-3}

Let $f=(f_1,\ldots,f_m)$ be real cylinders and put
$C_{ij}=2\Gamma(f_i,f_j)(X_0)$. For $0<t<T/2$ let
$Y_t=t^{-1/2}(f(X_t)-\E_0 f(X_t))$. Denote by $\gamma_C$ the
centered Gaussian probability with covariance $C$, allowing
zero eigenvalues.

\begin{proposition}\label{stp:small}
\[
 \lim_{t\downarrow0}\E W_1\big(\mathcal L(Y_t\mid\mathcal F_0),\gamma_C\big)=0 .
\]
\end{proposition}
\begin{proof}
To treat a possibly singular $C$, add independent Gaussian
noise of variance $\epsilon^2$ in each coordinate. The next time
interval supplies this noise within the original path space.
Take $m$ distinct real Fourier basis vectors $e_i$ and put
\[
 Z_t^i=t^{-1/2}(W_{2t}(e_i)-W_t(e_i)).
\]
Then $Z_t$ has law $\gamma_m$ and is independent of $\mathcal F_t$. Over a common horizon and in $L^2(\Prob;\mathfrak H_T)$
one has
\begin{align*}
 D^{\rm p}Y_t^i&=t^{-1/2}\sqrt2\,{\bf1}_{(0,t]}Df_i(X_0)+o(1),\\
 D^{\rm p} Z_t^i&=t^{-1/2}{\bf1}_{(t,2t]}e_i+o(1).
\end{align*}
The first line follows by the transport convergence in the proof
of Theorem~\ref{pa6:ls}, the second by \eqref{ts:approx}. The
leading rows are predictable. In \eqref{ts:approx} we use
only the estimate on a single interval, with endpoints $t,2t$.
Multiply $Y_t+\epsilon Z_t$ by
$M=(C+\epsilon^2 I_m)^{-1/2}$. By \eqref{gross:module} the
derivative is multiplied by $M$ as well. The leading rows now
have identity Gram matrix. For fixed $\epsilon>0$ the errors
converge to zero in $L^2$ since $\|M\|\le1/\epsilon$.
Let $L$ be the matrix of normalized leading rows and $U$ the
matrix of predictable projections of the normalized derivatives,
with rows in $\mathfrak H_T$. Then $LL^*=I_m$. Projection contracts
the errors, so $\E\|U-L\|_{\rm HS}^2\to0$ and
\[
 \E|UU^*-I_m|_{\rm HS}
 \le(\E\|U-L\|_{\rm HS}^2)^{1/2}
       \big((\E\|U\|_{\rm HS}^2)^{1/2}+\sqrt m\big)\to0 .
\]
The component orthogonal to predictable processes also tends to
zero in $L^2$, since $L$ is predictable.
The preceding criterion applies. Undo $M$ conditionally,
using boundedness of $Df_i$ to bound $\|M^{-1}\|$ uniformly
for $\epsilon\le1$. Adding the independent normal vector and
changing $\gamma_C$ to $\gamma_{C+\epsilon^2 I_m}$ each cost at
most $\epsilon\sqrt m$ in mean. Let $\epsilon\downarrow0$.
\end{proof}

\passage{sub:22-5-4}

For cylinders we can also couple an increment to its Gaussian
approximation by freezing the gradient at the initial time. This
gives a rate and works at any bounded stopping time. Let
$\eta$ be a bounded stopping time and work on a horizon containing
$[0,\eta+1]$. Keep the vector $f$ of real cylinders. For $0<t\le1$
write
\[
 C_{\eta,ij}=2\Gamma(f_i,f_j)(X_\eta),\qquad
 Y_{\eta,t}=\frac{f(X_{\eta+t})-\E_\eta f(X_{\eta+t})}{\sqrt t}.
\]
Denote by $W_2$ the quadratic Wasserstein distance on $\R^m$, the
infimum of $(\E|Y-Z|^2)^{1/2}$ over couplings of the given laws.

\begin{lemma}\label{stp:mod}
For $F\in\cC$ and $0<s\le1$,
\[
 \E_\eta |DF(X_{\eta+s})-DF(X_\eta)|_H^2
       \le C_{F,\kappa}s\log(e/s).
\]
\end{lemma}
\begin{proof}
For a fixed label $z$, write $x_r=q_z(X_{\eta+r})$ and
let $d$ denote angular distance. The martingale in
\eqref{ito:mark} has unit bracket rate and the drift is bounded,
so $\E_\eta d(x_s,x_0)^2\le C_\kappa s$. By the Fourier series \eqref{fd:kernel},
\begin{align*}
 \E_\eta |k_{x_s}-k_{x_0}|_H^2
 &=4\sum_{n\ge2}\frac{\E_\eta[1-\cos(n(x_s-x_0))]}{d_n}\\
 &\le C_\kappa\sum_{n\ge2}\frac{\min(1,n^2s)}{n^3}
 \le C_\kappa' s\log(e/s).
\end{align*}
Split at $n=s^{-1/2}$. By change of variables in
\eqref{fd:stieltjes},
\[
 DJ_{a,b}(h)=\int_\T a(q_z(h))k_{q_z(h)}b'(z)\,\lambda(\dd z).
\]
The Lipschitz bound for $a$ and $|k_x|_H^2=1/2$ give the
assertion for $J_{a,b}$ by conditional Jensen and Fubini.
Indeed, one may test each bound against a bounded nonnegative
$\mathcal F_\eta$-measurable variable before integration in $z$.

For each such coordinate $J$, both $DJ$ and $LJ$ are bounded
by Sections~\ref{sec:1-1} and \ref{sec:2-4}. Thus \eqref{ito:state}
gives $\E_\eta|J(X_{\eta+s})-J(X_\eta)|^2\le C_J s$.
For $F=\varphi(J_1,\ldots,J_k)$ the first two derivatives of
$\varphi$ are bounded on the compact coordinate box. Writing
$\Delta_s$ for the increment from $\eta$ to $\eta+s$, we obtain
\[
 |\Delta_s DF|_H\le C_F\sum_{i=1}^k
          (|\Delta_s DJ_i|_H+|\Delta_s J_i|).
\]
Squaring and conditioning proves the bound.
\end{proof}

\begin{theorem}\label{stp:rate}
For every bounded stopping time $\eta$ and $0<t\le1$, almost surely,
\[
 W_2\big(\mathcal L(Y_{\eta,t}\mid\mathcal F_\eta),
          \gamma_{C_\eta}\big)
       \le C_{f,\kappa}\sqrt{t\log(e/t)} .
\]
\end{theorem}
\begin{proof}
Use the vector with entries
\[
 Z_{\eta,t}^i=\sqrt{2/t}\int_\eta^{\eta+t}
                 \langle Df_i(X_\eta),\dd W_s\rangle_H .
\]
Its conditional law is $\gamma_{C_\eta}$ by independence of
Brownian increments after $\eta$, first in finite projections and
then by the isometry. Subtracting these integrals in
\eqref{ito:state}, centering the drift conditionally and using
$\|Lf_i\|_\infty<\infty$ gives
\begin{align*}
 \E_\eta|Y_{\eta,t}-Z_{\eta,t}|^2
 &\le 2t\sum_i\|Lf_i\|_\infty^2\\
 &\quad+\frac4t\sum_i\int_0^t
       \E_\eta|Df_i(X_{\eta+s})-Df_i(X_\eta)|_H^2\,\dd s\\
 &\le C_{f,\kappa}\,t\log(e/t)
\end{align*}
by Lemma~\ref{stp:mod}. The conditional joint law is an admissible
coupling.
\end{proof}

For a single lifted mark the martingale term already has
conditionally Gaussian increments, and only the bounded drift
contributes an error. For two marks the off-diagonal bracket
also records their instantaneous separation. These two facts
will be used in Chapter~\ref{pt:VIII}.

\EndHeading{Notes and comments}
For iterated integrals of additive functionals see Deuschel,
Orenshtein and Perkowski \cite{lim66:DOP}. In
Theorem~\ref{lim66:lift} the two types of integrals have
different behavior under time reversal. Their mixed terms
give the antisymmetric correction. For the functional law of
the iterated logarithm see Strassen \cite{lim68:S} and, in the
reversible case, Wu \cite{lim68:Wu}.

The variational formula for occupation measures belongs to the
theory of Donsker and Varadhan \cite{lim:DV}. For short times,
Ren and Zhang \cite{lim74:RZ} study Brownian motion on the
diffeomorphism group of the circle. The connection between
intrinsic distance and small-time probabilities for symmetric
semigroups is treated by Hino and Ram\'irez \cite{lim74:HR}.

For the relation between welding and Loewner energy see Viklund
and Wang \cite{lim75:VW}. The distinction between the normalized
and the original laws in Theorem~\ref{lim75:shape} concerns the
upper bound on noncompact closed sets. For normal approximation
by integration by parts on Wiener space see Nourdin, Peccati and
R\'eveillac \cite{stein:NPR}.
\chapter{Statistical inference and numerical methods}\label{pt:VIII}

How much information about the welding law is contained in the
motion of two inverse marks? On a fixed interval the quadratic
variation of their gap determines the speed of the clock. To
estimate the welding parameter we shall use a long record of
the same gap. A change of probability used in comparing the laws
also gives a one-dimensional diffusion whose transition probabilities
can be calculated. For this diffusion we shall compare a simulation
with a numerical solution of the backward equation.

\section{Estimation of the clock speed}\label{ch:23}

A change of coordinate makes the instantaneous variance of the
gap constant. If both angles are observed, their common motion
supplies a second estimate of the same parameter. We first
describe the laws on continuous paths and then consider the
errors due to discrete observation.

\subsection{Two experiments on a fixed interval}\label{sec:23-1}
Consider the record of the pair of marks and the record of their
oriented gap alone. For each record we compare the laws obtained
by varying one of the parameters and keeping the other fixed.

\passage{sub:23-1-1}
\label{app:59}

Fix two distinct labels $z_1,z_2\in\T$ and put $z=(z_1,z_2)$. Let $X$ be the stationary
response diffusion of Section~\ref{sec:2-5} with welding parameter
$0<\kappa\le4$. In this chapter $\vartheta>0$ denotes the speed of the
clock. We write normalized angular length as $\dd x/(2\pi)$.
At time $t$ observe
\[
 Y_t=Q_z(X_{\vartheta t}),\qquad
 Q_z(f)=(f^{-1}(z_1),f^{-1}(z_2)).
\]
Write $\Theta^i$ for the continuous lift of $Y^i$ starting in
$[0,2\pi)$. The oriented gap, its fraction of the circle and its
energy coordinate are
\begin{equation}\label{app:marks}
 U_t=(\Theta_t^2-\Theta_t^1)\bmod 2\pi\in(0,2\pi),\qquad
 R_t=\frac{U_t}{2\pi},\qquad Z_t=s(U_t).
\end{equation}
In this formula $s$ is the energy coordinate of Section~\ref{sec:11-1}.
In terms of the evaluation kernel $K$ of \eqref{col:kernel},
\begin{equation}\label{app:s}
 \rho(u)=2K(u),\qquad a(u)=1-\rho(u),\qquad
 s(u)=\int_\pi^u\frac{\dd v}{\sqrt{a(v)}} .
\end{equation}
By \eqref{col:intrinsic}, $s$ maps $(0,2\pi)$ increasingly onto $\R$.

Write $\Prob_{\kappa,\vartheta}$ for the observation law on
continuous paths in the chamber $\Omega_z$ and $\E_{\kappa,\vartheta}$
for expectation. For fixed $T>0$, denote the laws of $(Y_t)_{0\le t\le T}$
and $(R_t)_{0\le t\le T}$ by $P^T_{\kappa,\vartheta}$ and
$P^{T,R}_{\kappa,\vartheta}$, respectively. We compare laws on
the common uncompleted path sigma-fields.

For stochastic integration, $(\mathcal Y_t)$ and $(\mathcal F_t^R)$
denote the usual augmentations of the filtrations generated by
$Y$ and $R$ on $[0,T]$, using only null sets of the corresponding
records through $T$. Put $b=\kappa/4$ and write $\mu_b$ for the
law of $R_0$.

We first remove the observation drift to compare the laws given
the starting positions. We can then read the speed from the quadratic variation of
$Z$ and identify $\mu_b$ by its behavior near the endpoints.

\passage{sub:23-1-2}

For $y\in\Omega_z$ put $G(y)_{ij}=K(y_i-y_j)$ and let
$S(y)=(2G(y))^{1/2}$ be the positive square root. In particular
\[
 S(Y_t)^2=
 \begin{pmatrix}1&\rho(U_t)\\ \rho(U_t)&1\end{pmatrix},
 \qquad |\rho(U_t)|<1 .
\]
Denote the angular drift of mark $i$ at time $\vartheta t$
in \eqref{ito:mark} by $b^i_{\vartheta t}$. Let $\widehat b_t^i$ be
its projection onto the $\mathcal Y$-predictable sigma-field for
$\dd t$ times the stationary path probability, before multiplication
by the speed. Write $\widehat b_t=(\widehat b_t^1,\widehat b_t^2)^\top$.
The rescaled innovations $I$ of Theorem~\ref{in:filter} give
\begin{equation}\label{app:obsP}
 \dd\Theta_t=\vartheta\widehat b_t\,\dd t+
               \sqrt\vartheta S(Y_t)\,\dd I_t .
\end{equation}
In this equation $\widehat b_t$ may depend on the entire observed
past. In particular it cannot in general be replaced by the drift
conditioned on the current pair in Section~\ref{sec:10-4}.
Put $I^\pm=(I^2\pm I^1)/\sqrt2$ and define, for $w\in\R$,
\begin{equation}\label{app:energy}
 h(w)=-\frac{a'(u)}{2\sqrt{a(u)}},\qquad u=s^{-1}(w).
\end{equation}

\begin{proposition}\label{app:semimart}
In the filtration $(\mathcal Y_t)$ under $\Prob_{\kappa,\vartheta}$,
\begin{align}
 \dd U_t&=\vartheta(\widehat b_t^2-\widehat b_t^1)\,\dd t
          +\sqrt{2\vartheta a(U_t)}\,\dd I_t^- ,
          \label{app:gapP}\\
 \dd Z_t&=\vartheta\left(
    \frac{\widehat b_t^2-\widehat b_t^1}{\sqrt{a(U_t)}}+h(Z_t)
                  \right)\dd t+\sqrt{2\vartheta}\,\dd I_t^- .
                  \label{app:ZP}
\end{align}
There is a probability $\mathbb Q\sim P^T_{\kappa,\vartheta}$
with the same initial distribution under which, for a Brownian
pair $J$ and $B=(J^2-J^1)/\sqrt2$,
\begin{align}
 \dd\Theta_t&=\sqrt\vartheta S(Y_t)\,\dd J_t,\label{app:obsQ}\\
 \dd U_t&=\sqrt{2\vartheta a(U_t)}\,\dd B_t,\qquad
 \dd Z_t=\vartheta h(Z_t)\,\dd t+\sqrt{2\vartheta}\,\dd B_t .
 \label{app:gapQ}
\end{align}
\end{proposition}
\begin{proof}
The continuous function $\Theta^2-\Theta^1-U$ takes values in
$2\pi\Z$ and hence is constant. The vector
$(-1,1)^\top/\sqrt2$ is an eigenvector of $S$ with eigenvalue
$\sqrt a$. Thus \eqref{app:obsP} gives \eqref{app:gapP}. Since
$s''=-a'/(2a^{3/2})$ and $\dd[U]_t=2\vartheta a(U_t)\,\dd t$,
It\^o's formula gives \eqref{app:ZP} up
to exit from each compact subinterval of $(0,2\pi)$. Almost surely
the range of $U$ up to $T$ is contained in such a subinterval.

For $\xi_t=\sqrt\vartheta S(Y_t)^{-1}\widehat b_t$, use the density
\begin{equation}\label{app:dQ}
 \frac{\dd\mathbb Q}{\dd P^T_{\kappa,\vartheta}}
 =\exp\left(-\int_0^T\xi_t^\top\dd I_t
             -\frac12\int_0^T|\xi_t|^2\dd t\right).
\end{equation}
This is \eqref{in:exp} with zero reference drift on $[0,\vartheta T]$
under deterministic rescaling. Lemma~\ref{in:equiv} gives conditional
mean one given $Y_0$ and strict positivity. Under $\mathbb Q$,
$J_t=I_t+\int_0^t\xi_r\,\dd r$ is Brownian. Substitution and
the preceding calculation give \eqref{app:obsQ}--\eqref{app:gapQ}.
\end{proof}

The statistic $R$ alone determines $Z$. In its own filtration under
the stationary law the compensator of $U$ uses the projection of
$\vartheta(\widehat b^2-\widehat b^1)$ onto the $\mathcal F^R$-predictable
sigma-field. Indeed, testing increments against events in
$\mathcal F^R_s$ gives a martingale after subtraction of the projected
drift. Its quadratic variation is unchanged. Under $\mathbb Q$,
the gap record recovers the Brownian motion by
\[
 B_t=\int_0^t\frac{\dd U_r}{\sqrt{2\vartheta a(U_r)}}
 =\frac{Z_t-Z_0-\vartheta\int_0^t h(Z_r)\,\dd r}{\sqrt{2\vartheta}} .
\]

\passage{sub:23-1-3}

Write $F_b(r)=\mu_b([0,r]\cup[1-r,1])$ for $0<r<1/2$. Theorem~\ref{tail:main}
and, at criticality, \eqref{crit:tails} give
\begin{equation}\label{app:Db}
 \lim_{r\downarrow0}\frac{\log F_b(r)}{\log r}=D_b,
 \qquad
 D_b=
 \begin{cases}
  1-2b,&0<b\le1/3,\\
  (1-b)^2/(4b),&1/3<b\le1.
 \end{cases}
\end{equation}
On the second interval $D'_b=(1-b^{-2})/4<0$ for $b<1$.
The values of the two expressions at $1/3$ agree. Thus $b\mapsto\mu_b$
is one-to-one, including at $b=1$.

\Needspace{8\baselineskip}
\begin{theorem}\label{app:experiment}
For each $T>0$, both $P=P^T$ and $P=P^{T,R}$ satisfy
\[
 \begin{aligned}
 P_{\kappa,\vartheta}&\sim P_{\kappa',\vartheta'}
                         &&\text{if }\vartheta=\vartheta',\\
 P_{\kappa,\vartheta}&\perp P_{\kappa',\vartheta'}
                         &&\text{if }\vartheta\ne\vartheta',\\
 P_{\kappa,\vartheta}&=P_{\kappa',\vartheta'}
                         &&\Longleftrightarrow\quad
                         (\kappa,\vartheta)=(\kappa',\vartheta').
 \end{aligned}
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{an:main} the initial laws of $Y$ for any two values
of $\kappa$ have strictly positive densities on $\Omega_z$.
Lemma~\ref{in:nohit} gives a common transition law for
\eqref{app:obsQ} at each fixed $\vartheta$. In particular the
reference path laws are mixtures of the same kernel with equivalent
initial laws. Their equivalence passes to the original pair laws
by \eqref{app:dQ} and to the gap laws by taking images.

The speed can be read from the gap path itself. For a path $Z$
put
\[
 V_m=\frac{1}{2T}\sum_{j=1}^{2^m}
        (Z_{jT/2^m}-Z_{(j-1)T/2^m})^2.
\]
By \eqref{app:ZP}, $Z-Z_0=\sqrt{2\vartheta}\, I^-+A$ with $A$
continuous of finite variation on $[0,T]$. The Brownian contribution
to $V_m$ has mean $\vartheta$ and variance $2\vartheta^2 2^{-m}$, so it
converges almost surely by Chebyshev's inequality and Borel--Cantelli.
With $\Delta_j$ denoting dyadic increments and
$\operatorname{Var}_{[0,T]}$ denoting total variation,
\begin{align*}
 \sum_j|\Delta_j A|^2
 &\le\max_j|\Delta_j A|\,\operatorname{Var}_{[0,T]}(A)
 \longrightarrow0,\\
 \bigg|\sum_j\Delta_j A\,\Delta_j I^-\bigg|^2
 &\le\sum_j|\Delta_j A|^2\sum_j|\Delta_j I^-|^2\longrightarrow0 .
\end{align*}
Thus the event $\{\lim_m V_m=\vartheta\}$ separates different speeds already on
the path space of $R$. Equality of laws now forces equal speeds
and, by \eqref{app:Db}, equal welding parameters.
\end{proof}

\passage{sub:23-1-4}

Let $\kappa_0\ne\kappa_1$ and fix $\vartheta$. Write $P_i$ for the
pair law at $\kappa_i$, $p_i$ for its initial density and
$\mathbb Q_i$ for its reference law. Denote the innovations and
integrands in \eqref{app:dQ} under $P_i$ by $I^{(i)},\xi^{(i)}$.
All four laws are equivalent. Thus we may use the same completed
filtration and regard both integrands as predictable functions of
the observation. Put $e=\xi^{(1)}-\xi^{(0)}$ and denote the density
of $P_1$ relative to $P_0$ on $\mathcal Y_t$ by $L_t$.

\begin{proposition}\label{app:likelihood}
For $0\le t\le T$,
\[
 L_t=\frac{p_1(Y_0)}{p_0(Y_0)}
 \exp\left(\int_0^t e_r^\top\dd I_r^{(0)}
                   -\frac12\int_0^t|e_r|^2\dd r\right).
\]
The corresponding likelihood for the gap record is
\[
 \frac{\dd(P_1|_{\mathcal F^R_t})}{\dd(P_0|_{\mathcal F^R_t})}
 =\E_{P_0}[L_t\mid\mathcal F^R_t].
\]
\end{proposition}
\begin{proof}
The reference laws have the same conditional dynamics given $Y_0$,
so their density ratio is $p_1(Y_0)/p_0(Y_0)$. On the common
observation space the process
\[
 J_t=\vartheta^{-1/2}\int_0^tS(Y_r)^{-1}\dd\Theta_r
     =I_t^{(i)}+\int_0^t\xi_r^{(i)}\dd r
\]
is the same for both choices of $i$. Indeed stopped sums on
compact subsets converge in probability under equivalent laws to
the same integral. By \eqref{app:dQ}, on $\mathcal Y_t$,
\[
 \log\frac{\dd P_i}{\dd\mathbb Q_i}
 =\int_0^t(\xi_r^{(i)})^\top\dd J_r
            -\frac12\int_0^t|\xi_r^{(i)}|^2\dd r .
\]
Predictable step approximation after localization gives the same
interpretation of these integrals under any of the four laws.
Subtract, add the initial log density ratio and substitute
$\dd J_r=\dd I_r^{(0)}+\xi_r^{(0)}\dd r$. Restriction to
$\mathcal F^R_t$ gives the conditional formula.
\end{proof}

Even the full pair record leaves a positive probability of error
in distinguishing the two parameters.
Let $0<d<|\kappa_1-\kappa_0|/2$.

\begin{corollary}\label{app:twopoint}
Every $\mathcal Y_T$-measurable estimator $\widetilde\kappa$ satisfies
\begin{equation}\label{app:testing}
 \max_{i=0,1}P_i\{|\widetilde\kappa-\kappa_i|\ge d\}
 \ \ge\ \tfrac12\E_{P_0}\min(1,L_T)>0.
\end{equation}
\end{corollary}
\begin{proof}
Write $A_i=\{|\widetilde\kappa-\kappa_i|\ge d\}$. The two open intervals of radius $d$ around the parameters are
disjoint. Thus $A_0\cup A_1$ is the whole sample space and
\[
 P_0(A_0)+P_1(A_1)
 =\E_{P_0}[\mathbf1_{A_0}+L_T\mathbf1_{A_1}]
 \ge\E_{P_0}\min(1,L_T)>0.
\]
\end{proof}
The right side of \eqref{app:testing} is independent of the
sampling grid. Thus no sequence of estimators on a fixed interval
can be consistent at both parameter values. For the speed we
now quantify the accuracy of the quadratic variation estimate.

\subsection{High-frequency estimation of the clock speed}\label{sec:23-2}
Fix $T>0$. We observe the marks without measurement error at
$t_j=j\Delta$, $0\le j\le n$, with $\Delta=T/n$. For a process
$V$ write $\Delta_j V=V_{t_j}-V_{t_{j-1}}$.

\passage{sub:23-2-1}
\label{app:60}

Motivated by $[Z]_T=2\vartheta T$, define the gap statistic by
\begin{equation}\label{app:gapstat}
 \widehat\vartheta_n=\frac1{2T}\sum_{j=1}^n(\Delta_j Z)^2 .
\end{equation}
For the pair record we also use the mean of the lifted angles.
Its instantaneous variance can be computed from the observed gap.

Let $\overline\Theta_t=(\Theta_t^1+\Theta_t^2)/2$ and put
$\omega_+(u)=\sqrt{(1+\rho(u))/2}$. This function is strictly positive
on the closed interval $[0,2\pi]$ by positivity of $G$ in the
interior and $\rho(0)=\rho(2\pi)=1$. The eigenvector
$(1,1)^\top/\sqrt2$ in \eqref{app:obsP} yields
\begin{equation}\label{app:center}
 \dd \overline\Theta_t=\tfrac{\vartheta}{2}(\widehat b_t^1+\widehat b_t^2)\,\dd t+
                \sqrt{\vartheta}\,\omega_+(U_t)\,\dd I_t^+ .
\end{equation}
For the discrete record use the principal angular differences
$d_{j,i}\in(-\pi,\pi]$ of $Y^i_{t_j}$ and $Y^i_{t_{j-1}}$.
Put $d_j=(d_{j,1}+d_{j,2})/2$ and define
\begin{equation}\label{app:paired}
 \widehat\vartheta_n^+=\frac1T\sum_{j=1}^n
             \frac{d_j^2}{\omega_+(U_{t_{j-1}})^2},\qquad
 \widehat\vartheta_n^{\rm pair}
          =\tfrac12(\widehat\vartheta_n+\widehat\vartheta_n^+).
\end{equation}
Uniform continuity of both lifts on $[0,T]$ gives
$d_j=\Delta_j\overline\Theta$ for all $j$ eventually, almost surely.
Write $I_2$ for the two-dimensional identity matrix.

The two sources of approximation error are the drift and the use
of the gap at the left endpoint in \eqref{app:paired}. We estimate
them separately. For the general theory of observations on a grid
see \cite{app:JP}.

\passage{sub:23-2-2}

Work in a filtered probability space with the usual conditions and
filtration $(\mathcal F_t)$. In this subsection $C$ denotes finite
constants independent of $n$. Let $W$ be a real Brownian motion
in this filtration and let $M=\int_0^\cdot f_r\,\dd W_r$ with
bounded predictable $f$. Take $V_t=\int_0^t p_r\,\dd r$ with bounded
predictable $p$ and let $w_j$ be uniformly bounded,
$\mathcal F_{t_{j-1}}$-measurable weights.

\begin{lemma}\label{app:drift}
As $n\to\infty$,
\[
 \sqrt n\sum_jw_j\{(\Delta_j(M+V))^2-(\Delta_j M)^2\}
       \longrightarrow0\quad\text{in }L^1 .
\]
\end{lemma}
\begin{proof}
The contribution of squared drift increments is bounded by
$C\sqrt n\,T\Delta\|p\|_\infty^2\to0$. For the mixed term first
take a bounded
predictable step process $p'$ with finitely many deterministic
breakpoints and put $V'_t=\int_0^t p'_r\,\dd r$. Except on the
finitely many intervals containing an interior breakpoint,
$\Delta_j V'$ is known at $t_{j-1}$. Orthogonality of the
martingale increments on those regular intervals gives
\[
 \E\left|\sqrt n\sum_{j\ {\rm regular}}w_j
          \Delta_jV'\,\Delta_jM\right|^2
 \le C n\Delta^2\|p'\|_\infty^2\E [M]_T\longrightarrow0.
\]
Each remaining summand, including $\sqrt n$, has norm at most
$C\sqrt n\Delta^{3/2}\|p'\|_\infty$ in $L^1$. Finally
\[
 \sqrt n\,\E\sum_j |\Delta_j(V-V')\,\Delta_j M|
 \le \left(T\E\int_0^T |p_r-p'_r|^2\dd r\right)^{1/2}
      (\E [M]_T)^{1/2}.
\]
Predictable step processes are dense in the displayed norm.
\end{proof}

For the next estimate suppose $f$ is continuous with
$0<c_0\le f\le c_1$ and
$\dd f_t=l_t\dd t+g_t\cdot\dd W'_t$ for a Brownian vector $W'$
in the same filtration and bounded predictable coefficients
$l,g$. The vector $W'$ may be correlated with $W$. Put
$f_j^*=f_{t_{j-1}}$.

\begin{lemma}\label{app:freeze}
\[
 \left\|\sum_j\left\{
    \frac{(\Delta_jM)^2}{(f_j^*)^2}-(\Delta_j W)^2
                      \right\}\right\|_2\le C\Delta .
\]
\end{lemma}
\begin{proof}
For $t_{j-1}\le r<t_j$ write $r_*=t_{j-1}$ and
$\delta_r V=V_r-V_{r_*}$. It\^o's formula gives the sum as
\[
 \int_0^T \frac{\delta_r(f^2)}{f_{r_*}^2}\,\dd r
 +2\int_0^T
 \frac{ f_r\delta_r M-f_{r_*}^2\delta_r W}{f_{r_*}^2}\,\dd W_r .
\]
For the first integral use
\[
 \int_{t_{j-1}}^{t_j}\frac{\delta_r(f^2)}{(f_j^*)^2}\,\dd r
   =\int_{t_{j-1}}^{t_j}\frac{t_j-r}{(f_j^*)^2}\,\dd(f_r^2).
\]
After summation the drift and martingale terms have $L^2$ norms
at most $C\Delta$ by boundedness and the isometry.
For the second use
\[
 f_r\delta_r M-f_{r_*}^2\delta_r W
 = f_r\int_{r_*}^r(f_s-f_{r_*})\,\dd W_s
      + f_{r_*}(\delta_r f)(\delta_r W).
\]
The first term has second moment at most
$C\int_{r_*}^r(s-r_*)\dd s$ by the isometry.
The fourth moments of $\delta_r f$ and $\delta_r W$ are bounded
by $C(r-r_*)^2$ by the martingale moment inequality. Cauchy--Schwarz
and another application of the isometry give a squared norm at most
$C\sum_j\int_{t_{j-1}}^{t_j}(r-t_{j-1})^2\dd r\le C\Delta^2$.
\end{proof}

\passage{sub:23-2-3}

\begin{theorem}\label{app:clt}
For fixed $T>0$, under either $\Prob_{\kappa,\vartheta}$ or $\mathbb Q$, as $n\to\infty$,
\begin{align}
 \sqrt n\begin{pmatrix}\widehat\vartheta_n-\vartheta\\
                       \widehat\vartheta_n^+-\vartheta\end{pmatrix}
 &\ \xrightarrow{\ \mathrm{law}\ }\ N(0,2\vartheta^2 I_2),\label{app:jointclt}\\
 \sqrt n(\widehat\vartheta_n^{\rm pair}-\vartheta)
 &\ \xrightarrow{\ \mathrm{law}\ }\ N(0,\vartheta^2).
 \label{app:pairclt}
\end{align}
\end{theorem}
\begin{proof}
Fix $0<\epsilon<\pi$ and let $E_\epsilon$ be the event that $U$
stays in $(\epsilon,2\pi-\epsilon)$ up to $T$. To work on a
deterministic interval, truncate the drift of $Z$ outside this
range and extend $\omega_+$ smoothly and positively from the
closed subinterval, making it constant near the endpoints. Use
this extension in \eqref{app:center} and in the denominator of
\eqref{app:paired}, and use increments of the modified mean lift
in its numerator. By \eqref{app:gapP} and It\^o's formula the
extended coefficient evaluated at $U$ has bounded drift and
diffusion coefficients. On $E_\epsilon$ the modified statistics
agree almost surely with the originals for all sufficiently large
$n$. Since the paths stay in the open chamber,
$\Prob_{\kappa,\vartheta}(E_\epsilon)\uparrow1$ and
$\mathbb Q(E_\epsilon)\uparrow1$ as $\epsilon\downarrow0$.

Apply Lemma~\ref{app:drift} to $Z/\sqrt2$ and to $\overline\Theta$, and
Lemma~\ref{app:freeze} to the martingale part of $\overline\Theta/\sqrt\vartheta$.
The freezing error after multiplication by $\sqrt n$ is
$O_{L^2}(\sqrt n\,\Delta)=o(1)$ at fixed $\epsilon$.
Let $n\to\infty$ and then $\epsilon\downarrow0$. With
$\xi_j^\pm=\Delta_j I^\pm/\sqrt\Delta$ this gives
\[
 \sqrt n\begin{pmatrix}\widehat\vartheta_n-\vartheta\\
                         \widehat\vartheta_n^+-\vartheta\end{pmatrix}
 =\frac{\vartheta}{\sqrt n}\sum_{j=1}^n
   \begin{pmatrix}(\xi_j^-)^2-1\\ (\xi_j^+)^2-1\end{pmatrix}
   +o_{\Prob_{\kappa,\vartheta}}(1).
\]
Indeed, if $D_n$ denotes the difference of the two sides
before the remainder, the estimates at fixed $\epsilon$ give
\[
 \limsup_{n\to\infty}\Prob_{\kappa,\vartheta}(|D_n|>\delta)
 \le \Prob_{\kappa,\vartheta}(E_\epsilon^c)
 \quad(\delta>0).
\]
The vectors $(\xi_j^-,\xi_j^+)$ in each row are independent standard
normal pairs. The centered vectors of squares have covariance
$2 I_2$. The central limit theorem gives \eqref{app:jointclt},
and averaging gives \eqref{app:pairclt}. Under $\mathbb Q$ repeat
the proof using the two orthogonal projections of $J$.
\end{proof}

Write $\widetilde\vartheta_n$ for either the gap or the pair estimator
and put $v=2$ or $1$, respectively. Let $q$ be the $1-\alpha/2$
quantile of $N(0,1)$ for $0<\alpha<1$. For $n>vq^2$ define
\[
 C_n=\left[
 \frac{\widetilde\vartheta_n}{1+q\sqrt{v/n}},
 \frac{\widetilde\vartheta_n}{1-q\sqrt{v/n}}\right].
\]
By Theorem~\ref{app:clt},
\[
 \Prob_{\kappa,\vartheta}(\vartheta\in C_n)
 =\Prob_{\kappa,\vartheta}\left\{
      \frac{\sqrt n\,|\widetilde\vartheta_n-\vartheta|}
           {\vartheta\sqrt v}\le q\right\}\longrightarrow 1-\alpha .
\]
For any fixed real weight $w$, the estimator
$w\widehat\vartheta_n+(1-w)\widehat\vartheta_n^+$ has asymptotic
variance at scale $\sqrt n$ equal to
\[
 2\vartheta^2\{w^2+(1-w)^2\}
     =\vartheta^2+4\vartheta^2(w-1/2)^2 .
\]
Thus among these fixed linear combinations the pair estimator
has the smallest asymptotic variance, half that of the gap
estimator. The gain comes from the second Brownian coordinate.

\passage{sub:23-2-4}

The preceding limits assume exact measurements. To assess their
sensitivity to error, suppose the recorded energy coordinates are
$Z_{t_i}+\epsilon_n e_i$ with deterministic $\epsilon_n\ge0$.
Here $e_i$, $0\le i\le n$, are independent and identically
distributed with a common law for all $n$, independent of the
observations, with mean zero, variance one and finite fourth
moment. In this paragraph $\Prob,\E$ refer to the joint law of the record and
the errors. Let $\widehat\vartheta_n^e$
denote \eqref{app:gapstat} applied to this record. The model
specifies errors after the change of coordinate $s$.

\begin{proposition}\label{app:noisy}
If $n^{3/4}\epsilon_n\to c<\infty$, then
\[
 \sqrt n(\widehat\vartheta_n^e-\vartheta)
       \xrightarrow{\ \mathrm{law}\ }N(c^2/T,2\vartheta^2).
\]
If $n\epsilon_n^2\to d<\infty$, then
\[
 \widehat\vartheta_n^e\longrightarrow\vartheta+d/T
          \quad\text{in probability}.
\]
\end{proposition}
\begin{proof}
Set $a_i=\Delta_i Z$, $b_i=e_i-e_{i-1}$. Expanding gives
\[
 T(\widehat\vartheta_n^e-\widehat\vartheta_n)
 =\epsilon_n\sum_{i=1}^n a_i b_i+
          \tfrac12\epsilon_n^2\sum_{i=1}^n b_i^2.
\]
Conditionally on the observations the first sum has mean zero
and variance $2\sum_i a_i^2-2\sum_{i<n}a_i a_{i+1}
\le4\sum_i a_i^2$. The right side is bounded in probability by Theorem~\ref{app:clt},
so the sum is bounded in probability. In detail, writing
$Q_n=\sum_i a_i^2$, conditional Chebyshev gives
\[
 \Prob\left\{\left|\sum_i a_i b_i\right|>K\right\}
 \le\Prob\{Q_n>L\}+4L/K^2\qquad(K,L>0).
\]
Since $\E b_i^2=2$ and $b_i,b_j$ are independent for $|i-j|>1$, the variance of
$\sum_i b_i^2$ is $O(n)$ by the fourth moment assumption. Consequently
\[
 T(\widehat\vartheta_n^e-\widehat\vartheta_n)
 = n\epsilon_n^2+O_{\Prob}(\epsilon_n+\sqrt n\epsilon_n^2)
\]
under the joint law. If $n^{3/4}\epsilon_n\to c$, multiplication
by $\sqrt n$ leaves $c^2+o_{\Prob}(1)$ on the right. If
$n\epsilon_n^2\to d$, the unscaled right side is $d+o_{\Prob}(1)$.
Apply Theorem~\ref{app:clt}.
\end{proof}
\section{Estimation of the welding parameter}\label{unit:8.2}

The first moment of the gap fraction is known once the two
labels are specified. To distinguish the stationary laws we shall
use the higher moments. We first treat their theoretical values
as known and then replace them by simulated moments.

\subsection{Estimation from a long record}\label{sec:23-3}
Let the length of the record tend to infinity.
Equation \eqref{app:Db} identifies the parameter from the fraction
of gaps near the endpoints, in the limit as the neighborhoods
shrink. We can avoid choosing their widths by estimating the
moments of the entire gap law.

\passage{sub:23-3-1}
\label{app:61}

All observations in this subsection have the stationary law
$\Prob_{\kappa,\vartheta}$ with $b=\kappa/4$ and $\vartheta>0$.
Fix $0<b_-<b_+\le1$ with $b\in I_*=[b_-,b_+]$. For a candidate
$u\in I_*$ write $\mu_u$ for the law of $R_0$ at $\kappa=4u$. Define
\[
 m_j(u)=\int_0^1 x^j\,\mu_u(\dd x),\qquad j\ge1.
\]
One moment is known before sampling. Write $\nu_{4u}$ for the
welding law and $|I|$ for the angular length of the oriented arc
$I$ from $z_1$ to $z_2$. Rotational invariance gives
\[
 m_1(u)=\int_0^{2\pi}\nu_{4u}\{f:f(x)\in I\}\,\frac{\dd x}{2\pi}
       =\frac{|I|}{2\pi}.
\]
Thus the first moment carries no information about $u$. The
higher moments together distinguish the laws, since polynomials
are dense in $C([0,1])$.

We consider either a continuous record of length $T$ or $n$
observations spaced by $\Delta=T/n$. Denote the empirical moments
in the two cases by the same symbol,
\begin{equation}\label{app:emp}
 \widehat m_j=
 \frac1T\int_0^T R_t^j\,\dd t
 \qquad\text{or}\qquad
 \widehat m_j=\frac1n\sum_{i=1}^n R_{i\Delta}^j .
\end{equation}
Let $\Lambda_T$ be a deterministic finite nonempty subset of $I_*$ with
$\eta_T=\sup_{u\in I_*}\min_{v\in \Lambda_T}|u-v|\to0$ and let the integer
$J_T\to\infty$. Denote the minimum distance criterion by $L_T(u)$, and choose the smallest minimizer,
\begin{equation}\label{app:criterion}
 L_T(u)=\sum_{j=1}^{J_T}2^{-j}\big(\widehat m_j-m_j(u)\big)^2,
 \qquad
 \widehat b_T=\min\operatorname*{arg\,min}_{u\in \Lambda_T} L_T(u),
 \qquad \widehat\kappa_T=4\widehat b_T .
\end{equation}
The finite grid and the tie rule give a measurable estimator.
For the discrete record we require $n\to\infty$ and
$T=n\Delta\to\infty$. In particular the sampling interval
$\Delta$ may stay fixed.

The omitted terms of the loss sum to at most $2^{-J_T}$.
We next show that each of the retained terms depends continuously
on the candidate parameter.

\passage{sub:23-3-2}

To compare the gap laws at nearby parameters, construct them
using the same two fields and phase. On an auxiliary probability
space take two independent real
centered Gaussian fields $F_1,F_2$ on $\T$, of covariance
$-2\log|e^{\ii x}-e^{\ii y}|$, and an independent uniform
$V$ on $\R/\Z$. Write $\Prob_*,\E_*$ for probability and expectation on this space.
For $i=1,2$, let $M_{i,u}$ be the chaos of $F_i$ with multiplier
$\sqrt u$ relative to $\dd x/(2\pi)$, using the critical measure
at $u=1$. Write
\[
 T_{i,u}=M_{i,u}(\T),\qquad
 C_{i,u}(x)=M_{i,u}([0,x])/T_{i,u}\pmod 1 .
\]
The measures are nonatomic with full support and these maps
are increasing circle homeomorphisms. For $l=1,2$ put
\[
 x_l(u)=C_{1,u}^{-1}(V+C_{2,u}(z_l)),\qquad
 H_u=\frac{(x_2(u)-x_1(u))\bmod 2\pi}{2\pi},\qquad
 W_u=\left(\frac{T_{1,u}}{T_{2,u}}\right)^{(1-u)/u}.
\]
In particular $W_1=1$. By \eqref{ph:phase},
Theorem~\ref{ph:main} and \eqref{tail:untilt}, for bounded
measurable $\phi$,
\begin{equation}\label{app:dictionary}
 \int\phi\,\dd\mu_u
     =\frac{\E_*[W_u\phi(H_u)]}{\E_* W_u}.
\end{equation}
The ratio uses the source mass in the numerator. Its exponent
comes from removing the change of law in Section~\ref{sec:8-3}.

\begin{lemma}\label{app:continuous}
The map $u\mapsto\mu_u$ is continuous from $I_*$ into the
space of probability measures on $[0,1]$ with the weak topology.
Moreover, for $1<p<1/(1-b_-)$,
\[
 \sup_{u\in I_*}\E_* W_u^p<\infty .
\]
\end{lemma}
\begin{proof}
\emph{Control of the weights.}
Write $\Gamma_{\rm E}$ for Euler's gamma function.
R\'emy's formula \cite[Theorem 1.1]{Remy}, with parameter
$2\sqrt u$, gives for $0<u<1$ and $q<1/u$
\[
 \E_*T_{i,u}^q=\frac{\Gamma_{\rm E}(1-uq)}{\Gamma_{\rm E}(1-u)^q}.
\]
Independence yields
\begin{equation}\label{app:massmoment}
 \E_*W_u^p=\Gamma_{\rm E}(1-p(1-u))\Gamma_{\rm E}(1+p(1-u)),
 \qquad p(1-u)<1,\quad p>0 .
\end{equation}
This identity extends to $u=1$ by $W_1=1$ and proves the moment
bound.

\emph{Continuity below criticality.}
For a single field $F$ write $M_u(F)(f)=\int f\,\dd M_u(F)$,
with $f$ continuous. Locally about $u_0<1$ fix $u_* \in(u_0,1)$
and take $u$ near $u_0$ with $u<u_*$. For an independent copy
$\widetilde F$ set
\[
 F(u)=\sqrt{u/u_*}\,F+\sqrt{1-u/u_*}\,\widetilde F .
\]
At each fixed smooth regularization the variance subtraction and
conditional Gaussian integration give the corresponding version of
\[
 M_u(F)(f)=\E_*\!\left[M_{u_*}(F(u))(f)\mid F\right].
\]
Pass to the limit by subcritical $L^1$ convergence as in
Section~\ref{sec:8-3}, using \cite{Ber}.
The right side is continuous in $u$ in $L^1$. Indeed the regularized
variable is $L^1$-continuous by Gaussian exponential moments at
fixed smoothing, and its $L^1$ approximation error is independent
of $u$ since $F(u)$ has the law of $F$. Conditional expectation
contracts this error. A countable dense family of tests including
one gives weak convergence in probability of the finite measures.

\emph{The critical endpoint.}
The near-critical limit
\cite[Theorem 3.1]{Pow} applied to $F/\sqrt2$ gives, for a
deterministic $c_*>0$ depending on the common critical normalization,
\[
 (1-\sqrt u)^{-1}M_u(F)
     \longrightarrow c_* M_1(F)
 \quad\text{weakly in probability as }u\uparrow1 .
\]
To apply the result on the circle, take a finite smooth partition
of unity on proper angular charts. On each support the covariance
of $F/\sqrt2$ is $\log(1/|x-y|)$ plus a smooth function, with
multiplier $\sqrt{2u}$ tending to $\sqrt2$. Summing the test
integrals gives the assertion.

For a sequence $u_j\to u$ in $I_*$, the common factors cancel
after normalization. With the cumulative functions lifted to
$[0,1]$ and their inverses to $[0,2\pi]$, we obtain
\[
 \|C_{i,u_j}-C_{i,u}\|_\infty+
 \|C_{i,u_j}^{-1}-C_{i,u}^{-1}\|_\infty\longrightarrow0
       \quad\text{in probability}.
\] In fact, on any subsequence with almost sure weak
convergence, squeeze the cumulative functions between values on
a finite partition of arbitrarily small limiting masses. For
the inverses use uniform continuity of the limiting inverse.
The distinct labels keep the gap map continuous at the limiting
pair. Since the limiting total masses are strictly positive and the
two endpoint rescalings cancel in their ratio,
$(H_{u_j},W_{u_j})\to(H_u,W_u)$ in probability. Uniform integrability and
\eqref{app:dictionary} finish the proof.
\end{proof}

\passage{sub:23-3-3}

It remains to control the empirical moments without assuming a
rate of convergence to equilibrium. For a bounded real measurable
$\phi$ put $m=\int\phi\,\dd\mu_b$.
Let $g$ be the centered function of the welding obtained by
subtracting $m$ from $\phi$ of the gap fraction. Write $\nu$ for
the stationary law at the true parameter and $P_t$ for its
response semigroup at unit speed. By self-adjointness, contraction
and convergence to equilibrium as in Lemma~\ref{fl:ergodic},
\[
 C_g(t)=\E_{\kappa,\vartheta}[(\phi(R_0)-m)(\phi(R_t)-m)]
       =\langle g,P_{\vartheta t}g\rangle_{L^2(\nu)}
       =\|P_{\vartheta t/2}g\|_2^2\downarrow0 .
\]
For the continuous and discrete averages of $\phi(R_t)$ the respective variance bounds are
\begin{align*}
 \frac{2}{T^2}\int_0^T(T-r)C_g(r)\,\dd r
 &\le\frac2T\int_0^T C_g(r)\,\dd r ,\\
 \frac{C_g(0)}{n}+\frac2{n^2}\sum_{k=1}^{n-1}(n-k)C_g(k\Delta)
 &\le\frac{C_g(0)}n+\frac2T\int_0^T C_g(r)\,\dd r .
\end{align*}
The discrete bound uses monotonicity,
$\Delta\sum_{k=1}^{n-1} C_g(k\Delta)\le\int_0^T C_g(r)\,\dd r$.
Both bounds vanish by Ces\`aro convergence. For each fixed
$r$ the same argument estimates $F_b(r)$ by the fraction of
observations near the endpoints. Applying \eqref{app:Db} to such
estimates would involve a second limit as $r\downarrow0$.
The moment criterion only needs the bounds for fixed tests.

\begin{theorem}\label{app:long}
For either record, as $T\to\infty$,
\[
 \widehat\kappa_T\longrightarrow\kappa
       \quad\text{in }L^p(\Prob_{\kappa,\vartheta}),\qquad 1\le p<\infty .
\]
\end{theorem}
\begin{proof}
Define
\[
 L_\infty(u)=\sum_{j\ge1}2^{-j}\big(m_j(b)-m_j(u)\big)^2.
\]
The series converges uniformly, so $L_\infty$ is continuous by
Lemma~\ref{app:continuous}. If $L_\infty(u)=0$, equality of moments and
polynomial approximation on $[0,1]$ give $\mu_u=\mu_b$.
Equation~\eqref{app:Db} then gives $u=b$. Since $0\le R\le1$,
\[
 \sup_{u\in I_*}|L_T(u)-L_\infty(u)|
 \le 2\sum_{j=1}^{J_T}2^{-j}|\widehat m_j-m_j(b)|+2^{-J_T}
 \longrightarrow0\quad\text{in }L^1 .
\]
Here $L_T$ is evaluated by the same formula on all of $I_*$.
Use the variance bounds for each fixed $j$, then sum by domination.
Choose $u_T\in \Lambda_T$ with $|u_T-b|\le\eta_T$. On every nonempty
closed set $\{u\in I_*:|u-b|\ge\epsilon\}$ the minimum $l_\epsilon$
of $L_\infty$ is positive. Hence
\[
 l_\epsilon{\bf1}_{\{|\widehat b_T-b|\ge\epsilon\}}
 \le L_\infty(\widehat b_T)\le 2\sup_{I_*}|L_T-L_\infty|+L_\infty(u_T).
\]
Taking expectations gives convergence in probability. Boundedness
of $\widehat b_T$ yields $L^p$ convergence for every finite $p$
and multiplication by four gives the result.
\end{proof}

\passage{sub:23-3-4}

The fixed-horizon approximation of Section~\ref{sec:23-2} uses a
positive random lower bound for the gap on a compact time interval.
On a growing interval the gap may approach either endpoint.
We therefore estimate the speed using the bracket of the
normalized gap directly,
\[
 q(x)=\frac{a(2\pi x)}{2\pi^2},\qquad
 [R]_T=\vartheta\int_0^T q(R_t)\,\dd t .
\]
By \eqref{col:kernel}, $q$ is Lipschitz on $[0,1]$ and positive
on $(0,1)$. With $T=n\Delta$, include the initial observation
and put
\[
 \overline\vartheta_T=
 \frac{\sum_{i=1}^n(R_{i\Delta}-R_{(i-1)\Delta})^2}
      {\Delta\sum_{i=1}^n q(R_{(i-1)\Delta})}.
\]

\begin{proposition}\label{app:jointlong}
If $n\Delta\to\infty$ and $\Delta\to0$, then
\[
 (\overline\vartheta_T,\widehat\kappa_T)
       \longrightarrow(\vartheta,\kappa)
       \quad\text{in probability}.
\]
\end{proposition}
\begin{proof}
By \eqref{app:gapP} the decomposition $R=R_0+M+V$ has a martingale
$M$ with bounded bracket density and a process $V$ with bounded
drift. Put $t_*= \Delta\lfloor t/\Delta\rfloor$. Using It\^o's
formula on each interval and writing $\Delta_i$ for the increment,
\[
 \E\left|\frac1T\left(\sum_i(\Delta_i M)^2-[M]_T\right)\right|^2
 =\frac4{T^2}\E\int_0^T(M_t-M_{t_*})^2\dd[M]_t
 \le C\frac{\Delta}T .
\]
The normalized sum $T^{-1}\sum_i(\Delta_i V)^2$ is at most
$C\Delta$. Cauchy--Schwarz bounds the contribution of the mixed
term in $L^1$ by $C\sqrt\Delta$. Likewise
\[
 \frac1T\E\int_0^T|q(R_t)-q(R_{t_*})|\,\dd t
 \le C(\sqrt\Delta+\Delta).
\]
The denominator divided by $T$ therefore converges in probability
to $\int q\,\dd\mu_b>0$ by the occupation estimate. Since
$[M]_T=[R]_T$, the normalized numerator converges in probability
to $\vartheta\int q\,\dd\mu_b$. Division and
Theorem~\ref{app:long} prove joint consistency.
\end{proof}

\subsection{Approximation of the comparison moments}\label{sec:23-4}
The observed moments in \eqref{app:criterion} are sample averages.
To compute the comparison moments at the candidate values we shall
simulate the numerator and denominator in \eqref{app:dictionary}
using two finite Fourier series. We first treat compact subintervals
below criticality and then allow the true parameter to be critical.

\passage{sub:23-4-1}

Fix $0<b_-<b_+<1$. For each of the two independent fields use
the Fourier approximation
\[
 F_N(x)=\sum_{k=1}^N\sqrt{2/k}\,
       \big(\xi_k\cos(kx)+\eta_k\sin(kx)\big)
\]
with independent standard normal coefficients. Divide the circle
into $L$ equal arcs and denote by $x^{(L)}$ the midpoint of the arc
containing $x$. Replace the mass measure on each arc by
\begin{equation}\label{app:fourier}
 M_{u,N,L}(\dd x)=
 \exp\left(\sqrt u F_N(x^{(L)})-u\sum_{k=1}^N k^{-1}\right)
                         \frac{\dd x}{2\pi}.
\end{equation}
The cumulative functions are piecewise linear. Insert the two
measures and an independent uniform phase in the definitions of
$H_u,W_u$ to obtain $H_{u,N,L},W_{u,N,L}$.

For each candidate take $M$ independent replicates on a space
independent of the observations. The same Gaussian coefficients
and phases may be shared across candidates. Write $H_i,W_i$ for
the simulated values at a given candidate, $1\le i\le M$, and put
\begin{equation}\label{app:simulated}
 w_i=\min(W_i,M^{1/4}),\qquad
 \widetilde m_j(u)=
 \frac{\sum_{i=1}^M w_i H_i^j}{\sum_{i=1}^M w_i}.
\end{equation}
Use $\widetilde m_j$ in place of $m_j$ in \eqref{app:criterion}
and denote the resulting estimate of $\kappa$ by
$\widetilde\kappa_T$.

We shall first control Fourier truncation and midpoint
evaluation. The remaining errors come from clipping the weights
and averaging finitely many replicates.

\begin{lemma}\label{app:weightui}
There exists $p>1$ such that
\[
 \sup_{N,\,L\ge N^2,\,u\in I_*}\E_* W_{u,N,L}^p<\infty .
\]
For every fixed integer $j\ge0$, as $N\to\infty$ with $L\ge N^2$,
\[
 \sup_{u\in I_*}\left|
 \E_*[W_{u,N,L}H_{u,N,L}^{\,j}]-\E_*[W_u H_u^j]\right|
 \longrightarrow0 .
\]
\end{lemma}
\begin{proof}
\emph{Fourier truncation.}
Evaluate the trigonometric sum at $x$ in \eqref{app:fourier}
and denote the resulting measure by $M_{u,N}$, of total mass
$T_{u,N}$. For one field let $\mathcal H_N$ be the sigma-field of
its first $N$ sine and cosine pairs. Then, for continuous $f$,
\[
 M_{u,N}(f)=\E_*[M_u(F)(f)\mid\mathcal H_N].
\]
Indeed the conditional expectation of the normalized exponential
of a smooth approximation is the normalized exponential of its
first $N$ modes. Let the smoothing tend to zero, using subcritical
$L^1$ convergence and uniform convergence of these finitely many
coefficients. As $\mathcal H_N$ increases to the field sigma-field,
the last conditional expectations tend to $M_u(F)(f)$ in $L^1$,
uniformly for $u\in I_*$. To see uniformity, cover the compact
$L^1$ image of $I_*$ from the proof of Lemma~\ref{app:continuous}
by a finite $\epsilon$-net. Contraction adds at most $2\epsilon$
to the largest approximation error on the net.

For $\theta_u=(1-u)/u$ choose $1<p<q<1/(1-b_-)$. Jensen's
inequality and R\'emy's formula bound
\[
 \sup_{u,N}\E_* T_{u,N}^{\pm q\theta_u}<\infty .
\]
For exponents in $(0,1)$ use $\E_*T_{u,N}=1$. For the other
exponents use convexity under conditioning and
$qu\theta_u\le q(1-b_-)<1$. The interval stays away from $1$,
so the factors $\Gamma_{\rm E}(1-u)$ are bounded there.

\emph{Midpoint evaluation.}
Since $|x-x^{(L)}|\le\pi/L$, the error in the log density is
bounded uniformly in $u$ by
\[
 D_{N,L}=\frac{\pi}{L}
       \sum_{k=1}^N\sqrt{2k}(|\xi_k|+|\eta_k|).
\]
The sum of its coefficients is $O(N^{3/2}/L)=O(N^{-1/2})$.
Normalize the coefficients to sum to one and use convexity.
For each fixed $c>0$ this gives
\[
 \E_*D_{N,L}\to0,\qquad
 \sup_{N\ge1,\ L\ge N^2}\E_*\exp(cD_{N,L})<\infty .
\]
The measures in \eqref{app:fourier}
lie between $e^{-D_{N,L}}M_{u,N}$ and $e^{D_{N,L}}M_{u,N}$.
Writing $T_{u,N,L}$ for the midpoint total, we obtain
\[
 \E_*T_{u,N,L}^{\pm p\theta_u}
 \le(\E_* T_{u,N}^{\pm q\theta_u})^{p/q}
 \left(\E_*e^{pq\theta_u D_{N,L}/(q-p)}\right)^{1-p/q}\le C .
\]
Independence of the two fields gives the first assertion.

Along any sequence $u_N\to u$ in $I_*$, the conditional approximation
and midpoint bound give weak convergence in probability of the
two mass measures to the corresponding measures at $u$. Indeed,
the error of each midpoint test integral is at most
$\|f\|_\infty(e^{D_{N,L}}-1)T_{u_N,N}$ and the masses are tight.
Apply the cumulative function argument of
Lemma~\ref{app:continuous} and uniform integrability. Both
expectations in the second assertion converge to $\E_*[W_u H_u^j]$
along this sequence. Compactness proves uniformity.
\end{proof}

\begin{theorem}\label{app:simlong}
Under the sampling limits of Theorem~\ref{app:long}, if
$N,M\to\infty$, $L\ge N^2$ and $\log|\Lambda_T|=o(M^{3/4})$, then
\[
 \widetilde\kappa_T\longrightarrow\kappa
 \quad\text{in probability under the joint law}.
\]
\end{theorem}
\begin{proof}
For fixed $j\ge0$ let $A_j(u)=M^{-1}\sum_i w_iH_i^j$.
By Lemma~\ref{app:weightui}, the clipping bias is bounded by
\[
 \E_*[W_{u,N,L}{\bf1}_{\{W_{u,N,L}>M^{1/4}\}}]
       \le C M^{-(p-1)/4}.
\]
For a single replicate set $V_i=w_i H_i^j$ and
$Y_i=V_i-\E_*V_i$.
By the uniform moment bound, for some $C\ge1$,
\[
  |Y_i|\le M^{1/4},\qquad
  \E_*Y_i^2\le M^{1/4}\E_* V_i\le C M^{1/4}.
\]
Since $e^r\le1+r+r^2$ for $|r|\le1$, we have
$\log\E_*e^{tY_i}\le C t^2 M^{1/4}$ for $|t|\le M^{-1/4}$.
For $0<\epsilon\le1$ use $t=\pm\epsilon/(2CM^{1/4})$ and
independence within each candidate. Summing over the grid gives
\[
 \Prob_*\!\left\{\max_{u\in\Lambda_T}
       |A_j(u)-\E_* A_j(u)|>\epsilon\right\}
 \le 2|\Lambda_T|\exp\{-\epsilon^2 M^{3/4}/(4C)\}
 \longrightarrow0 .
\]
Together with Lemma~\ref{app:weightui} these estimates give
uniform convergence in probability on $\Lambda_T$ to $\E_*[W_u H_u^j]$.
For $j=0$ the limiting denominator has positive infimum by
\eqref{app:massmoment}. In particular with probability tending to one
$\min_{\Lambda_T} A_0\ge\tfrac12\inf_{I_*}\E_* W_u>0$.
Division gives
$\max_{u\in \Lambda_T}|\widetilde m_j(u)-m_j(u)|\to0$ in probability
for each fixed $j$. Since all the moments lie in $[0,1]$, the
tail after $j_0$ in either loss is at most $2^{-j_0}$. Letting
$j_0\to\infty$ gives uniform convergence of the simulated loss to
the population loss on $\Lambda_T$ under the joint law. The
separation inequality in the proof of Theorem~\ref{app:long}
completes the argument.
\end{proof}

\passage{sub:23-4-2}

At $b_+=1$ we may still simulate only subcritical fields by
taking two limits. For integers $m>(1-b_-)^{-1}$ choose a finite
grid $G_m\subset[b_-,1-1/m]$ containing both endpoints and of
mesh at most $1/m$. Keep the first $m$ moments and use $G_m$ in
\eqref{app:criterion}, with the simulated moments
\eqref{app:simulated}. Write $K_{m,T,N,M}$ for the resulting
estimate of $\kappa$, with $L\ge N^2$. Let $\Pr_{\rm joint}$
denote the product of the observation and simulation probabilities.
For a discrete record the inner limit below includes $n\to\infty$.

\begin{corollary}\label{app:two}
For $b\in[b_-,1]$ and every $\epsilon>0$,
\[
 \lim_{m\to\infty}\ \limsup_{T,N,M\to\infty}
 \Pr_{\rm joint}\{|K_{m,T,N,M}-4b|>\epsilon\}=0 .
\]
\end{corollary}
\begin{proof}
Write $L_m$ for the simulated loss on $G_m$. At fixed $m$ the
occupation bounds apply at the true $b$, also when $b=1$.
Lemma~\ref{app:weightui} applies to the candidate interval ending
at $1-1/m$. The clipping and sampling estimates hence give
\[
 \max_{u\in G_m}|L_m(u)-L_\infty(u)|
 \le 2^{-m}+o_{\Pr_{\rm joint}}(1).
\]
For $u_m\in G_m$ within $1/m$ of $b$, continuity gives
$L_\infty(u_m)\to0$. The population loss at the selected point
is bounded above by $L_\infty(u_m)+2^{1-m}+o_{\Pr_{\rm joint}}(1)$
in the inner limit. Use the strictly positive minimum away from
$b$ as in Theorem~\ref{app:long}.
\end{proof}

The inner limit uses moment bounds on a fixed compact subinterval
below criticality. Its required simulation accuracy may depend on
$m$.

\passage{sub:23-4-3}
\label{app:anti}

\begin{example}
For $z_2=z_1+\pi$ the target rotation through $\pi$ exchanges the
labels. Thus $R_0$ and $1-R_0$ have the same law and
\[
 m_j(u)=\int\phi_j\,\dd\mu_u,\qquad
 \phi_j(x)=\tfrac12\big(x^j+(1-x)^j\big).
\]
One can use $\phi_j$ in both \eqref{app:emp} and
\eqref{app:simulated}, with the same conclusions. The proof uses
the bounded continuous tests $\phi_j$ throughout and the same
population loss. In particular $\phi_1=1/2$, so its term disappears
exactly.

For even $L$ this symmetry also gives a mean square error bound for
the simulated moments. Indeed rotating the second field by
$\pi$ preserves its law and permutes the quadrature cells. Replace
the uniform phase $V$ simultaneously by
$V+C^{N,L}_{2,u}(\pi)$ modulo one, where $C^{N,L}_{2,u}$
is the simulated cumulative function before rotation. After
rotation the cumulative at $z$ is
$C^{N,L}_{2,u}(z+\pi)-C^{N,L}_{2,u}(\pi)$ modulo one. The transformed phase is again conditionally uniform.
The two reconstructed positions are exchanged while both masses
are unchanged. Applying this operation to all replicates preserves
their joint law. If $D$ denotes the original simulated moment and
$D'$ its transform, the averaged estimate equals $(D+D')/2$.
For every fixed target $d$,
\[
 \E_*\left|\frac{D+D'}{2}-d\right|^2
     =\E_*|D-d|^2-\frac14\E_*|D-D'|^2 .
\]
\end{example}

The moments used to estimate $\kappa$ belong to the stationary
law. For transition probabilities we turn to the reference law
of \eqref{app:gapQ}. Under this law the normalized gap is a
bounded martingale driven by one Brownian motion. Its transition
equation will provide a second way to check the simulation.
\section{The reference transition law}\label{ch:24}

Suppose that the marks divide the circle into arcs of lengths
$2\pi x$ and $2\pi(1-x)$, where $0<x<1$. Two independent uniform
points lie in different arcs with probability $2x(1-x)$. What
is this probability if we first let the marks move for time
$\tau$ under the reference law \eqref{app:obsQ}? How does it
depend on $x$ and on the clock speed?

We shall first differentiate the transition semigroup for an
arbitrary bounded measurable test. There are two ways to handle
a random initial gap. We may condition on it and differentiate
using the driving Brownian motion, or integrate by parts in its
initial distribution.

\subsection{The transition semigroup of the reference gap}\label{sec:24-1}
Under the stationary law, the drift in \eqref{app:gapP}
depends on the observed past. The change of probability
\eqref{app:dQ} removes this drift and preserves the law of the
initial marks. All transition probabilities below refer to this
reference motion.

\passage{sub:24-1-1}
\label{app:62}

Fix the clock speed $\vartheta>0$. Write
$\mathbb Q_x$ for the law of the reference gap fraction started at
$x\in(0,1)$. By \eqref{app:gapQ}, with $a$ as in \eqref{app:s},
\[
 \dd R_r=\frac{\sqrt{2\vartheta a(2\pi R_r)}}{2\pi}\,\dd B_r,
 \qquad R_0=x .
\]
Here $B$ is a standard Brownian motion. The coefficient is smooth
and positive in the interior. By Lemma~\ref{in:nohit}, the process
stays there on every finite interval. For bounded measurable
$g:(0,1)\to\R$ put
\[
 u(\tau,x)=\E^{\mathbb Q}_x g(R_\tau).
\]
At fixed $x$ this expectation is independent of $\kappa$. The
welding parameter enters when we average over the initial law.

Let $\zeta(x)=s(2\pi x)$ and $p(z)=s^{-1}(z)/(2\pi)$, so
$p=\zeta^{-1}$. With $h$ from \eqref{app:energy} and
$c_\vartheta=\sqrt{2\vartheta}$, the change of variable gives
\begin{equation}\label{apg:add}
 Z_r^z=z+\vartheta\int_0^r h(Z_q^z)\,\dd q+c_\vartheta B_r,\qquad
 R_r=p(Z_r^z),\qquad z=\zeta(x).
\end{equation}
We use the same Brownian motion for all initial points and write
$\E$ for expectation over this noise. In particular
\[
 V(\tau,z)=\E g(p(Z_\tau^z))=u(\tau,p(z)).
\]
We first obtain bounds for the derivatives of $h$ and $p$ on
the whole line. For $0<v<2\pi$ write
\[
 \begin{aligned}
 w&=\log\tan(v/4),& L_0&=\tfrac34-\log 2>0,\\
 A(w)&=\sqrt{2(L_0+\log\cosh w)},& m(w)&=\tanh w .
 \end{aligned}
\]
When evaluated at $w=w(z)=\log\tan(s^{-1}(z)/4)$, the arguments of
$A,m$ will be suppressed.

\begin{lemma}\label{apg:smooth}
We have $h(-z)=-h(z)$, $p(-z)=1-p(z)$ and
\begin{align}
 w'(z)&=A,\quad w(0)=0,\quad
 p(z)=\tfrac2\pi\arctan(e^{w}),&
 p'(z)&=\frac{A}{\pi\cosh w},\label{apg:w}\\
 h(z)&=m(A-A^{-1}),&
 h'(z)&=(1-m^2)(A^2-1)+m^2(1+A^{-2}).\label{apg:h}
\end{align}
\[
 \|h^{(j)}\|_\infty+\|p^{(j)}\|_\infty<\infty,\qquad j\ge1 .
\]
\end{lemma}
\begin{proof}
Put $d=2\sin(v/2)=2/\cosh w$. Equation~\eqref{col:kernel} gives
\[
 a(v)=2d^2(3/4-\log d)=d^2 A^2,\qquad
 \frac{\dd v}{\dd w}=d,\qquad \cos(v/2)=-m.
\]
Since $\dd v/\dd z=\sqrt{a(v)}=dA$,
\[
 \partial_z=A\partial_w,\qquad \partial_z A=m,\qquad
 \partial_z m=(1-m^2)A,\qquad
 h=-\partial_v(dA)=m(A-A^{-1}).
\]
This gives \eqref{apg:w}--\eqref{apg:h}. Since $A$ is bounded below and
$A^2=O(1+|w|)$, every term containing a factor $1/\cosh w$
times a Laurent polynomial in $A$ and a polynomial in $m$ is
bounded. This class is preserved by $\partial_z$. In $h'$ the
other terms are $m^2$ and $m^2 A^{-2}$. Differentiation either
introduces $1-m^2$ or lowers the power of $A$. This proves the
bounds. Reflection follows from $s(2\pi-v)=-s(v)$.
\end{proof}

In particular, $h$ is globally Lipschitz. For each continuous
driving path the integral equation \eqref{apg:add} has a unique
solution on every finite interval.

\passage{sub:24-1-2}

How can we differentiate $V$ in $z$ when $g$ is discontinuous?
Fix $0<\tau\le T$ and translate the path by a linear function of
time,
\[
 Z_r^z+\epsilon l_r,\qquad l_r=1-r/\tau,\qquad 0\le r\le\tau .
\]
The path starts at $z+\epsilon$ and ends at $Z_\tau^z$.
We change probability so that it solves \eqref{apg:add} from
$z+\epsilon$. We can then differentiate the density of this
change of probability, leaving the terminal test fixed. Put
\[
 \alpha_r=\frac{\vartheta l_r h'(Z_r^z)+1/\tau}{c_\vartheta},
 \qquad
 \beta_r=\frac{\vartheta l_r^2 h''(Z_r^z)}{c_\vartheta}.
\]
Define two random weights
\begin{equation}\label{apg:weights}
 H_1=\int_0^\tau\alpha_r\,\dd B_r,\qquad
 H_2=H_1^2-\int_0^\tau\alpha_r^2\,\dd r
                   +\int_0^\tau\beta_r\,\dd B_r .
\end{equation}
In $H_2$ the quadratic variation cancels the mean of $H_1^2$.
The remaining integral accounts for the second derivative of the
drift. For related formulas for diffusions see \cite{app:EL}.

For derivatives with respect to the initial normalized gap take $z=\zeta(x)$ and
\[
 W_1=\zeta'(x)H_1,\qquad
 W_2=\zeta'(x)^2H_2+\zeta''(x)H_1,\qquad
 \zeta'(x)=\frac{2\pi}{\sqrt{a(2\pi x)}}.
\]
Fix a compact interval $J\subset(0,1)$ and $1\le q<\infty$.
The expectation below is over $B$ alone.

\begin{theorem}\label{apg:diff}
For every bounded measurable $g$ we have
$u\in C^{1,2}((0,\infty)\times(0,1))$ and
\begin{align}
 \partial_x^j u(\tau,x)
 &=\E[g(p(Z_\tau^{\zeta(x)}))W_j],\qquad j=1,2,\label{apg:space}\\
 \partial_\tau u(\tau,x)
 &=\frac{\vartheta a(2\pi x)}{4\pi^2}\, u_{xx}(\tau,x),\qquad
 \partial_\vartheta u(\tau,x)
 =\frac{\tau}{\vartheta}\partial_\tau u(\tau,x).
 \label{apg:clock}
\end{align}
Moreover, for $j=1,2$,
\[
 \E W_j=0,\qquad
 \sup_{0<\tau\le T}\ \sup_{x\in J}
      \tau^{j/2}\|W_j\|_q\le C_{J,q,\vartheta,T}.
\]
\end{theorem}
\begin{proof}
\emph{Translation of the initial point.}
Put $Y_r^\epsilon=Z_r^z+\epsilon l_r$ and define
\[
 \theta^\epsilon_r=
 \frac{\vartheta(h(Y_r^\epsilon)-h(Z_r^z))+\epsilon/\tau}{c_\vartheta},
 \qquad
 L^\epsilon=
 \exp\left(\int_0^\tau\theta^\epsilon_r\,\dd B_r
     -\frac12\int_0^\tau(\theta^\epsilon_r)^2\,\dd r\right).
\]
By Lemma~\ref{apg:smooth},
$\sup_r|\theta^\epsilon_r|\le C_\vartheta|\epsilon|(1+\tau^{-1})$.
Thus $\E L^\epsilon=1$. Under the probability with density
$L^\epsilon$, Girsanov's theorem makes
$\widetilde B_r=B_r-\int_0^r\theta_s^\epsilon\,\dd s$ Brownian.
Consequently
\[
 \dd Y_r^\epsilon
  =(\vartheta h(Z_r^z)-\epsilon/\tau+c_\vartheta\theta_r^\epsilon)\,\dd r
         +c_\vartheta\,\dd\widetilde B_r
  =\vartheta h(Y_r^\epsilon)\,\dd r+c_\vartheta\,\dd\widetilde B_r,
 \qquad Y_0^\epsilon=z+\epsilon .
\]
Global Lipschitz continuity gives uniqueness in law. Since $Y^\epsilon_\tau=Z_\tau^z$,
\begin{equation}\label{apg:pin}
 V(\tau,z+\epsilon)=\E[g(p(Z_\tau^z))L^\epsilon].
\end{equation}

\emph{Differentiation of the density.}
Fix $\tau>0$. Taylor's formula gives, uniformly in $r,z$,
\[
 \theta^\epsilon_r
   =\epsilon\alpha_r+\tfrac12\epsilon^2\beta_r+O(|\epsilon|^3).
\]
For every finite $q\ge1$, the martingale moment inequality gives
\[
 \left\|\log L^\epsilon-\epsilon H_1-
    \tfrac12\epsilon^2\left(\int_0^\tau\beta_r\,\dd B_r
         -\int_0^\tau\alpha_r^2\,\dd r\right)\right\|_q
       \le C_{q,\tau,\vartheta}|\epsilon|^3,\qquad |\epsilon|\le1 .
\]
The exponential martingale bound with both signs gives
$\sup_{|\epsilon|\le1}\E\exp(q|\log L^\epsilon|)<\infty$.
Taylor expansion of the exponential and H\"older's inequality
therefore give
\[
 \|L^\epsilon-1-\epsilon H_1-\tfrac12\epsilon^2H_2\|_q
      \le C_{q,\tau,\vartheta}|\epsilon|^3 .
\]
In fact $\epsilon\mapsto L^\epsilon$ is $C^2$ in every finite
$L^q$. On bounded intervals of $\epsilon$ the first three derivatives
of $\theta^\epsilon$ are uniformly bounded. The martingale inequality
then gives convergence of the first two difference quotients under
the integrals in $\log L^\epsilon$, and the exponential bound
permits the chain rule in $L^q$ by H\"older's inequality.
Differentiating \eqref{apg:pin} at zero gives
$\partial_z^j V=\E[g(p(Z_\tau^z))H_j]$ for $j=1,2$.
In particular these derivatives are continuous at every $z$,
even for discontinuous $g$, since in \eqref{apg:pin} the random
variable multiplying $L^\epsilon$ is fixed as $\epsilon$ varies.
Now
\[
 u_x=\zeta' V_z,\qquad
 u_{xx}=(\zeta')^2 V_{zz}+\zeta''V_z,\qquad
 \zeta''(x)=-\frac{2\pi^2 a'(2\pi x)}{a(2\pi x)^{3/2}} .
\]
This proves \eqref{apg:space}. Take $g=1$ for centering. The
bounds $\|\alpha\|_\infty\le C_{\vartheta,T}/\tau$ and
$\|\beta\|_\infty\le C_\vartheta$ give the moment estimates by
\[
 \|H_1\|_q\le C_q\sqrt\tau\|\alpha\|_\infty,\qquad
 \|H_2\|_q\le C_q(\tau\|\alpha\|_\infty^2+
                               \sqrt\tau\|\beta\|_\infty).
\]

\emph{The backward equation.}
Let $P_r$ denote the semigroup in \eqref{apg:add} at $\vartheta=1$
and set $f=g\circ p$.
Brownian scaling gives $V(\tau,z)=P_{\vartheta\tau}f(z)$.
For $r>0$, $F=P_{r/2}f$ has bounded continuous first and second
derivatives by \eqref{apg:pin}. Write $\mathcal L F=F''+hF'$.
For $t>0$, It\^o's formula gives
\[
 P_t F-F=\int_0^t P_y\mathcal L F\,\dd y,\qquad
 \partial_t P_t F=P_t\mathcal L F .
\]
Indeed $\mathcal L F$ has at most linear growth and solutions
have bounded second moments on compact time intervals. Applying
the same identity to $P_tF$ gives
\[
 \partial_t P_tF=\lim_{d\downarrow0}\frac{(P_d-I)P_tF}{d}
      =\mathcal L P_tF .
\]
Evaluating at $t=r/2$ with $F$ fixed yields
$\partial_r P_r f=\mathcal L P_r f$.
Since $p''+hp'=0$ and $p'^2=a(2\pi p)/(4\pi^2)$, this is
\eqref{apg:clock}. For joint continuity near any fixed $r>0$
keep $F=P_{r/2}f$ fixed and vary $t$ near $r/2$. The function
$P_t\mathcal L F$ is jointly continuous in $t,z$ by continuity
of the solution and its local second moment bound. For the two
space derivatives, denote the solution at speed one by $Y$.
Difference quotients in its integral equation converge by
Gronwall's inequality to the solutions
\[
 J_1'=h'(Y)J_1,\quad J_1(0)=1,\qquad
 J_2'=h'(Y)J_2+h''(Y)J_1^2,\quad J_2(0)=0 .
\]
Indeed, the coefficients in the two difference equations involve
averages of $h'$ and $h''$ between the two solutions. They converge
uniformly on compact time intervals by Lemma~\ref{apg:smooth}.
Both variations are continuous in $(t,z)$ and bounded on bounded
time intervals uniformly in $z$. Dominated convergence in
\[
 \partial_z P_tF=\E[F'(Y_t)J_1(t)],\qquad
 \partial_z^2 P_tF=\E[F''(Y_t)J_1(t)^2+F'(Y_t)J_2(t)]
\]
proves joint continuity.
\end{proof}

\begin{example}
For $k\in(0,1)$ set $H(\tau,x;k)=\mathbb Q_x(R_\tau>k)$.
For $j=1,2$ and every constant $c$,
\[
 \partial_x^j H(\tau,x;k)=
 \E\!\left[(\mathbf 1_{\{Z_\tau^{\zeta(x)}>\zeta(k)\}}-c)W_j\right].
\]
The choice $c=0$ restricts the integral to the event in question.
The choice $c=1$ restricts it to the complementary event.
\end{example}

\passage{sub:24-1-3}

When the initial welding has law $\nu$, we may transfer the
derivative to this law before integrating over Brownian paths.
For distinct labels $z_1,z_2$ let $y_i=q_{z_i}$ and set
\[
 R_0=((y_2-y_1)\bmod 2\pi)/(2\pi).
\]
We need a direction in which the derivative of $R_0$ equals
one on a prescribed compact subinterval of $(0,1)$. The four
real fields of frequencies two and three suffice. With $J_3$
as in Section~\ref{sec:7-1}, put
\[
 d_j=\frac{e_j(y_1)-e_j(y_2)}{2\pi},\qquad C=\sum_{j\in J_3} d_j^2 .
\]
Locally in the chamber $D_{e_j}R_0=d_j$ and $C>0$,
since $C=0$ would give
$e^{2\ii(y_2-y_1)}=e^{3\ii(y_2-y_1)}=1$.

Fix $\chi\in C_c^\infty(0,1)$.
Choose $\eta\in C_c^\infty(0,1)$ equal to one near
$\operatorname{supp}\chi$. Define
\[
 b_j=\eta(R_0)d_j/C,\qquad
 D_j=D_{e_j},\qquad
 \mathcal T F=\sum_{j\in J_3}\{\rho_{e_j} b_jF-D_j(b_jF)\}.
\]
Extend the coefficients by zero at the diagonal. Then
\[
 \sum_{j\in J_3} b_jd_j=\eta(R_0),\qquad
 \mathcal T F=\delta\left(F\sum_{j\in J_3} b_j e_j\right)
\]
on the smooth directional domain $\mathcal S$ of
Section~\ref{sec:7-3}. Indeed, for $F\in\mathcal S$ and $G\in\cC$,
\eqref{hi:dual} yields
\[
 \E_\nu\left\langle DG,F\sum_{j\in J_3} b_j e_j\right\rangle_H
      =\E_\nu[G\mathcal T F] .
\]
The bound $\|G\|_2\|\mathcal T F\|_2$ and the core property of
$\cC$ give the assertion by the definition of $\delta$.

Let the Brownian motion in \eqref{apg:add} be independent of
the initial welding. In $W_j$ and $R_\tau$ take $x=R_0$. We
write $\E_{\nu,\mathbb Q}$ for expectation under this joint law.

\begin{theorem}\label{apg:static}
For $j=1,2$, $0<\tau\le T$ and bounded measurable $g$,
\[
 \begin{aligned}
 \E_\nu[\chi(R_0)\partial_x^j u(\tau,R_0)]
 &=\E_{\nu,\mathbb Q}[g(R_\tau)\mathcal T^j(\chi(R_0))]\\
 &=\E_{\nu,\mathbb Q}[g(R_\tau)\chi(R_0)W_j].
 \end{aligned}
\]
For $1\le q<\infty$,
\[
 \mathcal T^j(\chi(R_0)),\quad \chi(R_0)W_j
      \ \in L^q(\nu\otimes\operatorname{Law}(B)).
\]
\end{theorem}
\begin{proof}
For a smooth periodic function $\Phi$ of the two marks,
\[
 D_j\Phi(y_1,y_2)=-e_j(y_1)\partial_1\Phi(y_1,y_2)
                -e_j(y_2)\partial_2\Phi(y_1,y_2).
\]
The derivatives of the fields grow at most polynomially in
the frequencies. Thus $\Phi(y_1,y_2)\in\mathcal S$ by
Section~\ref{sec:7-3}. This applies to $b_j$ and $F_0=\chi(R_0)$.
By \eqref{hi:poly} and the product rule,
\[
 F_{i+1}=\mathcal T F_i\in\mathcal S,\qquad
 F_{i+1}=0\ \text{on }\{R_0\notin\operatorname{supp}\chi\},
 \quad i=0,1 .
\]
In fact every term of $F_i$ contains a factor $\chi^{(k)}(R_0)$
with $0\le k\le i$. For $\phi$ smooth near
$\operatorname{supp}\chi$, first multiply it
by a smooth cutoff equal to one there. By \eqref{hi:dual},
\[
 \E_\nu[\phi(R_0)F_{i+1}]
 =\E_\nu\left[F_i\phi'(R_0)\sum_{j\in J_3} b_jd_j\right]
 =\E_\nu[F_i\phi'(R_0)] .
\]
Approximation in $C^2$ near the support permits
$\phi=u(\tau,\cdot)$ and iteration through order two. In particular,
\[
 \E_\nu[\partial_x^2u(\tau,R_0)F_0]
 =\E_\nu[\partial_x u(\tau,R_0)F_1]
 =\E_\nu[u(\tau,R_0)F_2].
\]
Condition on the initial welding and use $u(\tau,R_0)$ for the
conditional expectation of $g(R_\tau)$. This proves the first
equality. The second follows by \eqref{apg:space}. The moment
bounds follow from $F_j\in\mathcal S$, compact support of $\chi$
and Theorem~\ref{apg:diff}.
\end{proof}

\begin{remark}
Since the identity holds for every bounded measurable $g$,
\[
 \E_{\nu,\mathbb Q}\big[\mathcal T^j(\chi(R_0))\mid R_\tau\big]
 =\E_{\nu,\mathbb Q}\big[\chi(R_0)W_j\mid R_\tau\big].
\]
The first weight uses only the initial welding. The second uses
the initial gap and the Brownian increments. Projecting either
one onto the final gap gives the same weight of least $L^2$ norm
among those representing the displayed functional of $g$.
\end{remark}

Can we omit the cutoff in the second representation of
Theorem~\ref{apg:static}? For the stationary initial law the
first weight already satisfies
\begin{equation}\label{apg:weightboundary}
 \E_{\nu,\mathbb Q}|W_1|=\infty,\qquad \tau>0.
\end{equation}
Indeed, choose $0<\delta<\tau$ so that
$\vartheta\delta\|h'\|_\infty\le1/2$. From \eqref{apg:weights},
for every starting point $z$,
\[
 \E H_1^2\ge \int_{\tau-\delta}^{\tau}
       \frac{\dd r}{4\tau^2c_\vartheta^2},\qquad
 \sup_z\E H_1^4<\infty .
\]
The first bound uses $l_r\le\delta/\tau$ on the last interval.
The second follows from boundedness of $\alpha$ and the martingale
inequality. Hence $\E|H_1|\ge\|H_1\|_2^3/\|H_1\|_4^2$ is bounded
away from zero, uniformly in $z$. Conditioning on $R_0$ and using
\eqref{col:expansion}, we get for all sufficiently small $r>0$,
\[
 \E_{\nu,\mathbb Q}|W_1|\ge c\,\E_\nu\big[a(2\pi R_0)^{-1/2}\big]
       \ge c'\frac{F_b(r)}{r\sqrt{\log(e/r)}} .
\]
By \eqref{app:Db}, $F_b(r)=r^{D_b+o(1)}$ with $D_b<1$ for
every $0<b=\kappa/4\le1$. Letting $r$ decrease to zero proves
\eqref{apg:weightboundary}.

\subsection{Separation probabilities and the clock speed}\label{sec:24-2}
We return to the question at the beginning of this section.
For $g(y)=2y(1-y)$, It\^o's formula gives the speed derivative
directly. We shall also use this derivative to quantify the effect
of estimating the speed from a stationary record.

\passage{sub:24-2-1}

Take two auxiliary uniform points independent of one another
and of the path. Conditional on $R_\tau$, their probability of
falling in different arcs is $g(R_\tau)$, with $g(y)=2y(1-y)$.
Write $S(\tau,x)=\E_x^{\mathbb Q}g(R_\tau)$.

\begin{proposition}\label{apg:separation}
For $\tau>0$,
\begin{align*}
 S(\tau,x)&=2x(1-x)-\frac{\vartheta}{\pi^2}
               \int_0^\tau \E_x^{\mathbb Q} a(2\pi R_r)\,\dd r,\\
 \partial_\vartheta S(\tau,x)
    &=-\frac{\tau}{\pi^2}\E_x^{\mathbb Q}a(2\pi R_\tau)<0,\\
 S_{xx}(\tau,x)
    &=-4\frac{\E_x^{\mathbb Q}a(2\pi R_\tau)}{a(2\pi x)}<0.
\end{align*}
\[
 \underset{0<x<1}{\operatorname{argmax}}\,S(\tau,x)=\{1/2\},
 \qquad S(\tau,x)\downarrow0\quad(\tau\to\infty).
\]
\end{proposition}
\begin{proof}
Since $g''=-4$, It\^o's formula gives
\[
 \dd g(R_r)=g'(R_r)\,\dd R_r
         -\frac{\vartheta}{\pi^2}a(2\pi R_r)\,\dd r .
\]
The first term integrates to a martingale with bounded integrand.
Take expectations, differentiate in $\tau$ by continuity of
$r\mapsto\E_x^{\mathbb Q}a(2\pi R_r)$ and apply \eqref{apg:clock}.
Reflection of the Brownian path gives $S(\tau,x)=S(\tau,1-x)$,
so strict concavity gives the unique maximizer.

Use the global solution of \eqref{apg:add} on the Brownian space.
The bounded martingale $R$ converges almost surely to a limit in
$[0,1]$. The first identity gives
$\E_x^{\mathbb Q}\int_0^\infty a(2\pi R_r)\,\dd r<\infty$.
Continuity and positivity of $a$ in the interior force the limit
to be an endpoint. Writing $R_\infty$ for the limit, we have
\[
 \mathbb Q_x(R_\infty=1)=\E_x^{\mathbb Q}R_\infty=x,\qquad
 \lim_{\tau\to\infty} S(\tau,x)
     =\E_x^{\mathbb Q}g(R_\infty)=0
\]
by bounded convergence.
\end{proof}

\passage{sub:24-2-2}

Fix $\tau>0$ and $x\in(0,1)$ and write $u_\vartheta(\tau,x)$
to display dependence on the speed. Take a stationary record
on a fixed interval of positive length and let
$\widetilde\vartheta_n$ be either the gap estimator or the pair
estimator of Section~\ref{sec:23-2}, with zero estimates replaced
by $1/n$. Put $c=2$ or $c=1$, respectively, and set
\[
 G_\vartheta(\tau,x)=
 \frac{\tau a(2\pi x)}{4\pi^2}\,\partial_{xx}u_\vartheta(\tau,x).
\]
By \eqref{apg:clock}, $G_\vartheta=\partial_\vartheta u_\vartheta$.
We compute both functions under the reference law. The randomness
in the next limits comes entirely from the stationary record,
with law $\Prob_{\kappa,\vartheta}$.

\begin{proposition}\label{apg:plugin}
For bounded measurable $g$,
\[
 \sqrt n\big(u_{\widetilde\vartheta_n}(\tau,x)-u_\vartheta(\tau,x)\big)
 \xrightarrow{\ \mathrm{law}\ }
 N\big(0,c\vartheta^2G_\vartheta(\tau,x)^2\big).
\]
Moreover,
\[
 \sqrt c\,\widetilde\vartheta_n|G_{\widetilde\vartheta_n}(\tau,x)|
 \longrightarrow\sqrt c\,\vartheta|G_\vartheta(\tau,x)|
 \quad\text{in probability}.
\]
\end{proposition}
\begin{proof}
Theorem~\ref{app:clt} gives consistency and
$\sqrt n(\widetilde\vartheta_n-\vartheta)=O_{\Prob_{\kappa,\vartheta}}(1)$.
The zero replacement affects an event of vanishing probability.
By \eqref{apg:clock},
\[
 u_{\widetilde\vartheta_n}(\tau,x)-u_\vartheta(\tau,x)
 =G_\vartheta(\tau,x)(\widetilde\vartheta_n-\vartheta)
       +o_{\Prob_{\kappa,\vartheta}}(n^{-1/2}).
\]
This proves the first assertion, with limit zero if $G_\vartheta=0$.
The continuity of $G_\vartheta$ in $\vartheta$ follows from
$u_\vartheta(\tau,x)=u_1(\vartheta\tau,x)$ and the time regularity
in Theorem~\ref{apg:diff}. Apply the continuous mapping theorem.
\end{proof}

For the separation probability $G_\vartheta(\tau,x)<0$ by
Proposition~\ref{apg:separation}. Dividing the first statistic by
the estimated standard deviation in the second display then gives
a standard normal limit.
\section{Numerical approximation}\label{unit:8.4}

The diffusion coefficient of the gap tends to zero at both
ends of the interval. In the energy coordinate the noise is
additive, so a time discretization there gives an approximation
which stays inside the gap interval after transformation back.
We shall estimate the errors for smooth tests and for indicators,
then compare the cost of independent simulation with that of
coupling successive meshes. A difference scheme in the original
coordinate gives a separate computation of the same probabilities.

\subsection{Discretization in the energy coordinate}\label{sec:24-3}
An Euler step for $R$ starting at $x$ is Gaussian and can
leave $(0,1)$ with positive probability. We therefore discretize
$Z$ and recover $R$ by applying $p$. This keeps the gap inside
the interval. It also makes the noise term exact, since the
diffusion coefficient of $Z$ is constant.

\passage{sub:24-3-1}
\label{app:63}

Fix $T,\vartheta>0$ and $0<x<1$. In \eqref{apg:add} put
$z=\zeta(x)$ and write $Z=Z^z$.
Let $n\ge1$, $\Delta=T/n$, $t_i=i\Delta$ and
$\Delta_iB=B_{t_{i+1}}-B_{t_i}$ for $0\le i<n$.
Set $f=\vartheta h$, $L=\|f'\|_\infty$ and $c_\vartheta=\sqrt{2\vartheta}$.
Define the approximations by
\begin{equation}\label{apn:euler}
 Z^n_0=z,\qquad
 Z^n_{i+1}=Z^n_i+f(Z^n_i)\Delta+c_\vartheta\Delta_i B,\qquad
 R^n_i=p(Z^n_i).
\end{equation}
The scheme and the solution are driven by the same $B$.
For simulation one draws $n$ independent $N(0,\Delta)$ variables.
Here $\Prob$ and $\E$ refer to the driving Brownian motion.
Let $2\le q<\infty$. Constants in the next two estimates may
depend on $T,\vartheta,q$.

The local drift errors
\[
 E_i=\int_{t_i}^{t_{i+1}}\big(f(Z_r)-f(Z_{t_i})\big)\,\dd r
\]
are of order $\Delta^{3/2}$ in $L^q$ for fixed $z$. To obtain
order one globally we estimate the maximum of their partial sums.

\begin{lemma}\label{apn:local}
For every $n\ge1$,
\[
 \left\|\max_{k\le n}\left|\sum_{i<k} E_i\right|\right\|_q
 \le C(1+|z|)\Delta .
\]
\end{lemma}
\begin{proof}
Since $f(0)=0$ and $L=\|f'\|_\infty<\infty$, the integral equation
and Gronwall's inequality give the pathwise estimate
\begin{equation}\label{apn:tail}
 \sup_{r\le T}|Z_r|\ \vee\ \max_{i\le n}|Z_i^n|
 \le e^{LT}\left(|z|+c_\vartheta\sup_{r\le T}|B_r|\right).
\end{equation}
For the discrete bound, sum the recursion before taking
absolute values. Thus for $t_i\le r\le t_{i+1}$,
\[
 \|Z_r-Z_{t_i}\|_q
 \le L\Delta\,\big\|\sup_{s\le T}|Z_s|\big\|_q
      +C_qc_\vartheta\sqrt\Delta
 \le C(1+|z|)\sqrt\Delta,
\]
which gives $\|E_i\|_q\le C(1+|z|)\Delta^{3/2}$.
To sum the errors, put $b_n(r)=t_{i+1}-r$ on $[t_i,t_{i+1})$.
Applying It\^o's formula to $(t_{i+1}-r)f(Z_r)$ on each interval
gives
\[
 \sum_{i<k} E_i=
 \int_0^{t_k} b_n(r)(f'f+\vartheta f'')(Z_r)\,\dd r+
 c_\vartheta\int_0^{t_k} b_n(r)f'(Z_r)\,\dd B_r .
\]
The first integral is bounded in maximal $L^q$ norm by
$C\Delta(1+\|\sup_{r\le T}|Z_r|\|_q)$. The bracket of the second
is bounded by $2\vartheta T L^2\Delta^2$. The maximal martingale
inequality and \eqref{apn:tail} finish the estimate.
\end{proof}

\begin{theorem}\label{apn:strong}
We have $0<R^n_i<1$ for $0\le i\le n$ and
\[
 \left\|\max_{i\le n}|Z_{t_i}-Z^n_i|\right\|_q
 +\left\|\max_{i\le n}|R_{t_i}-R^n_i|\right\|_q
 \le C(1+|z|)\Delta .
\]
\end{theorem}
\begin{proof}
With $e_i=Z_{t_i}-Z_i^n$, subtract \eqref{apn:euler} from
\eqref{apg:add} to get
\[
 \max_{j\le k}|e_j|\le
 \max_{j\le n}\left|\sum_{i<j}E_i\right|
 +L\Delta\sum_{i<k}\max_{l\le i}|e_l| .
\]
Iteration bounds the left side by $e^{LT}$ times the first term.
Use Lemma~\ref{apn:local} and
$|R_{t_i}-R^n_i|\le\|p'\|_\infty |e_i|$.
The strict bounds follow from $p(\R)=(0,1)$.
\end{proof}

\passage{sub:24-3-2}

Both $h$ and $p$ involve $s^{-1}$. To avoid repeated inversions
of $s$, solve $w'=A(w)$ with $w(0)=0$ once on $[-D,D]$, and use
\eqref{apg:w}--\eqref{apg:h} to tabulate $h,p$. Take a mesh of
width at most $d$ with maximum nodal error $\eta\le1$ in the
two functions. Suppose the tabulated gap fractions lie in $(0,1)$.
Denote by $\bar h,\bar p$ the linear interpolants, extended by
constants beyond the extreme nodes. Let
$\bar Z_i^n,\bar R_i^n$ be \eqref{apn:euler} using these functions
and the same increments and initial coordinate.

\begin{proposition}\label{apn:table}
For fixed $z$ there are $C,c>0$ independent of $n,D,d,\eta$ such
that
\[
 \left\|\max_{i\le n}|\bar R_i^n-R_{t_i}|\right\|_2+
 \left\|\max_{i\le n}|\bar Z_i^n-Z_{t_i}|\right\|_2
 \le C(\Delta+\eta+d^2+e^{-cD^2}).
\]
\end{proposition}
\begin{proof}
Let $\Pi_D$ truncate to $[-D,D]$. For $F=h,p$ the interpolation
remainder gives
\[
 |\bar F(y)-F(v)|\le
 \eta+\tfrac18 d^2\|F''\|_\infty+
 \|F'\|_\infty\big(|y-v|+(|v|-D)^+\big).
\]
Indeed $|\Pi_Dy-v|\le |y-v|+|\Pi_Dv-v|$. Take $y=\bar Z_i^n$,
$v=Z_i^n$ and subtract the two recursions. Discrete Gronwall
for $Z^n$, followed by the estimate for $p$, gives
\[
 \max_{i\le n}\big(|\bar Z_i^n-Z_i^n|+|\bar R_i^n-R_i^n|\big)
 \le C\left(\eta+d^2+\Big(\max_i|Z_i^n|-D\Big)^+\right).
\]
By \eqref{apn:tail} and $\Prob(\sup_{r\le T}|B_r|>u)\le4e^{-u^2/(2T)}$,
the last positive part has $L^2$ norm at most $C_z e^{-cD^2}$.
Theorem~\ref{apn:strong} bounds the remaining error.
\end{proof}

Near the upper endpoint it is preferable to evaluate the smaller
of $p$ and $1-p$ as $(2/\pi)\arctan(e^{-|w|})$. For $A$ use
$\log\cosh w=|w|+\log(1+e^{-2|w|})-\log2$.
Comparison of two integration tolerances measures the change in a
table. A certified nodal error can also be obtained from a
residual. If a differentiable approximation $w_*$ starts at zero,
then on $[0,D]$
\[
 \|w_*-w\|_\infty\le D e^{D/\sqrt{2L_0}}
       \|w_*'-A(w_*)\|_\infty,
\]
since $|\partial_w A|\le(2L_0)^{-1/2}$. The derivatives of
$p$ and $h$ with respect to $w$ are bounded by
Lemma~\ref{apg:smooth} and $w'\ge\sqrt{2L_0}$.

\passage{sub:24-3-3}

If we discretize the weights in \eqref{apg:weights}, do they
differentiate the discrete expectation exactly? We answer this
question for \eqref{apn:euler} with exact coefficients and estimate
the error in the resulting derivatives for a threshold test.

Replace $Z_r^z$ in \eqref{apg:weights} by $Z_i^n$ and $l_r$
by $l_{t_i}$ for $t_i\le r<t_{i+1}$, with $\tau=T$.
Write $\alpha_i^n,\beta_i^n$ for the resulting integrands.
Put
\[
 H_1^n=\sum_i\alpha_i^n\Delta_iB,\qquad
 H_2^n=(H_1^n)^2-\Delta\sum_i(\alpha_i^n)^2+
                                      \sum_i\beta_i^n\Delta_i B .
\]
Let $W_j^n$ be the same linear combinations of $H_1^n,H_2^n$ as
in Section~\ref{sub:24-1-2}. Set $W_0^n=W_0=1$, and write
$u_n(x)=\E g(R_n^n)$ when $Z_0^n=\zeta(x)$. The index $j=0$
denotes the function itself. For $0<k<1$ put $g_k(y)=\mathbf 1_{\{y>k\}}$.

For the indicator $g_k$, the approximation may change the
value of the test only if the true gap is close to $k$ or
the error is large. We shall use the following uniform estimate
for the first event in the energy coordinate.

\begin{lemma}\label{apn:density}
The density of $Z_T^z$ is bounded by
$e^{LT}/(c_\vartheta\sqrt{2\pi T})$, uniformly in $z$.
\end{lemma}
\begin{proof}
Write $B_r=\widehat B_r+(r/T)B_T$. The bridge $\widehat B$
and $B_T$ are independent by joint Gaussianity and zero covariance.
Fix a continuous realization of the bridge and replace $B_T$ by
$y$ in \eqref{apg:add}. Write $Z_r(y)$ for the resulting solution.
By the mean value theorem and Gronwall's inequality the difference
quotients converge to the solution of
$J'=f'(Z)J+c_\vartheta/T$, $J(0)=0$. Hence
\[
 \partial_y Z_T(y)=\frac{c_\vartheta}T\int_0^T
   \exp\left(\int_r^T f'(Z_s(y))\,\dd s\right)\dd r
 \ge c_\vartheta e^{-LT}.
\]
The terminal map is increasing onto $\R$. Change variables in the
$N(0,T)$ density and average over the bridge.
\end{proof}

\begin{theorem}\label{apn:weights}
For $j=0,1,2$ and bounded measurable $g$,
\[
 u_n^{(j)}(x)=\E[g(R_n^n)W_j^n].
\]
For Lipschitz $g$ or $g=g_k$,
\[
 |u_n^{(j)}(x)-\partial_x^j u(T,x)|
 \le C_{x,g,T,\vartheta}
 \begin{cases}
 \Delta, & j=0,\ g\text{ Lipschitz},\\
 \sqrt\Delta,&\text{otherwise}.
 \end{cases}
\]
\end{theorem}
\begin{proof}
\emph{The exact derivative on the grid.}
Put $Y_i=Z_i^n+\epsilon l_{t_i}$ and
\[
 \theta_i=\frac{f(Y_i)-f(Z_i^n)+\epsilon/T}{c_\vartheta},
 \qquad
 L_n^\epsilon=\prod_{i=0}^{n-1}
 \exp\left(\theta_i\Delta_i B-\tfrac12\theta_i^2\Delta\right).
\]
Each factor has conditional expectation one given the increments
through $t_i$. Under the probability with this density the
increments $\Delta_i B-\theta_i\Delta$ are independent
$N(0,\Delta)$, by completing the square in each conditional
density. Moreover,
\[
 Y_{i+1}=Y_i+f(Y_i)\Delta+c_\vartheta(\Delta_iB-\theta_i\Delta),
 \qquad Y_0=z+\epsilon,\quad Y_n=Z_n^n.
\]
The first two derivatives of $\theta_i$ at zero are
$\alpha_i^n,\beta_i^n$. Thus
\[
 u_n(p(z+\epsilon))=\E[g(R_n^n)L_n^\epsilon],\qquad
 \left.\partial_\epsilon^j L_n^\epsilon\right|_{\epsilon=0}
     =H_j^n,\quad j=1,2.
\]
For fixed $n$, boundedness of the derivatives of $f$ of positive
order and exponential integrability of $\sum_i|\Delta_i B|$ justify
both differentiations under the expectation. Apply the chain rule
with $z=\zeta(x)$.

\emph{Convergence of the weights.}
For $q\ge2$ and $t_i\le r<t_{i+1}$, the increment bound in
Lemma~\ref{apn:local} gives
$\|Z_r-Z_{t_i}\|_q\le C(1+|z|)\sqrt\Delta$. By
Lemma~\ref{apg:smooth} and Theorem~\ref{apn:strong},
\[
 \|\alpha_r-\alpha_i^n\|_q+
 \|\beta_r-\beta_i^n\|_q\le C_{x,T,\vartheta,q}\sqrt\Delta .
\]
For an integrand difference $e$ the terminal integral has
$L^q$ norm at most $C_q(\int_0^T\|e_r\|_q^2\dd r)^{1/2}$.
For the square use
$\|(H_1^n)^2-H_1^2\|_q\le\|H_1^n-H_1\|_{2q}\|H_1^n+H_1\|_{2q}$.
The integrands are bounded, hence
\[
 \sup_n\|W_j^n\|_q<\infty,\qquad
 \|W_j^n-W_j\|_q\le C_{x,T,\vartheta,q}\sqrt\Delta .
\]

\emph{Error at the terminal point.}
For $j=0,1,2$,
\[
 |u_n^{(j)}(x)-\partial_x^j u(T,x)|
 \le\|g\|_\infty\|W_j^n-W_j\|_1+
         \E|W_j(g(R_n^n)-g(R_T))|.
\]
The first term vanishes when $j=0$. For Lipschitz $g$ the second
is $O(\Delta)$ by Cauchy--Schwarz and Theorem~\ref{apn:strong}.
For $g=g_k$ put $A_k=\{g_k(R_n^n)\ne g_k(R_T)\}$. By monotonicity
of $p$, Lemma~\ref{apn:density} and Theorem~\ref{apn:strong},
\[
 \Prob(A_k)\le\Prob\{|Z_T-\zeta(k)|\le d\}+
       d^{-3}\E|Z_n^n-Z_T|^3\le C(d+\Delta^3d^{-3}).
\]
Taking $d=\Delta^{3/4}$ gives
$\E[|W_j|\mathbf1_{A_k}]\le\|W_j\|_3\Prob(A_k)^{2/3}
 =O(\Delta^{1/2})$.
\end{proof}

\medskip
\begin{remark}
For $g=g_k$ and $j=0$ the proof gives $O(\Delta^{3/4})$.
In fact, for every $q\ge2$,
\[
 |u_n(x)-u(T,x)|
 \le C_{x,T,\vartheta,q}(d+\Delta^qd^{-q}).
\]
Taking $d=\Delta^{q/(q+1)}$ gives a bound of order
$\Delta^{q/(q+1)}$.
\end{remark}

Taking $g=1$ gives $\E W_1^n=\E W_2^n=0$. The exact
differentiation formula uses the true coefficients. With separate
tables for $h,h',h''$ the weights are approximations, since
interpolation and differentiation generally fail to commute.

\passage{sub:24-3-4}

To simulate the speed estimators in Section~\ref{sec:23-2} we need
two grids. We integrate the equations in $m$ steps and sample
the angles at $n+1$ times. Let $m$ be a multiple of $n$ and put
$t_i^m=iT/m$ and $s_j=jT/n$. Use
\eqref{apn:euler} with $m$ steps for $Z^m$ and $R^m$.
Write $U_i^m=2\pi R_i^m$. With a Brownian motion $B^\perp$
independent of $B$, generate the center increments by
\[
 \overline\Theta^m_{i+1}-\overline\Theta^m_i=
 \sqrt\vartheta\,\omega_+(U_i^m)
       (B^\perp_{t_{i+1}^m}-B^\perp_{t_i^m}) .
\]
This is the Euler scheme for \eqref{app:center} under
$\mathbb Q$, using the sum of the two reference noises divided
by $\sqrt2$. For a prescribed first angle $y_1$ and oriented gap $U^m_0$,
initialize $\overline\Theta^m_0=y_1+U^m_0/2$ in a common lift.
The first and second angles on the numerical grid are then
$\overline\Theta^m_i-U^m_i/2$ and $\overline\Theta^m_i+U^m_i/2$
modulo $2\pi$. At times $s_j$ compute \eqref{app:gapstat} and
\eqref{app:paired} from these simulated angles with the exact
coefficients. The next result allows $m=n$.

\begin{proposition}\label{apn:freq}
For fixed initial marks and any sequence $m=m(n)$ of
multiples of $n$, the simulated statistics satisfy
\eqref{app:jointclt} and \eqref{app:pairclt} as $n\to\infty$.
\end{proposition}
\begin{proof}
\emph{The gap statistic.}
Put $\Delta=T/n$, $\delta=T/m$ and
$Z^*_r=Z^m_{\lfloor r/\delta\rfloor}$. Theorem~\ref{apn:strong}
and the increment bound of Lemma~\ref{apn:local} give
\[
 \E\int_0^T |f(Z^*_r)-f(Z_r)|^2\,\dd r\le C_z\delta.
\]
Write $a_j$ and $b_j$ for the exact and simulated energy
increments on $\mathcal I_j=[s_{j-1},s_j)$. Their Brownian parts
agree, so
\[
 b_j-a_j=\int_{\mathcal I_j}(f(Z_r^*)-f(Z_r))\,\dd r,\qquad
 \E\sum_j(b_j-a_j)^2\le C_z\Delta\delta .
\]
Since $\sum_j a_j^2=O_{\Prob}(1)$,
\[
 \sqrt n\left|\sum_j(b_j^2-a_j^2)\right|
 \le\sqrt n\left(\sum_j(b_j-a_j)^2\right)^{1/2}
             \left(\sum_j(b_j+a_j)^2\right)^{1/2}
 =O_{\Prob}(\sqrt\delta).
\]
The expansion of the exact statistic in Section~\ref{sec:23-2}
applies at every deterministic interior start.

\emph{The common angular motion.}
Let $F(z)=\omega_+(2\pi p(z))^2$. We have $\inf F>0$ by
Section~\ref{sub:23-2-1} and $F=1-2\pi^2(p')^2$, so $F,F',F''$
are bounded. The relative error from freezing $F$ over
$\mathcal I_j$ is
\[
 \varepsilon_j=\frac{\int_{\mathcal I_j}
              (F(Z^*_r)-F(Z^*_{s_{j-1}}))\,\dd r}
            {\Delta F(Z^*_{s_{j-1}})} .
\]
For $r\in\mathcal I_j$ the recursion and \eqref{apn:tail} give
\[
 \E|Z_r^*-Z^*_{s_{j-1}}|^2\le C_z(\Delta+\Delta^2).
\]
Jensen's inequality gives $\E\varepsilon_j^2\le C_z\Delta$.
Write $\mathcal B_r=\sigma(B_v:0\le v\le r)$. Taylor expansion
over one fine step gives
\[
 \left|\E[F(Z_{i+1}^m)-F(Z_i^m)\mid\mathcal B_{t_i^m}]\right|
 \le C\delta(1+|Z_i^m|^2).
\]
Put $a_j^*=(j-1)m/n$, $b_j^*=jm/n$ and
$\mu_j=\E[\varepsilon_j\mid\mathcal B_{s_{j-1}}]$. By telescoping,
the tower property and \eqref{apn:tail},
\[
 \E|\mu_j|
 \le \frac{C\delta}{\Delta}
 \sum_{i=a_j^*}^{b_j^*-1}\sum_{l=a_j^*}^{i-1}
        \delta(1+\E|Z_l^m|^2)\le C_z\Delta .
\] Orthogonality yields
\[
 \E\left|\frac1{\sqrt n}\sum_j(\varepsilon_j-\mu_j)\right|^2
 \le\frac1n\sum_j\E\varepsilon_j^2\le C_z\Delta,\qquad
 \frac1{\sqrt n}\sum_j\E|\mu_j|\le C_z\sqrt n\,\Delta.
\]
Thus $n^{-1/2}\sum_j\varepsilon_j\to0$ in probability.

Given $B$, the center increments are independent normals with
variances $\vartheta\Delta F(Z^*_{s_{j-1}})(1+\varepsilon_j)$.
Their standardizations $\xi_j$ are independent standard normals,
independent of $B$. In particular
\[
 \E\left|n^{-1/2}\sum_j \varepsilon_j(\xi_j^2-1)\right|^2
      =2n^{-1}\sum_j\E \varepsilon_j^2\le C_z\Delta .
\]
For the statistic $\widetilde\vartheta_n^+$ formed from the
unwrapped center increments we have
\[
 \sqrt n(\widetilde\vartheta_n^+-\vartheta)
 =\frac{\vartheta}{\sqrt n}\sum_j(\xi_j^2-1)
  +\frac{\vartheta}{\sqrt n}\sum_j\varepsilon_j\xi_j^2 .
\]
The first term is independent of the gap noise. The second tends
to zero in probability by the two bounds on the $\varepsilon_j$.

Finally the maximum absolute center increment tends to zero
in probability by the Gaussian fourth moment bound and a union
bound. The same holds for the gap by Theorem~\ref{apn:strong}
and continuity of $R$. With probability tending to one, the
principal angular differences therefore equal the lift increments.
Combining the two independent leading terms gives
\eqref{app:jointclt}, and averaging gives \eqref{app:pairclt}.
\end{proof}

\subsection{Monte Carlo approximation}\label{sec:24-4}
To approximate one reference expectation we must control both
sampling error and discretization bias. On a single grid every
path is computed at the resolution required by the bias. By
coupling consecutive grids we can reserve the finest resolution
for a small fraction of the paths.

\passage{sub:24-4-1}
\label{app:64}

Fix $T,\vartheta>0$, $x\in(0,1)$ and a Lipschitz function $g$ on
$[0,1]$. Set $P=g(R_T)$ under $\mathbb Q$ from $R_0=x$ and
$P_n=g(R^n_n)$ in \eqref{apn:euler}. For $M$ independent copies put
\[
 \bar P_{n,M}=\frac1M\sum_{i=1}^M P_n^{(i)}.
\]
Independence and Theorem~\ref{apn:strong} give
\begin{equation}\label{apm:single}
 \E|\bar P_{n,M}-u(T,x)|^2
   = M^{-1}\operatorname{Var}(P_n)+|\E(P_n-P)|^2
   \le C(M^{-1}+n^{-2})
\end{equation}
since $g$ is bounded. In particular $n=\lceil\epsilon^{-1}\rceil$
and $M=\lceil\epsilon^{-2}\rceil$ give root mean square error
$O(\epsilon)$ at a cost of $O(\epsilon^{-3})$ Euler steps.

For $j=1,2$, denote by $\bar P_{n,M}^{(j)}$ the average of
$M$ independent copies of $P_n W_j^n$, and put
$\bar P_{n,M}^{(0)}=\bar P_{n,M}$. By Theorem~\ref{apn:weights}
and the uniform second moment bound in its proof,
\[
 \E|\bar P_{n,M}^{(j)}-\partial_x^j u(T,x)|^2
        \le C(M^{-1}+n^{-1}).
\]
This bound holds also for $g=g_k$ and $j=0,1,2$.

All these bounds use the exact coefficients. For the expectation
of a Lipschitz test the additional root mean square error from
tables is bounded by
$C(\eta+d^2+e^{-cD^2})$ by the comparison in
Proposition~\ref{apn:table}.

For a Lipschitz test, a reduction in cost follows from the
telescoping identity used in the multilevel method of
\cite{app:Giles},
\[
 \E P_{2^L}=\E P_1+\sum_{\ell=1}^L
       \E(P_{2^\ell}-P_{2^{\ell-1}}).
\]
At level $\ell\ge1$ draw $2^\ell$ independent centered Gaussian
increments of variance $T2^{-\ell}$. Add consecutive pairs for the
coarser grid. Put
\[
 D_0=P_1,\qquad D_\ell=P_{2^\ell}-P_{2^{\ell-1}}\quad(\ell\ge1).
\]
For independent samples within and across levels define
\[
 Q_L=\sum_{\ell=0}^L\frac1{M_\ell}
                   \sum_{i=1}^{M_\ell}D_\ell^{(i)} .
\]
We count each scalar coefficient evaluation, Gaussian
increment and arithmetic operation at unit cost.
Given $0<\epsilon<1$, take
\[
 L=\lceil\log_2(1/\epsilon)\rceil,\qquad
 M_\ell=\lceil\epsilon^{-2}2^{-3\ell/2}\rceil,\qquad 0\le\ell\le L .
\]

\begin{theorem}\label{apm:ml}
For a Lipschitz function $g$ on $[0,1]$,
\[
 \E|Q_L-u(T,x)|^2\le C\epsilon^2,\qquad
 \operatorname{cost}(Q_L)\le C\epsilon^{-2}.
\]
\end{theorem}

\passage{sub:24-4-2}

\begin{proof}
For $\ell\ge1$ the coupled increments can be realized on one
Brownian path. Thus Theorem~\ref{apn:strong} gives
\[
 \|D_\ell\|_2
 \le \|P_{2^\ell}-P\|_2+\|P_{2^{\ell-1}}-P\|_2\le C2^{-\ell}.
\]
The last bound holds at level zero after increasing $C$.
Telescoping gives $\E Q_L=\E P_{2^L}$. By independence,
\[
 \operatorname{Var}(Q_L)=\sum_{\ell=0}^L
                  \frac{\operatorname{Var}(D_\ell)}{M_\ell}.
\]
It follows that
\[
 \E|Q_L-u(T,x)|^2
 \le C2^{-2L}+C\sum_{\ell=0}^L2^{-2\ell}/M_\ell
 \le C\epsilon^2\left(1+\sum_{\ell\ge0}2^{-\ell/2}\right).
\]
Counting at most one extra coupled path per level for rounding,
\[
 \operatorname{cost}(Q_L)
 \le C\sum_{\ell=0}^L 2^\ell M_\ell
 \le C\left(\epsilon^{-2}\sum_{\ell\ge0}2^{-\ell/2}+2^L\right)
 \le C'\epsilon^{-2}.
\]
\end{proof}

\subsection{Numerical experiments with the two laws}\label{sec:24-5}
The two laws call for different simulations. For the stationary
moments of Section~\ref{sec:23-4} we vary the welding parameter,
generating two independent random circle measures and a random
phase. For the transition probabilities of Section~\ref{sec:24-1}
we fix the clock speed and use a Brownian path to simulate the
gap from a prescribed initial value.

\passage{sub:24-5-1}

We initialize a NumPy seed sequence with $271828$ and generate six
independent pseudorandom streams for grid coupling, gap noise,
separation, the stationary target, candidate laws and rotation noise.
For an ordinary average of $M$ independent observations, the
reported standard error is the square root of the sample variance
with divisor $M-1$, divided by $\sqrt M$. It measures sampling variability for
the discretization in use.

First take $z_1=0$, $z_2=\pi$. For each parameter we generate two
independent fields by \eqref{app:fourier} and use an independent
uniform mass phase in \eqref{app:dictionary}. Use $L=N^2$ equal
cells, constant density on each cell and linear interpolation
of the cumulative mass within a cell. This gives a piecewise
linear inverse. Use $M=8192$ independent replications per parameter,
clip the weights at $M^{1/4}$ and normalize by their sum.

A separate sample at $\kappa=2.4$ and $N=48$ supplies a target.
For comparison use $N=32$ and the five candidates in the table.
Apply \eqref{app:criterion} with eight moments, replacing both
moment vectors by their independent simulated values. The
ordinary loss uses powers. The symmetric loss uses $\phi_j$ of
Section~\ref{sub:23-4-3} for both vectors. The two displayed moments
are symmetric estimates. Both losses are multiplied by $10^6$.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Sample & $\kappa$ & $m_2$ & $m_4$ & Ordinary & Symmetric\\
\midrule
Target    & 2.4 & .38969 & .29975 & \multicolumn{2}{c}{---}\\
\midrule
Candidate & 1.2 & .35054 & .22974 & 1126.44 & 1498.18\\
          & 1.8 & .37404 & .27149 & 148.06 & 244.35\\
          & 2.4 & .38777 & .29618 & 203.25 & 3.92\\
          & 3.0 & .40023 & .31858 & 387.32 & 108.44\\
          & 3.6 & .40815 & .33291 & 367.73 & 336.35\\
\bottomrule
\end{tabular}
\end{center}

The ordinary minimum occurs at $1.8$. The first moment is
$.49391$ in the target sample and $.50986$ for the $2.4$
candidate. Both population means are $1/2$, yet the first
term in their loss contributes
\[
 10^6\,2^{-1}(.50986-.49391)^2\simeq127.
\]

Symmetrization removes this term exactly and the new minimum
occurs at $2.4$. The mean square improvement for one moment gives
no guarantee on the minimizer for a particular sample.

This calculation compares two simulated moment vectors.
The occupation vector in Theorem~\ref{app:long} would come from
a stationary time series. Also, in the continuum,
\eqref{app:massmoment} and divergence at the endpoint of
R\'emy's moment formula give $\E_* W_u^2=\infty$ for
$0<u\le1/2$. Indeed the positive power $2(1-u)/u$ of the first
mass is at least $1/u$, and the second mass is independent.
Thus \eqref{apm:single} supplies no finite variance estimate
for the untruncated mass weight in this calculation.

\passage{sub:24-5-2}

For all remaining experiments take
\[
 \vartheta=0.6,\qquad T=1,\qquad R_0=1/2,\qquad Z_0=0 .
\]
We simulate the reference law $\mathbb Q$ in \eqref{app:gapQ}.
The drift of each angle has been removed. The energy coordinate
still has drift $\vartheta h$. For the coefficient tables use
\eqref{apg:w}--\eqref{apg:h} on $[-9,9]$ with spacing $10^{-4}$.
We integrate the equation for $w$ by an explicit Runge--Kutta
method of order eight, with relative and absolute tolerances
$2\cdot10^{-13}$ and $2\cdot10^{-15}$. Multiplying both by ten
changes the values of $h,h',h'',p$ at every hundredth positive
grid node by at most $5.5\cdot10^{-11}$ in this run. In the single-level calculations every table lookup stayed
in $[-9,9]$. The tolerance comparison measures numerical
sensitivity. It supplies no upper bound on the exact nodal error.

The speed experiment uses $8192$ paths with $2048$ steps per
path. In addition to the gap, simulate the center of
\eqref{app:center} by its Euler increments
$\sqrt\vartheta\,\omega_+(U_i^n)\,\Delta_i B^\perp$, where
$U_i^n=2\pi R_i^n$ and $B^\perp$ is an independent Brownian motion.
Over an observation interval the two lift increments are the
increment of the center plus or minus half the gap increment.
Reduce them to $(-\pi,\pi]$ before applying \eqref{app:paired}.
For the gap statistic the code uses the simulated $Z$ directly.
It avoids inverting an interpolated gap fraction back to $Z$.
The following are sample means, sample standard deviations and
coverage proportions for the nominal $95\%$ intervals of
Section~\ref{sub:23-2-3}. We subsample each fine path at all
observation frequencies.
Proposition~\ref{apn:freq} gives the limit when the grids are
refined using exact coefficients.

\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
 & \multicolumn{3}{c}{Gap only} & \multicolumn{3}{c}{Both marks}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$n$ & Mean & SD & Coverage & Mean & SD & Coverage\\
\midrule
16   & .59427 & .21101 & .9573 & .59639 & .14830 & .9590\\
64   & .59862 & .10517 & .9552 & .59851 & .07424 & .9531\\
256  & .59994 & .05292 & .9517 & .60005 & .03708 & .9551\\
1024 & .59963 & .02666 & .9484 & .60003 & .01848 & .9518\\
\bottomrule
\end{tabular}
\end{center}

At $n=1024$ the limiting standard deviations rescaled to this
sample size are $.02652$ and $.01875$. Indeed, the two limits in Theorem~\ref{app:clt} give
$\sqrt 2\,\vartheta/\sqrt{1024}$ and $\vartheta/\sqrt{1024}$,
respectively. The reduction follows from the independent
center noise.

We next estimate the variances of the level differences in
Theorem~\ref{apm:ml}. For a separate set of $16384$ paths we sum consecutive increments
on a $512$-step grid to obtain every coarser grid. Let $e_n(F)$
denote the empirical root mean square difference of the two
terminal values of $F$ at $n$ and $2n$ steps. Put
$g(y)=2y(1-y)$ for the separation probability of
Proposition~\ref{apg:separation}, and put $D=P_{2n}-P_n$ on
each pair of grids.
The last column gives the sample variance of $D$.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $10^3e_n(Z)$ & $10^3e_n(R)$ & $10^6\bar D$ &
 $10^9\widehat{\operatorname{Var}}(D)$\\
\midrule
8   & 15.2997 & 2.1713 & 264.54 & 3074.35\\
16  & 7.7173  & 1.0906 & 101.21 & 825.57\\
32  & 3.9201  & .5512  & 42.70  & 221.77\\
64  & 1.9395  & .2727  & 19.17  & 53.58\\
128 & .9735   & .1368  & 9.63   & 13.81\\
256 & .4875   & .0685  & 4.97   & 3.38\\
\bottomrule
\end{tabular}
\end{center}

The root mean square differences decrease by about a factor of
two when the mesh is halved. Neither grid supplies the exact
solution. This comparison measures the differences used in
Theorem~\ref{apm:ml}.

\passage{sub:24-5-3}

We use $65536$ independent paths with $256$ steps to estimate
the separation probability $S(T,x)$ and the derivative of
$H(T,x)=H(T,x;1/2)=\mathbb Q_x\{R_T>1/2\}$. At $x=1/2$
the corresponding derivative estimators are averages of
\[
 (g(R_n^n)-1/2)W_j^n,\quad j=1,2,\qquad
 (\mathbf1_{\{R_n^n>1/2\}}-1/2)W_1^n .
\]
Here $a'(\pi)=0$, hence $\zeta''(1/2)=0$ and
$W_2^n=(2\pi)^2H_2^n/a(\pi)$.
Subtracting a constant from the test leaves its weighted
expectation unchanged. Indeed, for any square integrable
predictable coefficients $\gamma_i$,
\[
 \E\sum_i\gamma_i\Delta_i B=0,\qquad
 \E\left(\sum_i\gamma_i\Delta_i B\right)^2
       =\Delta\sum_i\E\gamma_i^2 .
\]
This proves centering even for the tabulated weights. For the speed derivative use
two identities from \eqref{apg:clock} and
Proposition~\ref{apg:separation}. Their estimators are
\[
 \frac{Ta(\pi)}{4\pi^2}(g(R_n^n)-1/2)W_2^n,
 \qquad -\frac{T}{\pi^2}a(2\pi R_n^n).
\]
The second uses only the terminal gap.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Estimate & Standard error\\
\midrule
Mean normalized gap       & .499338 & .000547\\
Separation probability $S$ & .460787 & .000293\\
$S_x$                & .005524 & .006249\\
$S_{xx}$             & $-6.66676$ & .12289\\
$S_\vartheta$ by the second weight & $-.076806$ & .001416\\
$S_\vartheta$ by the terminal gap & $-.077577$ & .000144\\
$H_x$                & 2.72413 & .00916\\
\bottomrule
\end{tabular}
\end{center}

The exact gap mean is $1/2$ by the martingale property and
$S_x(T,1/2)=0$ by reflection. The specialized formula for
$S_\vartheta$ reduces the standard error by a factor of about ten
in this run. The weights also apply to the discontinuous test
defining $H$. Figure~\ref{apm:fig} shows four paths from this
calculation.
\begin{figure}[htbp]
\centering
%
\caption{The first four paths of the normalized gap in the separation experiment.
The marks initially divide the circle into equal arcs.}\label{apm:fig}
\end{figure}

For comparison, the multilevel calculation uses a
seventh stream from the same seed sequence. Take $L=9$ and
$\epsilon=2^{-9}$ in
Theorem~\ref{apm:ml}. For the partial sums through level $l$,
the estimated standard error is
$(\sum_{j=0}^{l}\widehat{\operatorname{Var}}(D_j)/M_j)^{1/2}$.
We count scalar Euler updates of both members of a pair,
counting one update per sample at level zero.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Finest grid & Samples on last level & Probability & Standard error & Updates\\
\midrule
128 & 182 & .460795 & .000173 & $1\,127\,782$\\
256 & 64  & .460819 & .000173 & $1\,152\,358$\\
512 & 23  & .460822 & .000173 & $1\,170\,022$\\
\bottomrule
\end{tabular}
\end{center}

The partial sum through $256$ steps and the single-level average
estimate the same discretized probability. The single-level calculation
uses $65536\cdot256=16\,777\,216$ updates. In this comparison
the partial sum uses about $6.9\%$ as many updates, with a smaller
estimated standard error. The count concerns the separation probability only.
The single-level run also produces the sensitivity weights.
The work required for the initial table is common to both.

\subsection{The transition equation}\label{sec:24-6}
When $g$ is Lipschitz we can compute the same expectation by
solving the backward equation on a grid. Its coefficient vanishes
at both endpoints. We shall use the martingale property to
control the error near the endpoints and the equation itself
on compact interior intervals.

\passage{sub:24-6-1}

Let $g$ be Lipschitz on $[0,1]$.
By \eqref{apg:clock}, $u(r,x)=\E^{\mathbb Q}_xg(R_r)$ satisfies
\[
 u_r=a_0(x)u_{xx},\qquad a_0(x)=\frac{\vartheta a(2\pi x)}{4\pi^2},
 \qquad u(0,x)=g(x).
\]
Extend $a_0$ by zero and $u$ by the corresponding endpoint
values of $g$. These boundary values are continuous uniformly
in time. Indeed, $\E_x^{\mathbb Q}R_r=x$ gives
\[
 |u(r,x)-g(0)|\le\operatorname{Lip}(g)x,\qquad
 |u(r,x)-g(1)|\le\operatorname{Lip}(g)(1-x).
\]

For integers $K_0\ge2,N_0\ge1$, put $d=1/K_0$, $\delta=T/N_0$,
$x_i=id$ and $u_i^0=g(x_i)$. At $i=0,K_0$ keep these values
fixed. For $0<i<K_0$ and $0\le j<N_0$ solve
\begin{equation}\label{apm:implicit}
 u_i^{j+1}-\delta a_0(x_i)
  \frac{u_{i+1}^{j+1}-2u_i^{j+1}+u_{i-1}^{j+1}}{d^2}=u_i^j .
\end{equation}
Write $u^j[g]=(u_i^j)_{0\le i\le K_0}$ for the grid values with
initial data $g$ and let $w$ be a second Lipschitz function on
$[0,1]$. The space and time meshes may tend to zero independently.

\begin{theorem}\label{apm:pde}
The solution of \eqref{apm:implicit} exists uniquely and satisfies
\[
 \max_{0\le j\le N_0}\|u^j[g]-u^j[w]\|_\infty
       \le \max_{0\le i\le K_0}|g(x_i)-w(x_i)|.
\]
Moreover,
\[
 \lim_{d,\delta\downarrow0}
 \max_{0\le i\le K_0,\,0\le j\le N_0}
             |u_i^j-u(j\delta,x_i)|=0 .
\]
\end{theorem}
\begin{proof}
\emph{Stability.}
Let $L_d$ denote $a_0$ times the centered second difference
with zero rows at the endpoints. At a negative minimum $v_i$
of a grid function $v$ we have $((I-\delta L_d)v)_i\le v_i<0$.
Hence $(I-\delta L_d)v\ge0$ implies $v\ge0$. Applying this to
$v$ and $-v$ in the kernel gives injectivity. Thus the inverse
$S_d=(I-\delta L_d)^{-1}$ exists and preserves nonnegativity.
Since $L_d$ annihilates affine functions, $S_d1=1$, $S_dx=x$.
Consequently $u^j=S_d^jg$ and
\[
 |u^j[g]-u^j[w]|\le S_d^j|g-w|\le\max_i|g(x_i)-w(x_i)|\,\mathbf1 .
\]

\emph{Control near the boundary.}
Applying $S_d^j$ to $|g-g(0)|$ and $|g-g(1)|$ gives the same
endpoint bounds as for $u$. For the grid coordinate $y$ we have
$L_dy^2=2a_0$. Hence
\[
 S_d^j y^2-y^2=2\delta\sum_{l=1}^j S_d^l a_0,\qquad
 (S_d^j(y-x_i)^2)_i\le2j\delta\|a_0\|_\infty .
\]
By Cauchy--Schwarz for the probability weights in row $i$ of
$S_d^j$, and by the It\^o isometry for the diffusion,
\[
 |u_i^j-g(x_i)|\vee |u(j\delta,x_i)-g(x_i)|
 \le\operatorname{Lip}(g)\sqrt{2j\delta\|a_0\|_\infty}.
\]

\emph{Consistency in the interior.}
Fix $0<\epsilon<1/2$ and $0<r_0<T$. Restrict the grid to
$[\epsilon,1-\epsilon]\times[r_0,T]$. Write $v_i^j=u(j\delta,x_i)$
and take the maximum below over interior spatial nodes and
successive times in this rectangle. Then
\[
 \eta=\max_{i,j}\left|\frac{v_i^{j+1}-v_i^j}{\delta}
          -(L_dv^{j+1})_i\right|\longrightarrow0
\]
by uniform continuity of $u_r,u_{xx}$ and $u_r=a_0u_{xx}$.
For $e_i^j=u_i^j-v_i^j$ an interior positive maximum at time
$j+1$ is at most the preceding maximum plus $\delta\eta$. Apply
the same argument to $-e$. The estimates at the endpoints and
at time zero control both the boundary of the rectangle and
the strips outside it. We obtain
\[
 \max_{i,j}|e_i^j|\le
 C(\epsilon+d+\sqrt{r_0+\delta})+T\eta .
\]
First send $d,\delta$ to zero and then $\epsilon,r_0$ to zero.
\end{proof}

\passage{sub:24-6-2}

Uniform convergence alone gives no estimate for the difference
quotients. To pass to spatial derivatives we first bound second
time differences, then use the equation. Write
\[
 (\nabla_d w)_i=\frac{w_{i+1}-w_{i-1}}{2d},\qquad
 (\Delta_d w)_i=\frac{w_{i+1}-2w_i+w_{i-1}}{d^2}.
\]
Fix $0<r_0<T$ and a compact interval $J\subset(0,1)$.

\begin{proposition}\label{apm:space}
Uniformly for $j\delta\in[r_0,T]$ and $x_i\in J$,
\[
 ((\nabla_d u^j)_i,(\Delta_d u^j)_i)
     -(u_x,u_{xx})(j\delta,x_i)\longrightarrow(0,0)
        \qquad(d,\delta\downarrow0).
\]
\end{proposition}
\begin{proof}
Let $l$ be the affine interpolant of the endpoint values of $g$.
On the subspace of zero boundary data set $A_d=-L_d$ and
restrict $S_d=(I+\delta A_d)^{-1}$ to the same subspace. In
the inner product
$\langle y,w\rangle_d=d\sum_{i=1}^{K_0-1}y_iw_i/a_0(x_i)$,
summation by parts gives
\[
 \langle y,A_dw\rangle_d
  =d^{-1}\sum_{i=1}^{K_0}(y_i-y_{i-1})(w_i-w_{i-1}).
\]
In particular $A_d$ is positive self-adjoint. Write
$|w|_1=\|A_d^{1/2}w\|_d$, so $\|w\|_\infty\le|w|_1$ by telescoping
and Cauchy--Schwarz. We have $u^j-l=S_d^j(g-l)$ and
$|g-l|_1\le2\operatorname{Lip}(g)$. For $j\ge3$, the equation and
the spectral theorem give
\[
 \begin{aligned}
 \left\|\frac{u^j-2u^{j-1}+u^{j-2}}{\delta^2}\right\|_\infty
 &\le |A_d^2 S_d^j(g-l)|_1\\
 &\le |g-l|_1\sup_{\alpha\ge0}
      \frac{\alpha^2}{(1+\delta\alpha)^j}
 \le \frac{2|g-l|_1}{\delta^2 j(j-1)} .
 \end{aligned}
\]
The final bound uses the quadratic term of the binomial expansion.
For $0<\eta<r_0/2$ take $k=\lfloor\eta/\delta\rfloor$,
$\delta<\eta$. For all sufficiently small $\delta$ we have $j-k\ge2$.
Since $L_du^j=(u^j-u^{j-1})/\delta$, the second difference
bound controls the difference between $L_du^j$ and its average
over the last $k$ steps,
\[
 \left\| L_du^j-\frac{u^j-u^{j-k}}{k\delta}\right\|_\infty
 \le \frac1k\sum_{m=0}^{k-1}\|L_du^j-L_du^{j-m}\|_\infty
 \le \frac{C_{r_0,g}}{k}\sum_{m=0}^{k-1}m\delta
 \le C_{r_0,g}\eta .
\]
Let $e_{d,\delta}=\max_{i,j}|u_i^j-u(j\delta,x_i)|$ and let
$\omega$ be the time modulus of continuity of $u_r$ on
$[r_0/2,T]\times J$. Then
\[
 |(L_du^j)_i-u_r(j\delta,x_i)|
 \le C_{r_0,g}\eta+\frac{2e_{d,\delta}}{k\delta}+\omega(\eta).
\]
At fixed $\eta$ we have $k\delta\to\eta$ and
$e_{d,\delta}\to0$ by Theorem~\ref{apm:pde}. Let $\eta\downarrow0$
to get $L_du^j\to u_r$ uniformly on the indicated grid. Division by
$a_0$, bounded away from zero on $J$, proves the second difference
claim.

On a slightly larger compact interval the second differences are
therefore uniformly bounded. Two adjacent forward slopes differ
by at most $Cd$. Take $k=\lfloor\eta/d\rfloor$, with $\eta$ smaller
than the added margin and $d<\eta$. Averaging $k$ forward slopes gives
\[
 \left|(\nabla_d u^j)_i-\frac{u_{i+k}^j-u_i^j}{kd}\right|\le Ckd .
\]
Convergence of the grid values at fixed $\eta$, followed by
$\eta\downarrow0$, gives the first derivative.
\end{proof}

\medskip
For $g(y)=2y(1-y)$ we take $N_0=4K_0$ and compute the centered
differences at $x=1/2$, $r=T=1$, $\vartheta=0.6$. Absolute first differences are below
$2\cdot10^{-12}$ and are printed as zero.

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$K_0$ & $N_0$ & Probability & First difference & Second difference\\
\midrule
256  & 1024 & .46061371 & .000000 & $-6.736681$\\
512  & 2048 & .46061379 & .000000 & $-6.737511$\\
1024 & 4096 & .46061419 & .000000 & $-6.737874$\\
2048 & 8192 & .46061448 & .000000 & $-6.738042$\\
\bottomrule
\end{tabular}
\end{center}

The separation probabilities on the finest grid and in the
direct simulation differ by $.000173$, about $.59$ simulation
standard errors.
Theorem~\ref{apm:pde} and Proposition~\ref{apm:space} justify
the three grid limits independently of the stochastic weights.
The sampling standard errors do not include the discretization
errors of either method.

The transition equation contains only the clock speed
$\vartheta$. If the marks are initially sampled from the stationary
welding law, the separation probability under the reference law is
\[
 \int_0^1 S(\tau,x)\,\mu_{\kappa/4}(\dd x).
\]
The two factors in this calculation correspond to the two
observations with which we began. Quadratic variation determines
$\vartheta$, and long records of the gap determine $\mu_{\kappa/4}$.

\EndHeading{Notes and comments}
The asymptotic theory of observations on a time grid is developed
by Jacod and Protter \cite{app:JP}. In the present experiment the
change of coordinate in \eqref{app:marks} separates estimation of
the speed from estimation of the stationary gap law. The equivalence
in Theorem~\ref{app:experiment} is a finite-time assertion. Long
records distinguish the stationary laws by their occupation averages.

For derivative formulas for diffusion semigroups see Elworthy
and Li \cite{app:EL}. The reference law in \eqref{app:obsQ}
preserves the initial distribution. Its transition semigroup
at a fixed initial gap is independent of the welding parameter,
so a computation with this semigroup alone does not give the
stationary comparison moments. The coupling of fine and coarse
Brownian increments follows the multilevel method of Giles
\cite{app:Giles}.
\backmatter
\chapter*{Open questions}
\phantomsection\addcontentsline{toc}{chapter}{Open questions}
\markboth{Open questions}{Open questions}

\noindent\textbf{A core for the second order operator.}\quad
Use the shifted full operator $B=b+\widehat A$ of
Sections~\ref{sec:5-4} and \ref{sec:8-5}. On every fixed finite grid the
inverse marks generate a subspace $\operatorname{Ran}J_m$ on
which Theorem~\ref{advm:lift} gives
\[
 \Dom B\cap\operatorname{Ran}J_m
        =W^{2,2}\cap\operatorname{Ran}J_m .
\]
Along the increasing grids of Section~\ref{sec:8-5} the union
of the observation spaces is dense in $L^2(\nu)$. Does approximation
also hold in the graph norm? More precisely, is
\[
 \overline{\bigcup_m(\Dom B\cap\operatorname{Ran}J_m)}
 ^{\,\|\cdot\|_2+\|B\,\cdot\|_2}=\Dom B,
 \qquad\text{or equivalently}\qquad W^{2,2}=\Dom B\,?
\]

Theorem~\ref{advm:escape} gives the equivalent question for the
conditional variance operators $S_m$ at a single threshold. Do we have
\[
 \lim_{m\to\infty}
   \|\mathbf1_{(1,\infty)}(S_m)J_m^*g\|_{L^2(\mu_m)}=0
 \qquad\text{for every bounded finite observation }g\,?
\]
A sufficient estimate is
$\liminf_m H_m(\bar B_m^{-1}J_m^*g)<\infty$ for each such $g$.
The constants in \eqref{advm:cutlift} depend on the grid.

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{Higher covariant derivatives.}\quad
Fix $1<p<\infty$ and $q=p/(p-1)$. At every $s\ge0$,
Theorem~\ref{advm:allpot} identifies the scalar potential space
of order $s+1$ by the corrected one-form potential of order $s$.
The successive scalar graph $V^{k,p}$ agrees with
$H_{\widehat A}^{k,p}$ for $k=1,2,3$. Does the equality continue
for every integer $k\ge4$?

At order four take $F$ in either $V^{4,p}$ or
$H_{\widehat A}^{4,p}$. For finite cylinder tests $Z$ of rank two,
is
\[
 \sup_{\|Z\|_q\le1}
 \left|\langle\mathcal R\,\widehat D F,\delta_{1,q}Z\rangle
       -\langle K_1\widehat D F,d^{[1]}Z\rangle\right|<\infty ?
\]
By Theorem~\ref{advm:raise}, for this $F$ the bound is necessary
and sufficient for membership in the other space. Formula
\eqref{advm:recur} gives the corresponding test at each next order.

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{The subcritical spectral gap.}\quad
For $0<\kappa<4$, put $b=\kappa/4$ as in
Section~\ref{sec:11-4}. Theorem~\ref{denx:sub} gives the upper
bound in
\[
 0\ \le\ \inf_{\substack{f\in\Dom D,\ \E_\nu f=0\\\|f\|_2=1}}
       \mathcal E(f)\ \le\ \frac{(1+b)(1-b)^2}{2b}.
\]
Is the first inequality strict? Theorem~\ref{denx:uniform}
controls pairs for each positive oscillation penalty. Passing
to the full gap requires control as the penalty tends to zero
and the number of marks increases. At $\kappa=4$,
Theorem~\ref{denx:crit} already rules out uniform relaxation
at any fixed penalty in $(0,1/4)$.

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{Path derivatives.}\quad
Fix $T>0$. Let $G_{0,T}^{[j]}$ be the derivatives on the time cube of
Section~\ref{sec:17-5}. For $k\ge2$ and every $F$ in the
successive scalar domain $W_0^k$, are there scalar path
cylinders $F_n\in W_0^k$ with
\[
 \lim_{n\to\infty}\sum_{j=0}^k\|G_{0,T}^{[j]}(F_n-F)\|_2^2=0?
\]
On a time-ordered noise chaos of order $m\ge2$,
Theorem~\ref{allp:frac} gives a two-sided estimate for
$\|(I+N_T)^{s/2}I_m^\uparrow(f)\|_2$ on separated times.
For $0<s\le1$ the associated coefficient condition is strictly
stronger than membership on the whole simplex by
Theorem~\ref{allp:near}. Which combinations of the coefficients
capture the cancellation at adjacent times?

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{Periods of closed forms.}\quad
The rotation period $P$ of Section~\ref{sec:15-4} sends the
one-form of an inverse mark to $-1$ and vanishes on the
closure of exact forms. In the horizontal complex,
Theorem~\ref{hor:period} constructs the
nonzero harmonic field $Y_H$. Are the respective equalities
\[
 \ker d_1\cap\ker P=\overline{\operatorname{Ran}\widehat D},
 \qquad
 \ker d_H^{(1)}\cap\ker\delta=\R Y_H
\]
valid? The horizontal exterior derivative uses the quotient
that removes the three missing bracket directions.

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{Recovery from the noise.}\quad
Let $S_2=\rho_{u_2}$ be the frequency-two score of
Section~\ref{sec:10-2}. Can $S_2(X_1)$ be recovered from the
initial state and the Brownian coordinates alone? Is
\[
 \E\big|S_2(X_1)-\E[S_2(X_1)\mid X_0,(W_s)_{0\le s\le1}]\big|^2=0\,?
\]
By Theorem~\ref{ni:one}, a zero value implies
$\mathcal F_t=\mathcal H_t$ for all $t$. A positive value
forces a positive error for every nonzero first-layer
observation at every positive time. Equation~\eqref{ni:escape}
locates the possible loss at arbitrarily high spectral values.

\Needspace{9\baselineskip}
\bigskip
\noindent\textbf{Critical fluctuations.}\quad
At $\kappa=4$ let $I$ be a proper arc with distinct endpoints,
$R(h)=\lambda(h^{-1}(I))$ and
$C_T=\int_0^T(R(X_s)-\lambda(I))\,\dd s$.
Theorem~\ref{lim73:flat} gives, for all large $T$,
\[
 c T^{3/2}\le \E C_T^2,\qquad T^{-2}\E C_T^2\longrightarrow0 .
\]
The proof obtains the lower bound from rare paths. Does there
exist a deterministic scale $a_T$ for which $C_T/a_T$ converges
in law to a nondegenerate limit? In particular, does the scale
$T^{3/4}$ suggested by the lower bound describe typical paths?
\chapter*{Notation}
\markboth{Notation}{Notation}
\vspace*{-20pt}
\phantomsection\addcontentsline{toc}{chapter}{Notation}
We use the same symbol for a closed operator and its restriction
to the defining core. Unless an exponent is given,
domains and adjoints are taken in $L^2$. A state function is
integrated against $\nu$, a path function against $\Prob$.

\smallskip
\begingroup\fontsize{8.5}{9.8}\selectfont
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{0.988}
\noindent\begin{tabular}{@{}p{.26\linewidth}p{.547\linewidth}r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$\T,\lambda$ & Angular circle and normalized length $\dd x/(2\pi)$ & \ref{sec:1-1}\\
$h,\nu$ & Welding and its rotationally marked law & \ref{sec:1-1}\\
$q_z,Q_z$ & Inverse point and a tuple of inverse points & \ref{sec:1-1}, \ref{sub:5-2-2}\\
$J_{a,b},\cC$ & Boundary averages and their cylinder algebra & \ref{sec:1-1}\\
$l_n,d_n$ & $e^{\ii nx}$ and $n^3-n$ for $n\ge2$ & \ref{sec:1-1}\\
$H,e_{n,c},e_{n,s}$ & Horizontal space and normalized real frame & \ref{sec:1-1}\\
$K,k_x$ & Evaluation kernel and its translate at $x$ & \ref{sec:1-2}\\
$f_h,g_h$ & Normalized interior and exterior maps & \ref{sec:1-1}\\
$\alpha_\kappa$ & The constant $c_{\rm L}/12$ in the score covariance & \ref{sec:1-3}\\
$\rho_v,g_n$ & Score of $v$ and variance of a real unit mode & \ref{sec:1-3}\\
$D,\delta$ & Horizontal gradient and its adjoint & \ref{sec:1-4}, \ref{sec:1-5}\\
$\HH,\widehat D,\widehat\delta$ & Full frame, full gradient and its adjoint & \ref{sec:1-5}\\
$D_v,T_v$ & Directional derivative and transpose $\rho_v-D_v$ & \ref{sec:1-4}\\
$\Gamma,\mathcal E$ & Gradient pairing and integrated energy & \ref{sec:2-4}\\
$A,L,P_t$ & $\delta D$, $-A$ and $e^{-tA}$ & \ref{sec:2-4}\\
$X_t,\mathcal F_t$ & Stationary diffusion and its natural filtration & \ref{sec:2-5}, \ref{sec:12-2}\\
$\partial_n,\omega_n,u_n$ & $D_{l_n}$, $|l_n|_{\HH}^2$ and $l_n/\sqrt{\omega_n}$ & \ref{sec:3-1}\\
$\nabla$ & Metric covariant derivative & \ref{sec:3-2}\\
$\widehat A,\widehat P_t$ & Full nonnegative operator and its heat flow & \ref{sec:4-6}, \ref{sec:5-1}\\
$I_{k,p},\delta_{j,p}$ & Multiple integral and one tensor divergence & \ref{sec:3-3}, \ref{sec:3-4}\\
$H_{\widehat A}^{s,p}$ & Full potential space of order $s$ & \ref{sec:5-1}\\
$W^{k,p},V^{k,p}$ & Joint cylinder graph and successive scalar graph & \ref{sec:3-3}, \ref{sec:5-4}\\
$C_r,V_r^{k,p}$ & Shifted tensor operator and successive graph & \ref{sec:5-4}\\
$B_p,B_{1,p}$ & Shifted scalar and corrected one-form operators & \ref{sec:5-1}, \ref{sec:5-4}\\
$\Gamma_F$ & Response covariance of a finite observation & \ref{sec:7-1}\\
$\operatorname{Cap}_{k,p}$ & Capacity for the joint covariant graph & \ref{sec:9-4}\\
$\|F\|_{-1},V_F$ & Potential norm and least norm solution of $\delta V=F$ & \ref{sec:10-1}\\
$W_t(v)$ & Cylindrical Brownian motion evaluated at $v$ & \ref{sec:12-2}\\
$j_t,j_t^*$ & Evaluation at $X_t$ and its adjoint & \ref{sec:15-1}\\
$D_\ell$ & Closed derivative in the three low directions & \ref{sec:15-6}\\
$U_{s,t},V_{s,t}$ & Parallel transport and transport of differentials & \ref{sec:15-2}, \ref{sec:15-5}\\
$R_s F$ & Predictable response, with integrand $\sqrt2 R_sF$ & \ref{sec:13-1}\\
$\mathbf D,\delta_X$ & Path derivative and its adjoint & \ref{sec:16-1}\\
$\cD^r,A_r$ & Path derivative based at $r$ and its operator & \ref{sec:16-2}\\
$\mathcal H_t$ & Filtration generated by $X_0$ and $W$ & \ref{sec:13-2}\\
$D^W$ & Derivative in the driving noise & \ref{sec:13-2}\\
$D_{\rm in},D^{\rm p}$ & Initial and time components of $\mathbf D$ & \ref{sec:16-1}\\
$\delta^{\rm p},N_T$ & Time divergence and $(D^{\rm p})^*D^{\rm p}$ & \ref{sec:18-1}, \ref{sec:17-3}\\
$Y_H,\Delta_t$ & Harmonic field and lifted angular displacement & \ref{sec:15-4}, \ref{sec:19-4}\\
$L_T(t),\mu_T$ & Scaled occupation measure and its terminal value & \ref{sec:19-1}, \ref{sec:20-4}\\
$d_D,d_H$ & Intrinsic and horizontal control distances & \ref{sec:21-3}\\
$Nh,I(h)$ & Three-point normalization and loop Loewner energy & \ref{sec:21-4}\\
$U_t,R_t,Z_t$ & Gap, share and energy coordinate in Chapter~\ref{pt:VIII} & \ref{sec:23-1}\\
$\vartheta,\mathbb Q$ & Clock speed and reference law in Chapter~\ref{pt:VIII} & \ref{sec:23-1}, \ref{sec:24-1}\\
\bottomrule
\end{tabular}
\endgroup

\smallskip
\noindent\small Complex Hilbert products are linear in the first argument.
Transposition of derivative words uses the bilinear extension
of the real pairing. The state generator is nonpositive. The
bracket of two state martingales has density $2\Gamma$, which
fixes the noise coefficient $\sqrt2$ throughout.
\renewcommand{\bibname}{References}
\clearpage
\phantomsection

\chapter*{Subject index}
\markboth{Subject index}{Subject index}
\phantomsection\addcontentsline{toc}{chapter}{Subject index}
\begingroup
\setlength{\columnsep}{16pt}
\setlength{\parindent}{0pt}
\setlength{\parskip}{0pt}
\fontsize{8.6}{10.1}\selectfont
\raggedright
\newcommand{\indexpair}[2]{\pageref{#1}%
  \ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax
  \else, \pageref{#2}\fi}
\begin{multicols}{2}
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Absolute continuity of image laws\enspace \pageref{ac:main}\par
\hangindent=9pt\hangafter=1 Additive functionals\enspace \pageref{op:pot}, \pageref{fl:general}\par
\hangindent=9pt\hangafter=1 Adjoint, maximal domain\enspace \pageref{eq:maximal}, \pageref{it6:maximal}\par
\hangindent=9pt\hangafter=1 Analytic densities\enspace \pageref{an:main}\par
\hangindent=9pt\hangafter=1 Angular collisions\enspace \pageref{tail:small}\par
\hangindent=9pt\hangafter=1 Angular drift\enspace \pageref{ito:noise}\par
\hangindent=9pt\hangafter=1 Anticipating integral\enspace \pageref{hx:adj}, \pageref{hx:ito}\par
\hangindent=9pt\hangafter=1 Antipodal labels\enspace \pageref{app:anti}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Backward stochastic integral\enspace \pageref{en:fb}, \pageref{law:lines}\par
\hangindent=9pt\hangafter=1 BMO martingales\enspace \pageref{bm:dual}, \pageref{bm:exp}\par
\hangindent=9pt\hangafter=1 Boundary averages\enspace \pageref{fd:dense}, \pageref{fd:core}\par
\hangindent=9pt\hangafter=1 Brownian coordinates\enspace \pageref{ito:noise}, \pageref{tf:recover}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Capacity of a fibre\enspace \pageref{cap:fibre}\par
\hangindent=9pt\hangafter=1 Capacity of a small ball\enspace \pageref{cap:balls}, \pageref{tk:ball}\par
\hangindent=9pt\hangafter=1 Central limit theorem\enspace \pageref{fl:general}, \pageref{wind:main}, \pageref{app:clt}\par
\hangindent=9pt\hangafter=1 Chain rule\enspace \pageref{fd:chain}, \pageref{fd:chainhigh}, \pageref{pa6:chain}\par
\hangindent=9pt\hangafter=1 Change at a random time\enspace \pageref{rx:change}\par
\hangindent=9pt\hangafter=1 Chaos expansion\enspace \pageref{thm:main3}, \pageref{it6:exp}\par
\hangindent=9pt\hangafter=1 Clark--Ocone formula\enspace \pageref{mr:co}, \pageref{pa6:CO}\par
\hangindent=9pt\hangafter=1 Clock speed\enspace \pageref{app:clt}\par
\hangindent=9pt\hangafter=1 Closed gradient\enspace \pageref{fd:closure}, \pageref{fd:weak}\par
\hangindent=9pt\hangafter=1 Coefficient identity\enspace \pageref{fd:ward}\par
\hangindent=9pt\hangafter=1 Collisions\enspace \pageref{col:main}, \pageref{tail:arc}, \pageref{ma:points}, \pageref{crit:mass}\par
\hangindent=9pt\hangafter=1 Complex Fourier frame\enspace \pageref{eq:cylinder}\par
\hangindent=9pt\hangafter=1 Concentration of time integrals\enspace \pageref{lim69:exp}\par
\hangindent=9pt\hangafter=1 Conditional expectation, derivative\enspace \pageref{pa6:cond}\par
\hangindent=9pt\hangafter=1 Conditional functional inequalities\enspace \pageref{pa6:ls}, \pageref{ct:spec}\par
\hangindent=9pt\hangafter=1 Conditional hypercontractivity\enspace \pageref{gross:main}\par
\hangindent=9pt\hangafter=1 Conditional normal approximation\enspace \pageref{stp:main}\par
\hangindent=9pt\hangafter=1 Conditional path covariance\enspace \pageref{pc:rank}, \pageref{pc:gram}\par
\hangindent=9pt\hangafter=1 Conditional projections\enspace \pageref{tf:main}, \pageref{pa6:push}, \pageref{it6:two}\par
\hangindent=9pt\hangafter=1 Conditional score, finite marks\enspace \indexpair{an:score}{new:project}, \pageref{new:scoregap}\par
\hangindent=9pt\hangafter=1 Conditional transition density\enspace \pageref{tk:main}\par
\hangindent=9pt\hangafter=1 Connection, metric\enspace \pageref{eq:intro-conn}, \pageref{tr6:matrix}\par
\hangindent=9pt\hangafter=1 Contact set\enspace \pageref{os:contact}\par
\hangindent=9pt\hangafter=1 Covariance, response\enspace \pageref{ma:def}, \pageref{col:main}\par
\hangindent=9pt\hangafter=1 Covariant commutation\enspace \pageref{xx:exchange}, \pageref{xx:lp}\par
\hangindent=9pt\hangafter=1 Covariant derivatives\enspace \pageref{thm:cov-all-orders}\par
\hangindent=9pt\hangafter=1 Covariant divergence\enspace \pageref{def:int}, \pageref{tr6:div}\par
\hangindent=9pt\hangafter=1 Critical energy on paths\enspace \pageref{lim67:critical}\par
\hangindent=9pt\hangafter=1 Critical parameter\enspace \pageref{crit:main}, \pageref{ra:main}\par
\hangindent=9pt\hangafter=1 Critical parameter, two-stage approximation\enspace \pageref{app:two}\par
\hangindent=9pt\hangafter=1 Critical relaxation\enspace \pageref{denx:crit}\par
\hangindent=9pt\hangafter=1 Critical trapping\enspace \pageref{lim73:extremes}, \pageref{lim73:flat}\par
\hangindent=9pt\hangafter=1 Cylinder algebra\enspace \pageref{fd:dense}, \pageref{lem:test}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Density, smoothness\enspace \pageref{hi:main}, \pageref{an:main}\par
\hangindent=9pt\hangafter=1 Density stability\enspace \pageref{denx:stablelaw}\par
\hangindent=9pt\hangafter=1 Determinant, random deformation\enspace \pageref{ram:main}\par
\hangindent=9pt\hangafter=1 Deterministic kernels\enspace \indexpair{thm:ordered-sharp}{thm:covsharp}\par
\hangindent=9pt\hangafter=1 Dirichlet form\enspace \pageref{new:dir}, \pageref{ct:main}\par
\hangindent=9pt\hangafter=1 Discretization, strong error\enspace \pageref{apn:strong}\par
\hangindent=9pt\hangafter=1 Distributional pullback\enspace \pageref{dist:main}\par
\hangindent=9pt\hangafter=1 Divergence\enspace \pageref{fd:prod}, \pageref{op:pot}, \pageref{pa6:unify}\par
\hangindent=9pt\hangafter=1 Divergence, intermediate domain\enspace \pageref{new:intermediate}, \pageref{xx:strict}\par
\hangindent=9pt\hangafter=1 Double divergence\enspace \pageref{sub:5-5-4}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Energy\enspace \pageref{fd:short}, \pageref{en:fb}\par
\hangindent=9pt\hangafter=1 Energy coordinate of the gap\enspace \pageref{col:intrinsic}, \pageref{sub:11-1-1}, \pageref{app:s}, \pageref{apg:w}\par
\hangindent=9pt\hangafter=1 Entropy of observed paths\enspace \pageref{in:memory}, \pageref{in:short}\par
\hangindent=9pt\hangafter=1 Ergodic averages\enspace \pageref{lim65:averages}\par
\hangindent=9pt\hangafter=1 Essential spectrum of the time derivative operator\enspace \pageref{ts:spec}\par
\hangindent=9pt\hangafter=1 Euler approximation\enspace \pageref{apn:euler}\par
\hangindent=9pt\hangafter=1 Evaluation field\enspace \pageref{fd:kernel}\par
\hangindent=9pt\hangafter=1 Exponential martingale\enspace \pageref{bm:rh}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Filtering\enspace \pageref{in:filter}, \pageref{in:recover}\par
\hangindent=9pt\hangafter=1 Finite changes of law\enspace \pageref{fd:likelihood}, \pageref{law:entropy}\par
\hangindent=9pt\hangafter=1 Finite differences, interior convergence\enspace \pageref{apm:space}\par
\hangindent=9pt\hangafter=1 Finite observations\enspace \pageref{fi:memory}, \pageref{fi:limit}\par
\hangindent=9pt\hangafter=1 Finite time observation laws\enspace \pageref{app:experiment}\par
\hangindent=9pt\hangafter=1 First chaos of the driving noise\enspace \pageref{hx:noise}, \pageref{ts:frac}\par
\hangindent=9pt\hangafter=1 Fourier scores\enspace \pageref{fd:response}, \pageref{hi4:main}\par
\hangindent=9pt\hangafter=1 Fourth derivative, domain test\enspace \pageref{advm:raise}\par
\hangindent=9pt\hangafter=1 Fractional powers\enspace \pageref{mey:fractional}, \pageref{ly:main}\par
\hangindent=9pt\hangafter=1 Full gradient\enspace \pageref{fd:full}, \pageref{ht:main}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Generator\enspace \pageref{fd:gen}, \pageref{op:pot}\par
\hangindent=9pt\hangafter=1 Girsanov theorem\enspace \pageref{law:girs}\par
\hangindent=9pt\hangafter=1 Gradient, full and horizontal\enspace \pageref{sub:1-5-2}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Hardy space\enspace \pageref{bm:dual}\par
\hangindent=9pt\hangafter=1 Harmonic one-forms\enspace \pageref{hod:main}, \pageref{hor:period}\par
\hangindent=9pt\hangafter=1 Heat flow across the first layer\enspace \pageref{ly:leak}\par
\hangindent=9pt\hangafter=1 Heat scales and divergence\enspace \pageref{endpoint:below}, \pageref{epfour:main}, \pageref{new:one}\par
\hangindent=9pt\hangafter=1 Heat semigroup\enspace \pageref{op:heat}, \pageref{ht:main}\par
\hangindent=9pt\hangafter=1 High-frequency estimation\enspace \pageref{app:clt}\par
\hangindent=9pt\hangafter=1 Hitting probability\enspace \pageref{tk:hit}\par
\hangindent=9pt\hangafter=1 Horizontal directions\enspace \pageref{fd:real}\par
\hangindent=9pt\hangafter=1 Horizontal periods\enspace \pageref{hor:period}\par
\hangindent=9pt\hangafter=1 Horizontal square root\enspace \pageref{mey:horiz}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Image measure\enspace \pageref{ma:main}, \pageref{ac:main}\par
\hangindent=9pt\hangafter=1 Implicit difference scheme\enspace \pageref{apm:pde}\par
\hangindent=9pt\hangafter=1 Information in a single score\enspace \pageref{ni:one}, \pageref{ni:trace}\par
\hangindent=9pt\hangafter=1 Initial component of the path derivative\enspace \pageref{pa6:main}\par
\hangindent=9pt\hangafter=1 Innovations\enspace \pageref{in:filter}\par
\hangindent=9pt\hangafter=1 Integration by parts\enspace \pageref{fd:ibp}, \pageref{hi:main}\par
\hangindent=9pt\hangafter=1 Intrinsic distance\enspace \pageref{lim74:distance}\par
\hangindent=9pt\hangafter=1 Inverse moments of the response covariance\enspace \pageref{ma:points}\par
\hangindent=9pt\hangafter=1 Inverse moments on path space\enspace \pageref{pc:gram}\par
\hangindent=9pt\hangafter=1 Inverse points\enspace \pageref{fd:point}, \pageref{it6:profile}\par
\hangindent=9pt\hangafter=1 It\^o formula\enspace \pageref{ito:noise}, \pageref{ito:time}, \pageref{en:chain}\par
\hangindent=9pt\hangafter=1 It\^o--Wentzell formula\enspace \pageref{bv:wentzell}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Kernel, maximal domain\enspace \pageref{thm:mixed-domain}, \pageref{it6:maximal}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Large deviations, additive paths\enspace \pageref{lim71:main}\par
\hangindent=9pt\hangafter=1 Large deviations, shape\enspace \pageref{lim75:shape}\par
\hangindent=9pt\hangafter=1 Law of the iterated logarithm\enspace \pageref{lim68:main}\par
\hangindent=9pt\hangafter=1 Line integrals\enspace \pageref{law:lines}\par
\hangindent=9pt\hangafter=1 Local time\enspace \pageref{time:main}, \pageref{en:tanaka}\par
\hangindent=9pt\hangafter=1 Loewner energy\enspace \pageref{lim75:IL}\par
\hangindent=9pt\hangafter=1 Logarithmic Sobolev inequality\enspace \pageref{pa:sub}, \pageref{ra:main}, \pageref{pa6:ls}\par
\hangindent=9pt\hangafter=1 Long-time estimation\enspace \pageref{app:long}\par
\hangindent=9pt\hangafter=1 Low modes, derivative domain\enspace \pageref{low:cross}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Martingale bracket\enspace \pageref{new:mbr}\par
\hangindent=9pt\hangafter=1 Martingale limit\enspace \pageref{fl:general}, \pageref{fl:scores}\par
\hangindent=9pt\hangafter=1 Martingale representation\enspace \pageref{mr:rep}, \pageref{ct:range}\par
\hangindent=9pt\hangafter=1 Meyer estimates for potentials\enspace \pageref{advm:allpot}, \pageref{advm:raise}\par
\hangindent=9pt\hangafter=1 Meyer estimates on tensors\enspace \pageref{advm:tensor}\par
\hangindent=9pt\hangafter=1 Meyer inequalities\enspace \pageref{mey:riesz}, \pageref{mey:horiz}\par
\hangindent=9pt\hangafter=1 Minimum distance estimator\enspace \pageref{app:criterion}\par
\hangindent=9pt\hangafter=1 Mixed signs\enspace \pageref{thm:mixed-domain}\par
\hangindent=9pt\hangafter=1 Moderate deviations\enspace \pageref{lim70:main}, \pageref{lim75:score}\par
\hangindent=9pt\hangafter=1 Monte Carlo approximation\enspace \pageref{apm:single}, \pageref{apm:ml}\par
\hangindent=9pt\hangafter=1 Multilevel Monte Carlo\enspace \pageref{apm:ml}\par
\hangindent=9pt\hangafter=1 Multiple integrals\enspace \pageref{def:int}, \pageref{it6:exp}, \pageref{it6:corners}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Negative regularity\enspace \pageref{denx:orders}\par
\hangindent=9pt\hangafter=1 Negative Sobolev scales\enspace \pageref{scale:strict}\par
\hangindent=9pt\hangafter=1 Noise derivatives\enspace \pageref{new:noise}, \pageref{it6:sk}, \pageref{it6:notsecond}\par
\hangindent=9pt\hangafter=1 Noise filtration\enspace \pageref{it6:fixed}, \pageref{ni:one}\par
\hangindent=9pt\hangafter=1 Nondegeneracy\enspace \pageref{ma:main}, \pageref{hi:main}\par
\hangindent=9pt\hangafter=1 Nonuniform relaxation\enspace \pageref{denx:crit}\par
\hangindent=9pt\hangafter=1 Normal contraction\enspace \pageref{new:dir}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Observation error\enspace \pageref{app:noisy}\par
\hangindent=9pt\hangafter=1 Occupation measures\enspace \pageref{lim72:occ}, \pageref{lim72:escape}\par
\hangindent=9pt\hangafter=1 Operator core, finite marks\enspace \pageref{advm:lift}, \pageref{advm:escape}, \pageref{fi:generator-th}\par
\hangindent=9pt\hangafter=1 Operator, response\enspace \pageref{fd:gen}, \pageref{op:pot}, \pageref{ct:op}\par
\hangindent=9pt\hangafter=1 Optimal stopping\enspace \pageref{os:main}\par
\hangindent=9pt\hangafter=1 Ordered derivatives\enspace \pageref{eq:Rks}, \pageref{thm:main1}\par
\hangindent=9pt\hangafter=1 Ordered integrals\enspace \pageref{prop:raw-collapse}, \pageref{thm:main1}, \pageref{thm:ordered-sharp}\par
\hangindent=9pt\hangafter=1 Ornstein--Uhlenbeck limit\enspace \pageref{lim75:ou}\par
\hangindent=9pt\hangafter=1 Orthogonal expansion\enspace \pageref{thm:main3}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Parallel transport\enspace \pageref{tr6:parallel}\par
\hangindent=9pt\hangafter=1 Path derivative\enspace \pageref{pa6:main}, \pageref{ct:main}\par
\hangindent=9pt\hangafter=1 Path derivatives before projection\enspace \pageref{allp:main}\par
\hangindent=9pt\hangafter=1 Path divergence\enspace \pageref{pa6:unify}, \pageref{pa6:push}, \pageref{hx:adj}\par
\hangindent=9pt\hangafter=1 Phase of a welding\enspace \pageref{ph:main}\par
\hangindent=9pt\hangafter=1 Pointwise perturbations\enspace \pageref{rig:det}, \pageref{rig:random}\par
\hangindent=9pt\hangafter=1 Potential norm\enspace \pageref{op:pot}\par
\hangindent=9pt\hangafter=1 Predictable projection\enspace \pageref{pa6:cond}, \pageref{it6:two}\par
\hangindent=9pt\hangafter=1 Product formula\enspace \pageref{fd:prodformula}, \pageref{thm:leibniz}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Quadratic variation\enspace \pageref{new:mbr}, \pageref{rig:transport}\par
\hangindent=9pt\hangafter=1 Quasi-continuity\enspace \pageref{cap:qc}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Random changes of variables\enspace \pageref{rx:change}, \pageref{ram:main}\par
\hangindent=9pt\hangafter=1 Random kernels\enspace \pageref{thm:random-sharp}, \pageref{thm:common}, \pageref{new:one}\par
\hangindent=9pt\hangafter=1 Recovery from Brownian coordinates\enspace \pageref{ni:one}\par
\hangindent=9pt\hangafter=1 Reference gap, transition law\enspace \pageref{app:gapQ}, \pageref{apg:diff}\par
\hangindent=9pt\hangafter=1 Response derivative\enspace \pageref{new:response}, \pageref{new:closed}\par
\hangindent=9pt\hangafter=1 Response energy\enspace \pageref{fd:short}\par
\hangindent=9pt\hangafter=1 Restriction to a fibre\enspace \pageref{ftr:main}\par
\hangindent=9pt\hangafter=1 Revuz measures of levels\enspace \pageref{loc:levels}\par
\hangindent=9pt\hangafter=1 Riesz transform\enspace \pageref{mey:forw}\par
\hangindent=9pt\hangafter=1 Right action\enspace \pageref{fd:cov}, \pageref{fd:flowlaw}\par
\hangindent=9pt\hangafter=1 Rotation mark\enspace \pageref{thm:mark-completeness}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Sampling a numerical path\enspace \pageref{apn:freq}\par
\hangindent=9pt\hangafter=1 Score, approximation by finite observations\enspace \pageref{new:scoregap}\par
\hangindent=9pt\hangafter=1 Score, covariance\enspace \pageref{fd:response}\par
\hangindent=9pt\hangafter=1 Score, small parameter limit\enspace \pageref{lim75:score}, \pageref{lim75:ou}\par
\hangindent=9pt\hangafter=1 Second iterated integrals\enspace \pageref{lim66:lift}\par
\hangindent=9pt\hangafter=1 Semigroup of observations\enspace \pageref{fi:memory}\par
\hangindent=9pt\hangafter=1 Semimartingale criterion\enspace \pageref{bv:criterion}, \pageref{bv:mark}\par
\hangindent=9pt\hangafter=1 Sensitivity to clock speed\enspace \pageref{apg:plugin}\par
\hangindent=9pt\hangafter=1 Separation probability\enspace \pageref{apg:separation}\par
\hangindent=9pt\hangafter=1 Short-time asymptotics\enspace \pageref{lim74:path}, \pageref{lim74:hit}\par
\hangindent=9pt\hangafter=1 Simulation of stationary moments\enspace \pageref{app:simlong}\par
\hangindent=9pt\hangafter=1 Small-parameter limit\enspace \pageref{lim75:frozen}, \pageref{lim75:score}\par
\hangindent=9pt\hangafter=1 Snell envelope\enspace \pageref{os:value}\par
\hangindent=9pt\hangafter=1 Sobolev spaces\enspace \indexpair{sec:domains}{fd:sobproduct}, \pageref{advm:scalarhigher}\par
\hangindent=9pt\hangafter=1 Spectral gap\enspace \pageref{op:gap}, \pageref{ra:main}, \pageref{denx:gap}, \pageref{ct:spec}\par
\hangindent=9pt\hangafter=1 Stationary currents\enspace \pageref{law:current}\par
\hangindent=9pt\hangafter=1 Stationary diffusion\enspace \pageref{sec:2-5}\par
\hangindent=9pt\hangafter=1 Stein discrepancy\enspace \pageref{stein:matrix}\par
\hangindent=9pt\hangafter=1 Stochastic integral\enspace \pageref{ito:hilbert}, \pageref{pa6:main}\par
\hangindent=9pt\hangafter=1 Stress coefficients\enspace \pageref{fd:stress}\par
\hangindent=9pt\hangafter=1 Subcritical pairs\enspace \pageref{denx:sub}, \pageref{denx:uniform}\par
\hangindent=9pt\hangafter=1 Successive derivative domains\enspace \pageref{advm:scalarhigher}, \pageref{advm:raise}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Tanaka formula\enspace \pageref{sub:12-4-3}\par
\hangindent=9pt\hangafter=1 Tensor domains\enspace \pageref{advm:tensor}, \pageref{advm:all}\par
\hangindent=9pt\hangafter=1 Terminal density under a change of law\enspace \pageref{law:endpoint}\par
\hangindent=9pt\hangafter=1 Terminal projection\enspace \pageref{tf:main}, \pageref{tf:min}\par
\hangindent=9pt\hangafter=1 Time gaps on noise chaoses\enspace \pageref{allp:frac}, \pageref{allp:near}\par
\hangindent=9pt\hangafter=1 Time moments of an inverse point\enspace \pageref{sm:main}\par
\hangindent=9pt\hangafter=1 Time reversal\enspace \pageref{en:fb}, \pageref{tr6:rev}\par
\hangindent=9pt\hangafter=1 Transition derivatives\enspace \pageref{apg:diff}, \indexpair{apg:static}{apg:weightboundary}\par
\hangindent=9pt\hangafter=1 Transport of differentials\enspace \pageref{dp:main}\par
\par\addvspace{2.7pt}
\hangindent=9pt\hangafter=1 Weak derivative\enspace \pageref{fd:weak}, \pageref{eq:weak-word}\par
\hangindent=9pt\hangafter=1 Weak derivatives of densities\enspace \pageref{hi:value}, \pageref{denx:finite}\par
\hangindent=9pt\hangafter=1 Weak gradient\enspace \pageref{rx:acl}, \pageref{mey:domain}\par
\hangindent=9pt\hangafter=1 Weak Poincar\'e inequality\enspace \pageref{crit:main}, \pageref{ra:weak}, \pageref{denx:uniform}\par
\hangindent=9pt\hangafter=1 Weak type estimate for the square function\enspace \pageref{bm:weak}\par
\hangindent=9pt\hangafter=1 Weil--Petersson weights\enspace \pageref{fd:real}, \pageref{thm:cov-all-orders}\par
\hangindent=9pt\hangafter=1 Welding law\enspace \pageref{bk:01}\par
\hangindent=9pt\hangafter=1 Welding parameter, identification\enspace \pageref{app:Db}\par
\hangindent=9pt\hangafter=1 Winding of the inverse boundary\enspace \pageref{wind:main}\par
\end{multicols}
\endgroup
\end{document}